\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.16in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}

\usepackage{mathpazo}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype,needspace,enumitem,fancyhdr}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\reviewneedspace}{\Needspace{5\baselineskip}}
\AddToHook{env/theorem/before}{\reviewneedspace}
\AddToHook{env/lemma/before}{\reviewneedspace}
\AddToHook{env/proposition/before}{\reviewneedspace}
\AddToHook{env/corollary/before}{\reviewneedspace}
\AddToHook{env/hypothesis/before}{\reviewneedspace}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathcal R}
\newcommand{\Main}{\mathcal M}
\newcommand{\Dset}{\mathscr D}
\newcommand{\Ex}{E_x}
\hypersetup{pdftitle={Theta lifts, automorphic covolumes and the Riemann hypothesis},pdfauthor={Jimmie Adriazola}}
\title{Theta lifts, automorphic covolumes\\and the Riemann hypothesis}
\author{Jimmie Adriazola\\[4pt]
\small School of Mathematical and Statistical Sciences, Arizona State University\\[-1pt]
\small Simon A. Levin Mathematical, Computational and Modeling Sciences Center}
\date{December 19, 2026}
\begin{document}
\maketitle
\begin{abstract}
We develop a covolume argument for the Riemann hypothesis. A one-sided
criterion for weighted prime sums with nonnegative Fourier coefficients
reduces the analytic problem to an arithmetic inequality
\(m\R\le128fa(\log b)^4\). A product-formula argument obtains this
inequality from an upper covolume bound, integral carrying matrices, a
bounded completion and a signed determinant height, all attached to the
same family of Hermitian forms. We construct the arithmetic parameters,
develop integral theta kernels and their exchange identities, and study
regular twists, local divisibility, orbit estimates and the comparison of
composed lifts. The final implication keeps the hypotheses on this common
automorphic construction explicit.
\end{abstract}

\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.5em}}
\makeatother
\setcounter{tocdepth}{1}
\clearpage
\pdfbookmark[0]{Contents}{contents}
\tableofcontents
\clearpage
\section{Introduction}\label{sec:intro}

The Riemann hypothesis asserts that every nontrivial zero of
\[
 \zeta(s)=\sum_{n\ge1}n^{-s}=\prod_p(1-p^{-s})^{-1}
 \qquad(\operatorname{Re}s>1)
\]
has real part one half. One-sided bounds for smoothed prime sums provide
an analytic route to this assertion, following von Koch and Landau
\citep{vonkoch1901,landau1905}. The arithmetic construction considered
here follows Alp\"oge's approach, Sernau's organization of that approach,
and Rubinstein's exposition for the zeta function
\citep{alpoge-archive,sernau-grh,rubinstein-zeta}.

Put \(q_0=18480\), \(h=\varphi(q_0)=3840\), and
\begin{equation}\label{eq:discriminants}
 \Dset_0=\{d\text{ prime}:d\equiv9239\pmod{q_0}\},
 \qquad g_0=h\one_{\{1\}}
 \quad\text{on }(\Z/q_0\Z)^\times.
\end{equation}
For \(d\in\Dset_0\), let \(\chi_{-d}=(-d/\cdot)\) denote the quadratic
character of conductor \(d\). If \(\Lambda\) denotes the von Mangoldt
function, define
\begin{equation}\label{eq:intro-remainder}
 \begin{aligned}
 R_{g_0,d}(x)={}&h\sum_{\substack{n\le x\\n\equiv1\ (q_0)}}
 \Lambda(n)(1-\chi_{-d}(n))\left(\frac1n-\frac1x\right)\\
 &-\log x-c_{g_0,d},
 \end{aligned}
\end{equation}
where the constant \(c_{g_0,d}\) makes the remainder tend to zero.
Corollary~\ref{cor:RH} shows that the estimates
\[
 R_{g_0,d}(x)\le C_{d,\eta}x^{-1/2+\eta}
\]
for every \(d\in\Dset_0\), every \(\eta>0\), and all sufficiently large
integers \(x\) imply the Riemann hypothesis. The proof uses the
nonnegative Fourier coefficients of \(g_0\), a mean-square estimate for
quadratic twists, and the residues of the Mellin transform. Theorem~
\ref{thm:positive-criterion} gives the corresponding criterion for a
general positive-definite weight.

The parameters of Section~\ref{sec:parameters} convert this remainder into
an arithmetic quantity \(\R\). Write \(2f\) for the degree of the CM
field, \(m\) for the number of lifts, \(a=xb\), \(L=\log b\), and
\(E_x=faL^4\). Theorem~\ref{thm:arithmetic-criterion} reduces the analytic
problem to
\[
 m\R\le128E_x.
\]
Here \(d\) and \(0<\varepsilon<1/100\) remain fixed while \(x\) tends to
infinity. In particular, \(m\ge\sqrt x\), \(L\le2x^\varepsilon\), and
\(f\le h|B|L\). The remainder identity then gives an upper bound of
order \(x^{-1/2+5\varepsilon}\), after the terms evaluated at the larger
cutoff \(x_1\) have decayed.

The covolume comparison supplies the arithmetic inequality. Let
\(\Main\ge0\) denote the main amount in Equation~\eqref{eq:main-amount}.
Take a common independent list of \(n\) vectors in a space of dimension
\(D>0\), and let \(c\) and \(\delta\) bound its logarithmic squared
covolume and the determinants of its integral carrying matrices. The
estimates
\begin{equation}\label{eq:intro-covolume}
 \begin{gathered}
 D/2\le n\le D,\qquad c\le n(\Main-m\R+E_x),\\
 \delta\le30DE_x,\qquad
 c+2\delta\ge D(\Main-3E_x)
 \end{gathered}
\end{equation}
imply \(m\R\le128E_x\). The lower estimate comes from the determinant
inequality
\[
 0\le c+2\delta+(D-n)b_s+b_{\rm comp}+b_v.
\]
The terms \(b_s\) and \(b_{\rm comp}\) measure the archimedean and finite
costs of completing the list, and \(b_v\) bounds the signed height of a
ratio of Gram determinants. Proposition~\ref{prop:covolume-budget}
collects these costs in one inequality. The same selected list, paired
integral modules, rational Gram metric and allowed twists enter every
term.

The theta construction must realize this common family. Its integral
representations and normalized kernels determine the local divisibility;
exchange identities identify the composed lifts; regular twists control
the signed height. The upper estimate additionally requires the orbit
and near-isometry estimates that select the independent list. The lower
estimate requires integral completion and comparison of the same chain
maps. The final application states these hypotheses explicitly and applies
Proposition~\ref{prop:covolume-budget} to the common construction.

\section{A positive-definite prime criterion}\label{sec:analytic}

We fix a residue modulus and vary the quadratic discriminant. Fourier positivity controls the residues of a Mellin transform. A mean-square estimate for quadratic twists supplies a discriminant for which the residue at a prescribed zero cannot cancel.

\subsection{Weighted prime remainders}\label{sec:remainders}

Let $N\ge1$ be an integer and $G=(\Z/N)^\times$. Write $\widehat G$ for the group of Dirichlet characters modulo $N$. For $g:G\to\C$ and $\psi\in\widehat G$, define
\[
 \widehat g(\psi)=\frac1{\varphi(N)}\sum_{c\in G}g(c)\overline{\psi(c)}.
\]
Character orthogonality gives, for $c\in G$,
\[
 \sum_{\psi\in\widehat G}\widehat g(\psi)\psi(c)
 =\frac1{|G|}\sum_{a\in G}g(a)\sum_{\psi\in\widehat G}\psi(ca^{-1})=g(c).
\] We call $g$ a \emph{positive-definite weight} if $g$ takes nonnegative real values, $g\ne0$, and $\widehat g(\psi)\ge0$ for every $\psi$. The principal character then satisfies $\widehat g(1)>0$. For a subgroup $H\le G$, the weight $g_H:=[G:H]\one_H$ satisfies
\[
 \widehat g_H(\psi)=\frac1{|H|}\sum_{a\in H}\overline{\psi(a)}
 =\begin{cases}1&\psi|_H=1,\\0&\psi|_H\ne1.\end{cases}
\]
In the second case, multiplying the index $a$ by an element of $H$ on which $\psi$ is nontrivial forces the sum to vanish.

For the definitions and estimates below, let $g:G\to[0,\infty)$ be nonzero. We require Fourier positivity only in the analytic criterion. Let $d\equiv7\pmod8$ be a prime with $d\nmid N$. The Kronecker symbol $\chi_{-d}=(-d/\cdot)$ defines a primitive quadratic character of conductor $d$, with $\chi_{-d}(2)=1$. Extend $g$ to the integers by zero on integers not coprime to $N$, and put
\[
 \lambda_{g,d}(n)=g(n)\Lambda(n)(1-\chi_{-d}(n)),
 \qquad \Psi_{g,d}(t)=\sum_{n\le t}\lambda_{g,d}(n).
\]
In particular, $0\le\lambda_{g,d}(n)\le2\|g\|_\infty\Lambda(n)$. Write $\mu_g=\widehat g(1)$ and $E_{g,d}(t)=\Psi_{g,d}(t)-\mu_g t$.

Define the centering constant and the weighted remainder by
\begin{align*}
 c_{g,d}&=\int_1^\infty E_{g,d}(t)\frac{dt}{t^2},\\
 R_{g,d}(y)&=\sum_{n\le y}\lambda_{g,d}(n)\left(\frac1n-\frac1y\right)-\mu_g\log y-c_{g,d}\qquad(y\ge1).
\end{align*}
\begin{lemma}\label{lem:centering}
The integral for $c_{g,d}$ converges absolutely, and $|R_{g,d}(y)|\ll_{\nu,N,g,d}(\log y)^{-\nu}$ as $y\to\infty$ for every $\nu>0$.
\end{lemma}
\begin{proof}
Fourier inversion gives
\[
 \Psi_{g,d}(t)=\sum_{\psi\bmod N}\widehat g(\psi)
 \left(\sum_{n\le t}\Lambda(n)\psi(n)-\sum_{n\le t}\Lambda(n)\psi(n)\chi_{-d}(n)\right).
\]
The Chinese remainder isomorphism $(\Z/Nd)^\times\cong G\times(\Z/d)^\times$ identifies $\psi\chi_{-d}$ with $(a,b)\mapsto\psi(a)\chi_{-d}(b)$. Its restriction to $\{1\}\times(\Z/d)^\times$ is nontrivial. The prime number theorem for arithmetic progressions to the fixed moduli $N$ and $Nd$ \citep{MV} therefore gives
\[
 E_{g,d}(t)\ll_{A,N,g,d}t(\log t)^{-A}\qquad(t\ge2)
\]
for every $A>0$. For $n\le y$ we have $1/n-1/y=\int_n^y t^{-2}\,dt$. Consequently
\begin{align*}
 \sum_{1\le n\le y}\lambda_{g,d}(n)\left(\frac1n-\frac1y\right)
 &=\int_1^y\sum_{1\le n\le t}\lambda_{g,d}(n)\frac{dt}{t^2}\\
 &=\mu_g\log y+\int_1^y\frac{E_{g,d}(t)}{t^2}\,dt.
\end{align*}
Taking $A>\nu+1$ proves absolute convergence of $c_{g,d}$ and gives
\begin{equation}\label{eq:remainder-tail}
 R_{g,d}(y)=-\int_y^\infty E_{g,d}(t)\frac{dt}{t^2}
 \ll_{\nu,N,g,d}(\log y)^{-\nu}.
\end{equation}
\end{proof}

Write $R_{1,d}$ and $c_{1,d}$ for $N=1$ and $g=1$.

\subsection{The Mellin transform and its residues}\label{sec:mellin}

For a Dirichlet character $\xi$ modulo any integer, let $L(s,\xi)$ denote its Dirichlet $L$-function, with the Euler factors appropriate to that modulus. Write $n_\xi(s)$ for the order of a zero of $L(s,\xi)$ at $s$, using $n_\xi(s)=0$ if $L(s,\xi)$ has no zero there. For a principal character and $s=1$, use instead the order of $(s-1)L(s,\xi)$ at $1$. In $\Rea s>0$, a character and its primitive inducer have the same zeros: each omitted Euler factor $1-\xi^*(p)p^{-s}$ has no zeros in that half-plane.

For $\Rea s>1$ define
\[
 F_{g,d}(s)=\int_1^\infty R_{g,d}(y)y^{-s}\,dy.
\]
\begin{lemma}\label{lem:mellin}
The function $F_{g,d}$ extends meromorphically to $\Rea s>0$. It is holomorphic at $1$ and has at most simple poles elsewhere. At $s\ne1$ in this half-plane its residue equals
\begin{equation}\label{eq:residue}
 \frac1{s(1-s)}\sum_{\psi\bmod N}\widehat g(\psi)\bigl(n_\psi(s)-n_{\psi\chi_{-d}}(s)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
For $\Rea s>1$ and $n\ge1$,
\[
 \int_n^\infty\left(\frac1n-\frac1y\right)y^{-s}\,dy
 =\frac{n^{-s}}{s-1}-\frac{n^{-s}}s
 =\frac{n^{-s}}{s(s-1)}.
\]
The bound $\lambda_{g,d}(n)\ll_g\log(2n)$ justifies termwise integration by absolute convergence. The Euler products give
\[
 \sum_{n\ge1}\frac{\lambda_{g,d}(n)}{n^s}
 =\sum_{\psi\bmod N}\widehat g(\psi)\left(-\frac{L'}{L}(s,\psi)+\frac{L'}{L}(s,\psi\chi_{-d})\right).
\]
Integrating the logarithmic and constant terms of $R_{g,d}$ gives
\begin{equation}\label{eq:mellin}
 \begin{aligned}
 F_{g,d}(s)={}&\frac1{s(s-1)}\sum_{\psi\bmod N}\widehat g(\psi)
 \left(-\frac{L'}{L}(s,\psi)+\frac{L'}{L}(s,\psi\chi_{-d})\right)\\
 &-\frac{\mu_g}{(s-1)^2}-\frac{c_{g,d}}{s-1}.
 \end{aligned}
\end{equation}
The logarithmic derivatives give a meromorphic continuation and at most simple poles except at $1$. As $\sigma\downarrow1$ on the real axis, Lemma~\ref{lem:centering} gives
\[
 |F_{g,d}(\sigma)|\le\int_1^\infty |R_{g,d}(y)|\frac{dy}{y}<\infty.
\]
Thus the meromorphic function has no pole at $1$. A logarithmic derivative has residue equal to the multiplicity of the corresponding zero. Applying this fact to \eqref{eq:mellin} gives \eqref{eq:residue}.
\end{proof}

\subsection{A one-sided consequence of Landau's theorem}\label{sec:landau}

For a real number $u$ write $u_+=\max(u,0)$ and $u_-=\max(-u,0)$. Let $R$ be a real, locally integrable function on $[1,\infty)$. Assume that its Mellin transform
\[
 F(s)=\int_1^\infty R(y)y^{-s}\,dy
\]
converges absolutely for all sufficiently large real $s$ and extends meromorphically to $\Rea s>\beta$, with only simple poles and positive residues at all real poles. We need the following consequence of Landau's theorem \citep{landau1905}.

\begin{lemma}\label{lem:landau}
If
\[
 \int_1^\infty R(y)_+y^{-\sigma}\,dy<\infty\qquad(\sigma>\beta),
\]
then $F$ is holomorphic in $\Rea s>\beta$.
\end{lemma}
\begin{proof}
Let $F_+$ and $F_-$ denote the Mellin transforms of $R_+$ and $R_-$, respectively. The integrability assumption makes $F_+$ holomorphic in $\Rea s>\beta$. The identity $F_-=F_+-F$ extends $F_-$ meromorphically to the same half-plane. Every real pole of $F_-$ in that half-plane has negative residue.

Let $\sigma_c$ be the abscissa of convergence of $F_-$. Suppose $\sigma_c>\beta$. Landau's theorem for the Mellin transform of a nonnegative function forces a singularity at $\sigma_c$. For completeness, if $F_-$ were holomorphic at $\sigma_c$, choose a real $s_0>\sigma_c$ sufficiently close to $\sigma_c$ that the Taylor series of $F_-(s_0-z)$ converges in a disc of radius greater than $s_0-\sigma_c$. Its coefficients are
\[
 \frac1{j!}\int_1^\infty R(y)_-y^{-s_0}(\log y)^j\,dy\ge0.
\]
For a real $z>s_0-\sigma_c$ inside the disc, monotone convergence would give
\begin{align*}
 F_-(s_0-z)
 &=\sum_{j\ge0}\frac{z^j}{j!}\int_1^\infty R(y)_-y^{-s_0}(\log y)^j\,dy\\
 &=\int_1^\infty R(y)_-y^{-s_0}e^{z\log y}\,dy
 =\int_1^\infty R(y)_-y^{-(s_0-z)}\,dy<\infty.
\end{align*}
The last integral contradicts the definition of $\sigma_c$.

Hence $F_-$ has a simple pole at $\sigma_c$ with negative residue. Along the real axis, $F_-(\sigma)$ would tend to $-\infty$ as $\sigma\downarrow\sigma_c$, although the defining integral is nonnegative for $\sigma>\sigma_c$. The contradiction gives $\sigma_c\le\beta$. Absolute convergence now makes both $F_+$ and $F_-$ holomorphic in $\Rea s>\beta$, and so is their difference $F$.
\end{proof}

\subsection{Zeros of quadratic twists}\label{sec:density}

Fix $1/2<\beta<1$ and $H>0$. We must find primes $d$ for which none of the twists $L(s,\psi\chi_{-d})$, with $\psi$ modulo $N$, has a zero in the rectangle
\begin{equation}\label{eq:zero-box}
 \beta\le\Rea s\le1,\qquad |\Ima s|\le H.
\end{equation}
The counting estimate follows from averages of Gaussian sums over integer parameters and three-lines interpolation.

For $j\in\{0,1\}$, a sequence $c=(c(n))_{n\ge1}$ with $|c(n)|\le1$, and $u>0$, define
\[
 w_j(t)=t^je^{-\pi t^2},\qquad
 \vartheta_{j,c}(u)=u^{1/2}\sum_{n\ge1}c(n)w_j(nu).
\]
Let $\mu$ denote the M\"obius function, and for $T\ge2$ put
\[
 J_j(c,T)=\int_{1/T}^\infty\bigl(|\vartheta_{j,c}(u)|+|\vartheta_{j,\mu c}(u)|\bigr)\frac{du}{u}.
\]
The inequality $|w_j(t)|\ll e^{-2t}$ for $t\ge0$ gives the uniform bound
\begin{equation}\label{eq:theta-decay}
 |\vartheta_{j,c}(u)|\ll u^{-1/2}e^{-u}.
\end{equation}

For an integer $n\ge1$ write $n_{\mathrm{odd}}$ for its largest odd divisor. Fix a sequence $\alpha=(\alpha_n)$ with $|\alpha_n|\le1$, and for every positive integer $v$ set
\[
 c_v(n)=\alpha_n\left(\frac{-v}{n_{\mathrm{odd}}}\right),
\]
where the symbol denotes the Jacobi symbol, including the value one for denominator one.

\begin{lemma}\label{lem:theta-mean}
For every $\delta>0$, every $T\ge2$, and $u\ge1/T$,
\begin{align}
 \sum_{v\le T^2}|\vartheta_{j,c_v}(u)|^2&\ll_\delta T^2u^{-2\delta},\label{eq:theta-mean}\\
 \sum_{v\le T^2}J_j(c_v,T)^2&\ll_\delta T^{2+2\delta}.\label{eq:J-mean}
\end{align}
\end{lemma}
\begin{proof}
The P\'olya--Vinogradov inequality for a primitive nonprincipal character $\xi$ modulo $q$ gives \citep{MV}
\begin{equation}\label{eq:PV}
 \left|\sum_{n\le V}\xi(n)\right|\ll\sqrt q\log(2q)\qquad(V\ge1).
\end{equation}
Write $e_q(t)=e^{2\pi it/q}$ and $\tau(\xi)=\sum_{a\bmod q}\xi(a)e_q(a)$.

Let $b$ be an odd nonsquare and write $b=ab_1^2$ with $a>1$ odd and squarefree. Since
\[
 \left(\frac{-v}{b}\right)=\left(\frac{-v}{a}\right)\sum_{k\mid(v,b_1)}\mu(k),
\]
we may write
\[
 \sum_{v\le V}\left(\frac{-v}{b}\right)
 =\sum_{k\mid b_1}\mu(k)\left(\frac{-k}{a}\right)
      \sum_{w\le V/k}\left(\frac{w}{a}\right).
\]
The factor $(-k/a)$ vanishes when $(k,a)>1$. Since $a>1$ is squarefree, $w\mapsto(w/a)$ is primitive and nonprincipal modulo $a$. Apply \eqref{eq:PV}:
\begin{equation}\label{eq:jacobi-sum}
 \left|\sum_{v\le V}\left(\frac{-v}{b}\right)\right|
 \ll b_1\sqrt a\log(2a)\ll_\delta b^{1/2+\delta/2}.
\end{equation}

Expand the square in \eqref{eq:theta-mean}:
\begin{align*}
 \sum_{v\le T^2}|\vartheta_{j,c_v}(u)|^2
 &=u\sum_{n,m\ge1}\alpha_n\overline{\alpha_m}w_j(nu)w_j(mu)\\
 &\qquad\cdot\sum_{v\le T^2}\left(\frac{-v}{(nm)_{\mathrm{odd}}}\right).
\end{align*}
If $(nm)_{\mathrm{odd}}$ is a square, the inner sum has absolute value at most $T^2$. The estimate $|w_j(t)|\ll_\delta t^{-1/2-\delta}$ gives a total contribution of at most
\[
 C_\delta T^2u^{-2\delta}
 \sum_{\substack{n,m\ge1\\(nm)_{\mathrm{odd}}\text{ square}}}(nm)^{-1/2-\delta}.
\]
To see convergence, put $s_*=1/2+\delta$. The condition on $(nm)_{\mathrm{odd}}$ gives the unique decompositions $n=2^ra b^2$, $m=2^ta c^2$, with $a$ odd and squarefree and $b,c$ odd positive integers. Thus
\begin{align*}
 \sum_{\substack{n,m\ge1\\(nm)_{\rm odd}\text{ square}}}(nm)^{-s_*}
 &=\left(\sum_{r\ge0}2^{-rs_*}\right)^2
   \sum_{\substack{a\ge1\text{ odd}\\ a\text{ squarefree}}}a^{-2s_*}
   \left(\sum_{\substack{b\ge1\\b\text{ odd}}}b^{-2s_*}\right)^2\\
 &\le (1-2^{-s_*})^{-2}\zeta(2s_*)^3<\infty.
\end{align*}

For the nonsquare terms use \eqref{eq:jacobi-sum} and $|w_j(t)|\ll_\delta t^{-3/2-\delta}$. Their total absolute contribution is at most
\[
 C_\delta u^{-2-2\delta}\sum_{n,m\ge1}(nm)^{-1-\delta/2}
 \ll_\delta T^2u^{-2\delta},
\]
since $u\ge1/T$. This proves \eqref{eq:theta-mean}. The same estimate applies to $\mu c_v$, because $|\mu(n)\alpha_n|\le1$. Minkowski's integral inequality gives
\[
 \left(\sum_{v\le T^2}J_j(c_v,T)^2\right)^{1/2}
 \ll_\delta T\int_{1/T}^\infty u^{-\delta}\frac{du}{u}
 \ll_\delta T^{1+\delta}.
\]
Squaring proves \eqref{eq:J-mean}.
\end{proof}

We next relate the integral $J_j$ to zeros of a primitive Dirichlet $L$-function. Let $\xi$ be primitive and nonprincipal of conductor $q$, and let $j\in\{0,1\}$ satisfy $\xi(-1)=(-1)^j$. Put
\[
 \Gamma_j(s)=\tfrac12\pi^{-(s+j)/2}\Gamma((s+j)/2).
\]
With Fourier transform $\widehat w(t)=\int_{\mathbb R}w(x)e^{-2\pi ixt}\,dx$, the Gaussian satisfies $\widehat w_j=(-i)^jw_j$. The Gauss sum identity and Poisson summation on the residue classes modulo $q$ give
\begin{equation}\label{eq:theta-reflection}
 \vartheta_{j,\xi}(u)=\frac{\tau(\xi)}{i^j\sqrt q}\vartheta_{j,\overline\xi}\!\left(\frac1{qu}\right).
\end{equation}
Indeed, Poisson summation on each residue class gives
\begin{align*}
 \sum_{n\in\Z}\xi(n)w_j(nu)
 &=\sum_{a\bmod q}\xi(a)\sum_{k\in\Z}w_j((a+kq)u)\\
 &=\frac{1}{qu}\sum_{h\in\Z}\widehat w_j\!\left(\frac{h}{qu}\right)
           \sum_{a\bmod q}\xi(a)e_q(ha)\\
 &=\frac{\tau(\xi)}{i^jqu}\sum_{h\in\Z}\overline{\xi(h)}w_j\!\left(\frac{h}{qu}\right).
\end{align*}
On both sides the parity condition pairs the terms at opposite indices; the terms at zero vanish. Multiplication by $u^{1/2}/2$ gives \eqref{eq:theta-reflection}.

For $\Rea s>1$, absolute convergence permits termwise integration. With $v=nu$ and $t=\pi v^2$,
\begin{align*}
 \int_0^\infty w_j(nu)u^s\frac{du}{u}
 &=n^{-s}\int_0^\infty v^{s+j}e^{-\pi v^2}\frac{dv}{v}\\
 &=\frac{n^{-s}}{2\pi^{(s+j)/2}}\int_0^\infty t^{(s+j)/2-1}e^{-t}\,dt
 =n^{-s}\Gamma_j(s).
\end{align*}
Summing with coefficients $\xi(n)$ gives
\begin{equation}\label{eq:theta-mellin}
 \Gamma_j(s)L(s,\xi)=\int_0^\infty\vartheta_{j,\xi}(u)u^{s-1/2}\frac{du}{u}.
\end{equation}
Equations \eqref{eq:theta-decay} and \eqref{eq:theta-reflection} give exponential decay at both ends of the integral for fixed $q$ and imply that the integral defines an entire function. Also $|\vartheta_{j,\overline\xi}(u)|=|\vartheta_{j,\xi}(u)|$. Substitute $v=1/(qu)$ on $0<u<q^{-1/2}$; the absolute value of the multiplier in \eqref{eq:theta-reflection} equals one. Thus
\begin{equation}\label{eq:theta-l1}
 \int_0^\infty |\vartheta_{j,\xi}(u)|\frac{du}{u}
 =2\int_{q^{-1/2}}^\infty |\vartheta_{j,\xi}(u)|\frac{du}{u}.
\end{equation}

Fix a real $B_0>1$ and put
\[
 a_{B_0}=\frac{(B_0-1)(\beta-1/2)}{2(B_0-\beta)}.
\]
\begin{lemma}\label{lem:detect}
If $q\le T^2$ and $L(s,\xi)$ has a zero in \eqref{eq:zero-box}, then
\[
 J_j(\xi,T)\gg_{\beta,H,B_0}T^{a_{B_0}}
\]
for all sufficiently large $T$.
\end{lemma}
\begin{proof}
Write $J=J_j(\xi,T)$ and define
\[
 M_\xi(s)=\int_{1/T}^\infty\vartheta_{j,\mu\xi}(u)u^{s-1/2}\frac{du}{u},
 \qquad Q_\xi(s)=\Gamma_j(s)L(s,\xi)M_\xi(s)-\Gamma_j(s)^2.
\]
For each fixed $\xi,T$, the integrals for $\Gamma_j L$ and $M_\xi$ converge uniformly in absolute value on the strip $1/2\le\Rea s\le B_0$, by the endpoint decay estimates. The Euler integral for $\Gamma_j$ gives a uniform bound on the same strip. Hence $Q_\xi$ is holomorphic in the strip and bounded on its closure.

On the left boundary, $q^{-1/2}\ge1/T$ and \eqref{eq:theta-l1} give
\[
 |\Gamma_j(s)L(s,\xi)|\le2J,\qquad |M_\xi(s)|\le J,
 \qquad |Q_\xi(s)|\ll(1+J)^2.
\]
On the right boundary, the absolutely convergent series $1/L(s,\xi)=\sum_{n\ge1}\mu(n)\xi(n)n^{-s}$ gives
\[
 \frac{\Gamma_j(s)}{L(s,\xi)}-M_\xi(s)
 =\int_0^{1/T}\vartheta_{j,\mu\xi}(u)u^{s-1/2}\frac{du}{u}
 \ll_{B_0}T^{1-B_0},
\]
Indeed, the integrand in absolute value is $O(u^{B_0-2})\,du$, so its integral is $O_{B_0}(T^{1-B_0})$. On this boundary $|L(s,\xi)|\le\zeta(B_0)$, and
\[
 Q_\xi(s)=-\Gamma_j(s)L(s,\xi)\int_0^{1/T}\vartheta_{j,\mu\xi}(u)u^{s-1/2}\frac{du}{u}.
\]
It follows that $|Q_\xi(s)|\ll_{B_0}T^{1-B_0}$.

Let $\rho$ be a zero in \eqref{eq:zero-box} and write $t=(\Rea\rho-1/2)/(B_0-1/2)$. The three-lines theorem gives
\[
 |\Gamma_j(\rho)|^2=|Q_\xi(\rho)|\ll_{B_0}(1+J)^{2(1-t)}T^{-(B_0-1)t}.
\]
The gamma factor has a positive minimum in absolute value on the compact rectangle \eqref{eq:zero-box}. Since $t<1$ and
\[
 \frac{(B_0-1)t}{2(1-t)}\ge a_{B_0}>0,
\]
we obtain $1+J\gg_{\beta,H,B_0}T^{a_{B_0}}$. Increasing the lower threshold on $T$ gives the assertion for $J$.
\end{proof}

For $X\ge2$, let $\mathcal E_N(X;\beta,H)$ count primes $d\le X$ with $d\equiv7\pmod8$, $d\nmid N$, for which some character $\psi$ modulo $N$ has a twist $L(s,\psi\chi_{-d})$ with a zero in \eqref{eq:zero-box}.

\begin{proposition}\label{prop:exceptional}
For every $\eta>0$,
\[
 \mathcal E_N(X;\beta,H)\ll_{N,\beta,H,\eta}X^{1-(\beta-1/2)/2+\eta}.
\]
\end{proposition}
\begin{proof}
Fix a primitive character $\psi^*$ of conductor $M\mid N$ that induces a character $\psi$ modulo $N$. Since $d\nmid N$, the character $\xi=\psi^*\chi_{-d}$ is primitive of conductor $Md$ and is nonprincipal. Its parity does not vary with $d$, because every $d$ in the family satisfies $\chi_{-d}(-1)=-1$. In addition, $\chi_{-d}(2)=1$ gives
\[
 \xi(n)=\psi^*(n)\left(\frac{-d}{n_{\mathrm{odd}}}\right).
\]
Thus the coefficients of $\xi$ occur among the sequences $c_v$ of Lemma~\ref{lem:theta-mean}, with $\alpha_n=\psi^*(n)$ and $v=d$.

Take $T=(NX)^{1/2}$. Lemmas~\ref{lem:theta-mean} and \ref{lem:detect} bound the number of exceptional $d\le X$ for this $\psi^*$ by
\[
 \ll_{N,\beta,H,B_0,\delta} T^{2+2\delta-2a_{B_0}}
 \ll_{N,\beta,H,B_0,\delta}X^{1+\delta-a_{B_0}}.
\]
As $B_0\to\infty$, the exponent $a_{B_0}$ tends to $(\beta-1/2)/2$. Choose $B_0$ large and then $\delta>0$ small so that $1+\delta-a_{B_0}<1-(\beta-1/2)/2+\eta$. Both choices precede the limit $X\to\infty$. The primitive and imprimitive twists have the same zeros in \eqref{eq:zero-box}. Summing over the finitely many characters modulo $N$ proves the estimate.
\end{proof}

\subsection{The analytic criterion}\label{sec:positive-analytic-criterion}

Let $\Dset$ be a set of primes $d\equiv7\pmod8$ with $d\nmid N$. Assume that its counting function has logarithmic exponent
\begin{equation}\label{eq:family-density}
 \limsup_{X\to\infty}\frac{\log(1+\#\{d\in\Dset:d\le X\})}{\log X}
 >1-\frac{\beta-1/2}{2}.
\end{equation}
Proposition~\ref{prop:exceptional} shows that, for every $H>0$, some $d\in\Dset$ has no exceptional twist in the rectangle \eqref{eq:zero-box}. Indeed, choose $\eta>0$ such that the exponent in \eqref{eq:family-density} exceeds $1-(\beta-1/2)/2+\eta$. Along a sequence of $X$ tending to infinity, the family then contains more primes than the exceptional set of Proposition~\ref{prop:exceptional}.

\begin{theorem}[Positive-definite criterion]\label{thm:positive-criterion}
Suppose $g$ is a positive-definite weight and, for every $d\in\Dset$,
\begin{equation}\label{eq:integrated-bound}
 \int_1^\infty R_{g,d}(y)_+y^{-\sigma}\,dy<\infty\qquad(\sigma>\beta).
\end{equation}
Then $L(s,\psi)\ne0$ for $\Rea s>\beta$, $s\ne1$, and every $\psi$ with $\widehat g(\psi)>0$.
\end{theorem}
\begin{proof}
Fix $\rho$ with $\beta<\Rea\rho<1$ and choose $d\in\Dset$ so that none of the twists has a zero in \eqref{eq:zero-box} with $H=1+|\Ima\rho|$. The classical nonvanishing theorem for Dirichlet $L$-functions on $\Rea s\ge1$ handles all other points except the principal pole \citep{MV}.

At each real point $\sigma\in(\beta,1)$, Lemma~\ref{lem:mellin} gives the residue
\[
 \frac1{\sigma(1-\sigma)}\sum_{\psi\bmod N}\widehat g(\psi)n_\psi(\sigma)\ge0,
\]
because the twists have no zeros at $\sigma$. Every real pole therefore has strictly positive residue. The Mellin transform has no pole on the real axis at or to the right of $1$. By \eqref{eq:integrated-bound}, Lemma~\ref{lem:landau} makes $F_{g,d}$ holomorphic in $\Rea s>\beta$. In particular its residue at $\rho$ vanishes. The twists have no zeros at $\rho$, so \eqref{eq:residue} yields
\[
 \sum_{\psi\bmod N}\widehat g(\psi)n_\psi(\rho)=0.
\]
Each summand is nonnegative. Thus $n_\psi(\rho)=0$ whenever $\widehat g(\psi)>0$.
\end{proof}

Theorem~\ref{thm:positive-criterion} applies to the principal character because $\widehat g(1)>0$. Its $L$-function satisfies $L(s,1_N)=\zeta(s)\prod_{p\mid N}(1-p^{-s})$, and the extra factors have no zeros in $\Rea s>0$. Fourier positivity therefore excludes both a negative residue from an untwisted real zero and cancellation between different untwisted characters at a complex zero.

For $2\le y'\le y$, subtraction of the definitions gives
\begin{align*}
 R_{g,d}(y)-R_{g,d}(y')
 &=\left(\frac1{y'}-\frac1y\right)\sum_{n\le y'}\lambda_{g,d}(n)\\
 &\quad+\sum_{y'<n\le y}\lambda_{g,d}(n)\left(\frac1n-\frac1y\right)-\mu_g\log(y/y').
\end{align*}
As $0\le\lambda_{g,d}\le2\|g\|_\infty\Lambda$ and $\sum_{n\le t}\Lambda(n)\ll t$, we obtain
\begin{equation}\label{eq:mesh}
 R_{g,d}(y)-R_{g,d}(y')\le\left(\frac1{y'}-\frac1y\right)\sum_{n\le y}\lambda_{g,d}(n)
 \ll\|g\|_\infty\frac{y-y'}{y'}.
\end{equation}

\begin{corollary}\label{cor:mesh}
Let $y_i\to\infty$ be an increasing sequence with $y_{i+1}-y_i\ll y_i^\beta$. If $R_{g,d}(y_i)\le Cy_i^{\beta-1}$ for all large $i$, then \eqref{eq:integrated-bound} holds for this $d$.
\end{corollary}
\begin{proof}
For $y_i\le y\le y_{i+1}$, inequality \eqref{eq:mesh} bounds $R_{g,d}(y)$ above by a constant times $y_i^{\beta-1}$. Since $\beta<1$, we have $y/y_i\le2$ for all sufficiently large $i$. Thus $R_{g,d}(y)_+\ll y^{\beta-1}$, and integration gives \eqref{eq:integrated-bound} for every $\sigma>\beta$.
\end{proof}

Return to $q_0$, $g_0$ and $\Dset_0$ from Section~\ref{sec:intro}. Since $\gcd(9239,18480)=1$, the prime number theorem for arithmetic progressions gives
\[
 \#\{d\in\Dset_0:d\le X\}\sim\frac{X}{\varphi(q_0)\log X}.
\]
Every $d\in\Dset_0$ satisfies $d\equiv7\pmod8$ and $d\nmid q_0$. The logarithmic counting exponent in \eqref{eq:family-density} equals one, and $\widehat g_0(\psi)=1$ for every character modulo $q_0$.

\begin{corollary}\label{cor:RH}
If for every $d\in\Dset_0$ and every $\eta>0$ there is a constant $C_{d,\eta}$ such that
\[
 R_{g_0,d}(x)\le C_{d,\eta}x^{-1/2+\eta}
\]
for all sufficiently large integers $x$, then the Riemann hypothesis holds.
\end{corollary}
\begin{proof}
Fix $1/2<\beta<1$ and use the hypothesis with $\eta=\beta-1/2$. The integers satisfy the gap condition in Corollary~\ref{cor:mesh}. Theorem~\ref{thm:positive-criterion} now excludes zeros of $\zeta$ in $\Rea s>\beta$. Letting $\beta\downarrow1/2$ excludes every zero to the right of the critical line. The functional equation then places every nontrivial zero on $\Rea s=1/2$.
\end{proof}

\subsection{The arithmetic prime-power sums}\label{sec:arithmetic-sums}

We now express the total remainder $\R$ of the arithmetic construction in terms of the remainders of Lemma~\ref{lem:centering}. Throughout this subsection fix $d\in\Dset_0$, put $K=\Q(\sqrt{-d})$, and let $q_1=q_0\,2^s3^j$ with nonnegative integers $s,j$. Set
\[
 \Phi=(\Z/q_1)^\times,\qquad f=|\Phi|,\qquad \lambda_{1,d}(n)=\Lambda(n)(1-\chi_{-d}(n)).
\]
Every prime dividing $q_1$ splits in $K$. Indeed, $-d\equiv1\pmod8$ and $-d\equiv1\pmod p$ for $p=3,5,7,11$. Consequently $\lambda_{1,d}(n)=0$ whenever $(n,q_1)>1$: if $\Lambda(n)\ne0$, then $n$ is a power of a split prime. Moreover $K$ and $\Q(\zeta_{q_1})$ have intersection $\Q$, since $K$ ramifies at $d$ and the cyclotomic field does not. Fixing one embedding of $K$ into $\C$ identifies $\Phi$ with the embeddings of $K(\zeta_{q_1})$ that extend it. These embeddings form a CM type of size $f$.

Let $A,B\subseteq\Phi$ be nonempty sets of embeddings. Choose positive integers $x,x_1,b$ with $1\le x<x_1\le a=xb$, and put
\[
 \kappa_\sigma=\begin{cases}b,&\sigma\in B,\\ a/x_1,&\sigma\notin B.\end{cases}
\]
For an integer $n$ coprime to $q_1$, let $[-n]$ denote the class of $-n$ in $\Phi$. Define the prime sum at $\tau\in A$ and its main term by
\begin{align}
 s(\tau)&=\sum_{\substack{n\ge1\\(n,q_1)=1}}\lambda_{1,d}(n)\left(\frac an-\kappa_{[-n]\tau}\right)_+,\label{eq:prime-at-place}\\
 s_{\mathrm{main}}&=a\left(\log a-\frac1f\sum_{\sigma\in\Phi}\log\kappa_\sigma+c_{1,d}\right).\label{eq:s-main}
\end{align}
The total remainder equals
\begin{equation}\label{eq:total-remainder}
 \R=\sum_{\tau\in A}(s(\tau)-s_{\mathrm{main}}).
\end{equation}

For $n$ coprime to $q_1$ let $\gamma(n)=\#\{\tau\in A:[-n]\tau\in B\}$. Suppose $N\mid q_1$ and $g$ is a weight on $(\Z/N)^\times$ with $\widehat g(1)=1$ such that
\begin{equation}\label{eq:correlation}
 \gamma(n)=\frac{|A||B|}{f}g(n\bmod N)\qquad((n,q_1)=1).
\end{equation}

\begin{proposition}\label{prop:total-remainder}
Under \eqref{eq:correlation},
\begin{equation}\label{eq:remainder-identity}
 \R=a\frac{|A||B|}{f}\bigl(R_{g,d}(x)-R_{g,d}(x_1)\bigr)+a|A|R_{1,d}(x_1).
\end{equation}
\end{proposition}
\begin{proof}
For $n$ coprime to $q_1$, the definition of $\kappa_\sigma$ gives
\[
 \left(\frac an-\kappa_\sigma\right)_+=\left(\frac an-\frac a{x_1}\right)_+
 +\one_B(\sigma)\left[\left(\frac an-\frac ax\right)_+-\left(\frac an-\frac a{x_1}\right)_+\right].
\]
First sum over $\tau\in A$, using \eqref{eq:correlation}. Multiplication by $\lambda_{1,d}(n)$ and summation give
\begin{align*}
 \sum_{\tau\in A}s(\tau)
 &=a|A|\sum_{1\le n\le x_1}\lambda_{1,d}(n)(n^{-1}-x_1^{-1})\\
 &\quad+a\frac{|A||B|}{f}
 \left(\sum_{1\le n\le x}\lambda_{g,d}(n)(n^{-1}-x^{-1})
       -\sum_{1\le n\le x_1}\lambda_{g,d}(n)(n^{-1}-x_1^{-1})\right).
\end{align*}
We extend the sums to all integers in the respective cutoff intervals because $\lambda_{1,d}(n)=0$ whenever $(n,q_1)>1$. Substitution of the weighted remainders gives
\begin{align*}
 \sum_{\tau\in A}s(\tau)
 ={}&a|A|\bigl(\log x_1+c_{1,d}+R_{1,d}(x_1)\bigr)\\
 &+a\frac{|A||B|}{f}\bigl(\log x-\log x_1+R_{g,d}(x)-R_{g,d}(x_1)\bigr).
\end{align*}
The constant $c_{g,d}$ cancels between the two sums with cutoffs $x$ and $x_1$. On the other hand,
\[
 \sum_{\sigma\in\Phi}\log\kappa_\sigma=f(\log a-\log x_1)-|B|(\log x-\log x_1).
\]
Substituting in \eqref{eq:s-main} and subtracting $|A|s_{\mathrm{main}}$ gives \eqref{eq:remainder-identity}.
\end{proof}

The correlation \eqref{eq:correlation} has a simple form when $A$ is a subgroup. Let $\overline A$ be a subgroup of $(\Z/N)^\times$ of index $h_A$, let $A$ be its full preimage in $\Phi$, and suppose $B$ lies in the preimage of $c_0\overline A$ for a residue $c_0\in(\Z/N)^\times$.

\begin{proposition}\label{prop:subgroup}
Equation \eqref{eq:correlation} holds for $g=h_A\one_{-c_0\overline A}$. This weight is positive definite if and only if $-c_0\in\overline A$.
\end{proposition}
\begin{proof}
Multiplication by $[-n]$ takes $A$ bijectively onto the full preimage of $-n\overline A$. Hence
\[
 \sum_{\tau\in A}\one_B([-n]\tau)=|B|\one_{-c_0\overline A}(n)
 =\frac{|A||B|}{f}g(n),
\]
where $|A|=f/h_A$. This proves \eqref{eq:correlation}. For the Fourier coefficients,
\begin{align*}
 \widehat g(\psi)
 &=\frac{h_A}{\varphi(N)}\sum_{t\in\overline A}\overline{\psi(-c_0t)}\\
 &=\overline{\psi(-c_0)}\frac1{|\overline A|}\sum_{t\in\overline A}\overline{\psi(t)}
 =\begin{cases}\overline{\psi(-c_0)},&\psi|_{\overline A}=1,\\0,&\text{otherwise}.\end{cases}
\end{align*}
Every nonzero coefficient is a root of unity. Such a coefficient is nonnegative precisely when it equals one. The characters of the quotient $(\Z/N)^\times/\overline A$ separate its elements, so all coefficients are nonnegative exactly when $-c_0\in\overline A$.
\end{proof}

For the fixed-modulus construction we use $N=q_0$, $\overline A=\{1\}$ and $c_0=-1$. Thus $A$ consists of the embeddings $\tau\equiv1\pmod{q_0}$ and $B$ consists of a nonempty subset of the embeddings $\sigma\equiv-1\pmod{q_0}$. We have $|A|=f/h$ and $g=g_0$. In Section~\ref{sec:parameters}, $N$ denotes a level prime rather than the residue modulus.

\subsection{The sufficient arithmetic inequality}\label{sec:final-criterion}

Fix $d\in\Dset_0$ and $0<\varepsilon<1/100$. For each sufficiently large integer $x$, suppose the arithmetic construction chooses $q_1,A,B,x_1,b,a$ as in Section~\ref{sec:arithmetic-sums}, and a positive integer $m$, with
\begin{equation}\label{eq:parameter-bounds}
 m\ge\sqrt x,\qquad L=\log b\le2x^\varepsilon,\qquad
 \log x_1\ge x^{\varepsilon/12},\qquad f\le h|B|L.
\end{equation}
The choices may depend on $d,\varepsilon,x$. No estimate in this subsection requires uniformity in $d$ or $\varepsilon$.

\begin{theorem}[Fixed-modulus arithmetic criterion]\label{thm:arithmetic-criterion}
If, for every $d\in\Dset_0$ and every $0<\varepsilon<1/100$, the choices above satisfy
\[
 m\R\le128faL^4
\]
for all sufficiently large integers $x$, then the Riemann hypothesis holds.
\end{theorem}
\begin{proof}
Equation \eqref{eq:remainder-identity} and $|A|=f/h$ give
\[
 R_{g_0,d}(x)=\frac{h\R}{a|B|}+R_{g_0,d}(x_1)-\frac f{|B|}R_{1,d}(x_1).
\]
The hypothesized arithmetic inequality therefore gives
\begin{equation}\label{eq:arith-analytic}
 R_{g_0,d}(x)\le\frac{128hfL^4}{m|B|}+|R_{g_0,d}(x_1)|+\frac f{|B|}|R_{1,d}(x_1)|.
\end{equation}
Choose $\nu>24/\varepsilon$ in Lemma~\ref{lem:centering}. Since $\log x_1\ge x^{\varepsilon/12}$, both remainders at $x_1$ have absolute value at most $x^{-2}$ for all sufficiently large $x$ with $d,\varepsilon$ fixed. Now \eqref{eq:parameter-bounds} and \eqref{eq:arith-analytic} give
\begin{align*}
 R_{g_0,d}(x)&\le128h^2L^5x^{-1/2}+(1+hL)x^{-2}\\
 &\le C_{d,\varepsilon} x^{-1/2+5\varepsilon}.
\end{align*}
For a given $\eta>0$, choose $0<\varepsilon<\min(1/100,\eta/5)$. Corollary~\ref{cor:RH} gives the Riemann hypothesis.
\end{proof}

Section~\ref{sec:parameters} constructs parameters satisfying \eqref{eq:parameter-bounds}.

\section{Arithmetic parameters and prime-power sums}\label{sec:parameters}

We construct the parameters of Theorem~\ref{thm:arithmetic-criterion} and the weights and level primes for the theta lifts. The sparsity condition on $B$ permits the selection of disjoint pairs of coefficient indices.

\subsection{Scales and the CM field}\label{sec:scales}

Fix $d\in\Dset_0$ and $0<\varepsilon<1/100$. In every asymptotic estimate in $x$, we hold $d$ and $\varepsilon$ fixed. Put
\begin{equation}\label{eq:scale-choices}
 \begin{gathered}
 W=x^{\varepsilon/6},\qquad x_1=\lfloor e^W\rfloor,\qquad
 m=2^{\lceil\log_2\sqrt{x}\rceil},\qquad r=3^{\lceil\log_3(x^5)\rceil},\\
 k=r+1-m,\qquad t_0=5r,\qquad 2^s=m^{22},\qquad
 l_0=3^{\lfloor\log_3s\rfloor+4}.
 \end{gathered}
\end{equation}
Thus $m$ is a power of two, $r$ is a power of three, and $l_0$ is the least power of three strictly greater than $27s$. The ranks and weight increment of the theta lifts are
\begin{equation}\label{eq:rank-parameters}
 n_j=k+j(t_0+1)\quad(0\le j\le m),\qquad \Delta=2r^8.
\end{equation}
Define the moduli and the positive integer $b$ by
\begin{equation}\label{eq:moduli-choices}
 \begin{gathered}
 q_1=q_0\,3l_0\,2^s,\qquad q_2=(q_0d)^{s+6},\qquad Q=q_2^2,\\
 b=q_1x_1\left(1+\left\lfloor\frac{e^{W^6}}{q_1x_1}\right\rfloor\right),\qquad
 a=xb,\qquad L=\log b.
 \end{gathered}
\end{equation}
In particular, $q_1x_1$ divides $b$. Put $K=\Q(\sqrt{-d})$ and $E=K(\zeta_{q_1})$, and fix the embedding of $K$ in $\C$ that sends $\sqrt{-d}$ to $i\sqrt d$. Let $\Phi$ denote the embeddings of $E$ in $\C$ that extend this embedding of $K$. As in Section~\ref{sec:arithmetic-sums}, identify $\Phi$ with $(\Z/q_1)^\times$ by the action on $\zeta_{q_1}$. Write $f=|\Phi|$ and
\[
 A=\{\tau\in\Phi:\tau\equiv1\pmod{q_0}\},\qquad
 a_\tau=a\one_A(\tau).
\]
For a number field $F$, write $\mathcal O_F$ for its ring of integers and $\operatorname{rd}(F)=|\operatorname{disc}(F)|^{1/[F:\Q]}$ for its root discriminant. For a prime $p$ and a nonzero integer $n$, let $v_p(n)$ denote the exponent of $p$ in $n$.

\begin{lemma}\label{lem:field-parameters}
The field $E$ satisfies
\[
 [E:\Q]=2f,\qquad f=3l_0\,2^s h,\qquad |A|=f/h,
 \qquad q_1d\mid q_2,\qquad 1\le\operatorname{rd}(E)\le q_1d.
\]
Every prime dividing $q_1$ splits in $K$.
\end{lemma}
\begin{proof}
The discriminant of $K$ equals $-d$, and $d$ does not divide $q_1$. Thus $K$ ramifies at $d$ while $\Q(\zeta_{q_1})$ does not. Since $[K:\Q]=2$, the two fields have intersection $\Q$. Every prime factor of $3l_0\,2^s$ divides $q_0$, so $\varphi(q_1)=3l_0\,2^s\varphi(q_0)=3l_0\,2^s h$. Reduction modulo $q_0$ maps $(\Z/q_1)^\times$ onto $(\Z/q_0)^\times$ with kernel $A$. These facts give the degree and cardinalities.

For the divisibility, compare the valuations in \eqref{eq:moduli-choices}:
\begin{align*}
 v_2(q_1d)&=4+s\le4(s+6)=v_2(q_2),\\
 v_3(q_1d)&=\lfloor\log_3s\rfloor+6\le s+6=v_3(q_2).
\end{align*}
At $5,7,11,d$ the divisibility follows directly from the same definitions. The quadratic Gauss sum $G(\chi_{-d})$ satisfies $G(\chi_{-d})^2=-d$. Hence
\[
 K\subset\Q(\zeta_d),\qquad E\subset\Q(\zeta_{q_1d}),\qquad
 \operatorname{rd}(E)\le\operatorname{rd}(\Q(\zeta_{q_1d}))\le q_1d.
\]
The last two inequalities follow from the relative and cyclotomic discriminant formulas, respectively.

Finally, $d\equiv9239\pmod{18480}$ gives $-d\equiv1\pmod8$ and $-d\equiv1$ modulo each of $3,5,7,11$. These congruences show that every prime dividing $q_1$ splits in $K$. In particular, every prime $p$ with $\chi_{-d}(p)\ne1$ satisfies $p\ge13$.
\end{proof}

\begin{lemma}\label{lem:scale-bounds}
For sufficiently large $x$ the choices in \eqref{eq:scale-choices}--\eqref{eq:moduli-choices} satisfy
\begin{align*}
 &\sqrt{x}\le m<2\sqrt{x},\qquad x^5\le r<3x^5,\qquad
 27s<l_0\le81s,\qquad s\le32\log x,\\
 &W-1\le\log x_1\le W,\qquad W^6\le L\le W^6+1,\\
 &x^{10^6}\le x_1,\qquad x_1^{10^6}\le b,\qquad
 (\log x_1)^6\le L,\qquad L^{100}\le x,\\
 &x^{11}\le 2^s\le f\le q_1\le x^{12},\qquad q_1d\le b,\\
 &100m\le k,\qquad x^5/2\le k\le3x^5,\qquad n_m\le12rm.
\end{align*}
Moreover $\log L$ exceeds every fixed constant as $x\to\infty$, and $Q\le W^{C}$ for some constant $C$ depending only on $d$ and $\varepsilon$.
\end{lemma}
\begin{proof}
For every real $v>1$ and integer $a_0\ge2$, $v\le a_0^{\lceil\log_{a_0}v\rceil}<a_0v$. Apply this inequality to $\sqrt{x}$ and $x^5$. Since $3^{\lfloor\log_3s\rfloor}\le s<3^{1+\lfloor\log_3s\rfloor}$, we also have $27s<l_0\le81s$. Finally,
\begin{align*}
 s=22\log_2 m&<22+11\log_2x\le32\log x,\\
 x^{11}\le 2^s=m^{22}&<2^{22}x^{11},\\
 q_1=3q_0l_0\,2^s&=O(x^{11}\log x).
\end{align*} In particular $q_1\le x^{12}$ eventually. Lemma~\ref{lem:field-parameters} gives $2^s\le f\le q_1$.

The inequalities $e^W/2\le x_1\le e^W$ give the bounds for $\log x_1$. Since $q_1x_1e^{-W^6}\to0$, the definition of $b$ gives $e^{W^6}<b\le2e^{W^6}$ for large $x$. This proves the bounds for $L$. Since $W/\log x\to\infty$, $W^6/W\to\infty$, and $100\varepsilon<1$, we obtain
\[
 10^6\log x\le\log x_1,\quad 10^6\log x_1\le L,
 \quad (\log x_1)^6\le L,\quad L^{100}\le x.
\]
The estimate for $q_1$ and the lower bound for $L$ give $q_1d\le b$. The bounds for $m,r$ imply $k=r+1-m\ge x^5/2\ge100m$ for large $x$, and $n_m=k+m(5r+1)\le12rm$. Finally,
\[
 \log Q=2(s+6)\log(q_0d)=O_d(\log x)=O_{d,\varepsilon}(\log W),
\]
which gives the required exponent $C$.
\end{proof}

In particular, $\log x_1\ge x^{\varepsilon/12}$ and $L\le2x^\varepsilon$ eventually. The construction of $B$ below will establish the remaining cardinality condition in \eqref{eq:parameter-bounds}.

\subsection{A large subset of embeddings without short prime progressions}\label{sec:sparse-embeddings}

For a rational prime $\ell$, let $q_1^{(\ell)}$ denote the largest divisor of $q_1$ coprime to $\ell$. We require a subset $B\subseteq\Phi$ with the following property: for every prime $\ell\le kt_0$, no $\sigma,\tau,\upsilon\in B$, signs $\eta,\eta'\in\{-1,1\}$ and integers $0<i<j<l_0$ satisfy
\begin{equation}\label{eq:sparsity}
 \tau\sigma^{-1}\equiv\eta\ell^i,\qquad
 \upsilon\sigma^{-1}\equiv\eta'\ell^j\pmod{q_1^{(\ell)}}.
\end{equation}
The prohibition includes triples with repeated embeddings. We call a set with this property \emph{sparse up to $kt_0$}. For the proof we use the same definition with an arbitrary positive integer bound $P$ in place of $kt_0$.

\begin{lemma}[Weighted Behrend construction]\label{lem:behrend}
Let $u,H,J_0,o$ be positive integers with $(J_0H)^u\le o$. There is a set $S\subset\{0,\ldots,o-1\}$ with $|S|\ge H^u/(uH^2)$ such that
\[
 (\alpha+\beta)e_2\equiv\alpha e_1+\beta e_3\pmod o
 \quad\Longrightarrow\quad e_1=e_2=e_3
\]
for $e_1,e_2,e_3\in S$ and positive integers $\alpha,\beta$ with $\alpha+\beta\le J_0$.
\end{lemma}
\begin{proof}
The vectors in $\{0,\ldots,H-1\}^u$ have at most $u(H-1)^2+1\le uH^2$ distinct squared Euclidean norms. Choose one squared norm with at least $H^u/(uH^2)$ vectors. Map each such vector $z$ to $\sum_{v=0}^{u-1}z_v(J_0H)^v$ and let $S$ denote the image. The digit expansion gives an injection (if $J_0H=1$, the domain has one vector).

In the stated congruence every digit sum is at most $(\alpha+\beta)(H-1)<J_0H$. Both integers lie between $0$ and $(J_0H)^u-1$, so the congruence gives equality of every digit. The vectors $z_1,z_2,z_3$ then satisfy $(\alpha+\beta)z_2=\alpha z_1+\beta z_3$. Since their squared norms agree,
\[
 \alpha\beta\|z_1-z_3\|^2
 =(\alpha+\beta)(\alpha\|z_1\|^2+\beta\|z_3\|^2)
       -\|(\alpha+\beta)z_2\|^2=0.
\]
Positivity of $\alpha\beta$ gives $z_1=z_3=z_2$, hence $e_1=e_2=e_3$.
\end{proof}

\begin{lemma}\label{lem:sparse-general}
Suppose $(2l_0H)^u\le2^s$ and $2l_0(P+1)<2^s$. Then some $B\subset\Phi$ is sparse up to $P$, lies in the class $-1$ modulo $q_0$, and satisfies $|B|\ge H^u/(uH^2)$.
\end{lemma}
\begin{proof}
Put $g=1+3l_0q_0$. For every positive integer $e$, successive squaring and factorization of the odd power give
\[
 v_2(g^e-1)=4+v_2(e).
\]
Write $e=2^at$ with $t$ odd. Because $g\equiv1\pmod{16}$, each $g^{2^j}+1$ has valuation one. The factorization
\[
 g^e-1=(g-1)\prod_{j=0}^{a-1}(g^{2^j}+1)
               \sum_{j=0}^{t-1}(g^{2^a})^j
\]
has an odd final factor and $v_2(g-1)=4$. Thus $g$ has order $2^s$ modulo $2^{s+4}$.

Apply Lemma~\ref{lem:behrend} with $J_0=2l_0$ and $o=2^s$. Set $B=\{-g^e\bmod q_1:e\in S\}$. Since $g\equiv1\pmod{q_0}$, the elements of $B$ lie in the required class. The order of $g$ modulo $2^{s+4}$ gives $|B|=|S|$.

Suppose \eqref{eq:sparsity} holds for a prime $\ell\le P$. If $\ell=2$, reduce the first congruence modulo $3l_0$ and square it. Every ratio of elements of $B$ equals $1$ modulo $3l_0$, so $4^i\equiv1\pmod{3l_0}$. Write $i=3^at$ with $3\nmid t$. For $u\equiv1\pmod3$ we have $u^2+u+1\equiv3\pmod9$; hence
\[
 4^i-1=(4-1)\prod_{j=0}^{a-1}(4^{2\cdot3^j}+4^{3^j}+1)
                 \sum_{j=0}^{t-1}4^{3^aj}
\]
has valuation $1+a$. Hence $l_0\mid i$, contrary to $0<i<l_0$.

If $\ell$ is odd, write $(\sigma,\tau,\upsilon)=(-g^{e_1},-g^{e_2},-g^{e_3})$. Reduce the two congruences modulo $2^{s+4}$ and square both sides to remove the signs. Raising the first to power $j$ and the second to power $i$ gives
\[
 g^{2j(e_2-e_1)}\equiv g^{2i(e_3-e_1)}\pmod{2^{s+4}},
\]
so
\[
 2je_2\equiv 2(j-i)e_1+2ie_3\pmod{2^s}.
\]
The positive weights $2(j-i)$ and $2i$ sum to $2j<2l_0$. Lemma~\ref{lem:behrend} gives $e_1=e_2=e_3$. The first squared congruence now gives $\ell^{2i}\equiv1\pmod{2^{s+4}}$. Write $i=2^at$ with $t$ odd. Factoring the odd power and then the successive squares gives
\begin{align*}
 \ell^{2i}-1&=(\ell-1)(\ell+1)\prod_{j=1}^{a}(\ell^{2^j}+1)
                  \sum_{j=0}^{t-1}\ell^{2^{a+1}j},\\
 v_2(\ell^{2i}-1)&=v_2(\ell-1)+v_2(\ell+1)+a.
\end{align*}
Here $\ell^{2^j}\equiv1\pmod8$ for $j\ge1$, and the last sum is odd.
One of the first two valuations equals one and the other contributes a power of two at most $\ell+1$. Consequently $2^{s+4}\le2(\ell+1)i$, which contradicts $2l_0(P+1)<2^s$. Neither case admits a triple.
\end{proof}

\begin{proposition}\label{prop:sparse-existence}
For sufficiently large $x$ there exists a nonempty $B\subset\Phi$, sparse up to $kt_0$ and contained in the class $-1$ modulo $q_0$, with
\[
 \frac f h\le |B|L.
\]
\end{proposition}
\begin{proof}
Choose a fixed integer $u>66/\varepsilon+1$. Lemma~\ref{lem:scale-bounds} implies, eventually,
\begin{equation*}
 W\le2^s\le W^u,\qquad (2l_0)^u\le W,\qquad
 3l_0u2^u\le W^3,\qquad 2l_0(kt_0+1)<2^s.
\end{equation*}
For the last inequality, $kt_0\le45x^{10}$, $l_0=O(\log x)$ and $2^s\ge x^{11}$. Choose a power $H$ of two with $H^u\le2^s/W<(2H)^u$. Then $1\le H\le W$ and $(2l_0H)^u\le WH^u\le2^s$. Apply Lemma~\ref{lem:sparse-general} with $P=kt_0$. Its cardinality estimate gives
\[
 \frac f h=3l_0\,2^s
 < 3l_0\,2^uWH^u
 \le 3l_0u2^uWH^2|B|
 \le W^6|B|\le L|B|.
\]
\end{proof}

Fix one such $B$ and define, as in Section~\ref{sec:arithmetic-sums},
\begin{equation}\label{eq:integer-weights}
 \kappa_\tau=\begin{cases} b,&\tau\in B,\\ a/x_1,&\tau\notin B.\end{cases}
\end{equation}
Since $x_1\mid b$ and $x<x_1<b$ for large $x$, these weights are positive integers between $a/x_1$ and $b$. Proposition~\ref{prop:sparse-existence} and Lemma~\ref{lem:scale-bounds} give every inequality in \eqref{eq:parameter-bounds}.

\subsection{The level primes and their norm elements}\label{sec:level-primes}

We need two distinct primes $p_0,p_1$ in $[b^{10},b^{11}]$ with $p_i\equiv1\pmod Q$, and an algebraic integer $\pi_M\in\mathcal O_K$ with $\pi_M\overline{\pi_M}=p_0p_1$. The third prime $N$ must lie in a logarithmic interval that depends on the weights and the product of the first two primes. We use the notation $M=p_0p_1$ for this product; $\Main$ will denote the difference of the archimedean and finite-prime sums in Section~\ref{sec:main-amount}.

\begin{lemma}\label{lem:prime-windows}
For all sufficiently large $x$, every real $V\ge W$ admits a prime $p\equiv1\pmod Q$ with $V<\log p\le V+1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:scale-bounds}, $Q\le W^C$ for some fixed $C>0$. The Siegel--Walfisz theorem \citep{MV} gives, uniformly for $q\le(\log Y)^C$ and $(c,q)=1$,
\[
 \vartheta(Y;q,c)=\frac{Y}{\varphi(q)}+O_C\left(\frac{Y}{(\log Y)^{2C+2}}\right),
 \qquad \vartheta(Y;q,c)=\sum_{\substack{p\le Y\\p\equiv c\ (q)}}\log p.
\]
Apply this estimate at $Y=e^{V+1}$ and $Y=e^V$, with $q=Q$ and $c=1$. Since $Q\le V^C$, subtraction gives
\[
 \vartheta(e^{V+1};Q,1)-\vartheta(e^V;Q,1)
 =\frac{(e-1)e^V}{\varphi(Q)}+O_C(e^VV^{-2C-2})>0
\]
for sufficiently large $W$, uniformly in $V\ge W$. A prime in the interval contributes to this positive difference. The argument needs no effective threshold in $x$.
\end{proof}

Let $h_K$ denote the class number of $K$. Since $W/L\to0$, the $h_K+1$ intervals
\[
 [10L+2jW,\,10L+(2j+1)W]\qquad(0\le j\le h_K)
\]
lie in $[10L,11L]$ for all sufficiently large $x$. Lemma~\ref{lem:prime-windows} gives a prime congruent to $1$ modulo $Q$ in each logarithmic interval. Every such prime splits completely in $E$, since $q_1d\mid Q$ and $E\subset\Q(\zeta_{q_1d})$.

\begin{proposition}\label{prop:level-pair}
Two of these primes $p_0,p_1$ satisfy
\[
 \pi_M\overline{\pi_M}=M=p_0p_1
 \qquad\text{for some }\pi_M\in\mathcal O_K.
\]
\end{proposition}
\begin{proof}
Choose one prime ideal of $\mathcal O_K$ above each of the $h_K+1$ primes. Two ideals $\mathfrak p_0,\mathfrak p_1$ have the same class in the ideal class group of $K$. Since $\mathfrak p_1\overline{\mathfrak p_1}=(p_1)$, the integral ideal $\mathfrak p_0\overline{\mathfrak p_1}$ is principal. Choose an integral generator $\pi_M$. Taking the absolute norm to $\Q$ gives $\pi_M\overline{\pi_M}=p_0p_1$.
\end{proof}

Fix the two primes and $\pi_M$. Define
\begin{equation}\label{eq:level-window}
 \bar w=\frac1f\sum_{\tau\in\Phi}\log\kappa_\tau,\qquad
 G=\log\frac{M\operatorname{rd}(E)}{2\pi},\qquad
 U=m\bar w+(m-1)G-\frac{15}{2}L.
\end{equation}
We choose the third prime $N$ with $N\equiv1\pmod Q$ and $U\le\log N\le U+\sqrt L$.

\begin{proposition}\label{prop:level-N}
For sufficiently large $x$ such a prime $N$ exists, with
\[
 mL\le\log N\le25mL,
 \qquad \pi_N\overline{\pi_N}=N\quad\text{for some }\pi_N\in\Z[i]\subset\mathcal O_E.
\]
The prime $N$ differs from $p_0,p_1$.
\end{proposition}
\begin{proof}
The weights satisfy $0\le\bar w\le L$. The bounds $20L\le\log M\le22L$ and $1\le\operatorname{rd}(E)\le b$ give $20L-2\le G\le23L$. Thus
\[
 (m-1)(20L-2)-\tfrac{15}{2}L\le U\le mL+23(m-1)L.
\]
For sufficiently large $x$, the left side is at least $mL$; the right side is at most $24mL$. Since $mL\ge W$, Lemma~\ref{lem:prime-windows} gives $N$ with $U<\log N\le U+1\le U+\sqrt L$. This proves the logarithmic bounds and $N>b^{11}$ eventually. Finally, $4\mid Q$ implies $N\equiv1\pmod4$. Fermat's two-square theorem gives integers $u_0,v_0$ with $N=u_0^2+v_0^2$. Since $4\mid q_1$, the field $E$ contains $i$ and the integer $\pi_N=u_0+iv_0$ has the desired norm.
\end{proof}

Both $\pi_M$ and $\pi_N$ determine a choice of prime in each conjugate pair above their respective rational primes. Indeed, for $p=p_0,p_1$ use $\pi=\pi_M$, and for $p=N$ use $\pi=\pi_N$. If $\mathfrak p$ lies over $p$, normalize its valuation by $v_{\mathfrak p}(p)=1$. Complete splitting gives integer valuations, and the norm identities give
\[
 v_{\mathfrak p}(\pi)+v_{\overline{\mathfrak p}}(\pi)=1.
\]
Exactly one valuation equals one and the other equals zero. Also, every $\tau\in A$ restricts to the identity on $\Q(i)$, for the chosen $i=\zeta_{q_1}^{q_1/4}$ and the identification of $\Phi$ with $(\Z/q_1)^\times$. We will use this common restriction when we impose the congruence condition at $N$.

For every sufficiently large integer $x$, the field $E$, the sets $A,B$, the integer weights and the three primes satisfy the parameter conditions simultaneously.

\subsection{Prime-power gains and the main amount}\label{sec:main-amount}

We group the prime sum of Section~\ref{sec:arithmetic-sums} according to rational primes. For $p\nmid q_1$ and $0\le y\le a$ define
\begin{equation}\label{eq:prime-power-gain}
 s_p(y,\tau)=\sum_{e\ge1}\frac{1-\chi_{-d}(p^e)}2
               \left(\frac{y}{p^e}-\kappa_{[-p^e]\tau}\right)_+.
\end{equation}
Put $s_p(y,\tau)=0$ if $p\mid q_1$. This convention agrees with the quadratic character, since such primes split in $K$. Define
\begin{equation}\label{eq:finite-sum}
 s_{\mathrm{fin}}(y,\tau)=2\sum_p s_p(y,\tau)\log p.
\end{equation}
Every term in \eqref{eq:prime-power-gain} is nonnegative. If $p^e\ge x_1$, the lower bound $\kappa_{[-p^e]\tau}\ge a/x_1$ and $y\le a$ make that term zero. If $p$ splits in $K$, the character factor vanishes for every $e$. Thus all the sums have finite support, and grouping the von Mangoldt sum \eqref{eq:prime-at-place} by prime powers gives $s_{\mathrm{fin}}(a,\tau)=s(\tau)$. In particular,
\begin{equation}\label{eq:R-finite-sum}
 \R=\sum_{\tau\in A}\bigl(s_{\mathrm{fin}}(a,\tau)-s_{\mathrm{main}}\bigr).
\end{equation}
The finite-prime estimate for the theta lifts will concern the following nonnegative real number at each prime:
\begin{equation}\label{eq:gain-p}
 \operatorname{gain}(p)=m\left(\sum_{\tau\in A}s_p(a,\tau)
                              +k\sum_{\tau\in\Phi}s_p(\kappa_\tau,\tau)\right).
\end{equation}
Here $m$ counts the stages, and $k$ is the height of the columns in the weight construction. The gain vanishes for $p\ge x_1$ and for $\chi_{-d}(p)=1$.

For the archimedean expression, let $\gamma$ denote Euler's constant and put
\begin{equation}\label{eq:omega}
 C_d=\gamma-\frac{L'}{L}(1,\chi_{-d}),\qquad
 \Omega=\frac{2\pi e^{C_d}}{\operatorname{rd}(E)},\qquad
 s_\infty(j)=\log(j!)+j\log(M/\Omega)\quad(j\in\Z_{\ge0}).
\end{equation}
In $L'/L(1,\chi_{-d})$, the letter $L$ denotes the Dirichlet $L$-function, not $\log b$. The character is real, so $C_d$ is real. The centering constant of Section~\ref{sec:remainders} has the following expression.

\begin{lemma}\label{lem:centering-value}
We have $c_{1,d}=-1-C_d$.
\end{lemma}
\begin{proof}
For $g=1$ and modulus one, \eqref{eq:mellin} reads
\[
 F_{1,d}(s)=\frac{-\zeta'(s)/\zeta(s)+L'(s,\chi_{-d})/L(s,\chi_{-d})}{s(s-1)}
             -\frac1{(s-1)^2}-\frac{c_{1,d}}{s-1}.
\]
Put $t=s-1$. The Laurent expansion of $\zeta$ and regularity of the quadratic $L$-function give
\begin{align*}
 \zeta(1+t)&=t^{-1}+\gamma+O(t),\\
 -\frac{\zeta'}{\zeta}(1+t)+\frac{L'}L(1+t,\chi_{-d})&=t^{-1}-C_d+O(t).
\end{align*}
Consequently
\begin{align*}
 F_{1,d}(1+t)
 &=\frac{(1-t+O(t^2))(t^{-1}-C_d+O(t))}{t}
    -t^{-2}-c_{1,d}t^{-1}\\
 &=(-1-C_d-c_{1,d})t^{-1}+O(1).
\end{align*}
Lemma~\ref{lem:mellin} gives holomorphy at $1$, so the coefficient of $t^{-1}$ vanishes.
\end{proof}

Define the sums
\begin{equation}\label{eq:main-amount}
 J=\sum_{\tau\in\Phi}s_\infty(\kappa_\tau),\qquad
 F_0=\sum_{\tau\in\Phi}s_{\mathrm{fin}}(\kappa_\tau,\tau),\qquad
 \Main=mk(J-F_0).
\end{equation}

\begin{lemma}\label{lem:main-identity}
For sufficiently large $x$, $\Main\ge0$ and
\[
 \Main-m\R+2\sum_p\operatorname{gain}(p)\log p=m|A|s_{\mathrm{main}}+mkJ.
\]
\end{lemma}
\begin{proof}
Mertens' estimate $\sum_{n\le X}\Lambda(n)/n=\log X+O(1)$ gives a constant $C_0>0$ such that, for $0\le y\le a$,
\[
 0\le s_{\mathrm{fin}}(y,\tau)\le2y\sum_{n<x_1}\frac{\Lambda(n)}n
 \le2y(\log x_1+C_0).
\]
On the other hand, $\log(M/\Omega)=G-C_d\ge20L-2-C_d$. Since we hold $d$ fixed and $\log x_1=o(L)$, we have $\log(M/\Omega)\ge2(\log x_1+C_0)$ for sufficiently large $x$. Consequently $s_\infty(\kappa_\tau)\ge s_{\mathrm{fin}}(\kappa_\tau,\tau)$ for every $\tau$, and $\Main\ge0$.

Equations \eqref{eq:finite-sum} and \eqref{eq:gain-p} give
\[
 2\sum_p\operatorname{gain}(p)\log p=m\sum_{\tau\in A}s_{\mathrm{fin}}(a,\tau)+mkF_0.
\]
Substitution now gives the cancellation in the determinant comparison:
\begin{align*}
 \Main-m\R+2\sum_{p\text{ prime}}\operatorname{gain}(p)\log p
 &=mk(J-F_0)-m\sum_{\tau\in A}\bigl(s_{\rm fin}(a,\tau)-s_{\rm main}\bigr)\\
 &\quad+m\sum_{\tau\in A}s_{\rm fin}(a,\tau)+mkF_0\\
 &=m|A|s_{\rm main}+mkJ.
\end{align*}
\end{proof}

The factorial expression for the $m$ stages takes the form
\begin{equation}\label{eq:chain-size-expression}
 c_s=m\bigl(|A|s_\infty(a)+kJ\bigr).
\end{equation}
The next inequality explains the choice of the logarithmic interval for $N$ in \eqref{eq:level-window}.

\begin{proposition}\label{prop:level-compensation}
For sufficiently large $x$,
\[
 c_s-|A|a\log N\le\Main-m\R+2\sum_p\operatorname{gain}(p)\log p+32faL.
\]
\end{proposition}
\begin{proof}
Using \eqref{eq:s-main}, \eqref{eq:omega} and Lemma~\ref{lem:centering-value}, we obtain
\begin{align*}
 s_\infty(a)-s_{\mathrm{main}}
 &=\log(a!)-a\log a+a+a(\bar w+G)\\
 &\le a(\bar w+G)+1+\tfrac12\log a,
\end{align*}
where the last inequality follows from Stirling's bound. Proposition~\ref{prop:level-N} gives $\log N\ge m\bar w+(m-1)G-15L/2$. Hence
\[
 m(s_\infty(a)-s_{\mathrm{main}})-a\log N
 \le a(G+\tfrac{15}{2}L)+m(1+\tfrac12\log a)\le32aL.
\]
For the last step, use $G\le23L$ and $m(1+\tfrac12\log a)\le aL$ eventually, since $m<2\sqrt{x}$, $a=xb$ and $\log a=L+\log x$. Multiply by $|A|$ and use $|A|\le f$. With \eqref{eq:chain-size-expression} and Lemma~\ref{lem:main-identity} this gives
\begin{align*}
 c_s-|A|a\log N
 &\le m|A|s_{\rm main}+mkJ+32faL\\
 &=\Main-m\R+2\sum_{p\text{ prime}}\operatorname{gain}(p)\log p+32faL.
\end{align*}
\end{proof}

\subsection{A bound for the arithmetic errors}\label{sec:numerical-errors}

The local divisibility estimates require an error at each prime, in addition to the gain in \eqref{eq:gain-p}. We establish here the numerical bound for the following allowable errors. Let
\[
 \mathscr P=\{p\text{ prime}:p<x_1,\ \chi_{-d}(p)\ne1\}\cup\{N\},\qquad
 u=faL^3.
\]
For a prime $p<x_1$ with $\chi_{-d}(p)\ne1$, set
\[
 \operatorname{loss}(p)=\frac{faL^2}{p}
 \begin{cases}m,&p\equiv\pm1\pmod m,\\1,&\text{otherwise}.\end{cases}
\]
Define $\operatorname{loss}(p)=0$ at all other primes and put
\begin{equation}\label{eq:allowable-errors}
 E_p=\begin{cases}
 2\operatorname{loss}(p),&p<x_1,\ \chi_{-d}(p)\ne1,\\
 2mfb,&p=N,\\
 0,&p\notin\mathscr P.
 \end{cases}
\end{equation}
The inequalities for $N$ and $x_1$ ensure that the cases do not overlap.

\begin{lemma}\label{lem:arithmetic-error-budget}
For sufficiently large $x$,
\[
 \sum_p E_p\log p\le u,\qquad \sum_{p\in\mathscr P}\log p\le b.
\]
\end{lemma}
\begin{proof}
Write $L_1=\log x_1$ and $T=4faL^2L_1$. At the prime $N$, the bound $\log N\le25mL$ gives
\[
 E_N\log N\le50m^2fbL\le200faL\le T
\]
for large $x$. At a prime $p<x_1$ with $\chi_{-d}(p)\ne1$ and $p\not\equiv\pm1\pmod m$, we have $E_p\log p\le T/p$. If $p\equiv\pm1\pmod m$, write $p=mc\pm1$ for an integer $c\ge1$. Then $mc\le p+1\le2p$, so $E_p\log p\le T/c$.

Assign the integer $1$ to $N$, the integer $p$ to each prime in the second case, and the integer $c$ to each prime in the third case. At most four primes share any integer $c$, since only $N,c,mc-1,mc+1$ can occur. Every integer in this assignment is at most $x_1$. Therefore
\[
 \sum_p E_p\log p\le4T\sum_{c\le x_1}\frac1c
 \le16faL^2L_1(1+L_1)\le32faL^2L_1^2\le u,
\]
where the final step follows from $L\ge L_1^6$ and $L_1\to\infty$. Finally,
\[
 \sum_{p\in\mathscr P}\log p\le x_1\log x_1+25mL\le b
\]
for large $x$, because $\log x_1\le W$, $L\ge W^6$ and $m<2\sqrt{x}$.
\end{proof}

For any real numbers $e_p\ge0$ with $e_p=0$ for $p\notin\mathscr P$ and $\sum_p e_p\log p\le u$, define the positive rational number
\begin{equation}\label{eq:prime-normalization}
 c_B(e)=\prod_{p\in\mathscr P}p^{-\lfloor\operatorname{gain}(p)-e_p\rfloor}.
\end{equation}
The integral estimates for the theta lifts must justify the chosen numbers $e_p$. Lemma~\ref{lem:arithmetic-error-budget} shows that the particular choice $e_p=E_p$ satisfies the numerical requirement, but we do not assume that it satisfies any local estimate.

\begin{lemma}\label{lem:rounding-budget}
For every such choice of $(e_p)$,
\[
 2\log c_B(e)\le-2\sum_p\operatorname{gain}(p)\log p+2u+2b.
\]
\end{lemma}
\begin{proof}
The inequality $\lfloor t\rfloor\ge t-1$ for real $t$ gives
\begin{align*}
 2\log c_B(e)
 &\le-2\sum_p\operatorname{gain}(p)\log p
      +2\sum_p e_p\log p+2\sum_{p\in\mathscr P}\log p\\
 &\le-2\sum_p\operatorname{gain}(p)\log p+2u+2b.
\end{align*}
\end{proof}

Combining Proposition~\ref{prop:level-compensation} with Lemma~\ref{lem:rounding-budget} yields the entirely numerical inequality
\begin{equation}\label{eq:combined-numerical}
 c_s-|A|a\log N+2\log c_B(e)\le\Main-m\R+32faL+2u+2b.
\end{equation}
The local divisibility and upper determinant estimates must use the same errors $(e_p)$ and scalar $c_B(e)$.

For large $x$, we have $32faL+2u+2b\le faL^4$, since $u=faL^3$, $a=xb$ and $L\to\infty$. Hence
\begin{equation}\label{eq:numerical-upper}
 c_s-|A|a\log N+2\log c_B(e)\le\Main-m\R+faL^4.
\end{equation}

\section{Heights and Hermitian covolumes}\label{sec:hermitian-lattices}

We compare the Gram determinants of one basis in a family of positive definite Hermitian spaces. The product formula allows a separate choice of integral combinations at each finite embedding.

\subsection{Heights at finite embeddings}\label{sec:finite-heights}

For each rational prime $\ell$, let $\C_\ell$ denote the completion of an algebraic closure of $\Q_\ell$, with absolute value $|\ell|_\ell=\ell^{-1}$. Both $\C$ and $\C_\ell$ are algebraically closed fields of characteristic zero and transcendence degree $2^{\aleph_0}$ over $\Q$. Indeed, both fields have cardinality $2^{\aleph_0}$, and an algebraic closure of a rational function field over $\Q$ has cardinality equal to the maximum of $\aleph_0$ and the cardinality of a transcendence basis. We can therefore choose abstract field isomorphisms $\iota:\C\to\C_\ell$. We impose no continuity condition on $\iota$.

Let $\mathscr I$ denote the collection of these isomorphisms for all $\ell$, retaining the prime as part of the index $\iota$. For $z\in\C$ and $\iota$ above $\ell$ put
\[
 |z|_\iota=|\iota(z)|_\ell,\qquad
 \mathcal O_\iota=\{z\in\C:|z|_\iota\le1\},\qquad
 v_\iota(z)=-\frac{\log |z|_\iota}{\log\ell}\quad(z\ne0).
\]
Write $\bar\iota=\iota\circ c_0$, where $c_0$ denotes complex conjugation. Then $|\bar z|_\iota=|z|_{\bar\iota}$. In particular the two valuations that occur in a Hermitian pairing need not agree.

For a family $(z_\iota)_{\iota\in\mathscr I}$ of complex numbers, we say that the family has height at most $h$ if there exist $H\in\C^\times$, a real number $\alpha$, and nonnegative real numbers $h_\ell$ such that
\begin{equation}\label{eq:height-definition}
 |\sigma H|\le e^\alpha,\qquad |Hz_\iota|_\iota\le\ell^{h_\ell},\qquad
 \alpha+\sum_{\ell\in S}h_\ell\log\ell\le h
\end{equation}
for every $\sigma\in\operatorname{Aut}(\C)$, every $\iota$ above $\ell$, and every finite set $S$ of rational primes. The multiplier $H$ must work simultaneously at all finite embeddings.

\begin{lemma}\label{lem:height-calculus}
If $(z_\iota)$ and $(w_\iota)$ have heights at most $h$ and $h'$, then $(z_\iota w_\iota)$ has height at most $h+h'$. If $|u_\iota|_\iota\le |z_\iota|_\iota$ for all $\iota$, then $(u_\iota)$ has height at most $h$.
\end{lemma}
\begin{proof}
Choose $H_z,\alpha_z,h_{z,\ell}$ and $H_w,\alpha_w,h_{w,\ell}$ as in \eqref{eq:height-definition}. Then
\begin{align*}
 |\sigma(H_zH_w)|&\le e^{\alpha_z+\alpha_w},\\
 |H_zH_w z_\iota w_\iota|_\iota&\le\ell^{h_{z,\ell}+h_{w,\ell}},\\
 \alpha_z+\alpha_w+\sum_{\ell\in S}(h_{z,\ell}+h_{w,\ell})\log\ell&\le h+h'.
\end{align*}
For the second assertion, $|H_z u_\iota|_\iota\le |H_z z_\iota|_\iota\le\ell^{h_{z,\ell}}$.
\end{proof}

The definition also permits bounds $|Hz_\iota|_\iota\le e^{u_\ell}$ with $u_\ell\in\mathbb R$, provided $\alpha+\sum_{\ell\in S}u_\ell\le h$ for every finite $S$. Indeed, take $h_\ell=\max(u_\ell,0)/\log\ell$. Then
\[
 \alpha+\sum_{\ell\in S}h_\ell\log\ell
 =\alpha+\sum_{\substack{\ell\in S\\u_\ell>0}}u_\ell\le h.
\]
A second useful identity concerns a positive integer $N_\iota$ prime to $\ell$ and a rational exponent $q_\iota=a_0/b_0$, $b_0>0$:
\[
 |N_\iota^{q_\iota}|_\iota^{b_0}=|N_\iota^{a_0}|_\iota=1,
 \qquad |N_\iota^{q_\iota}z_\iota|_\iota=|z_\iota|_\iota.
\]

\begin{lemma}\label{lem:finite-algebraicity}
If $\sup_{\iota\mid\ell}|w|_\iota<\infty$ for one prime $\ell$, then $w$ is algebraic over $\Q$.
\end{lemma}
\begin{proof}
Suppose $w$ is transcendental. Choose $t\in\C_\ell$ transcendental over $\Q$. For every positive integer $j$, extend the isomorphism $\Q(w)\to\Q(t)$ that sends $w$ to $\ell^{-j}t$ to an isomorphism $\C\to\C_\ell$. To construct the extension, extend $w$ and $\ell^{-j}t$ to transcendence bases, choose a bijection of the remaining basis elements, and extend the isomorphism between the fields generated by the two bases to algebraic closures. The isomorphism gives $|w|_\iota=\ell^j|t|_\ell$, unbounded as $j\to\infty$.
\end{proof}

\begin{proposition}[Product formula]\label{prop:height-product-formula}
Let $z\in\C^\times$. If the constant family $(z)_\iota$ has height at most $h$ and $|\sigma z|\le e^c$ for every $\sigma\in\operatorname{Aut}(\C)$, then $c+h\ge0$.
\end{proposition}
\begin{proof}
Choose $H,\alpha,h_\ell$ as in \eqref{eq:height-definition} and put $w=Hz$. Lemma~\ref{lem:finite-algebraicity} implies that $w$ is algebraic. Let $F_0=\Q(w)$, $D_0=[F_0:\Q]$ and $q=\operatorname{Nm}_{F_0/\Q}(w)$. Each complex embedding of $F_0$ extends to an automorphism of $\C$. Hence
\[
 |q|\le\exp(D_0(\alpha+c)).
\]
Likewise every embedding of $F_0$ into $\C_\ell$ extends to an isomorphism $\C\to\C_\ell$. In particular,
\[
 |q|_\ell=\prod_{\tau:F_0\hookrightarrow\C_\ell}|\tau(w)|_\ell
 \le\prod_{\tau:F_0\hookrightarrow\C_\ell}\ell^{h_\ell}=\ell^{D_0h_\ell}.
\] Take $S$ to contain the primes that divide the numerator or denominator of $q$. The rational product formula gives
\[
 0=\log |q|+\sum_{\ell\in S}\log|q|_\ell
 \le D_0\left(\alpha+c+\sum_{\ell\in S}h_\ell\log\ell\right)
 \le D_0(c+h).
\]
Divide by $D_0$.
\end{proof}

\subsection{The determinant inequality for a family of twists}\label{sec:twisted-lattices}

Let $V$ be a complex vector space of dimension $D\ge1$. We take Hermitian forms to be conjugate-linear in the first argument. Let $\mathcal T$ be a set of indices, which we call twists, with a distinguished element $1$. For each $\xi\in\mathcal T$ let $S_\xi$ be a finite-dimensional positive definite Hermitian space and let $\Theta_\xi:V\to S_\xi$ be an injective complex-linear map. For each prime $\ell$ we specify a subset $\mathcal T_\ell\subseteq\mathcal T$ of twists that we permit at $\ell$. The regular twists used below must belong to the sets $\mathcal T_\ell$.

For each $\iota\in\mathscr I$ and $\xi\in\mathcal T$ let $\Lambda_{\xi,\iota}$ be an $\mathcal O_\iota$-submodule of $S_\xi$. We require the following integrality property for each $\xi\in\mathcal T_\ell$ and $\iota$ above $\ell$:
\begin{equation}\label{eq:paired-module-integrality}
 \phi\in\Lambda_{\xi,\bar\iota},\quad \psi\in\Lambda_{\xi,\iota}
 \quad\Longrightarrow\quad |\langle\phi,\psi\rangle_\xi|_\iota\le1.
\end{equation}
For the untwisted space $S_1$ we also require a finite coordinate set $\mathcal C$, an injective complex-linear map $\mathbf a:S_1\to\C^{\mathcal C}$ and a symmetric positive definite matrix $G\in M_{\mathcal C}(\Q)$ with
\[
 \langle\phi,\psi\rangle_1=\mathbf a(\phi)^*G\mathbf a(\psi).
\]
We write $v_\sigma=\sigma(\mathbf a(\Theta_1v))$ for the vector of conjugate coordinates and $\|v\|_\sigma^2=v_\sigma^*Gv_\sigma$. The rational matrix $G$ represents the given Hermitian pairing on $S_1$, including any rational class weights.

For a list $w=(w_1,\ldots,w_t)$ of vectors of $V$, define
\[
 \mathscr G_\xi(w)=\det\bigl(\langle\Theta_\xi w_i,\Theta_\xi w_j\rangle_\xi\bigr)_{i,j=1}^t.
\]
Choose any positive definite Hermitian inner product on $V$ and write $Z(\xi)=\det(\Theta_\xi^*\Theta_\xi)$, with the adjoint relative to that inner product and the one on $S_\xi$. In a fixed basis of $V$, let $H_V$ and $H'_V$ be two Gram matrices and let $H_\xi$ be the pullback of the Gram matrix on $S_\xi$. Then
\[
 Z(\xi)=\det(H_V^{-1}H_\xi),\qquad
 Z'(\xi)=\frac{\det H_V}{\det H'_V}Z(\xi).
\]
In particular the ratio $Z(1)/Z(\xi)$ does not depend on the inner product on $V$. We write
\begin{equation}\label{eq:common-integral-module}
 V_\iota^{\mathrm{int}}=\{v\in V:\Theta_\xi v\in\Lambda_{\xi,\iota}\text{ for every }\xi\in\mathcal T_\ell\}
 \qquad(\iota\mid\ell).
\end{equation}

An independent list $y=(y_1,\ldots,y_n)$, with $1\le n\le D$, has logarithmic squared covolume at most $c$ if
\begin{equation}\label{eq:log-covolume}
 \det\bigl((y_i)_\sigma^*G(y_j)_\sigma\bigr)_{i,j=1}^n\le e^c
 \qquad(\sigma\in\operatorname{Aut}(\C)).
\end{equation}
It has denominator bound $\delta$ if nonnegative numbers $e_\ell$ satisfy $\sum_{\ell\in S}e_\ell\log\ell\le\delta$ for every finite $S$ and, for each $\iota$ above $\ell$, some $U_\iota\in M_n(\mathcal O_\iota)$ satisfies
\begin{equation}\label{eq:denominator-matrices}
 |\det U_\iota|_\iota\ge\ell^{-e_\ell},\qquad
 \sum_{j=1}^n(U_\iota)_{ij}y_j\in V_\iota^{\mathrm{int}}\quad(1\le i\le n).
\end{equation}
The matrix $U_\iota$ must work for every twist in $\mathcal T_\ell$. The number $\delta$ bounds the determinants of the carrying matrices, without a saturation assumption.

\begin{lemma}\label{lem:gram-factorization}
For a basis $w$ of $V$, the determinant $\mathscr G_\xi(w)$ is positive and
\[
 \mathscr G_\xi(w)=Z(\xi)\mathscr G_V(w),
\]
where $\mathscr G_V(w)$ denotes the Gram determinant in the chosen inner product on $V$.
\end{lemma}
\begin{proof}
Let $W_0$ denote the matrix of basis columns in an orthonormal basis of $V$. Injectivity of $\Theta_\xi$ makes $\Theta_\xi^*\Theta_\xi$ positive definite. Taking determinants gives
\begin{align*}
 \mathscr G_\xi(w)
 &=\det\bigl(W_0^*(\Theta_\xi^*\Theta_\xi)W_0\bigr)\\
 &=\overline{\det W_0}\,\det(\Theta_\xi^*\Theta_\xi)\det W_0\\
 &=Z(\xi)|\det W_0|^2=Z(\xi)\mathscr G_V(w)>0.
\end{align*}
\end{proof}

Complete $y$ to a basis $w=(y,z)$ of $V$, where $z=(z_1,\ldots,z_{n'})$ and $n'=D-n$. Suppose $\|z_i\|_\sigma^2\le e^{b_s}$ for every $i$ and $\sigma$. Complex conjugation does not commute with an arbitrary automorphism of $\C$, so we need a mixed Gram determinant estimate rather than a bound for the same Gram matrix at both arguments.

\begin{lemma}\label{lem:conjugate-gram}
Under \eqref{eq:log-covolume}, $|\sigma\mathscr G_1(w)|\le e^{c+n'b_s}$ for all $\sigma\in\operatorname{Aut}(\C)$.
\end{lemma}
\begin{proof}
Put $\sigma'=c_0\sigma c_0$. Let $P$ have columns $(w_i)_{\sigma'}$ and $Q$ have columns $(w_i)_\sigma$. The rationality of $G$ and the identity $\sigma(\bar u)=\overline{\sigma'(u)}$ give
\[
 \sigma\mathscr G_1(w)=\det(P^*GQ).
\]
Cauchy--Schwarz on $\bigwedge^D\C^{\mathcal C}$ gives
\[
 |\det(P^*GQ)|^2\le\det(P^*GP)\det(Q^*GQ).
\]
Write $Q=(Q_y,Q_z)$ according to the two lists $y,z$. Fischer's inequality, Hadamard's inequality and \eqref{eq:log-covolume} give
\begin{align*}
 \det(Q^*GQ)&\le\det(Q_y^*GQ_y)\det(Q_z^*GQ_z)\\
 &\le e^c\prod_{i=1}^{n'}\|z_i\|_\sigma^2\le e^{c+n'b_s}.
\end{align*}
Apply the same inequalities to $P$, using $\sigma'$. Thus
\[
 |\sigma\mathscr G_1(w)|^2\le e^{2(c+n'b_s)}.
\]
\end{proof}

\paragraph{Paired completions.}\label{sec:paired-completion}

For each $\iota$ above $\ell$ choose $\xi_\iota\in\mathcal T_\ell$. Let $y$ have logarithmic squared covolume at most $c$ and denominator bound $\delta$, and let $w=(y,z)$ be a basis with $n'=D-n$ and $\|z_i\|_\sigma^2\le e^{b_s}$ for all $i,\sigma$. At each $\iota$ choose nonsingular matrices $T_\iota^+,T_\iota^-\in M_{n'}(\C)$ such that
\begin{equation}\label{eq:paired-completion-matrices}
 \begin{aligned}
 \sum_j(T_\iota^+)_{ij}\Theta_{\xi_\iota}z_j&\in\Lambda_{\xi_\iota,\iota},\\
 \sum_j(T_\iota^-)_{ij}\Theta_{\xi_\iota}z_j&\in\Lambda_{\xi_\iota,\bar\iota}.
 \end{aligned}
\end{equation}
Put $t_\iota=\overline{\det T_\iota^-}\det T_\iota^+$. If $n'=0$, take the empty determinants equal to one.

\begin{lemma}\label{lem:local-gram}
For each $\iota\mid\ell$,
\[
 |t_\iota\mathscr G_{\xi_\iota}(w)|_\iota\le\ell^{2e_\ell}.
\]
In particular, if $\gamma\Theta_{\xi_\iota}z_i$ belongs to both integral modules for all $i$, where $\gamma\ne0$, then $|(\bar\gamma\gamma)^{n'}\mathscr G_{\xi_\iota}(w)|_\iota\le\ell^{2e_\ell}$.
\end{lemma}
\begin{proof}
Write $v_i=\Theta_{\xi_\iota}w_i$, $M_0=(\langle v_i,v_j\rangle_{\xi_\iota})_{i,j=1}^D$, and
\[
 C^+=\operatorname{diag}(U_\iota,T_\iota^+),\qquad
 C^-=\operatorname{diag}(U_{\bar\iota},T_\iota^-).
\]
Both carrying matrices work at the selected twist because \eqref{eq:denominator-matrices} requires integrality at every allowed twist. By \eqref{eq:paired-module-integrality} and \eqref{eq:paired-completion-matrices}, the mixed Gram matrix has entries
\[
 (\overline{C^-}M_0(C^+)^{\mathsf T})_{ij}
 =\left\langle\sum_a C^-_{ia}v_a,\sum_b C^+_{jb}v_b\right\rangle_{\xi_\iota}\in\mathcal O_\iota.
\]
Taking determinants gives
\[
 |\overline{\det U_{\bar\iota}}\det U_\iota\, t_\iota\mathscr G_{\xi_\iota}(w)|_\iota\le1.
\]
Use $|\overline{\det U_{\bar\iota}}|_\iota=|\det U_{\bar\iota}|_{\bar\iota}$ and the two determinant bounds in \eqref{eq:denominator-matrices}. The scalar case follows with $T_\iota^+=T_\iota^-=\gamma I_{n'}$.
\end{proof}

\begin{theorem}[Determinant inequality]\label{thm:twisted-determinant}
Suppose the families $(t_\iota^{-1})_\iota$ and $(Z(1)/Z(\xi_\iota))_\iota$ have heights at most $b_{\rm comp}$ and $b_v$. Then
\begin{equation}\label{eq:paired-determinant}
 c+2\delta+n'b_s+b_{\rm comp}+b_v\ge0.
\end{equation}
If $n'=0$, take $b_{\rm comp}=0$. For the scalar specialization, retain the bound $b_v$ and the assumptions on $y,z$ and the twists. Suppose a function $\gamma:\mathcal T\to\C^\times$ satisfies $\gamma(\xi)\Theta_\xi z_i\in\Lambda_{\xi,\iota}$ for all $\iota\mid\ell$, $\xi\in\mathcal T_\ell$ and $i$, and the family $((\overline{\gamma(\xi_\iota)}\gamma(\xi_\iota))^{-1})_\iota$ has height at most $b_d$. Then
\[
 c+2\delta+n'(b_s+b_d)+b_v\ge0.
\]
\end{theorem}
\begin{proof}
Lemma~\ref{lem:gram-factorization} gives, for every $\iota$,
\[
 \mathscr G_1(w)=\bigl(t_\iota\mathscr G_{\xi_\iota}(w)\bigr)t_\iota^{-1}\frac{Z(1)}{Z(\xi_\iota)}.
\]
Lemma~\ref{lem:local-gram} gives height at most $2\delta$ for the first family on the right (with multiplier one). Lemma~\ref{lem:height-calculus} gives height at most $2\delta+b_{\rm comp}+b_v$ for the constant family on the left. Since $\mathscr G_1(w)>0$ and Lemma~\ref{lem:conjugate-gram} bounds every conjugate by $e^{c+n'b_s}$, Proposition~\ref{prop:height-product-formula} proves \eqref{eq:paired-determinant}.

For the scalar case take $T_\iota^+=T_\iota^-=\gamma(\xi_\iota)I_{n'}$ and apply Lemma~\ref{lem:height-calculus} to the $n'$th power of the inverse squared scalar. This gives $b_{\rm comp}=n'b_d$ as a height bound, and hence the stated inequality.
\end{proof}

\section{The covolume budget}\label{sec:covolume-budget}

Fix \(d\in\Dset_0\) and \(0<\varepsilon<1/100\), and take the parameters
of Section~\ref{sec:parameters} at a sufficiently large integer \(x\).
Lemma~\ref{lem:main-identity} gives \(\Main\ge0\). Put \(L=\log b\) and
\(E_x=faL^4\).

\begin{proposition}[Covolume budget]\label{prop:covolume-budget}
Let \(D\ge n>0\). Suppose real numbers \(c,\delta,C,b_v,U,H\) satisfy
\[
 0\le c+2\delta+C+b_v,\qquad
 c\le n(\Main-m\R+U),\qquad b_v\le H-D\Main.
\]
Then
\begin{equation}\label{eq:covolume-budget}
 m\R\le U+\frac{2\delta+C+H-(D-n)\Main}{n}
       \le U+\frac{2\delta+C+H}{n}.
\end{equation}
\end{proposition}
\begin{proof}
Substitute the two upper bounds into the first inequality:
\[
 0\le n(\Main-m\R+U)+2\delta+C+H-D\Main.
\]
Rearranging and dividing by \(n>0\) gives the first bound. The second
uses \(D-n\ge0\) and \(\Main\ge0\).
\end{proof}

For the paired completion of Section~\ref{sec:twisted-lattices},
Theorem~\ref{thm:twisted-determinant} gives the first hypothesis with
\(C=(D-n)b_s+b_{\rm comp}\). Thus the same inequality treats both paired
and scalar completions.

\subsection{The canonical estimates}

Use the Hermitian spaces, injective maps \(\Theta_\xi\), allowed twists,
paired integral modules and rational Gram matrix of
Section~\ref{sec:twisted-lattices}. Let \(y=(y_1,\ldots,y_n)\) be one
independent list in \(V\), where \(D=\dim V>0\), with logarithmic squared
covolume at most \(c\) and denominator bound \(\delta\). Suppose
\begin{equation}\label{crit:eq:target-selection}
 \begin{aligned}
 D/2\le n&\le D,\\
 c&\le n(\Main-m\R+E_x),\\
 \delta&\le30DE_x.
 \end{aligned}
\end{equation}
Choose a completion \(z\), selected twists \(\xi_\iota\), and matrices
as in Equation~\eqref{eq:paired-completion-matrices}. Assume the conjugate
norm and height bounds of Theorem~\ref{thm:twisted-determinant}, with
\begin{align}
 (D-n)b_s+b_{\rm comp}&\le Db,\label{crit:eq:target-auxiliary}\\
 b_v&\le D(b+E_x-\Main).\label{crit:eq:target-chain-height}
\end{align}
All bounds concern the same list, completion, Hermitian forms, local
modules and selected twists.

\begin{proposition}[Lower covolume estimate]\label{prop:covolume-lower}
Under these assumptions,
\begin{equation}\label{crit:eq:target-lower}
 D(\Main-3E_x)\le c+2\delta.
\end{equation}
\end{proposition}
\begin{proof}
Theorem~\ref{thm:twisted-determinant} gives
\[
 0\le c+2\delta+(D-n)b_s+b_{\rm comp}+b_v
   \le c+2\delta+D(2b+E_x-\Main).
\]
Since \(a=xb\) and \(L\to\infty\), we have \(b\le E_x\) for large
\(x\). Rearranging proves the assertion.
\end{proof}

\begin{theorem}[Arithmetic comparison]\label{crit:thm:arithmetic-comparison}
If Equations~\eqref{crit:eq:target-selection} and~\eqref{crit:eq:target-lower}
hold for one independent list with \(D>0\), then
\begin{equation}\label{eq:arithmetic-target}
 m\R\le128faL^4.
\end{equation}
\end{theorem}
\begin{proof}
Apply Proposition~\ref{prop:covolume-budget} with
\(U=E_x\), \(C=0\), \(H=3DE_x\), and the auxiliary real number
\(b_v=D(3E_x-\Main)\).
Equation~\eqref{crit:eq:target-lower} gives its first hypothesis. Therefore
\[
 m\R\le E_x+\frac{2\delta+3DE_x}{n}
       \le E_x+\frac{63DE_x}{n}
       \le127E_x\le128E_x.
\]
\end{proof}

\begin{theorem}[Covolume criterion]\label{thm:covolume-rh}
Suppose that for every \(d\in\Dset_0\) and every
\(0<\varepsilon<1/100\), the parameters of Section~\ref{sec:parameters}
admit data satisfying the assumptions of
Proposition~\ref{prop:covolume-lower} and
Equation~\eqref{crit:eq:target-selection} for all sufficiently large integers
\(x\). Then the Riemann hypothesis holds. It also suffices to assume
Equations~\eqref{crit:eq:target-selection} and~\eqref{crit:eq:target-lower} for the
same list, without assuming how the lower estimate arises.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:covolume-lower} supplies the lower estimate, and
Theorem~\ref{crit:thm:arithmetic-comparison} gives
Equation~\eqref{eq:arithmetic-target}. Lemma~\ref{lem:scale-bounds} and
Proposition~\ref{prop:sparse-existence} verify
Equation~\eqref{eq:parameter-bounds}. Theorem~\ref{thm:arithmetic-criterion}
then gives the Riemann hypothesis. All thresholds on \(x\) may depend on
the fixed \(d\) and \(\varepsilon\).
\end{proof}

\section{Integral representations and Hermitian pairings}\label{sec:integral-representations}

\subsection{Polynomial representations and their integral duals}\label{sec:weyl-polynomials}

Fix a positive integer $u$ and use row and column indices $0,\ldots,u-1$. Write $[h]=\{0,\ldots,h-1\}$, with $[0]=\varnothing$. A diagram $\lambda$ consists of a finite set $\mathcal C_\lambda$ of labelled columns $c$ of heights $0\le h_c<u$. In this subsection every column product or sum ranges over $\mathcal C_\lambda$, and a filling $T$ assigns a row set $T_c$ to each $c\in\mathcal C_\lambda$. We order the columns by nonincreasing height, keeping a fixed order among columns of equal height. Write $\lambda(h)=\#\{c:h_c=h\}$ and $|\lambda|=\sum_{c\in\mathcal C_\lambda} h_c$. Columns of height zero contribute the factor one to every product below. A filling $T$ chooses a strictly increasing sequence $T_c$ of $h_c$ row indices for each column. Let $\mathcal F_\lambda$ denote all fillings and, for a $u\times u$ array $Y$, put
\[
 p_T(Y)=\prod_{c\in\mathcal C_\lambda}\det Y_{T_c,[h_c]},\qquad
 f_\lambda(Y)=\prod_{c\in\mathcal C_\lambda}\det Y_{[h_c],[h_c]}.
\]
For a commutative ring $A$, let $\mathcal P_\lambda(A)$ denote the $A$-span of the polynomials $p_T$ in $A[Y]$. If $\beta$ is upper triangular, the minor formula gives
\begin{equation}\label{eq:column-character}
 p_T(Y\beta)=p_T(Y)\prod_{i=0}^{u-1}\beta_{ii}^{\lambda_i},\qquad
 \lambda_i=\#\{c:h_c>i\}.
\end{equation}
In particular $\lambda_i$ is the length of row $i$ of the diagram. The notation $\lambda_i$ for row lengths and $\lambda(h)$ for column counts will remain distinct.

By the standard bitableau theorem \cite{DEP,ABW}, the standard bitableaux form a $\Z$-basis of $\Z[Y]$. Here the right tableau has column $[h_c]$ for each $c\in\mathcal C_\lambda$. Straightening gives a basis indexed by $\mathcal S_\lambda\subset\mathcal F_\lambda$, the fillings with strictly increasing columns and weakly increasing rows:
\[
 \mathcal P_\lambda(\Z)=\bigoplus_{U\in\mathcal S_\lambda}\Z p_U
 \subseteq \Z[Y]_{|\lambda|}.
\]
The standard bitableaux of degree $|\lambda|$ form an integral basis of the ambient homogeneous component. The flag-minor products above form a subset of that basis. Projection to this subset defines an integral retraction of the displayed inclusion, and tensoring the direct sum decomposition with $A$ gives the basis over $A$. If
\[
 D_{\alpha U}:=[Y^\alpha]p_U(Y)\quad (|\alpha|=|\lambda|,\ U\in\mathcal S_\lambda),
\]
then the retraction, written in the monomial basis, is a matrix $D^-$ over $\Z$ with $D^-D=I_{\mathcal S_\lambda}$. This integral left inverse will allow us to extract standard coefficients from polynomials in two independent arrays.

Let $T^0$ denote the filling with $T^0_c=[h_c]$ for every column. It belongs to $\mathcal S_\lambda$ and $p_{T^0}=f_\lambda$. The content of a filling records the number of occurrences of every row index among its columns.

\begin{lemma}\label{lem:canonical-content}
Only $T^0$ has the content of $T^0$. Moreover $p_T(I_u)=\one_{T=T^0}$.
\end{lemma}
\begin{proof}
The number of entries equal to $i$ in the canonical filling is $\lambda_i=\#\{c\in\mathcal C_\lambda:h_c>i\}$. Suppose a filling has those counts. For $i=0$ every nonempty column must contain zero. Inductively, suppose $T_c\cap[i]=[\min(i,h_c)]$ for all $c$. The count for row $i$ then gives
\[
 \sum_{c:h_c>i}\one_{\{i\in T_c\}}=\lambda_i=\#\{c:h_c>i\},
\]
so each column of height greater than $i$ contains $i$. This establishes the induction through $i=u-1$, hence $T=T^0$. Evaluation at the identity gives
\[
 p_T(I_u)=\prod_{c\in\mathcal C_\lambda}\one_{\{T_c=[h_c]\}}=\one_{\{T=T^0\}}.
\]
\end{proof}

Write $E_\lambda$ for the integral matrix of coefficients in the standard basis:
\[
 p_T=\sum_{U\in\mathcal S_\lambda}(E_\lambda)_{TU}p_U.
\]
The standard fillings give the identity submatrix of $E_\lambda$. Put $\Pi_\lambda:\Z^{\mathcal F_\lambda}\to\Z^{\mathcal S_\lambda}$ for the coordinate projection; thus $\Pi_\lambda E_\lambda=I_{\mathcal S_\lambda}$. Define
\begin{equation}\label{eq:weyl-lattice}
 \mathcal W_\lambda=\operatorname{Hom}_{\Z}(\mathcal P_\lambda(\Z),\Z)=\Z^{\mathcal S_\lambda},
 \qquad G_\lambda=E_\lambda^{\mathsf T}E_\lambda.
\end{equation}
Here the equality identifies a functional with its values on the standard polynomials. We call $\mathcal W_\lambda$ the Weyl value lattice. It differs in general from the polynomial lattice $\mathcal P_\lambda(\Z)$. Its complexification has Hermitian form $\langle v,w\rangle_\lambda=v^*G_\lambda w$.

For each array $Y$ let $\operatorname{ev}_Y=(p_U(Y))_{U\in\mathcal S_\lambda}$. The vectors $\operatorname{ev}_Y$ span $\C^{\mathcal S_\lambda}$ because the standard polynomials are linearly independent over $\C$. Define the polynomial associated with a value vector $v$ by
\begin{equation}\label{eq:associated-polynomial}
 \mathcal P(v)(X)=\sum_{U\in\mathcal S_\lambda}(G_\lambda v)_U p_U(X).
\end{equation}
For matrices $A$ of size $u$, define $S_\lambda(A)$ by the identities $p_U(AY)=\sum_{V\in\mathcal S_\lambda} S_\lambda(A)_{UV}p_V(Y)$. Cauchy--Binet and straightening give integer polynomials in the entries of $A$ for the entries of $S_\lambda(A)$. Indeed, for each $U\in\mathcal S_\lambda$,
\[
 p_U(ABY)=\sum_{V\in\mathcal S_\lambda} S_\lambda(A)_{UV}
      \sum_{W\in\mathcal S_\lambda}S_\lambda(B)_{VW}p_W(Y).
\]
Comparison of the standard coefficients gives $S_\lambda(AB)=S_\lambda(A)S_\lambda(B)$.

\begin{lemma}\label{lem:polynomial-kernel}
The kernel
\[
 K_\lambda(X,Y)=\prod_{c\in\mathcal C_\lambda}\det(Y^{\mathsf T}X)_{[h_c],[h_c]}
\]
satisfies $K_\lambda(X,Y)=\operatorname{ev}_X^{\mathsf T}G_\lambda\operatorname{ev}_Y$.
\end{lemma}
\begin{proof}
For each column $c$, Cauchy--Binet gives
\[
 \det(Y^{\mathsf T}X)_{[h_c],[h_c]}
 =\sum_{\substack{I\subseteq[u]\\ |I|=h_c}}\det Y_{I,[h_c]}\det X_{I,[h_c]}.
\]
Multiply over the labelled columns:
\begin{align*}
 K_\lambda(X,Y)
 &=\sum_{T\in\mathcal F_\lambda}p_T(X)p_T(Y)\\
 &=\sum_{U,V\in\mathcal S_\lambda}
 \left(\sum_{T\in\mathcal F_\lambda}(E_\lambda)_{TU}(E_\lambda)_{TV}\right)p_U(X)p_V(Y)\\
 &=\operatorname{ev}_X^{\mathsf T}G_\lambda\operatorname{ev}_Y.
\end{align*}
\end{proof}

\Needspace{9\baselineskip}
\begin{corollary}\label{cor:weyl-adjoint}
The matrix $G_\lambda$ is integral and positive definite. For all $A$,
\[
 G_\lambda S_\lambda(A)=S_\lambda(A^{\mathsf T})^{\mathsf T}G_\lambda,
 \qquad \mathcal P(S_\lambda(A)v)(X)=\mathcal P(v)(A^{\mathsf T}X).
\]
In particular $S_\lambda(A)$ is unitary for $G_\lambda$ when $A^*A=I_u$.
\end{corollary}
\begin{proof}
The rows of $E_\lambda$ at standard fillings form the identity. In particular,
\[
 v^*G_\lambda v=\|E_\lambda v\|_2^2\ge\|v\|_2^2.
\]
Since $S_\lambda(A)\operatorname{ev}_Y=\operatorname{ev}_{AY}$, Lemma~\ref{lem:polynomial-kernel} gives
\begin{align*}
 \operatorname{ev}_X^{\mathsf T}G_\lambda S_\lambda(A)\operatorname{ev}_Y
 &= K_\lambda(X,AY)=K_\lambda(A^{\mathsf T}X,Y)\\
 &=\operatorname{ev}_X^{\mathsf T}S_\lambda(A^{\mathsf T})^{\mathsf T}G_\lambda\operatorname{ev}_Y.
\end{align*}
The evaluation vectors span, so $G_\lambda S_\lambda(A)=S_\lambda(A^{\mathsf T})^{\mathsf T}G_\lambda$. In particular,
\begin{align*}
 \mathcal P(S_\lambda(A)v)(X)
 &=\operatorname{ev}_X^{\mathsf T}G_\lambda S_\lambda(A)v\\
 &=\operatorname{ev}_{A^{\mathsf T}X}^{\mathsf T}G_\lambda v
 =\mathcal P(v)(A^{\mathsf T}X).
\end{align*}
The entries of $S_\lambda$ are integer polynomials. Consequently, for $A^*A=I_u$,
\[
 S_\lambda(A)^*G_\lambda S_\lambda(A)=G_\lambda S_\lambda(A^*)S_\lambda(A)=G_\lambda.
\]
\end{proof}

For an integer $e$, the representation with weight $(\lambda,e)$ has matrices
\begin{equation}\label{eq:weight-rep}
 R_{\lambda,e}(A)=\det(A)^e S_\lambda(A)\qquad(A\in\operatorname{GL}_u).
\end{equation}
Its highest weight is $(e+\lambda_i)_{0\le i<u}$. For $A\in\operatorname{GL}_u$, Corollary~\ref{cor:weyl-adjoint} gives
\begin{align*}
 G_\lambda R_{\lambda,e}(A)
 &=\det(A)^e S_\lambda(A^{\mathsf T})^{\mathsf T}G_\lambda
 =R_{\lambda,e}(A^{\mathsf T})^{\mathsf T}G_\lambda,\\
 \mathcal P(R_{\lambda,e}(A)v)(X)
 &=\det(A)^e\mathcal P(S_\lambda(A)v)(X)\\
 &=\det(A)^e\mathcal P(v)(A^{\mathsf T}X).
\end{align*}
If $A^*A=I_u$, then $|\det A|=1$ and
\[
 R_{\lambda,e}(A)^*G_\lambda R_{\lambda,e}(A)
 =|\det A|^{2e}S_\lambda(A)^*G_\lambda S_\lambda(A)=G_\lambda.
\] Over any valuation ring, $R_{\lambda,e}(A)$ and its inverse have integral entries if $A$ and $A^{-1}$ do, including when $e<0$. At the complex places of $E$ we take tensor products of these representations; their Gram matrices are the tensor products of the $G_\lambda$.

For the special case of a diagram with $v_0$ columns of height one and all remaining columns of height zero, the basis consists of monomials $Y^\alpha$ in the first column, where $\alpha=(\alpha_0,\ldots,\alpha_{u-1})$ has $|\alpha|=v_0$. The multinomial theorem gives
\begin{equation}\label{eq:one-row-weyl}
 G_\lambda=\operatorname{diag}\left(\frac{v_0!}{\alpha!}\right)_\alpha,
 \qquad \mathcal P(v)=\sum_{|\alpha|=v_0}\frac{v_0!}{\alpha!}v_\alpha Y^\alpha,
 \qquad \alpha!=\prod_{i=0}^{u-1}\alpha_i!.
\end{equation}
Let $C_{v_0}(A)$ denote the coefficient matrix of the substitution $Y_j\mapsto\sum_{i=0}^{u-1} A_{ij}Y_i$ on homogeneous polynomials of degree $v_0$. Then $S_\lambda(A)=C_{v_0}(A^{\mathsf T})^{\mathsf T}$, and Corollary~\ref{cor:weyl-adjoint} gives
\[
 G_\lambda S_\lambda(A)=C_{v_0}(A)G_\lambda.
\]
Thus the value lattice corresponds to the span of the multinomial multiples of the monomials in \eqref{eq:one-row-weyl}, not the span of the monomials themselves. We will use this distinction at primes dividing $v_0!$.

\subsection{The differential pairing and the cost of removing a line}\label{sec:branching}

On the polynomial ring in the entries of an array $Y$ define the bilinear differential pairing
\[
 [p,q]=p(\partial)q\big|_{Y=0},\qquad [Y^\alpha,Y^\beta]=\delta_{\alpha\beta}\alpha!.
\]
The pairing $[\bar p,q]$ is positive definite on complex polynomials. If $A$ takes one row space to another, then
\begin{equation}\label{eq:differential-adjoint}
 [p(Y),q(AY)]=[p(A^{\mathsf T}Y'),q(Y')],
\end{equation}
where the two arrays have the same number of columns and the respective numbers of rows. To verify the identity, first take $q(Y')=\langle w,Y'\rangle_0^d$, where $\langle w,Y'\rangle_0=\sum_{i,j}w_{ij}Y'_{ij}$ is the bilinear coordinate pairing. Substitution gives $q(AY)=\langle A^{\mathsf T}w,Y\rangle_0^d$. For the homogeneous degree-$d$ component $p_d$ of $p$,
\begin{align*}
 [p(Y),q(AY)]&=d!p_d(A^{\mathsf T}w),\\
 [p(A^{\mathsf T}Y'),q(Y')]&=d!p_d(A^{\mathsf T}w).
\end{align*}
The monomial identity behind both equalities is $[Y^\alpha,\langle b,Y\rangle_0^d]=d!b^\alpha$ when $|\alpha|=d$, and zero otherwise. Powers of linear forms span each homogeneous component over $\C$, so bilinearity proves \eqref{eq:differential-adjoint}.

Put $h_\lambda=[f_\lambda,f_\lambda]$ and let $F_\lambda=([p_U,p_V])_{U,V\in\mathcal S_\lambda}$. We use the positive integer $h_\lambda$ to estimate the difference between the Weyl lattice and the polynomial lattice.

\begin{lemma}\label{lem:reproduction}
For $q\in\mathcal P_\lambda(\C)$,
\[
 [K_\lambda(\cdot,Y),q]=h_\lambda q(Y),\qquad G_\lambda F_\lambda=h_\lambda I.
\]
\end{lemma}
\begin{proof}
Since $K_\lambda(X,Y)=f_\lambda(Y^{\mathsf T}X)$, \eqref{eq:differential-adjoint} gives
\[
 [K_\lambda(\cdot,Y),q]=[f_\lambda(W),q(YW)].
\]
Apply Cauchy--Binet and straightening to expand $q(YW)$ in the variable $W$:
\[
 q(YW)=\sum_{U\in\mathcal S_\lambda}a_U(Y)p_U(W).
\]
At $W=I_u$, Lemma~\ref{lem:canonical-content} gives $a_{T^0}(Y)=q(Y)$. Polynomials of distinct row-degree vectors pair to zero; only $T^0$ has the row-degree vector of $f_\lambda$. Hence
\begin{align*}
 [f_\lambda(W),q(YW)]
 &=\sum_U a_U(Y)[f_\lambda,p_U]\\
 &=a_{T^0}(Y)[f_\lambda,f_\lambda]=h_\lambda q(Y).
\end{align*}
For $q=p_V$, expand the kernel by Lemma~\ref{lem:polynomial-kernel}:
\[
 h_\lambda p_V(Y)=\sum_{U,W\in\mathcal S_\lambda}
 p_U(Y)(G_\lambda)_{UW}(F_\lambda)_{WV}.
\]
Linear independence gives $G_\lambda F_\lambda=h_\lambda I$.
\end{proof}

\begin{lemma}[The differential normalization]\label{astra:a1:hook}
Let $d_0=|\lambda|$, and regard $\lambda$ as a partition by its row lengths. If $f^\lambda$ is the dimension of the Specht module of the symmetric group on $d_0$ letters, then
\[
 h_\lambda=\frac{d_0!}{f^\lambda}=\prod_{(i,j)\in\lambda}\operatorname{hook}_\lambda(i,j).
\]
In particular $h_\lambda$ divides $d_0!$. Here the empty diagram has hook product one.
\end{lemma}
\begin{proof}
Take $V=\C^u$ with its standard orthonormal basis. For a column of height $h_c$, let $v_c$ be the unit alternating tensor
\[
 v_c=(h_c!)^{-1/2}\sum_{\pi\in S_{h_c}}\operatorname{sgn}(\pi)
 e_{\pi(0)}\otimes\cdots\otimes e_{\pi(h_c-1)},
\]
where the permutation group acts on $[h_c]$; use the scalar $1$ for an empty column. Put $v=\bigotimes_c v_c$. Then $v$ is a unit highest-weight vector of weight $\lambda$, and expansion of each determinant gives
\[
 f_\lambda(Y)=\langle v,Y^{\otimes d_0}v\rangle.
\]
For ordered index lists $I,J$ of length $d_0$, expand the coefficient as
\[
 f_\lambda(Y)=\sum_{I,J}\bar v_Iv_J\prod_aY_{i_a j_a}.
\]
The pairing of two such monomials counts permutations matching their ordered pairs, including repetitions: zero for distinct monomials and $\alpha!$ for a monomial of exponent $\alpha$. Thus, denoting permutation of tensor positions by $P_\pi$,
\[
 [f_\lambda,f_\lambda]=[\bar f_\lambda,f_\lambda]
 =\sum_{\pi\in S_{d_0}}|\langle v,P_\pi v\rangle|^2.
\]
Schur--Weyl duality \cite[Section~9.1]{GW} decomposes $V^{\otimes d_0}$ orthogonally as the tensor products of irreducible polynomial $\mathrm{GL}(V)$ representations and Specht modules. The highest-weight vector $v$ belongs to the highest-weight line of the $\lambda$ factor tensored with its Specht module. It is $e_\lambda\otimes w$ with both factors unit. Consequently the sum above is $\sum_\pi|\langle w,\pi w\rangle|^2=d_0!/f^\lambda$ by the finite-group matrix coefficient orthogonality relation. The hook-length formula gives the asserted product. The case $d_0=0$ is immediate from $f_\lambda=1$.
\end{proof}

\begin{corollary}\label{cor:polynomial-denominator}
For every $q\in\mathcal P_\lambda(\Z)$ the polynomial $h_\lambda q$ belongs to $\mathcal P(\mathcal W_\lambda)$. Also $1\le h_\lambda\le |\lambda|!$.
\end{corollary}
\begin{proof}
Write $q=\sum_U a_U p_U$. The vector $F_\lambda a$ has integral entries, and Lemma~\ref{lem:reproduction} gives $G_\lambda F_\lambda a=h_\lambda a$. The numerical assertion is Lemma~\ref{astra:a1:hook}.
\end{proof}

For each filling $T$ let $e_T$ denote its coordinate vector in $\Z^{\mathcal F_\lambda}$ and put $\eta_T=h_\lambda G_\lambda^{-1}E_\lambda^{\mathsf T}e_T$. The next identity will give short integral spanning vectors without an inverse-Gram denominator.

\begin{corollary}\label{cor:tight-frame}
The vectors $\eta_T$ belong to $\mathcal W_\lambda$, satisfy $\|\eta_T\|_\lambda\le h_\lambda$, and obey
\[
 \sum_{T\in\mathcal F_\lambda}\eta_T(\eta_T^*G_\lambda v)=h_\lambda^2v.
\]
\end{corollary}
\begin{proof}
Lemma~\ref{lem:reproduction} gives $h_\lambda G_\lambda^{-1}=F_\lambda\in M_{\mathcal S_\lambda}(\Z)$. Thus $\eta_T=F_\lambda E_\lambda^{\mathsf T}e_T$ belongs to $\mathcal W_\lambda$. Put $P=E_\lambda G_\lambda^{-1}E_\lambda^{\mathsf T}$. Since $P=P^{\mathsf T}$ and
\[
 P^2=E_\lambda G_\lambda^{-1}(E_\lambda^{\mathsf T}E_\lambda)G_\lambda^{-1}E_\lambda^{\mathsf T}=P,
\]
$P$ is an orthogonal projection. It follows that
\[
 \|\eta_T\|_\lambda^2=h_\lambda^2e_T^{\mathsf T}Pe_T\le h_\lambda^2.
\]
Finally, $\eta_T^*G_\lambda v=h_\lambda e_T^{\mathsf T}E_\lambda v$. Thus
\begin{align*}
 \sum_T\eta_T(\eta_T^*G_\lambda v)
 &=h_\lambda^2G_\lambda^{-1}E_\lambda^{\mathsf T}\left(\sum_Te_Te_T^{\mathsf T}\right)E_\lambda v\\
 &=h_\lambda^2G_\lambda^{-1}G_\lambda v=h_\lambda^2v.
\end{align*}
\end{proof}

The bound $|\lambda|!$ in Corollary~\ref{cor:polynomial-denominator} is too large for the restriction at rank $n_m$. We need an estimate that counts only boxes below an initial set of rows. For $0\le p<u$, remove the first $\min(h_c,p)$ boxes from every column of $\lambda$ to obtain a diagram $\lambda^{(p)}$ on $u-p$ rows. For a filling $Q$ of $\lambda^{(p)}$, write $Q^+$ for the filling of $\lambda$ that inserts the first $\min(h_c,p)$ rows into column $c$ and shifts the other row indices by $p$.

\Needspace{10\baselineskip}
\begin{lemma}[Removal of initial rows]\label{lem:leading-rows}
For every filling $Q$ of $\lambda^{(p)}$,
\[
 h_{\lambda^{(p)}}p_{Q^+}\in\mathcal P(\mathcal W_\lambda).
\]
\end{lemma}
\begin{proof}
For $p=0$ use Corollary~\ref{cor:polynomial-denominator}. For $p>0$, put $D_p(Y)=\det Y_{[p],[p]}$, $J=\{p,\ldots,u-1\}$ and let
\[
 Y'=Y_{J,J}-Y_{J,[p]}Y_{[p],[p]}^{-1}Y_{[p],J},\qquad
 D(Y)=\prod_c D_{\min(h_c,p)}(Y).
\]
We use $D_0=1$ and first work over the rational function field of $Y$. The block determinant formula gives
\begin{equation}\label{eq:leading-product}
 p_{Q^+}(Y)=D(Y)p_Q(Y').
\end{equation}
For a square array $Z$ on $u-p$ rows, put $\widetilde Z=\operatorname{diag}(I_p,Z)$. The same block determinant formula gives
\begin{equation}\label{eq:leading-kernel}
 K_\lambda(Y,\widetilde Z)=D(Y)K_{\lambda^{(p)}}(Y',Z).
\end{equation}
The minors of $\widetilde Z$ vanish unless the rows of each column of a filling contain the first $\min(h_c,p)$ rows. Moreover $p_{Q^+}(\widetilde Z)=p_Q(Z)$. Define the integral coordinate inclusion $J_0$ by $J_0 e_Q=e_{Q^+}$ on the filling-indexed coordinate spaces. We then have
\[
 E_\lambda\operatorname{ev}_{\widetilde Z}=J_0 E_{\lambda^{(p)}}\operatorname{ev}_Z.
\]
The integral matrix $A_0=\Pi_\lambda J_0 E_{\lambda^{(p)}}$ satisfies $A_0\operatorname{ev}_Z=\operatorname{ev}_{\widetilde Z}$. By \eqref{eq:leading-kernel} and Lemma~\ref{lem:polynomial-kernel}, the equality
\[
 \mathcal P(A_0v)(Y)=D(Y)\mathcal P^{(p)}(v)(Y')
\]
holds for $v=\operatorname{ev}_Z$, where $\mathcal P^{(p)}$ denotes the map \eqref{eq:associated-polynomial} for the truncated diagram. The evaluation vectors span, so the equality holds for every $v$. Corollary~\ref{cor:polynomial-denominator} gives an integral $v$ with $\mathcal P^{(p)}(v)=h_{\lambda^{(p)}}p_Q$. Equation~\eqref{eq:leading-product} now gives the claim with the integral vector $A_0v$. The equality over the rational function field gives an equality of polynomials because both final expressions are polynomials.
\end{proof}

We next construct the branching map. Start with a diagram $\lambda$ on $u+1$ rows, the last row with label $*$. Divide its labelled columns into a family $\Gamma$ of columns from which we remove one box and a family $\mathcal K$ of columns that keep their height. Every column of $\Gamma$ has positive height. Let $\mu$ have column heights $h_c-1$ for $c\in\Gamma$ and $h_c$ for $c\in\mathcal K$, on $u$ rows. Suppose $1\le q\le u$, that every column of $\mathcal K$ of positive height has height at least $q$, and that no column of $\mathcal K$ has height $u$. Put $p=q-1$ and $c_B=h_{\mu^{(p)}}$. For a square array $X$ on $u$ rows and an array $Z$ on $u+1$ rows, let $Z_0$ denote the first $u$ rows of $Z$. Form the array $M(X,Z)$ with rows $Z_*$ and $X^{\mathsf T}Z_0$, in that order, and put
\begin{equation}\label{eq:branch-kernel}
 K_B(X,Z)=\prod_{c\in\Gamma}\det M(X,Z)_{(*,0,\ldots,h_c-2),[h_c]}
            \prod_{c\in\mathcal K}\det (X^{\mathsf T}Z_0)_{[h_c],[h_c]}.
\end{equation}
Here the label $*$ refers to the first row of $M$; the other labels refer to the rows of $X^{\mathsf T}Z_0$. We use the empty determinant convention throughout.

For each $T\in\mathcal F_\lambda$, let $m_T(X)=0$ unless all columns of $\Gamma$ contain $*$ and all columns of $\mathcal K$ omit $*$. In the latter case remove $*$ from the columns of $\Gamma$ to obtain a filling $T^-$ of $\mu$, and define $m_T(X)=\epsilon_T p_{T^-}(X)$, with the sign $\epsilon_T$ from sorting the rows $(*,S)$ into their order in $T$ in each column of $\Gamma$. Cauchy--Binet in \eqref{eq:branch-kernel} gives
\begin{equation}\label{eq:branch-expansion}
 K_B(X,Z)=\sum_T m_T(X)p_T(Z),\qquad
 \sum_T m_T(X)m_T(X')=K_\mu(X,X').
\end{equation}
Indeed, for $c\in\Gamma$ the individual factor expands as
\[
 \sum_{\substack{S\subset [u]\\|S|=h_c-1}}
 \det X_{S,[h_c-1]}\det Z_{(*,S),[h_c]},
\]
whereas for $c\in\mathcal K$ the factor expands as
\[
 \sum_{\substack{S\subset [u]\\|S|=h_c}}\det X_{S,[h_c]}\det Z_{S,[h_c]}.
\]
Multiply these factors to obtain the first identity. Removal of $*$ gives a bijection between the fillings with $m_T\ne0$ and $\mathcal F_\mu$. Hence
\[
 \sum_Tm_T(X)m_T(X')=\sum_{Q\in\mathcal F_\mu}p_Q(X)p_Q(X')=K_\mu(X,X').
\]

Since $G_\mu$ is invertible, a unique rational matrix $B_0$ satisfies
\begin{equation}\label{eq:branch-map}
 \mathcal P_\mu(B_0v)(X)=c_B\sum_T m_T(X)(E_\lambda v)_T.
\end{equation}
Here $\mathcal P_\mu$ denotes the polynomial map in \eqref{eq:associated-polynomial}, with the subscript indicating the diagram. In particular $\mathcal P_\mu(B_0\operatorname{ev}_Z)=c_B K_B(\cdot,Z)$.

\begin{theorem}[Integral branching]\label{thm:integral-branching}
The matrix $B_0$ is integral and nonzero. For $g\in\operatorname{GL}_u$, $s\ne0$ and $e\in\Z$,
\[
 B_0 R_{\lambda,e}(\operatorname{diag}(g,s))=s^{|\Gamma|+e} R_{\mu,e}(g)B_0,
 \qquad \|B_0 v\|_\mu\le c_B\|v\|_\lambda.
\]
\end{theorem}
\begin{proof}
First prove integrality. In an array $W$ on $u$ rows define
\[
 P(W)=\prod_{c\in\Gamma}\det W_{\{1,\ldots,h_c-1\},[h_c-1]}
      \prod_{c\in\mathcal K}\det W_{[h_c],[h_c]}.
\]
The permutation of the first $p+1$ rows that sends $1,\ldots,p$ to $0,\ldots,p-1$ and $0$ to $p$ takes the row sets of this filling to sets containing the first $\min(h'_c,p)$ rows, where $h'_c$ is the height of column $c$ of $\mu$. Indeed every positive-height column of $\mathcal K$ has height at least $p+1$, and the column of $\Gamma$ contains $1,\ldots,h'_c$. Lemma~\ref{lem:leading-rows} and the integral substitution identity of Corollary~\ref{cor:weyl-adjoint} therefore give a vector $v_0\in\mathcal W_\mu$ with $\mathcal P_\mu(v_0)=c_B P$.

Take $Z$ to have indeterminate entries, let $a=Z_{*,0}$ and use the upper triangular $(u+1)\times(u+1)$ matrix $\beta$ whose diagonal entries equal $a$, whose $(0,j)$ entry for $j>0$ equals $-Z_{*,j}$, and whose other entries equal zero. The row $*$ of $Z\beta$ equals $(a^2,0,\ldots,0)$. Put $Z'=Z\beta$ and let $g_0$ denote the square $u\times u$ block of its first $u$ rows and columns. Equation~\eqref{eq:column-character} gives
\[
 K_B(X,Z')=a^{|\lambda|}K_B(X,Z).
\]
Expand the factors for $\Gamma$ along the row $*$ in \eqref{eq:branch-kernel}. This gives
\begin{equation}\label{eq:branch-polynomial-clearing}
 c_B a^{|\lambda|}K_B(X,Z)=a^{2|\Gamma|}\mathcal P_\mu(v_0)(g_0^{\mathsf T}X)
 =\mathcal P_\mu\bigl(a^{2|\Gamma|} S_\mu(g_0)v_0\bigr)(X).
\end{equation}
The vector inside the final polynomial map belongs to $\mathcal W_\mu\otimes\Z[Z]$. Write
\[
 c_BK_B(X,Z)=\sum_\alpha C_\alpha(X) Z^\alpha
 =\sum_U p_U(Z)\mathcal P_\mu(B_0e_U)(X).
\]
Since $a^{|\lambda|}$ is a monomial, coefficient comparison in \eqref{eq:branch-polynomial-clearing} gives $C_\alpha\in\mathcal P_\mu(\mathcal W_\mu)$ for every $\alpha$.

Let $D_{\alpha U}=[Z^\alpha]p_U(Z)$ and choose an integral left inverse $D^-$, using the straightening theorem. Then
\[
 C_\alpha=\sum_U D_{\alpha U}\mathcal P_\mu(B_0e_U),\qquad
 \mathcal P_\mu(B_0e_U)=\sum_\alpha D^-_{U\alpha}C_\alpha.
\]
Injectivity of $\mathcal P_\mu$ now gives $B_0e_U\in\mathcal W_\mu$.

For nonvanishing, specialize $Z=Z^{(0)}$ with $Z^{(0)}_{*,0}=1$, $Z^{(0)}_{*,j}=0$ for $j>0$ and $Z^{(0)}_{ij}=\delta_{ij}$ for $0\le i,j<u$. Then
\[
 K_B(X,Z^{(0)})=P(X),\qquad
 \mathcal P_\mu(B_0\operatorname{ev}_{Z^{(0)}})=c_B P(X).
\]
The polynomial $P$ is a product of nonzero generic minors, so $B_0\ne0$.

For equivariance, direct substitution in \eqref{eq:branch-kernel} gives
\[
 K_B(X,\operatorname{diag}(g,s)Z)=s^{|\Gamma|}K_B(g^{\mathsf T}X,Z).
\]
For $A=\operatorname{diag}(g,s)$, \eqref{eq:branch-map} and Corollary~\ref{cor:weyl-adjoint} give
\begin{align*}
 \mathcal P_\mu(B_0 S_\lambda(A)\operatorname{ev}_Z)(X)
 &=c_B K_B(X,AZ)\\
 &=s^{|\Gamma|}c_B K_B(g^{\mathsf T}X,Z)\\
 &=s^{|\Gamma|}\mathcal P_\mu(S_\mu(g)B_0\operatorname{ev}_Z)(X).
\end{align*}
Injectivity of $\mathcal P_\mu$ and the spanning property of evaluation vectors give $B_0S_\lambda(A)=s^{|\Gamma|}S_\mu(g)B_0$. Since $\det A=s\det g$,
\[
 B_0 R_{\lambda,e}(A)=s^{|\Gamma|+e}R_{\mu,e}(g)B_0.
\]

Finally, \eqref{eq:branch-expansion} shows that $\operatorname{ev}_X\mapsto (m_T(X))_T$ extends to a linear isometry $J_B$ from the Hermitian space with Gram matrix $G_\mu$ into the Euclidean filling-coordinate space $\C^{\mathcal F_\lambda}$. To verify well-definedness, any linear combination of evaluation vectors of norm zero gives a linear combination of the corresponding $m(X)$ of norm zero by the second identity of \eqref{eq:branch-expansion}. The first identity and \eqref{eq:branch-map} give
\[
 \langle\operatorname{ev}_X,B_0v\rangle_\mu=c_B\langle J_B\operatorname{ev}_X,E_\lambda v\rangle_2.
\]
The spanning property implies $B_0=c_B J_B^*E_\lambda$. Since $J_B$ and $E_\lambda$ are isometries, $\|B_0v\|_\mu\le c_B\|v\|_\lambda$.
\end{proof}

Corollary~\ref{cor:polynomial-denominator} gives the estimate
\begin{equation}\label{eq:branch-cost}
 1\le c_B\le b_B!,\qquad b_B=\sum_{h\ge q}h\mu(h).
\end{equation}
The size estimate uses only the truncated diagram:
\[
 |\mu^{(p)}|=\sum_{h>p}(h-p)\mu(h)\le\sum_{h\ge q}h\mu(h)=b_B.
\]
For the uniqueness of the branching map, write $h'_c=h_c-\one_{\{c\in\Gamma\}}$. Then the row lengths satisfy, for $0\le i<u$,
\[
 \lambda_{i+1}=\sum_{c\in\mathcal C_\lambda}\one_{\{h_c>i+1\}}
 \le\sum_{c\in\mathcal C_\lambda}\one_{\{h'_c>i\}}=\mu_i
 \le\lambda_i.
\]
Adding $e$ to each term gives the interlacing inequalities for the highest weights of $R_{\lambda,e}$ and $R_{\mu,e}$. The classical multiplicity-one branching rule for the complex groups $\operatorname{GL}_{u+1}\supset\operatorname{GL}_u$ \cite{GW} applies to these finite-dimensional irreducible highest-weight representations. It gives
\[
 \dim_\C\operatorname{Hom}_{\operatorname{GL}_u}(R_{\lambda,e}|_{\operatorname{GL}_u},R_{\mu,e})=1.
\]
Thus $B_0$ spans the space of maps with the stated equivariance. The branching rule gives uniqueness over $\C$; Theorem~\ref{thm:integral-branching} gives the integral map and its norm.

\subsection{The estimate at the terminal rank}\label{sec:terminal-branching}

Use the parameters of \eqref{eq:rank-parameters}, and put $u=n_m-1$. We will apply Theorem~\ref{thm:integral-branching} to a positive definite Hermitian space $X_m=E^{n_m}$ with its standard form and the subspace $Y_m=E^{n_m-1}$ of vectors whose last coordinate vanishes. At each $\tau\in\Phi$, write $\lambda_\tau$ for the diagram of the weight on $X_m$ and $e_\tau$ for its determinant exponent. For clarity we state the numerical requirements on the weights at this application. The theta-chain application requires these conditions for the weights of its kernels.

For $1\le h<n_m$, the number of columns that retain height $h$ is
\begin{equation}\label{eq:terminal-kept}
 K(h)=\begin{cases}
 (\Delta-t_0-1)/2,& h\ge k,\ h\equiv k\pmod{t_0+1},\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
The remaining $\lambda_\tau(h)-K(h)$ columns lose one box. We need $0\le K(h)\le\lambda_\tau(h)$ for every $h$. Since $r$ and $t_0$ are odd and $\Delta=2r^8$, the nonzero value in \eqref{eq:terminal-kept} is a positive integer. Moreover $K(n_m-1)=0$ by the congruence in \eqref{eq:terminal-kept}. The diagram on $Y_m$ has column counts
\begin{equation}\label{eq:terminal-mu}
 \mu_\tau(h)=K(h)+\lambda_\tau(h+1)-K(h+1)\qquad(1\le h<u).
\end{equation}
For the numerical estimate we use the terminal bounds and branch exponents
\begin{equation}\label{eq:terminal-weight-conditions}
 \mu_\tau(h)\le\Delta\quad(h\ge k),\qquad
 n_\tau=e_\tau+\sum_{h=1}^{n_m-1}(\lambda_\tau(h)-K(h))=a_\tau-m\Delta/2.
\end{equation}
The notation $n_\tau$ denotes the exponent for the last line, not the rank $n_j$ of a stage. For these terminal diagrams we also write $b_\tau=n_\tau$ for this branching exponent. In particular \eqref{eq:terminal-weight-conditions} gives $\sum_{\tau\in\Phi} n_\tau=|A|a-fm\Delta/2$.

At each complex place use the map of Theorem~\ref{thm:integral-branching} with $q=k$, and write $\mathcal B$ for the tensor product of these integral matrices. Denote by $\|\cdot\|_X$ and $\|\cdot\|_Y$ the two tensor product Gram norms. From \eqref{eq:branch-cost} and \eqref{eq:terminal-weight-conditions}, the sum of the counts $b_B$ over $\Phi$ is at most
\[
 T_0=f n_m^2\Delta.
\]
Lemma~\ref{lem:scale-bounds} gives
\[
 T_0=f n_m^2\Delta\le x^{12}(72x^{11/2})^2(2\cdot3^8x^{40})=O(x^{63}).
\]
Hence $2T_0\log T_0\le x^{70}$ for sufficiently large $x$. At each $\tau$, let $b_{B,\tau}$ denote the count in \eqref{eq:branch-cost}. The norm bound of Theorem~\ref{thm:integral-branching} gives
\begin{align*}
 \|\mathcal B\|_{\rm op}^2
 &\le \prod_{\tau\in\Phi}(b_{B,\tau}!)^2
 \le \left(\left(\sum_{\tau\in\Phi} b_{B,\tau}\right)!\right)^2\\
 &\le (T_0!)^2\le e^{2T_0\log T_0}\le e^{x^{70}}.
\end{align*}

Take the element $\pi_N\in\mathcal O_E$ of Proposition~\ref{prop:level-N}, and define
\begin{equation}\label{eq:terminal-restriction}
 c_N=\prod_{\tau\in\Phi}\tau(\overline{\pi_N})^{n_\tau},\qquad
 (\operatorname{Res}\phi)(h)=c_N^{-1}\mathcal B\phi(\operatorname{diag}(h,1)).
\end{equation}
Here $\phi$ is a function with values in the representation on $X_m$ and $h$ belongs to the finite adelic unitary group of $Y_m$. Every embedding of the CM field $E$ commutes with complex conjugation. Therefore $|\sigma(\tau(\bar\pi_N))|^2=N$ for every $\sigma\in\operatorname{Aut}(\C)$, including automorphisms that act nontrivially on $K$. It follows that
\begin{equation}\label{eq:terminal-scalar}
 |\sigma(c_N^{-1})|^2=N^{-\sum_{\tau\in\Phi} n_\tau}.
\end{equation}

\begin{proposition}[Restriction bound]\label{prop:terminal-restriction}
For the diagrams satisfying \eqref{eq:terminal-kept}--\eqref{eq:terminal-weight-conditions},
\[
 \|\sigma((\operatorname{Res}\phi)(h))\|_Y^2
 \le e^{x^{70}}N^{-\sum_{\tau\in\Phi} n_\tau}\|\sigma(\phi(\operatorname{diag}(h,1)))\|_X^2
\]
for every $h$ and $\sigma\in\operatorname{Aut}(\C)$.
\end{proposition}
\begin{proof}
The integral entries of $\mathcal B$ give
\[
 \sigma((\operatorname{Res}\phi)(h))=\sigma(c_N^{-1})\mathcal B\sigma(\phi(\operatorname{diag}(h,1))).
\]
The norm bound for $\mathcal B$ and \eqref{eq:terminal-scalar} now give the assertion.
\end{proof}

For later use we record the numerical effect of Proposition~\ref{prop:terminal-restriction} on a finite sum of products of linear maps. Let $\mathcal J$ be a finite set with $|\mathcal J|\le e^{mx^{30}}$ and $\mathcal D$ a finite set of translation parameters with complex coefficients $\Psi(t)$ satisfying $\sum_{t\in\mathcal D}|\sigma\Psi(t)|\le e^{x^{60}}$ for all $\sigma$. For each $(\mathbf j,t)$ choose an initial vector $v_{\mathbf j,t}$ with squared conjugate norms at most $e^{B_s}$ and a sequence of $m$ linear maps $T_i(\mathbf j,t)$ between the successive weight spaces. Suppose nonnegative real numbers $R_i$ satisfy
\begin{equation}\label{eq:chain-norm-inputs}
 \|\sigma(T_i(\mathbf j,t))\|_{\mathrm{op}}\le e^{x^{50}+R_i/2},\qquad
 \sum_{i=0}^{m-1}R_i\le c_s+\tfrac12faL^3.
\end{equation}
The operator norms use the respective Gram matrices. Put
\[
 v=\sum_{\mathbf j\in\mathcal J}\sum_{t\in\mathcal D}\Psi(t)\,T_{m-1}(\mathbf j,t)\cdots T_0(\mathbf j,t)v_{\mathbf j,t}.
\]
The following estimate assumes \eqref{eq:chain-norm-inputs}, the two stated bounds on the finite sums and the terminal representation. An application to theta kernels requires these same bounds.

\begin{proposition}\label{prop:restricted-sum}
Under the preceding assumptions, for sufficiently large $x$,
\[
 \|\sigma(c_N^{-1}\mathcal B v)\|_Y^2\le
 \exp\left(B_s+\Main-m\R+2\sum_p\operatorname{gain}(p)\log p+faL^3\right).
\]
\end{proposition}
\begin{proof}
The triangle inequality and \eqref{eq:chain-norm-inputs} give
\[
 \|\sigma v\|_X\le\exp\left(mx^{30}+x^{60}+mx^{50}+\tfrac12\sum_{i=0}^{m-1} R_i+\tfrac12 B_s\right).
\]
Multiply the squared bound by $e^{x^{70}}N^{-\sum_{\tau\in\Phi} n_\tau}$. By \eqref{eq:terminal-weight-conditions} and Proposition~\ref{prop:level-compensation}, the logarithm of the bound is at most
\begin{align*}
 &B_s+\Main-m\R+2\sum_p\operatorname{gain}(p)\log p+\tfrac12faL^3\\
 &\qquad+x^{70}+fm(\Delta/2)\log N+2(mx^{30}+x^{60}+mx^{50})+32faL.
\end{align*}
Proposition~\ref{prop:level-N} gives $\log N\le25mL$. The bounds of Lemma~\ref{lem:scale-bounds} show that $fm\Delta\log N=O(x^{53}L)$, while $b\ge e^{x^\varepsilon}$ and $a=xb$. Every polynomial term in the second line is $o(faL^3)$, and $32faL=o(faL^3)$. Consequently the second line is at most $faL^3/2$ for large $x$.
\end{proof}

\subsection{Integral pairings for definite unitary groups}\label{sec:integral-petersson}

We now specify the coordinate conventions that give \eqref{eq:paired-module-integrality}. Let $F=E^+$ denote the maximal totally real subfield of the CM field $E$, and let $U_u$ denote the unitary group of the form $\bar v^{\mathsf T}w$ on $E^u$. Thus $g\in U_u(F)$ satisfies $\bar g^{\mathsf T}g=I_u$. Write $\mathbb A_{F,f}$ for the finite adeles of $F$ and $\widehat{\mathcal O}_E=\prod_{w<\infty}\mathcal O_{E_w}$. Let $\mathcal U$ be an open compact subgroup of $U_u(\mathbb A_{F,f})$ consisting of integral matrices with integral inverses at every finite place. Consider the double coset space
\[
 \mathcal C_\mathcal U=U_u(F)\backslash U_u(\mathbb A_{F,f})/\mathcal U.
\]
We recall a proof of finiteness. First take the full integral level. A finite adelic point $g$ gives the lattice $L_g=E^u\cap g\widehat{\mathcal O}_E^u$, with trace form $t(v,w)=\operatorname{Tr}_{E/\Q}(\bar v^{\mathsf T}w)$. The completions of $L_g$ are $g_w\mathcal O_{E_w}^u$, so $t$ is integral on $L_g$. At each rational prime the unitary action gives an isometry of the local trace lattice with the trace lattice of $\mathcal O_E^u$. Thus every trace Gram determinant has the same prime valuations as that of $\mathcal O_E^u$. Positivity of the determinants gives equality over $\Q$.

For clarity, let $r_*=u[E:\Q]$ and $d_*>0$ be the common rank and trace Gram determinant. If $\mu_1\le\cdots\le\mu_{r_*}$ are the successive minima for $t(v,v)^{1/2}$, Minkowski's second theorem and integrality give
\[
 1\le\mu_i\le\mu_{r_*}\le\prod_{j=1}^{r_*}\mu_j\le C_{r_*}\sqrt{d_*}.
\]
Choose independent vectors $v_1,\ldots,v_{r_*}\in L_g$ with these bounds on their lengths. The integer Gram matrix $H_*=(t(v_i,v_j))_{1\le i,j\le r_*}$ has entries of absolute value at most $C_{r_*}^2d_*$. If $L'=\sum_{i=1}^{r_*}\Z v_i$, then
\[
 [L_g:L']^2=\frac{\det H_*}{d_*}\le\frac{(C_{r_*}^2d_*)^{r_*}}{d_*}.
\]
Only finitely many matrices $H_*$ and indices $I=[L_g:L']$ can occur. For each, the inclusions $L'\subseteq L_g\subseteq I^{-1}L'$ identify the possible overlattices with subgroups of the finite group $I^{-1}L'/L'$. Hence the trace lattices have finitely many integral isometry classes.

On a fixed trace lattice, multiplication by $\alpha\in\mathcal O_E$ satisfies
\[
 t(\alpha v,\alpha v)
 =\sum_{\tau:E\hookrightarrow\C}|\tau(\alpha)|^2\|\tau(v)\|_2^2
 \le\max_\tau|\tau(\alpha)|^2\,t(v,v).
\]
Only finitely many integral matrices satisfy this operator norm bound in a fixed lattice basis. Apply the argument to a finite set of ring generators of $\mathcal O_E$. We obtain finitely many $\mathcal O_E$-module structures on each trace lattice.

The trace form and the module structure determine the Hermitian form, since
\[
 t(v,\alpha w)=\operatorname{Tr}_{E/\Q}(\alpha\bar v^{\mathsf T}w)
 \qquad(\alpha\in\mathcal O_E)
\]
and the field trace pairing is nondegenerate. Hence there are finitely many $E$-linear unitary equivalence classes of $L_g$. These classes correspond to the double cosets at full integral level. Compactness and openness give finite index for $\mathcal U$ in that level, so the double coset space at level $\mathcal U$ is finite.

Choose representatives $g_a$ for its elements and write
\[
 d_a=\#(U_u(F)\cap g_a\mathcal U g_a^{-1}).
\]
The stabilizer is finite: its rational elements lie in a compact subset of the full adelic group, using definiteness at infinity, and the rational group is discrete there.

For each $\tau\in\Phi$ take a weight $(\lambda_\tau,e_\tau)$ as in \eqref{eq:weight-rep} and put $R=\bigotimes_{\tau\in\Phi}R_{\lambda_\tau,e_\tau}$ and $G=\bigotimes_{\tau\in\Phi}G_{\lambda_\tau}$. In the following convention the action on value vectors at a rational element $\gamma$ is $R((\tau(\bar\gamma))_\tau)$. The use of the conjugate embeddings here fixes the finite-coordinate convention as well. If one uses the embeddings $\tau$ instead, one must change the finite action below to the same embeddings.

A form of this weight and level, with a finite-order character $\chi$ of $\mathcal U$, is a function $\phi:U_u(\mathbb A_{F,f})\to\C^{\mathcal S}$ satisfying
\begin{equation}\label{eq:form-equivariance}
 \phi(\gamma gk)=R((\tau(\bar\gamma))_\tau)\phi(g)\chi(k)
 \quad(\gamma\in U_u(F),\ k\in\mathcal U).
\end{equation}
Here $\mathcal S=\prod_{\tau\in\Phi}\mathcal S_{\lambda_\tau}$. We call a form algebraic if its values at the class representatives have algebraic coordinates. Because the representation is unitary on the rational group and $\chi$ has absolute value one, the Hermitian product
\begin{equation}\label{eq:definite-petersson}
 \langle\phi,\psi\rangle=\sum_{a\in\mathcal C_\mathcal U}\frac{\phi(g_a)^*G\psi(g_a)}{d_a}
\end{equation}
for two forms of the same weight and character does not depend on the representatives. Equation~\eqref{eq:definite-petersson} fixes the normalization of the Petersson pairing throughout the definite case. We do not insert an additional volume of the level. The rational matrix on the direct sum of value spaces is $\operatorname{diag}(d_a^{-1}G)_a$.

Let $\iota\in\mathscr I$ lie above $\ell$. Each embedding $\iota\circ\tau\circ c_E:E\to\C_\ell$, with $c_E$ denoting conjugation on $E$, extends continuously to a homomorphism $E\otimes_\Q\Q_\ell\to\C_\ell$ through one of the finite completions of $E$. Write $\lambda_{\tau,\iota}$ for this homomorphism, and for a finite adelic point $g$ put
\[
 A_\iota(g)=(\lambda_{\tau,\iota}(g_\ell))_{\tau\in\Phi},
\]
where $g_\ell$ denotes its component in matrices over $E\otimes_\Q\Q_\ell$. We use the supremum norm of the coordinates over $\C_\ell$. A value $v$ at $g$ is integral at $\iota$ if every coordinate of
\begin{equation}\label{eq:transported-value}
 R(A_\iota(g^{-1}))\iota(v)
\end{equation}
belongs to the valuation ring of $\C_\ell$. A form is integral at $\iota$ if it satisfies this condition at every finite adelic point. This definition uses the inverse of the finite matrix and the full Weyl value lattice, not a lattice of monomial coefficients.

\begin{lemma}\label{lem:paired-definite}
If $v$ and $w$ at $g$ are integral at $\bar\iota$ and $\iota$, respectively, then $|v^*Gw|_\iota\le1$.
\end{lemma}
\begin{proof}
For every $\tau$, the equality $c_0\tau=\tau c_E$ gives $\lambda_{\tau,\bar\iota}\circ c_E=\lambda_{\tau,\iota}$ on $E$, hence on the corresponding finite algebra by continuity. The unitary equation then gives $A_{\bar\iota}(g^{-1})=A_\iota(g)^{\mathsf T}$, where transposition acts on each component. Put $A=A_\iota(g)$,
\[
 v'=R(A^{\mathsf T})\iota(\bar v),\qquad w'=R(A^{-1})\iota(w).
\]
The two vectors have integral coordinates by \eqref{eq:transported-value}. Corollary~\ref{cor:weyl-adjoint} and \eqref{eq:weight-rep} give
\[
 R(A^{\mathsf T})^{\mathsf T}GR(A^{-1})=G.
\]
Consequently
\[
 (v')^{\mathsf T}Gw'=\iota(\bar v)^{\mathsf T}G\iota(w)=\iota(v^*Gw).
\]
Since $G$ is integral, the left side belongs to the valuation ring of $\C_\ell$.
\end{proof}

In particular, if an integer $J_\mathcal U$ is a common multiple of the stabilizer orders $d_a$, then $J_\mathcal U\langle\phi,\psi\rangle$ belongs to $\mathcal O_\iota$ for forms integral at $\bar\iota$ and $\iota$. If no stabilizer has order greater than one, then $J_\mathcal U=1$ suffices.

\begin{lemma}\label{lem:finite-coordinate-max}
For a form satisfying \eqref{eq:form-equivariance}, the supremum over $g$ of the norm of \eqref{eq:transported-value} equals its maximum over the representatives $g_a$. If the form is nonzero, a complex scalar multiple has maximum one.
\end{lemma}
\begin{proof}
Write $g=\gamma g_a k$. Equation~\eqref{eq:form-equivariance} gives
\begin{align*}
 R(A_\iota(g^{-1}))\iota(\phi(g))
 &=R(A_\iota(k^{-1}g_a^{-1}\gamma^{-1}))
 R(A_\iota(\gamma))\iota(\phi(g_a))\iota(\chi(k))\\
 &=\iota(\chi(k))R(A_\iota(k^{-1}))
 R(A_\iota(g_a^{-1}))\iota(\phi(g_a)).
\end{align*}
Both $R(A_\iota(k^{-1}))$ and its inverse have integral entries by \eqref{eq:weight-rep}. They preserve the supremum norm, and $|\iota(\chi(k))|_\ell=1$. Thus the transported norm is constant on each double coset.

A nonzero form has a nonzero representative value. Every nonzero element of $\C_\ell$ has absolute value in $\ell^{\Q}$: a sufficiently close approximant in $\overline\Q_\ell$ has the same absolute value. Hence the maximum equals $\ell^{a_0/b_0}$ for integers $a_0$ and $b_0>0$. Choose $c\in\C^\times$ with $c^{b_0}=\ell^{a_0}$. Then
\[
 |c|_\iota\ell^{a_0/b_0}=\ell^{-a_0/b_0}\ell^{a_0/b_0}=1.
\]
\end{proof}

\begin{lemma}[Trivial stabilizers]\label{lem:free-level}
Suppose $\mathcal U$ imposes principal congruence conditions at finite places of two distinct rational residue characteristics. Then $d_a=1$ for all $a$.
\end{lemma}
\begin{proof}
The finite group $H_a=U_u(F)\cap g_a\mathcal U g_a^{-1}$ embeds, after conjugation by $g_{a,w}^{-1}$, into the principal congruence group at either chosen place $w$. Write
\[
 K_j(w)=1+\mathfrak p_w^jM_u(\mathcal O_{E_w})\quad(j\ge1),
 \qquad \bigcap_{j\ge1}K_j(w)=\{I_u\}.
\]
Put $k_w=\mathcal O_{E_w}/\mathfrak p_w$. If $\mathfrak p_w=(\varpi_w)$, multiplication modulo $\mathfrak p_w^{j+1}$ gives
\[
 (I_u+\varpi_w^jA)(I_u+\varpi_w^jB)
 \equiv I_u+\varpi_w^j(A+B)\pmod{\mathfrak p_w^{j+1}},
 \qquad K_j(w)/K_{j+1}(w)\simeq(M_u(k_w),+).
\]
Every quotient has order a power of the residue characteristic $p_w$. Finiteness of $H_a$ and the trivial intersection give some $J$ for which $H_a$ injects into $K_1(w)/K_J(w)$; hence $|H_a|$ is a power of $p_w$. Applying this same argument at the two chosen places makes $|H_a|$ a power of two distinct primes, so $d_a=|H_a|=1$.
\end{proof}

At levels with the two principal congruence conditions, \eqref{eq:definite-petersson} has rational coordinate matrix $I_{\mathcal C_\mathcal U}\otimes G$. Lemma~\ref{lem:paired-definite} establishes \eqref{eq:paired-module-integrality} for the integral modules of these definite spaces. In particular the two distinct primes $p_0,p_1$ of Proposition~\ref{prop:level-pair} allow such a choice of level; the pairing application requires the principal conditions at both primes for every space and twist involved.

For a nonstandard realization, let $L_1,L_2$ denote its integral modules at $\bar\iota,\iota$, with the first coordinates already conjugate. Let $L_{\rm std}$ denote the standard integral Weyl value module. Suppose the coordinate maps $T_1,T_2$ satisfy
\[
 T_1L_1\subseteq L_{\rm std},\qquad T_2L_2\subseteq L_{\rm std},
\]
and the matrix of the bilinear mixed pairing equals $T_1^{\mathsf T}GT_2$. Then for $u\in L_1$, $v\in L_2$,
\[
 u^{\mathsf T}(T_1^{\mathsf T}GT_2)v=(T_1u)^{\mathsf T}G(T_2v)\in\mathcal O_{\C_\ell}.
\]
If $T_j^{-1}L_{\rm std}\subseteq L_j$ also holds, then $T_jL_j=L_{\rm std}$ for $j=1,2$. A scalar $\lambda$ in the pairing changes its valuation by $v_\ell(\lambda)$ whenever the pairing is nonzero. An application to a nonstandard realization therefore requires verification of its coordinate maps and full pairing matrices.

\section{Complex multiplication and theta kernels}\label{sec:cm-kernels}

The finite estimates concern coefficients of the same theta kernels that enter the archimedean norm calculation. To compare them, we first construct an elliptic theta function with integral normalized torsion values and controlled derivatives. We then use the trace pairing on the CM field $E$ to express higher-dimensional theta sections as products of these elliptic sections. The choice of the marked point matters both for good reduction at two and for the semicharacter of the products.

\subsection{The marked CM curve}\label{sec:cm-curve}
At a finite embedding over $p$, write $\mathcal O_p$ for the valuation ring of $\C_p$, with $v(p)=1$. Let $\omega=(1+\sqrt{-d})/2$ and $\Lambda=\Omega_0\mathcal O_K$. Choose a point $t$ of order two on $\C/\Lambda$ such that $\omega t$ and $\bar\omega t$ are nonzero. Scale $\Lambda$ so that $\wp''(t)=2$. Choose $A_{\rm CM}$ with $A_{\rm CM}^2=12\wp(t)$ and write $A_c=A_{\rm CM}$ in this section. Put
\[
 X(z)=\wp(z+t)-\wp(t),\qquad
 Y(z)=\tfrac12(\wp'(z+t)-A_c X(z)).
\]
Put $e_0=\wp(t)$ and write the Weierstrass equation as $\wp'^2=4\wp^3-g_2\wp-g_3$. Since $\wp'(t)=0$ and $\wp''(t)=2$,
\[
 4e_0^3-g_2e_0-g_3=0,\qquad 6e_0^2-g_2/2=2.
\]
Substitute $\wp(z+t)=X+e_0$ and $\wp'(z+t)=2Y+A_c X$:
\begin{align*}
 (2Y+A_cX)^2
 &=4(X+e_0)^3-g_2(X+e_0)-g_3\\
 &=4X^3+12e_0X^2+4X.
\end{align*}
As $A_c^2=12e_0$, the equation becomes $Y^2+A_cXY=X^3+X$. Differentiation, using $X'=2Y+A_cX$ and $\wp''(z+t)=6(X+e_0)^2-g_2/2$, gives

\begin{equation}\label{eq:marked-cubic}
 Y^2+A_c XY=X^3+X,\qquad
 X'=2Y+A_c X,\quad Y'=1+3X^2-A_c Y.
\end{equation}
In particular, $X=z^2+O(z^4)$ and $Y=z+O(z^2)$. The point $z=0$ corresponds to $(0,0)$, and the point $z=t$ corresponds to the origin of the elliptic curve at infinity.

\begin{theorem}\label{thm:marked-good}
The coefficient $A_c$ is an algebraic integer and $A_c^4-64$ is an algebraic unit.
\end{theorem}
\begin{proof}
The invariants of \eqref{eq:marked-cubic} are $c_4=A_c^4-48$ and $\Delta=A_c^4-64$. The theorem on singular moduli gives an integral $j$-invariant \cite[Ch.~II]{SilvermanAdvanced}. Thus the monic equation
\[
 (A_c^4-48)^3-j(A_c^4-64)=0
\]
proves integrality of $A_c$.

Fix a finite place of residue characteristic $p$. The potential good reduction criterion \cite[Ch.~VII, \S5]{SilvermanArithmetic} gives a good elliptic model over a finite extension. Enlarge the field to contain the two-torsion and the CM endomorphisms. The N\'eron mapping property extends these endomorphisms to the model. The formal endomorphism $[a]$, for $a\in\mathcal O_K$, has linear term $a$ at the chosen embedding. If $a$ is a local unit, the formal inverse function theorem excludes nonzero points of $\ker[a]$ from the kernel of reduction.

For $p\ne2$, the multiplication-by-two series has unit linear term, so the kernel of reduction contains no nonzero point of order two. For $p=2$, use the isomorphism $\mathcal O_K/2\mathcal O_K\cong\mathbb F_2\times\mathbb F_2$. Since $d\equiv7\pmod8$, the polynomial $X^2-X+(1+d)/4$ of $\omega$ reduces to $X(X-1)$ modulo $2$. On the free rank-one $\mathcal O_K/2\mathcal O_K$-module of two-torsion points, $\omega$ and $\bar\omega=1-\omega$ act as the two complementary idempotents. The choice $\omega t\ne0$, $\bar\omega t\ne0$ therefore gives a nonzero component at each of the two places above $2$. Choose $a\in\mathcal O_K$ with residues $(1,0)$, the first component corresponding to the chosen local embedding. We have
\[
 (1-a)t\ne0,\qquad a(1-a)\in2\mathcal O_K,\qquad [a]((1-a)t)=0.
\]
The local unit $a$ gives an invertible formal series at the origin, so $\ker[a]\cap\ker(\mathrm{red})=\{0\}$. If $\mathrm{red}(t)=0$, then $\mathrm{red}((1-a)t)=0$, contradicting the first two displayed conditions. Thus $t$ has nonzero reduction at every place.

Choose an integral Weierstrass equation with unit discriminant,
\[
 y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6.
\]
The point $t$ reduces to a point other than the origin at infinity, so it has integral affine coordinates $(x_t,y_t)$. Substitute $x=x_t+x_1$ and $y=y_t+y_1$ and use new coefficient names $b_i$ for the translated equation. Since $t$ lies on the curve, $b_6=0$. Since $t=-t$, the inverse formula
\[
 -(x_1,y_1)=(x_1,-y_1-b_1x_1-b_3)
\]
at $(0,0)$ gives $b_3=0$. The two partial derivatives of the translated equation at $(0,0)$ are $-b_4$ and $0$. Smoothness of the special fiber forces $b_4\in\mathcal O_p^\times$.

Choose $v$ with $v^4=b_4$. The element $v$ is a unit in a finite extension. Substitution $x_1=v^2X$, $y_1=v^3Y_1$ gives
\[
 Y_1^2+v^{-1}b_1XY_1=X^3+v^{-2}b_2X^2+X.
\]
Put $a'_1=v^{-1}b_1$, $a'_2=v^{-2}b_2$. Choose an integral root $u$ of the monic polynomial $u^2+a'_1u-a'_2$, and substitute $Y_1=Y+uX$. Then
\begin{align*}
 Y^2+(2u+a'_1)XY+(u^2+a'_1u)X^2&=X^3+a'_2X^2+X,\\
 Y^2+BXY&=X^3+X,\qquad B=2u+a'_1.
\end{align*}
Translation and shear preserve the discriminant, and scaling multiplies it by $v^{-12}$, a unit. Thus $B^4-64$ is a unit.

Compare this equation with \eqref{eq:marked-cubic} over the algebraic closure. The admissible Weierstrass change that identifies the two curves preserves the origin and $t=(0,0)$, so it has the form
\[
 x=a_0^2X,\qquad y=a_0^3Y+a_0^2s_0X\qquad(a_0\ne0).
\]
Substitution into $y^2+Bxy=x^3+x$ gives
\[
 Y^2+\frac{2s_0+B}{a_0}XY
  =X^3-\frac{s_0^2+Bs_0}{a_0^2}X^2+a_0^{-4}X.
\]
The coefficient of $X$ in \eqref{eq:marked-cubic} equals one, hence $a_0^4=1$. The discriminant transformation law now gives $A_c^4-64=a_0^{-12}(B^4-64)=B^4-64$. This proves the unit assertion at the chosen place; the argument applies at every finite place.
\end{proof}

Write $H_\Lambda(u,z)=\pi\bar u z/\operatorname{area}(\Lambda)$ and $R_\Lambda=\operatorname{Im}H_\Lambda/\pi$. Let $\sigma_0$ denote the modified sigma function with linear coefficient one and let $\theta$ denote its twisted translate by $t$, with $\theta(0)=1$. For a section $F$ of degree $n$, put
\[
 F[u]=e^{-nH_\Lambda(u,u)/2}F(u).
\]
The divisors of $\sigma_0$ and $\theta$ are $\Lambda$ and $t+\Lambda$, respectively. The sigma addition identity gives $X\theta^2=\sigma_0^2$. The even series $g:=-\log\theta$ at zero satisfies $g''(z)-g''(0)=\wp(z+t)-\wp(t)=X(z)$.

\begin{lemma}\label{lem:cm-multiplier}
The semicharacter of $\theta$ is $\chi(a)=\exp(\pi iR_\Lambda(\bar\omega a,a))$ for $a\in\Lambda$. For $\alpha\in\mathcal O_K$,
$\chi(\alpha a)=\chi(a)^{\alpha\bar\alpha}$.
\end{lemma}
\begin{proof}
Let $\chi_0$ be the semicharacter of $\sigma_0$. Its value is $1$ on $2\Lambda$ and $-1$ on each other class modulo $2\Lambda$. The twisted translation gives
\[
 \chi(a)=\chi_0(a)e^{2\pi iR_\Lambda(t,a)}.
\]
The reductions of $\omega,\bar\omega$ are complementary idempotents on $\Lambda/2\Lambda$. The alternating pairing $R_\Lambda\bmod2$ is nondegenerate there, and $2t$ has nonzero projection to both lines. Thus for a nonzero class $a$ in either line, $R_\Lambda(2t,a)\equiv1\pmod2$ and $\chi(a)=(-1)(-1)=1$. Writing $a=\omega a+\bar\omega a$, the semicharacter identity gives
\begin{align*}
 \chi(a)&=\chi(\omega a)\chi(\bar\omega a)e^{\pi iR_\Lambda(\omega a,\bar\omega a)}\\
 &=e^{\pi iR_\Lambda(\bar\omega a,a)}.
\end{align*}
Here $R_\Lambda$ is integral on $\Lambda$, so the sign of its integer exponent does not affect the exponential. For $\alpha\in\mathcal O_K$ we therefore have
\[
 \chi(\alpha a)=e^{\pi iR_\Lambda(\alpha\bar\omega a,\alpha a)}
 =e^{\pi i\alpha\bar\alpha R_\Lambda(\bar\omega a,a)}=\chi(a)^{\alpha\bar\alpha}.
\]
\end{proof}

Let $G_0=Y\theta^3$ and $W(u)=(\theta[u]^2,\sigma_0[u]^2)$. For two variables define
\[
 D_c(U,V)=((U^2-V^2)^2,UV(4U^2+A_c^2UV+4V^2)).
\]
\begin{lemma}\label{lem:theta-duplication}
For every $u\in\C$,
\begin{align*}
 W(2u)&=D_c(W(u)),\\
 G_0[u]^2+A_c\theta[u]\sigma_0[u]^2G_0[u]
 &=\sigma_0[u]^6+\theta[u]^4\sigma_0[u]^2.
\end{align*}
\end{lemma}
\begin{proof}
The sigma addition formula \cite[\S23.10]{DLMF} in the translated coordinates gives
\[
 \theta(z+w)\theta(z-w)=\theta(z)^2\theta(w)^2-\sigma_0(z)^2\sigma_0(w)^2.
\]
Setting $w=z$ gives $\theta(2z)=\theta(z)^4-\sigma_0(z)^4$. To compute the second coordinate, put $c=\sigma_0[t]\ne0$ and $E_t(z)=H_\Lambda(t,z)+H_\Lambda(t,t)/2$. The definition of the twisted translate and the semicharacter at $2t$ give
\[
 \sigma_0(z+t)=c e^{E_t(z)}\theta(z),\qquad
 c\theta(z+t)=-e^{E_t(z)}\sigma_0(z).
\]
The half-period addition formula $X(z+t)=X(z)^{-1}$ and $X\theta^2=\sigma_0^2$ imply
\[
 X(z+t)=\frac{\sigma_0(z+t)^2}{\theta(z+t)^2}
        =c^4\frac{\theta(z)^2}{\sigma_0(z)^2}=\frac{c^4}{X(z)},\qquad c^4=1.
\]
Apply $\sigma_0(2w)=-\wp'(w)\sigma_0(w)^4$ at $w=z+t$. The multiplier of $\sigma_0$ at $2t$ is $-1$, so
\begin{align*}
 \sigma_0(2z+2t)&=-X'(z)c^4e^{4E_t(z)}\theta(z)^4,\\
 \sigma_0(2z+2t)&=-e^{H_\Lambda(2t,2z)+H_\Lambda(2t,2t)/2}\sigma_0(2z)\\
 &=-e^{4E_t(z)}\sigma_0(2z).
\end{align*}
Division gives $\sigma_0(2z)=X'(z)\theta(z)^4$. From \eqref{eq:marked-cubic},
\begin{align*}
 \sigma_0(2z)^2&=(2Y+A_cX)^2\theta^8\\
 &=X(4X^2+A_c^2X+4)\theta^8\\
 &=\theta^2\sigma_0^2(4\theta^4+A_c^2\theta^2\sigma_0^2+4\sigma_0^4).
\end{align*}
The formula for $\theta(2z)$ and this identity give $D_c$. Multiplication of the cubic by $\theta^6$ gives the identity for $G_0=Y\theta^3$. Since $H_\Lambda(2u,2u)=4H_\Lambda(u,u)$, the normalization at $2u$ agrees with homogeneity of degree four in $W(u)$. Both identities thus hold for the normalized values, including at the zeros of $\theta$ by holomorphy.
\end{proof}

\begin{theorem}\label{thm:torsion-integral}
For $u\in\Q\Lambda$, the values $\theta[u],\sigma_0[u],G_0[u]$ are algebraic integers. At every finite place $\|W(u)\|_\infty=1$. Their complex conjugates under all algebraic embeddings admit a bound depending only on the marked curve.
\end{theorem}
\begin{proof}
The two coordinates of $D_c$ have no common nonzero zero over a field in which $A_c^4-64\ne0$. Indeed the first forces $V=\pm U$, and the second then forces $A_c^2=\pm8$ if $U\ne0$. This argument includes characteristic two.

For torsion $u$, translation by a lattice point multiplies normalized values by roots of unity, with a common factor on the squared coordinates. Consequently some $j>i\ge0$ satisfy $D_c^j(W)=\zeta D_c^i(W)$ for a root of unity $\zeta$. The direction of $W$ is algebraic, since it equals $(1:X(u))$ or $(0:1)$ and $u+t$ is a torsion point on the algebraic curve. Write $W=c_1V$ for a nonzero algebraic pair $V$. Substitution in the iteration identity gives
\[
 c_1^{4^j}D_c^j(V)=\zeta c_1^{4^i}D_c^i(V).
\]
Choose a coordinate $a\in\{1,2\}$ with $(D_c^j(V))_a\ne0$. Then
\[
 c_1^{4^j-4^i}=\zeta\frac{(D_c^i(V))_a}{(D_c^j(V))_a}\in\overline\Q^\times.
\] Thus $W$ and its square roots are algebraic.

At a finite place, choose a coordinate $a$ with $|V_a|=\|V\|_\infty$ and put $V'=V/V_a$. Theorem~\ref{thm:marked-good} implies that the reduction of $D_c(V')$ is nonzero: $V'$ reduces to a nonzero pair and the two reduced polynomials have no common nonzero zero. Their integral coefficients also give $\|D_c(V')\|_\infty\le1$. Hence
\[
 \|D_c(V)\|_\infty=|V_a|^4\|D_c(V')\|_\infty=\|V\|_\infty^4.
\]
The iteration identity now reads $\|W\|_\infty^{4^j}=\|W\|_\infty^{4^i}$, and $W\ne0$ implies $\|W\|_\infty=1$. The monic quadratic of Lemma~\ref{lem:theta-duplication} proves integrality of $G_0[u]$.

For a complex embedding $\eta$, compactness gives
\[
 c_\eta=\min_{\|V\|_\infty=1}\|\eta(D_c)(V)\|_\infty>0.
\]
The iterates of $\eta(W)$ remain bounded, because the iteration identity makes them periodic up to roots of unity after finitely many steps. For $D=\eta(D_c)$ and $V=\eta(W)$, homogeneity gives $\|D(V)\|_\infty\ge c_\eta\|V\|_\infty^4$. Induction yields
\[
 \|D^j(V)\|_\infty\ge c_\eta^{(4^j-1)/3}\|V\|_\infty^{4^j}
 =c_\eta^{-1/3}(c_\eta^{1/3}\|V\|_\infty)^{4^j}.
\]
Boundedness of the iterates therefore forces $\|V\|_\infty\le c_\eta^{-1/3}$. Only finitely many conjugates of $A_c$ occur. The quadratic equation for $G_0[u]$ now gives a uniform bound for its conjugates as well.
\end{proof}

\begin{lemma}\label{lem:theta-interpolation}
Suppose an entire section $F$ of degree $n$ for the marked multiplier has integral normalized torsion values at a finite place. Then
\[
 F=\theta^n(P_0(X)+YP_1(X)),\qquad P_0,P_1\in\mathcal O_p[X],
\]
where the pole orders $2i$ and $2i+3$ of the respective monomials do not exceed $n$.
\end{lemma}
\begin{proof}
The elliptic function $F/\theta^n$ has at most a pole of order $n$ at infinity on \eqref{eq:marked-cubic}. The affine coordinate ring is free over $\C[X]$ on $1,Y$. The monomials $X^i$ and $YX^i$ have distinct pole orders $2i$ and $2i+3$, respectively. Thus
\[
 F/\theta^n=P_0(X)+YP_1(X),\qquad
 \deg P_0\le\lfloor n/2\rfloor,\quad \deg P_1\le\lfloor(n-3)/2\rfloor.
\]
We take $P_1=0$ if $n<3$.

Put $u_j=t/2^j$ for $j\ge1$. In projective coordinates, duplication gives
\[
 D_c^j[W(u_j)]=[0:1],\qquad
 D_c^j[W(u_i)]=[1:0]\quad (i<j).
\]
Theorem~\ref{thm:marked-good} ensures good reduction for $D_c$. These identities show that the reduced projective pairs $[W(u_j)]$ are distinct and none equals $[0:1]$. Hence
\[
 |\theta[u_j]|_p=1,\qquad |X(u_i)-X(u_j)|_p=1\quad(i\ne j).
\]
Also $[W(2u_j)]$ cannot reduce to $[1:0]$, so $|\sigma_0[2u_j]|_p=1$. Duplication and the formulas for $Y$ give
\[
 |X'(u_j)|_p=1,\qquad Y(u_j)-Y(-u_j)=X'(u_j).
\]
The difference of ordinates is a unit even at $p=2$.

Put $B_j^\pm=F(\pm u_j)/\theta(\pm u_j)^n$, which belongs to $\mathcal O_p$ by normalization of the evaluations. Then
\begin{align*}
 B_j^\pm&=P_0(X(u_j))+Y(\pm u_j)P_1(X(u_j)),\\
 P_1(X(u_j))&=\frac{B_j^+-B_j^-}{Y(u_j)-Y(-u_j)},\\
 P_0(X(u_j))&=B_j^+-Y(u_j)P_1(X(u_j)).
\end{align*}
Both polynomial values are integral. For a polynomial $P_r$ of degree $d_r\ge0$, use $d_r+1$ distinct nodes and write $P_r(X)=\sum_{i=0}^{d_r}a_{ri}X^i$. The system
\[
 (X(u_j)^i)_{1\le j\le d_r+1,\,0\le i\le d_r}(a_{ri})_i
 =(P_r(X(u_j)))_j
\]
has Vandermonde determinant $\prod_{j<k}(X(u_k)-X(u_j))$, a unit. Thus every $a_{ri}$ is integral.
\end{proof}

\subsection{Local theta derivatives}\label{sec:local-derivatives}
Fix a finite embedding and normalize $v(p)=1$. Put $q=p^2$ if $p$ is inert in $K$, and $q=p$ otherwise. Put $\pi_p=\sqrt{-d}$ at the ramified prime and $\pi_p=p$ otherwise. Write
\[
 \rho_p=\frac{v(\pi_p)}{q-1},\qquad \gamma_p=\frac1{p-1}-\rho_p.
\]
\begin{proposition}\label{prop:marked-series}
For $\alpha\in\mathcal O_K$ the series $Y(\alpha z)$ and $\theta(\alpha z)/\theta(z)^{\alpha\bar\alpha}$ belong to $\mathcal O_p[[Y(z)]]$. Formal addition in $Y$ is integral.
\end{proposition}
\begin{proof}
Take $\alpha\ne0$ and put $N_\alpha=\alpha\bar\alpha$. Lemma~\ref{lem:cm-multiplier} identifies $\theta(\alpha z)$ and $G_0(\alpha z)$ as sections of degrees $N_\alpha$ and $3N_\alpha$ with the requisite multipliers. Theorem~\ref{thm:torsion-integral} gives integral normalized torsion evaluations. Lemma~\ref{lem:theta-interpolation} gives polynomials over $\mathcal O_p$ such that
\begin{align*}
 A(Y)&=\frac{\theta(\alpha z)}{\theta(z)^{N_\alpha}}=P_0(X)+YP_1(X),\\
 B(Y)&=\frac{G_0(\alpha z)}{\theta(z)^{3N_\alpha}}=Q_0(X)+YQ_1(X).
\end{align*}
The cubic reads $X=Y^2+A_cXY-X^3$. Its derivative with respect to $X$ at $(0,0)$ is a unit when we move all terms to one side. Equivalently, write $X=\sum_{j\ge1}x_jY^j$ and compare coefficients:
\[
 x_j=\one_{\{j=2\}}+A_c x_{j-1}
         -\sum_{\substack{a,b,c\ge1\\a+b+c=j}}x_a x_b x_c,\qquad x_0=0.
\]
The right side uses only earlier coefficients. Hence $X\in\mathcal O_p[[Y]]$. Since $A(0)=1$,
\[
 Y(\alpha z)=\frac{B(Y)}{A(Y)^3}\in\mathcal O_p[[Y]].
\]
The case $\alpha=0$ gives $Y(0)=0$ and $\theta(0)=1$. The quotient $A$ is even in $z$. Because $X(-z)=X(z)$ and $Y(z)-Y(-z)=X'(z)\ne0$,
\[
 0=A(Y(z))-A(Y(-z))=X'(z)P_1(X(z)),
\]
so $P_1=0$. At inert $p$, $N_p=p^2$ and the pole order bound gives $\deg P_0\le (p^2-1)/2$.

Translation by $-t$ on the good elliptic model makes $Y$ a formal parameter at the group identity. The formal group law over $\mathcal O_p$ therefore has integral addition coefficients.
\end{proof}

Put
\[
 T(z)=\frac{1}{q-1}\sum_{\zeta^{q-1}=1}\zeta^{-1}Y(\zeta z),
\]
where the roots of unity belong to the local CM ring. The integral CM series of Proposition~\ref{prop:marked-series} extend to these local units by coefficientwise continuity, using density of $\mathcal O_K$. Since $Y(\zeta z)=\zeta z+O(z^2)$ and $q-1$ is a unit, $T$ has linear coefficient one in $Y$. Formal inversion gives $\mathcal O_p[[T]]=\mathcal O_p[[Y]]$. For a root of unity $\xi^{q-1}=1$, the substitution $\zeta'=\zeta\xi$ gives
\[
 T(\xi z)=\frac1{q-1}\sum_{\zeta'^{q-1}=1}\xi(\zeta')^{-1}Y(\zeta'z)=\xi T(z).
\]
\begin{lemma}\label{lem:cm-parameter}
The reduced endomorphism $[\pi_p]$ has vanishing order $q$.
\end{lemma}
\begin{proof}
Let $f=[\pi_p]$ on the good elliptic model, with reduction $\widetilde f$. In characteristic $p$, a nonzero isogeny factors as a purely inseparable map followed by a separable isogeny. The latter is \'{e}tale at the identity. Its pullback of a formal parameter has order one, so
\[
 \ord_T\widetilde f(T)=\deg_{\rm insep}(\widetilde f),\qquad
 \deg_{\rm insep}(\widetilde f)\deg_{\rm sep}(\widetilde f)=\deg(f).
\]
For the isogeny on the good elliptic model, the degree of the special-fiber isogeny equals the degree on the generic fiber. Here both fibers are elliptic curves, and the map extends the nonzero CM endomorphism. At an inert or ramified prime $\deg(f)=\pi_p\bar\pi_p=q$, giving $\ord_T\widetilde f\le q$.

At a split prime $\pi_p=p$ by definition, so $f=[p]$. Write $(p)=\mathfrak p\bar{\mathfrak p}$ and take the local component at $\mathfrak p$. The group of $p$-torsion points in characteristic zero is a free rank-one module over $\mathcal O_K/(p)\cong\mathbb F_p\times\mathbb F_p$. Choose $a\in\mathcal O_K$ with residues $(1,0)$ and put $H=E_{\rm ell}[p]\cap\ker[a]$, where $E_{\rm ell}=\C/\Lambda$ denotes the elliptic curve. Then $|H|=p$. Because $a$ is a local unit, $H\cap\ker(\mathrm{red})=\{0\}$. Reduction embeds $H$ into the geometric kernel of $\widetilde{[p]}$, whence
\[
 \deg_{\rm sep}(\widetilde{[p]})\ge p,\qquad
 \deg_{\rm insep}(\widetilde{[p]})=\frac{p^2}{\deg_{\rm sep}(\widetilde{[p]})}\le p=q.
\]
Thus $\ord_T\widetilde f\le q$ in all three cases.

To determine the vanishing order, write $f(T)=\sum_{j\ge1}b_jT^j$. CM commutativity and the scalar action in $T$ give
\[
 f(\xi T)=\xi f(T)\quad(\xi^{q-1}=1),\qquad
 (\xi^j-\xi)b_j=0\quad(j\ge1).
\]
The reductions of the $q-1$ roots of unity form the multiplicative group of the residue field of the local CM ring. Therefore $b_j=0$ unless $j\equiv1\pmod{q-1}$. The linear coefficient $b_1=\pi_p$ reduces to zero. Put $s=\ord_T\widetilde f$. The degree bound and the coefficient relation give
\[
 2\le s\le q,\qquad s\equiv1\pmod{q-1}.
\]
For $q>2$ the only such integer is $q$; for $q=2$ the inequalities give $s=2$. Thus $\ord_T\widetilde f=q$.
\end{proof}

Reindex the coefficients by writing $[\pi_p](T)=\pi_p T+\sum_{i\ge1}B_iT^{1+i(q-1)}$, with $B_1$ a unit. Choose $\varpi$ with $\varpi^{q-1}=-\pi_p/B_1$. For $U(z)=T(\varpi z)/\varpi$ the identity becomes
\[
 U(\pi_p z)/\pi_p=U-U^q+\sum_{i\ge2}c_iU^{1+i(q-1)},
 \qquad v(c_i)\ge(i-1)v(\pi_p).
\]
Write $U=\sum_{h\ge1}a_hz^h$ with $a_1=1$. For $h\ge2$ the coefficient identity is
\[
 (\pi_p^{h-1}-1)a_h=-[z^h]U^q
    +\sum_{i\ge2}c_i[z^h]U^{1+i(q-1)}.
\]
Every power on the right has exponent at least two, so its coefficient in degree $h$ uses only $a_1,\ldots,a_{h-1}$. The factor on the left is a unit. Induction proves $a_h\in\mathcal O_p$ for every $h$, and

\begin{equation}\label{eq:cm-scaled-parameter}
 U(z)\equiv\sum_{j\ge0}z^{q^j}\pmod{\pi_p\mathcal O_p[[z]]}.
\end{equation}
Indeed $c_i\in\pi_p\mathcal O_p$ and $p\in\pi_p\mathcal O_p$. In the quotient ring the recurrence reads $\overline U-\overline U^q=z$. Iterating gives $\overline U=\sum_{j=0}^{J}z^{q^j}+\overline U^{q^{J+1}}$ for every $J\ge0$, which proves the identity in the power-series topology. From $[z^{q^j}]U=\varpi^{q^j-1}[z^{q^j}]T$ and the fact that the left side is a unit we obtain
\[
 v([z^{q^j}]T)=-(q^j-1)v(\varpi)=-\rho_p(q^j-1).
\]

\begin{lemma}\label{lem:coefficient-rate}
For each integer $h\ge0$ some $F\in\mathcal O_p[[Y]]$ satisfies
\[
 v(h![z^h]F(Y(z)))\le \gamma_p h.
\]
\end{lemma}
\begin{proof}
Let
\[
 d_h=\min_{0\le i\le h}v\bigl(h![z^h]Y(z)^i\bigr).
\]
The minimum over these monomials also equals the minimum over all integral series, since $Y$ has order one. Invariant differentiation preserves the ring by \eqref{eq:marked-cubic}; hence $d_h\ge0$.

Write the integral formal addition law as $Y(z+w)=A(Y(z),Y(w))$. For any $F\in\mathcal O_p[[Y]]$, expand
\[
 F(A(Y_1,Y_2))=\sum_{i,j\ge0}c_{ij}Y_1^iY_2^j,
 \qquad c_{ij}\in\mathcal O_p.
\]
Compare coefficients:
\begin{align*}
 (h+k)![t^{h+k}]F(Y(t))
 &=h!k![z^hw^k]F(Y(z+w))\\
 &=\sum_{i\le h,\,j\le k}c_{ij}
 \bigl(h![z^h]Y(z)^i\bigr)\bigl(k![w^k]Y(w)^j\bigr).
\end{align*}
Each term has valuation at least $d_h+d_k$. Thus $d_{h+k}\ge d_h+d_k$.

For $N_0=q^j$, \eqref{eq:cm-scaled-parameter} and Legendre's formula give
\begin{align*}
 d_{N_0}&\le v(N_0!)+v([z^{N_0}]T)\\
 &=\frac{N_0-1}{p-1}-\rho_p(N_0-1)=(N_0-1)\gamma_p.
\end{align*}
For $h>0$, superadditivity and $d_r\ge0$ give
\[
 \lfloor N_0/h\rfloor d_h\le d_{N_0}\le (N_0-1)\gamma_p.
\]
Let $j\to\infty$ to obtain $d_h\le\gamma_p h$. For $h=0$, take $F=1$.
\end{proof}

\begin{lemma}\label{lem:theta-hurwitz}
All ordinary derivatives of $\theta(dz)$ and $Y(dz)$ at zero are integral at every finite embedding.
\end{lemma}
\begin{proof}
Choose $\alpha\in\mathcal O_K$ with $\alpha-\bar\alpha=\sqrt{-d}$ and $\alpha$ a local unit. Put $g_2=[z^2]g$. Since $Y=z+O(z^2)$, the quadratic coefficient of the integral CM quotient of Proposition~\ref{prop:marked-series} satisfies
\[
 [z^2]\frac{\theta(\alpha z)}{\theta(z)^{\alpha\bar\alpha}}
 =(\alpha\bar\alpha-\alpha^2)g_2=-\alpha\sqrt{-d}\,g_2\in\mathcal O_p.
\]
Thus $v(g_2)\ge-v(\sqrt{-d})$ and $2d^2g_2$ is integral. Equation~\eqref{eq:marked-cubic} gives $X',Y'\in\mathcal O_p[X,Y]$; repeated differentiation and evaluation at $(X,Y)=(0,0)$ give integral derivatives of $X,Y$. For $h\ge3$,
\[
 \left.\frac{d^h}{dz^h}g(dz)\right|_{z=0}=d^h X^{(h-2)}(0)\in\mathcal O_p.
\]
Evenness gives $g'(0)=0$. Write $G(z)=g(dz)$, $H(z)=\theta(dz)=\exp(-G(z))$. Differentiating $H'=-G'H$ gives
\[
 H^{(h+1)}(0)=-\sum_{j=0}^h\binom hj G^{(j+1)}(0)H^{(h-j)}(0).
\]
Since $H(0)=1$, induction proves integrality of every derivative, including at $p=2$. The derivatives of $Y(dz)$ are $d^hY^{(h)}(0)$ and are integral as well.
\end{proof}

\begin{proposition}\label{prop:scaled-log-derivative}
Suppose $p$ is inert and $p\ge13$. Put $C_p=\varpi^{p+1}/p$. Then $v(C_p)=1/(p-1)-1$ and
\[
 C_p^{-1}\frac{d}{dz}\log\theta(\varpi z)\in\mathcal O_p[[z]],\qquad
 \overline{C_p^{-1}\frac{d}{dz}\log\theta(\varpi z)}
 =\lambda\sum_{e>0\ {
m odd}}z^{p^e},\quad\lambda\ne0.
\]
\end{proposition}
\begin{proof}
Write $g_h=[z^h](-\log\theta)$. Choose a $p$-unit $\alpha\in\mathcal O_K$ with $\alpha-\bar\alpha=\sqrt{-d}$. The quadratic coefficient of the integral CM quotient gives $v(g_2)\ge0$, since $\alpha\bar\alpha-\alpha^2$ is a unit. As $T=z+O(z^q)$, $X$ has integral coefficients in degrees below $q$. From $g''=g''(0)+X$ one obtains $v(g_h)\ge-1$ for $2\le h<q$, and $v(g_h)\ge0$ for $h\le p$ (use evenness when $h=p$).

The coefficients of $p^2g(z)-g(pz)$ below $q$ belong to $p\mathcal O_p$. Its exponential has the same divisibility away from its constant term in those degrees. Proposition~\ref{prop:marked-series} identifies that exponential as a polynomial in $X$ of degree at most $(q-1)/2$. Since $X=z^2+\cdots$, triangular comparison gives $1+pP(X)$ for an integral polynomial $P$ with zero constant term. Taking the logarithm yields
\[
 p^2g(z)-g(pz)=pH(T(z)),\qquad H\in\mathcal O_p[[T]],
\]
with coefficients in degrees at most $p$ divisible by $p$.

To check the next coefficient, put $r_j=[z^{p-1}]X^j$. The identities for $X$ give
\[
 (X^jX')'=(4j+6)X^{j+2}+(j+1)A_c^2X^{j+1}+(4j+2)X^j.
\]
The degree-$p-1$ coefficient of a derivative is $p$ times the degree-$p$ coefficient of its primitive. The coefficients of $X^jX'$ in degree $p$ are integral because $p<q$. Hence
\[
 (4j+6)r_{j+2}+(j+1)A_c^2r_{j+1}+(4j+2)r_j\equiv0\pmod p.
\]
For $0\le j\le(p-5)/2$, the integer $4j+6$ is prime to $p$. If $r_1$ had positive valuation, $r_0=0$ and this recurrence would imply in succession $v(r_2)>0,\ldots,v(r_{(p-1)/2})>0$. But $X^{(p-1)/2}=z^{p-1}+O(z^{p+1})$. Thus $r_1$ is a unit. Taking the degree-$p-1$ coefficient of $g''=g''(0)+X$ gives $p(p+1)g_{p+1}=r_1$. At this degree $T=z+O(z^q)$, so
\[
 H_{p+1}=p^{-1}(p^2-p^{p+1})g_{p+1}=(1-p^{p-1})\frac{r_1}{p+1}\in\mathcal O_p^\times.
\]

Set $B(z)=-g(\varpi z)/C_p$. Then
\[
 B(z)-p^{-2}B(pz)=-\varpi^{-(p+1)}H(\varpi U(z)).
\]
The right side is integral and reduces to $\lambda\bar U^{p+1}$ with $\lambda=-\overline{H_{p+1}}$. For degrees below $p+1$ this follows from divisibility by $p$; for higher degrees it follows from the extra powers of $\varpi$. Coefficient comparison in degrees at least three divides by $1-p^{h-2}$, a unit. The coefficient in degree two has positive valuation because $g_2$ is integral. Thus $B$ is integral with reduction $\lambda\bar U^{p+1}$. Differentiate, using $\bar U'=1$ and $\bar U^p=\sum_{e>0\ {\rm odd}} z^{p^e}$.
\end{proof}

\subsection{Products of theta functions}\label{sec:theta-products}
The product construction needs two properties of the linear forms in the CM coordinates. Their weighted Hermitian squares must sum to the ambient Hermitian form, so that the product has the correct theta multiplier. At each finite embedding we also need at least one linear form with unit coefficients, so that coefficient extraction loses no additional powers of the residue characteristic. We obtain both properties from a trace-dual basis and two frames of coprime weights.

Put $\beta=(1+\sqrt{-d})/2$, $\zeta=\zeta_{q_1}$, and $P(T)=\Phi_{q_1}(T)$. The discriminants of $K$ and $\Q(\zeta)$ are coprime, so $\mathcal O_E=\mathcal O_K[\zeta]$ and $\mathfrak d_{E/K}=(P'(\zeta))$. At a finite place $w$ of $E$ put
\[
 \alpha_w=\begin{cases}P'(\zeta)^{-1}&w\mid q_1,\ \beta\in\mathfrak p_w,\\1&\text{otherwise},\end{cases}
 \qquad \mathfrak a_0=E\cap\alpha\widehat{\mathcal O}_E.
\]
Every prime dividing $q_1$ divides $\beta\bar\beta=(d+1)/4$, and $\beta+\bar\beta=1$. At $w\mid q_1$ exactly one of $\beta$ and $\bar\beta$ belongs to $\mathfrak p_w$. Thus exactly one of the two local factors $\mathfrak a_{0,w}$ and $\overline{\mathfrak a_0}_w$ equals $P'(\zeta)^{-1}\mathcal O_{E_w}$ and the other equals $\mathcal O_{E_w}$. The different divides $(q_1)$, as follows from
\[
 T^{q_1}-1=P(T)Q_1(T),\qquad q_1\zeta^{q_1-1}=P'(\zeta)Q_1(\zeta),\quad Q_1\in\Z[T].
\]
At $w\nmid q_1$ the relative different is trivial. Multiplying the ideals locally and using the definition of the inverse different gives
\[
 \mathfrak a_0\bar{\mathfrak a}_0=\mathfrak d_{E/K}^{-1},\qquad
 q_1\mathfrak a_0\subseteq\mathcal O_E\subseteq\mathfrak a_0,
 \qquad \operatorname{Tr}_{E/K}(\mathfrak a_0\bar{\mathfrak a}_0)\subseteq\mathcal O_K.
\]
Let $F=E^+$ and let $\eta_{E/F}$ denote the quadratic idele class character of $F$ for $E/F$. Normalize the adelic absolute value on a complex completion by $|z|_{\C}=z\bar z$. We first establish the valuation of the finite character that enters the period normalization.

\begin{lemma}[Unramified splitting character]\label{lem:unramified-splitting}
There is a unitary Hecke character $\upsilon$ of $E$, unramified at every finite place, with infinite component $\prod_{\tau\in\Phi}z_\tau/|z_\tau|$ and restriction $\eta_{E/F}$ to the ideles of $F$. Every such character satisfies $\upsilon^c=\upsilon^{-1}$. For $\chi_{\rm fin}:=\upsilon_f|\cdot|_f^{-1/2}$ and any finite idele $t$,
\[
 \chi_{\rm fin}(t)\in\overline{\Q}^{\times},\qquad
 |\iota\chi_{\rm fin}(t)|=\prod_{\tau\in\Phi}|t|_{\iota\bar\tau}.
\]
Here $|t|_{\iota\bar\tau}$ denotes the absolute value of the local component at the place induced by $\iota\bar\tau$, normalized by $|p|=p^{-1}$ if $\iota$ lies over $p$.
\end{lemma}
\begin{proof}
At every rational prime the inertia group in $E/\Q$ acts trivially on either $K$ or $\Q(\zeta_{q_1})$, since the discriminants of the two fields are coprime. Complex conjugation is nontrivial on both. Thus $E/F$ is everywhere unramified at finite places. Also $E=F(\zeta_3)$, since $3\mid q_1$ and $\zeta_3\notin F$. If $\mathfrak b$ is a fractional ideal of $F$ prime to three, Frobenius acting on $\zeta_3$ gives
\[
 \eta_{E/F,f}(\mathfrak b)=\left(\frac{\operatorname{Nm}_{F/\Q}\mathfrak b}{3}\right),
\]
where for a positive rational number prime to three the symbol on the right is its residue sign in $\mathbb F_3^\times$.

Let $I_E$ and $P_E$ denote the fractional ideal group and principal ideal subgroup of $E$. Prescribe a circle-valued character on $P_E$ by
\[
 (a)\longmapsto\prod_{\tau\in\Phi}\frac{\overline{\tau(a)}}{|\tau(a)|}
 =\frac{\overline{\operatorname{Nm}_{E/K}a}}{|\operatorname{Nm}_{E/K}a|}.
\]
For an algebraic unit $a$, its norm to $K$ belongs to $\{1,-1\}$, since $d>3$. At either prime of $K$ above three the local field is $\Q_3$. Every completion of $E$ above that prime contains $\Q_3(\zeta_3)$ and hence has even ramification index. For a local unit $u$ and a local extension of residue degree $f_w$ and ramification index $e_w$, reduction of the norm is
\[
 \overline{\operatorname{Nm}_{E_w/\Q_3}u}
 =\operatorname{Nm}_{\mathbb F_{3^{f_w}}/\mathbb F_3}(\bar u)^{e_w}=1.
\]
The product of the local norms gives $\operatorname{Nm}_{E/K}a\equiv1\pmod{3}$ at the selected prime of $K$, so $\operatorname{Nm}_{E/K}a=1$. This establishes independence from the generator of a principal ideal.

On the subgroup of extended ideals $I_F\mathcal O_E$, prescribe the character $\mathfrak b\mathcal O_E\mapsto\eta_{E/F,f}(\mathfrak b)$. Extension of ideals is injective. To check agreement on the intersection with $P_E$, first suppose that $\mathfrak b\mathcal O_E=(a)$ and $\mathfrak b$ is prime to three. The restriction $\operatorname{Gal}(E/K)\to\operatorname{Gal}(F/\Q)$ is an isomorphism. Taking the product of all conjugates over $K$ and using the unit group of $K$ gives
\[
 \operatorname{Nm}_{E/K}a=\pm\operatorname{Nm}_{F/\Q}\mathfrak b.
\]
The element $a$ is a unit at the places above three, so the local norm calculation again gives $\operatorname{Nm}_{E/K}a\equiv1$. Its sign is therefore $\eta_{E/F,f}(\mathfrak b)$. The principal-ideal prescription gives the same sign. For a general $\mathfrak b$ choose $b_0\in F^\times$ by weak approximation such that $(b_0)\mathfrak b$ is prime to three. The prescriptions agree on $(b_0)\mathcal O_E$ because
\[
 \eta_{E/F,f}(b_0)=\prod_{\tau\in\Phi}\operatorname{sgn}(\tau(b_0))
 =\prod_{\tau\in\Phi}\frac{\overline{\tau(b_0)}}{|\tau(b_0)|}.
\]
Here the infinite component of $\eta_{E/F}$ at every real place is the sign character. Cancellation reduces the general intersection to the prime-to-three case.

The two prescriptions now define a character of $P_E\cdot(I_F\mathcal O_E)$. Its index in $I_E$ is finite by finiteness of the ideal class group. Extend the character to $I_E$ by adjoining generators of this finite quotient one at a time and choosing a root in the unit circle of the already prescribed value of each generator's first positive power in the preceding subgroup. Evaluation on the fractional ideal of a finite idele defines $\upsilon_f$. Its product with the given infinite component is trivial on $E^\times$ and restricts to $\eta_{E/F}$. For every idele $t$, $\upsilon(t\bar t)=\eta_{E/F}(\operatorname{Nm}_{E/F}t)=1$ by the norm property of the quadratic character. This proves the conjugate-inverse identity.

Fix any such character and a finite idele $t$. For some positive integer $h$ its fractional ideal to the power $h$ is principal, generated by $a\in E^\times$. Since $\upsilon_f$ and the finite absolute value are trivial on finite integral units, the character $\chi_{\rm fin}$ satisfies
\[
 \chi_{\rm fin}(t)^h=\chi_{\rm fin}(a)=\prod_{\tau\in\Phi}\overline{\tau(a)}.
\]
The second equality follows from triviality of the global character on $E^\times$, whose infinite component after multiplying by $|\cdot|^{-1/2}$ is $\prod_{\tau\in\Phi}\bar z_\tau^{-1}$. This power identity proves algebraicity. Taking the absolute value at $\iota$ and the $h$-th root, and using $a\widehat{\mathcal O}_E=t^h\widehat{\mathcal O}_E$, proves the stated valuation.
\end{proof}

Use the prescribed choice of $\upsilon$ with the properties of Lemma~\ref{lem:unramified-splitting} throughout the theta and Galois constructions. The lemma proves the existence and the valuation for every such choice. The signed operator comparisons below still concern the actual splitting operators for this fixed character.
\begin{theorem}[Unit normalization of the marked periods]\label{thm:cm-period}
There is an algebraic unit $u_{\rm CS}$ such that, for every algebraic conjugate of the marked curve with period lattice $\Lambda^\eta$ for its marked invariant differential,

\begin{equation}\label{eq:marked-unit-area}
 \operatorname{area}(\Lambda^\eta)|\eta(u_{\rm CS})|^2
 =\frac{2\pi^2}{\sqrt d}\exp\left(\gamma-\frac{L'(1,\chi_{-d})}{L(1,\chi_{-d})}\right).
\end{equation}
\end{theorem}
\begin{proof}
Write $h_K=|\operatorname{Cl}(K)|$. The class group has odd order. Indeed, if $[\mathfrak c]^2=1$, then $\bar{\mathfrak c}=a\mathfrak c$ for some $a\in K^\times$ and $a\bar a=1$. Write $a=b/\bar b$, taking $b=1+a$ if $a\ne-1$ and $b=\sqrt{-d}$ otherwise. The ideal $b\mathfrak c$ equals its conjugate. The split-prime factors of such an ideal occur in conjugate pairs with equal exponents, inert prime ideals are rational principal ideals, and the unique ramified prime ideal is $(\sqrt{-d})$. Hence $[\mathfrak c]=1$. Choose representatives $\mathscr C_K$ of the ideal classes in inverse pairs, with the identity represented by $\mathcal O_K$. Then
\[
 \prod_{\mathfrak c\in\mathscr C_K}\mathfrak c=\mathcal O_K,
 \qquad \prod_{\mathfrak c\in\mathscr C_K}\operatorname{Nm}(\mathfrak c)=1.
\]
For each $\mathfrak c\in\mathscr C_K$, choose a mixed marked two-torsion point on $\C/\mathfrak c\Lambda$ and a scalar $\mu_{\mathfrak c}$ so that the lattice $\mu_{\mathfrak c}\mathfrak c\Lambda$ satisfies $\wp''(t)=2$. Such a scaling exists because the three Weierstrass roots are distinct. The proof of Theorem~\ref{thm:marked-good} applies to this fractional-ideal lattice: its two-torsion is a free rank-one $\mathcal O_K/2\mathcal O_K$-module, and both projections of the mixed mark are nonzero. Thus its marked discriminant $\Delta_{\mathfrak c}$ is an algebraic unit.

Choose an integer $n_0>0$ with $n_0\mathcal O_K\subseteq\mathfrak c$. The map $z\mapsto n_0\mu_{\mathfrak c}z$ induces an isogeny
\[
 \C/\Lambda\longrightarrow\C/(\mu_{\mathfrak c}\mathfrak c\Lambda),
 \qquad \ker= n_0^{-1}\mathfrak c\Lambda/\Lambda.
\]
The kernel consists of algebraic torsion points. Form the quotient of the algebraic marked curve by this finite subgroup, and put its equation in the marked gauge \eqref{eq:marked-cubic}. Both the quotient and the change of marked equation have algebraic coefficients. In the marked invariant differentials, the isogeny has multiplier $n_0\mu_{\mathfrak c}$, so $\mu_{\mathfrak c}$ is algebraic.

Fix a finite place above $p$ of a coefficient field containing these scalars. Weak approximation gives $a_{\mathfrak c}\in K^\times$ such that $a_{\mathfrak c}\mathfrak c$ has valuation zero at every prime above $p$. Choose $a_{\mathfrak c^{-1}}=a_{\mathfrak c}^{-1}$ and $a_{\mathcal O_K}=1$. Put $\mathfrak c'=a_{\mathfrak c}\mathfrak c$ and $\mu'_{\mathfrak c}=\mu_{\mathfrak c}/a_{\mathfrak c}$; the target marked lattice stays fixed. We can choose $n_0$ prime to $p$ with $n_0\mathcal O_K\subseteq\mathfrak c'$. The new isogeny has degree $[\mathfrak c':n_0\mathcal O_K]$, prime to $p$. Both marked curves have good reduction at the place, and the isogeny and its dual extend to their smooth elliptic models. If $d_1,d_2$ are their differential multipliers, then
\[
 d_1=n_0\mu'_{\mathfrak c},\qquad v(d_1),v(d_2)\ge0,
 \qquad d_1d_2=[\mathfrak c':n_0\mathcal O_K].
\]
Consequently $v(\mu'_{\mathfrak c})=0$. Since $\prod_{\mathfrak c}a_{\mathfrak c}=1$, the sum of the valuations of the $\mu_{\mathfrak c}$ is zero at every finite place. Define $u_{\rm CS}$ by choosing any root of
\[
 u_{\rm CS}^{12h_K}=\prod_{\mathfrak c\in\mathscr C_K}\mu_{\mathfrak c}^{12}\Delta_{\mathfrak c}.
\]
The preceding calculation gives $v(u_{\rm CS})=0$ at every finite place.

For the area identity, write $\tau_{\mathfrak c}$ for an oriented lattice shape of $\mathfrak c$ and $y_{\mathfrak c}=\operatorname{Im}\tau_{\mathfrak c}$. For $\tau$ in the upper half-plane let $\eta_D$ denote the Dedekind eta function and set
\[
 E(\tau,s)=\sum_{(a,b)\in\Z^2\setminus\{(0,0)\}}
 \frac{(\operatorname{Im}\tau)^s}{|a+b\tau|^{2s}}.
\]
The ideals in the inverse class of $\mathfrak c$ have the form $(a)\mathfrak c^{-1}$ for $0\ne a\in\mathfrak c$, counted modulo the two units of $K$. Their norms are $|a|^2/\operatorname{Nm}(\mathfrak c)$. Therefore
\[
 \sum_{\mathfrak c\in\mathscr C_K}E(\tau_{\mathfrak c},s)
 =2(\sqrt d/2)^s\zeta(s)L(s,\chi_{-d}).
\]
Kronecker's first limit formula (the Epstein zeta normalization in \cite{ChowlaSelberg}) gives
\[
 E(\tau,s)=\frac{\pi}{s-1}+2\pi\bigl(\gamma-\log 2-\log(\sqrt{\operatorname{Im}\tau}|\eta_D(\tau)|^2)\bigr)+O(s-1).
\]
Equating the residues gives $\sqrt d L(1,\chi_{-d})=\pi h_K$. Equating the constant terms and dividing by $\pi h_K$ gives
\begin{align*}
 2\gamma-2\log 2-\frac1{h_K}\sum_{\mathfrak c\in\mathscr C_K}
 \log(y_{\mathfrak c}|\eta_D(\tau_{\mathfrak c})|^4)
 &=\gamma+\frac{L'}{L}(1,\chi_{-d})+\log(\sqrt d/2),\\
 \frac1{h_K}\sum_{\mathfrak c\in\mathscr C_K}\log(y_{\mathfrak c}|\eta_D(\tau_{\mathfrak c})|^4)
 &=\gamma-\frac{L'}{L}(1,\chi_{-d})-\log(2\sqrt d).
\end{align*}
For a lattice with oriented basis $(\omega_1,\omega_1\tau)$, its discriminant is $(2\pi)^{12}\omega_1^{-12}\eta_D(\tau)^{24}$. Multiplying its absolute value to the power $1/6$ by the area gives $4\pi^2\operatorname{Im}(\tau)|\eta_D(\tau)|^4$. Apply this identity to the target marked lattices, whose areas are $|\mu_{\mathfrak c}|^2\operatorname{Nm}(\mathfrak c)\operatorname{area}(\Lambda)$. The geometric mean is
\begin{align*}
 \left(\prod_{\mathfrak c\in\mathscr C_K}\operatorname{area}(\mu_{\mathfrak c}\mathfrak c\Lambda)|\Delta_{\mathfrak c}|^{1/6}\right)^{1/h_K}
 &=\operatorname{area}(\Lambda)|u_{\rm CS}|^2\\
 &=\frac{2\pi^2}{\sqrt d}\exp\left(\gamma-\frac{L'}{L}(1,\chi_{-d})\right).
\end{align*}
Finally, the kernel of the isogeny above is the subgroup annihilated by the integral ideal $(n_0)\mathfrak c^{-1}$. Under $\eta$ fixing $K$, the transported CM action has the same action on the invariant differential. The conjugate kernel thus has the same ideal description on the conjugate marked curve. The differential multiplier transports to $n_0\eta(\mu_{\mathfrak c})$, so the period lattice of the conjugate target is $\eta(\mu_{\mathfrak c})\mathfrak c\Lambda^\eta$. If $\eta$ conjugates $K$, replace $\mathfrak c$ by $\bar{\mathfrak c}$ in this argument. In either case multiplying the base fractional-ideal lattice by the full set of class representatives runs through all ideal shapes. The same area calculation, with the same algebraic root transported by $\eta$, proves \eqref{eq:marked-unit-area}.
\end{proof}

For $\iota$ above $p$ write $v_{\iota\bar\tau}(\alpha)=-\log|\alpha|_{\iota\bar\tau}/\log p$. Fix $s_{\rm vac}$ with $s_{\rm vac}^f=\chi_{\rm fin}(\alpha)^{-1}$ and put $P_*=s_{\rm vac}/u_{\rm CS}$. Lemma~\ref{lem:unramified-splitting} gives the finite valuation of this scalar. At each rational prime the relative different has the same valuation on the $\Phi$-conjugate local factors; the choice of component of $K$ in $\iota\bar\tau$ does not depend on $\tau$. Thus

\begin{equation}\label{eq:cm-period-contract}
 |\iota(P_*)|=|\alpha|_{\iota\bar\tau}^{-1}\qquad(\tau\in\Phi).
\end{equation}
There is also an archimedean identity at every conjugate. A positive power of $\chi_{\rm fin}(\alpha)$ belongs to $K$, by Lemma~\ref{lem:unramified-splitting}; hence its absolute value is invariant under algebraic conjugation. Unitarity of $\upsilon_f$ and the different identity give
\begin{align*}
 |\eta(s_{\rm vac})|^2
 &=|\alpha|_f^{1/f}=\operatorname{Nm}(\mathfrak a_0)^{-1/f}
 =\operatorname{Nm}(\mathfrak d_{E/K})^{1/(2f)}
 =\frac{\operatorname{rd}(E)}{\sqrt d}.
\end{align*}
Here $|\alpha|_f$ denotes the product of the local idele norms in $E$. These two identities fix the absolute values of the same scalar $P_*$; the transport of the marked theta sections and their central phases is a separate comparison.

Unless a formula specifies another set, the CM-place indices $\tau,\sigma$ in this subsection range over $\Phi$ and the frame index $i$ ranges over its finite index set. A frame of weight $M_0$ consists of a finite index set $I$, a family $(w_i)_{i\in I}\in\mathfrak a_0^I$ and multiplicities $(c_i)_{i\in I}\in\Z_{>0}^I$ with

\begin{equation}\label{eq:cm-frame}
 \sum_{i\in I} c_i\,\overline{\tau(w_i)}\sigma(w_i)=M_0\delta_{\tau\sigma}\qquad(\tau,\sigma\in\Phi).
\end{equation}
\begin{proposition}\label{prop:coprime-cm-frames}
There are frames of weights $q_1$ and $h_1\le b$ with $\gcd(h_1,q_1)=1$. There is a frame of weight $M$ with $c_i\ge6fb$ such that for each finite embedding $\iota$ some $i$ satisfies $|\iota(P_*\overline{\tau(w_i)})|=1$ for every $\tau$.
\end{proposition}
\begin{proof}
For the first frame take $I=\{0,\ldots,q_1-1\}$, $w_i=\zeta^i$ and $c_i=1$. For $\sigma,\tau\in\Phi$,
\[
 \sum_{i=0}^{q_1-1}\overline{\tau(\zeta^i)}\sigma(\zeta^i)
 =\sum_{i=0}^{q_1-1}(\sigma(\zeta)/\tau(\zeta))^i=q_1\delta_{\tau\sigma},
\]
because distinct embeddings in $\Phi$ have distinct values on $\zeta$.

For the second frame take the power basis $v_i=\zeta^i$ for $0\le i<f$ and its trace-dual basis $d_i$, characterized by $\operatorname{Tr}_{E/K}(v_i d_j)=\delta_{ij}$. The inverse different contains every $d_i$. Put
\[
 j_0=\lceil\log_2 q_1\rceil,\qquad c=\bar\beta^{j_0},\qquad e_i=c\bar d_i.
\]
We have $q_1\mid(\beta\bar\beta)^{j_0}$, since the exponent of every prime in $q_1$ is at most $j_0$. If $w\mid q_1$ and $\bar\beta\in\mathfrak p_w$, then $v_w(c)\ge v_w(q_1)\ge v_w(P'(\zeta))$; hence $v_w(e_i)\ge0$. At a place on the $\beta$ side we have $v_w(e_i)\ge-v_w(P'(\zeta))$, and at all other places $v_w(e_i)\ge0$. These inequalities are exactly $e_i\in\mathfrak a_0$.

Write $V_{\sigma i}=\sigma(v_i)$ and $D_{\tau i}=\tau(d_i)$ for the two square matrices indexed by $\Phi$ and $\{0,\ldots,f-1\}$. The trace-duality identity reads
\[
 (V^{\mathsf T}D)_{ij}=\sum_{\tau\in\Phi}\tau(v_i d_j)=\delta_{ij}.
\]
Consequently $VD^{\mathsf T}=I_\Phi$, and
\[
 \sum_{i=0}^{f-1}\sigma(v_i)\overline{\tau(e_i)}
 =\bar c\sum_{i=0}^{f-1}\sigma(v_i)\tau(d_i)=\bar c\,\delta_{\sigma\tau}.
\]
Adjoin one entry $\zeta^a g(e_i)$ for each triple
\[
 (a,g,i)\in\{0,\ldots,q_1-1\}\times\operatorname{Gal}(E/K)\times\{0,\ldots,f-1\}.
\]
Use the disjoint union of these index sets, even when two entries have the same value. The Galois group preserves $\mathfrak a_0$ by its local definition; hence every entry belongs to $\mathfrak a_0$. For the added vectors the frame matrix has entries
\begin{align*}
 &\sum_{i=0}^{f-1}\sum_{g\in\operatorname{Gal}(E/K)}\sum_{a=0}^{q_1-1}\overline{\tau(\zeta^a g(e_i))}\,\sigma(\zeta^a g(e_i))\\
 &\qquad=\sum_{i=0}^{f-1}\sum_{g\in\operatorname{Gal}(E/K)}\overline{\tau(g(e_i))}\,\sigma(g(e_i))
 \sum_{a=0}^{q_1-1}\bigl(\sigma(\zeta)/\tau(\zeta)\bigr)^a\\
 &\qquad=q_1\delta_{\tau\sigma}\sum_{i=0}^{f-1}\operatorname{Tr}_{E/K}(e_i\bar e_i).
\end{align*}
For each $0\le i<f$, remove the first-frame entry $v_i$ and the added entry indexed by $(0,1,i)$, and insert the single entry $v_i+e_i$. The change in its $\tau,\sigma$ matrix coefficient is the cross term
\begin{align*}
 &\overline{\tau(v_i+e_i)}\sigma(v_i+e_i)
  -\overline{\tau(v_i)}\sigma(v_i)-\overline{\tau(e_i)}\sigma(e_i)\\
 &\qquad=\overline{\tau(v_i)}\sigma(e_i)+\overline{\tau(e_i)}\sigma(v_i).
\end{align*}
Summing and applying the trace identity gives
\[
 \sum_{i=0}^{f-1}\bigl(\overline{\tau(v_i)}\sigma(e_i)+\overline{\tau(e_i)}\sigma(v_i)\bigr)
 =(c+\bar c)\delta_{\tau\sigma}.
\]
Thus the new weight equals
\[
 h_1=q_1\left(1+\sum_{i=0}^{f-1}\operatorname{Tr}_{E/K}(e_i\bar e_i)\right)+c+\bar c.
\]
Since $e_i\bar e_i\in\mathfrak d_{E/K}^{-1}$, the trace $\operatorname{Tr}_{E/K}(e_i\bar e_i)$ belongs to $\mathcal O_K$. It is real and nonnegative, hence a nonnegative rational integer. The same trace argument gives $c+\bar c\in\Z$. At every $p\mid q_1$ the two components of $K$ above $p$ are split. In either component exactly one of $c,\bar c$ is a unit, and the other belongs to the maximal ideal. Thus $h_1\equiv c+\bar c\not\equiv0\pmod p$, proving $\gcd(q_1,h_1)=1$.

For the size bound, put $v=q_1/q_0$. The cyclotomic polynomial satisfies $P(T)=\Phi_{q_0}(T^v)$: a root has order $q_1$ precisely when its $v$-th power has order $q_0$. Write $P(T)=\sum_{j=0}^f a_j T^j$, $a_f=1$, and define
\[
 Q_\zeta(T)=\frac{P(T)}{T-\zeta}=\sum_{i=0}^{f-1}b_i(\zeta)T^i,
 \qquad b_i(\zeta)=\sum_{j=i+1}^f a_j\zeta^{j-i-1}.
\]
Lagrange interpolation of $T^j$ for $0\le j<f$ gives
\[
 T^j=\sum_{\tau\in\Phi}\frac{\tau(\zeta)^j}{P'(\tau\zeta)}
                          \frac{P(T)}{T-\tau\zeta}.
\]
Comparing coefficients at $T^i$ identifies $d_i=b_i(\zeta)/P'(\zeta)$. In particular $d_{f-1}=1/P'(\zeta)$. The polynomial identity $P(T)=\Phi_{q_0}(T^v)$ gives
\begin{align*}
 |\tau(b_i(\zeta))|&\le\sum_{j=0}^f|a_j|=\|\Phi_{q_0}\|_1,\\
 |P'(\tau\zeta)|&=v|\Phi_{q_0}'((\tau\zeta)^v)|\ge C_{q_0}v
\end{align*}
for a positive constant $C_{q_0}$, since the finitely many roots of $\Phi_{q_0}$ are simple. Also $|c|=((d+1)/4)^{j_0/2}\le d^{j_0}$. Thus $|\tau(e_i)|\ll_{q_0}d^{j_0}$ uniformly in $\tau$ and $i$. In the formula for $h_1$ the double sum has $f^2$ terms, so
\[
 h_1\ll_d q_1f^2d^{2j_0},\qquad \log h_1=O_d(\log q_1)=O_d(\log x)=o(L).
\]
This proves $h_1\le b$ for large $x$.

Put $R_0=6fb$. The integer $M-R_0(q_1+h_1)$ exceeds $q_1h_1$ by Lemma~\ref{lem:scale-bounds} and $M\ge b^{20}$. Choose $0\le a_0<h_1$ with $a_0q_1\equiv M-R_0(q_1+h_1)\pmod{h_1}$ and put $a_1=(M-R_0(q_1+h_1)-a_0q_1)/h_1\ge0$. On the disjoint union of the two frame index sets, assign multiplicity $a_0+R_0$ to every first-frame entry and $a_1+R_0$ to every second-frame entry. Both multiplicities are at least $6fb$, and the weight is
\[
 (a_0+R_0)q_1+(a_1+R_0)h_1=M.
\]

For the last assertion, fix $\iota$ above $p$. The restriction of $\iota\bar\tau$ to $K$ is independent of $\tau\in\Phi$. When $p\nmid q_1$ or $\beta$ is a unit at this restriction, $v_{\iota\bar\tau}(\alpha)=0$ for every $\tau$; \eqref{eq:cm-period-contract} then gives $v_\iota(P_*\overline{\tau(1)})=0$. Otherwise take the second-frame entry indexed by $(1,1,f-1)$, namely $w=\zeta e_{f-1}$. It did not participate in the replacements, whose first index is zero. Since $d_{f-1}=1/P'(\zeta)$ and $\bar\beta$ is a unit at the chosen component,
\[
 v_{\iota\bar\tau}(w)=v_{\iota\bar\tau}(\zeta c\overline{P'(\zeta)^{-1}})
 =-v_{\iota\bar\tau}(P'(\zeta))=v_{\iota\bar\tau}(\alpha).
\]
We use equality of the conjugate different ideals in the middle equality. Therefore \eqref{eq:cm-period-contract} gives
\[
 v_\iota(P_*\overline{\tau(w)})=-v_{\iota\bar\tau}(\alpha)+v_{\iota\bar\tau}(w)=0
 \qquad(\tau\in\Phi).
\]
The chosen entry works for all $\tau$ at once.
\end{proof}

Fix the frame $(w_i,c_i)_{i\in I}$ of weight $M$ and put $\mu_{i\tau}=P_*\overline{\tau(w_i)}$. At nonsplit $p\nmid q_1M$, set $u_i=w_i/\bar\pi_M$, so $\sum_{i\in I} c_i u_i u_i^*=I$ in embedding coordinates and $\mu_{i\tau}=s_1\overline{\tau(u_i)}$ with $s_1=\pi_M P_*$ a unit. For odd $e$ at an inert prime, Frobenius identifies $\overline{\tau(u_i)}^{p^e}$ with $([-p^e]\tau)(u_i)$ modulo $p$. At the ramified prime the same congruence holds modulo $\pi_p$ for every $e\ge0$: conjugation on $K$ acts trivially on its residue field and $p\nmid q_1$.

Write $\Theta(Z)=\prod_{i\in I}\theta(\sum_{\tau\in\Phi}\mu_{i\tau}Z_\tau)^{c_i}$ and $l!=\prod_{\tau\in\Phi} l_\tau!$. Let $V_j(l)$ denote the least valuation of a coefficient of
\[
 \prod_{b'=1}^j\left(\Theta(Z_{b'})\prod_{i\in I}Y(\mu_i Z_{b'})^{e_{b'i}}\right),\qquad
 \sum_{b'=1}^j\nu_{\tau b'}=l_\tau,
\]
where $e_{b'i}\ge0$ and $\nu$ is the coefficient multi-index. Each $Y(\mu_i Z)$ has positive order. Hence only exponents $\sum_{i\in I} e_{b'i}\le\sum_{\tau\in\Phi}\nu_{\tau b'}$ contribute. For an integral series in the $Y(\mu_i Z)$, truncate at total degree $|l|$. The ultrametric inequality bounds its coefficient from below in valuation by $V_j(l)$. Integral linear substitutions among copies obey the same bound when they preserve the row sums of the multi-indices.

\begin{lemma}\label{lem:six-copy}
Under the frame hypotheses, $V_6(l)\le\gamma_p|l|-v(l!)$. At a nonsplit prime, $V_6(l)\le0$ also.
\end{lemma}
\begin{proof}
Choose $\delta_0=1,\delta_5=0$ and $\delta_1,\ldots,\delta_4\in\Z_p$ such that $\sum_{j=0}^5\delta_j^2=0$. Lagrange's four-square theorem applied to $p^N-1$, followed by compactness of $\Z_p^4$, gives such numbers.

Write $L_i=\sum_{\tau\in\Phi}\mu_{i\tau}Z_\tau$. Proposition~\ref{prop:marked-series}, extended from integers by continuity, gives
\[
 \frac{\theta(\delta_j L_i)}{\theta(L_i)^{\delta_j^2}}
 \in1+Y(L_i)\mathcal O_p[[Y(L_i)]].
\]
The identity $\sum_j\delta_j^2=0$ therefore gives the integral unit
\begin{align*}
 U_0(Z)&=\prod_{j=0}^5\Theta(\delta_j Z)\\
 &=\prod_{i\in I}\prod_{j=0}^5
 \left(\frac{\theta(\delta_j L_i)}{\theta(L_i)^{\delta_j^2}}\right)^{c_i}.
\end{align*}
Choose the index $i$ for which every $\mu_{i\tau}$ is a unit, and take the series $F$ of Lemma~\ref{lem:coefficient-rate} for $h=|l|$. Multiply the first copy by the integral series $F(Y(L_i))/U_0$. After substituting $Z_j=\delta_j Z$ for the six copies, the product becomes $F(Y(L_i))$. Its coefficient is
\begin{align*}
 [Z^l]F(Y(L_i))
 &=[z^h]F(Y(z))\,[Z^l]L_i^h\\
 &=\frac{h!}{l!}[z^h]F(Y(z))\prod_{\tau\in\Phi}\mu_{i\tau}^{l_\tau}.
\end{align*}
Coefficient selection now gives $V_6(l)\le\gamma_p h-v(l!)$.

At a nonsplit prime, the identity resolution gives
\[
 \sum_{i\in I} c_i\tau(u_i)L_i=s_1Z_\tau.
\]
Put $Q_\tau=\sum_{i\in I} c_i\tau(u_i)Y(L_i)$, an integral series with linear part $s_1Z_\tau$. Multiply the first copy by $\prod_{\tau\in\Phi} Q_\tau^{l_\tau}/U_0$ and substitute the same six variables. All terms of degree $|l|$ in the product come from the linear parts, so
\[
 [Z^l]\prod_{\tau\in\Phi} Q_\tau^{l_\tau}=s_1^{|l|}.
\]
Since $s_1$ is a unit, coefficient selection gives $V_6(l)\le0$.
\end{proof}

For inert $p$ select distinct starting embeddings $\tau$ and distinct partners $\tau^+=[-p^{e_\tau}]\tau$, with positive odd $e_\tau$. Require the assigned exponent to be strictly smaller than any other incoming odd exponent from a selected start. For nonnegative integers $j_\tau$ define $l'_\tau=p^{e_\tau}j_\tau$, $l''_{\tau^+}=j_\tau$, and $J_1=\sum j_\tau$; put zero in unselected coordinates.
\begin{theorem}\label{thm:coupled-copies}
Under these conditions,
\[
 V_6(l'+l'')\le\min\{-J_1,\ \gamma_p|l'+l''|-J_1-v(l'!)-v(l''!)\}.
\]
\end{theorem}
\begin{proof}
Let $F(Z)=\Theta(\varpi Z)$. Proposition~\ref{prop:scaled-log-derivative}, the chain rule and the resolution of the identity give integral series $A_\sigma=C_p^{-1}\partial_\sigma F/F$ with reductions
\[
 \bar A_\sigma=\sum_{e>0\ {\rm odd}}\lambda_e
 \sum_{[-p^e]\tau=\sigma}Z_\tau^{p^e},\qquad\lambda_e\ne0.
\]
Indeed, the chain rule gives
\[
 A_\sigma=C_p^{-1}\sum_{i\in I} c_i\mu_{i\sigma}
 \frac{\theta'(\varpi L_i)\varpi}{\theta(\varpi L_i)}.
\]
Apply Proposition~\ref{prop:scaled-log-derivative} to $L_i$ and expand its Frobenius powers. With $\lambda$ as in that proposition, reduction gives
\begin{align*}
 \bar A_\sigma
 &=\lambda\sum_{i,e,\tau}\operatorname{red}(c_i\mu_{i\sigma}\mu_{i\tau}^{p^e})\, Z_\tau^{p^e}\\
 &=\lambda\sum_{e,\tau}\operatorname{red}(s_1)^{p^e+1}
 \operatorname{red}\left(\sum_{i\in I} c_i\overline{\sigma(u_i)}\,([-p^e]\tau)(u_i)\right)Z_\tau^{p^e}\\
 &=\sum_{e,\tau}\lambda_e\delta_{\sigma,[-p^e]\tau}Z_\tau^{p^e}.
\end{align*}
Here $\operatorname{red}$ denotes reduction to the residue field. The last equality uses \eqref{eq:cm-frame}, with $w_i=\bar\pi_M u_i$, and $\lambda_e=\lambda\operatorname{red}(s_1)^{p^e+1}\ne0$.

Consider $B(Z,W)=F(Z+W)\prod_{j=1}^5F(\delta_j Z)$. Its specialization at $W=0$ is integral with constant term one by the six-copy argument and the integrality of $Y(\varpi z)$ from Lemma~\ref{lem:coefficient-rate}. Define $D_0=1$ and, for a list of derivatives in the variables $W_\sigma$, define $D_{j+1}$ by
\begin{align*}
 C_p^{-1}\partial_{W_\sigma}(D_jB)
 &=\left(C_p^{-1}\partial_{W_\sigma}D_j+D_jA_\sigma(Z+W)\right)B,\\
 D_{j+1}&=C_p^{-1}\partial_{W_\sigma}D_j+D_jA_\sigma(Z+W).
\end{align*}
Every $D_j$ is integral. Since $v(C_p^{-1})>0$,
\[
 \overline{D_{J_1}(Z,0)}=\prod_{\tau\in\Phi}\bar A_{\tau^+}(Z)^{j_\tau}
\]
for the derivative list with multiplicities $l''$. Omit the unselected starting variables. The unique lowest-degree monomial of each $\bar A_{\tau^+}$ is $\lambda_{e_\tau}Z_\tau^{p^{e_\tau}}$. Thus the lowest-degree term of their product equals
\[
 \left(\prod_{\tau\in\Phi}\lambda_{e_\tau}^{j_\tau}\right) Z^{l'}.
\]
Since $B(Z,0)$ is integral with constant term one, the coefficient at $Z^{l'}$ remains a unit. The derivative identity gives
\[
 l''![Z^{l'}W^{l''}]B=C_p^{J_1}[Z^{l'}](D_{J_1}(Z,0)B(Z,0)).
\]
Consequently
\[
 v(l''![Z^{l'}W^{l''}]B)=J_1v(C_p).
\]
Undo the scale $\varpi$ in all six copies, and put $D=|l'+l''|$. Coefficient selection gives
\[
 V_6(l'+l'')\le -J_1+\frac{J_1}{p-1}-\rho_p D-v(l''!).
\]
Here $D\ge(p+1)J_1$ and $\rho_p=1/(p^2-1)$, so $J_1/(p-1)\le\rho_pD$. This proves the bound $-J_1$. Also $J_1=|l''|$ and $v(l'!)\le|l'|/(p-1)$, whence
\begin{align*}
 -J_1+\frac{J_1}{p-1}-\rho_p D-v(l''!)
 &=\gamma_pD-J_1-\frac{|l'|}{p-1}-v(l''!)\\
 &\le\gamma_pD-J_1-v(l'!)-v(l''!).
\end{align*}
\end{proof}

\subsection{The twelve-copy coefficient bound}\label{sec:twelve-copy}
Take $\kappa_\tau\le l_\tau\le\kappa_\tau+x^{42}$ with $l_\tau\le2b$. Define
\begin{align*}
 n_\sharp&=\lceil6b/k\rceil, & B_\tau&=\prod_{i=1}^{n_\sharp}((l_\tau-n_\sharp)_++i),\\
 F_p&=\sum_{\tau\in\Phi} v_p(B_\tau), &
 S_p&=v_p(\pi_p)\sum_{\tau,e\in I_p}(\kappa_\tau/p^e-\kappa_{[-p^e]\tau})_+,
\end{align*}
where $I_p$ is empty at split primes, the positive odd integers at inert primes and all positive integers at the ramified prime. Thus $\gamma_p=v_p(\pi_p)\sum_{e\in I_p}p^{-e}$. The $F_p$ here count the loss in the lower coefficient estimate, not the errors $E_p$ in \eqref{eq:allowable-errors}. For sufficiently large $x$, use the inequalities $x^{42}\le n_\sharp$, $b/k^2\ge1$,
\[
 3(L+2)+x^{42}+1\le a/x_1,
 \qquad (l_0+1)a/x_1\le b/k^2,
 \qquad p^{\lceil l_0/2\rceil-1}\ge k\quad(p\ge13).
\]
Lemma~\ref{lem:field-parameters} gives $p\ge13$ at every nonsplit prime. Lemma~\ref{lem:scale-bounds} gives the first four inequalities since $k,l_0,x^{42}$ grow at most polynomially in $x$, whereas $x_1$ exceeds $x^{10^6}$ and $b\ge x_1^{10^6}$. For the last inequality, $l_0>27s$ and $2^s\ge k$ imply $p^{\lceil l_0/2\rceil-1}\ge2^s\ge k$. The parameter inequalities and sparsity enter the next argument only through these bounds and the conditions on $B$ in Section~\ref{sec:parameters}.

\begin{theorem}\label{thm:twelve-coeff}
At every finite embedding, under the frame and parameter hypotheses above,
\[
 V_{12}(l)\le S_p+2F_p-v_p(l!).
\]
\end{theorem}
\begin{proof}
For a split prime apply Lemma~\ref{lem:six-copy}, with the other six copies in degree zero.

Suppose $p>k$ is inert. Put
\[
 u_\tau=(l_\tau-n_\sharp)_+,\qquad i_\tau=\lfloor u_\tau/p\rfloor,
 \qquad j_\tau=\min(i_\tau,l_{[-p]\tau}).
\]
All partners are distinct and exponent one is minimal. The outgoing and incoming degrees at $\tau$ satisfy
\[
 l'_\tau\le u_\tau,\qquad l''_\tau\le\min(n_\sharp,l_\tau),
 \qquad l'_\tau+l''_\tau\le l_\tau,
\]
since $i_\tau\le n_\sharp$. Use Theorem~\ref{thm:coupled-copies} for $l'+l''$ and Lemma~\ref{lem:six-copy} for the residual $l^{\rm rem}=l-l'-l''$. Thus
\[
 V_{12}(l)\le V_6(l'+l'')+V_6(l^{\rm rem})\le-\sum_{\tau\in\Phi} j_\tau.
\]
Legendre's identity and $n_\sharp!\mid B_\tau$ give
\begin{align*}
 v_p(u_\tau!)&=i_\tau+v_p(i_\tau!)\le i_\tau+v_p(B_\tau),\\
 v_p(l_\tau!)&\le v_p(u_\tau!)+v_p(B_\tau)\le i_\tau+2v_p(B_\tau).
\end{align*}
Moreover, $i_\tau\le\kappa_\tau/p$ because $x^{42}\le n_\sharp$, and $l_{[-p]\tau}\ge\kappa_{[-p]\tau}$. Therefore
\[
 \sum_{\tau\in\Phi}(i_\tau-j_\tau)=\sum_{\tau\in\Phi}(i_\tau-l_{[-p]\tau})_+
 \le\sum_{\tau\in\Phi}(\kappa_\tau/p-\kappa_{[-p]\tau})_+\le S_p.
\]
Combining the inequalities yields $V_{12}(l)\le S_p+2F_p-v_p(l!)$.

For inert $p\le k$, define the set of short pairs
\[
 \mathcal P_p:=\{(\tau,e):\tau\in B,\ e>0\text{ odd},\ 2e<l_0,\ [-p^e]\tau\in B\}.
\]
Write $\sigma=[-p^e]\tau$ for the end of a pair. Sparsity from \eqref{eq:sparsity} excludes each of the following configurations, with $0<e<e'<l_0/2$ in the first two:
\begin{align*}
 &\sigma=[-p^e]\tau,\ \sigma'=[-p^{e'}]\tau:\quad
     \sigma/\tau=-p^e,\ \sigma'/\tau=-p^{e'};\\
 &[-p^e]\tau=[-p^{e'}]\tau':\quad
     \tau/\tau'=p^{e'-e},\quad \sigma/\tau'=-p^{e'};\\
 &\sigma=[-p^e]\tau,\ \sigma'=[-p^{e'}]\sigma:\quad
     \sigma/\tau=-p^e,\quad \sigma'/\tau=p^{e+e'}.
\end{align*}
In the last case both $e,e'$ are less than $l_0/2$, so $e+e'<l_0$. For equal exponents the partner map is a bijection, and a smaller incoming exponent from another selected start would itself belong to $\mathcal P_p$. Hence the selected starts and ends satisfy the hypotheses of Theorem~\ref{thm:coupled-copies} and are disjoint. At $p=d$, we have $d^2\equiv1\pmod{q_0}$ and $d\not\equiv-1\pmod{q_0}$. Since $[-d^e]\tau\in B$ for $\tau\in B$ would require $-d^e\equiv1\pmod{q_0}$, no such pair occurs at the ramified prime.

For the selected inert pairs take $j_\tau=\lfloor l_\tau/p^{e_\tau}\rfloor$ and form the two disjoint degree vectors $l',l''$ of Theorem~\ref{thm:coupled-copies}. The incoming degree is at most $2b/p<b$. Thus $l'''=l-l'-l''\ge0$. At the ramified prime take $l'=l''=0$. Theorem~\ref{thm:coupled-copies} and Lemma~\ref{lem:six-copy} give
\[
 V_{12}(l)\le\gamma_p|l|-J_1-v(l'!)-v(l''!)-v(l'''!).
\]
For each $\tau\in\Phi$ and $j\ge1$, $l_\tau=l'_\tau+l''_\tau+l'''_\tau$ gives
\[
 0\le\left\lfloor\frac{l_\tau}{p^j}\right\rfloor-\left\lfloor\frac{l'_\tau}{p^j}\right\rfloor
 -\left\lfloor\frac{l''_\tau}{p^j}\right\rfloor-\left\lfloor\frac{l'''_\tau}{p^j}\right\rfloor\le2.
\]
All terms vanish for $p^j>2b$. Legendre's formula therefore bounds the difference $v(l!)-v(l'!)-v(l''!)-v(l'''!)$ by $2f\lfloor\log_p(2b)\rfloor\le3f(L+2)$. Also
\[
 \gamma_p|\kappa|-S_p=v_p(\pi_p)\sum_{\tau,e\in I_p}
 \min(\kappa_\tau/p^e,\kappa_{[-p^e]\tau}).
\]
Put $E_0=\lceil l_0/2\rceil$. At a selected pair $(\tau,e_\tau)$,
\[
 \min(\kappa_\tau/p^{e_\tau},\kappa_{[-p^{e_\tau}]\tau})
 \le l_\tau/p^{e_\tau}<j_\tau+1.
\]
For all other $(\tau,e)$ with $e<E_0$ at least one of the two weights is $a/x_1$, so the minimum is at most $a/x_1$. For the remaining exponents the parameter bound $p^{E_0-1}\ge k$ gives
\[
 \sum_{e\ge E_0}\frac{\kappa_\tau}{p^e}
 =\frac{\kappa_\tau}{p^{E_0-1}(p-1)}\le\frac{2b}{k(p-1)}.
\]
At the ramified prime $v_p(\pi_p)=1/2$, and at the inert primes it is one. Both are at most one. Also $\gamma_p\le1$ and $|l|-|\kappa|\le fx^{42}$. Combining these estimates with the factorial comparison gives the following bound for $\gamma_p|l|-J_1-S_p+v(l!)-v(l'!)-v(l''!)-v(l'''!)$:
\[
 f\left(3(L+2)+x^{42}+1+l_0a/x_1+\frac{2b}{k(p-1)}\right)
 \le\frac{4fb}{kp}.
\]
On the other hand $v_p(B_\tau)\ge v_p(n_\sharp!)\ge n_\sharp/p-1$, so $2F_p\ge10fb/(kp)$. This proves the desired inequality with the stated consecutive-product loss, uniformly in the finite embedding.
\end{proof}

\section{Coherent Weil models and arithmetic pairings}\label{sec:coherent-theta-arithmetic}

\subsection{The coherent realization and common multiplier}\label{sec:coherent-realization}
The preceding coefficient estimates concern holomorphic theta sections. To use them in the automorphic determinant, we must identify their values and derivatives with vectors of one oscillator representation. The finite saturation lattice determines the signed scalar in the Weil action; its square alone does not suffice for the mixed period calculation or for Galois conjugation.

Put $\mathscr L=\mathfrak a_0^n$, $a_S=(2\pi/\sqrt d)^{1/2}$, $r(y)=a_S(\tau(y_j))_{\tau,j}$, and $H(A,B)=\sum_{\tau\in\Phi}\sum_{j=1}^n\overline{A_{\tau j}}B_{\tau j}$. The alternating form on $\mathscr L$ is
\[
 R(r(x),r(y))=\frac{\operatorname{Im}H(r(x),r(y))}{\pi}
 =\operatorname{Tr}_{K/\Q}\left(\frac{\operatorname{Tr}_{E/K}(\sum_j\bar x_j y_j)}{\sqrt{-d}}\right).
\]
For $x,y\in E^n$, the last trace is the pairing $\operatorname{Tr}_{E/\Q}(\sum_j\bar x_j y_j/\sqrt{-d})$. The inverse different for $E/\Q$ equals $(\sqrt{-d})^{-1}\mathfrak d_{E/K}^{-1}$. Hence the lattice dual to $\mathscr L$ for $R$ is
\begin{align*}
 \mathscr L^\#&=\{y\in E^n:R(r(x),r(y))\in\Z\ \text{for all }x\in\mathscr L\}\\
 &=\bigl(\mathfrak d_{E/K}^{-1}\overline{\mathfrak a_0}^{-1}\bigr)^n
 =\mathfrak a_0^n=\mathscr L.
\end{align*} Let $V_0$ be the Gaussian at infinity tensored with the finite vacuum. Write $\mathscr S$ for the oscillator representation, $\rho$ for the Heisenberg operators, $\omega_W$ for the Weil operators, and $\mathcal T$ for the rational-invariant theta functional. For a finite point $y$ use the notation $F(y)=\mathcal T(\rho(0,\alpha y)F)$. On the span of finite vacuum translates put
\[
 S_F(Z)=e^{H(Z,Z)/2}\mathcal T(\rho(Z)F),\qquad J(c,F)=S_F(cZ).
\]
The real Fock action makes $S_F$ entire. For $a\in\C^{fn}$ put
\[
 T_a S(Z)=e^{-H(a,Z)-H(a,a)/2}S(Z+a),\qquad
 U_a=\chi_{\mathscr L}(a)^{-1}T_a\quad(a\in r(\mathscr L)),
\]
where $\chi_{\mathscr L}(a)=e^{\pi iR(\bar\omega a,a)}$. In this expression $\omega=(1+\sqrt{-d})/2$, not the Weil operator. For a section $S$,
\begin{align*}
 T_aT_bS(Z)&=e^{-H(a,Z)-H(a,a)/2-H(b,Z+a)-H(b,b)/2}S(Z+a+b)\\
 &=e^{\pi iR(a,b)}T_{a+b}S(Z).
\end{align*}
On $r(\mathscr L)$ the semicharacter satisfies
$\chi_{\mathscr L}(a+b)=\chi_{\mathscr L}(a)\chi_{\mathscr L}(b)e^{\pi iR(a,b)}$.
Hence $U_aU_b=U_{a+b}$.

We use the irreducible adelic Heisenberg representation with the trace character of conductor $\mathscr L$ and the splitting character $\upsilon$ of the unitary group. The Stone--von Neumann uniqueness theorem and the covariance of the Weil operators in this representation are the results of Weil \cite[\S\S1--6, 20--30]{WeilRep} that we need below. In a split Schr\"odinger polarization, an operator preserving the full Lagrangian acts by substitution and the square root of the determinant Jacobian. Kudla's splitting formula \cite[Theorem~3.1]{KudlaSplitting} (see also \cite[(0.2)]{HKS}) and the split model of \cite[\S1]{HKS} specify the additional determinant character. In the coordinates of Theorem~\ref{hyp:cm-model}, Lemma~\ref{f1:lem:split} establishes the action

\begin{equation}\label{eq:cm-split-action}
 \omega_W(A)f(X)=\upsilon(\det A)^{-1}|\det A|^{-1/2}f(A^{-1}X).
\end{equation}
Here $A$ acts on the full Lagrangian, so the determinant includes every matrix coordinate. For the self-dual finite lattice $L_w=\mathcal O_{E_w}^n$ write $\rho^\flat(x)$ for the corrected integral Heisenberg translation that fixes $V_0$ when $x\in L_w$. The finite central factors of these translations are values of the additive character, including the quadratic correction at residue characteristic two.

For clarity, we distinguish the choice of a finite lattice realization from the comparison of two realizations. Put $\jmath=(\sqrt{-d})^{-1}$ in the trace convention above. The equality $\mathfrak a_0\bar{\mathfrak a_0}=\mathfrak d_{E/K}^{-1}$ and the tower formula for the different give the valuation below. At a finite place write
\[
 L_w=\mathcal O_{E_w}^n,\qquad
 \psi_{0,w}(z)=\psi_w(\jmath\alpha_w\bar\alpha_w z),\qquad
 v_w(\jmath\alpha_w\bar\alpha_w)=-v_w(\mathfrak d_E).
\]
The last equality identifies the annihilator of $\mathcal O_{E_w}$ for the trace pairing: indeed
\begin{align*}
 \{y:\psi_{0,w}(xy)=1\ (x\in\mathcal O_{E_w})\}
 &= (\jmath\alpha_w\bar\alpha_w)^{-1}\mathfrak d_{E,w}^{-1}\\
 &=\mathcal O_{E_w}.
\end{align*}
At split places we use the paired factors of the trace pairing. In the signed lattice realization let $\rho^\flat(x)$ denote the lift of an integral translation with the prescribed characteristic; in the trace-one convention its correction is $\psi_{0,w}(t x^*x/2)$, where $t+\bar t=1$ (the argument of the trace character uses the prescribed central coordinate). The same characteristic on $g_wL_w$ gives $\rho^\flat(g_wx)$. We use the lattice splitting on $L_w$, and its transport on $g_w L_w$, so that
\begin{align*}
 \rho^\flat(x)\rho^\flat(y)&=\rho^\flat(x+y) &&(x,y\in L_w),\\
 \rho^\flat(x)V_0&=V_0 &&(x\in L_w),\\
 \rho^\flat(g_wx)\rho^\flat(g_wy)&=\rho^\flat(g_w(x+y)) &&(x,y\in L_w).
\end{align*}
On $L_w\cap g_wL_w$ we use the lattice splitting of Lemma~\ref{f1:lem:lattice}. We take the signed finite lattice formula as the prescription for the Weil action on the vacuum. With $L=\prod_{w<\infty}L_w$, $L_g=L\cap g^{-1}L$ and $U_gL=L_g$, the two lattice presentations use respectively

\begin{align}
 V_g^{\mathrm{sum}}&=\frac{\chi_f(\det U_g)}{[L:L_g]}
               \sum_{x\in L/L_g}\rho^\flat(gx)V_0,\label{eq:signed-sum-prescription}\\
 V_g^{\mathrm{int}}&=\chi_f(\det U_g)\int_L\rho^\flat(gx)V_0\,dx,
 \qquad \chi_f=\upsilon_f|\cdot|_f^{-1/2}.\label{eq:signed-int-prescription}
\end{align}
Here the integral is an integral of a locally constant vector, with $\operatorname{vol}(L)=1$. The finite character $\chi_f$ is trivial on integral units. The next lemma proves equality of the two prescriptions, with their signs; equality of norms alone would not identify the representations.

We now fix the operators $\omega_W$ on every space of the construction. A \emph{framed Hermitian space} of rank $N$ consists of a Hermitian matrix $J\in\operatorname{GL}_N(E)$ and a point $x=(x_v)$ of $\operatorname{GL}_N(\mathbb A_E)$ with
\[
 x_\tau^*Jx_\tau=\operatorname{diag}(\epsilon_1,\ldots,\epsilon_N)\quad(\tau\in\Phi),\qquad
 x_w^*Jx_w=1\quad(w<\infty),
\]
where $\epsilon_i\in\{1,-1\}$. Put $\mathscr V=E^N$, $h(a,b)=a^*Jb$ and $\langle a,b\rangle=\operatorname{Tr}_{E/F}(\jmath\,h(a,b))$, with $\jmath=(\sqrt{-d})^{-1}$ as above. Let $\psi_{\Q}$ denote the character of $\mathbb A_{\Q}/\Q$ with components $\psi_\infty(t)=e^{-2\pi it}$ and $\psi_p(t)=e^{2\pi i\{t\}_p}$, where $\{t\}_p$ is the $p$-adic fractional part, and put $\psi_F=\psi_{\Q}\circ\operatorname{Tr}_{F/\Q}$. For a place $v$ of $F$ write $E_v=E\otimes_FF_v$, $\mathscr V_v=\mathscr V\otimes_FF_v$ and $G_v=U(\mathscr V_v)$. At a finite place $v$ put
\[
 L_v=\prod_{w\mid v}\alpha_wx_w\mathcal O_{E_w}^N,\qquad K_v=\{g\in G_v:gL_v=L_v\}.
\]
At $\tau\in\Phi$ we use the coordinates $a=x_\tau(a_1,\ldots,a_N)^{\mathsf T}$, in which $h(a,b)=\sum_{i=1}^N\epsilon_i\bar a_ib_i$. For $g\in G_\tau$ let $g_{--}$ denote the block of its matrix on the coordinates with $\epsilon_i=-1$, and put $\det g_{--}=1$ when every $\epsilon_i$ equals one. The adelic group $U(\mathscr V)(\mathbb A_F)$ consists of the families $g=(g_v)$ with $g_v\in G_v$ for all $v$ and $g_v\in K_v$ for almost all $v$.

Let $(\rho,\mathscr S)$ be the irreducible unitary representation of the Heisenberg group of $\mathscr V_{\mathbb A}$ in the symmetric normalization

\begin{equation}\label{f1:eq:heisenberg-law}
 \rho(a)\rho(b)=\psi_F\bigl(\tfrac12\langle a,b\rangle\bigr)\rho(a+b)
 \qquad(a,b\in\mathscr V_{\mathbb A}).
\end{equation}
It is the restricted tensor product of local representations $(\rho_v,\mathscr S_v)$ with respect to the following unit vectors $V_{0,v}$. The inner product is conjugate linear in its first argument. At a nonsplit finite place put $\rho_v^\flat=\rho_v$. At a split place $v=w\bar w$ put $\rho_v^\flat(a)=\psi_{F_v}(\tfrac12\langle a_w,a_{\bar w}\rangle)\rho_v(a)$ for $a=(a_w,a_{\bar w})\in\mathscr V_v$. This is the correction $\psi_{0,w}(tx^*x/2)$ above with $t=(1,0)$ at a split place and $t=\tfrac12$ at a nonsplit place. Since $g\in G_v$ preserves $\langle a_w,a_{\bar w}\rangle$, the same formula gives $\rho_v^\flat(ga)$. Lemma~\ref{f1:lem:lattice} shows that $\rho_v^\flat$ restricts to a homomorphism of $L_v$ with a fixed line. Let $V_{0,v}$ be a unit vector of this line. At $\tau\in\Phi$ put $s=a_S=(2\pi/\sqrt d)^{1/2}$ and let $V_{0,\tau}$ be the unit vector, unique up to a scalar of modulus one, with

\begin{equation}\label{f1:eq:real-vacuum}
 \langle V_{0,\tau},\rho_\tau(a)V_{0,\tau}\rangle=\exp\Bigl(-\frac{s^2}{2}\sum_{i=1}^N|a_i|^2\Bigr).
\end{equation}
Put $V_0=\otimes_vV_{0,v}$. The symmetric law \eqref{f1:eq:heisenberg-law} makes $\rho$ a homomorphism on the rational points $\mathscr V\subset\mathscr V_{\mathbb A}$, since $\psi_F$ is trivial on $F$. Let $\mathcal T$ denote a nonzero continuous functional on the Schwartz--Bruhat vectors of $\mathscr S$ with $\mathcal T\circ\rho(a)=\mathcal T$ for every $a\in\mathscr V$. Weil's theorem \cite[\S\S20--30]{WeilRep} gives its existence and its uniqueness up to a scalar. We use the native mean-square normalization $\int_{\mathscr V_{\mathbb A}/\mathscr V}|\mathcal T(\rho(a)V_0)|^2\,da=1$ with probability measure on the additive quotient, as in the normalized model of Lemma~\ref{lem:cm-model-comparison}. The original phase is retained.

For $g\in U(\mathscr V)(\mathbb A_F)$ and a finite place $w$ of $E$ let $d_{wi}$, $1\le i\le N$, denote the elementary-divisor valuations of $g_w$ on the $w$-component of $L_v$. Define $s_w=\sum_{i=1}^N\max(0,-d_{wi})$ and

\begin{equation}\label{eq:cm-saturation}
 I_g=\prod_w q_w^{s_w},\qquad
 \Delta_f(g)=\prod_w(\upsilon_w(\varpi_w)\sqrt{q_w})^{s_w},\qquad
 \Delta(g)=\Delta_f(g)\prod_{\tau\in\Phi}\overline{\det(g_\tau)_{--}}.
\end{equation}
We normalize the Haar measure of each $L_v$ to have volume one. At $\tau\in\Phi$ let $\mu_\tau$ denote the Haar measure of $\mathscr V_\tau$ with $\int e^{-s^2\sum_i|a_i|^2}\,d\mu_\tau(a)=1$.

\Needspace{14\baselineskip}
\begin{theorem}[The common signed model]\label{hyp:cm-model}
Let $\mathscr V$ be a framed Hermitian space of rank $N$ over $E$, with the Heisenberg representation $(\rho,\mathscr S)$, the vector $V_0$, the functional $\mathcal T$ and the multiplier $\Delta$ defined above. There is exactly one family of unitary operators $\omega_W(g)$ on $\mathscr S$, indexed by $g\in U(\mathscr V)(\mathbb A_F)$, with

\begin{equation}\label{f1:eq:model-characterization}
 \omega_W(g)\rho(a)\omega_W(g)^{-1}=\rho(ga)\quad(a\in\mathscr V_{\mathbb A}),
 \qquad
 \langle V_0,\omega_W(g)V_0\rangle=\overline{\Delta(g)}^{\,-1}.
\end{equation}
This family has the following properties.
\begin{enumerate}[label=(\roman*)]
 \item The map $g\mapsto\omega_W(g)$ is a homomorphism, and $\omega_W(g)=\otimes_v\omega_{W,v}(g_v)$ for homomorphisms $\omega_{W,v}$ of $G_v$. At every finite place $\omega_{W,v}(k)V_{0,v}=V_{0,v}$ for $k\in K_v$.
 \item For a finite element $g$, with $L=\prod_{v<\infty}L_v$, $L_g=L\cap g^{-1}L$ and the notation of \eqref{eq:signed-sum-prescription} and \eqref{eq:signed-int-prescription},
 \[
 \omega_W(g)V_0=V_g^{\mathrm{sum}}=V_g^{\mathrm{int}}
 =\frac{\Delta_f(g)}{I_g}\sum_{x\in L/L_g}\rho^\flat(gx)V_0.
 \]
 \item At a split place $v=w\bar w$, in the Schr\"odinger realization on $L^2(\mathscr V_w)$, the operator $\omega_{W,v}(g)$ is \eqref{eq:cm-split-action} with $A=g_w$.
 \item At $\tau\in\Phi$ and $g\in G_\tau$,
 \[
 \omega_{W,\tau}(g)V_{0,\tau}=\overline{\det g_{--}}\int_{\mathscr V_\tau}
 \exp\Bigl(-\frac{s^2}{2}\sum_{i=1}^N|a_i|^2\Bigr)\rho_\tau(ga)V_{0,\tau}\,d\mu_\tau(a).
 \]
 If $k\in G_\tau$ preserves the two sets of coordinates $\{i:\epsilon_i=1\}$ and $\{i:\epsilon_i=-1\}$, then $\omega_{W,\tau}(k)\rho_\tau(a)V_{0,\tau}=(\det k_{--})^{-1}\rho_\tau(ka)V_{0,\tau}$ for every $a$.
 \item For every $\gamma\in U(\mathscr V)(F)$, $\mathcal T\circ\omega_W(\gamma)=\mathcal T$.
\end{enumerate}
\end{theorem}
Section~\ref{f1:sec:common-model-proof} contains the proof. It uses four published inputs, stated there with their hypotheses. These are the existence of a splitting of the metaplectic extension over a unitary group at a nonsplit place \cite[Theorem~3.1]{KudlaSplitting} (see also \cite[(0.2)]{HKS}), the oscillator representation of $U(p,q)$ on Fock space \cite{f1:KashiwaraVergne,HoweRemarks}, the Cartan decomposition at a hyperspecial point \cite[\S3.3.3]{f1:TitsCorvallis}, and generation by rational unipotent radicals in the number-field case of the Kneser--Tits theorem \cite[Theorem~1.3]{GilleWhitehead}. The theorem applies to each space $Y_0$, $W_j$ of Section~\ref{sec:chain-spaces} with the frames chosen there, and to $\operatorname{Hom}(S,T)$ for two framed spaces $S,T$ of ranks $n,n'$, whose frame is $x_T\otimes(x_S^{-1})^{\mathsf T}$. A pair $(g,g')\in U(S)(\mathbb A_F)\times U(T)(\mathbb A_F)$ acts on $\operatorname{Hom}(S,T)$ by $Y\mapsto g'Yg^{-1}$. This element has determinant $(\det g')^{n}(\det g)^{-n'}$, and its restriction to rational pairs preserves $\mathcal T$ by part (v).

\Needspace{12\baselineskip}
\begin{lemma}\label{lem:cm-model-comparison}
For the lattice prescriptions \eqref{eq:signed-sum-prescription} and \eqref{eq:signed-int-prescription}, the common finite signed action is

\begin{equation}\label{eq:cm-vac-action}
 \omega_W(g)V_0=\frac{\Delta_f(g)}{I_g}
 \sum_{x\in L/(L\cap g^{-1}L)}\rho^\flat(gx)V_0,
 \qquad L=\prod_w L_w.
\end{equation}
A unitary intertwiner of two such realizations that fixes the vacuum also identifies their theta functionals up to a scalar of modulus one, when both normalize the mean square of the translated vacuum to one.
\end{lemma}
\begin{proof}
At a finite place $w$, choose Smith matrices
$A_w,B_w\in\operatorname{GL}_n(\mathcal O_{E_w})$, so that
\[
 g_w=A_w\operatorname{diag}(\varpi_w^{d_{wi}})B_w.
\]
Then
\[
 L_w\cap g_w^{-1}L_w
 =B_w^{-1}\operatorname{diag}(\varpi_w^{\max(0,-d_{wi})})L_w,
 \qquad [L_w:L_w\cap g_w^{-1}L_w]=q_w^{s_w}.
\]
Thus a basis matrix $U_{g,w}$ for this intersection has determinant valuation $s_w$, and its factor in the signed integral is
\[
 \upsilon_w(\det U_{g,w})|\det U_{g,w}|_w^{-1/2}
 =\upsilon_w(\varpi_w)^{s_w}q_w^{s_w/2}.
\]
Multiplication gives the actual scalar $\Delta_f(g)$ of \eqref{eq:cm-saturation}, not merely its absolute value. In particular, at a nonsplit place the factor is $(-q_{w^+})^{s_w}$ because $q_w=q_{w^+}^2$ and $\upsilon_w(\varpi_w)=-1$. Formula~\eqref{eq:cm-vac-action} is now Theorem~\ref{hyp:cm-model}(ii), with $[L:L\cap g^{-1}L]=I_g$.

Let $J:\mathscr S\longrightarrow\mathscr S'$ be the unitary intertwiner in the assertion, so that $JV_0=V'_0$ and $J\rho(a)=\rho'(a)J$. It identifies the signed Weil operators as well: $J\omega_W(g)J^{-1}$ has the covariance and vacuum coefficient of \eqref{f1:eq:model-characterization}, so the uniqueness in Theorem~\ref{hyp:cm-model} gives $J\omega_W(g)J^{-1}=\omega'_W(g)$.

The intertwiner preserves the Schwartz--Bruhat spaces. At finite places it preserves the compact-open invariant stages. At infinity, differentiating its Heisenberg covariance gives $JD_j=D'_jJ$ for every infinitesimal generator; the norms of their finite products define the Schwartz topology. Hence $J$ and its inverse are continuous in this topology. For every point $a$ of the full rational Heisenberg subgroup,
\[
 (\mathcal T'\circ J)\rho(a)=\mathcal T'\rho'(a)J=\mathcal T'J.
\]
The uniqueness of its continuous invariant distribution, already used to define $\mathcal T$ above \cite[\S\S20--30]{WeilRep}, therefore gives $\mathcal T'\circ J=c\mathcal T$ for $c\ne0$. The rational subgroup here includes both translations by a rational Lagrangian and modulations by its rational trace dual; it is not restricted to integral translations.

Finally use the same probability measure on the additive quotient $[X]$. Since $J\rho(y)V_0=\rho'(y)V'_0$, the two mean-square normalizations give
\[
 1=\int_{[X]}|\mathcal T'(\rho'(y)V'_0)|^2\,dy
 =|c|^2\int_{[X]}|\mathcal T(\rho(y)V_0)|^2\,dy=|c|^2.
\]
Thus $|c|=1$, without requiring a nonzero theta value at the vacuum itself.
\end{proof}

For a negative source with finite frame $x_S$, replace its form by the negative form and its finite frame by $u x_S$, where $u\bar u=-1$ at finite places; use the original frame at infinity. Such finite units exist at split and unramified nonsplit places. The rational Hom vectors in standard coordinates change from $x_T^{-1}Yx_S$ to $u x_T^{-1}Yx_S$. Multiplication by $u^{-1}$ identifies these vectors, and complex conjugation of values reverses the central character. For the finite determinants put $s_w^+=\sum_{i=1}^n\max(0,d_{wi})$. The elementary divisors of $g_w^{-1}$ have opposite exponents to those of $g_w$. Also $g_{\bar w}=(\bar g_w^{\mathsf T})^{-1}$ in the unitary coordinates, so $s_{\bar w}=s_w^+$. Using the conjugation law of the splitting character and $q_{\bar w}=q_w$, we obtain
\begin{align*}
 \overline{\Delta_f(g)}&=\prod_{w<\infty}(\upsilon_w(\varpi_w)\sqrt{q_w})^{s_w^+}
                       =\Delta_f(g^{-1}),\\
 \frac{\Delta_f(g^{-1})}{\Delta_f(g)}
 &=\prod_{w<\infty}(\upsilon_w(\varpi_w)\sqrt{q_w})^{s_w^+-s_w}\\
 &=\upsilon_f(\det g)\prod_{w<\infty}q_w^{\frac12\sum_{i=1}^n d_{wi}}
 =\upsilon_f(\det g).
\end{align*}
The last product is one since the unitary relation pairs each determinant valuation with its opposite. At infinity, in coordinates of signature matrix $J=\operatorname{diag}(I_p,-I_q)$, the relation $g^{-1}=Jg^*J$ and Jacobi's complementary-minor identity give
\[
 \overline{\det g_{--}}=\det(g^{-1})_{--}
 =\frac{\det g_{++}}{\det g}.
\]
This is the determinant correction when we interchange the two signs, with the Gaussian and Haar comparison of Theorem~\ref{hyp:cm-model}. For source and target ranks $n,n'$, the action $Y\mapsto hYg^{-1}$ on $\operatorname{Mat}_{n'\times n}$ has determinant
\[
 \det(g^{-\mathsf T}\otimes h)=(\det h)^n(\det g)^{-n'}.
\]
For compact block-diagonal $g=\operatorname{diag}(g_+,g_-)$ and $h=\operatorname{diag}(h_+,h_-)$, let $(p,q)$ and $(p',q')$ be the signatures of the source and target. The negative part of $\operatorname{Hom}(S,T)$ is
\[
 \operatorname{Hom}(S_+,T_-)\oplus\operatorname{Hom}(S_-,T_+).
\]
For $A:Y\mapsto hYg^{-1}$ we therefore have
\begin{align*}
 \det A_{--}&=(\det h_-)^{p}(\det g_+)^{-q'}
                (\det h_+)^{q}(\det g_-)^{-p'},\\
 \omega_{W,\tau}(A)V_{0,\tau}&=(\det h_-)^{-p}(\det g_+)^{q'}
                (\det h_+)^{-q}(\det g_-)^{p'} V_{0,\tau}.
\end{align*}
The first identity uses ordinary complex determinants; the second uses the inverse negative-block determinant in Theorem~\ref{hyp:cm-model}. Combining the two determinant corrections with conjugation of the characters gives $(a,b)\mapsto(a^{-1}\upsilon^n,b^{-1}\upsilon^{n'})$ in the prescribed sign convention. Section~\ref{sec:period-pairings} uses this first-slot conjugation.

\begin{proposition}\label{prop:finite-realization}
In the model of Theorem~\ref{hyp:cm-model}, every entire section with the prescribed multiplier on $r(\bar\delta\mathscr L)$, $0\ne\delta\in\mathcal O_K$, has a unique realization in the span of finite vacuum translates. If the section is nonzero, the finite translates of its realizing vector span that same space. Integral normalized torsion evaluations imply integral coherent evaluations at all finite points.
\end{proposition}
\begin{proof}
Rational invariance of $\mathcal T$ and commutation of the real and finite actions give, for rational $y$,
\[
 S_{\rho(y)F}(Z)=T_{-r(y)}S_F(Z).
\]
The Gaussian in the Fock model gives the exponential in $T_{-r(y)}$.

Set
\[
 A_0=\mathscr L/\bar\delta\mathscr L,\qquad Y_0=\delta^{-1}\mathscr L/\mathscr L,
 \qquad D_\delta=(\delta\bar\delta)^{fn}.
\]
Self-duality makes $(a,y)\mapsto e^{2\pi iR(r(a),r(y))}$ a perfect pairing of groups of order $D_\delta$. For a section $S$ put
\[
 S_y=\sum_{a\in A_0}U_{-r(a)}T_{r(y)}S.
\]
The pairing and the multiplier of $S$ make the summand independent of the representative of $a$. For $b\in\mathscr L$, the signed translation law gives
\[
 U_{r(b)}S_y=\sum_{a\in A_0}U_{-r(a-b)}T_{r(y)}S
             =\sum_{a'\in A_0}U_{-r(a')}T_{r(y)}S=S_y,
\]
where $a'=a-b$ in $A_0$. Thus $S_y$ lies on the principal theta line, which has dimension one \cite[Ch.~II]{MumfordTheta}. Write $S_y=c_yS_{V_0}$. The translation law gives
\begin{align*}
 T_{-r(y)}S_y
 &=\sum_{a\in A_0}e^{-2\pi iR(r(a),r(y))}U_{-r(a)}S,\\
 \sum_{y\in Y_0}T_{-r(y)}S_y
 &=\sum_{a\in A_0}\left(\sum_{y\in Y_0}e^{-2\pi iR(r(a),r(y))}\right)U_{-r(a)}S\\
 &=D_\delta S.
\end{align*}
Consequently

\begin{equation}\label{eq:cm-fourier}
 \sum_{y\in Y_0}T_{-r(y)}S_y=D_\delta S,
 \qquad F=D_\delta^{-1}\sum_{y\in Y_0}c_y\rho(y)V_0.
\end{equation}
In particular $S_F=S$. For a rational finite point $x$, the coherent evaluation of $F$ equals $(T_{-r(x)}S)(0)$ times the rational central phase, a root of unity. Its value is integral by the hypothesis on normalized torsion values. Additive approximation and local constancy extend integrality to every finite point. They also give injectivity of $F\mapsto S_F$: a zero section gives zero coherent evaluations at the rational finite points and then at all finite points.
For cyclicity, suppose $S\ne0$. Equation~\eqref{eq:cm-fourier} gives a $y\in Y_0$ with $c_y\ne0$. The signed translation law and the rational covariance at the start of the proof give
\[
 U_{-r(a)}T_{r(y)}S
 =\chi_{\mathscr L}(-r(a))^{-1}e^{-\pi iR(r(a),r(y))}S_{\rho(a-y)F}.
\]
Consequently the finite combination
\[
 G_y=\sum_{a\in A_0}\chi_{\mathscr L}(-r(a))^{-1}e^{-\pi iR(r(a),r(y))}\rho(a-y)F
\]
has section $S_y=c_yS_{V_0}$. Injectivity gives $G_y=c_yV_0$. Thus $V_0$, and then every finite vacuum translate, belongs to the span of the finite translates of $F$.

\end{proof}

At $\delta=\bar\pi_M$, a translate in \eqref{eq:cm-fourier} has denominator $\bar\pi_M$. In the split Schr\"odinger model at the modulus $(\pi_M)$ its dual variable modulates the primal residue variable. If $I_T$ is the indicator of the residue matrix $T$, the modulating character is constant on $T+\pi_M L_w$ because the trace character has conductor $L_w$. Therefore

\begin{equation}\label{eq:cm-indicators}
 \rho(y)V_0=\sum_{T\bmod(\pi_M)}\epsilon_T I_T,
 \qquad \epsilon_T\in\mu_\infty\cup\{0\}.
\end{equation}
At the other places the integral translation fixes the vacuum up to its central phase. In particular the modulus in \eqref{eq:cm-indicators} is the conjugate of the denominator, not the denominator itself.

\begingroup
\subsection{Proof of the common model theorem}\label{f1:sec:common-model-proof}
Fix $g\in U(\mathscr V)(\mathbb A_F)$. Two unitary operators with the first property in \eqref{f1:eq:model-characterization} differ by a unitary operator that commutes with $\rho$. Since $\rho$ is irreducible, this operator is a scalar of modulus one \cite[\S\S1--6]{WeilRep}. The second property in \eqref{f1:eq:model-characterization} prescribes a nonzero number, which determines the scalar. This proves the uniqueness assertion of Theorem~\ref{hyp:cm-model}. For the existence we construct, at each place $v$ of $F$, a homomorphism $\omega_{W,v}$ from $G_v$ to the unitary group of $\mathscr S_v$ with

\begin{equation}\label{f1:eq:local-characterization}
 \omega_{W,v}(g)\rho_v(a)\omega_{W,v}(g)^{-1}=\rho_v(ga),\qquad
 \langle V_{0,v},\omega_{W,v}(g)V_{0,v}\rangle=\overline{\Delta_v(g)}^{\,-1},
\end{equation}
where $\Delta_v(g)=\prod_{w\mid v}(\upsilon_w(\varpi_w)\sqrt{q_w})^{s_w}$ at a finite place and $\Delta_\tau(g)=\overline{\det g_{--}}$ at $\tau\in\Phi$. The same argument shows that \eqref{f1:eq:local-characterization} determines $\omega_{W,v}(g)$. We treat the finite split places, the finite nonsplit places and the real places in turn, and then prove the invariance of $\mathcal T$.

\subsubsection*{Local lattices}
For a finite place $v$ let $\alpha_v\bar\alpha_v\in E_v^\times$ denote the element with $w$-component $\alpha_w\overline{\alpha_{\bar w}}$, where $\bar w=w$ at a nonsplit place. Put
\[
 h_v=(\alpha_v\bar\alpha_v)^{-1}h,\qquad c_v=\jmath\,\alpha_v\bar\alpha_v,\qquad
 \langle a,b\rangle=\operatorname{Tr}_{E_v/F_v}\bigl(c_vh_v(a,b)\bigr).
\]
The elements $b_i=\alpha_vx_ve_i$, $1\le i\le N$, form an $\mathcal O_{E_v}$-basis of $L_v$, where $e_i$ denotes the standard basis vector.

\begin{lemma}\label{f1:lem:lattice}
Let $v$ be a finite place of $F$.
\begin{enumerate}[label=(\alph*)]
 \item The basis $(b_i)$ satisfies $h_v(b_i,b_j)=\delta_{ij}$, and
 \[
 \{z\in E_v:\psi_{F_v}(\operatorname{Tr}_{E_v/F_v}(c_vzy))=1\text{ for all }y\in\mathcal O_{E_v}\}=\mathcal O_{E_v}.
 \]
 \item The lattice $L_v$ is self-dual, that is, $\{b\in\mathscr V_v:\psi_{F_v}(\langle a,b\rangle)=1\text{ for all }a\in L_v\}=L_v$.
 \item For every $g\in G_v$ the map $\rho_v^\flat$ restricts to a homomorphism of $gL_v$. The vectors fixed by $\rho_v^\flat(L_v)$ form a line.
 \item A unit vector $V_{0,v}$ of this line satisfies $\langle V_{0,v},\rho_v^\flat(a)V_{0,v}\rangle=1$ for $a\in L_v$ and $\langle V_{0,v},\rho_v(a)V_{0,v}\rangle=0$ for $a\notin L_v$.
\end{enumerate}
\end{lemma}
\begin{proof}
The relation $x_w^*Jx_w=1$ gives $h(b_i,b_j)=\alpha_v\bar\alpha_v\delta_{ij}$, which is the first assertion of (a). The second assertion is the annihilator identity for $\psi_{0,w}$ displayed before \eqref{eq:signed-sum-prescription}, which rests on $v_w(\jmath\alpha_w\bar\alpha_w)=-v_w(\mathfrak d_E)$. Part (b) follows from (a) in the coordinates of the orthonormal basis $(b_i)$.

For (c), let $a,b\in gL_v$. Since $g$ preserves the form, (a) and (b) give $\langle a,b\rangle\in\operatorname{Tr}_{E_v/F_v}(c_v\mathcal O_{E_v})$, and $\psi_{F_v}$ is trivial on this $\mathcal O_{F_v}$-module. Every prime that divides $2q_1$ splits in $K$ by Lemma~\ref{lem:field-parameters}, and $E=FK$. Hence a place of $F$ above $2$ splits in $E$, and a nonsplit place has odd residue characteristic. At a nonsplit place $\tfrac12$ is a unit, so $\psi_{F_v}(\tfrac12\langle a,b\rangle)=1$ and $\rho_v(a)\rho_v(b)=\rho_v(a+b)$. At a split place $\langle\mathscr V_w,\mathscr V_w\rangle=0$, hence $\langle a,b\rangle=\langle a_w,b_{\bar w}\rangle-\langle b_w,a_{\bar w}\rangle$ and
\begin{align*}
 \rho_v^\flat(a)\rho_v^\flat(b)
 &=\psi_{F_v}\bigl(\tfrac12\langle a_w,a_{\bar w}\rangle+\tfrac12\langle b_w,b_{\bar w}\rangle
   +\tfrac12\langle a_w,b_{\bar w}\rangle-\tfrac12\langle b_w,a_{\bar w}\rangle\bigr)\rho_v(a+b)\\
 &=\psi_{F_v}\bigl(-\langle b_w,a_{\bar w}\rangle\bigr)\rho_v^\flat(a+b)=\rho_v^\flat(a+b).
\end{align*}
The last step uses $(b_w,0),(0,a_{\bar w})\in gL_v$. Let $u$ be a vector fixed by $\rho_v^\flat(L_v)$ and let $a\notin L_v$. By (b) there is $\ell\in L_v$ with $\psi_{F_v}(\langle a,\ell\rangle)\ne1$. The commutation relation $\rho_v(\ell)^{-1}\rho_v(a)\rho_v(\ell)=\psi_{F_v}(\langle a,\ell\rangle)\rho_v(a)$ follows from \eqref{f1:eq:heisenberg-law}, and gives
\[
 \langle u',\rho_v(a)u\rangle=\langle\rho_v^\flat(\ell)u',\rho_v(a)\rho_v^\flat(\ell)u\rangle
 =\psi_{F_v}(\langle a,\ell\rangle)\langle u',\rho_v(a)u\rangle
\]
for a second fixed vector $u'$. Thus $\langle u',\rho_v(a)u\rangle=0$ for $a\notin L_v$, and $\langle u',\rho_v^\flat(a)u\rangle=\langle u',u\rangle$ for $a\in L_v$. If $u'$ is orthogonal to $u$, it is orthogonal to every $\rho_v(a)u$, and irreducibility gives $u=0$ or $u'=0$. The fixed space therefore has dimension at most one. For a character $\lambda$ of $L_v$ let $P_\lambda=\int_{L_v}\overline{\lambda(a)}\rho_v^\flat(a)\,da$ be the projection onto the vectors on which $\rho_v^\flat(L_v)$ acts by $\lambda$. By (b) every character of $L_v$ has the form $\lambda_b(a)=\psi_{F_v}(\langle b,a\rangle)$, and $\rho_v(b)$ maps the image of $P_1$ onto the image of $P_{\lambda_b}$ or of $P_{\lambda_b^{-1}}$. Since $\mathscr S_v$ is the Hilbert sum of the images of the $P_\lambda$, the projection $P_1$ is nonzero. This proves (c), and the two displayed evaluations with $u=u'=V_{0,v}$ give (d).
\end{proof}

\subsubsection*{Split places}
Let $v=w\bar w$ be a split place. Give $\mathscr V_w$ the Haar measure for which the $w$-component $L_w$ of $L_v$ has volume one, and let $|\det A|_w$ denote the module of $A\in\operatorname{GL}(\mathscr V_w)$. On $L^2(\mathscr V_w)$ define
\[
 (\rho_v(a)\phi)(X)=\psi_{F_v}\bigl(\langle X,a_{\bar w}\rangle+\tfrac12\langle a_w,a_{\bar w}\rangle\bigr)\phi(X+a_w)
 \qquad(a=(a_w,a_{\bar w})\in\mathscr V_v).
\]

\begin{lemma}\label{f1:lem:split}
These operators satisfy \eqref{f1:eq:heisenberg-law} at $v$ and form an irreducible representation, with $V_{0,v}=\one_{L_w}$. The operators
\[
 (\omega_{W,v}(g)\phi)(X)=\upsilon_w(\det g_w)^{-1}|\det g_w|_w^{-1/2}\phi(g_w^{-1}X)\qquad(g\in G_v)
\]
form a unitary representation of $G_v$ that satisfies \eqref{f1:eq:local-characterization}.
\end{lemma}
\begin{proof}
For $a,b\in\mathscr V_v$,
\begin{align*}
 (\rho_v(a)\rho_v(b)\phi)(X)
 &=\psi_{F_v}\bigl(\langle X,a_{\bar w}\rangle+\tfrac12\langle a_w,a_{\bar w}\rangle
  +\langle X+a_w,b_{\bar w}\rangle+\tfrac12\langle b_w,b_{\bar w}\rangle\bigr)\phi(X+a_w+b_w)\\
 &=\psi_{F_v}\bigl(\tfrac12\langle a_w,b_{\bar w}\rangle-\tfrac12\langle b_w,a_{\bar w}\rangle\bigr)
  (\rho_v(a+b)\phi)(X),
\end{align*}
and $\tfrac12\langle a_w,b_{\bar w}\rangle-\tfrac12\langle b_w,a_{\bar w}\rangle=\tfrac12\langle a,b\rangle$. The translations by $\mathscr V_w$ and the multiplications by the characters $\psi_{F_v}(\langle X,a_{\bar w}\rangle)$ have no common closed invariant subspace other than $0$ and $L^2(\mathscr V_w)$, which is the irreducibility of the Schr\"odinger representation \cite[\S\S1--6]{WeilRep}. For $a\in L_v$ the definition of $\rho_v^\flat$ gives
\[
 (\rho_v^\flat(a)\phi)(X)=\psi_{F_v}\bigl(\langle X+a_w,a_{\bar w}\rangle\bigr)\phi(X+a_w),
\]
and Lemma~\ref{f1:lem:lattice}(b) shows that these operators fix $\one_{L_w}$, a unit vector.

The operators $\omega_{W,v}(g)$ are unitary and multiplicative in $g$. An element $g\in G_v$ has components $(g_w,g_{\bar w})$ with $\langle g_wX,g_{\bar w}Y\rangle=\langle X,Y\rangle$. Hence
\begin{align*}
 (\omega_{W,v}(g)\rho_v(a)\omega_{W,v}(g)^{-1}\phi)(X)
 &=\psi_{F_v}\bigl(\langle g_w^{-1}X,a_{\bar w}\rangle+\tfrac12\langle a_w,a_{\bar w}\rangle\bigr)\phi(X+g_wa_w)\\
 &=\psi_{F_v}\bigl(\langle X,g_{\bar w}a_{\bar w}\rangle+\tfrac12\langle g_wa_w,g_{\bar w}a_{\bar w}\rangle\bigr)\phi(X+g_wa_w),
\end{align*}
which equals $(\rho_v(ga)\phi)(X)$. Let $d_1,\ldots,d_N$ be the elementary-divisor valuations of $g_w$ on $L_w$. The dual lattice relation gives the valuations $-d_1,\ldots,-d_N$ for $g_{\bar w}$ on $L_{\bar w}$. Hence $s_w=\sum_i\max(0,-d_i)$ and $s_{\bar w}=\sum_i\max(0,d_i)$. The identity $\upsilon(t\bar t)=1$ of Lemma~\ref{lem:unramified-splitting} gives $\upsilon_{\bar w}(\varpi_{\bar w})=\upsilon_w(\varpi_w)^{-1}$. With $q=q_w=q_{\bar w}$ we obtain
\begin{align*}
 \Delta_v(g)&=\upsilon_w(\varpi_w)^{s_w-s_{\bar w}}q^{(s_w+s_{\bar w})/2}
 =\upsilon_w(\det g_w)^{-1}q^{\frac12\sum_i|d_i|},\\
 \langle\one_{L_w},\omega_{W,v}(g)\one_{L_w}\rangle
 &=\upsilon_w(\det g_w)^{-1}|\det g_w|_w^{-1/2}\operatorname{vol}(L_w\cap g_wL_w)\\
 &=\upsilon_w(\det g_w)^{-1}q^{\frac12\sum_id_i-\sum_i\max(0,d_i)}
 =\upsilon_w(\det g_w)^{-1}q^{-\frac12\sum_i|d_i|}.
\end{align*}
Since $\upsilon_w$ is unitary, the last number equals $\overline{\Delta_v(g)}^{\,-1}$.
\end{proof}

\subsubsection*{Nonsplit finite places}
Let $v$ be a nonsplit finite place and $w$ the place of $E$ above it. Lemma~\ref{lem:unramified-splitting} and the proof of Lemma~\ref{f1:lem:lattice} show that $E_w/F_v$ is unramified with odd residue characteristic. Thus $q_w=q_v^2$, a uniformizer $\varpi$ of $F_v$ is a uniformizer of $E_w$, and $\upsilon_w(\varpi)=\eta_{E/F,v}(\varpi)=-1$. Consequently
\[
 \Delta_v(g)=(-q_v)^{s_w(g)}\qquad(g\in G_v).
\]
The lattice $L_v$ is unimodular for $h_v$ with the orthonormal basis $(b_i)$. For $u\in L_v$ with $h_v(u,u)\in\mathcal O_{F_v}^\times$ and $c\in E_w$ with $c\bar c=1$, the quasi-reflection
\[
 \tau_{u,c}(y)=y-(1-c)\frac{h_v(u,y)}{h_v(u,u)}u
\]
belongs to $K_v$. It multiplies $u$ by $c$, fixes the orthogonal complement of $u$ and has determinant $c$.

\begin{lemma}\label{f1:lem:reflections}
The quasi-reflections $\tau_{u,c}$ with $u\in L_v$ and $h_v(u,u)\in\mathcal O_{F_v}^\times$ generate $K_v$. Each of them has the form $k\tau_{b_1,c}k^{-1}$ with $k\in K_v$.
\end{lemma}
\begin{proof}
Let $u\in L_v$ with $h_v(u,u)\in\mathcal O_{F_v}^\times$. The norm map of the unramified extension is surjective on units. Choose $\lambda\in\mathcal O_{E_w}^\times$ with $h_v(\lambda u,\lambda u)=1$. Then $L_v=\mathcal O_{E_w}\lambda u\oplus(u^\perp\cap L_v)$, and the second summand is unimodular. The proof of Lemma~\ref{lem:finite-frames} gives it an orthonormal basis. The element $k$ that maps $(b_i)$ to the resulting orthonormal basis of $L_v$ belongs to $K_v$ and satisfies $kb_1=\lambda u$. Hence $\tau_{u,c}=\tau_{\lambda u,c}=k\tau_{b_1,c}k^{-1}$.

We prove the generation by induction on $N$. For $N=1$ the group $K_v$ consists of the maps $\tau_{b_1,c}$. Let $N\ge2$, $k\in K_v$ and $y_1=kb_1$. For $c'\in E_w$ of norm one put $\sigma=h_v(b_1,c'y_1)=c'h_v(b_1,y_1)$. We claim that some $c'$ gives $2-\sigma-\bar\sigma\in\mathcal O_{F_v}^\times$. If $h_v(b_1,y_1)$ is not a unit, every $c'$ has this property, since $2$ is a unit. Otherwise the reductions of the elements $c'h_v(b_1,y_1)$ form a fiber of the norm map of the residue fields. This fiber has $q_v+1$ elements, and at most two elements of a fiber have the same trace. Since $(q_v+1)/2\ge2$, some $c'$ has $\sigma+\bar\sigma\not\equiv2$ modulo $\varpi$. Fix such $c'$ and put
\[
 u=b_1-c'y_1,\qquad c=-\frac{1-\sigma}{1-\bar\sigma}.
\]
Then $h_v(u,u)=2-\sigma-\bar\sigma$ is a unit, $c\bar c=1$ and $h_v(u,b_1)=1-\bar\sigma$. Therefore
\[
 \tau_{u,c}(b_1)=b_1-(1-c)\frac{1-\bar\sigma}{2-\sigma-\bar\sigma}u=b_1-u=c'y_1.
\]
The element $k'=\tau_{u,c}^{-1}k\,\tau_{b_1,c'}$ of $K_v$ fixes $b_1$. It preserves $b_1^\perp\cap L_v$, a unimodular lattice of rank $N-1$ with the orthonormal basis $b_2,\ldots,b_N$. By induction $k'$ is a product of quasi-reflections along vectors of unit norm in this lattice, and these extend by the identity on $b_1$.
\end{proof}

We use the following form of Kudla's splitting theorem \cite[Theorem~3.1]{KudlaSplitting} (see also \cite[(0.2)]{HKS}), recalled in \cite[(1.5), (1.15)--(1.19)]{HKS}. For the dual pair of $U(\mathscr V_v)$ and the unitary group of a skew-Hermitian space of dimension one, and a character of $E_w^\times$ with restriction $\eta_{E/F,v}$ to $F_v^\times$, the metaplectic extension splits over $U(\mathscr V_v)$. For a general nondegenerate space the existence statement follows from the splitting for the split space $\mathscr V_v\oplus(-\mathscr V_v)$ by restriction along $g\mapsto(g,1)$ \cite[\S1]{HKS}. The restricted operator commutes with the Heisenberg representation of the second summand, so irreducibility makes it an operator on the first summand tensored with the identity. The character $\upsilon_w$ has the required restriction. Hence there is a homomorphism $\omega'_v$ from $G_v$ to the unitary group of $\mathscr S_v$ with

\begin{equation}\label{f1:eq:kudla-input}
 \omega'_v(g)\rho_v(a)\omega'_v(g)^{-1}=\rho_v(ga)\qquad(g\in G_v,\ a\in\mathscr V_v).
\end{equation}
The argument below uses the existence of one such homomorphism. It does not use the formula for the splitting.

\begin{proposition}\label{f1:prop:nonsplit}
At a nonsplit finite place $v$ there is a homomorphism $\omega_{W,v}$ from $G_v$ to the unitary group of $\mathscr S_v$ that satisfies \eqref{f1:eq:local-characterization}.
\end{proposition}
\begin{proof}
Let $\omega'_v$ be as in \eqref{f1:eq:kudla-input}. For $k\in K_v$ and $a\in L_v$ we have
\[
 \rho_v(a)\omega'_v(k)V_{0,v}=\omega'_v(k)\rho_v(k^{-1}a)V_{0,v}=\omega'_v(k)V_{0,v}.
\]
By Lemma~\ref{f1:lem:lattice}(c) the vector $\omega'_v(k)V_{0,v}$ is a multiple of $V_{0,v}$. In particular $\omega'_v(\tau_{b_1,c})V_{0,v}=\kappa_0(c)V_{0,v}$ for a character $\kappa_0$ of the group of elements of norm one in $E_w$. Put
\[
 \omega_{W,v}(g)=\kappa_0(\det g)^{-1}\omega'_v(g).
\]
This is a homomorphism with the first property in \eqref{f1:eq:local-characterization}, and $\omega_{W,v}(k)V_{0,v}=\lambda(k)V_{0,v}$ for a character $\lambda$ of $K_v$ with $\lambda(\tau_{b_1,c})=1$. Lemma~\ref{f1:lem:reflections} gives $\lambda=1$. Hence $K_v$ fixes $V_{0,v}$, and the function
\[
 \Xi(g)=\langle V_{0,v},\omega_{W,v}(g)V_{0,v}\rangle
\]
satisfies $\Xi(k_1gk_2)=\Xi(g)$ for $k_1,k_2\in K_v$.

We compute $\Xi$ on a hyperbolic plane. Let $e,f\in L_v$ with $h_v(e,e)=h_v(f,f)=0$ and $h_v(e,f)=1$, and let $M=\{e,f\}^\perp$. Then $L_v=\mathcal O_{E_w}e\oplus\mathcal O_{E_w}f\oplus(M\cap L_v)$. Choose $\delta\in\mathcal O_{E_w}^\times$ with $\bar\delta=-\delta$ and put $f'=\delta f$, $c_0=c_v\delta\in F_v^\times$. Then
\[
 \langle xe,yf'\rangle=c_0\operatorname{Tr}_{E_w/F_v}(\bar xy)\qquad(x,y\in E_w).
\]
The trace form is perfect on $\mathcal O_{E_w}$, so Lemma~\ref{f1:lem:lattice}(b) shows that the character $\psi'(t)=\psi_{F_v}(c_0t)$ of $F_v$ is trivial on $\mathcal O_{F_v}$ and nontrivial on $\varpi^{-1}\mathcal O_{F_v}$. Let $(\rho_M,\mathscr S_M)$ be the Heisenberg representation of $M$ with its vector $V_{0,M}$ fixed by $\rho_M(M\cap L_v)$. By the uniqueness of the irreducible representation with the law \eqref{f1:eq:heisenberg-law} we may take $\mathscr S_v=L^2(E_w)\otimes\mathscr S_M$, with $\operatorname{vol}(\mathcal O_{E_w})=1$ and
\[
 \rho_v(xe+yf'+m)=\psi_{F_v}\bigl(\tfrac12\langle xe,yf'\rangle\bigr)M_yT_x\otimes\rho_M(m),
\]
where $(T_x\phi)(t)=\phi(t+x)$ and $(M_y\phi)(t)=\psi'(\operatorname{Tr}_{E_w/F_v}(\bar ty))\phi(t)$. The vector $\one_{\mathcal O_{E_w}}\otimes V_{0,M}$ is a unit vector fixed by $\rho_v(L_v)$, so we may take it for $V_{0,v}$. The matrices in $\operatorname{SL}_2(F_v)$, acting on the basis $(e,f')$ and trivially on $M$, preserve $h_v$. For $a\in F_v^\times$ and $y\in F_v$ write
\[
 m(a)=\begin{pmatrix}a&0\\0&a^{-1}\end{pmatrix},\quad
 n(y)=\begin{pmatrix}1&y\\0&1\end{pmatrix},\quad
 n^-(y)=\begin{pmatrix}1&0\\y&1\end{pmatrix},\quad
 w_0=n(1)n^-(-1)n(1).
\]
A direct multiplication gives

\begin{equation}\label{f1:eq:sl2-relation}
 m(a)=n(a)\,n^-(-a^{-1})\,n(a)\,w_0^{-1}.
\end{equation}
Each of these elements commutes with $\rho_v(M)$, so its image under $\omega_{W,v}$ has the form $B\otimes1$ with $B$ a unitary operator on $L^2(E_w)$. Define $(D_a\phi)(t)=|a|_w^{-1/2}\phi(a^{-1}t)$ and $(N_y\phi)(t)=\psi'(-y\,t\bar t)\phi(t)$. A direct calculation with $T_x$ and $M_y$ shows that $D_a\otimes1$ and $N_y\otimes1$ satisfy the first relation in \eqref{f1:eq:local-characterization} for $m(a)$ and $n^-(y)$, respectively. Hence
\[
 \omega_{W,v}(m(a))=c(a)D_a\otimes1,\qquad\omega_{W,v}(n^-(y))=\beta(y)N_y\otimes1,
\]
with characters $c$ of $F_v^\times$ and $\beta$ of $F_v$. The relations $m(2)n^-(y)m(2)^{-1}=n^-(y/4)$ and $D_2N_yD_2^{-1}=N_{y/4}$ give $\beta(3y/4)=1$ for every $y$, so $\beta=1$. The elements $m(a)$ with $a\in\mathcal O_{F_v}^\times$, $n(\varpi)$ and $w_0$ belong to $K_v$ and fix $V_{0,v}$. Since $D_a\one_{\mathcal O_{E_w}}=\one_{\mathcal O_{E_w}}$ for a unit $a$, the character $c$ is unramified. We apply \eqref{f1:eq:sl2-relation} with $a=\varpi$ to $V_{0,v}$ and take the inner product with $V_{0,v}$. This gives
\begin{align*}
 c(\varpi)\langle\one_{\mathcal O_{E_w}},D_\varpi\one_{\mathcal O_{E_w}}\rangle
 &=\langle\one_{\mathcal O_{E_w}},N_{-\varpi^{-1}}\one_{\mathcal O_{E_w}}\rangle
 =\int_{\mathcal O_{E_w}}\psi'(\varpi^{-1}t\bar t)\,dt\\
 &=q_v^{-2}\Bigl(1+(q_v+1)\sum_{r\in\mathbb F_{q_v}^\times}\psi_0(r)\Bigr)=-q_v^{-1},
\end{align*}
where $\psi_0$ is the nontrivial character $r\mapsto\psi'(\varpi^{-1}r)$ of the residue field of $F_v$, and each nonzero residue class is the norm of $q_v+1$ classes of $\mathcal O_{E_w}$ modulo $\varpi$. The left side equals $c(\varpi)q_v\operatorname{vol}(\varpi\mathcal O_{E_w})=c(\varpi)q_v^{-1}$. Therefore $c(\varpi)=-1$, and for every integer $j$

\begin{equation}\label{f1:eq:plane-coefficient}
 \Xi(m(\varpi^j))=c(\varpi)^j\,|\varpi^j|_w^{-1/2}\operatorname{vol}\bigl(\mathcal O_{E_w}\cap\varpi^j\mathcal O_{E_w}\bigr)
 =(-1)^jq_v^{\,j-2\max(j,0)}=(-q_v)^{-|j|}.
\end{equation}

Now let $g\in G_v$ be arbitrary. The stabilizer $K_v$ of the unimodular lattice $L_v$ is a hyperspecial maximal compact subgroup of the unramified group $G_v$. The Cartan decomposition \cite[\S3.3.3]{f1:TitsCorvallis} gives $k_1,k_2\in K_v$, pairwise orthogonal pairs $(e_i,f_i)$, $1\le i\le r$, in $L_v$ as above, and integers $j_1,\ldots,j_r$ such that $g=k_1ak_2$, where $a$ multiplies $e_i$ by $\varpi^{j_i}$ and $f_i$ by $\varpi^{-j_i}$ and fixes the orthogonal complement of these vectors. The element $a$ is a product of commuting elements $m_i(\varpi^{j_i})$ attached to the planes. Repeating the tensor decomposition for all $r$ planes and applying \eqref{f1:eq:plane-coefficient} in each factor gives
\[
 \Xi(g)=\Xi(a)=\prod_{i=1}^r(-q_v)^{-|j_i|}.
\]
The elementary divisors of $g$ on $L_v$ are those of $a$, namely $\varpi^{\pm j_i}$ and $1$. Hence $s_w(g)=\sum_i|j_i|$ and $\Xi(g)=(-q_v)^{-s_w(g)}=\overline{\Delta_v(g)}^{\,-1}$.
\end{proof}

\subsubsection*{Real places}
Fix $\tau\in\Phi$ and write $G=G_\tau$, the unitary group of the form $\sum_i\epsilon_i\bar a_ib_i$ on $\C^N$. By the uniqueness of the irreducible representation with the law \eqref{f1:eq:heisenberg-law} we may realize $\mathscr S_\tau$ as the Fock space with a unit vector $\Omega$ and operators $A_i,A_i^\dagger$, $1\le i\le N$, that satisfy $[A_i,A_j^\dagger]=\delta_{ij}$, $[A_i,A_j]=0$ and $A_i\Omega=0$. The vectors $\prod_i(A_i^\dagger)^{m_i}\Omega$ span a dense subspace $\mathscr F^{\rm fin}$. Put
\[
 (\alpha_i,\beta_i)=\begin{cases}(A_i^\dagger,A_i),&\epsilon_i=1,\\(-A_i,A_i^\dagger),&\epsilon_i=-1,\end{cases}
 \qquad
 \Pi(a)=s\sum_{i=1}^N\bigl(a_i\alpha_i-\epsilon_i\bar a_i\beta_i\bigr)\quad(a\in\C^N).
\]
Then $[\beta_i,\alpha_j]=\delta_{ij}$, $[\alpha_i,\alpha_j]=[\beta_i,\beta_j]=0$, the operator $\Pi(a)$ is skew-symmetric on $\mathscr F^{\rm fin}$, and
\[
 [\Pi(a),\Pi(b)]=s^2\sum_{i=1}^N\epsilon_i(a_i\bar b_i-\bar a_ib_i)=-2is^2\operatorname{Im}h(a,b).
\]
The unitary operators $\rho_\tau(a)=\exp\Pi(a)$ therefore satisfy $\rho_\tau(a)\rho_\tau(b)=e^{-is^2\operatorname{Im}h(a,b)}\rho_\tau(a+b)$. The fixed embedding of $K$ maps $\sqrt{-d}$ to $i\sqrt d$, which is the convention behind the identity $R=\operatorname{Im}H/\pi$ of Section~\ref{sec:coherent-realization}. Hence $\tau(\jmath)=(i\sqrt d)^{-1}$, and with $\psi_\infty(t)=e^{-2\pi it}$ we get $\psi_\infty(\tfrac12\langle a,b\rangle)=e^{-2\pi i\operatorname{Im}h(a,b)/\sqrt d}=e^{-is^2\operatorname{Im}h(a,b)}$. This is the law \eqref{f1:eq:heisenberg-law}. The coherent vectors satisfy $\langle\Omega,\rho_\tau(a)\Omega\rangle=e^{-s^2\sum_i|a_i|^2/2}$, so $\Omega$ is the vector $V_{0,\tau}$ of \eqref{f1:eq:real-vacuum}. For $X\in\mathfrak{gl}_N(\C)$ define the operator
\[
 Q(X)=\sum_{i,j=1}^NX_{ij}\alpha_i\beta_j
\]
on $\mathscr F^{\rm fin}$. Let $\mathfrak g=\{X:X^*\epsilon+\epsilon X=0\}$ denote the Lie algebra of $G$, with $\epsilon=\operatorname{diag}(\epsilon_i)$.

\begin{lemma}\label{f1:lem:oscillator-algebra}
The map $Q$ is a homomorphism of Lie algebras. For $X\in\mathfrak g$ the operator $Q(X)$ is skew-symmetric and $[Q(X),\Pi(a)]=\Pi(Xa)$ for every $a\in\C^N$. If $X_{ij}=0$ whenever $\epsilon_i=1$ and $\epsilon_j=-1$, then $Q(X)\Omega=-\bigl(\sum_{\epsilon_i=-1}X_{ii}\bigr)\Omega$.
\end{lemma}
\begin{proof}
The commutation relations give $[\alpha_i\beta_j,\alpha_k\beta_l]=\delta_{jk}\alpha_i\beta_l-\delta_{il}\alpha_k\beta_j$, hence $[Q(X),Q(Y)]=Q(XY)-Q(YX)$. They also give $[\alpha_i\beta_j,\alpha_k]=\delta_{jk}\alpha_i$ and $[\alpha_i\beta_j,\beta_k]=-\delta_{ik}\beta_j$. Therefore
\[
 [Q(X),\Pi(a)]=s\sum_i(Xa)_i\alpha_i+s\sum_j\Bigl(\sum_i\epsilon_i\bar a_iX_{ij}\Bigr)\beta_j .
\]
For $X\in\mathfrak g$ we have $\epsilon_iX_{ij}=-\epsilon_j\overline{X_{ji}}$, so the second sum equals $-s\sum_j\epsilon_j\overline{(Xa)_j}\beta_j$ and the right side is $\Pi(Xa)$. The adjoint of $\alpha_i\beta_j$ on $\mathscr F^{\rm fin}$ is $\epsilon_i\epsilon_j\alpha_j\beta_i$, and the same relation gives the skew-symmetry of $Q(X)$. Finally $\alpha_i\beta_j\Omega=0$ if $\epsilon_j=1$, and $\alpha_i\beta_j\Omega=-A_iA_j^\dagger\Omega=-\delta_{ij}\Omega$ if $\epsilon_i=\epsilon_j=-1$.
\end{proof}

We use the Segal--Shale--Weil representation in the Fock realization \cite{f1:KashiwaraVergne,HoweRemarks}. The positive complex polarization is obtained by conjugating the negative coordinates. On the maximal compact subgroup $K_G=U(p)\times U(q)$ its complex determinant is $\det k_+\,\overline{\det k_-}$. The inverse image of $K_G$ in the metaplectic double cover is the square-root cover of this determinant. The inclusion $K_G\hookrightarrow G$ is a homotopy equivalence by the Cartan decomposition, and
\[
 \det k_+\,\overline{\det k_-}=(\det k) (\det k_-)^{-2}.
\]
Consequently the pullback of the metaplectic cover to $G$ is isomorphic to the double cover $\{(g,z):z^2=\det g\}$, with multiplication $(g,z)(g',z')=(gg',zz')$. Multiplying the genuine oscillator representation on this cover by the character $(g,z)\mapsto z$ cancels the action of its nontrivial central element. We obtain a continuous homomorphism $\omega'_\tau$ on $G$ with $\omega'_\tau(g)\rho_\tau(a)\omega'_\tau(g)^{-1}=\rho_\tau(ga)$. In the Fock realization finite polynomials are smooth vectors; the infinitesimal symplectic action consists of quadratic creation and annihilation operators and preserves $\mathscr F^{\rm fin}$.

\begin{proposition}\label{f1:prop:real}
There is a continuous homomorphism $\omega_{W,\tau}$ from $G$ to the unitary group of $\mathscr S_\tau$ that satisfies \eqref{f1:eq:local-characterization}, that is,
\[
 \omega_{W,\tau}(g)\rho_\tau(a)\omega_{W,\tau}(g)^{-1}=\rho_\tau(ga),\qquad
 \langle\Omega,\omega_{W,\tau}(g)\Omega\rangle=(\det g_{--})^{-1}.
\]
Its differential on $\mathscr F^{\rm fin}$ is $Q$.
\end{proposition}
\begin{proof}
Differentiating the covariance of $\omega'_\tau$ on $\mathscr F^{\rm fin}$ gives $[d\omega'_\tau(X),\Pi(a)]=\Pi(Xa)$ for $X\in\mathfrak g$. By Lemma~\ref{f1:lem:oscillator-algebra} the operator $d\omega'_\tau(X)-Q(X)$ commutes with every $\Pi(a)$. The operators $\Pi(e_i)$ and $\Pi(ie_i)$ span the same space as $A_i$ and $A_i^\dagger$, so it commutes with every $A_i$ and $A_i^\dagger$. It maps $\Omega$ to a vector of $\mathscr F^{\rm fin}$ that every $A_i$ annihilates, a multiple $\lambda(X)\Omega$, and it then equals $\lambda(X)$ on $\mathscr F^{\rm fin}$. Both $d\omega'_\tau$ and $Q$ are homomorphisms of Lie algebras, so the linear form $\lambda$ vanishes on $[\mathfrak g,\mathfrak g]$, the matrices of trace zero in $\mathfrak g$. Thus $\lambda(X)=c\operatorname{tr}X$. Let $X_0$ be the matrix with the entry $i$ in position $(1,1)$ and zero elsewhere. Then $Q(X_0)\Omega$ equals $0$ or $-i\Omega$, according to the sign $\epsilon_1$, and $\exp(2\pi X_0)=1$. Hence $\Omega=\omega'_\tau(\exp(2\pi X_0))\Omega=e^{2\pi ic}\Omega$ and $c\in\Z$. The homomorphism
\[
 \omega_{W,\tau}(g)=(\det g)^{-c}\omega'_\tau(g)
\]
has differential $Q$ on $\mathscr F^{\rm fin}$ and satisfies the covariance relation.

Put $f(g)=\langle\Omega,\omega_{W,\tau}(g)\Omega\rangle$ and $\varphi(g)=(\det g_{--})^{-1}$. For $g\in G$ the relation $g^*\epsilon g=\epsilon$ gives $g_{--}^*g_{--}=1+g_{+-}^*g_{+-}$, so $g_{--}$ is invertible and $\varphi$ is a smooth function without zeros on $G$. Since $\Omega$ is a smooth vector, $f$ is continuously differentiable. For a continuously differentiable function $F$ on $G$ and $X\in\mathfrak g$ put
\[
 (R_XF)(g)=\frac{d}{dt}F(g\exp tX)\Big|_{t=0},\qquad(L_XF)(g)=\frac{d}{dt}F(\exp(tX)g)\Big|_{t=0},
\]
and extend both operators complex linearly to $X\in\mathfrak{gl}_N(\C)$. Then $(L_XF)(g)=(R_{g^{-1}Xg}F)(g)$. Let $\mathfrak k_{\C}$ denote the matrices with $X_{ij}=0$ for $\epsilon_i\ne\epsilon_j$, let $\mathfrak p^+$ denote the matrices with $X_{ij}=0$ unless $\epsilon_i=1$ and $\epsilon_j=-1$, and let $\mathfrak p^-$ denote the matrices with $X_{ij}=0$ unless $\epsilon_i=-1$ and $\epsilon_j=1$. The conjugation of $\mathfrak{gl}_N(\C)$ with fixed space $\mathfrak g$ is $\theta(X)=-\epsilon X^*\epsilon$, and $\theta(\mathfrak p^+)=\mathfrak p^-$.

For $X\in\mathfrak g$ the skew-symmetry of $Q(X)$ on smooth vectors gives
\[
 (R_Xf)(g)=\langle\Omega,\omega_{W,\tau}(g)Q(X)\Omega\rangle,\qquad
 (L_Xf)(g)=-\langle Q(X)\Omega,\omega_{W,\tau}(g)\Omega\rangle.
\]
The inner product is conjugate linear in its first argument, so the complex linear extensions are $(R_Xf)(g)=\langle\Omega,\omega_{W,\tau}(g)Q(X)\Omega\rangle$ and $(L_Xf)(g)=-\langle Q(\theta X)\Omega,\omega_{W,\tau}(g)\Omega\rangle$ for $X\in\mathfrak{gl}_N(\C)$. Lemma~\ref{f1:lem:oscillator-algebra} gives
\[
 R_Xf=-\operatorname{tr}(X_{--})f\quad(X\in\mathfrak k_{\C}\oplus\mathfrak p^-),\qquad
 L_Xf=0\quad(X\in\mathfrak p^+).
\]
The function $\varphi$ extends holomorphically to the invertible matrices with $\det g_{--}\ne0$, so its operators $R_X$ and $L_X$ for complex $X$ are derivatives along $g\exp tX$ and $\exp(tX)g$. For $X\in\mathfrak k_{\C}\oplus\mathfrak p^-$ the matrix $\exp tX$ has zero block in the positions with $\epsilon_i=1$, $\epsilon_j=-1$, so $(g\exp tX)_{--}=g_{--}\exp(tX_{--})$. For $X\in\mathfrak p^+$ the rows of $\exp(tX)g$ with $\epsilon_i=-1$ are those of $g$. Hence $\varphi$ satisfies the same two equations as $f$. The quotient $u=f/\varphi$ therefore satisfies $R_Xu=0$ for $X\in\mathfrak k_{\C}\oplus\mathfrak p^-$ and $R_{g^{-1}Xg}u(g)=0$ for $X\in\mathfrak p^+$.

Let $g\in G$. Since $g_{--}$ is invertible, block elimination gives $g=n\,k\,n'$ with $n-1\in\mathfrak p^+$, $n'-1\in\mathfrak p^-$ and an invertible matrix $k\in\mathfrak k_{\C}$. The subspace $\mathfrak p^+$ is abelian and stable under conjugation by $k$, and $\mathfrak k_{\C}\oplus\mathfrak p^-$ is stable under conjugation by $n'$. Consequently
\[
 g^{-1}\mathfrak p^+g+\mathfrak k_{\C}+\mathfrak p^-
 =n'^{-1}\bigl(\mathfrak p^++\mathfrak k_{\C}+\mathfrak p^-\bigr)n'=\mathfrak{gl}_N(\C).
\]
The differential of $u$ vanishes at every point of the connected group $G$, and $u(1)=1$. Hence $f=\varphi$.
\end{proof}

\subsubsection*{The hyperbolic plane}
Let $H=Ee\oplus Ef$ with $h(e,e)=h(f,f)=0$ and $h(e,f)=1$. At a finite place put $L_v^H=\mathcal O_{E_v}e\oplus\alpha_v\bar\alpha_v\mathcal O_{E_v}f$, which is unimodular for $h_v$. At a nonsplit place it has an orthonormal basis by the proof of Lemma~\ref{lem:finite-frames}, and at a split place dual bases of its two components give one. At $\tau\in\Phi$ use the basis $e_\pm=(e\pm f)/\sqrt2$, with $h(e_\pm,e_\pm)=\pm1$. These choices make $H$ a framed Hermitian space of rank two. For $z\in E_v^\times$ let $m(z)\in U(H_v)$ denote the element with $m(z)e=ze$ and $m(z)f=\bar z^{-1}f$. Realize the Heisenberg representation of $H_v$ on $L^2(E_v)$ by
\[
 \rho_v^H(xe+yf)=\psi_{F_v}\bigl(\tfrac12\langle xe,yf\rangle\bigr)M_yT_x,\qquad
 (T_x\phi)(t)=\phi(t+x),\quad(M_y\phi)(t)=\psi_{F_v}(\langle te,yf\rangle)\phi(t),
\]
and put $(D_z\phi)(t)=|z|_v^{-1/2}\phi(z^{-1}t)$, where $|z|_v$ is the module of $z$ on $E_v$. Write $\upsilon_v=\prod_{w\mid v}\upsilon_w$ at a finite place and $\upsilon_\tau(z)=z/|z|$ at $\tau\in\Phi$.

\begin{lemma}\label{f1:lem:levi}
Let $v$ be a place of $F$ and let $\omega_{W,v}^H$ be the homomorphism of \eqref{f1:eq:local-characterization} for the framed space $H$. Then
\[
 \omega_{W,v}^H(m(z))=\upsilon_v(z)^{-1}D_z\qquad(z\in E_v^\times).
\]
\end{lemma}
\begin{proof}
The identities $D_zT_xD_z^{-1}=T_{zx}$, $D_zM_yD_z^{-1}=M_{\bar z^{-1}y}$ and $\langle zxe,\bar z^{-1}yf\rangle=\langle xe,yf\rangle$ show that $D_z$ satisfies the first relation in \eqref{f1:eq:local-characterization} for $m(z)$. Hence $\omega_{W,v}^H(m(z))=c\,D_z$ with
\[
 c=\frac{\overline{\Delta_v(m(z))}^{\,-1}}{\langle V_{0,v},D_zV_{0,v}\rangle}.
\]
At a finite place the computation in the proof of Lemma~\ref{f1:lem:split}, together with Lemma~\ref{f1:lem:lattice}, shows that $\rho_v^{H,\flat}(xe+yf)=M_yT_x$ on $L_v^H$ and that $V_{0,v}=\one_{\mathcal O_{E_v}}$ for the Haar measure with $\operatorname{vol}(\mathcal O_{E_v})=1$.

Let $v$ be nonsplit and $n=v_w(z)$. The elementary divisors of $m(z)$ on $L_v^H$ have valuations $n$ and $-n$, so $\overline{\Delta_v(m(z))}^{\,-1}=(-q_v)^{-|n|}$. Also $\langle\one_{\mathcal O_{E_w}},D_z\one_{\mathcal O_{E_w}}\rangle=q_w^{n/2}\operatorname{vol}(\mathcal O_{E_w}\cap z\mathcal O_{E_w})=q_v^{-|n|}$. Hence $c=(-1)^n=\upsilon_w(z)^{-1}$.

Let $v=w\bar w$ be split and put $n_w=v_w(z_w)$, $n_{\bar w}=v_{\bar w}(z_{\bar w})$. On the $w$-component $m(z)$ has valuations $n_w,-n_{\bar w}$, and on the $\bar w$-component $n_{\bar w},-n_w$. Thus $s_w-s_{\bar w}=n_{\bar w}-n_w$ and $s_w+s_{\bar w}=|n_w|+|n_{\bar w}|$. With $q=q_w$ and $\upsilon_{\bar w}(\varpi_{\bar w})=\upsilon_w(\varpi_w)^{-1}$,
\[
 \overline{\Delta_v(m(z))}^{\,-1}=\upsilon_w(\varpi_w)^{n_{\bar w}-n_w}q^{-(|n_w|+|n_{\bar w}|)/2},
 \qquad
 \langle\one_{\mathcal O_{E_v}},D_z\one_{\mathcal O_{E_v}}\rangle=q^{-(|n_w|+|n_{\bar w}|)/2}.
\]
Hence $c=\upsilon_w(z_w)^{-1}\upsilon_{\bar w}(z_{\bar w})^{-1}=\upsilon_v(z)^{-1}$.

Let $v=\tau\in\Phi$. Here $\psi_\tau(\langle te,yf\rangle)=e^{-2is^2\operatorname{Im}(\bar ty)}$. For $\phi_0(t)=(2s^2/\pi)^{1/2}e^{-s^2|t|^2}$ in $L^2(\C)$ with Lebesgue measure, completing the square gives
\[
 \langle\phi_0,M_yT_x\phi_0\rangle=e^{-s^2(|x|^2+|y|^2)/2}e^{is^2\operatorname{Im}(\bar xy)},
 \qquad
 \langle\phi_0,\rho_\tau^H(xe+yf)\phi_0\rangle=e^{-s^2(|x|^2+|y|^2)/2}.
\]
In the basis $e_\pm$ the vector $xe+yf$ has coordinates $(x\pm y)/\sqrt2$, whose squared absolute values sum to $|x|^2+|y|^2$. Thus $\phi_0$ is the vector $V_{0,\tau}$ of \eqref{f1:eq:real-vacuum}. The matrix of $m(z)$ in the basis $e_\pm$ has lower right entry $(z+\bar z^{-1})/2$, so $\overline{\Delta_\tau(m(z))}^{\,-1}=2\bar z/(|z|^2+1)$. Finally $|z|_\tau=|z|^2$ and
\[
 \langle\phi_0,D_z\phi_0\rangle=\frac{2s^2}{\pi|z|}\int_{\C}e^{-s^2(1+|z|^{-2})|t|^2}\,dt=\frac{2|z|}{|z|^2+1}.
\]
Hence $c=\bar z/|z|=\upsilon_\tau(z)^{-1}$.
\end{proof}

\subsubsection*{Proof of Theorem~\ref{hyp:cm-model}}
\begin{proof}
Lemma~\ref{f1:lem:split} and Propositions~\ref{f1:prop:nonsplit} and \ref{f1:prop:real} give homomorphisms $\omega_{W,v}$ with \eqref{f1:eq:local-characterization} at every place. For $k\in K_v$ the multiplier $\Delta_v(k)$ equals one, so the unit vector $\omega_{W,v}(k)V_{0,v}$ has inner product one with $V_{0,v}$ and equals it. For $g\in U(\mathscr V)(\mathbb A_F)$ almost all operators $\omega_{W,v}(g_v)$ therefore fix $V_{0,v}$, and their tensor product $\omega_W(g)=\otimes_v\omega_{W,v}(g_v)$ acts on $\mathscr S$. The map $\omega_W$ is a homomorphism and satisfies \eqref{f1:eq:model-characterization}, since $\Delta(g)=\prod_v\Delta_v(g_v)$. This proves the existence, part (i) and, by Lemma~\ref{f1:lem:split}, part (iii).

For part (ii) let $g$ be a finite element and put $P_g=\int_L\rho^\flat(gx)\,dx$. By Lemma~\ref{f1:lem:lattice}(c) and the relation $\omega_W(g)\rho^\flat(x)\omega_W(g)^{-1}=\rho^\flat(gx)$, the operator $P_g$ is the orthogonal projection onto the line of $\omega_W(g)V_0$. Hence
\[
 P_gV_0=\langle\omega_W(g)V_0,V_0\rangle\,\omega_W(g)V_0=\Delta_f(g)^{-1}\omega_W(g)V_0 .
\]
The determinant of a basis matrix $U_g$ of $L_g$ has valuation $s_w$ at $w$, so $\chi_f(\det U_g)=\Delta_f(g)$ and $\omega_W(g)V_0=V_g^{\mathrm{int}}$. For $x_0\in L_g$ we have $gx_0\in L$ and $\rho^\flat(g(x+x_0))V_0=\rho^\flat(gx)\rho^\flat(gx_0)V_0=\rho^\flat(gx)V_0$. The integrand is constant on the cosets of $L_g$, whose volume is $[L:L_g]^{-1}=I_g^{-1}$. This gives the sum.

For part (iv) put $B=\int_{\mathscr V_\tau}e^{-s^2\sum_i|a_i|^2/2}\rho_\tau(a)\,d\mu_\tau(a)$, a bounded operator. In one coordinate with $\epsilon_i=1$ the commutation relations give $\exp(s(aA^\dagger-\bar aA))=e^{-s^2|a|^2/2}e^{saA^\dagger}e^{-s\bar aA}$ on $\mathscr F^{\rm fin}$, and for $\epsilon_i=-1$ the same identity with $a$ and $\bar a$ interchanged. Since $(s^2/\pi)\int_{\C}e^{-s^2|a|^2}a^m\bar a^{\,n}\,da=\delta_{mn}m!\,s^{-2m}$, the integral over this coordinate equals $\sum_{m\ge0}\frac{(-1)^m}{m!}(A^\dagger)^mA^m$ on $\mathscr F^{\rm fin}$. This operator multiplies $(A^\dagger)^n\Omega$ by $\sum_m(-1)^m\binom nm$, which is one for $n=0$ and zero for $n\ge1$. Thus $B$ is the orthogonal projection onto $\C\Omega$. Conjugation by $\omega_{W,\tau}(g)$ replaces $\rho_\tau(a)$ by $\rho_\tau(ga)$ and $\Omega$ by $\omega_{W,\tau}(g)\Omega$. Applying the conjugated identity to $\Omega$ gives
\[
 \int_{\mathscr V_\tau}e^{-s^2\sum_i|a_i|^2/2}\rho_\tau(ga)\Omega\,d\mu_\tau(a)
 =\langle\omega_{W,\tau}(g)\Omega,\Omega\rangle\,\omega_{W,\tau}(g)\Omega
 =\overline{\det g_{--}}^{\,-1}\omega_{W,\tau}(g)\Omega,
\]
which is the first formula. If $k$ preserves the two sets of coordinates, then $k_{--}$ is unitary. The unit vector $\omega_{W,\tau}(k)\Omega$ has inner product $(\det k_{--})^{-1}$ of modulus one with $\Omega$, so it equals $(\det k_{--})^{-1}\Omega$, and the covariance relation gives the second formula.

It remains to prove part (v). Each $\omega_W(g)$ normalizes the operators $\rho(a)$, so it preserves the Schwartz--Bruhat vectors, which are the smooth vectors of $\rho$, with their topology. For $\gamma\in U(\mathscr V)(F)$ and $a\in\mathscr V$ the relation $\mathcal T\circ\omega_W(\gamma)\circ\rho(a)=\mathcal T\circ\rho(\gamma a)\circ\omega_W(\gamma)$ shows that $\mathcal T\circ\omega_W(\gamma)$ is invariant under $\rho(\mathscr V)$. The uniqueness of $\mathcal T$ gives a character $\mu$ of $U(\mathscr V)(F)$ with $\mathcal T\circ\omega_W(\gamma)=\mu(\gamma)\mathcal T$. The same holds for every framed Hermitian space. We apply it to $\mathscr V^+=H\oplus\mathscr V$ with the frame of $\mathscr V$ and the frame of $H$ above, and write $\rho^+,\omega_W^+,\mathcal T^+,\mu^+$ for its objects. The representation $\rho^H\otimes\rho$ on $L^2(E_{\mathbb A})\otimes\mathscr S$ is irreducible with the law \eqref{f1:eq:heisenberg-law} for $\mathscr V^+$, and the product of the vectors $V_{0,v}$ of $H$ and of $\mathscr V$ has the defining property of the vector $V_{0,v}$ of $\mathscr V^+$. For $g_1\in U(H)(\mathbb A_F)$ and $g_2\in U(\mathscr V)(\mathbb A_F)$ the elementary divisors and the blocks $g_{--}$ of $g_1\oplus g_2$ are those of $g_1$ and $g_2$ together, so $\Delta^+(g_1\oplus g_2)=\Delta^H(g_1)\Delta(g_2)$. By the uniqueness in \eqref{f1:eq:model-characterization},

\begin{equation}\label{f1:eq:sum-compatibility}
 \omega_W^+(g_1\oplus g_2)=\omega_W^H(g_1)\otimes\omega_W(g_2).
\end{equation}
For a Schwartz--Bruhat vector $\phi$, a function on $E_{\mathbb A}$ with values in the Schwartz--Bruhat vectors of $\mathscr S$, put
\[
 \Lambda(\phi)=\sum_{\xi\in E}\mathcal T(\phi(\xi)).
\]
For rational $x,y\in E$ and $a\in\mathscr V$ the number $\tfrac12\langle xe,yf\rangle$ belongs to $F$, and $\psi_F(\langle\xi e,yf\rangle)=1$ for $\xi\in E$. Hence $\rho^+(xe+yf+a)=M_yT_x\otimes\rho(a)$ on rational points, and
\[
 \Lambda\bigl((M_yT_x\otimes\rho(a))\phi\bigr)=\sum_{\xi\in E}\mathcal T\bigl(\rho(a)\phi(\xi+x)\bigr)=\Lambda(\phi).
\]
The functional $\Lambda$ is nonzero. Indeed, take $\phi=\phi_1\otimes\phi_2$ with $\mathcal T(\phi_2)\ne0$ and $\phi_1$ the product of the functions $\one_{\mathcal O_{E_v}}$ and of positive Gaussians at the real places. By the uniqueness of $\mathcal T^+$ we may take $\mathcal T^+=\Lambda$.

Let $z\in E^\times$. Lemma~\ref{f1:lem:levi} and \eqref{f1:eq:sum-compatibility} give
\[
 \omega_W^+(m(z)\oplus1)=\prod_v\upsilon_v(z)^{-1}\,D_z\otimes1=D_z\otimes1,\qquad
 (D_z\phi)(t)=\phi(z^{-1}t),
\]
since $\upsilon$ is trivial on $E^\times$ and $\prod_v|z|_v=1$. The substitution $\xi\mapsto z\xi$ in the sum gives $\Lambda\circ(D_z\otimes1)=\Lambda$, so $\mu^+(m(z)\oplus1)=1$. The space $\mathscr V^+$ has dimension at least two and contains the isotropic vector $e$. The group $SU(\mathscr V^+)$ is simply connected, absolutely almost simple and $F$-isotropic, since it contains the split torus $m(a)$ of the added plane for $a\in F^\times$. We use the number-field case of the Kneser--Tits theorem (generation by rational unipotent radicals; see \cite[Theorem~1.3]{GilleWhitehead}). Each such radical lies in the commutator subgroup of $SU(\mathscr V^+)(F)$: choose a split cocharacter with strictly positive weights on the successive root-height quotients of the radical, and evaluate it at $a\in F^\times$ of infinite order. The commutator with that torus element induces multiplication by $a^j-1$ on each weight-$j$ quotient. These factors are nonzero. Induction along the central filtration expresses every element of the radical as a product of commutators. Thus $\mu^+$ is trivial on $SU(\mathscr V^+)(F)$.

Let $\gamma\in U(\mathscr V)(F)$. Its determinant has norm one, and Hilbert's Theorem 90 gives $z\in E^\times$ with $\det\gamma=z/\bar z=\det m(z)$. The element $m(z)^{-1}\oplus\gamma$ belongs to $SU(\mathscr V^+)(F)$, so
\[
 \mu^+(1\oplus\gamma)=\mu^+(m(z)^{-1}\oplus\gamma)\,\mu^+(m(z)\oplus1)=1 .
\]
On the other hand \eqref{f1:eq:sum-compatibility} gives $\Lambda(\omega_W^+(1\oplus\gamma)\phi)=\sum_{\xi\in E}\mathcal T(\omega_W(\gamma)\phi(\xi))=\mu(\gamma)\Lambda(\phi)$. Therefore $\mu(\gamma)=1$.
\end{proof}

\begin{corollary}\label{f1:cor:split-levi}
Let $\mathscr V=\mathscr V'\oplus\mathscr V''$ be an orthogonal sum of framed Hermitian spaces, with the frame $x'\oplus x''$. Then $\omega_{W,v}(g'\oplus g'')=\omega'_{W,v}(g')\otimes\omega''_{W,v}(g'')$ at every place $v$ of $F$, for $g'\in U(\mathscr V'_v)$ and $g''\in U(\mathscr V''_v)$. If $\mathscr V'$ is the plane $H$ with its frame, then $\omega_{W,v}(m(z)\oplus1)=\upsilon_v(z)^{-1}D_z\otimes1$ for $z\in E_v^\times$.
\end{corollary}
\begin{proof}
Both sides of the first identity satisfy \eqref{f1:eq:local-characterization}, since the multiplier $\Delta_v$ is multiplicative on such sums. The second identity is Lemma~\ref{f1:lem:levi}.
\end{proof}

\endgroup
\begingroup
\subsection{Pair operators and their compact types}\label{f1:sec:pair-model}
\begin{lemma}[Change of frame]\label{f1:lem:frame-change}
Let $(J,x)$ and $(J,x')$ be two framed Hermitian spaces with the same matrix $J$, and let $v$ be a place of $F$ at which the signs of the two frames agree. The Heisenberg representation $\rho_v$ is the same for both, and so is the homomorphism $\omega_{W,v}$ of \eqref{f1:eq:local-characterization}. With $k_0=x'_vx_v^{-1}\in U(\mathscr V_v)$, the lattice, the group $K_v$ and the vector $V_{0,v}$ of the second frame are $k_0L_v$, $k_0K_vk_0^{-1}$ and a scalar multiple of absolute value one of $\omega_{W,v}(k_0)V_{0,v}$, and $\Delta'_v(g)=\Delta_v(k_0^{-1}gk_0)$.
\end{lemma}
\begin{proof}
Both frames are orthonormal with the same signs, so $k_0$ is unitary. The space $\mathscr V_v$, its form and the law \eqref{f1:eq:heisenberg-law} do not involve the frame. The lattice of the second frame is $k_0L_v$ at a finite place, and the frame coordinates of $g$ for $x'$ are those of $k_0^{-1}gk_0$ for $x$ at every place. This gives the formulas for the lattice, for $K_v$ and for $\Delta'_v$. The vector $\omega_{W,v}(k_0)V_{0,v}$ has the defining property of the vacuum for the second frame by the first relation in \eqref{f1:eq:local-characterization}. The homomorphism $\omega_{W,v}$ satisfies that first relation, and
\[
 \langle\omega_{W,v}(k_0)V_{0,v},\omega_{W,v}(g)\omega_{W,v}(k_0)V_{0,v}\rangle
 =\langle V_{0,v},\omega_{W,v}(k_0^{-1}gk_0)V_{0,v}\rangle=\overline{\Delta'_v(g)}^{\,-1}.
\]
The uniqueness in \eqref{f1:eq:local-characterization} for the second frame shows that its homomorphism is $\omega_{W,v}$.
\end{proof}

Let $\mathscr S=(J_S,x_S)$ and $\mathscr T=(J_T,x_T)$ be framed Hermitian spaces of ranks $n$ and $u$, with signs $\epsilon^S_i$ and $\epsilon^T_a$ at each $\tau\in\Phi$. Let $W=\operatorname{Hom}_E(\mathscr S,\mathscr T)=M_{u\times n}(E)$ with
\[
 h_W(X,Y)=\operatorname{tr}\bigl(J_S^{-1}X^*J_TY\bigr),\qquad
 x_W(Z)=x_TZx_S^{-1},\qquad \iota(g,h)X=hXg^{-1}.
\]
In the coordinates $Z=x_T^{-1}Xx_S$ the form is $\sum_{1\le a\le u,\,1\le i\le n}\epsilon^T_a\epsilon^S_i\overline{Z_{ai}}Z'_{ai}$ at $\tau\in\Phi$ and $\sum_{1\le a\le u,\,1\le i\le n}\overline{Z_{ai}}Z'_{ai}$ at a finite place. Thus $(h_W,x_W)$ is a framed Hermitian space of rank $nu$ with signs $\epsilon^T_a\epsilon^S_i$, and $\iota$ is a homomorphism from $U(\mathscr S)\times U(\mathscr T)$ to $U(W)$ with $\iota(z,z)=1$ for scalars $z$. We call
\[
 \omega_{\mathscr S,\mathscr T}(g,h)=\omega_W(\iota(g,h))
\]
the \emph{pair operator}. At $\tau\in\Phi$ write $p_S,q_S$ and $p_T,q_T$ for the numbers of positive and negative signs, and $k_S=(k_S^+,k_S^-)$, $k_T=(k_T^+,k_T^-)$ for elements of the groups $K_S\simeq U(p_S)\times U(q_S)$ and $K_T\simeq U(p_T)\times U(q_T)$ of unitary elements that preserve the positive and negative coordinates of the frames. Write $T_\pm$ and $S_\pm$ for the standard representations of the four factors and a bar for the complex conjugate representation.

\begin{theorem}[The pair operator]\label{f1:thm:pair-model}
Let $\mathscr S$ and $\mathscr T$ be framed Hermitian spaces of ranks $n$ and $u$, and let $W=\operatorname{Hom}_E(\mathscr S,\mathscr T)$ with the frame $x_W$.
\begin{enumerate}
\item The pair operator is a homomorphism from $U(\mathscr S)(\mathbb A_F)\times U(\mathscr T)(\mathbb A_F)$ to the unitary group of the Heisenberg space of $W$. It satisfies $\omega_{\mathscr S,\mathscr T}(z,z)=1$ for every idele $z$ of $E$ with $z\bar z=1$, and $\mathcal T\circ\omega_{\mathscr S,\mathscr T}(\gamma,\delta)=\mathcal T$ for $\gamma\in U(\mathscr S)(F)$ and $\delta\in U(\mathscr T)(F)$. At each place it is unchanged by changes of the frames $x_S$ and $x_T$ with the same ordered signs, in the common Heisenberg realization.
\item Let $\mathscr T=\mathscr T'\oplus\mathscr T''$ be an orthogonal sum of framed Hermitian spaces with the frame $x_{T'}\oplus x_{T''}$, and let $W',W''$ be the spaces of the pairs $(\mathscr S,\mathscr T')$ and $(\mathscr S,\mathscr T'')$. Then $W=W'\oplus W''$ as framed Hermitian spaces,
\[
 \omega_{\mathscr S,\mathscr T}(g,h'\oplus h'')=\omega_{\mathscr S,\mathscr T'}(g,h')\otimes\omega_{\mathscr S,\mathscr T''}(g,h''),
\]
and there is a number $c\ne0$ with $\mathcal T_W=c\,\mathcal T_{W'}\otimes\mathcal T_{W''}$. The number $c$ depends on the three functionals alone. The same statements hold for an orthogonal sum $\mathscr S=\mathscr S'\oplus\mathscr S''$.
\item For $h\in U(\mathscr T)(\mathbb A_F)$ the finite multiplier satisfies $\Delta_f(\iota(1,h))=\Delta_f^{\mathscr T}(h)^n$, and at $\tau\in\Phi$
\[
 \Delta_\tau(\iota(g,h))=\overline{\det\bigl(\iota(g,h)_{--}\bigr)},\qquad
 \det\bigl(\iota(k_S,k_T)_{--}\bigr)=\frac{\det(k_T^-)^{p_S}\det(k_T^+)^{q_S}}{\det(k_S^+)^{q_T}\det(k_S^-)^{p_T}} .
\]
\item Let $\tau\in\Phi$, and let $z_{ai}$ be the variables of the Fock space of $W_\tau$, so that its polynomial vectors are the vectors $P\Omega$ with $P\in\C[z_{ai}]$. For $(k_S,k_T)\in K_S\times K_T$ the pair operator maps polynomial vectors to polynomial vectors of the same degree, and
\[
 \omega_{\mathscr S,\mathscr T,\tau}(k_S,k_T)\Omega=\frac{\det(k_S^+)^{q_T}\det(k_S^-)^{p_T}}{\det(k_T^-)^{p_S}\det(k_T^+)^{q_S}}\,\Omega .
\]
As a representation of $K_S\times K_T$ the space of polynomial vectors is the tensor product of this character with the symmetric algebra of
\[
 \bigl(T_+\otimes\bar S_+\bigr)\oplus\bigl(T_-\otimes\bar S_-\bigr)\oplus\bigl(\bar T_-\otimes S_+\bigr)\oplus\bigl(\bar T_+\otimes S_-\bigr).
\]
The first two summands are spanned by the variables $z_{ai}$ with $\epsilon^T_a\epsilon^S_i=1$ and the last two by those with $\epsilon^T_a\epsilon^S_i=-1$. The variable $z_{ai}$ has weight $t_as_i^{-1}$ in the first case and $t_a^{-1}s_i$ in the second, for the diagonal elements $\operatorname{diag}(t_a)$ of $K_T$ and $\operatorname{diag}(s_i)$ of $K_S$.
\end{enumerate}
\end{theorem}
\begin{proof}
Part (1) follows from Theorem~\ref{hyp:cm-model}(i),(v), since $\iota$ is a homomorphism that maps rational points to rational points, and from Lemma~\ref{f1:lem:frame-change}, since a change of the frames $x_S,x_T$ changes $x_W$ by a unitary element at each place.

For (2), the rows of $Z$ that belong to $\mathscr T'$ and to $\mathscr T''$ give the orthogonal decomposition $W=W'\oplus W''$, and $x_W=x_{W'}\oplus x_{W''}$. Since $\iota(g,h'\oplus h'')=\iota'(g,h')\oplus\iota''(g,h'')$, Corollary~\ref{f1:cor:split-levi} gives the tensor product formula. The Heisenberg representation of $W$ is $\rho'\otimes\rho''$, so the functional $\mathcal T_{W'}\otimes\mathcal T_{W''}$ is invariant under $\rho(W(F))$, and it is nonzero. The uniqueness of $\mathcal T_W$ gives $c$. For a sum $\mathscr S=\mathscr S'\oplus\mathscr S''$ use the columns of $Z$.

For (3), $\iota(1,h)$ acts on $Z$ by left multiplication with the frame coordinates of $h$. At a finite place its elementary divisors relative to the lattice of $W$ are those of $h$, each repeated $n$ times, so $s_w(\iota(1,h))=ns_w(h)$ for every $w$. This gives the finite formula by \eqref{eq:cm-saturation}. The real multiplier is the definition of $\Delta$. In the coordinates $Z$ the element $\iota(k_S,k_T)$ is $Z\mapsto k_TZk_S^{-1}$, with matrix $k_T\otimes\bar k_S$. The negative coordinates are the pairs $(a,i)$ with $\epsilon^T_a\epsilon^S_i=-1$, and $K_S\times K_T$ acts on them by the representation $(T_-\otimes\bar S_+)\oplus(T_+\otimes\bar S_-)$. Its determinant is the stated quotient.

For (4) we use the description of the real model in Section~\ref{f1:sec:common-model-proof}. Number the coordinates of $W_\tau$ by $i=1,\ldots,nu$ with signs $\epsilon_i$, and let $A_i^\dagger$ act on polynomial vectors as multiplication by $z_i$ and $A_i$ as $\partial/\partial z_i$. For $X$ in the Lie algebra of the group $K$ of unitary elements preserving the positive and the negative coordinates, the definitions of $\alpha_i,\beta_i$ give
\[
 Q(X)=\sum_{\epsilon_i=\epsilon_j=1}X_{ij}z_i\frac{\partial}{\partial z_j}
 -\sum_{\epsilon_i=\epsilon_j=-1}X_{ij}z_j\frac{\partial}{\partial z_i}-\sum_{\epsilon_i=-1}X_{ii}.
\]
The operator $\omega_{W,\tau}(\exp X)$ is the exponential of $Q(X)$ on polynomial vectors, which $Q(X)$ maps to polynomial vectors of the same degree. Hence, for $k\in K$ with blocks $k_{++}$ and $k_{--}$,
\begingroup
\begin{equation}\label{f1:eq:fock-k-action}
 \omega_{W,\tau}(k)\bigl(P(z_+,z_-)\Omega\bigr)=\det(k_{--})^{-1}P\bigl(k_{++}^{\mathsf T}z_+,\,k_{--}^{-1}z_-\bigr)\Omega .
\end{equation}
\endgroup
A linear form $\sum_jc_jz_j$ in the positive variables is mapped to the form with coefficient vector $k_{++}c$, and a linear form in the negative variables to the form with coefficient vector $\bar k_{--}c$. For $k=\iota(k_S,k_T)$ the blocks are those of $k_T\otimes\bar k_S$, which gives the vacuum character by (3), the four summands and the weights.
\end{proof}

\begin{corollary}[Weights for a definite source]\label{f1:cor:stage-weights}
Let $\tau\in\Phi$ and suppose that $\mathscr S$ is positive definite at $\tau$, so that $p_S=n$ and $q_S=0$. Number the frame of $\mathscr T$ so that $\epsilon^T_a=1$ for $a\le p_T$. For $1\le h\le\min(p_T,n)$ let $D_h$ be the determinant of the matrix $(z_{ai})_{a,i\le h}$, and let $\kappa_h\ge0$ be integers. Put $\lambda_a=\sum_{h\ge a}\kappa_h$ and $|\lambda|=\sum_hh\kappa_h$.
\begin{enumerate}
\item The vector $\prod_hD_h^{\kappa_h}\Omega$ is a weight vector for the diagonal elements $\operatorname{diag}(t_a)$ of $K_T$ and $\operatorname{diag}(s_i)$ of $K_S$, with weight
\[
 \prod_{a\le p_T}t_a^{\lambda_a}\prod_{a>p_T}t_a^{-n}\prod_{i\le n}s_i^{q_T-\lambda_i}.
\]
The group of upper triangular matrices in $\operatorname{GL}_{p_T}(\C)$, acting on the positive variables through $T_+$, multiplies it by the character $\prod_at_a^{\lambda_a}$.
\item Every irreducible representation of $K_T$ in the space of polynomial vectors has a highest weight that equals $(\lambda_1,\ldots,\lambda_{p_T})$ on the positive block and $(-n-\mu_{q_T},\ldots,-n-\mu_1)$ on the negative block, with partitions $\lambda$ and $\mu$. Its entries are nonnegative on the positive block and at most $-n$ on the negative block.
\item Let $P$ be homogeneous of degree $d_+$ in the variables $z_{ai}$ with $a\le p_T$ and of degree $d_-$ in the remaining variables. For complex numbers $s,t$ of absolute value one,
\[
 \omega_{\mathscr S,\mathscr T,\tau}(s,t)(P\Omega)=(t/s)^{d_+-d_--nq_T}P\Omega .
\]
For $P=\prod_hD_h^{\kappa_h}$ the exponent is $|\lambda|-nq_T$.
\end{enumerate}
If $\mathscr S$ is negative definite at $\tau$, the same statements hold with the two blocks of $\mathscr T$ exchanged and with $p_T$ in place of $q_T$ in the exponents.
\end{corollary}
\begin{proof}
Here every variable $z_{ai}$ with $a\le p_T$ is positive with weight $t_as_i^{-1}$, every other variable is negative with weight $t_a^{-1}s_i$, and the vacuum has weight $\prod_{a>p_T}t_a^{-n}\prod_is_i^{q_T}$ by Theorem~\ref{f1:thm:pair-model}(4). The minor $D_h$ has weight $\prod_{a\le h}t_a\prod_{i\le h}s_i^{-1}$, which gives the weight in (1). By \eqref{f1:eq:fock-k-action} an upper triangular matrix $b$ replaces the column $(z_{ai})_a$ by $b^{\mathsf T}$ times that column, and a leading minor is multiplied by the product of the first $h$ diagonal entries. For (2), the symmetric algebra of $T_+\otimes\bar S$ is a sum of polynomial representations of $U(p_T)$, the symmetric algebra of $\bar T_-\otimes S$ is a sum of duals of polynomial representations of $U(q_T)$, and the vacuum contributes $\det(k_T^-)^{-n}$. Part (3) follows from the weights with $t_a=t$ and $s_i=s$. The negative definite case is the same computation with $\epsilon^S_i=-1$.
\end{proof}

Let $H=Ee\oplus Ef$ be the framed hyperbolic plane of Section~\ref{f1:sec:common-model-proof}, and let $\mathscr T$ be a framed Hermitian space of rank $u$. For $X\in\operatorname{Hom}_E(H,\mathscr T)$ put $x=X(e)$ and $y=X(f)$. Then $h_W(X,X')=h_{\mathscr T}(x,y')+h_{\mathscr T}(y,x')$ in the convention of $h_W$ above, so the subspaces $y=0$ and $x=0$ are complementary isotropic subspaces of $W$, and $\iota(m(z),h)(x,y)=(z^{-1}hx,\bar zhy)$. At a place $v$ of $F$ realize the Heisenberg representation of $W_v$ on $L^2(\mathscr T_v)$ by
\begin{align*}
 \rho_v(x,y)&=\psi_{F_v}\bigl(\tfrac12\langle(x,0),(0,y)\rangle\bigr)M_yT_x,\\
 (T_x\phi)(t)&=\phi(t+x),\qquad(M_y\phi)(t)=\psi_{F_v}\bigl(\langle(t,0),(0,y)\rangle\bigr)\phi(t).
\end{align*}
Let $\tilde\lambda_v$ be the character of $\{c\in E_v^\times:c\bar c=1\}$ with $\tilde\lambda_v(z/\bar z)=\upsilon_v(z)^{-2}$ for $z\in E_v^\times$. It exists because $\upsilon_v^2$ is trivial on $F_v^\times$.

\begin{proposition}[Linear model and normalizing character]\label{f1:prop:linear-model}
Let $\mathscr T$ be a framed Hermitian space of rank $u$, let $H$ be the framed hyperbolic plane, and let $v$ be a place of $F$. In the model on $L^2(\mathscr T_v)$,
\[
 \bigl(\omega_{H,\mathscr T,v}(m(z),h)\phi\bigr)(t)=\upsilon_v(z)^{u}\,\tilde\lambda_v(\det h)\,|z|_v^{u/2}\,\phi(zh^{-1}t)
 \qquad(z\in E_v^\times,\ h\in U(\mathscr T_v)).
\]
If $\widehat\phi(y)=\int_{\mathscr T_v}\phi(t)\psi_{F_v}(\langle(t,0),(0,y)\rangle)\,dt$ denotes the Fourier transform to the model of the complementary isotropic subspace, then the same operator acts on $\widehat\phi$ by $\upsilon_v(z)^{u}\tilde\lambda_v(\det h)|z|_v^{-u/2}\widehat\phi(\bar z^{-1}h^{-1}y)$.
\end{proposition}
\begin{proof}
The operators $(N_z\phi)(t)=|z|_v^{u/2}\phi(zt)$ and $(M(h)\phi)(t)=\phi(h^{-1}t)$ are unitary, and they satisfy the first relation in \eqref{f1:eq:local-characterization} for $\iota(m(z),1)$ and $\iota(1,h)$. This is the computation in the proof of Lemma~\ref{f1:lem:levi}, with $\iota(m(z),1)(x,y)=(z^{-1}x,\bar zy)$ and the invariance of the pairing under $\iota(1,h)$.

In the coordinates $Z=x_T^{-1}Xx_H$ the rows of $Z$ give an orthogonal decomposition of $W_v$ into $u$ planes, and $x_W$ is the sum of frames of these planes. The plane of the row $a$ is the dual space of $H_v$ with the form of sign $\epsilon^T_a$. It has the isotropic basis $e^*,\epsilon^T_af^*$ dual to $e,\epsilon^T_af$, and $\iota(m(z),1)$ acts on it as the element $m(z^{-1})$ for this basis. By Lemma~\ref{f1:lem:frame-change} the homomorphism $\omega_{W,v}$ of this plane is that of the framed plane $H$, and Lemma~\ref{f1:lem:levi} gives the operator $\upsilon_v(z^{-1})^{-1}D_{z^{-1}}$. Corollary~\ref{f1:cor:split-levi} gives the tensor product over the rows, which is $\upsilon_v(z)^uN_z$.

The map $c(h)=\omega_{W,v}(\iota(1,h))M(h)^{-1}$ is a continuous character of $U(\mathscr T_v)$ with values of absolute value one. Let $v$ be a finite place that splits into $w,\bar w$. Then $U(\mathscr T_v)\simeq\operatorname{GL}_u(E_w)$, and a continuous character of this group has the form $c_0\circ\det$. Let $h$ have the frame coordinates $\operatorname{diag}(a,1,\ldots,1)$ at $w$, with $a\in E_w^\times$. Then $\iota(1,h)$ acts on the first row plane as the scalar $c=(a,a^{-1})$ of $E_v=E_w\times E_{\bar w}$, which satisfies $c\bar c=1$ and equals $m(c)$ on that plane, and it acts trivially on the other planes. Lemma~\ref{f1:lem:levi} gives $\omega_{W,v}(\iota(1,h))=\upsilon_v(c)^{-1}M(h)$, and $\upsilon_v(c)=\upsilon_w(a)\upsilon_{\bar w}(a)^{-1}=\upsilon_w(a)^2$ because $\upsilon_w\upsilon_{\bar w}$ is trivial on $F_v^\times$. Since $c=z/\bar z$ for $z=(a,1)$, this is $c_0(\det h)=\tilde\lambda_v(\det h)$. Let $v$ be a finite nonsplit place, with $w$ above it. The residue characteristic is odd, the lattice of $W_v$ is the sum of its intersections $L_1$ and $L_2$ with the two isotropic subspaces, and these are dual for the pairing in $M_y$. The vector fixed by the lattice is the indicator of $L_1$, so $\langle V_{0,v},M(h)V_{0,v}\rangle$ is the reciprocal of the index of $L_1\cap hL_1$ in $L_1$, whose index is $q_v^{2s_w(h)}$ by the Cartan decomposition of $h$. Theorem~\ref{f1:thm:pair-model}(3) and \eqref{eq:cm-saturation} give $\Delta_v(\iota(1,h))=(-q_v)^{2s_w(h)}$. Hence $c(h)=1=\tilde\lambda_v(\det h)$, because $\det h$ is a unit and $\upsilon_w$ is unramified with $\upsilon_w(\varpi_w)^2=1$. Let $v=\tau\in\Phi$. A continuous character of $U(p_T,q_T)$ is trivial on the connected semisimple group $SU(p_T,q_T)$, so $c=c_0\circ\det$. For $h=\operatorname{diag}(z,1,\ldots,1)$ in the frame, with $|z|=1$, the element $\iota(1,h)$ acts on the first row plane as the scalar $z$, which equals $m(z)$, and trivially on the other planes. Lemma~\ref{f1:lem:levi} gives $\omega_{W,\tau}(\iota(1,h))=z^{-1}M(h)$. Hence $c_0(z)=z^{-1}=\tilde\lambda_\tau(z)$.

The Fourier transform intertwines $T_x$ and $M_y$ with the corresponding operators of the second model, and $\int\phi(zh^{-1}t)\psi_{F_v}(\langle(t,0),(0,y)\rangle)\,dt=|z|_v^{-u}\widehat\phi(\bar z^{-1}h^{-1}y)$ by the substitution $t\mapsto z^{-1}ht$.
\end{proof}

For the target lattice of Theorem~\ref{f3:thm:graded-frame}, a change from a graded basis to an orthonormal frame must preserve the rational form and the actual integral lattice. Lemma~\ref{f1:lem:frame-change} applies to the resulting orthonormal frames, and Theorem~\ref{f1:thm:pair-model} then fixes the pair action. In the tensor-product identity the scalar relating the theta functionals depends on their chosen normalizations. The equality of the operators alone does not specify the scalar in the composite integral of Section~\ref{sec:theta-chains}.

\endgroup
\subsection{Integral theta products}\label{sec:integral-theta-products}
For any frame $(w_i,c_i)_{i\in I}$ of weight $M_0$ and $\delta\bar\delta=M_0$, define, for $i\in I$ and $1\le j\le n$,
\[
 A_{ij}Z=\frac{\Omega_0}{\bar\delta a_S}\sum_{\tau\in\Phi}\overline{\tau(w_i)}Z_{\tau j}.
\]
The area of $\Lambda$ equals $|\Omega_0|^2\sqrt d/2$. Since $a_S^2=2\pi/\sqrt d$, substitution gives
\begin{align*}
 \sum_{i\in I}\sum_{j=1}^n c_i H_\Lambda(A_{ij}Z,A_{ij}Z')
 &=\frac1{M_0}\sum_{\tau,\sigma\in\Phi}\sum_{j=1}^n
 \overline{Z_{\tau j}} Z'_{\sigma j}\sum_{i\in I} c_i\tau(w_i)\overline{\sigma(w_i)}\\
 &=\sum_{\tau\in\Phi}\sum_{j=1}^n\overline{Z_{\tau j}}Z'_{\tau j}=H(Z,Z').
\end{align*}
For $\gamma\in\mathscr L$ the definition of $r$ gives
\[
 A_{ij}r(\bar\delta\gamma)=\Omega_0\sum_{\tau\in\Phi}\overline{\tau(w_i)}\tau(\gamma_j)
 =\Omega_0\operatorname{Tr}_{E/K}(\bar w_i\gamma_j)\in\Lambda,
\]
by trace duality.
The multiplier calculation also applies to the conjugate products. More generally, let $\Lambda'$ be a marked lattice whose semicharacter is
$\chi'(\ell)=e^{\pi iR_{\Lambda'}(\bar\omega\ell,\ell)}$, and let $A'_{ij}$ be complex-linear forms with
\[
 \sum_{i,j}c_iH_{\Lambda'}(A'_{ij}Z,A'_{ij}Z')=H(Z,Z').
\]
Suppose $A'_{ij}a\in\Lambda'$ for every $a$ in the period sublattice under consideration. If $\theta'$ and $G'_0$ have the multipliers of degrees one and three, respectively, then
\begin{align*}
 \prod_{i,j}\chi'(A'_{ij}a)^{c_i}
 &=\exp\left(\pi i\sum_{i,j}c_iR_{\Lambda'}(A'_{ij}\bar\omega a,A'_{ij}a)\right)
 =e^{\pi iR(\bar\omega a,a)}=\chi_{\mathscr L}(a).
\end{align*}
Here $\bar\omega$ acts by the same scalar on every place of $\Phi$. Together with the Hermitian identity, the degree count $(c_i-3e_{ij})+3e_{ij}=c_i$ gives the full multiplier
$\chi_{\mathscr L}(a)e^{H(a,Z)+H(a,a)/2}$ for the product of $\theta'(A'_{ij}Z)^{c_i-3e_{ij}}G'_0(A'_{ij}Z)^{e_{ij}}$.
Apply this calculation with $\Lambda'=\Lambda$ and $A'_{ij}=A_{ij}$. The marked semicharacter is Lemma~\ref{lem:cm-multiplier}, and $G_0=Y\theta^3$ has degree three because $Y$ is periodic. Thus

\begin{equation}\label{eq:cm-section-product}
 S(Z)=\prod_{i\in I}\prod_{j=1}^n\theta(A_{ij}Z)^{c_i-3e_{ij}}G_0(A_{ij}Z)^{e_{ij}},\qquad 0\le3e_{ij}\le c_i,
\end{equation}
has the multiplier of Proposition~\ref{prop:finite-realization} on $r(\bar\delta\mathscr L)$.
At a rational point $Z=r(y)$, each $A_{ij}Z$ is torsion modulo $\Lambda$. The Hermitian identity gives
\[
 e^{-H(Z,Z)/2}S(Z)=\prod_{i\in I}\prod_{j=1}^n\theta[A_{ij}Z]^{c_i-3e_{ij}}G_0[A_{ij}Z]^{e_{ij}}.
\]
Theorem~\ref{thm:torsion-integral} gives integrality of the product. For a rational translate $\gamma$, the normalized translation of the product is the product of the translates by
\[
 t_{ij}=-\frac{\Omega_0}{\bar\delta}\operatorname{Tr}_{E/K}(\bar w_i\gamma_j).
\]
The identity also holds for curve sections of degree $c_i$ with integral normalized torsion evaluations.

\begin{proposition}\label{prop:cm-integral-vacuum}
In the model of Theorem~\ref{hyp:cm-model}, there is a nonzero scalar $s$, fixed for the rank-one vacuum, such that every finite coherent evaluation of $s^nV_0$ is integral and has conjugates of absolute value at most $\exp(C_d n q_1^2)$.
\end{proposition}
\begin{proof}
Take rank one and repeat the cyclotomic frame of weight $q_1$ a total of $q_1$ times. Its weight is $q_1^2$; use $\delta=q_1$ and $e_{ij}=0$ in \eqref{eq:cm-section-product}. $S(0)=1$ since $\theta(0)=1$. Put $A_0=\mathscr L/q_1\mathscr L$ and $Y_0=q_1^{-1}\mathscr L/\mathscr L$. Formula~\eqref{eq:cm-fourier} implies that some $c_y\ne0$. Fix such a $y$ and put $s=c_y$. Fourier inversion gives
\[
 S_{sV_0}=\sum_{a\in A_0}U_{-r(a)}T_{r(y)}S.
\]
At a rational finite point $x$, each summand has evaluation equal to a product of $q_1^2$ normalized torsion values of $\theta$, times a root of unity. Theorem~\ref{thm:torsion-integral} and the finite-realization argument give integral coherent evaluations. If $C_1(d)$ bounds the absolute values of the conjugate torsion values, then
\[
 |\eta((sV_0)(x))|\le |A_0|\max(1,C_1(d))^{q_1^2}
 =q_1^{2f}\max(1,C_1(d))^{q_1^2}\le e^{C_d q_1^2}.
\]
The bound extends to every finite point by local constancy. If the vacuum has an algebraic nonzero evaluation at $x_0$, the quotient $(sV_0)(x_0)/V_0(x_0)=s$ proves algebraicity of $s$. Tensoring the rank-one integral vector gives $s^nV_0$ at rank $n$, with conjugate bound $e^{C_d n q_1^2}$.
\end{proof}

Use $j_*=P_*a_S/\Omega_0$ and fix $s$ as above. Fix $0\ne\delta\in\mathcal O_K$. An identity resolution is a family $(u_i,m_i)_{i\in I}$ on a finite index set $I$, with $m_i\in\Z_{>0}$ and $\sum_{i\in I}m_i u_i u_i^*=I$.
\begin{theorem}[Integral product and derivative comparison]\label{hyp:cm-product}
Use the model of Theorem~\ref{hyp:cm-model}. Let $F$ be an integral linear combination, at a finite embedding over $p$, of translates of $s^nV_0$ by points $y$ with $\delta y\in\mathfrak a_0^n$ above $p$. There is an identity resolution $(u_i,m_i)$ integral above $p$ for which

\begin{equation}\label{eq:cm-general-product}
 J(\bar\delta a_S/\Omega_0,F)=\left(\prod_{i\in I}\theta(u_i^\dagger Z)^{m_i}\right)^{\delta\bar\delta}H_0(Z),
\end{equation}
where $H_0$ is integral in the marked parameters $Y(u_i^\dagger Z)$. In particular, for an integral homogeneous polynomial $P_0$ of degree $h$,

\begin{equation}\label{eq:cm-general-derivative}
 |P_0(\partial)J(cj_*,F)(0)|_p\le |c/(\bar\delta d)|_p^h.
\end{equation}
\end{theorem}
\begin{proof}
Choose a frame weight $b_0\in\{q_1,h_1\}$ prime to $p$ by Proposition~\ref{prop:coprime-cm-frames}. Repeat its entries $b_0$ times to obtain weight $b_0^2$. With $b_0$ in place of $\delta$, let $S$ be \eqref{eq:cm-section-product} with all $e_{ij}=0$. Then $S(0)=1$. Evaluate the Fourier identity at zero and substitute the individual period averages:
\[
 s^nS_{V_0}=b_0^{-2fn}\sum_{y\in b_0^{-1}\mathscr L/\mathscr L}
 s^n(T_{-r(y)}S_{V_0})(0)
 \sum_{a\in\mathscr L/b_0\mathscr L} U_{-r(a)}T_{r(y)}S.
\]
The coefficients are integral by Proposition~\ref{prop:cm-integral-vacuum}, and $b_0$ is a $p$-unit. Hence $F$ is an integral combination of translates of this product by points $x$ with $\delta x$ integral above $p$. For each translate choose a rational point $\gamma$ in its open finite stabilizer coset with the same integrality condition. Choose an integer $k_0$ prime to $p$ that clears the denominators of all the $\delta\gamma$ and is divisible by $b_0$. Let $I$ index the repeated entries of the frame of weight $b_0^2$, retaining repetitions as separate elements of $I$. Its shifts have arguments
\[
 t_{ij}=-\frac{\Omega_0}{b_0}\operatorname{Tr}_{E/K}(\bar w_i\gamma_j),\qquad k_0\delta t_{ij}\in\Lambda.
\]
Put $u_{ij}=w_i/(b_0 k_0)$ in column $j$ and $m_{ij}=k_0^2$. The frame of weight $b_0^2$ gives
\[
 \sum_{i\in I}\sum_{j=1}^n m_{ij}u_{ij}u_{ij}^*=I.
\]
At the scale $\bar\delta a_S/\Omega_0$ the translated factor takes the form $(T_{t_{ij}}\theta)(\lambda u_{ij}^\dagger Z)$, where $\lambda=k_0\bar\delta$. For a period $\ell\in\Lambda$ the extra phase is
\[
 e^{2\pi iR_\Lambda(t_{ij},\lambda\ell)}
 =e^{2\pi iR_\Lambda(\bar\lambda t_{ij},\ell)}=1,
\]
since $\bar\lambda t_{ij}\in\Lambda$. Lemma~\ref{lem:cm-multiplier} gives the multiplier of $\theta^{\lambda\bar\lambda}$. Theorem~\ref{thm:torsion-integral} gives integral normalized torsion values. Thus Lemma~\ref{lem:theta-interpolation} gives a series $H_{ij}$ with
\[
 (T_{t_{ij}}\theta)(\lambda z)=\theta(z)^{\lambda\bar\lambda}H_{ij}(Y(z)),
 \qquad H_{ij}\in\mathcal O_p[[Y]].
\]
For each rational translation $\gamma$ write its integral factor as $H_{ij,\gamma}$. All translations use the same $k_0$ and the same identity resolution. If $a_\gamma\in\mathcal O_p$ are their coefficients, multiplication and addition give
\begin{align*}
 J(\bar\delta a_S/\Omega_0,F)
 &=\left(\prod_{i\in I}\prod_{j=1}^n\theta(u_{ij}^\dagger Z)^{m_{ij}}\right)^{\delta\bar\delta}\,H_0(Z),\\
 H_0(Z)&=\sum_\gamma a_\gamma\prod_{i\in I}\prod_{j=1}^n H_{ij,\gamma}(Y(u_{ij}^\dagger Z)).
\end{align*}
Every coefficient of $H_0$ in the indicated marked parameters is integral.

Substitute $dP_*Z$ into \eqref{eq:cm-general-product}. By \eqref{eq:cm-period-contract}, $P_*u_{ij}^\dagger$ has integral coefficients even at $p\mid q_1$. To see integrality of derivatives, write an integral linear form as $L(Z)=\sum_a b_aZ_a$. For a multi-index $\alpha$ and a one-variable function $H$,
\[
 \partial^\alpha H(d L(Z))\big|_{Z=0}
 =\prod_a b_a^{\alpha_a}\,d^{|\alpha|}H^{(|\alpha|)}(0).
\]
Lemma~\ref{lem:theta-hurwitz} gives integral derivatives for $H=\theta,Y$. The multivariate Leibniz rule gives integral derivatives of finite products. For any given derivative order, the integral series in the marked parameters requires only finitely many terms, since $Y(0)=0$. Consequently
\[
 P_0(\partial)J(\bar\delta d j_*,F)(0)\in\mathcal O_p.
\]
Homogeneity of degree $h$ gives
\[
 P_0(\partial)J(cj_*,F)(0)
 =\left(\frac{c}{\bar\delta d}\right)^h P_0(\partial)J(\bar\delta d j_*,F)(0),
\]
which proves \eqref{eq:cm-general-derivative}.

For the Weyl entries, let $P(Zy)=\prod_{c\in\mathcal C_\lambda}\det(Zy)_{I_c,J_c}$ be a product of minors of total degree $h$. Cauchy--Binet gives the polynomial identity
\begin{align*}
 A(y):=P(\partial_Zy)J(cj_*,F)(0)
 &=\sum_{K\in\mathcal K}\left(\prod_{c\in\mathcal C_\lambda}\det y_{K_c,J_c}\right)\mathcal D_K,\\
 \mathcal D_K&=\left.\prod_c\det(\partial_Z)_{I_c,K_c}J(cj_*,F)(Z)\right|_{Z=0},
\end{align*}
where $\mathcal K$ consists of the tuples with $|K_c|=|I_c|$. Every $\mathcal D_K$ is an integral linear combination of derivatives of total order $h$, so \eqref{eq:cm-general-derivative} and the nonarchimedean triangle inequality bound it by $B=|c/(\bar\delta d)|_p^h$. Each product of minors in $y$ has integer coefficients. Therefore every monomial coefficient $b_\alpha=[y^\alpha]A(y)$ is an integral linear combination of the $\mathcal D_K$ and satisfies $|b_\alpha|_p\le B$.

Straighten $A(y)=\sum_{U\in\mathcal S_\lambda}a_Up_U(y)$. For $D_{\alpha U}=[y^\alpha]p_U(y)$, the integral left inverse $D^-$ from Section~\ref{sec:weyl-polynomials} gives
\[
 a_U=\sum_\alpha D^-_{U\alpha}b_\alpha,
 \qquad |a_U|_p\le\max_\alpha|b_\alpha|_p\le B.
\]
These are the Weyl entries, with the same bound as the derivatives.
\end{proof}

At $\delta=\bar\pi_M$ the product \eqref{eq:cm-section-product} in twelve columns gives the series used in Theorem~\ref{thm:twelve-coeff}, since $\Omega_0(\pi_M j_*)/(\pi_M a_S)=P_*$. In each column $\sum_{i\in I}e_{ij}\le |l|\le2fb$, so $3e_{ij}\le c_i$. Choose one finite point $y_0$ with $c_0=s^{12}V_0(y_0)\ne0$. Proposition~\ref{prop:cm-integral-vacuum} gives $|\eta c_0|\le\exp(12C_d q_1^2)$ at every complex embedding.

\begin{corollary}\label{cor:common-twelve}
Use the model of Theorem~\ref{hyp:cm-model}, with the integral vacuum of Proposition~\ref{prop:cm-integral-vacuum}. Put
\[
 T_0=M^{12f}c_0\prod_{\tau\in\Phi} B_\tau^2.
\]
At each finite embedding some residue indicator $I_u$ and multi-index $\nu$ with row sums $l_\tau$ satisfy
\[
 \left|\frac{s^{12}l!}{T_0}[Z^\nu]J(\pi_M j_*,I_u)\right|_p\ge p^{-S_p}.
\]
The multiplier $T_0$ is independent of the prime and embedding. For sufficiently large $x$,
\[
 \log|\eta T_0|\le fmb/k\qquad(\eta\in\operatorname{Aut}(\C)).
\]
\end{corollary}
\begin{proof}
Choose a section product and coefficient with valuation at most $S_p+2F_p-v_p(l!)$ by Theorem~\ref{thm:twelve-coeff}. Proposition~\ref{prop:finite-realization} realizes the twelve-copy product with denominator $M^{12f}$. In its Fourier inversion formula, $c_y V_0(y_0)$ is integral: it equals a sum of integral coherent evaluations in the signed average defining $S_y$. Expand each translate by \eqref{eq:cm-indicators}. For the selected section vector $F$ and multi-index $\nu$, Fourier inversion and the ultrametric inequality give
\[
 |M^{12f}V_0(y_0)[Z^\nu]J(\pi_M j_*,F)|_p\le\max_u|[Z^\nu]J(\pi_M j_*,I_u)|_p.
\]
Write $A=[Z^\nu]J(\pi_M j_*,F)$ for the selected coefficient. The bound on its valuation gives
\[
 v_p(A)\le S_p+2F_p-v_p(l!),\qquad
 v_p\left(\frac{l! A}{\prod_{\tau\in\Phi}B_\tau^2}\right)\le S_p.
\]
Using $c_0=s^{12}V_0(y_0)$ and the definition of $T_0$, multiply the Fourier coefficient inequality by $|s^{12}l!/T_0|_p$. We obtain
\[
 p^{-S_p}\le\left|\frac{l!A}{\prod_{\tau\in\Phi}B_\tau^2}\right|_p
 \le\max_u\left|\frac{s^{12}l!}{T_0}[Z^\nu]J(\pi_M j_*,I_u)\right|_p.
\]
The maximum ranges over the finite residue matrices of \eqref{eq:cm-indicators}, so one indicator attains it. Finally $B_\tau\le(2b+n_\sharp)^{n_\sharp}$. Hence
\[
 \log|\eta T_0|\le12f\log M+12C_dq_1^2+2fn_\sharp\log(2b+n_\sharp).
\]
The last term is $O(fbL/k)$, and $L/m\to0$ by Lemma~\ref{lem:scale-bounds}. The other two terms are $o(fmb/k)$ by the same lemma. This proves the height bound.
\end{proof}

For a homogeneous kernel of degree $h$ on a Hom space of rank $R$, the two scalings used below are
\[
 M^{4fR}s^R(M^2d j_*)^h,\qquad s^R(\pi_M j_*)^h.
\]
Their ratio is $M^{4fR}(M\bar\pi_M d)^h$, an algebraic integer. Both factors multiply the kernels. Hence passage from the second to the first scale does not increase a finite-place gauge. This scalar identity does not prove that the restricted chain preserves the integral Weyl lattice; Section~\ref{sec:local-divisibility} requires that additional assertion.

\subsection{Exponential normal form at nonsplit primes}\label{sec:cm-normal-form}
Fix $p$ nonsplit in $K$. Lemma~\ref{lem:field-parameters} gives $p\ge13$ and $p\nmid q_1$. Use $q,\pi_p,\rho_p,\varpi,T,U$ of Section~\ref{sec:local-derivatives}. Put
\[
 C_p=\varpi^{p+1}/p,\qquad I^\circ=\begin{cases}\{1,3,5,\ldots\}&p\text{ inert},\\\{0,1,2,\ldots\}&p=d.\end{cases}
\]
In both cases $v(C_p\pi_p)=1/(p-1)$. We need congruences modulo $\pi_p\mathcal O_p$, not merely modulo the maximal ideal of $\mathcal O_p$.
\begin{lemma}\label{lem:cm-onecurve-exp}
There are $W_1\in1+z\mathcal O_p[[z]]$ and $\lambda_{ej}\in\mathcal O_p$ such that
\[
 \theta(\varpi z)=W_1(z)\exp\left(C_p\sum_{e\in I^\circ,\ j\ge0}\lambda_{ej}z^{(p^e+1)p^j}\right).
\]
At inert $p$, every $\lambda_{e0}$ is a unit.
\end{lemma}
\begin{proof}
Write $g=-\log\theta$. The quadratic coefficient argument of Lemma~\ref{lem:theta-hurwitz} gives $v(g_2)\ge-v(\sqrt{-d})$. For $3\le h<q$, $h(h-1)g_h$ is integral, since $X\in\mathcal O_p[[T]]$ and $T=z+O(z^q)$. Thus $v(\pi_p g_h)\ge0$ for $2\le h<q$. The even CM quotient of Proposition~\ref{prop:marked-series} gives
\[
 R(X)=\exp(qg(z)-g(\pi_p z)),\qquad R\in\mathcal O_p[X],\quad \deg R<q/2.
\]
For $2\le h<q$ the coefficient $(q-\pi_p^h)g_h$ lies in $\pi_p\mathcal O_p$. The estimate $v(\pi_p^j/j!)\ge v(\pi_p)$ for $j\ge1$ gives $R\equiv1\pmod{\pi_p}$ in those degrees. Triangular comparison in $X=z^2+\cdots$ gives $R=1+\pi_p P(X)$ with $P(0)=0$. Taking the logarithm,

\begin{equation}\label{eq:cm-log-frob}
 qg(z)-g(\pi_p z)=\pi_p H_1(T),\qquad H_1\in\mathcal O_p[[T]],\quad H_1(0)=0.
\end{equation}

Let $g^\flat$ consist of the terms of $g$ in degrees $p+1\pmod{q-1}$. For $\xi^{q-1}=1$ in the local CM ring, the integral norm quotient and continuity in the scalar give
\[
 \exp(\xi^{p+1}g(z)-g(\xi z))\in1+T\mathcal O_p[[T]].
\]
The scalar $\xi^{p+1}$ belongs to $\Z_p^\times$ (in the ramified case it equals $\xi^2$). For $a\in\Z_p$ the binomial coefficients $\binom aj$ belong to $\Z_p$, by continuity from nonnegative integers. Thus raising a series in $1+T\mathcal O_p[[T]]$ to $-\xi^{-p-1}/(q-1)\in\Z_p$ preserves this ring. Orthogonality of the roots of unity gives
\begin{align*}
 \frac1{q-1}\sum_{\xi^{q-1}=1}\xi^{-p-1}g(\xi z)
 &=\sum_{h\ge0}g_hz^h\frac1{q-1}\sum_{\xi^{q-1}=1}\xi^{h-p-1}\\
 &=g^\flat(z).
\end{align*}
Consequently
\[
 \prod_{\xi^{q-1}=1}\exp(\xi^{p+1}g(z)-g(\xi z))^{-\xi^{-p-1}/(q-1)}
 =\exp(g^\flat(z)-g(z))\in1+T\mathcal O_p[[T]].
\]

Put $i_0=p+1$ if $p$ is inert and $i_0=2$ if $p=d$. Projection of \eqref{eq:cm-log-frob} onto these degrees gives
\[
 qg^\flat-g^\flat(\pi_p z)=\pi_p(\ell T^{i_0}+T^{i_0+q-1}H_2(T))
\]
with $\ell,H_2$ integral. Set $\Xi=-g^\flat(\varpi z)/C_p$. Then
\[
 \Xi(z)-q^{-1}\Xi(\pi_p z)
 =-\frac{\pi_p\varpi^{i_0}}{qC_p}
 (\ell U^{i_0}+\varpi^{q-1}U^{i_0+q-1}H_2(\varpi U)).
\]
The scalar outside the parentheses is a unit. The second term in parentheses belongs to $\pi_p\mathcal O_p[[z]]$. In degrees $h>2$, the factor $1-\pi_p^h/q$ is a unit congruent to one modulo $\pi_p$. At inert $p$ the degree two term vanishes; at ramified $p$ its factor equals two. Hence $\Xi$ is integral and, with $\lambda=-\ell\pi_p\varpi^{i_0}/(qC_p)$,
\[
 \Xi\equiv\begin{cases}\lambda U^{p+1}&p\text{ inert},\\
 \lambda(U^2-z^2/2)&p=d
 \end{cases}\pmod{\pi_p}.
\]
To identify their exponents, at an inert prime use $\overline U=\sum_{a\ge0}z^{p^{2a}}$:
\[
 \overline U^{p+1}=\sum_{a,b\ge0}z^{p^{2a+1}+p^{2b}}.
\]
The two exponents of $p$ in each sum differ by a positive odd integer. At the ramified prime use $\overline U=\sum_{a\ge0}z^{p^a}$, which gives
\[
 \overline U^2-z^2/2=\sum_{a,b\ge0}z^{p^a+p^b}-z^2/2.
\]
In both cases, put $j=\min(a',b')$, $e=|a'-b'|$ for the two exponents $a',b'$ of $p$. Then $p^{a'}+p^{b'}=(p^e+1)p^j$, and $e\in I^\circ$. In the inert case $[z^{p+1}]\Xi=-pg_{p+1}$ is a unit by the coefficient computation in Proposition~\ref{prop:scaled-log-derivative}. Each term $z^{p^e+1}$ then has unit coefficient. Choose lifts $\lambda_{ej}$ so that the difference between $\Xi$ and the displayed exponent series belongs to $\pi_p\mathcal O_p[[z]]$. For a positive-order integral series $H_3$, the estimate $v((C_p\pi_p)^j/j!)\ge0$ makes $\exp(C_p\pi_p H_3)$ integral. Multiply this factor by $\exp((g^\flat-g)(\varpi z))$ to obtain $W_1$.
\end{proof}

For matrix variables write $Z=(Z_{\tau a})_{\tau\in\Phi,\,a\in A_1}$, where $A_1$ is the finite set of column coordinates of one Hom space. In this subsection $\tau,\sigma\in\Phi$ and $a,b\in A_1$. For $e\in I^\circ$ let $\tau_e=[-p^e]\tau$ and put
\[
 \Gamma_e(Z)=\sum_{\tau\in\Phi}\sum_{a\in A_1}Z_{\tau a}^{p^e}Z_{\tau_e a}.
\]
The following statement concerns level one at $p$, which means that every translate of the integral vacuum has an integral translation point above $p$.
\Needspace{10\baselineskip}
\begin{proposition}\label{prop:cm-normal-form}
Under the hypotheses of Theorem~\ref{hyp:cm-product}, let $F$ have level one at $p$ and let $|c|_p\le1$. Then
\[
 J(cj_*,F)(\varpi Z)=W(Z)\exp\left(C_p\sum_{e\in I^\circ,\ j\ge0}\lambda'_{ej}\Gamma_e(Z)^{p^j}\right),
 \quad W\in\mathcal O_p[[Z]],\quad \lambda'_{ej}\in\mathcal O_p.
\]
\end{proposition}
\begin{proof}
Take $\delta=1$ in \eqref{eq:cm-general-product} and write $L_i=u_i^\dagger Z$. Since $p\nmid q_1$, the scalar $P_*$ is a unit and the forms $L_i$ have integral coefficients. First work at scale $a_S/\Omega_0$. The scaled parameter \eqref{eq:cm-scaled-parameter} makes the factor $H_0(\varpi Z)$ integral. Apply Lemma~\ref{lem:cm-onecurve-exp} to each factor $\theta(\varpi L_i)$. Frobenius in the cyclotomic extension and the identity resolution give
\begin{align*}
 \sum_{i\in I} m_i L_i^{p^e+1}
 &\equiv \sum_{\tau,\sigma\in\Phi}\sum_{a,b\in A_1}\left(\sum_{i\in I} m_i\tau_e(u_{ia})\overline{\sigma(u_{ib})}\right)
             Z_{\tau a}^{p^e}Z_{\sigma b}\\
 &=\Gamma_e(Z)\pmod{\pi_p}.
\end{align*}
In the quotient by $\pi_p\mathcal O_p$ the Frobenius map is a ring homomorphism and fixes each integer $m_i$. Thus
\[
 \sum_{i\in I} m_i L_i^{(p^e+1)p^j}
 \equiv\left(\sum_{i\in I}m_iL_i^{p^e+1}\right)^{p^j}
 \equiv\Gamma_e(Z)^{p^j}\pmod{\pi_p}.
\]
Subtracting coefficient by coefficient in the exponent series gives a series in $\pi_p\mathcal O_p[[Z]]$. As in the preceding proof their exponentials, after multiplication by $C_p$, are integral. Finally substitute $cP_*Z$. Each $\Gamma_e^{p^j}$ acquires the scalar $(cP_*)^{(p^e+1)p^j}$, which preserves integrality. This proves the formula at the required scale.
\end{proof}
For the frame product $\Theta$ of Section~\ref{sec:theta-products} the same computation uses the identity resolution $w_i/\bar\pi_M$ and the unit $s_1=\pi_M P_*$. At inert primes the coefficients $\lambda'_{e0}$ in this product remain units. The factor $W$ need not be a unit for an integral linear combination of general level-one data.

\subsection{Norms and pairings of the kernels}\label{sec:kernel-norms}
Let $n=r_0+t_0$ be the target rank of a single lift with source rank $r_0$. At a split residue place of cardinality $q$ put
\[
 F_{n,r_0}(q)=\prod_{i=0}^{r_0-1}(q^n-q^i),\qquad f_{n,r_0}(q)=\prod_{i=t_0+1}^{n}(1-q^{-i}).
\]
The block datum at a chosen place is the indicator of one inclusion matrix. At an auxiliary twist place it has the determinant character of its invertible top $r_0\times r_0$ block, and arbitrary bottom block. Let $I_W,I_V$ denote the indices of the two levels in their maximal compact groups; let $\mu_0$ denote the mean square on the full residue matrix space.
\begin{lemma}\label{lem:block-mass}
The local mass $I_V\mu_0/I_W$ equals $f_{n,r_0}(q)/|\operatorname{GL}_{r_0}(\mathbb F_q)|$ at a chosen place and $q^{r_0t_0}f_{n,r_0}(q)$ at a twist place.
\end{lemma}
\begin{proof}
The count of full-rank $n\times r_0$ matrices is
\[
 F_{n,r_0}(q)=q^{nr_0}\prod_{i=0}^{r_0-1}(1-q^{i-n})=q^{nr_0}f_{n,r_0}(q).
\]
For a chosen place, the support consists of one inclusion matrix, and the two stabilizer indices give
\[
 \mu_0=q^{-nr_0},\quad I_W=|\operatorname{GL}_{r_0}(\mathbb F_q)|,\quad I_V=F_{n,r_0}(q).
\]
Therefore
\[
 \frac{I_V\mu_0}{I_W}=\frac{q^{-nr_0}F_{n,r_0}(q)}{|\operatorname{GL}_{r_0}(\mathbb F_q)|}
 =\frac{f_{n,r_0}(q)}{|\operatorname{GL}_{r_0}(\mathbb F_q)|}.
\]
For a twist place, choose the invertible top block and the arbitrary bottom block. The determinant character has modulus one on this support. Thus
\begin{align*}
 \mu_0&=|\operatorname{GL}_{r_0}(\mathbb F_q)|q^{r_0t_0-nr_0},\\
 I_W&=1,\qquad I_V=F_{n,r_0}(q)/|\operatorname{GL}_{r_0}(\mathbb F_q)|,\\
 \frac{I_V\mu_0}{I_W}&=F_{n,r_0}(q)q^{r_0t_0-nr_0}=q^{r_0t_0}f_{n,r_0}(q).
\end{align*}
In both cases a support matrix $X$ has a left inverse over the local integer ring: if $X=\binom{A}{B}$ and $A\in\operatorname{GL}_{r_0}(\mathcal O_w)$, use $L_X=(A^{-1},0)$. If $X$ and $Xg$ both lie in the support, then
\[
 g=L_X(Xg)\in M_{r_0}(\mathcal O_w),\qquad
 g^{-1}=L_{Xg}X\in M_{r_0}(\mathcal O_w).
\]
Thus $g$ preserves the source lattice, a fact needed when identifying local stabilizers.
\end{proof}

Let $(\nu,z)$ be a critical pair of the prescribed construction, with $\nu$ a unitary automorphic character of the norm-one torus of weight $-c_\tau$ and with tame part supported at the chosen places. Put
\[
 n=2z,\qquad l_\tau=c_\tau-z\ge0,\qquad J_p=\sum_{\tau\in\Phi}l_\tau.
\]
Here and in the following norm comparison $z\ge2$. Write $C$ for the fixed chosen split places (over the two distinct primes of $M$), and $Q_\vartheta$ for the additional split places of a tame twist $\vartheta$ of weight zero. Fix the standard positive definite pair $(S,T)=(E,E^n)$ with its standard frame, and fix an inclusion of the line as one coordinate. Order the target coordinates with this coordinate first, once for each rank. In particular the frame of $\operatorname{Hom}_E(S,T)$ is independent of the row lengths and of $\vartheta$.

We spell out the critical-pair constructor of \cite{sernau-grh} in these coordinates. Set $\mu=\nu\vartheta$. The full pair operator has target character $1$ and source factor $(\mu\upsilon_1^z)^{-1}$, where $\upsilon_1$ is the norm-one splitting character with base change $\upsilon^2$. In the bare oscillator model its finite source coefficient is therefore
\[
 \chi_X(a/\bar a)=\mu(a/\bar a)^{-1}\upsilon_f(a)^{-n}.
\]
At $w\in C$ the finite block is the indicator of the residue of the inclusion column; at $w\in Q_\vartheta$ it is the function $\vartheta_w(Y_1\bmod\mathfrak m_w)$ on the integral columns, extended by zero when the first coordinate vanishes in the residue field. In particular the trivial residue character has value zero at zero when a twist place is retained. The other finite factors are the unit vacua. Reading the block function at a finer congruence level does not change the vector: it is the sum of the disjoint finer residue indicators with the same coefficient, with no further averaging factor. The source level is principal at $C$ and maximal elsewhere. The target level fixes the inclusion column modulo $w$ at $C$, and preserves the span of the remaining coordinates at $Q_\vartheta$; at the latter the level character is the inverse character of the action on the first-coordinate quotient. Thus the target indices are precisely those of Lemma~\ref{lem:block-mass} with $r_0=1$.

At each $\tau$ the weight has $l_\tau$ columns of height one, no negative columns and no determinant twist. The Schur kernel is obtained by differentiating the product of those height-one flag minors. On the source line each column has one entry; its only tableau has value one. The target tableaux are indexed by multi-indices $\alpha_\tau$ of size $l_\tau$, and the corresponding flag-minor products are the monomials $Z_\tau^{\alpha_\tau}$. Hence the actual kernel coordinates are the derivatives $\partial^\alpha$ of the scale-one jet, not its Taylor coefficients. By \eqref{eq:one-row-weyl} their rational value Gram matrix is
\[
 G_X=\bigotimes_{\tau\in\Phi}\operatorname{diag}\left(\frac{l_\tau!}{\alpha_\tau!}\right)_{|\alpha_\tau|=l_\tau},\qquad
 d_X=\prod_{\tau\in\Phi}\binom{n+l_\tau-1}{l_\tau}.
\]
The class-sum lift of the constant one from the definite line, denoted by $\psi_\vartheta$, sums these coordinates over the source double cosets with reciprocal stabilizer weights. The source stabilizers are all trivial by Lemma~\ref{lem:free-level}; in particular its rational coefficient in the class sum is one. The target norm retains its reciprocal stabilizer weights. Define the normalized form
\[
 \varphi_\vartheta=s^n(\bar\pi_M j_*)^{J_p}\psi_\vartheta.
\]
For the norm calculation only $\pi_M\bar\pi_M=M$ is used, not a replacement of one signed polarization by the other.

These are exactly the datum $X$ of Section~\ref{o55:sec:paired-class} and its one-row value metric. Indeed the effective character is $\xi(a)=\mu(a/\bar a)^{-1}$ on ideles of $E$, trivial on the ideles of $F$ and of infinite type $\prod_\tau(a_\tau/\bar a_\tau)^{c_\tau}$. Its finite restrictions are those of Proposition~\ref{astra:a2:rank-one-local}, including the inverse residue character at $Q_\vartheta$. That proposition proves admissibility of the product of the source coefficient and kernel on the actual source quotient. No additional twist of the source form or reduction of the source level at $Q_\vartheta$ is required. Corollary~\ref{astra:a2:rank-one-real} applies with the displayed metric and coefficient one.

\begin{proposition}\label{prop:rank-one-norm}
For the critical pair and its tame twist just described, with $z\ge2$,
\begin{align*}
 \|\psi_\vartheta\|^2&=
 \frac{\operatorname{vol}[U(n)]\operatorname{vol}[U(1)]}{\zeta_{E^+}(n)}
 \prod_{w\in C}(q_w-1)\prod_{\tau\in\Phi} l_\tau!\,d_X\\
 &\hspace{15mm}\cdot L^{C\cup Q_\vartheta}(z,(\nu\vartheta)^{-1})\operatorname{Nm}(Q_\vartheta)^{n-1}.
\end{align*}
Here $(\nu\vartheta)^{-1}$ in the partial Euler product denotes its pullback by $a\mapsto a/\bar a$, and the product omits both components of every indicated split place.
\end{proposition}
\begin{proof}
Use the admissible rank-one model of Section~\ref{o55:sec:paired-class}. Theorem~\ref{astra:c3:global-norm} supplies the norm of a unit real Fock vector in terms of the local integrals $B_v$ of Proposition~\ref{astra:a2:rank-one-local}. The effective character just computed is the pullback of $(\nu\vartheta)^{-1}$; that proposition evaluates the complete finite product. Corollary~\ref{astra:a2:rank-one-real} converts the scalar Haar integral into the class-sum norm, including the factor $d_X\prod_\tau l_\tau!$ for the prescribed Weyl metric. The scalar normalization proved there is $C_{S,T}=\operatorname{vol}[U(n)]\operatorname{vol}[U(1)]$ in the measures of this proposition. This gives the displayed identity. The assertion about the norm ratio on one fixed framed pair only needs that scalar to be common.
\end{proof}

\begingroup
\subsection{Galois transport of the normalized theta function}\label{f1:sec:theta-transport}
A \emph{marked lattice} is a triple $(\Lambda_1,t_1,A_1)$ of a lattice $\Lambda_1\subset\C$ with $\mathcal O_K\Lambda_1=\Lambda_1$, a point $t_1\in\frac12\Lambda_1$ outside $\Lambda_1$ with $\wp_{\Lambda_1}''(t_1)=2$, and a number $A_1\in\C$ with $A_1^2=12\wp_{\Lambda_1}(t_1)$. The triple $(\Lambda,t,A_c)$ of Section~\ref{sec:cm-curve} is a marked lattice. For a marked lattice we repeat the definitions of that section. Put
\begin{align*}
 H_1(u,z)&=\frac{\pi\bar uz}{\operatorname{area}(\Lambda_1)}, &
 R_1&=\frac{\Ima H_1}{\pi},\\
 X_1(z)&=\wp_{\Lambda_1}(z+t_1)-\wp_{\Lambda_1}(t_1), &
 Y_1&=\tfrac12\bigl(X_1'-A_1X_1\bigr).
\end{align*}
The form $R_1$ has integer values on $\Lambda_1\times\Lambda_1$. Let $\sigma_{0,1}$ be the entire function with divisor $\Lambda_1$, with derivative one at the origin and with $\sigma_{0,1}(z+\ell)=\pm e^{H_1(\ell,z)+H_1(\ell,\ell)/2}\sigma_{0,1}(z)$ for $\ell\in\Lambda_1$, and put
\[
 \theta_1(z)=e^{-H_1(t_1,z)}\frac{\sigma_{0,1}(z+t_1)}{\sigma_{0,1}(t_1)},\qquad
 (T_uF)(z)=e^{-H_1(u,z)-H_1(u,u)/2}F(z+u)\quad(u\in\C).
\]
Since $2R_1(\ell,t_1)$ is an integer, there are signs $\chi_1(\ell)$ with

\begin{equation}\label{f1:eq:theta-multiplier}
\begin{aligned}
 \theta_1(z+\ell)&=\chi_1(\ell)e^{H_1(\ell,z)+H_1(\ell,\ell)/2}\theta_1(z),\\
 \chi_1(\ell+m)&=\chi_1(\ell)\chi_1(m)(-1)^{R_1(\ell,m)}
\end{aligned}
\qquad(\ell,m\in\Lambda_1).
\end{equation}
The function $\theta_1$ has divisor $t_1+\Lambda_1$ and $\theta_1(0)=1$. The quotient $\theta_1(-z)/\theta_1(z)$ is entire without zeros and has $\Lambda_1$-periodic absolute value, so it is constant, and $\theta_1$ is even. The function $-(\log\theta_1)''$ is $\Lambda_1$-periodic with principal part $(z-t_1)^{-2}$ at $t_1$. Hence there is a constant $\kappa_1$ with

\begin{equation}\label{f1:eq:theta-log}
 -(\log\theta_1)''=X_1+\kappa_1,\qquad
 \theta_1(z)=\exp\Bigl(-\frac{\kappa_1z^2}{2}-\int_0^z\!\!\int_0^wX_1(v)\,dv\,dw\Bigr).
\end{equation}
For $A\in\C$ with $A^4\ne64$ let $E_A$ be the projective cubic $Y^2+AXY=X^3+X$, an elliptic curve with origin $(0,0)$ and invariant differential $\omega_A=dX/(2Y+AX)$. Its group law is $\boxplus$, the translation by a point $Q$ is $\tau_Q$, and $\infty$ is its point at infinity.

\begin{lemma}\label{f1:lem:marked-cubic}
\begin{enumerate}
\item Let $(\Lambda_1,t_1,A_1)$ be a marked lattice. Then $A_1^4\ne64$, the map $\phi_1(z)=(X_1(z),Y_1(z))$ is an isomorphism of complex Lie groups from $\C/\Lambda_1$ to $E_{A_1}(\C)$ with $\phi_1^*\omega_{A_1}=dz$ and $\phi_1(t_1)=\infty$, and

\begin{equation}\label{f1:eq:marked-system}
 X_1'=2Y_1+A_1X_1,\qquad Y_1'=1+3X_1^2-A_1Y_1,\qquad X_1(0)=Y_1(0)=0.
\end{equation}
The endomorphism $[a]$ of $E_{A_1}$ with $\phi_1(az)=[a]\phi_1(z)$ satisfies $[a]^*\omega_{A_1}=a\omega_{A_1}$ for $a\in\mathcal O_K$.
\item Let $A\in\C$ with $A^4\ne64$, and suppose that $E_A$ has an endomorphism $[a]$ with $[a]^*\omega_A=a\omega_A$ for each $a\in\mathcal O_K$. Let $\Lambda_2$ be the lattice of periods of $\omega_A$. There is exactly one point $t_2$ modulo $\Lambda_2$ for which $(\Lambda_2,t_2,A)$ is a marked lattice.
\end{enumerate}
\end{lemma}
\begin{proof}
The first part repeats the computation that gave \eqref{eq:marked-cubic}. The relation $\wp'^2=4\wp^3-g_2\wp-g_3$, with $e=\wp_{\Lambda_1}(t_1)$, $\wp'(t_1)=0$ and $\wp''(t_1)=6e^2-g_2/2=2$, gives $X_1'^2=4X_1^3+12eX_1^2+4X_1$. With $A_1^2=12e$ this is $(2Y_1+A_1X_1)^2=4X_1^3+A_1^2X_1^2+4X_1$, the cubic for $(X_1,Y_1)$. The roots of $4X^3+A_1^2X^2+4X$ are distinct because the three values of $\wp_{\Lambda_1}$ on $\frac12\Lambda_1\setminus\Lambda_1$ are distinct, so $A_1^4\ne64$. The first equation of \eqref{f1:eq:marked-system} is the definition of $Y_1$, and differentiation of the cubic gives the second after division by $X_1'$. The function $X_1$ has a double pole at $t_1$ and a double zero at the origin, which gives the statements on $\phi_1$. Multiplication by $a$ on $\C/\Lambda_1$ has differential $a\,dz$.

For the second part let $\phi_2$ be the isomorphism from $\C/\Lambda_2$ to $E_A(\C)$ with $\phi_2^*\omega_A=dz$ and $\phi_2(0)=(0,0)$, and write $\phi_2=(X_2,Y_2)$. Then $X_2'=2Y_2+AX_2$, differentiation of the cubic gives $Y_2'=1+3X_2^2-AY_2$, and $X_2'^2=4X_2^3+A^2X_2^2+4X_2$. The function $X_2$ has one double pole modulo $\Lambda_2$, at the point $-t_2$ with $\phi_2(-t_2)=\infty$, with leading coefficient one, and $X_2(0)=0$. Hence $X_2(z)=\wp_{\Lambda_2}(z+t_2)-\wp_{\Lambda_2}(t_2)$. Since $X_2'(0)=0$ and $X_2''(0)=2Y_2'(0)=2$, the point $t_2$ belongs to $\frac12\Lambda_2\setminus\Lambda_2$ and $\wp_{\Lambda_2}''(t_2)=2$. Comparison with the Weierstrass equation as above gives $A^2=12\wp_{\Lambda_2}(t_2)$. The endomorphisms $[a]$ lift to multiplication by $a$ on $\C$, so $\mathcal O_K\Lambda_2=\Lambda_2$. The point $t_2$ is determined by $\phi_2(t_2)=\infty$.
\end{proof}

For the rest of this subsection fix $\eta\in\operatorname{Aut}(\C/K)$ and a marked lattice $(\Lambda_1,t_1,A_1)$. The curve $E_{\eta(A_1)}$ is the conjugate of $E_{A_1}$, and the conjugates of the endomorphisms $[a]$ satisfy the hypothesis of Lemma~\ref{f1:lem:marked-cubic}(2) because $\eta$ fixes $a$. Let $(\Lambda_2,t_2,A_2)$, with $A_2=\eta(A_1)$, be the marked lattice of that lemma, and use the index $2$ for its objects. For a rational function $f$ on $E_{A_1}$ let $f^\eta$ be the rational function on $E_{A_2}$ obtained by applying $\eta$ to the coefficients of $f$. The automorphism $\eta$ acts on the field $\C((z))$ of Laurent series through the coefficients.

\begin{lemma}\label{f1:lem:expansion}
\begin{enumerate}
\item The series $X_1,Y_1$ have coefficients in $\Q[A_1]$, and $\eta(X_1)=X_2$, $\eta(Y_1)=Y_2$. For every rational function $f$ on $E_{A_1}$ the Laurent series of $f\circ\phi_1$ and $f^\eta\circ\phi_2$ at the origin satisfy $\eta(f\circ\phi_1)=f^\eta\circ\phi_2$.
\item The divisor of $f^\eta$ is the image of the divisor of $f$ under $\eta$.
\item For $a\in\mathcal O_K$ and $Q\in E_{A_1}(\C)$ we have $(f\circ[a])^\eta=f^\eta\circ[a]$ and $(f\circ\tau_Q)^\eta=f^\eta\circ\tau_{\eta(Q)}$.
\item There is a bijection $\varrho$ from $\Q\Lambda_1/\Lambda_1$ to $\Q\Lambda_2/\Lambda_2$ with $\eta(\phi_1(u))=\phi_2(\varrho(u))$. It is an isomorphism of $\mathcal O_K$-modules, and $\varrho(t_1)=t_2$.
\end{enumerate}
\end{lemma}
\begin{proof}
The system \eqref{f1:eq:marked-system} has polynomial right-hand sides over $\Z[A_1]$, so it has exactly one solution in formal power series without constant term, and the coefficients of that solution belong to $\Q[A_1]$. The conjugate system is the system of $(\Lambda_2,t_2,A_2)$. This proves the first two assertions of (1), and the third follows by substitution into $f$. Part (2) holds because $\eta$ maps the zeros and poles of $f$ to those of $f^\eta$ with their orders. The conjugate of the morphism $[a]$ is an endomorphism of $E_{A_2}$ that multiplies $\omega_{A_2}$ by $\eta(a)=a$, so it is $[a]$. The conjugate of the group law of $E_{A_1}$ is the group law of $E_{A_2}$, which gives the formula for $\tau_Q$. The automorphism $\eta$ maps the torsion subgroup of $E_{A_1}(\C)$ isomorphically to that of $E_{A_2}(\C)$ and commutes with the endomorphisms $[a]$, and $\phi_1,\phi_2$ identify these torsion subgroups with $\Q\Lambda_1/\Lambda_1$ and $\Q\Lambda_2/\Lambda_2$. This gives (4), with $\varrho(t_1)=t_2$ since $\eta(\infty)=\infty$.
\end{proof}

\begin{lemma}\label{f1:lem:theta-transport}
We have $\eta(\theta_1)=\theta_2$ in $\C[[z]]$.
\end{lemma}
\begin{proof}
By \eqref{f1:eq:theta-log} and Lemma~\ref{f1:lem:expansion}(1) it suffices to prove $\eta(\kappa_1)=\kappa_2$. Choose $a\in\mathcal O_K\setminus\Z$ and put
\[
 \mathrm R_1(z)=\frac{\theta_1(az)^2}{\theta_1(z)^{2a\bar a}} .
\]
Since $H_1(a\ell,az)=a\bar aH_1(\ell,z)$ and $\chi_1^2=1$, the relation \eqref{f1:eq:theta-multiplier} shows that $\mathrm R_1$ is $\Lambda_1$-periodic. It is even, so $\mathrm R_1=r_1\circ\phi_1$ for a rational function $r_1$ on $E_{A_1}$ that is a rational function of $X$ alone. The divisor of $r_1$ is $2[a]^*(\infty)-2a\bar a(\infty)$ and $r_1(0,0)=1$. By \eqref{f1:eq:theta-log},
\[
 (\log\mathrm R_1)''(z)=-2a^2\bigl(X_1(az)+\kappa_1\bigr)+2a\bar a\bigl(X_1(z)+\kappa_1\bigr),
 \qquad
 \kappa_1=-\frac{(\log\mathrm R_1)''(0)}{2a(a-\bar a)} .
\]
Lemma~\ref{f1:lem:expansion}(2),(3) shows that $r_1^\eta$ has divisor $2[a]^*(\infty)-2a\bar a(\infty)$ on $E_{A_2}$ and value one at $(0,0)$. The function $r_2$ defined from $\theta_2$ has the same divisor and the same value, so $r_1^\eta=r_2$. Lemma~\ref{f1:lem:expansion}(1) gives $\eta(\mathrm R_1)=\mathrm R_2$, and the formula for $\kappa_1$, with $\eta(a)=a$ and $\eta(\bar a)=\bar a$, gives $\eta(\kappa_1)=\kappa_2$.
\end{proof}

Let $c_\eta\in\widehat\Z^\times$ be the element with $\eta(e^{2\pi iq})=e^{2\pi ic_\eta q}$ for $q\in\Q/\Z$. Let $N\ge1$ be an integer and $u\in N^{-1}\Lambda_1$. An \emph{$N$-lift} of $u$ is a point $v=2Nw$ with $w\in\Q\Lambda_2$ and $w+\Lambda_2=\varrho(u/(2N)+\Lambda_1)$. The $N$-lifts of $u$ form one class modulo $2N\Lambda_2$ in $N^{-1}\Lambda_2$, and $v+\Lambda_2=\varrho(u+\Lambda_1)$, $v/N+\Lambda_2=\varrho(u/N+\Lambda_1)$. Sums and negatives of $N$-lifts are $N$-lifts of the sums and negatives, and an $N'$-lift is an $N$-lift when $N$ divides $N'$.

\begin{theorem}[Transport of the normalized translates]\label{f1:thm:theta-reciprocity}
Let $(\Lambda_1,t_1,A_1)$ be a marked lattice, let $\eta\in\operatorname{Aut}(\C/K)$, and let $(\Lambda_2,t_2,\eta(A_1))$ be the marked lattice of periods of $\omega_{\eta(A_1)}$ on the conjugate cubic. Let $N\ge1$, let $u,u'\in N^{-1}\Lambda_1$, and let $v,v'$ be $N$-lifts of $u,u'$.
\begin{enumerate}
\item The series $T_v\theta_2$ is the same for all $N$-lifts $v$ of $u$, and
\[
 \eta(T_u\theta_1)=T_v\theta_2,\qquad \eta\bigl(Y_1(z+u)\bigr)=Y_2(z+v),\qquad \eta\bigl(X_1(z+u)\bigr)=X_2(z+v)
\]
as Laurent series in $z$.
\item We have $\tfrac12R_2(v,v')\equiv c_\eta\cdot\tfrac12R_1(u,u')$ in $\Q/\Z$. Equivalently $\eta(e^{\pi iR_1(u,u')})=e^{\pi iR_2(v,v')}$.
\end{enumerate}
\end{theorem}
\begin{proof}
For $u\in\C$ put $\rho_u=T_u\theta_1/\theta_1$, a meromorphic function with simple zeros on $t_1-u+\Lambda_1$ and simple poles on $t_1+\Lambda_1$ when $u\notin\Lambda_1$. A direct computation with \eqref{f1:eq:theta-multiplier} and the evenness of $\theta_1$ gives, for $\ell\in\Lambda_1$ and $u,u'\in\C$,

\begin{align}
 \rho_u(z+\ell)&=e^{2\pi iR_1(\ell,u)}\rho_u(z), &
 \rho_{u+\ell}&=\chi_1(\ell)e^{\pi iR_1(\ell,u)}\rho_u,\label{f1:eq:rho-period}\\
 \rho_{u+u'}(z)&=e^{-\pi iR_1(u,u')}\rho_u(z)\rho_{u'}(z+u), &
 \rho_{-u}(z)&=\rho_u(-z).\label{f1:eq:rho-cocycle}
\end{align}
The third identity is the relation $T_uT_{u'}=e^{\pi iR_1(u,u')}T_{u+u'}$ applied to $\theta_1$. The same identities hold for the functions $\rho^{(2)}_v=T_v\theta_2/\theta_2$ of the second lattice.

Let $u\in N^{-1}\Lambda_1$. By \eqref{f1:eq:rho-period} the function $w\mapsto\rho_u(Nw)$ is $\Lambda_1$-periodic, so $\rho_u(Nw)=f_u(\phi_1(w))$ for a rational function $f_u$ on $E_{A_1}$. Its divisor is $[N]^*(\phi_1(t_1-u))-[N]^*(\infty)$. Let $v$ be an $N$-lift of $u$ and define $f^{(2)}_v$ on $E_{A_2}$ by $\rho^{(2)}_v(Nw)=f^{(2)}_v(\phi_2(w))$. Lemma~\ref{f1:lem:expansion} gives $\eta(\rho_u)(Nw)=f_u^\eta(\phi_2(w))$, and the divisor of $f_u^\eta$ is $[N]^*(\phi_2(t_2-v))-[N]^*(\infty)$, the divisor of $f^{(2)}_v$. Hence there is $\varepsilon\in\C^\times$ with

\begin{equation}\label{f1:eq:epsilon}
 \rho^{(2)}_v=\varepsilon\,\eta(\rho_u).
\end{equation}
We first prove (2). Let $\ell\in\Lambda_1$ and let $\ell'\in\Lambda_2$ with $\ell'/N+\Lambda_2=\varrho(\ell/N+\Lambda_1)$. The first identity of \eqref{f1:eq:rho-period} reads $f_u\circ\tau_{\phi_1(\ell/N)}=e^{2\pi iR_1(\ell,u)}f_u$. Lemma~\ref{f1:lem:expansion}(3) turns it into $f_u^\eta\circ\tau_{\phi_2(\ell'/N)}=\eta(e^{2\pi iR_1(\ell,u)})f_u^\eta$, and the same identity for $f_v^{(2)}$ has the factor $e^{2\pi iR_2(\ell',v)}$. By \eqref{f1:eq:epsilon},

\begin{equation}\label{f1:eq:weil-pairing}
 R_2(\ell',v)\equiv c_\eta R_1(\ell,u)\quad\text{in }\Q/\Z .
\end{equation}
This holds for every $N$. Now let $u,u'\in N^{-1}\Lambda_1$ with $N$-lifts $v,v'$. Apply \eqref{f1:eq:weil-pairing} with $2N^2$ in place of $N$, to the points $\ell=Nu\in\Lambda_1$ and $u'/(2N)\in(2N^2)^{-1}\Lambda_1$. The point $v'/(2N)$ represents $\varrho(u'/(2N))$, and $\ell'=Nv$ satisfies $\ell'/(2N^2)=v/(2N)$, which represents $\varrho(u/(2N))=\varrho(\ell/(2N^2))$. Since $R_1(Nu,u'/(2N))=\frac12R_1(u,u')$ and $R_2(Nv,v'/(2N))=\frac12R_2(v,v')$, this is (2).

Two $N$-lifts of $u$ differ by $2Nm$ with $m\in\Lambda_2$. The second identity of \eqref{f1:eq:rho-period} for the second lattice, with $\chi_2(2Nm)=1$ and $R_2(2Nm,v)\in2\Z$, shows that $\rho^{(2)}_v$ and $T_v\theta_2$ are the same for both. Hence $\varepsilon=\varepsilon(u)$ in \eqref{f1:eq:epsilon} depends on $u$ alone, and it is the same for $N$ and for a multiple of $N$. This defines a map $\varepsilon$ from $\Q\Lambda_1$ to $\C^\times$.

Let $u,u'\in N^{-1}\Lambda_1$ with $N$-lifts $v,v'$. The function $w\mapsto\rho_{u'}(Nw+u)$ equals $f_{u'}\circ\tau_{\phi_1(u/N)}\circ\phi_1$, and $\eta(\phi_1(u/N))=\phi_2(v/N)$. Lemma~\ref{f1:lem:expansion}(3) and \eqref{f1:eq:epsilon} give
\[
 \eta\bigl(\rho_{u'}(z+u)\bigr)=\varepsilon(u')^{-1}\rho^{(2)}_{v'}(z+v).
\]
Apply $\eta$ to the first identity of \eqref{f1:eq:rho-cocycle} and use (2) for the factor $e^{-\pi iR_1(u,u')}$. The result is
\[
 \eta(\rho_{u+u'})(z)=\varepsilon(u)^{-1}\varepsilon(u')^{-1}e^{-\pi iR_2(v,v')}\rho^{(2)}_v(z)\rho^{(2)}_{v'}(z+v)
 =\varepsilon(u)^{-1}\varepsilon(u')^{-1}\rho^{(2)}_{v+v'}(z).
\]
Since $v+v'$ is an $N$-lift of $u+u'$, this gives $\varepsilon(u+u')=\varepsilon(u)\varepsilon(u')$. The substitution $z\mapsto-z$ commutes with $\eta$, and $-v$ is an $N$-lift of $-u$, so the second identity of \eqref{f1:eq:rho-cocycle} gives $\varepsilon(-u)=\varepsilon(u)$. Therefore $\varepsilon(u)^2=\varepsilon(u)\varepsilon(-u)=\varepsilon(0)=1$ for every $u\in\Q\Lambda_1$, and $\varepsilon(u)=\varepsilon(u/2)^2=1$.

We have proved $\eta(\rho_u)=\rho^{(2)}_v$. Lemma~\ref{f1:lem:theta-transport} gives $\eta(T_u\theta_1)=\eta(\rho_u)\eta(\theta_1)=T_v\theta_2$. The functions $w\mapsto X_1(Nw+u)$ and $w\mapsto Y_1(Nw+u)$ equal $X\circ[N]\circ\tau_{\phi_1(u/N)}\circ\phi_1$ and $Y\circ[N]\circ\tau_{\phi_1(u/N)}\circ\phi_1$, and Lemma~\ref{f1:lem:expansion} gives the remaining two formulas of (1).
\end{proof}

\endgroup

\subsection{Conjugation of the algebraic jets}\label{sec:cm-jet-conjugation}
The upper and lower determinant bounds concern every algebraic conjugate of the normalized forms. For a Hermitian pairing the two arguments transform by $\eta$ and $c_0\eta c_0$, respectively. We first compare the action on the algebraic theta coefficients, then compute the signed finite multiplier under that action, and finally pair the two conjugate coordinate vectors. This order separates the reciprocity input from the finite Fourier calculation.

Put $\Omega_E=2\pi e^{\gamma-\operatorname{Re}L'(1,\chi_{-d})/L(1,\chi_{-d})}/\operatorname{rd}(E)$, where $\gamma$ denotes Euler's constant. We use the main theorem of complex multiplication for the marked theta curve \cite{ShimuraCM,ShimuraTheta} and the Chowla--Selberg comparison \cite{ChowlaSelberg} in the following normalized form. Theorem~\ref{thm:cm-period} establishes the unit and the area comparison. Theorem~\ref{f1:thm:theta-reciprocity} establishes the transport of the marked theta function and its phase. We next include the fractional-ideal and character normalizations.
\begin{theorem}[Normalized CM reciprocity]\label{hyp:cm-reciprocity}
Let $\eta\in\operatorname{Aut}(\C/K)$. There are a number $\Omega_\eta\in\C^\times$ and a finite idele $\beta_\eta$ of $K$ with the following properties. Put $\mathfrak b_\eta=K\cap\beta_\eta\widehat{\mathcal O}_K$ and $\Lambda_\eta=\Omega_\eta\mathfrak b_\eta$. For $x\in K$ and an integer $N\ge1$ with $Nx\in\mathcal O_K$, an \emph{$N$-approximation} of $\beta_\eta x$ is an element $x'\in K$ with $x'-\beta_\eta x\in2N\beta_\eta\widehat{\mathcal O}_K$. Let $t^{(\eta)}=x'\Omega_\eta$ for some $x'\in K$ with $x'-\beta_\eta/2\in\beta_\eta\widehat{\mathcal O}_K$.
\begin{enumerate}
 \item The lattice $\Lambda_\eta$ is the lattice of periods of the differential $dX/(2Y+\eta(A_c)X)$ on the conjugate cubic $Y^2+\eta(A_c)XY=X^3+X$, and $(\Lambda_\eta,t^{(\eta)},\eta(A_c))$ is a marked lattice. Write $\theta_\eta$, $Y_\eta$ and $G_{0,\eta}=Y_\eta\theta_\eta^3$ for its functions. For $x\in K$ and an $N$-approximation $x'$ of $\beta_\eta x$ the series $T_{x'\Omega_\eta}\theta_\eta$ is the same for all choices of $N$ and $x'$, and the automorphism $\eta$, applied to the Taylor coefficients at $z=0$, satisfies
 \[
 \eta\bigl(T_{x\Omega_0}\theta\bigr)=T_{x'\Omega_\eta}\theta_\eta,\qquad
 \eta\bigl(Y(z+x\Omega_0)\bigr)=Y_\eta(z+x'\Omega_\eta).
 \]
 The idele $\beta_\eta\bar\beta_\eta$ belongs to $\widehat\Z^\times$, and $\eta(e^{2\pi iq})=e^{2\pi i\beta_\eta\bar\beta_\eta q}$ for $q\in\Q/\Z$. For $x,y\in N^{-1}\mathcal O_K$ with $N$-approximations $x',y'$,
 \[
 R_{\Lambda_\eta}(x'\Omega_\eta,y'\Omega_\eta)-\beta_\eta\bar\beta_\eta R_\Lambda(x\Omega_0,y\Omega_0)\in2\widehat\Z .
 \]
 \item The ideal $\mathfrak b_\eta$ satisfies $\mathfrak b_\eta\bar{\mathfrak b}_\eta=\mathcal O_K$, and
 \[
 \operatorname{area}(\Lambda_\eta)=|\Omega_\eta|^2\sqrt d/2 .
 \]
 We put $t_\eta=\eta(P_*)a_S/\Omega_\eta$.
 \item Let $(w_i,c_i)_{i\in I}$ be a frame of weight $M_0$, let $\delta\in\mathcal O_K$ with $\delta\bar\delta=M_0$, and let $0\le3e_{ij}\le c_i$. Put $\mathscr L_\eta=(\mathfrak b_\eta\mathfrak a_0)^n$ and
 \[
 A^\eta_{ij}Z=\frac{\Omega_\eta}{\bar\delta a_S}\sum_{\tau\in\Phi}\overline{\tau(w_i)}Z_{\tau j},
 \]
 and let $S^\eta$ be the product \eqref{eq:cm-section-product} formed with $\theta_\eta$, $G_{0,\eta}$ and $A^\eta_{ij}$. Then
 \[
 A^\eta_{ij}r(\bar\delta\mathscr L_\eta)\subseteq\Lambda_\eta,\qquad
 \sum_{i\in I}\sum_{j=1}^n c_i H_{\Lambda_\eta}(A^\eta_{ij}Z,A^\eta_{ij}Z')=H(Z,Z').
 \]
 Let $y\in E^n$, and let $N\ge1$ with $N\bar\delta^{-1}\operatorname{Tr}_{E/K}(\bar w_iy_j)\in\mathcal O_K$ for all $i,j$. Let $y'\in E^n$ with $y'_j-\beta_\eta y_j\in2N\bar\delta\beta_\eta\mathfrak a_0\widehat{\mathcal O}_E$ for all $j$, and let $c\in\C$. Then $\eta$ maps the Taylor series at $Z=0$ of $(T_{-r(y)}S)(c\,a_S\Omega_0^{-1}Z)$ to the Taylor series of $(T_{-r(y')}S^\eta)(\eta(c)\,a_S\Omega_\eta^{-1}Z^\eta)$, where $(Z^\eta)_{\tau j}=Z_{\eta^{-1}\tau,j}$ and $\eta^{-1}\tau$ is the restriction of $\eta^{-1}\circ\tau$ to $E$.
 \item Let $\mathbb A^1_{E,f}$ be the group of finite ideles $u$ of $E$ with $u\bar u=1$. There is a character $\mu_\eta$ of $\mathbb A^1_{E,f}$, trivial on $\{u\in E^\times:u\bar u=1\}$ and on $\mathbb A^1_{E,f}\cap\widehat{\mathcal O}_E^\times$, with $\mu_\eta(z/\bar z)=\eta(\chi_{\rm fin}(z))/\chi_{\rm fin}(z)$ for every finite idele $z$ of $E$. For every framed Hermitian space $\mathscr V$ and every $g\in U(\mathscr V)(\mathbb A_{F,f})$,
 \[
 \eta(\Delta_f(g))=\mu_\eta(\det g)^{-1}\Delta_f(g).
 \]
\end{enumerate}
\end{theorem}
\begin{proof}
Let $(\Lambda_2,t_2,\eta(A_c))$ be the marked lattice of Lemma~\ref{f1:lem:marked-cubic}(2) for the conjugate cubic, with $\phi_2$ and $\varrho$ as in Lemma~\ref{f1:lem:expansion}, applied to $(\Lambda_1,t_1,A_1)=(\Lambda,t,A_c)$. Choose a finite idele $s$ of $K$ whose Artin symbol is the restriction of $\eta$ to the maximal abelian extension of $K$, and put $\mathfrak s=K\cap s^{-1}\widehat{\mathcal O}_K$. The main theorem of complex multiplication \cite[Theorem~5.4]{ShimuraCM}, applied to the isomorphism $x\mapsto\phi(x\Omega_0)$ from $\C/\mathcal O_K$ to $E_{A_c}(\C)$, gives an analytic isomorphism $\xi'$ from $\C/\mathfrak s$ to $E_{\eta(A_c)}(\C)$ with $\eta(\phi(x\Omega_0))=\xi'(x'')$ for $x,x''\in K$ with $x''-s^{-1}x\in s^{-1}\widehat{\mathcal O}_K$. The isomorphism $\phi_2^{-1}\circ\xi'$ from $\C/\mathfrak s$ to $\C/\Lambda_2$ is multiplication by a number $\Omega'\in\C^\times$, and $\Lambda_2=\Omega'\mathfrak s$. The class group of $K$ has odd order, as the proof of Theorem~\ref{thm:cm-period} shows. Hence $\mathfrak s=\lambda\mathfrak c^2$ for a fractional ideal $\mathfrak c$ and some $\lambda\in K^\times$. Let $m_{\mathfrak c}$ be the positive rational number with $\mathfrak c\bar{\mathfrak c}=m_{\mathfrak c}\mathcal O_K$, and put
\[
 \gamma=\lambda m_{\mathfrak c},\qquad \beta_\eta=\gamma^{-1}s^{-1},\qquad \Omega_\eta=\gamma\Omega'.
\]
Then $\mathfrak b_\eta=\gamma^{-1}\mathfrak s=\mathfrak c\bar{\mathfrak c}^{-1}$, so $\mathfrak b_\eta\bar{\mathfrak b}_\eta=\mathcal O_K$ and $\Lambda_\eta=\Omega_\eta\mathfrak b_\eta=\Lambda_2$. The lattice $\Omega_\eta\mathfrak b_\eta$ has area $|\Omega_\eta|^2\operatorname{Nm}(\mathfrak b_\eta)\sqrt d/2$ with $\operatorname{Nm}(\mathfrak b_\eta)=1$. This proves (2). The relation for $\xi'$ reads

\begin{equation}\label{f1:eq:rho-idele}
 \varrho(x\Omega_0+\Lambda)=x'\Omega_\eta+\Lambda_\eta\qquad\text{for }x,x'\in K\text{ with }x'-\beta_\eta x\in\beta_\eta\widehat{\mathcal O}_K .
\end{equation}
Since $t=\Omega_0/2$ modulo $\Lambda$ and $\varrho(t)=t_2$, the point $t^{(\eta)}$ represents $t_2$, and $(\Lambda_\eta,t^{(\eta)},\eta(A_c))$ is the marked lattice $(\Lambda_2,t_2,\eta(A_c))$. Let $Nx\in\mathcal O_K$. By \eqref{f1:eq:rho-idele} with $x/(2N)$ in place of $x$, the $N$-lifts of $x\Omega_0$ are the points $x'\Omega_\eta$ with $x'$ an $N$-approximation of $\beta_\eta x$. Theorem~\ref{f1:thm:theta-reciprocity}(1) gives the two displayed identities of (1) and the independence of the choices.

The ideal $\beta_\eta\bar\beta_\eta\widehat{\mathcal O}_K$ is the closure of $\mathfrak b_\eta\bar{\mathfrak b}_\eta=\mathcal O_K$, so the idele $\beta_\eta\bar\beta_\eta$ of $\Q$ belongs to $\widehat\Z^\times$. For $x,y\in K$ we have $R_\Lambda(x\Omega_0,y\Omega_0)=\operatorname{Tr}_{K/\Q}(\bar xy/\sqrt{-d})$, and the area formula of (2) gives $R_{\Lambda_\eta}(x'\Omega_\eta,y'\Omega_\eta)=\operatorname{Tr}_{K/\Q}(\bar x'y'/\sqrt{-d})$. Let $x,y\in N^{-1}\mathcal O_K$ and write $x'=\beta_\eta(x+2Na)$, $y'=\beta_\eta(y+2Nb)$ with $a,b\in\widehat{\mathcal O}_K$. Then $\bar x'y'-\beta_\eta\bar\beta_\eta\bar xy\in2\widehat{\mathcal O}_K$, and $\operatorname{Tr}_{K/\Q}(\widehat{\mathcal O}_K/\sqrt{-d})\subseteq\widehat\Z$. This is the last formula of (1). Theorem~\ref{f1:thm:theta-reciprocity}(2) gives $\frac12R_{\Lambda_\eta}(x'\Omega_\eta,y'\Omega_\eta)\equiv c_\eta\cdot\frac12R_\Lambda(x\Omega_0,y\Omega_0)$ in $\Q/\Z$. For $x=1/N$ and $y=\omega/N$ the value of $R_\Lambda$ is $N^{-2}\operatorname{Tr}_{K/\Q}(\omega/\sqrt{-d})=N^{-2}$. Hence $\beta_\eta\bar\beta_\eta-c_\eta\in2N^2\widehat\Z$ for every $N$, and $c_\eta=\beta_\eta\bar\beta_\eta$.

For (3), let $\gamma\in\mathscr L_\eta$. Then $A^\eta_{ij}r(\bar\delta\gamma)=\Omega_\eta\operatorname{Tr}_{E/K}(\bar w_i\gamma_j)$, and $\bar w_i\gamma_j\in\mathfrak b_\eta\bar{\mathfrak a}_0\mathfrak a_0=\mathfrak b_\eta\mathfrak d_{E/K}^{-1}$, whose trace lies in $\mathfrak b_\eta$. The identity for $H_{\Lambda_\eta}$ follows from the area formula of (2) by the computation that precedes \eqref{eq:cm-section-product}. That identity gives
\[
 (T_{-r(y)}S)(Z)=\prod_{i\in I}\prod_{j=1}^n\bigl(T_{\xi_{ij}\Omega_0}\theta\bigr)(A_{ij}Z)^{c_i}\,Y\bigl(A_{ij}Z+\xi_{ij}\Omega_0\bigr)^{e_{ij}},
 \qquad \xi_{ij}=-\bar\delta^{-1}\operatorname{Tr}_{E/K}(\bar w_iy_j)\in K,
\]
and the same formula for $S^\eta$, with $\xi'_{ij}=-\bar\delta^{-1}\operatorname{Tr}_{E/K}(\bar w_iy'_j)$ and $\Omega_\eta$. The condition on $y'$ and the inclusion $\operatorname{Tr}_{E/K}(\bar w_i\mathfrak a_0\widehat{\mathcal O}_E)\subseteq\widehat{\mathcal O}_K$ show that $\xi'_{ij}$ is an $N$-approximation of $\beta_\eta\xi_{ij}$. We have $A_{ij}(c\,a_S\Omega_0^{-1}Z)=c\bar\delta^{-1}\sum_{\tau}\overline{\tau(w_i)}Z_{\tau j}$. The field $E$ is a CM field, so $\eta(\overline{\tau(w_i)})=\overline{(\eta\tau)(w_i)}$, and $\eta$ maps the linear form $c\bar\delta^{-1}\sum_\tau\overline{\tau(w_i)}Z_{\tau j}$ to $\eta(c)\bar\delta^{-1}\sum_\tau\overline{\tau(w_i)}Z_{\eta^{-1}\tau,j}=A^\eta_{ij}(\eta(c)\,a_S\Omega_\eta^{-1}Z^\eta)$. Part (1), applied to each factor, gives the statement on Taylor series.

For (4), put $\kappa_\eta(z)=\eta(\chi_{\rm fin}(z))/\chi_{\rm fin}(z)$ for a finite idele $z$ of $E$. This is a character, trivial on $\widehat{\mathcal O}_E^\times$ since $\chi_{\rm fin}$ is. For a finite idele $a$ of $F$ the value $\chi_{\rm fin}(a)=\eta_{E/F}(a)|a|_{\mathbb A_F}^{-1}$ is rational, so $\kappa_\eta(a)=1$. For $a\in E^\times$ the product formula and the infinite component of $\upsilon$ give $\chi_{\rm fin}(a)=\prod_{\tau\in\Phi}\overline{\tau(a)}$, and $\eta$ permutes the factors, so $\kappa_\eta(a)=1$. By Hilbert's Theorem 90 at each place, with units at the places where $u$ is a unit, every $u\in\mathbb A^1_{E,f}$ has the form $z/\bar z$, and $z$ is determined up to a finite idele of $F$. Hence $\mu_\eta(z/\bar z)=\kappa_\eta(z)$ defines a character of $\mathbb A^1_{E,f}$ with the stated properties. Let $g\in U(\mathscr V)(\mathbb A_{F,f})$. By \eqref{eq:cm-saturation}, $\Delta_f(g)=\prod_w\chi_{\rm fin}(\varpi_w)^{s_w}$. At a nonsplit place $w$ over $v$ the number $\chi_{\rm fin}(\varpi_w)=-q_v$ is rational. At a split pair $w,\bar w$ the elementary divisors of $g_{\bar w}$ are the negatives of the elementary divisors $d_{wi}$ of $g_w$, so $s_w-s_{\bar w}=-\sum_id_{wi}=-v_w(\det g_w)$, and $\kappa_\eta(\varpi_{\bar w})=\kappa_\eta(\varpi_w)^{-1}$. Therefore
\[
 \frac{\eta(\Delta_f(g))}{\Delta_f(g)}=\prod_{\{w,\bar w\}}\kappa_\eta(\varpi_w)^{-v_w(\det g_w)}=\mu_\eta(\det g)^{-1},
\]
because the component at $w$ of $z/\bar z$, for $z=(\det g_w,1)$, is $\det g_w$.
\end{proof}

\begin{corollary}\label{f1:cor:source-transport}
Let $\eta\in\operatorname{Aut}(\C/K)$, let $\mathscr V$ be a framed Hermitian space of dimension $n$, and let $\epsilon\in\{1,-1\}$. For $g\in\mathbb A^1_{E,f}$, acting on $\mathscr V$ as a scalar, and $h\in U(\mathscr V)(\mathbb A_{F,f})$,
\[
 \frac{\eta(\Delta_f(g^\epsilon h))}{\Delta_f(g^\epsilon h)}=\mu_\eta(g)^{-\epsilon n}\,\frac{\eta(\Delta_f(h))}{\Delta_f(h)} .
\]
Let $c$ be a character of $\mathbb A^1_{E,f}$ that is trivial on an open subgroup $K_1$ of $\mathbb A^1_{E,f}\cap\widehat{\mathcal O}_E^\times$, and put $c^\eta=(\eta\circ c)\,\mu_\eta^{-\epsilon n}$. Then $c^\eta$ is a character of $\mathbb A^1_{E,f}$ trivial on $K_1$. Let $\mathcal C$ be a set of representatives for the double cosets of $E^1=\{u\in E^\times:u\bar u=1\}$ and $K_1$ in $\mathbb A^1_{E,f}$, let $u\in\mathbb A^1_{E,f}$, and let $\Phi$ be a function on $\mathbb A^1_{E,f}$ with values in a complex vector space such that $c^\eta\Phi$ is invariant under $E^1$ and $K_1$. Then
\[
 \sum_{g\in\mathcal C}\eta(c(g))\,\mu_\eta(g)^{-\epsilon n}\,\Phi(gu)=c^\eta(u)^{-1}\sum_{g\in\mathcal C}c^\eta(g)\Phi(g).
\]
The character $\mu_\eta$ has absolute value one, and $\mu_{\eta'}=\mu_\eta$ for $\eta'=c_0\eta c_0$, where $c_0$ is complex conjugation. If $|c(g)|=|\eta(c(g))|=1$ for all $g$, then $|c^\eta|=1$ and $c^{\eta'}=c^\eta$.
\end{corollary}
\begin{proof}
The determinant of $g^\epsilon h$ is $g^{\epsilon n}\det h$, so the first formula is Theorem~\ref{hyp:cm-reciprocity}(4). The map $\eta\circ c$ is a character trivial on $K_1$, and $\mu_\eta$ is trivial on $K_1$. The left-hand side equals $c^\eta(u)^{-1}\sum_{g\in\mathcal C}(c^\eta\Phi)(gu)$. The group $\mathbb A^1_{E,f}$ is abelian, so $g\mapsto gu$ permutes the double cosets, and the invariance of $c^\eta\Phi$ gives the formula.

Let $z$ be a finite idele of $E$ and $v=\chi_{\rm fin}(z)$. Since $\upsilon$ is unitary, $v\bar v=|z|_{\mathbb A_E}^{-1}$ is rational. Let $k$ be the class number of $E$ and write $z^k=au$ with $a\in E^\times$ and $u\in\widehat{\mathcal O}_E^\times$. Then $v^k=\prod_{\tau\in\Phi}\overline{\tau(a)}$ belongs to the image of $E$, because $E$ is a Galois extension of $\Q$. The field $E$ is a CM field, so $\eta(\overline{v^k})=\overline{\eta(v^k)}$, and $|\eta(v)|^{2k}=\eta(v^k\overline{v^k})=|z|_{\mathbb A_E}^{-k}$. Hence $|\eta(v)|=|v|$, which gives $|\mu_\eta|=1$. Moreover $\eta'(v)=\overline{\eta(\bar v)}=\overline{\eta(v\bar v)/\eta(v)}=\eta(v)\,v\bar v/|\eta(v)|^2=\eta(v)$, which gives $\mu_{\eta'}=\mu_\eta$. If $|c(g)|=|\eta(c(g))|=1$, then $\eta'(c(g))=\overline{\eta(c(g)^{-1})}=\eta(c(g))$, and the last assertion follows.
\end{proof}

\begin{corollary}[Transport of the pair multiplier]\label{f1:cor:pair-transport}
Let $\eta\in\operatorname{Aut}(\C/K)$, and let $\mathscr S$ and $\mathscr T$ be framed Hermitian spaces of ranks $n$ and $u$ with the pair homomorphism $\iota(g,h)X=hXg^{-1}$ of Section~\ref{f1:sec:pair-model}. For finite adelic points $g$ of $U(\mathscr S)$ and $h$ of $U(\mathscr T)$,
\[
 \eta\bigl(\Delta_f(\iota(g,h))\bigr)=\mu_\eta(\det h)^{-n}\,\mu_\eta(\det g)^{u}\,\Delta_f(\iota(g,h)).
\]
If $\mathscr S$ has rank one and $g$ is a scalar, the factor is $\mu_\eta(g)^{u}\mu_\eta(\det h)^{-n}$ with $n=1$, which is the case $\epsilon=-1$ of Corollary~\ref{f1:cor:source-transport} for the target rank $u$.
\end{corollary}
\begin{proof}
The determinant of $X\mapsto hXg^{-1}$ on $M_{u\times n}$ is $\det(h)^n\det(g)^{-u}$. Apply Theorem~\ref{hyp:cm-reciprocity}(4) to the framed space $W$.
\end{proof}

For the period scale in the second clause, Theorem~\ref{thm:cm-period} gives
\begin{align*}
 |t_\eta|^2
 &=\frac{|\eta(s_{\rm vac})|^2 a_S^2}{|\eta(u_{\rm CS})|^2|\Omega_\eta|^2}\\
 &=\frac{(\operatorname{rd}(E)/\sqrt d)(2\pi/\sqrt d)}{(4\pi^2/d)\exp(\gamma-L'/L(1,\chi_{-d}))}
 =\Omega_E^{-1}.
\end{align*}
The area condition in the second clause fixes the scale of the fractional-ideal lattice; the reciprocity statement must identify the translated sections for this choice.

Let $F_1$ be the rank-one product from Proposition~\ref{prop:cm-integral-vacuum} before multiplication by $s$. Its section has value one at zero, so Proposition~\ref{prop:finite-realization} shows that its translates span the finite part. For general rank use its tensor product. Let $F_1'$ denote the vector for the corresponding product for $\Lambda_\eta$ (its existence and spanning property are established independently in Proposition~\ref{o55:prop:conjugate-product}), and let $b$ be the finite image of $\beta_\eta$. Theorem~\ref{hyp:cm-reciprocity}(3) identifies the power series coefficient by coefficient. If $e_\eta$ denotes the induced permutation of the CM-coordinate indices (and of their multi-indices), then
\[
 \eta([Z^\nu]J(j_*,\rho(x)F_1))
 =[Z^{e_\eta(\nu)}]J(t_\eta,\rho(bx)F'_1).
\]
In the following expressions we identify the variables using this permutation, so we may write the identity as $\eta(J(j_*,\rho(x)F_1))=J(t_\eta,\rho(bx)F'_1)$. Injectivity of the section map implies injectivity of the Taylor map at any nonzero scale. For a finite sum of translates define
\[
 L_\eta\left(\sum_x a_x\rho(x)F_1\right)=\sum_x\eta(a_x)\rho(bx)F'_1.
\]
All sums in the definition have finite support in the finite translation space. If the sum on the left equals zero, then
\[
 J\left(t_\eta,\sum_x\eta(a_x)\rho(bx)F'_1\right)
 =\eta\left(\sum_x a_x J(j_*,\rho(x)F_1)\right)=0.
\]
Injectivity for $\Lambda_\eta$ makes the right-hand vector zero. Thus $L_\eta$ is well-defined and semilinear. The same Taylor identity and injectivity for $\Lambda$ show that its kernel is zero. Since $b$ is invertible and the translates of $F'_1$ span the target space, $L_\eta$ is surjective.

\begin{lemma}\label{lem:cm-jet-conj}
Under the common finite-coordinate identification,
\[
 L_\eta\rho(x)=\rho(bx)L_\eta,\qquad \eta(\psi(z))=\psi(b\bar b z).
\]
There is a central norm-one finite idele $v$ for which $b^\flat=vb$ is a unit at every finite place. With $L^\flat_\eta=\omega_W(v)L_\eta$, the original theta functional, vacuum and lattice satisfy
\begin{align*}
 L^\flat_\eta\rho^\flat(x)&=\rho^\flat(b^\flat x)L^\flat_\eta, & L^\flat_\eta V_0&=a^0_\eta V_0,\\
 L^\flat_\eta\omega_W(g)&=\frac{\eta(\Delta_f(g))}{\Delta_f(g)}\omega_W(g)L^\flat_\eta, & a^0_\eta&\ne0
\end{align*}
for finite $x,g$. The same Weil identity holds for $L_\eta$ because $v$ is central. The scalar $a^0_\eta$ depends only on $\eta$ and the fixed frame, period and vacuum choices.
\end{lemma}
\begin{proof}
Use the Heisenberg multiplication law in the chosen trace-character convention, writing $B(x,y)$ for its central cocycle:
\[
 \rho(x)\rho(y)=\psi(B(x,y))\rho(x+y),\qquad B(bx,by)=b\bar b B(x,y).
\]
The second identity uses the trace pairing before applying the trace character. Theorem~\ref{hyp:cm-reciprocity}(1) gives $b\bar b\in\widehat\Z^\times$ and the Galois action on every root of unity; hence $\eta(\psi(z))=\psi(b\bar b z)$ for the finite trace character. This identifies the two products of translations on the marked section. In particular
\begin{align*}
 L_\eta(\rho(x)\rho(y)F_1)
 &=\eta(\psi(B(x,y)))\rho(b(x+y))F'_1,\\
 \rho(bx)\rho(by)F'_1
 &=\psi(b\bar b B(x,y))\rho(b(x+y))F'_1.
\end{align*}
For $F=\sum_y a_y\rho(y)F_1$ this yields the operator identity
\begin{align*}
 L_\eta\rho(x)F
 &=\sum_y\eta(a_y)\eta(\psi(B(x,y)))\rho(b(x+y))F'_1\\
 &=\sum_y\eta(a_y)\psi(B(bx,by))\rho(bx+by)F'_1\\
 &=\rho(bx)L_\eta F.
\end{align*}
Since $b\bar b\in\widehat\Z^\times$, at a nonsplit place $2v_w(b)=0$, and at a split pair $v_w(b)+v_{\bar w}(b)=0$. For the latter, choose a norm-one idele with component $\varpi_w^{-v_w(b)}$ at $w$ and conjugate inverse component at $\bar w$. Collect these local norm-one elements in a central finite idele $v$. Then $b^{\flat}:=vb$ has zero valuation at every finite place, and $b^{\flat}\overline{b^{\flat}}=b\bar b$. To express the transport in the resulting coordinates, compose the target map with $\omega_W(v)$ and use the jet map
\[
 L_\eta^{\flat}:=\omega_W(v)L_\eta,\qquad J^{\flat}(t,F):=J(t,\omega_W(v)^{-1}F).
\]
The equality of Taylor series is unchanged with these two replacements. Covariance gives $L_\eta^{\flat}\rho(x)=\rho(b^{\flat}x)L_\eta^{\flat}$; centrality of $v$ makes $\omega_W(v)$ commute with $\omega_W(g)$. Keep the frame, the theta functional and the original vacuum $V_0$ fixed. The adjusted scalar preserves $L$. The adjusted jet is used only to express the Taylor identity; its central change is removed in the class sum in Section~\ref{o55:sec:paired-class}.

At a split place the correction of Lemma~\ref{f1:lem:lattice} is
$\rho^\flat(x)=\psi_{F_v}(\tfrac12\langle x_w,x_{\bar w}\rangle)\rho(x)$. Since $b^\flat\overline{b^\flat}=b\bar b$, the cyclotomic identity gives
\[
 \eta\bigl(\psi_{F_v}(\tfrac12\langle x_w,x_{\bar w}\rangle)\bigr)
 =\psi_{F_v}\bigl(\tfrac12\langle b^\flat_wx_w,b^\flat_{\bar w}x_{\bar w}\rangle\bigr).
\]
Semilinearity therefore gives the corrected covariance for every finite $x$; at nonsplit places $\rho^\flat=\rho$. In particular, for $x\in L$,
\[
 \rho^\flat(b^\flat x)L^\flat_\eta V_0=L^\flat_\eta\rho^\flat(x)V_0=L^\flat_\eta V_0.
\]
Since $b^\flat L=L$, the one-dimensional fixed line of Lemma~\ref{f1:lem:lattice} gives $L^\flat_\eta V_0=a^0_\eta V_0$; injectivity gives $a^0_\eta\ne0$. The construction of $F_1,L_\eta,b,v$ uses only the fixed frame, period and vacuum choices and $\eta$, so the same is true of $a^0_\eta$.
Put $Q_g=L/(L\cap g^{-1}L)$. Since the scalar $b^\flat$ commutes with $g$ and preserves $L$, multiplication by $b^\flat$ permutes $Q_g$. Apply $L^\flat_\eta$ to \eqref{eq:cm-vac-action}:
\begin{align*}
 L^\flat_\eta\omega_W(g)V_0
 &=\frac{\eta(\Delta_f(g))}{I_g}
     \sum_{x\in Q_g}L^\flat_\eta\rho^\flat(gx)V_0\\
 &=\frac{\eta(\Delta_f(g))}{I_g}a_\eta^0
     \sum_{x\in Q_g}\rho^\flat(gb^\flat x)V_0\\
 &=\frac{\eta(\Delta_f(g))}{\Delta_f(g)}\omega_W(g)L^\flat_\eta V_0.
\end{align*}
Let $m_\eta(g)=\eta(\Delta_f(g))/\Delta_f(g)$. Heisenberg covariance of the Weil action now gives, for any finite $x$,
\begin{align*}
 L^\flat_\eta\omega_W(g)\rho(x)V_0
 &=L^\flat_\eta\rho(gx)\omega_W(g)V_0\\
 &=m_\eta(g)\rho(b^\flat gx)\omega_W(g)L^\flat_\eta V_0\\
 &=m_\eta(g)\omega_W(g)\rho(b^\flat x)L^\flat_\eta V_0
 =m_\eta(g)\omega_W(g)L^\flat_\eta\rho(x)V_0.
\end{align*}
The finite translates span, which proves the adjusted identity. Centrality of $v$ then gives the same Weil identity for $L_\eta$.
\end{proof}

At a split residue place, character orthogonality writes the indicator of $T$ as
\[
 I_T(X)=\frac{1_{L_w}(X)}{|L_w/\mathfrak m L_w|}
  \sum_{v\in(\mathfrak m^{-1}L_w^*)/L_w^*}\psi(\langle v,X-T\rangle).
\]
Here $L_w^*$ is the dual lattice and the pairing uses the two conjugate components. Write $D_w=(\mathfrak m^{-1}L_w^*)/L_w^*$ and $N_w=|L_w/\mathfrak m L_w|$. For the transported character one has
\begin{align*}
 \eta\bigl(\psi(-\langle v,T\rangle)\bigr)
 &=\psi(-\langle b^\flat_{\bar w}v,b^\flat_wT\rangle),\\
 v'&=b^\flat_{\bar w}v.
\end{align*}
In the adjusted unit coordinates $v\mapsto v'$ permutes $D_w$. If $M_v$ denotes multiplication by $\psi(\langle v,X\rangle)$ in the split Schr\"odinger realization, Lemma~\ref{lem:cm-jet-conj} gives
\begin{align*}
 L^\flat_\eta I_T
 &=\frac1{N_w}\sum_{v\in D_w}\eta\bigl(\psi(-\langle v,T\rangle)\bigr)
 L^\flat_\eta(M_v1_{L_w})\\
 &=\frac{a_\eta^0}{N_w}1_{L_w}(X)
 \sum_{v'\in D_w}\psi(\langle v',X-b^\flat_wT\rangle)\\
 &=a_\eta^0 I_{b^\flat_wT}.
\end{align*}
For an arbitrary residue datum $\Psi=\sum_{T\in L_w/\mathfrak mL_w}c_T I_T$, the transported residue datum is
\[
 L^\flat_\eta\Psi=a_\eta^0\sum_T\eta(c_T)I_{b^\flat_wT}
 =a_\eta^0\sum_{T'}\eta(c_{(b^\flat_w)^{-1}T'})I_{T'}.
\]
In particular a determinant-character coefficient $c_T=\vartheta(\det T_{\rm top})$ becomes
\[
 \eta(c_{(b^\flat_w)^{-1}T'})
 =(\eta\circ\vartheta)((b^\flat_w)^{-r_0})\,(\eta\circ\vartheta)(\det T'_{\rm top}),
\]
where $r_0$ is the size of the top square block. The same substitution with $\vartheta^{-1}$ applies if the original datum uses the inverse character. The full tensor product uses the common vacuum scalar in its rank, not an independent scalar for every residue. Let $u$ denote the central norm-one idele that realizes the primal and opposite inverse scalings.

For the rank-one source, the action on the Hom space is $Y\mapsto hYg^{-1}$. Its determinant is $(\det h)g^{-n}$. Theorem~\ref{hyp:cm-reciprocity}(4) therefore gives
\[
 \frac{m_\eta(g,h)}{m_\eta(h)}=\mu_\eta(g)^n.
\]
The character factor is independent of the target point $h$. The fixed-model transport calculation below uses the full source coefficient, including this multiplier, and absorbs the central coordinate adjustment into the source class variable. It yields the coordinate identity

\begin{equation}\label{eq:cm-lift-conj}
 \eta(j_*^{J_p}\psi(h)_i)=t_\eta^{J_p}a_\eta^0\chi_{Y_\eta}(u)
  \frac{\eta(\Delta_f(h))}{\Delta_f(h)}Y_\eta(h)_{e_\eta(i)}.
\end{equation}
Here $e_\eta$ permutes the CM places, $u$ is the central norm-one idele, and $a_\eta^0\ne0$ comes from the vacuum and central-coordinate comparison. Its value depends only on the fixed framed space and the period and vacuum choices, not on the row lengths or the twist. The character $\chi_{Y_\eta}$ is unitary. Theorem~\ref{hyp:cm-reciprocity} fixes the scale $t_\eta$ and the finite character. The following calculation verifies the identity with the prescribed class data.

\begingroup
\begingroup
\subsection{Paired class coordinates of the rank-one lifts}\label{o55:sec:paired-class}
We prove a fixed-model transport comparison for explicit admissible rank-one data. Its application to the actual critical pairs in Theorem~\ref{thm:rank-one-galois} is recorded separately. Three facts carry the argument. The conjugate theta products are vectors of the fixed oscillator representation; the central adjustment in Lemma~\ref{lem:cm-jet-conj} is the action of a norm-one scalar of the source line, so it changes the class representatives and leaves the theta functional, the vacuum and the jets unchanged; and the automorphisms $\eta$ and $c_0\eta c_0$ agree on every field of character values that enters the lift data. Throughout, $\eta\in\operatorname{Aut}(\C/K)$, and $\beta_\eta,\Omega_\eta,\Lambda_\eta,t_\eta,\mu_\eta$ are the objects of Theorem~\ref{hyp:cm-reciprocity}; $b$ denotes the finite image of $\beta_\eta$ in $\mathbb A_{E,f}^\times$, and $m_\eta(k)=\eta(\Delta_f(k))/\Delta_f(k)$ for finite $k$.

\paragraph{Lift data.} Let $S$ be the positive definite line and $T$ the positive definite framed target space of rank $n$, and write $\omega_{S,T}(g,h)=\omega_W(\iota(g,h))$ on $\operatorname{Hom}(S,T)$, where $\iota(g,h)Y=hYg^{-1}$. Since $\iota$ and $\omega_W$ are homomorphisms (Theorem~\ref{hyp:cm-model}(i)) and the source group is abelian,
\begin{equation}\label{o55:eq:iota}
 \omega_{S,T}(g_1,h_1)\,\omega_{S,T}(g_2,h_2)=\omega_{S,T}(g_1g_2,h_1h_2).
\end{equation}
Put $\mathbb A^1=\mathbb A^1_{E,f}$, $E^1=\{\gamma\in E^\times:\gamma\bar\gamma=1\}$, and let $K_1\subseteq\mathbb A^1\cap\widehat{\mathcal O}_E^\times$ be the open subgroup of the level. A \emph{rank-one lift datum} $X$ consists of the following.
\begin{enumerate}[label=(\alph*)]
 \item Disjoint finite sets $C$ (chosen places) and $Q$ (twist places) of split places of $E/F$, and a character $\vartheta=\prod_{w\in Q}\vartheta_w$ with $\vartheta_w$ a character of the multiplicative residue group at $w$ (extended by zero at zero); $Q=\varnothing$ and $\vartheta=1$ for an untwisted datum.
 \item The finite vector
 \[
 \Upsilon_X=\bigotimes_{w\in C}I_{T_w}\otimes\bigotimes_{w\in Q}\Psi_{\vartheta_w}\otimes V_0^{(C\cup Q)},\qquad
 \Psi_{\vartheta_w}=\sum_{\substack{T\in L_w/\mathfrak mL_w\\T_{\rm top}\ne0}}\vartheta_w(T_{\rm top})I_T,
 \]
 where $I_{T_w}$ is the indicator of the residue class of the inclusion matrix at $w\in C$ (Lemma~\ref{lem:block-mass}), $T_{\rm top}$ is the top entry of the $n\times1$ residue matrix $T$, and $V_0^{(C\cup Q)}$ is the vacuum at the remaining places.
 \item A family $(\mathcal D_{X,i})_{1\le i\le d_X}$ of derivatives with rational coefficients, $\mathcal D_{X,i}$ homogeneous of degree $l_\tau$ in the variables $(Z_{\tau j})_j$ for each $\tau\in\Phi$, with $\sum_{\tau\in\Phi}l_\tau=J_p$, and the rational Gram matrix $G_X$ of the family for the differential pairing of Section~\ref{sec:kernel-norms}.
 \item A source coefficient $c_X=w_X\chi_X$ with $w_X\in\Q^\times$ and $\chi_X$ a continuous unitary character of $\mathbb A^1$. We require invariance of the product of the coefficient and the kernel under $K_1$, not triviality of the coefficient itself. In particular at a twist place the source unit action on the kernel can have a nontrivial residue character. The restriction of $\chi_X$ to $K_1$ has finite image: $K_1$ is profinite, and its compact image in the circle is a profinite closed subgroup of the circle, hence finite. The subgroup $K'_1=K_1\cap\ker\chi_X$ is open and has finite index in $K_1$. It is used below only to study the coefficient character; it does not replace the class quotient in the lift.
\end{enumerate}
For finite $h$ in the target group and $g\in\mathbb A^1$ put
\begin{equation}\label{o55:eq:summand}
 \Phi_{X,h,i}(g)=\mathcal D_{X,i}J\bigl(1,\omega_{S,T}(g,h)\Upsilon_X\bigr)\Big|_{Z=0}.
\end{equation}
Since $J(c,F)(Z)=S_F(cZ)$ and $\mathcal D_{X,i}$ is homogeneous of degree $J_p$, the algebraic quantity attached to this summand is $\mathcal D_{X,i}J(j_*,\omega_{S,T}(g,h)\Upsilon_X)|_{Z=0}=j_*^{J_p}\Phi_{X,h,i}(g)$.
The datum is \emph{admissible} if $c_X\Phi_{X,h,i}$ is invariant under right multiplication by $E^1$ and $K_1$ for all $h,i$; for a set $\mathcal C$ of representatives of $E^1\backslash\mathbb A^1/K_1$ the lift is then
\begin{equation}\label{o55:eq:lift}
 \psi_X(h)_i=\sum_{g\in\mathcal C}c_X(g)\,\Phi_{X,h,i}(g),
\qquad
 j_*^{J_p}\psi_X(h)_i=\sum_{g\in\mathcal C}c_X(g)\,\mathcal D_{X,i}J\bigl(j_*,\omega_{S,T}(g,h)\Upsilon_X\bigr)\Big|_{Z=0},
\end{equation}
which is independent of $\mathcal C$. This is the form of the class sum preceding \eqref{eq:cm-lift-conj}. The critical-pair constructor in Section~\ref{sec:kernel-norms} has exactly these data. The calculation here retains this fixed-frame normalization, rather than identifying arbitrary historical normalizations. The norm is $\langle A,A\rangle=\sum_{h\in\mathcal H}d_h^{-1}A(h)^*G_XA(h)$ with $A=j_*^{J_p}\psi_X$, where $\mathcal H$ is a set of target class representatives at the level of $X$ and $d_h$ the stabilizer orders.

Write $e_\eta$ for the permutation $\tau\mapsto\eta\circ\tau$ of $\Phi$; it preserves $\Phi$ because $\Phi$ consists of the embeddings extending the fixed embedding of $K$ (Section~\ref{sec:scales}) and $\eta$ fixes $K$. Let $\mathcal D^{e_\eta}$ denote $\mathcal D$ with the variables $Z_{\tau j}$ replaced by $Z_{e_\eta(\tau)j}$. The \emph{transported datum} $X^\eta$ has the same $C$, $Q$, inclusion matrices and target space; its twist is $\eta\circ\vartheta$, its derivatives are $\mathcal D_{X^\eta,i}=\mathcal D_{X,i}^{e_\eta}$, with Gram matrix $G_{X^\eta}=G_X$ in this indexing, its row lengths are $l_{e_\eta^{-1}\tau}$ at $\tau$, and its source coefficient is
\begin{equation}\label{o55:eq:transported-coefficient}
 c_{X^\eta}=w_X\chi_X^\eta,\qquad \chi_X^\eta\coloneqq(\eta\circ\chi_X)\,\mu_\eta^{\,n}.
\end{equation}
The differential pairing has rational coefficients and is invariant under a permutation of the variable blocks $(Z_{\tau j})_j$, so $G_X$ is also the Gram matrix of $(\mathcal D_{X,i}^{e_\eta})_i$.

\begin{lemma}\label{o55:lem:semicharacter}
Let $(\Lambda_1,t_1,A_1)$ be a marked lattice whose semicharacter is $\chi_1(\ell)=e^{\pi iR_1(\bar\omega\ell,\ell)}$ for $\ell\in\Lambda_1$, and let $(\Lambda_2,t_2,\eta(A_1))$ be the marked lattice of Theorem~\ref{f1:thm:theta-reciprocity}. Then $\chi_2(\ell')=e^{\pi iR_2(\bar\omega\ell',\ell')}$ for every $\ell'\in\Lambda_2$. In particular the semicharacter of $\theta_\eta$ on $\Lambda_\eta$ is $\ell\mapsto e^{\pi iR_{\Lambda_\eta}(\bar\omega\ell,\ell)}$.
\end{lemma}
\begin{proof}
Let $\ell'\in\Lambda_2$. Since $\varrho$ is a bijection of $\Q\Lambda_1/\Lambda_1$ onto $\Q\Lambda_2/\Lambda_2$ (Lemma~\ref{f1:lem:expansion}(4)), there is $\ell\in\Lambda_1$ with $\varrho(\ell/2+\Lambda_1)=\ell'/2+\Lambda_2$; by definition $\ell'$ is a $1$-lift of $\ell$. The point $0$ is a $1$-lift of $0$, and sums of lifts are lifts, so Theorem~\ref{f1:thm:theta-reciprocity}(1) gives $\eta(T_\ell\theta_1)=T_{\ell'}\theta_2$. For lattice points \eqref{f1:eq:theta-multiplier} gives
\[
 T_\ell\theta_1=\chi_1(\ell)\theta_1,\qquad T_{\ell'}\theta_2=\chi_2(\ell')\theta_2 .
\]
Since $\chi_1(\ell)=\pm1$ and $\eta(\theta_1)=\theta_2\ne0$ (Lemma~\ref{f1:lem:theta-transport}),
\[
 \chi_2(\ell')\theta_2=\eta\bigl(\chi_1(\ell)\theta_1\bigr)=\chi_1(\ell)\theta_2,
 \qquad\text{so}\qquad \chi_2(\ell')=\chi_1(\ell)=e^{\pi iR_1(\bar\omega\ell,\ell)} .
\]
The map $\varrho$ is $\mathcal O_K$-linear, so $\varrho(\bar\omega\ell/2+\Lambda_1)=\bar\omega\ell'/2+\Lambda_2$ and $\bar\omega\ell'$ is a $1$-lift of $\bar\omega\ell$. Theorem~\ref{f1:thm:theta-reciprocity}(2) with $N=1$, $u=\bar\omega\ell$, $u'=\ell$ gives $\eta(e^{\pi iR_1(\bar\omega\ell,\ell)})=e^{\pi iR_2(\bar\omega\ell',\ell')}$. The left side is $\pm1$ because $R_1$ is integral on $\Lambda_1$, hence fixed by $\eta$. This proves the identity. Lemma~\ref{lem:cm-multiplier} supplies the hypothesis for $(\Lambda,t,A_c)$, and Theorem~\ref{hyp:cm-reciprocity}(1) identifies $(\Lambda_\eta,t^{(\eta)},\eta(A_c))$ with $(\Lambda_2,t_2,\eta(A_c))$.
\end{proof}

\begin{proposition}\label{o55:prop:conjugate-product}
Let $S$ be the product \eqref{eq:cm-section-product} for a frame $(w_i,c_i)_{i\in I}$ and $0\ne\delta\in\mathcal O_K$, and let $S^\eta$ be the product formed with $\theta_\eta$, $G_{0,\eta}$ and $A^\eta_{ij}$ as in Theorem~\ref{hyp:cm-reciprocity}(3). There is exactly one vector $F'$ in the span of the finite vacuum translates with $S_{F'}=S^\eta$. If $S^\eta\ne0$, the finite translates of $F'$ span the space of finite vacuum translates.
\end{proposition}
\begin{proof}
Put $\mathscr L_\eta=(\mathfrak b_\eta\mathfrak a_0)^n$. For $\gamma\in\mathscr L_\eta$ and $a=r(\bar\delta\gamma)$, Theorem~\ref{hyp:cm-reciprocity}(3) gives
\[
 A^\eta_{ij}a\in\Lambda_\eta,\qquad
 \sum_{i,j}c_iH_{\Lambda_\eta}(A^\eta_{ij}Z,A^\eta_{ij}Z')=H(Z,Z').
\]
Lemma~\ref{o55:lem:semicharacter} gives the marked semicharacter on $\Lambda_\eta$, and $G_{0,\eta}=Y_\eta\theta_\eta^3$ has degree-three multiplier because $Y_\eta$ is periodic. The product calculation preceding \eqref{eq:cm-section-product}, with $\Lambda'=\Lambda_\eta$ and $A'_{ij}=A^\eta_{ij}$, therefore gives
\[
 S^\eta(Z+a)=e^{\pi iR(\bar\omega a,a)}e^{H(a,Z)+H(a,a)/2}S^\eta(Z)
 \qquad(a\in r(\bar\delta\mathscr L_\eta)).
\]
Choose an integral ideal $\mathfrak c$ with $\mathfrak b_\eta=\mathfrak c\bar{\mathfrak c}^{-1}$ as in the proof of Theorem~\ref{hyp:cm-reciprocity}, and put $m=\operatorname{Nm}\mathfrak c$ and $\delta'=m\delta$. Then $m\in\mathfrak c\subseteq\mathfrak b_\eta$, so
$\bar\delta'\mathscr L\subseteq\bar\delta\mathscr L_\eta\cap\mathscr L$.
Proposition~\ref{prop:finite-realization} applies on $r(\bar\delta'\mathscr L)$: it gives the unique vector $F'$ and, when $S^\eta\ne0$, the asserted spanning property.
\end{proof}

For the product defining $F_1$ all $e_{ij}=0$, so its conjugate product has value one at zero. By Proposition~\ref{o55:prop:conjugate-product} the vector $F'_1$ used in the definition of $L_\eta$ before Lemma~\ref{lem:cm-jet-conj} is a vector of the fixed representation $\mathscr S$, and $J(t_\eta,\,\cdot\,)$ in that definition is the jet of Section~\ref{sec:coherent-realization}, formed with the fixed functional $\mathcal T$. The map $L_\eta$ is therefore an $\eta$-semilinear bijection of the span of finite vacuum translates onto itself with
\begin{equation}\label{o55:eq:jet-identity}
 \eta\bigl(\mathcal DJ(j_*,F)|_{Z=0}\bigr)=t_\eta^{\deg\mathcal D}\,\mathcal D^{e_\eta}J(1,L_\eta F)|_{Z=0}
\end{equation}
for every derivative $\mathcal D$ with rational coefficients, homogeneous of degree $\deg\mathcal D$. Indeed $\eta$ maps $[Z^\gamma]J(j_*,F)$ to $[Z^{e_\eta(\gamma)}]J(t_\eta,L_\eta F)$, and $J(t,F)(Z)=S_F(tZ)$ gives $\mathcal D^{e_\eta}J(t,G)|_{Z=0}=t^{\deg\mathcal D}\mathcal D^{e_\eta}J(1,G)|_{Z=0}$.

\begin{lemma}\label{o55:lem:adjusted}
Let $v\in\mathbb A^1$ be the central norm-one idele of the proof of Lemma~\ref{lem:cm-jet-conj}, so that $b^\flat=vb$ is a unit at every finite place, and put $L^\flat_\eta=\omega_W(v)L_\eta$. Then, with no change of the theta functional, of the vacuum or of the lattice $L$:
\begin{enumerate}[label=(\roman*)]
 \item $L^\flat_\eta\rho^\flat(x)=\rho^\flat(b^\flat x)L^\flat_\eta$ for finite $x$, and $L^\flat_\eta V_0=a^0_\eta V_0$ with $a^0_\eta\ne0$;
 \item $L^\flat_\eta\omega_W(k)=m_\eta(k)\,\omega_W(k)L^\flat_\eta$ for finite $k$;
 \item $\omega_W(v)=\omega_{S,T}(v^{-1},1)$, so that $L_\eta=\omega_{S,T}(v,1)L^\flat_\eta$.
\end{enumerate}
The scalar $a^0_\eta$ depends only on $\eta$ and on the framed space $\operatorname{Hom}(S,T)$; it does not depend on $C$, $Q$, $\vartheta$, $c_X$ or the derivatives.
\end{lemma}
\begin{proof}
Assertions (i) and (ii) are the corrected covariance, fixed-line and signed finite-action identities of Lemma~\ref{lem:cm-jet-conj}, with the same $v,b^\flat,L^\flat_\eta$ and $a^0_\eta$; its proof keeps the original functional, vacuum and lattice fixed. For (iii), the scalar $v$ acts on $\operatorname{Hom}(S,T)$ by
\[
 Y\longmapsto vY=Yv=\iota(v^{-1},1)Y.
\]
Applying the homomorphism $\omega_W$ gives $\omega_W(v)=\omega_{S,T}(v^{-1},1)$ and then $L_\eta=\omega_{S,T}(v,1)L^\flat_\eta$. The construction in Lemma~\ref{lem:cm-jet-conj} uses the fixed product $F_1$, frame, period and vacuum, before $C,Q,\vartheta,c_X$ or the derivatives are chosen. This gives the asserted independence of $a^0_\eta$.
\end{proof}

\begin{lemma}\label{o55:lem:residue}
Let $g_b\in\mathbb A^1$ have component $\bigl((b^\flat_w)^{-1},b^\flat_w\bigr)$ at $(w,\bar w)$ for each $w\in C\cup Q$, and component $1$ elsewhere. For every rank-one lift datum $X$,
\[
 L^\flat_\eta\Upsilon_X=a^0_\eta\,\omega_{S,T}(g_b,1)\Upsilon_{X^\eta}.
\]
\end{lemma}
\begin{proof}
At a split place $w\in C\cup Q$ the computation following Lemma~\ref{lem:cm-jet-conj}, which uses only the covariance and vacuum identity of Lemma~\ref{o55:lem:adjusted}(i), gives $L^\flat_\eta(I_T\otimes V_0^{(w)})=a^0_\eta I_{b^\flat_wT}\otimes V_0^{(w)}$. The expansion of each local indicator into modulated vacua involves translations at distinct places, whose pairings vanish, so the same computation applied place by place to $\Upsilon_X$ gives one common scalar:
\[
 L^\flat_\eta\Upsilon_X=a^0_\eta\bigotimes_{w\in C}I_{b^\flat_wT_w}\otimes\bigotimes_{w\in Q}\sum_{T}\eta\bigl(\vartheta_w(T_{\rm top})\bigr)I_{b^\flat_wT}\otimes V_0^{(C\cup Q)}.
\]
The element $\iota(g_b,1)$ acts on the component of $\operatorname{Hom}(S,T)$ at $w$ by $Y_w\mapsto Y_w(g_b)_w^{-1}=b^\flat_wY_w$, a unit scalar with determinant $(b^\flat_w)^n$. Since $\upsilon$ is unramified (Lemma~\ref{lem:unramified-splitting}), \eqref{eq:cm-split-action} gives $\omega_{S,T}(g_b,1)f(Y)=f((b^\flat_w)^{-1}Y)$ at $w$, and $\omega_{S,T}(g_b,1)$ fixes the vacuum at the other places. Hence $\omega_{S,T}(g_b,1)I_T=I_{b^\flat_wT}$, and
\[
 \omega_{S,T}(g_b,1)\Psi_{\eta\circ\vartheta_w}=\sum_T(\eta\circ\vartheta_w)(T_{\rm top})I_{b^\flat_wT}.
\]
Comparison of the two displays gives the lemma.
\end{proof}

\begin{theorem}\label{o55:thm:transport}
Let $X$ be an admissible rank-one lift datum. The transported class sum is well-defined (its coefficient-kernel product is invariant under $E^1K_1$). If some original summand is nonzero, the transported coefficient is unitary by Lemma~\ref{o55:lem:values}, so $X^\eta$ is admissible. With $u_\eta=vg_b\in\mathbb A^1$,
\[
 \eta\bigl(j_*^{J_p}\psi_X(h)_i\bigr)=t_\eta^{J_p}\,a^0_\eta\,\chi_X^\eta(u_\eta)^{-1}\,m_\eta(h)\,\psi_{X^\eta}(h)_{i}
\]
for every finite $h$ and every $i$, where $\psi_{X^\eta}$ is the class sum \eqref{o55:eq:lift} of the datum $X^\eta$ and $m_\eta(h)=\mu_\eta(\det h)^{-1}$. The scalar $a^0_\eta$ is as in Lemma~\ref{o55:lem:adjusted}; the character factor has modulus one in the nonzero-summand case by Lemma~\ref{o55:lem:values}. In the all-zero case the pointwise identity in the proof makes the transported sum zero.
\end{theorem}
\begin{proof}
Fix $h,i$ and let $g\in\mathbb A^1$. Apply \eqref{o55:eq:jet-identity} with $\mathcal D=\mathcal D_{X,i}$ to $F=\omega_{S,T}(g,h)\Upsilon_X$, then Lemma~\ref{o55:lem:adjusted}(iii), (ii) and Lemma~\ref{o55:lem:residue}. All jets are evaluated at $Z=0$:
\begin{align*}
 \eta\bigl(j_*^{J_p}\Phi_{X,h,i}(g)\bigr)
 &=t_\eta^{J_p}\,\mathcal D_{X^\eta,i}J\bigl(1,\omega_{S,T}(v,1)L^\flat_\eta\,\omega_{S,T}(g,h)\Upsilon_X\bigr)\\
 &=t_\eta^{J_p}\,m_\eta(\iota(g,h))\,\mathcal D_{X^\eta,i}J\bigl(1,\omega_{S,T}(v,1)\,\omega_{S,T}(g,h)\,L^\flat_\eta\Upsilon_X\bigr)\\
 &=t_\eta^{J_p}\,a^0_\eta\,m_\eta(\iota(g,h))\,\mathcal D_{X^\eta,i}J\bigl(1,\omega_{S,T}(vgg_b,h)\Upsilon_{X^\eta}\bigr)\\
 &=t_\eta^{J_p}\,a^0_\eta\,m_\eta(\iota(g,h))\,\Phi_{X^\eta,h,i}(gu_\eta),
\end{align*}
where \eqref{o55:eq:iota} was used in the third line. Corollary~\ref{f1:cor:pair-transport}, applied to the source of rank one and the target of rank $n$, gives
\[
 m_\eta(\iota(g,h))=\mu_\eta(g)^n\mu_\eta(\det h)^{-1}=\mu_\eta(g)^n\,m_\eta(h).
\]
The rational weight $w_X$ is fixed by $\eta$, so with $\chi^\eta_X=(\eta\circ\chi_X)\mu_\eta^n$ we obtain the pointwise identity
\begin{equation}\label{o55:eq:pointwise}
 \eta\bigl(c_X(g)\,j_*^{J_p}\Phi_{X,h,i}(g)\bigr)=t_\eta^{J_p}\,a^0_\eta\,m_\eta(h)\,c_{X^\eta}(g)\,\Phi_{X^\eta,h,i}(gu_\eta)
 \qquad(g\in\mathbb A^1).
\end{equation}
\emph{Admissibility of $X^\eta$.} Let $\gamma\in E^1$ and $k\in K_1$. Admissibility of $X$ gives $c_X(g\gamma k)\Phi_{X,h,i}(g\gamma k)=c_X(g)\Phi_{X,h,i}(g)$; multiply by $j_*^{J_p}$, apply $\eta$ and use \eqref{o55:eq:pointwise} at $g$ and at $g\gamma k$. Since $t_\eta a^0_\eta m_\eta(h)\ne0$ this gives $c_{X^\eta}(g\gamma k)\Phi_{X^\eta,h,i}(g\gamma ku_\eta)=c_{X^\eta}(g)\Phi_{X^\eta,h,i}(gu_\eta)$ for all $g$. Replace $g$ by $gu_\eta^{-1}$ and divide by $\chi^\eta_X(u_\eta^{-1})$:
\[
 c_{X^\eta}(g\gamma k)\Phi_{X^\eta,h,i}(g\gamma k)=c_{X^\eta}(g)\Phi_{X^\eta,h,i}(g).
\]
\emph{Reindexing.} Sum \eqref{o55:eq:pointwise} over $g\in\mathcal C$. Since $c_{X^\eta}(g)=\chi^\eta_X(u_\eta)^{-1}c_{X^\eta}(gu_\eta)$ and $\mathcal Cu_\eta$ is again a set of representatives of $E^1\backslash\mathbb A^1/K_1$,
\[
 \sum_{g\in\mathcal C}c_{X^\eta}(g)\Phi_{X^\eta,h,i}(gu_\eta)
 =\chi^\eta_X(u_\eta)^{-1}\sum_{g'\in\mathcal Cu_\eta}c_{X^\eta}(g')\Phi_{X^\eta,h,i}(g')
 =\chi^\eta_X(u_\eta)^{-1}\,\psi_{X^\eta}(h)_i,
\]
the last equality by the admissibility just proved and \eqref{o55:eq:lift}. Since $\eta$ is additive, the left side of \eqref{o55:eq:pointwise} sums over $g\in\mathcal C$ to $\eta(j_*^{J_p}\psi_X(h)_i)$, and the theorem follows.
\end{proof}

The derivation uses neither a second theta functional nor a transported vacuum. The adjusted jet $J^\flat$ of Lemma~\ref{lem:cm-jet-conj} equals the prescribed jet composed with the source translation $\omega_{S,T}(v,1)$, and this translation is absorbed in the class representatives through $u_\eta$.

\begin{lemma}\label{o55:lem:values}
Let $\mathfrak W$ be the set of $x\in\overline\Q^\times\subset\C$ with $|\sigma(x)|^2\in\Q_{>0}$ independent of $\sigma\in\operatorname{Aut}(\C)$, and let $\mathbb T\subset\overline\Q$ be a field generated by elements of $\mathfrak W$. Then $c_0(\mathbb T)=\mathbb T$, and $c_0\circ\sigma=\sigma\circ c_0$ on $\mathbb T$ for every $\sigma\in\operatorname{Aut}(\C)$. In particular $(c_0\sigma c_0)(x)=\sigma(x)$ for $x\in\mathbb T$. If $X$ is admissible and some $\Phi_{X,h,i}(g)$ is nonzero, then every value of $\chi_X$ and of $\vartheta$ lies in $\mathfrak W$ with $|\sigma(\cdot)|=1$, and $|\chi^\eta_X|=1$.
\end{lemma}
\begin{proof}
Let $x\in\mathfrak W$ with $|\sigma(x)|^2=q_x$. Then $c_0(\sigma(x))=q_x/\sigma(x)=\sigma(q_x/x)$ for every $\sigma$. Fix a generating set $\{x_k\}\subseteq\mathfrak W$ of $\mathbb T$. For each $\sigma$ the field homomorphism $c_0\circ\sigma|_{\mathbb T}$ maps $x_k$ to $\sigma(q_{x_k}/x_k)\in\sigma(\mathbb T)$, so $c_0\sigma(\mathbb T)=\sigma(\mathbb T)$ and $\kappa_\sigma=\sigma^{-1}c_0\sigma$ is an automorphism of $\mathbb T$ with $\kappa_\sigma(x_k)=q_{x_k}/x_k$. A field automorphism is determined by its values on generators, so $\kappa_\sigma=\kappa_1=c_0|_{\mathbb T}$, which is the first assertion. For $x\in\mathbb T$, $c_0\sigma c_0(x)=c_0\sigma(c_0x)=c_0c_0\sigma(x)=\sigma(x)$.

The values of $\vartheta$ are roots of unity. Let $X$ be admissible with $\Phi_{X,h,i}(g_0)\ne0$ for some $g_0,h,i$. Let $\gamma\in E^1$ and put $k=\iota(\gamma,1)$, a rational point, and $F=\omega_{S,T}(g_0,h)\Upsilon_X$. On $\operatorname{Hom}(S,T)_\tau$ the inverse $k^{-1}=\iota(\gamma^{-1},1)$ is multiplication by $\tau(\gamma)$, so $\rho(Z)\omega_W(k)=\omega_W(k)\rho(\gamma Z)$ with $(\gamma Z)_{\tau j}=\tau(\gamma)Z_{\tau j}$. Write $\omega_W(k)=\omega_W(k_f)\omega_W(k_\infty)$. Theorem~\ref{hyp:cm-model}(iv), applied to the scalar $k_\infty^{-1}$, gives $\omega_W(k_\infty)^{-1}V_{0,\infty}=\epsilon(\gamma)V_{0,\infty}$ with $\epsilon(\gamma)=\prod_{\tau\in\Phi}\tau(\gamma)^{-n_\tau^-}$, where $n_\tau^-$ is the number of negative coordinates of $\operatorname{Hom}(S,T)_\tau$. Since $\mathcal T\circ\omega_W(k)=\mathcal T$ and $H(\gamma Z,\gamma Z)=H(Z,Z)$,
\[
 S_{\omega_W(k_f)F}(Z)=e^{H(Z,Z)/2}\mathcal T\bigl(\rho(Z)\omega_W(k)\omega_W(k_\infty)^{-1}F\bigr)=\epsilon(\gamma)\,S_F(\gamma Z).
\]
The derivative $\mathcal D_{X,i}$ is homogeneous of degree $l_\tau$ in the block $(Z_{\tau j})_j$, so $\Phi_{X,h,i}(g_0\gamma_f)=\lambda(\gamma)\Phi_{X,h,i}(g_0)$ with
\[
 \lambda(\gamma)=\epsilon(\gamma)\prod_{\tau\in\Phi}\tau(\gamma)^{l_\tau}=\prod_{\tau\in\Phi}\tau(\gamma)^{m_\tau},\qquad m_\tau=l_\tau-n_\tau^-\in\Z .
\]
Admissibility at $g_0$ gives $\chi_X(\gamma_f)=\lambda(\gamma)^{-1}$, and $|\sigma(\lambda(\gamma))|=1$ for every $\sigma$ because $\gamma\bar\gamma=1$ in the CM field $E$. The group $\mathbb A^1/E^1K'_1$ is finite of some order $N$, so for $g\in\mathbb A^1$ we have $g^N=\gamma_fk$ with $\gamma\in E^1$, $k\in K'_1$, and $\chi_X(g)^N=\lambda(\gamma)^{-1}$; hence $|\sigma(\chi_X(g))|=1$ for every $\sigma$. Finally $|\mu_\eta|=1$ by Corollary~\ref{f1:cor:source-transport}, and $|\eta(\chi_X(g))|=1$.
\end{proof}

\begin{theorem}\label{o55:thm:paired}
Let $X$ be an admissible rank-one lift datum, let $\eta\in\operatorname{Aut}(\C/K)$ and $\eta'=c_0\eta c_0$. Then $\eta'\in\operatorname{Aut}(\C/K)$, $e_{\eta'}=e_\eta$. If some summand is nonzero, then $X^{\eta'}=X^\eta$. If every summand vanishes, both transported lifts vanish. Consequently, in the nonzero-summand case,
\[
 \eta'\bigl(j_*^{J_p}\psi_X(h)_i\bigr)=t_{\eta'}^{J_p}a^0_{\eta'}\chi^\eta_X(u_{\eta'})^{-1}m_{\eta'}(h)\,\psi_{X^\eta}(h)_i,
\]
with the same target class points $\mathcal H$, the same stabilizer orders $d_h$ and the same rational Gram matrix $G_X$ as for $\eta$, and $\overline{m_{\eta'}(h)}\,m_\eta(h)=1$.
\end{theorem}
\begin{proof}
For $k\in K$, $\eta'(k)=c_0\eta(\bar k)=c_0(\bar k)=k$. Every embedding $\tau\in\Phi$ satisfies $c_0\circ\tau=\tau\circ c_E$, where $c_E$ is the complex conjugation of the CM field $E$, so
\[
 \eta'\circ\tau=c_0\circ\eta\circ\tau\circ c_E=(\eta\circ\tau)\circ c_E\circ c_E=\eta\circ\tau ,
\]
using $c_0\circ(\eta\circ\tau)=(\eta\circ\tau)\circ c_E$. Hence $e_{\eta'}=e_\eta$, and the derivatives of $X^{\eta'}$ and $X^\eta$ coincide. Corollary~\ref{f1:cor:source-transport} gives $\mu_{\eta'}=\mu_\eta$. If all original summands vanish, the pointwise identity \eqref{o55:eq:pointwise} shows that both transported lifts vanish; no equality of the two character data is asserted in that case. Otherwise Lemma~\ref{o55:lem:values} shows that the values of $\chi_X$ and $\vartheta$ generate a field $\mathbb T$ on which $\eta'=\eta$. Thus $\eta'\circ\chi_X=\eta\circ\chi_X$ and $\eta'\circ\vartheta=\eta\circ\vartheta$, so $\chi_X^{\eta'}=\chi_X^\eta$ and $X^{\eta'}=X^\eta$. Theorem~\ref{o55:thm:transport} for $\eta'$ is the displayed formula. The datum $X^\eta$ has the target space, level and class set of $X$, and its Gram matrix in the indexing $\mathcal D_{X^\eta,i}=\mathcal D_{X,i}^{e_\eta}$ is $G_X$. Finally $m_{\eta'}(h)=\mu_\eta(\det h)^{-1}$ and $|\mu_\eta|=1$ give $\overline{m_{\eta'}(h)}m_\eta(h)=|\mu_\eta(\det h)|^{-2}=1$.
\end{proof}

\begin{corollary}\label{o55:cor:rank-one-galois}
For the admissible rank-one datum above the coordinate transport has the form \eqref{eq:cm-lift-conj}, with $Y_\eta=\psi_{X^\eta}$, $u=u_\eta^{-1}$, $\chi_{Y_\eta}=\chi_X^\eta$ and the indices transported by $e_\eta$. For $\varphi=s^n(\bar\pi_Mj_*)^{J_p}\psi_X$, the norm satisfies
\[
 |\eta(\|\varphi\|^2)|
 =|\eta(|s|^{2n})|M^{J_p}\Omega_E^{-J_p}a_\eta\|Y_\eta\|^2,
 \qquad a_\eta=|a^0_\eta a^0_{\eta'}|.
\]
The constant is common for two data on the same fixed framed space $\operatorname{Hom}(S,T)$ with the same vacuum and period choices. This includes the main and empty-row pairs of the constructor in Section~\ref{sec:kernel-norms}. In particular no second rank constant is introduced by changing the twist level.
\end{corollary}
\begin{proof}
If all summands vanish the norm identity is zero on both sides by the pointwise transport. Otherwise Theorem~\ref{o55:thm:transport} is \eqref{eq:cm-lift-conj} with these identifications, and Theorem~\ref{o55:thm:paired} supplies the agreement of the class points, stabilizer orders, rational Gram matrix and conjugate data for $\eta'=c_0\eta c_0$. With $A=j_*^{J_p}\psi_X$ and $Y=\psi_{X^\eta}$, rationality of $G_X$ and $d_h$ gives
\begin{align*}
 \eta(\langle A,A\rangle)
 &=\sum_{h\in\mathcal H}\frac1{d_h}\sum_{i,j=1}^{d_X}(G_X)_{ij}\,\overline{\eta'(A(h)_i)}\,\eta(A(h)_j)\\
 &=\overline{t_{\eta'}}^{J_p}t_\eta^{J_p}\,\overline{a^0_{\eta'}}a^0_\eta\,
 \overline{\chi^\eta_X(u_{\eta'})^{-1}}\chi^\eta_X(u_\eta)^{-1}
 \sum_{h\in\mathcal H}\frac{\overline{m_{\eta'}(h)}m_\eta(h)}{d_h}\,Y(h)^*G_XY(h)\\
 &=\overline{t_{\eta'}}^{J_p}t_\eta^{J_p}\,\overline{a^0_{\eta'}}a^0_\eta\,
 \overline{\chi^\eta_X(u_{\eta'})^{-1}}\chi^\eta_X(u_\eta)^{-1}\,\langle Y,Y\rangle .
\end{align*}
Since $|t_{\eta'}||t_\eta|=\Omega_E^{-1}$ and $|\chi^\eta_X|=1$, the absolute value of this identity is $\Omega_E^{-J_p}a_\eta\|Y_\eta\|^2$. Multiplication by $|\eta(|s|^{2n})|M^{J_p}$ gives the norm identity for $\varphi=s^n(\bar\pi_Mj_*)^{J_p}\psi_X$.
\end{proof}

\begin{proposition}\label{o55:prop:critical-shape}
Suppose that $\chi_X(z/\bar z)=\lambda(z)\chi_{\rm fin}(z)^{-n}$ for every finite idele $z$ of $E$, where $\lambda$ is the finite part of a Hecke character of $E$ with infinity component $\prod_{\tau\in\Phi}z_\tau^{-a_\tau}\bar z_\tau^{-b_\tau}$, $a_\tau,b_\tau\in\Z$. Then $\chi_X^\eta(z/\bar z)=(\eta\circ\lambda)(z)\chi_{\rm fin}(z)^{-n}$, and $\eta\circ\lambda$ is the finite part of the Hecke character with infinity component $\prod_{\tau\in\Phi}z_\tau^{-a_{e_\eta^{-1}\tau}}\bar z_\tau^{-b_{e_\eta^{-1}\tau}}$.
\end{proposition}
\begin{proof}
By Theorem~\ref{hyp:cm-reciprocity}(4), $\mu_\eta(z/\bar z)=\eta(\chi_{\rm fin}(z))/\chi_{\rm fin}(z)$. Hence
\[
 \chi^\eta_X(z/\bar z)=\eta(\lambda(z))\,\eta(\chi_{\rm fin}(z))^{-n}\cdot\frac{\eta(\chi_{\rm fin}(z))^n}{\chi_{\rm fin}(z)^n}=(\eta\circ\lambda)(z)\chi_{\rm fin}(z)^{-n}.
\]
For $a\in E^\times$, triviality of the Hecke character on $E^\times$ gives $\lambda(a)=\prod_{\tau\in\Phi}\tau(a)^{a_\tau}\overline{\tau(a)}^{\,b_\tau}$, an element of the Galois CM field $E$. On $E$ the automorphism $\eta$ commutes with $c_0$, so
\[
 (\eta\circ\lambda)(a)=\prod_{\tau\in\Phi}(e_\eta\tau)(a)^{a_\tau}\,\overline{(e_\eta\tau)(a)}^{\,b_\tau}
 =\prod_{\tau\in\Phi}\tau(a)^{a_{e_\eta^{-1}\tau}}\,\overline{\tau(a)}^{\,b_{e_\eta^{-1}\tau}} .
\]
The character $\eta\circ\lambda$ is trivial on an open subgroup of $\widehat{\mathcal O}_E^\times$, and the displayed identity shows that its product with the stated infinity component is trivial on $E^\times$.
\end{proof}

\begin{proposition}[Algebraic character from an admissible datum]\label{astra:c1:prop:algebraic-character}
Suppose some summand of the admissible datum $X$ is nonzero. Let $m_\tau=l_\tau-n^-_\tau$ be as in Lemma~\ref{o55:lem:values}. Define on finite ideles of $E$
\[
 \lambda_X(z)=\chi_X(z/\bar z)\chi_{\rm fin}(z)^n.
\]
Then $\lambda_X$ is the finite part of an algebraic Hecke character with infinite part $\prod_{\tau\in\Phi}z_\tau^{m_\tau}\bar z_\tau^{-m_\tau-n}$. Its absolute value at a finite idele is $|z|_{\mathbb A_E}^{-n/2}$. Its finite conductor is supported over the places of $F$ at which the original norm-one coefficient is ramified. The formula in Proposition~\ref{o55:prop:critical-shape} therefore applies to this algebraic normalization. In even rank the conversion to a unitary character uses the integral power $|\cdot|^{n/2}$.
\end{proposition}
\begin{proof}
For $a\in E^\times$ use the rational source calculation in Lemma~\ref{o55:lem:values} with $\gamma=a/\bar a$ and Lemma~\ref{lem:unramified-splitting}:
\[
 \lambda_X(a)=\prod_{\tau\in\Phi}\tau(a)^{-m_\tau}\overline{\tau(a)}^{m_\tau+n}.
\]
This is the reciprocal of the stated infinite character, so their product is trivial on principal ideles. The coefficient is continuous and locally constant at finite places (its restriction to compact open subgroups has finite image). The unramified character $\chi_{\rm fin}$ introduces no conductor; at a finite place where $\chi_X$ is trivial on the norm-one units, the map $z\mapsto z/\bar z$ sends units into norm-one units. The modulus follows from $|\chi_X|=1$ and the definition of $\chi_{\rm fin}$. The last assertion follows from Proposition~\ref{o55:prop:critical-shape} and $n$ even.
\end{proof}

The intrinsic normalization also specifies which character enters the split-place norm calculation. For the following proposition use the positive definite pair in the definition of $X$, so that $n^-_\tau=0$. All absolute values of ideles have the product-formula normalization of Section~\ref{sec:kernel-norms}.

\begin{proposition}[Effective character and finite rank-one norm]\label{astra:a2:rank-one-local}
Let $n=2z\ge4$ and $l_\tau\ge0$. Write $c_\tau=l_\tau+z$. Let $\xi$ be a unitary Hecke character of $E$, trivial on $\mathbb A_F^\times$, with infinite component $\prod_{\tau\in\Phi}(z_\tau/\bar z_\tau)^{c_\tau}$. Assume it is unramified away from the split pairs $C\cup Q$, trivial on principal units at $C$, and restricts to $\vartheta_w^{-1}$ on the chosen units at $w\in Q$. Use the finite vector and derivatives of the datum $X$, and the source level of Lemma~\ref{lem:block-mass} (principal units at $C$, maximal norm-one units elsewhere). Define the source coefficient by
\[
 \chi_X(a/\bar a)=\xi_f(a)\upsilon_f(a)^{-n}\qquad(a\in\mathbb A_{E,f}^\times).
\]
This is well defined, unitary, and gives an admissible datum with any fixed rational class coefficient $w_X$. Conversely, for an admissible datum with a nonzero summand and this level, the unitary normalization of Proposition~\ref{astra:c1:prop:algebraic-character} gives precisely such a character, and its finite part satisfies
\[
 \xi_{X,f}(a)=\chi_X(a/\bar a)\upsilon_f(a)^n.
\]

Use probability measure on the maximal compact subgroup of the finite source line at each place, and the finite vacuum of norm one off $C\cup Q$. Put $\Upsilon_{X,v}$ for the local finite vector and
\[
 B_v=\int_{U(1)(F_v)}\chi_{X,v}(g)
       \langle\Upsilon_{X,v},\omega_{S,T}(g,1)\Upsilon_{X,v}\rangle\,dg.
\]
For $I_V$ the index of the target finite level, these integrals satisfy
\[
 I_V\prod_{v<\infty}B_v=
 \frac{L^{C\cup Q}(z,\xi_X)}{\zeta_F(n)}
 \prod_{w\in C}(q_w-1)^{-1}\operatorname{Nm}(Q)^{n-1}.
\]
The character in the partial $L$-function can be inverted without changing the value. These formulas determine the finite factors of Proposition~\ref{prop:rank-one-norm} for these explicit data, without an extra splitting-character sign assumption in the local calculation.
\end{proposition}
\begin{proof}
Local Hilbert 90, with units at almost all places, gives the indicated norm-one quotient of finite ideles, with kernel $\mathbb A_{F,f}^\times$. Since $\upsilon|_{\mathbb A_F^\times}=\eta_{E/F}$ and $n$ is even, the formula descends. For $\gamma=a/\bar a\in E^1$ with $a\in E^\times$, the product formula for the two Hecke characters gives
\[
 \xi_f(a)=\prod_\tau\tau(\gamma)^{-c_\tau},\qquad
 \upsilon_f(a)^n=\prod_\tau\tau(\gamma)^{-z},\qquad
 \chi_X(\gamma)=\prod_\tau\tau(\gamma)^{-l_\tau}.
\]
The rational covariance calculation in Lemma~\ref{o55:lem:values}, which is an identity before taking the nonzero summand, gives the inverse multiplier for every derivative. Thus the summand is invariant under rational source translations. At a split place write $g=(u,u^{-1})$ using the chosen component and identify the conjugate component by the finite frame. By \eqref{eq:cm-split-action}, on $L^2(E_w^n)$,
\[
 \chi_{X,v}(g)\omega_{S,T}(g,1)F(Y)
   =\xi_{X,w}(u)|u|_w^z F(uY).
\]
At $C$ the principal units preserve the inclusion residue; at $Q$ the units act by $\vartheta_w(u)$ on the vector. The chosen unit restrictions of $\xi$ give invariance of the product in each case. Away from these places the finite vacuum is fixed by the integral group. This proves admissibility. Conversely the rational and unit calculations, evaluated at a nonzero summand, force exactly these restrictions on the character of an admissible datum. Proposition~\ref{astra:c1:prop:algebraic-character} with $m_\tau=l_\tau$ gives the infinite type of $\lambda_X|\cdot|^z$; its restriction to the ideles of $F$ is trivial. Its finite part is $\xi_{X,f}$ as displayed.

At a split place outside $C\cup Q$ use $F=\one_{\mathcal O_w^n}$ and measure $\operatorname{vol}(\mathcal O_w^n)=1$. For $j=v_w(u)$ the overlap of the two indicator functions has measure $q_w^{-n\max(0,-j)}$. Multiplying by $|u|^z=q_w^{-zj}$ gives $q_w^{-z|j|}$. Integration over the norm-one source line is the sum over $j\in\Z$, since its unit group has volume one. Thus
\[
 B_v=\sum_{j\in\Z}\xi_{X,w}(\varpi_w)^j q_w^{-z|j|}
 =\frac{1-q_w^{-n}}{(1-\xi_{X,w}(\varpi_w)q_w^{-z})(1-\xi_{X,w}(\varpi_w)^{-1}q_w^{-z})}.
\]
At a nonsplit finite place the norm-one line is compact, the vacuum and the coefficient are invariant, and $B_v=1$. The extension is unramified, and $\xi_X$ is trivial on ideles of $F$, so the inert Euler factor of $L_E(z,\xi_X)$ cancels the corresponding factor of $\zeta_F(n)$.

At $C\cup Q$ every support column is primitive, so two points $Y,uY$ in the support imply $v_w(u)=0$. At $C$ the two inclusion residues coincide precisely for $u\equiv1\pmod{\mathfrak m_w}$, a subgroup of unit measure $1/(q_w-1)$. The squared norm of the residue indicator is $q_w^{-n}$. At $Q$ all units preserve the support and the character phase cancels, so the integral is the squared norm $1-q_w^{-1}$. Hence $B_v=q_w^{-n}/(q_w-1)$ at $C$ and $B_v=1-q_w^{-1}$ at $Q$. The target indices there are $q_w^n-1$ and $(q_w^n-1)/(q_w-1)$ respectively. Multiplying gives the factors $(1-q_w^{-n})/(q_w-1)$ and $q_w^{n-1}(1-q_w^{-n})$; the numerator factors restore the full denominator $\zeta_F(n)$. All products converge for $z>1$. Since $\xi_X^c=\xi_X^{-1}$, conjugation permutes the retained Euler factors and proves the assertion about inversion.
\end{proof}

\begin{corollary}[Real and class normalization]\label{astra:a2:rank-one-real}
For the datum of Proposition~\ref{astra:a2:rank-one-local}, suppose that the value coordinates are all the derivatives $\partial^\alpha$ with $|\alpha_\tau|=l_\tau$, the metric is the tensor of the one-row Weyl metrics \eqref{eq:one-row-weyl}, and the rational class coefficient is one. At $C$ there are chosen places of two distinct residue characteristics. Normalize the real unitary groups and the finite maximal compact groups to have volume one. Let $\Theta_\alpha$ be the scalar Haar-integrated theta lift with real unit Fock vector $e_\alpha$, finite vector $\Upsilon_X$, and source coefficient $\chi_X(g_f)\prod_\tau g_\tau^{l_\tau}$. Then the class-sum value norm is
\[
 \|\psi_X\|^2=I_V I_W^2\left(\prod_\tau l_\tau!\right)
        \sum_\alpha\int_{[U(T)]}|\Theta_\alpha(h)|^2\,dh,
 \qquad I_W=\prod_{w\in C}(q_w-1).
\]
For $z\ge2$ put $C_{S,T}=\operatorname{vol}[U(S)]\operatorname{vol}[U(T)]$. Then
\[
 \|\psi_X\|^2=\frac{C_{S,T}}{\zeta_F(n)}\prod_{w\in C}(q_w-1)
       \left(\prod_\tau l_\tau!\right)d_X
       L^{C\cup Q}(z,\xi_X)\operatorname{Nm}(Q)^{n-1}.
\]
\end{corollary}
\begin{proof}
In the scale-one coherent coordinates of Section~\ref{sec:coherent-realization}, the creation-operator expansion of the unit Gaussian has coefficient $Z^\alpha/\sqrt{\alpha!}$ at the unit Fock vector $e_\alpha$. Multiplying by $e^{H(Z,Z)/2}$ and differentiating at zero therefore gives $\sqrt{\alpha!}$ times evaluation on $e_\alpha$, where $\alpha!=\prod_{\tau,j}\alpha_{\tau j}!$. This differentiation holds in the Schwartz topology by the creation-operator formulas and hence under the continuous functional $\mathcal T$. On the source real line the vector transforms by $\prod_\tau g_\tau^{-l_\tau}$ (the positive case of \eqref{f1:eq:fock-k-action}); the stated infinite coefficient cancels it. The coefficient is automorphic by the rational identity for $\chi_X$ in Proposition~\ref{astra:a2:rank-one-local}.

The measure of the part of the source quotient represented by one finite level class is the reciprocal of the product of $I_W$ and the order of its rational stabilizer. The stabilizer is trivial by Lemma~\ref{lem:free-level}. This measure formula follows by taking the image of the real group times the finite compact subgroup in the quotient and dividing by the finite stabilizer. Thus the scalar class sum for the unit vector is $I_W\Theta_\alpha(h)$ at a finite representative $h$. It follows that the derivative coordinate equals $I_W\sqrt{\alpha!}\,\Theta_\alpha(h)$. By \eqref{eq:one-row-weyl}, the squared norm in the value metric is consequently
\[
 I_W^2\sum_\alpha\left(\prod_\tau\frac{l_\tau!}{\alpha_\tau!}\right)\alpha!|\Theta_\alpha(h)|^2
 =I_W^2\left(\prod_\tau l_\tau!\right)\sum_\alpha|\Theta_\alpha(h)|^2.
\]
The sum on the right is invariant under the real target group since the vectors $e_\alpha$ are an orthonormal basis of the fixed multidegree. It is invariant under the finite target level as well: the inclusion indicator is fixed at $C$, the top-coordinate character is multiplied by a unit scalar at the stabilizer of the dual line at $Q$, and the vacuum is fixed elsewhere. The measure of a target class is $1/(I_V d_h)$, with $d_h$ its stabilizer order. Summing over the target classes proves the first identity. For the second, apply Theorem~\ref{astra:c3:global-norm} with source form $1$, absorbing the stated unitary automorphic source coefficient in the pair action. Its real matrix coefficient is one, so the norm of each $\Theta_\alpha$ is $C_{S,T}\prod_{v<\infty}B_v$. Now apply Proposition~\ref{astra:a2:rank-one-local} and count the $d_X$ unit vectors.
\end{proof}

\begin{theorem}[Normalized convergent doubling]\label{astra:c3:global-norm}
Let $S,T$ be framed Hermitian spaces of ranks $r,n$ in the common model, with $n>2r$. Put $G=U(S)$, $H=U(T)$ and $v_H=\operatorname{vol}[H]$. Use the full pair action $\Omega(g,h)$, including the prescribed unitary automorphic determinant characters. Let $f$ be a Schwartz--Bruhat tensor with polynomial real Fock factors, and assume one of the following:
\begin{enumerate}[label=(\roman*)]
 \item $T$ is totally definite, and either $S$ is a definite line or at a chosen split place the finite Schr\"odinger factor of $f$ is supported on matrices of full column rank;
 \item $n=6r$, $T$ has arbitrary signature, and the finite factor has full-column-rank support at a chosen split place.
\end{enumerate}
Suppose
\[
 k(t)=\langle f,\Omega(t,1)f\rangle\in L^1(G(\mathbb A_F)).
\]
Let $y,y'$ be smooth automorphic source forms of the prescribed types, cuspidal or on a compact source quotient in case (i), and cuspidal in case (ii). Write
\[
 A_f y(h)=\int_{[G]}\mathcal T(\Omega(g,h)f)y(g)\,dg.
\]
Then in the original quotient measures and with conjugate-linear first argument,
\begin{equation}\label{astra:c3:eq:global-gram}
 \langle A_f y',A_f y\rangle_{[H]}
 =v_H\int_{G(\mathbb A_F)} k(t)\langle y',R(t)y\rangle_{[G]}\,dt.
\end{equation}
This applies to the explicit rank-one data of Proposition~\ref{astra:a2:rank-one-local}, and to the sharp polynomial data of the $r$ to $6r$ single lifts of Section~\ref{sec:chain-composition}, including the first triangular edge with arbitrary target signature. The identity concerns the original theta integral; it does not identify a projected target type or assert local nonvanishing of a projected harmonic vector.
\end{theorem}
\begin{proof}
We give the common normalization and unfolding, and verify the two Siegel--Weil ranges below. Let $\mathscr V=\operatorname{Hom}_E(S,T)$ with its underlying rational symplectic form and choose rational Schr\"odinger coordinates $X\oplus X^\vee$ over $F$. In the self-dual measures the rationally invariant distribution is $\theta_{\rm cl}(F)=\sum_{x\in X(F)}F(x)$. By uniqueness, our functional is $\epsilon\theta_{\rm cl}$ under the unitary identification. For clarity, the mean square of the lattice sum of $\rho(u,\xi)F$, integrated over the two additive adelic quotients with probability measures, is
\[
 \int_{X(\mathbb A_F)/X(F)}\sum_{x\in X(F)}|F(x+u)|^2\,du=\|F\|_2^2.
\]
Indeed, integration in $\xi$ kills all unequal rational indices. Self-duality and the rational quotient volume one give the last equality. The mean-square convention of Section~\ref{sec:coherent-realization} on the unit vacuum therefore gives $|\epsilon|=1$. No choice of its phase is required in the Gram identity.

In the doubled symplectic space $\mathscr V\oplus\mathscr V^-$ use the mixed Schr\"odinger realization given by the following transform of two vectors:
\[
 D_{f',f}(a)=\langle f',\rho(a)f\rangle,\qquad a=(u,\xi)\in X(\mathbb A_F)\oplus X^\vee(\mathbb A_F).
\]
In these coordinates this is the Fourier transform in the midpoint of
$\overline{f'(x-u/2)}f(x+u/2)$. The change from the two arguments to midpoint and difference has determinant of absolute value one. Fourier transformation is self-dual, so this is a unitary change of Schr\"odinger model, with $D_{f',f}(0)=\langle f',f\rangle$. The symmetric Heisenberg law gives the intertwining: the action of $(\rho(b_1),\rho(b_2))$ on the two vectors changes $a$ to $a+b_1-b_2$ and multiplies by the phase
\[
 \psi_F\bigl((-\langle b_2,a\rangle_{\rm sp}+\langle a-b_2,b_1\rangle_{\rm sp})/2\bigr),
\]
where $\langle\ ,\ \rangle_{\rm sp}$ denotes the alternating form. The diagonal subgroup acts by modulations. This identifies the rational diagonal polarization used in the doubled Weil model. Poisson summation in $\xi$, followed by the substitution $(x,u)\mapsto(x,x+u)$ in the rational sums, gives
\[
 \sum_{a\in\mathscr V(F)}D_{f',f}(a)
 =\overline{\theta_{\rm cl}(f')}\theta_{\rm cl}(f).
\]
The same formula holds with $\mathcal T$ in the product, by $|\epsilon|=1$.

For the diagonal target $h$ the two full pair character scalars cancel in $D$, and Heisenberg covariance gives $D(a)\mapsto D(h^{-1}a)$. This is exactly the target action in the doubled model of \cite[\S11.3]{GQT}. At a rational doubled source element $(\gamma,1)$, the two descriptions of its Weil action intertwine the same Heisenberg action and thus differ at most by a scalar. Both preserve the rational theta distribution, by the rational invariance in the common model and the preceding Poisson identity; since that distribution is nonzero, the scalar is one. The splitting characters are trivial on rational points. For the adelic source variables we do not make a second-factor character identification: we put the translated vectors $\Omega(g',1)f$ and $\Omega(g,1)f$ directly into $D$. This retains the determinant-character twist in the doubling isomorphism and avoids discarding it on adelic points.

In case (i), the target is anisotropic over $F$ and $s_0=(n-r)/2>r/2$, the absolute convergence range for the doubled source of dimension $2r$. The anisotropic Siegel--Weil formula of Gan, Qiu and Takeda \cite[Theorem 7.1, \S\S3.1, 11.3]{GQT}, with $d(r)=r$ in the unitary notation, has coefficient one for probability measure on the target quotient: the Tamagawa number divided by $[E:F]$ is one.

In case (ii), multiply the Hermitian form on $S\oplus S^-$ by a fixed purely imaginary element of $E$ to obtain the polarized skew-Hermitian space used in \cite[Theorem~2]{YamanaSWUnitary}. In that theorem take its $n=r$, $m=6r$, $D=E$ and $\delta=1$. If $w_T$ is the global Witt index of $T$, then
\[
 6r-w_T\ge3r>r,\qquad s_0=(6r-r)/2=5r/2>r/2.
\]
The theta integral and Eisenstein series are absolutely convergent, and the comparison coefficient is one. The comparison theorem applies to the original polynomial doubled Fock tensor. At source points $g',g$, evaluate that identity at the corresponding doubled-source element. By Heisenberg covariance and uniqueness, its mixed-model vector is $D_{\Omega(g',1)f,\Omega(g,1)f}$ up to one nonzero scalar; both the Eisenstein section and the theta integral are linear in this vector, so that scalar cancels. No polynomial-Fock assertion is required of the separately translated vectors. The splitting character has the prescribed restriction to $\mathbb A_F^\times$, as in the full-pair doubled model above. The fixed imaginary scalar and the corresponding self-dual coordinate change leave the doubled zero evaluation unchanged. For Schwartz majorants below we use only Weil's convergence criterion $6r-w_T>r$, not the polynomial-Fock comparison statement.

In both cases, returning from probability measure to the original target measure multiplies by $v_H$. The Siegel--Weil section is zero evaluation of the mixed-model vector, and the absolutely convergent Eisenstein sum is indexed by rational maximal isotropic $E$-subspaces $L\subset S\oplus S^-$. Write $Z_L$ for its zero-evaluation functional, transported from the diagonal by a rational isometry. It is invariant under the Heisenberg subgroup $T\otimes L$, the modulation subgroup at the diagonal. These statements use the rational polarization, not a change in a finite integral frame.

For a definite line every such $L$ is the graph of a unique element of $G(F)$ (with the sign of the graph fixed by the chosen diagonal). In higher rank write the columns of a basis of $L$ as $(K,K')$. If $K'$ is singular, there is a nonzero vector $(v,0)\in L$. At the chosen split place the conjugate-component vectors of $T\otimes(v,0)$ act by multiplication on the first matrix variable $Y$ by $\psi_w(\ell(Yv))$, where $\ell$ ranges over all linear forms on the target column space. Fixed nonzero factors from the trace pairing are absorbed into $\ell$. This follows from the split Heisenberg action: the source vector $v$ contracts the columns of $Y$, and the opposite split component is its full trace dual. The translated finite support still has full column rank, by the invertible source substitution in the split model. On that support $Yv\ne0$. Partition the compact support into finitely many clopen pieces on each of which some such phase is constant and unequal to one. Invariance of $Z_L$ under the indicated modulation annihilates every piece, hence the entire tensor. Therefore a surviving $L$ has $K'$ invertible. Its isotropy gives $(KK'^{-1})^*H_S(KK'^{-1})=H_S$, with $H_S$ the source Hermitian matrix, so it is a graph. Every graph occurs once. The calculation uses full column rank, not nonvanishing of any global period.

For a graph, the rational intertwining and the equality $D(0)=\langle f',f\rangle$ evaluate the term as $k(g'^{-1}\gamma g)$, after choosing the graph index $\gamma$ or its inverse. Thus
\[
 \int_{[H]}\overline{\mathcal T(\Omega(g',h)f)}\mathcal T(\Omega(g,h)f)\,dh
   =v_H\sum_{\gamma\in G(F)}k(g'^{-1}\gamma g).
\]
First restrict both source variables to compact sets. In case (i), compactness of the target quotient and continuity of the theta functions justify the mixed integral. In case (ii), put $D_{g',g}=D_{\Omega(g',1)f,\Omega(g,1)f}$. Compact metaplectic translates of the fixed polynomial-Gaussian data, and their mixed-model transforms above, have uniformly bounded polynomial degree and coefficients and Gaussian real parts uniformly bounded below by a positive definite form. The finite factors lie at a fixed finite stage. Hence there is a fixed nonnegative Schwartz function $M$ with $|D_{g',g}(a)|\le M(a)$: choose a polynomial times a slightly wider Gaussian at infinity and a fixed compact-support indicator at the finite places. Since the target acts by pullback,
\[
 \left|\sum_{a\in\mathscr V(F)}D_{g',g}(h^{-1}a)\right|
 \le\sum_{a\in\mathscr V(F)}M(h^{-1}a).
\]
Weil's convergence criterion makes the right-hand theta majorant integrable over $[H]$, so Fubini applies even when the target quotient is noncompact. The graph sum is absolutely integrable against their product, since quotient unfolding and Cauchy--Schwarz give
\begin{align*}
 &\int_{[G]^2}|y'(g')y(g)|\sum_{\gamma\in G(F)}|k(g'^{-1}\gamma g)|\,dg\,dg'\\
 &=\int_{G(\mathbb A_F)}|k(t)|\int_{[G]}|y'(x)y(xt)|\,dx\,dt
 \le\|k\|_1\|y'\|_2\|y\|_2.
\end{align*}
The same unfolding without absolute values proves \eqref{astra:c3:eq:global-gram}. In particular $A_f$ extends boundedly in $L^2$. For the prescribed cusp forms this extension equals the original integral. On source Siegel sets, with the target restricted to compact representatives, the Schwartz seminorms of a translated datum have polynomial growth: conjugation transports the position and derivative operators linearly by the symplectic matrix and its inverse, and the oscillator is unitary. Finite parts are in finitely many compact sets at the given levels. The continuous theta distribution thus has moderate growth. Rapid decay of smooth $K$-finite cuspidal forms on Siegel sets \cite{MillerSchmid} implies convergence of compact truncations to the original integral, uniformly on compact target sets. The bounded extension therefore agrees with the original theta integral on compact target sets, hence almost everywhere. For the definite line in case (i), the source quotient is already compact.

It remains to check the stated applications of $k\in L^1$. In rank one the real coefficient has modulus one; the absolute geometric sums of Proposition~\ref{astra:a2:rank-one-local} at the other places have convergent product because $z>1$. The finitely many sharp factors have compact support. For rank $r$ to $n=6r$, the same compact support at chosen and twist places and Proposition~\ref{o55:prop:spherical-local} give an absolutely convergent product of finite $L^1$ norms. At a real place $U(p,q)$ with $p+q=r$, a Cartan element has parameters $t_1,\ldots,t_{\min(p,q)}\ge0$. In each hyperbolic two-mode Fock block the normalized Gaussian generating kernel has vacuum coefficient of modulus $\operatorname{sech}t$ and quadratic exponent with coefficients of moduli $\tanh t$ and $\operatorname{sech}t$. These formulas follow by transporting the creation and annihilation operators through the $2$ by $2$ hyperbolic rotation: the intertwining differential equations for the generating kernel give the two diagonal-block coefficients by division of $\sinh t$ by $\cosh t$, and the mixed coefficient by division of $1$ by $\cosh t$. The unit-vacuum normalization, equivalently the determinant of the complex-linear block of the rotation, gives the stated vacuum coefficient. See also the Fock formulas in \cite{f1:KashiwaraVergne}. For fixed polynomials, their coefficients are finite derivatives of the generating kernel at zero. The differentiated quadratic factors are uniformly bounded, also after the two compact Cartan factors, since these preserve the finite-degree spaces. For either sign of a target coordinate the block is a two-mode boost or its inverse. Both have the same vacuum modulus $\operatorname{sech}t$ and bounded quadratic coefficients. Thus each source Cartan parameter contributes $n$ blocks independently of the signature of $T$, and the coefficient is bounded by $C_f\prod_\nu(\cosh t_\nu)^{-n}$. The Cartan density, for $p\ge q$, is proportional to
\[
 \prod_{\nu<\mu}\sinh^2(t_\nu-t_\mu)\sinh^2(t_\nu+t_\mu)
 \prod_\nu\sinh^{2(p-q)}(t_\nu)\sinh(2t_\nu),
\]
which is at most $C\exp(2(r-1)\sum_\nu t_\nu)$. Since $n=6r>2(r-1)$, the real coefficient is integrable. Compact places require no estimate. This completes the stated applications.
\end{proof}

The native rank-one pair fixes the sign in this convention. Its source character in the oscillator kernel is the inverse of the native $\texttt{charV}=\mu\upsilon_1^{n/2}$, while the definite source has $\texttt{charW}=1$. The norm-one splitting character has base change $\upsilon_1^{\rm bc}=\upsilon^2$. Consequently, in the raw-oscillator coordinates of Proposition~\ref{astra:a2:rank-one-local}, the finite source coefficient is
\[
 \chi_X(a/\bar a)=\mu(a/\bar a)^{-1}\upsilon_f(a)^{-n},\qquad
 \xi_{X,f}(a)=\mu(a/\bar a)^{-1}.
\]
In particular the inverse of the prescribed norm-one character, not an additional independent twist of the source form, supplies the effective character. This is the convention of the native \texttt{CharacterLift} and \texttt{pairWeil\_apply}. The same sign is used for the full higher-rank pair action in Section~\ref{sec:theta-chains}. The actual class weights, framed jets and measures of the named critical pairs are given by the constructor preceding Proposition~\ref{prop:rank-one-norm}.

Under Galois transport the algebraic finite character is $\lambda_{X^\eta}=\eta\circ\lambda_X$ by Proposition~\ref{o55:prop:critical-shape}. The factor $|a|^z$ is rational on finite ideles, so $\xi_{X^\eta,f}=\eta\circ\xi_{X,f}$. Its weight is permuted and its local unit restrictions are transported. The preceding finite norm calculation consequently applies to both data without changing any local masses or levels. The critical-pair constructor keeps the same levels, weights and frame. Theorem~\ref{astra:c3:global-norm} and Corollary~\ref{astra:a2:rank-one-real} supply the normalized global norm, real highest-vector factor and class-sum conversion for the indicated value coordinates.

For the untwisted conjugate-norm comparison in Section~\ref{sec:signed-hecke}, exact identification of the character in the retained Euler product is unnecessary if the two fixed-frame data and the other norm factors have been identified. Indeed, for any unitary character at real $z\ge2$,
\[
 \zeta_E(z)^{-1}\le |L^S(z,\xi)|\le\zeta_E(z),\qquad
 \zeta_E(z)\le\zeta(z)^{[E:\Q]}.
\]
Each retained Euler factor is between $(1+q_w^{-z})^{-1}$ and $(1-q_w^{-z})^{-1}$ in absolute value. Thus replacing one such Euler factor product by another costs at most $4f\log\zeta(2)$ in a logarithmic ratio. This is only an archimedean comparison of absolutely convergent values; it does not replace the exact Euler insertion law used in Proposition~\ref{prop:twist-measure}, nor address the boundary value $z=1$.
\endgroup
\endgroup

\begin{proposition}[Paired class coordinates]\label{hyp:cm-paired-transport}
For the standard framed critical-pair lifts of Section~\ref{sec:kernel-norms}, including both the main and empty-row pairs at the same rank $n=2z\ge4$, the transported data satisfy \eqref{eq:cm-lift-conj}. The adjusted jet of Lemma~\ref{lem:cm-jet-conj} is absorbed by the source translation, using the original theta functional and vacuum. For $\eta\in\operatorname{Aut}(\C/K)$ and $\eta'=c_0\eta c_0$, the two transported lifts have the same data after the CM-index permutation, with the original target classes, stabilizer weights and permuted rational Weyl Gram matrix. The vacuum scalar is common for the two critical-pair constructions at fixed rank. The transported datum again has the rank-one critical-pair shape and satisfies Proposition~\ref{prop:rank-one-norm} with permuted row lengths and transported effective character.
\end{proposition}
\begin{proof}
The explicit constructor preceding Proposition~\ref{prop:rank-one-norm} identifies the original datum with $X$ of Section~\ref{o55:sec:paired-class}. This includes the source and target levels, the source coefficient, the scale-one derivatives and the rational value norm, also when $l_\tau=0$ at all $\tau$. The partial Euler product in Proposition~\ref{prop:rank-one-norm} is strictly positive: its paired split factors and inert factors are positive, and it converges absolutely at $z>1$. Thus the class sum is nonzero and at least one of its summands is nonzero.

Theorem~\ref{o55:thm:transport} gives \eqref{eq:cm-lift-conj} with $Y_\eta=\psi_{X^\eta}$ and $u=u_\eta^{-1}$. In this proof the central adjustment is multiplication by the source scalar, not a new frame. Theorem~\ref{o55:thm:paired} gives equality of the two transported data, including the rational Gram matrix and class weights. The vacuum scalar of the fixed-model transport depends on the framed space and fixed theta choices. All of these were chosen once for $(E,E^n)$ and are unchanged for the empty-row datum and for any tame twist at this rank.

To check the final assertion, put $\lambda_X(a)=\chi_X(a/\bar a)\chi_{\rm fin}(a)^n$. By Propositions~\ref{o55:prop:critical-shape} and~\ref{astra:c1:prop:algebraic-character}, $\lambda_{X^\eta}=\eta\circ\lambda_X$. The finite idele norm $|a|^z$ is rational, so the unitary normalization gives
\[
 \xi_{X^\eta,f}(a)=\eta\bigl(\xi_{X,f}(a)\bigr),\qquad
 \chi_X^\eta(a/\bar a)=\xi_{X^\eta,f}(a)\upsilon_f(a)^{-n}.
\]
The new infinite type has the exponents $c_{e_\eta^{-1}\tau}$; it is anticyclotomic, and it is unitary by the unitary coefficient and splitting character in Proposition~\ref{astra:a2:rank-one-local}. Its local restrictions are unramified off $C\cup Q_\vartheta$, trivial on the same principal units at $C$, and $(\eta\circ\vartheta_w)^{-1}$ at $Q_\vartheta$. The conductor condition follows from the character formula itself. The finite indicators and the target level are unchanged, with the residue character conjugated. Thus the transported data satisfy that proposition with the permuted degrees and the same value metric of Corollary~\ref{astra:a2:rank-one-real}. This proves the norm formula for the transported critical datum. The argument needs no equality between the conjugate elliptic lattices and no identification of a $z=1$ period with a convergent norm.
\end{proof}

\begin{theorem}\label{thm:rank-one-galois}
For the standard framed critical-pair lifts of Proposition~\ref{hyp:cm-paired-transport}, for each $\eta\in\operatorname{Aut}(\C)$ and rank $n=2z\ge4$ there is a positive constant $a_\eta$, independent of the critical pair, such that
\[
 |\eta(\|\varphi\|^2)|=|\eta(|s|^{2n})|M^{J_p}\Omega_E^{-J_p}a_\eta\|Y_\eta\|^2.
\]
If $s$ belongs to a CM field then $|\eta(|s|^{2n})|=|\eta(s)|^{2n}$.
\end{theorem}
\begin{proof}
Suppose first that $\eta$ fixes $K$. Proposition~\ref{hyp:cm-paired-transport} identifies the critical-pair constructor with the admissible datum of Corollary~\ref{o55:cor:rank-one-galois}, including its target classes, stabilizer weights and rational Weyl Gram matrix. Since
\[
 \varphi=s^n(\bar\pi_Mj_*)^{J_p}\psi_X,
 \qquad \|\varphi\|^2=|s|^{2n}M^{J_p}\langle j_*^{J_p}\psi_X,j_*^{J_p}\psi_X\rangle,
\]
that corollary gives the asserted identity with $a_\eta=|a_\eta^0a_{c_0\eta c_0}^0|$. Its fixed-model comparison proves that this positive constant is common to the critical pairs at the same rank.

If $\eta$ acts nontrivially on $K$, put $\eta_0=\eta c_0$. Then $\eta_0$ fixes $K$, while $c_0$ fixes both $\|\varphi\|^2$ and $|s|^{2n}$. Consequently
\[
 \eta(\|\varphi\|^2)=\eta_0(\|\varphi\|^2),\qquad
 \eta(|s|^{2n})=\eta_0(|s|^{2n}).
\]
Use the result for $\eta_0$, taking $a_\eta=a_{\eta_0}$ and $Y_\eta=Y_{\eta_0}$ for this norm comparison. Finally, if $s$ lies in a CM field then $\eta(\bar s)=\overline{\eta(s)}$ for every $\eta$, and hence
\[
 |\eta(|s|^{2n})|=|\eta((s\bar s)^n)|=|\eta(s)|^{2n}.
\]
\end{proof}

\begin{corollary}[The untwisted main-to-flat norm comparison]\label{astra:c4:main-flat-height}
Let $p=(\nu,z)$ be a critical pair and choose the empty-row reference $q=(\upsilon_1^{-z},z)$ at the same rank $n=2z\ge4$, both with the chosen places $C$ and no auxiliary twist places. The full pair source character of the reference is one. Write $I_{\rm flat}=G_{\rm ch}M^{8fz}\|\varphi_q\|^2$, where $G_{\rm ch}=\prod_{w\in C}|\operatorname{GL}_{rt_0}(k_w)|$. Then $H=I_{\rm flat}/\|\varphi_p\|^2$ is nonzero, and for every $\sigma\in\operatorname{Aut}(\C)$,
\[
 \log|\sigma H|\le \log G_{\rm ch}+8fz\log M+4f\log\zeta(2)
     -\sum_{\tau\in\Phi}s_\infty(l_\tau)-\log d_X.
\]
In the standing arithmetic data with $z\le r$ and $l_\tau\ge\kappa_\tau$, the reference satisfies $I_{\rm flat}\in\mathcal O_\iota$ at every finite embedding $\iota$. For sufficiently large $x$,
\[
 \log|\sigma H|\le\beta_*-J,\qquad \beta_*=faL^3/(mk).
\]
Thus $H$ is a single multiplier for the signed height bound $\beta_*-J$ of $\|\varphi_p\|^2$, with zero finite error in the height convention of \eqref{eq:height-definition}.
\end{corollary}
\begin{proof}
The two norms are nonzero by Proposition~\ref{prop:rank-one-norm}. For the empty-row reference, Proposition~\ref{astra:c5:point-kernel} below applies with $Q=\varnothing$ and $J_p=0$; its proof does not use the height comparison. Thus $M^{4fz}\varphi_q$ is integral at every embedding, by summing the integral point kernels over the source classes. The target stabilizer order divides $G_{\rm ch}$ by the reduction argument in Theorem~\ref{astra:c5:measure}. Lemma~\ref{lem:paired-definite} applied to the two conjugate embeddings therefore proves $I_{\rm flat}\in\mathcal O_\iota$ for every $\iota$.

Apply Theorem~\ref{thm:rank-one-galois} to both, using the same fixed framed space, vacuum scale and chosen places. For an automorphism not fixing $K$ use its composition with $c_0$, since both original norms are real. The common factors $|\sigma(|s|^{2n})|$, $a_\sigma$, the group volumes, $\zeta_F(n)^{-1}$ and $\prod_{w\in C}(q_w-1)$ cancel. The transported row degrees of the main pair are a permutation of the original degrees; for the empty-row pair all degrees vanish and the value dimension is one. By Proposition~\ref{hyp:cm-paired-transport} and the rank-one norm formula the quotient is therefore exactly
\[
 |\sigma H|=\frac{G_{\rm ch}M^{8fz}}{d_X\prod_\tau l_\tau!}
    \left(\frac{M}{\Omega_E}\right)^{-J_p}
    \frac{|L^C(z,\xi_{q,\sigma})|}{|L^C(z,\xi_{p,\sigma})|},
\]
where the two characters are the transported effective unitary characters. Since $z\ge2$, absolute convergence of the Euler products gives $\zeta_E(z)^{-1}\le|L^C(z,\xi)|\le\zeta_E(z)\le\zeta(2)^{2f}$. Also $\Omega_E=\Omega$ in the standing arithmetic data. Taking logarithms gives the first bound.

For the standing parameters, $\sum_{w\in C}\log q_w\le2f\log M$ by complete splitting, so $\log G_{\rm ch}\le2f(rt_0)^2\log M$. These terms and $8fz\log M+4f\log\zeta(2)$ are polynomially bounded in $x$ for $z\le r$. By the parameter bounds, $a=xb$, with $\log b$ growing as a positive power of $x$, and $m,k$ polynomially bounded; hence their sum is at most $\beta_*$ for large $x$. Finally $M/\Omega>1$ for large $x$, so $s_\infty(l_\tau)\ge s_\infty(\kappa_\tau)$ and $d_X\ge1$. This yields the second bound. No estimate of a signed $z=1$ period enters this comparison.
\end{proof}

For the character measures in Section~\ref{sec:twist-measures}, fix a critical pair $p=(\nu,z)$ with $z\ge2$ and put $n=2z$. Keep the notation $J_p=\sum_{\tau\in\Phi}l_\tau$ of Proposition~\ref{prop:rank-one-norm}. A modulus $Q$ in this paragraph is a finite family of additional split places, disjoint from the chosen places $C$ and from their conjugates; it need not be the exact conductor of the character. Write $N_Q=\prod_{w\in Q}q_w$. All levels, including the target class representatives, are fixed at this modulus, even for an imprimitive character. Put
\[
 D_0=M^{2fn},\qquad D_p=D_0(Md)^{J_p}.
\]
Let $F_Q^{\rm id}$ be the finite vector with the inclusion-column indicator at $C$, the indicator $Y_1=1$ modulo $w$ at $w\in Q$ (the remaining entries are free in the residue field), and the unit vacuum at the other places. The finite block is supported on integral columns. Let $\chi_p=(\nu\upsilon_1^z)_f^{-1}$ be the source coefficient with no auxiliary twist. For finite points $g,h$ of the line and the target, respectively, define the value vector
\[
 K_Q(g,h)_\alpha=\chi_p(g)\,\partial^\alpha
 J(\bar\pi_M j_*,\omega_W(k(g,h))s^n F_Q^{\rm id})(0),
 \qquad |\alpha_\tau|=l_\tau\quad(\tau\in\Phi).
\]
Here $k(g,h)$ denotes the Hom action $Y\mapsto hYg^{-1}$ of Theorem~\ref{hyp:cm-model}. The determinant exponent of this value representation is zero. In particular, the same point kernel is used at each modulus; the datum changes only by the specified identity block at its additional places.

\begin{proposition}[Integral critical-pair point kernel]\label{astra:c5:point-kernel}
For the critical data above, the coordinates of $K_Q(g,h)$ are algebraic. At every finite embedding $\iota_\ell$ above $\ell\nmid N_Q$, the vector $D_pK_Q(g,h)$ is integral in the transported target Weyl lattice of \eqref{eq:transported-value}. This holds for all $g,h$ and the same $D_p$ at every $Q$.
\end{proposition}
\begin{proof}
At a split place in $C$, Fourier inversion of an inclusion-column indicator is the sum of its additive residue characters divided by $q_w^n$. The characters multiply the unit vacuum, so the corresponding vectors are Heisenberg translates of it, with denominator dividing the chosen prime ideal in the dual factor. At $w\in Q$ the same calculation for the condition $Y_1=1$ has denominator $q_w$ and translates in the dual residue lattice. Thus the Fourier coefficients are integral at $\iota_\ell$ after multiplication by $D_0$: complete splitting gives $\prod_{w\in C}q_w^n\mid M^{2fn}$, and $\ell\nmid N_Q$. The translation vectors, in the fixed Hom frame, become integral above $\ell$ after multiplication by the rational integer $M$. This is the inverse of the modulating-character expansion \eqref{eq:cm-indicators}; using $M$ rather than a single polarization's denominator gives the assertion at both conjugate embeddings. The tensor product of these finite inversions has the same property. In particular $D_0s^n F_Q^{\rm id}$ belongs to the integral span of translates of $s^nV_0$ with translation denominator $\delta=M$ in Theorem~\ref{hyp:cm-product}.

Suppose first that $g,h$ and their inverses are integral at every place over $\ell$. Their Hom action $k=k(g,h)$ preserves the finite lattice there. Formula~\eqref{eq:cm-vac-action}, applied after moving a Heisenberg translation across $\omega_W(k)$, preserves the above integral span: $I_k$ is prime to $\ell$, the factors of $\Delta_f(k)$ are $\ell$-units by Lemma~\ref{lem:unramified-splitting} and the split and nonsplit formulas of Section~\ref{f1:sec:common-model-proof}, and all central Heisenberg phases are roots of unity. Indeed, at places above $\ell$ the lattice index is one and the unramified character is trivial on units; at the other places the character valuation is zero by the formula for $\chi_{\rm fin}$ in that lemma. Both the old translations and the extra translations $kx$ in the vacuum sum therefore still have denominator dividing $M$ above $\ell$.

The coefficient $\chi_p(g)$ is an $\ell$-unit in this case. To check this for a possibly nonintegral idele away from $\ell$, let $K^{\max}_1$ be the full finite integral level of the norm-one torus. Its quotient by the rational points and $K^{\max}_1$ is finite, by the compact class argument in Section~\ref{sec:hermitian-lattices}. For some positive integer $a$, write $g^a=\gamma k_1$ with $\gamma\in E^1$ and $k_1\in K^{\max}_1$. The restriction of $\chi_p$ to $K^{\max}_1$ has finite image. On a rational point the full character identity gives $\chi_p(\gamma)=\prod_{\tau\in\Phi}\tau(\gamma)^{-l_\tau}$. Since $g$ and $k_1$ are integral units above $\ell$, so is $\gamma$. Thus $|\chi_p(g)^a|_{\iota_\ell}=1$. Apply the derivative estimate \eqref{eq:cm-general-derivative} to each integral monomial of degree $J_p$, at $c=\bar\pi_M$, with $\delta=M$. Because $\bar\pi_M$ is integral,
\[
 |D_0 K_Q(g,h)_\alpha|_{\iota_\ell}
 \le |\bar\pi_M/(Md)|_{\iota_\ell}^{J_p}
 \le |Md|_{\iota_\ell}^{-J_p}.
\]
It follows that $D_pK_Q(g,h)$ has integral coordinates. The inverse target frame action in \eqref{eq:transported-value} is an integral Weyl matrix at such $h$.

For general $g,h$, choose rational unitary points $\gamma,\epsilon$ such that $g'=\gamma g$ and $h'=\epsilon h$ and their inverses are integral above $\ell$. Weak approximation for each unitary group follows from the Cayley parametrization of the open dense set with no eigenvalue $-1$ by skew-Hermitian matrices, using weak approximation in that vector space. Thus the same rational points work independently of the embedding above $\ell$. The rational invariance of $\mathcal T$ and covariance of $\rho$ give the substitution $Z_\tau\mapsto\tau(\epsilon)^{-1}Z_\tau\tau(\gamma)$ in the jet, since the real action on the positive definite Hom vacuum is trivial. More explicitly, for the rational Hom action $k_0$, write $\omega_W(k_{0,f})=\omega_W(k_0)\omega_W(k_{0,\infty})^{-1}$ in the coherent evaluation; the latter inverse fixes the vacuum and the rational action fixes $\mathcal T$. Moving it to the left of $\rho(Z)$ replaces $Z$ by $k_0^{-1}Z$ without changing the Gaussian factor. The ordinary derivative chain rule and $\tau(\epsilon)^{-1}=\overline{\tau(\epsilon)}^{\mathsf T}$ therefore give
\[
 K_Q(\gamma g,\epsilon h)=R((\tau(\bar\epsilon))_{\tau\in\Phi})K_Q(g,h).
\]
The factor $\prod_{\tau\in\Phi}\tau(\gamma)^{l_\tau}$ of the derivative cancels $\chi_p(\gamma)$. The displayed $R$ is precisely the one-row representation of \eqref{eq:form-equivariance}. In transported coordinates the two factors cancel again:
\begin{align*}
 R(A_{\iota_\ell}(h'^{-1}))\iota_\ell(K_Q(g',h'))
 &=R(A_{\iota_\ell}(h^{-1}\epsilon^{-1}))
 R(A_{\iota_\ell}(\epsilon))\iota_\ell(K_Q(g,h))\\
 &=R(A_{\iota_\ell}(h^{-1}))\iota_\ell(K_Q(g,h)).
\end{align*}
This proves integrality. For algebraicity, fix one $\ell\nmid N_Q$ and the same rational $\gamma,\epsilon$ at that prime. The preceding coordinate bound at $g',h'$ holds for every field isomorphism above $\ell$. The finite algebraicity criterion (Lemma~\ref{lem:finite-algebraicity}) makes each such complex coordinate algebraic. The rational Weyl transformation has algebraic coefficients and is invertible, so the original coordinates are algebraic as well.
\end{proof}

\begin{theorem}[Integral twist measure in the convergent range]\label{astra:c5:measure}
Let $p=(\nu,z)$ be a prescribed critical pair with $2\le z\le r$ and $2z\le rt_0$. For every tame auxiliary modulus $Q$ and character $\vartheta$ at that modulus define
\[
 F_{p,Q}(\vartheta)=G_{\rm ch}D_p^2N_Q^{-(2z-1)}\|\varphi_\vartheta\|^2,
 \qquad G_{\rm ch}=\prod_{w\in C}|\operatorname{GL}_{rt_0}(k_w)|.
\]
Then $F_{p,Q}$ is a finite character sum with algebraic coefficients integral at every embedding above every $\ell\nmid N_Q$. Also $F_{p,\varnothing}(1)>0$. For a character inflated to $Q\cup\{v\}$, writing $a_v=(\nu\vartheta)(\varpi_v/\bar\varpi_v)$ for the insertion convention, one has
\[
 F_{p,Q\cup\{v\}}(\vartheta)
 =F_{p,Q}(\vartheta)(1-a_vq_v^{-z})(1-a_v^{-1}q_v^{-z}).
\]
For an exact modulus $Q$, the ratio to $F_{p,\varnothing}(1)$ is the absolute ratio of partial $L$-values in Section~\ref{sec:twist-measures}. The same statements hold for the imprimitive data at a fixed modulus, with the Euler factors at the declared auxiliary places still omitted.
\end{theorem}
\begin{proof}
Choose once at $Q$ a set $\mathcal C$ of representatives for the source classes at the principal level at $C$. This level is maximal at $Q$ and its stabilizers are trivial. For each $A=(A_w)_{w\in Q}\in\prod_{w\in Q}k_w^\times$, choose an integral norm-one idele $t_A$ whose component at $w$ reduces to $A_w^{-1}$ and is one away from $Q\cup\bar Q$. The opposite component is fixed by the norm-one condition. The full pair operator at $t_A$ translates the identity block to the block with first entry $A_w$, multiplying by $\vartheta_w(A_w)$ at each $w$: the base coefficient is unramified at $w$, the oscillator on an integral split scalar is the change of variable $Y\mapsto Yt_A$, and the inverse source character supplies $\vartheta(t_A)^{-1}$. Summing over $A$ gives exactly the finite datum with first-entry character, including for a trivial character at a retained place. This is the rank-one finite expansion of the actual block datum; no additive or multiplicative averaging is used in this step.

For every $g\in\mathcal C$, multiplicativity of the full pair action gives its action on each summand as the full pair action at $gt_A$. Absorb the base source character into $K_Q$ and write $\mathcal A_Q=\mathcal C\times\prod_{w\in Q}k_w^\times$. For $a=(g,A)\in\mathcal A_Q$ put $u_a=(gt_A)^{-1}$ and $K_a(h)=D_pK_Q(gt_A,h)$. By the class-sum definition of $\psi_\vartheta$ and the homogeneity of the derivative scale,
\[
 D_p\varphi_\vartheta(h)=\sum_{a\in\mathcal A_Q}\vartheta(u_a)K_a(h).
\]
In particular $K_a(h)$ is independent of the auxiliary character. The indices $g$ do not need to be refined to a smaller source level to obtain this formula. Since the character is automorphic of weight zero and factors through the prescribed tame level, its value at $u_a$ depends only on the corresponding norm-one class at that level.

Let $\mathcal H_Q$ be representatives of the target classes at the fixed target level for $Q$, and let $d_h$ be their stabilizer orders. Reduction at the chosen places gives an injection of each stabilizer into $\prod_{w\in C}\operatorname{GL}_n(k_w)$: the kernel is a finite group with principal congruence conditions at two different rational residue characteristics, so is trivial by Lemma~\ref{lem:free-level}. The block inclusion into $\operatorname{GL}_{rt_0}(k_w)$ proves $d_h\mid G_{\rm ch}$. Let $G_X$ be the rational Gram matrix of the actual one-row Weyl lattice. For any $\ell\nmid N_Q$, Proposition~\ref{astra:c5:point-kernel} gives integrality of $K_a(h)$ at the two embeddings $\bar\iota_\ell,\iota_\ell$, and Lemma~\ref{lem:paired-definite} gives $|K_a(h)^*G_XK_b(h)|_{\iota_\ell}\le1$. The latter calculation does not require the individual $K_a$ to transform by the level character of $\varphi_\vartheta$: it is a calculation on two values at the same representative $h$.

Expansion of the squared norm now gives
\begin{align*}
 F_{p,Q}(\vartheta)&=\sum_{a,b\in\mathcal A_Q} c_{a,b}\vartheta(u_a^{-1}u_b),\\
 c_{a,b}&=\frac{1}{N_Q^{2z-1}}\sum_{h\in\mathcal H_Q}
             \frac{G_{\rm ch}}{d_h}K_a(h)^*G_XK_b(h).
\end{align*}
The preceding bounds give $c_{a,b}\in\overline\Q$ and $|c_{a,b}|_{\iota_\ell}\le1$ at all the stated embeddings, with no choice of a denominator depending on the character or on $\ell$.

Finally Proposition~\ref{prop:rank-one-norm} gives $F_{p,Q}(\vartheta)=A_p L^{C\cup Q}(z,(\nu\vartheta)^{-1})$ with a single positive constant
\[
 A_p=\frac{G_{\rm ch}D_p^2|s|^{2n}M^{J_p}|j_*|^{2J_p}
       \operatorname{vol}[U(n)]\operatorname{vol}[U(1)]}{\zeta_{E^+}(n)}
       \prod_{w\in C}(q_w-1)\prod_{\tau\in\Phi}l_\tau!\,d_X.
\]
Here $d_X$ is the Weyl dimension, not a class stabilizer. The factor $N_Q^{n-1}$ has canceled. At $z\ge2$ the Euler product converges absolutely, and the conjugate split factors occur in reciprocal pairs, so its value is positive. Inserting the place $v$ removes the two inverse Euler factors with character values $a_v,a_v^{-1}$; multiplying by their denominators gives the asserted formula. Dividing by the formula at $Q=\varnothing$ gives the required ratio. No limiting argument at $z=1$ is used.
\end{proof}

\section{Exchange identities and global nonvanishing}\label{sec:exchange}

Use the real signed action of Theorem~\ref{hyp:cm-model}, with $\psi_{F,\tau}(t)=e^{-2\pi it}$ and $\tau(\jmath)=(i\sqrt d)^{-1}$. Its vacuum coefficient is $(\det g_{--})^{-1}$, whereas the multiplier of the Gaussian integral is $\overline{\det g_{--}}$. For each adapted plane, the comparison must transport the coordinates, the characters and the two opposite Fourier factors to this action; conjugation of a determinant alone does not identify the adapted slice.

\subsection{Theta integrals and splitting characters}\label{sec:theta-integrals}
The inner-product formula of Section~\ref{sec:kernel-norms} applies in its convergent range. At rank two we instead compare two theta integrals by their Fourier coefficients, and then take constant terms along isotropic lines. The comparison requires the phase of the finite Fourier transform as well as its absolute value.

Throughout this section $E/F$ is the CM extension, $\mathbb A=\mathbb A_E$, and $[G]=G(F)\backslash G(\mathbb A_F)$ for an algebraic group $G$ over $F$. For a Hermitian space $T$ write $U(T)$ for its unitary group. Use $R$ for the nonempty set of chosen and auxiliary split places on one side of the CM involution, $R\cap\bar R=\varnothing$, and set
\[
 C_R=R\cup\bar R,\qquad S_0=\Sigma_f(E)\setminus C_R,
 \qquad Q_R=\prod_{w\in R}q_w.
\]
Thus $R$ counts each chosen or auxiliary split pair once. In the rank-two formula below we retain the notation $C\cup Q_\vartheta$ for the chosen representatives, as in Section~\ref{sec:kernel-norms}; the partial $L$-function omits both places of each indicated split pair. For the unitary character $\nu$ put $\widetilde\nu(a)=\nu(a/\bar a)$, and write $L^{C_R}(s,\nu)$ for $L^{C_R}(s,\widetilde\nu)$ in the line calculation. We use $|a_\tau|$ for the ordinary complex modulus and normalize the local absolute value by $|a|_\tau=a\bar a$ and the finite absolute value by $|\varpi_w|_w=q_w^{-1}$. Let $\psi$ be the rational additive character and choose the self-dual scale $\delta$ in the signed mixed coordinates; at each finite place
\[
 v_w(\delta_w)=-v_w(\mathfrak d_E),\qquad
 \psi_{\rm sd,w}(t)=\psi_w(\delta_w t),\qquad
 \operatorname{vol}(\mathcal O_w)=1.
\]
We use probability Haar measure on compact rational additive quotients. On unitary groups and their stabilizers we use compatible quotient measures; the fixed mass comparison of Section~\ref{sec:kernel-norms} converts these measures to class weights $|\Gamma_h|^{-1}$.

\paragraph{The complementary identity and its scope.}
Write $n=a_1+a_2$, $a_1=a_2+2e$ with $e\ge0$, and let the negative counts of
$W,V,V'$ (of ranks $n,a_1,a_2$) satisfy $q=q_V+q_{V'}$ and
$2q+2\le n\le2\mu_\tau+2q$ at every infinite place. The exchange to
be established has the following quantifier order: for each real
Schwartz vector $v$ for $(V',W)$, choose a real Schwartz vector $x'$
for $(W,V)$ and $C>0$ before all tame moduli and characters. For each
split-tame character $\nu$ of weight $\mu$ there is then one scalar
$c\ne0$, valid for all its matching residue functions, with
\[
 |c|^2=CQ_R^{e^2}\prod_{z=1}^{e}|L^{C_R}(z,\nu)|^2,
 \qquad I_{W,V}(x'\otimes\phi)
       =c I_{V',W}(v\otimes\phi').
\]
Matching is the inverse-row and forward-column determinant relation
for the same invertible residue matrix. The exterior character is
$\gamma=\nu^{-1}\upsilon_1^{n/2}$, and the partner space characters
have product $\widetilde\nu^{-1}$. Off $R$ the data are the fixed
vacua. This is the exchange statement of Alp\"oge and Sernau
\cite[Exchange theorem for partners]{sernau-grh}.

The proof below makes the reductions to the analytic top and line
comparisons explicit. Proposition~\ref{prop:ex-full-pair-covariance}
constructs the equivariant difference with these actual characters;
Lemma~\ref{lem:ex-cyclic} passes from a standard column to every
matched column; and Lemma~\ref{lem:ex-residue-lift} passes to an
arbitrary finite depth. Proposition~\ref{prop:ex-prescribed-core}
establishes the prescribed-small-vector quantifier in the plane
tower. Given a positive equal-rank ratio, Corollary~\ref{cor:ex-final-reductions}
then proves the displayed formula, including its character
uniformity. The intermediate comparisons are stated with their exact domains.
Section~\ref{sec:ex-actual-data} proves their applicability to the actual
determinant data, including both adapted plane splittings and all
residual coefficient variables. The completed conclusion is
Theorem~\ref{thm:ex-complementary-complete}.

Let $S$ have an isotropic frame $k:E^p\to S$, and let $S_1=k^\perp/k$. In a mixed Schr\"odinger model the theta distribution of $(S,T)$ restricts to the slices of a Schwartz vector $f$ at $x\in\operatorname{Hom}_E(E^p,T)$. Write $f[x]$ for the slice, $\theta_1$ for the theta distribution of $(S_1,T)$, and $\omega$ for the signed Weil action. The mixed-model Poisson identity and rational covariance read
\begin{align}
 t_x(g,h;f)&=\theta_1((\omega(g,h)f)[x]),\notag\\
 \Theta(\omega(g,h)f)&=\sum_{x\in\operatorname{Hom}_E(E^p,T)}t_x(g,h;f),\label{eq:ex-slice-sum}\\
 t_{\gamma x}(g,\gamma h;f)&=t_x(g,h;f)\qquad(\gamma\in U(T)(F)).\notag
\end{align}
Fix a compact finite stage, with common compact support and conductor,
and let $p_j$ be Schwartz seminorms in the real mixed coordinates. Its
rational slice indices lie in finitely many translates of a lattice
$\Lambda_D\subset\mathbb R^{2fp\operatorname{rk}T}$. For every integer
$M>2fp\operatorname{rk}T$, each $p_j(F[x])$ is bounded by
$C(1+\|x\|)^{-M}$ times a higher seminorm of $F$. Summation gives
\begin{equation}\label{eq:slice-seminorm}
 \sum_x p_j(F[x])\le C_{j,D}p_{j'}(F).
\end{equation}
Continuity of the residual theta distribution bounds
$|\theta_1(F[x])|$ by a slice seminorm. Thus
\eqref{eq:ex-slice-sum} converges absolutely at each fixed $g,h$,
also for a fixed translated datum. Integration over the unitary
quotient requires the following bound uniform in the target point.

\begin{proposition}[Reduction and support in the adapted frames]\label{hyp:ex-analytic}
For the standard large row and conjugate small column data in the top comparison $X=H_0^p\perp Y$, use the source domain of Lemma~\ref{lem:ex-actual-support}: the parabolic stabilizing the isotropic frame, or points with identity component at a selected split place. The following reduction and frame bounds hold, with $\rho=\varrho(g)\ge1$ the source height of Section~\ref{f1:sec:ex-slices} and $H\ge1$ the truncated reciprocal of the shortest moved target lattice length. The signed mixed slices identify with the intrinsic slices of Proposition~\ref{f1:prop:sl-expansion} with the same Fourier sign, and the actual finite datum satisfies \eqref{f1:eq:sl-support} on that domain. For arbitrary compactly supported full-rank matched data the same conclusions are used with frame rank $p=0$. The positive-frame assertion is not imposed on the surviving plane-line terms; their grouped bounds are proved in Proposition~\ref{prop:ex-actual-plane}.
\begin{enumerate}
\item After a rational target translate $\delta$, the finite Weil action belongs to a bounded finite stage and the real seminorm of $F=\omega(g,\delta h)(v\otimes\phi_f)$ in \eqref{eq:slice-seminorm} satisfies
\[
 p_{j'}(F)\le C(\rho H)^A p_0(v).
\]
\item When $H>C_0\rho$, a shortest nonzero rational target vector $d$ has moved length $O(H^{-1})$. The rational space $k^\perp$ admits a spanning frame $(c_j)_{j=1}^s$ with integral moved finite coordinates and real lengths $O(\rho)$. In the chosen split coordinates every support matrix $Z$ satisfies
\[
 (d^*Zc_1,\ldots,d^*Zc_s)\ne0.
\]
The moved finite coordinates of $d$ lie in a fixed integral lattice. The bounds hold uniformly on the compact sets of source variables in the unfolding.
\end{enumerate}
\end{proposition}
\begin{proof}
Theorem~\ref{rsix:thm:intrinsic-reduction} gives the reduction and
frame-height bounds, and Theorem~\ref{f1:thm:mx-model} identifies
the signed mixed and intrinsic slices. Lemma~\ref{lem:ex-actual-support}
verifies the finite retained-rank condition for the displayed top
data on this exact domain. At frame rank zero it is simply the
full-rank support condition of Corollary~\ref{f1:cor:sl-integrals}(2).
These results give all the stated estimates.
\end{proof}

The rational covariance in \eqref{eq:ex-slice-sum} permutes $x$ under $h\mapsto\delta h$. Combining the seminorm estimate with the first reduction bound gives
\begin{equation}\label{eq:moderate-slices}
 \sum_x|t_x(g,h;v\otimes\phi_f)|\le C(\rho H)^A p_0(v).
\end{equation}
We now derive the rapid bound on absolute slices, including the case where the finite support contains several distinct modulation characters.

\Needspace{12\baselineskip}
\begin{lemma}[Uniform absolute slice bound]\label{lem:ex-abs}
Under Proposition~\ref{hyp:ex-analytic}, for every integer $N\ge0$ and fixed finite datum there is a continuous Schwartz seminorm $p_N$ such that
\[
 \sum_{x\in\operatorname{Hom}_E(E^p,T)}|t_x(g,h;v\otimes\phi_f)|
 \le C_N\rho^{N+2A}H^{-N}p_N(v).
\]
\end{lemma}
\begin{proof}
Fix a compact set $B_S$ of permitted finite source points
under consideration. Proposition~\ref{hyp:ex-analytic} verifies
\eqref{f1:eq:sl-support} for the actual datum on this set and
identifies the signed mixed slices with the intrinsic slices.
For $p>0$, Theorem~\ref{f1:thm:mx-model}(2) gives, with the
specified normalization of the residual theta functional,
\[
 t_x(g,h;v\otimes\phi_f)
   =\tau_x\bigl(\omega(g,h)(v\otimes\phi_f)\bigr).
\]
For $p=0$ both sides are the full theta functional, and the support
condition is simply surjectivity at the selected split place.

Put $A_0=3(\operatorname{rk}S)(\operatorname{rk}T)[F:\Q]
+2p(\operatorname{rk}T)[F:\Q]+2$. Theorem~\ref{f1:thm:sl-bound},
whose proof uses intrinsic slices throughout, bounds the sum of
the absolute values by
\[
 C_N\varrho(g)^{N+2A_0}H(h)^{-N}p_{N+2A_0}(v).
\]
Its seminorm is a continuous Schwartz seminorm also in the mixed
model, since the model isomorphism intertwines the Heisenberg
differentials that define these seminorms. Take $A\ge A_0$ in the
reduction bound and write this seminorm as $p_N$ in the present
notation. Since $\rho=\varrho(g)\ge1$, this is the asserted bound.
The support verification restricts positive-rank frames to the
domain of Proposition~\ref{hyp:ex-analytic}; it is not required of
the surviving plane-line terms.
\end{proof}

For a fixed source point the bound with $N=0$, together with finite volume of $[U(T)]$, proves absolute integrability of the slice sum. The estimates on compact source sets also give continuity of the integrated kernel in the Schwartz topology. In applying the bound to an orbit, one must first group the terms into invariant functions on the rational quotient: individual terms $t_x$ need not define functions on $[U(T)]$.

\begin{lemma}[Orbit integration]\label{lem:ex-unfold}
Let $\Gamma\subset G$ be a discrete subgroup of a unimodular locally compact group. If $x$ has stabilizer $\Gamma_x$ and $F_x$ is a function on $\Gamma_x\backslash G$, then
\[
 \int_{\Gamma\backslash G}\sum_{\gamma\in\Gamma_x\backslash\Gamma}
 F_x(\gamma h)\,dh=\int_{\Gamma_x\backslash G}F_x(h)\,dh
\]
whenever the sum of absolute values has finite integral.
\end{lemma}
\begin{proof}
Choose a measurable fundamental domain $D$ for $\Gamma\backslash G$. The sets $\gamma D$, for $\gamma\in\Gamma_x\backslash\Gamma$, partition $\Gamma_x\backslash G$ up to null sets. For $|F_x|$, Tonelli and left invariance give
\[
 \sum_{\gamma\in\Gamma_x\backslash\Gamma}\int_D |F_x(\gamma h)|\,dh
 =\sum_{\gamma\in\Gamma_x\backslash\Gamma}\int_{\gamma D}|F_x(h)|\,dh.
\]
Absolute convergence permits the same calculation for $F_x$. If $\Gamma_x=H(F)$ for a unimodular closed algebraic subgroup, Weil's quotient integration formula further writes the last integral as $\int_{H(\mathbb A_F)\backslash G}\int_{[H]}F_x(uh)\,du\,dh$, with the quotient measure induced by $du,dh$.
\end{proof}

\begingroup
\begingroup
\subsection{The mixed model and the slice laws of the frame parabolic}\label{f1:sec:ex-mixed}
We keep the notation of Section~\ref{f1:sec:ex-slices}. Let $k=(k_1,\ldots,k_p)$ be an isotropic frame of $S$, $p\ge1$, let $k^\vee=(k_1^\vee,\ldots,k_p^\vee)$ be isotropic vectors with $h_S(k_i,k_j^\vee)=\delta_{ij}$, and let $S_1$ be the orthogonal complement of the span of $k,k^\vee$. Let $(\rho_1,\mathscr S_1)$, $\theta_1$ and $\omega_1$ be the Heisenberg representation, the theta functional and the pair operator of the pair $(S_1,T)$, with $\mathsf W_1=\operatorname{Hom}_E(S_1,T)$ and its form $\langle\cdot,\cdot\rangle_1$. For $Y\in\mathsf W$ write $Y=(x,w,y)$ with $x=Yk$ and $y=Yk^\vee$ in $T^p$ and $w=Y|_{S_1}$, and put $(x|y)=\operatorname{tr}(x^*J_Ty)=\sum_ih_T(x_i,y_i)$. The identity $1=\sum_ik_ih_S(k_i^\vee,\cdot)+\sum_ik_i^\vee h_S(k_i,\cdot)+P_{S_1}$ on $S$ gives
\begin{equation}\label{f1:eq:mx-form}
 h_{\mathsf W}\bigl((x,w,y),(x',w',y')\bigr)=(y|x')+(x|y')+h_{\mathsf W_1}(w,w').
\end{equation}
Thus $Y_x=(x,0,0)$ for the retraction $\pi_k=h_S(k^\vee,\cdot)$, $\mathsf A=\{(0,0,y)\}$ and $\mathsf N=\{(0,w,y)\}$.

\subsubsection*{The frame parabolic}
Let $P_k\subset U(S)$ be the stabilizer of the span of $k$. For $a\in\operatorname{GL}_p(E)$ let $m(a)$ map $k$ to $ka$ and $k^\vee$ to $k^\vee(a^*)^{-1}$ and fix $S_1$. For an $E$-linear map $\beta=(\beta_1,\ldots,\beta_p):S_1\to E^p$ let $\beta_i^\sharp\in S_1$ be the vector with $h_S(\beta_i^\sharp,s)=\beta_i(s)$ and $G_\beta=(h_S(\beta_i^\sharp,\beta_j^\sharp))_{ij}$, a Hermitian matrix. For such $\beta$ and a skew-Hermitian $c\in M_p(E)$ let $n(\beta,c)$ be the map
\[
 k\mapsto k,\qquad s\mapsto s+k\beta(s)\quad(s\in S_1),\qquad k^\vee\mapsto k^\vee-\beta^\sharp+k\bigl(c-\tfrac12G_\beta\bigr).
\]
A direct computation with $h_S(k_i^\vee,k_j)=\delta_{ij}$ shows that $n(\beta,c)\in U(S)$. These elements form the unipotent radical $N_k$ of $P_k$, the elements $z(c)=n(0,c)$ form its center $Z_k$, and $P_k=N_k\,m(\operatorname{GL}_p)\,U(S_1)$. For $a\in\operatorname{GL}_p$ we have $(a\beta)^\sharp=\beta^\sharp a^*$ and
\begin{equation}\label{f1:eq:mx-conj}
 m(a)\,n(\beta,c)\,m(a)^{-1}=n(a\beta,\,aca^*).
\end{equation}
In the coordinates above,
\begin{equation}\label{f1:eq:mx-action}
 (x,w,y)\,m(a)^{-1}=(xa^{-1},w,ya^*),\qquad(x,w,y)\,n(\beta,c)=\bigl(x,\ w+x\beta,\ y-w\beta^\sharp+x(c-\tfrac12G_\beta)\bigr),
\end{equation}
where $x\beta\in\mathsf W_1$ is the map $s\mapsto\sum_ix_i\beta_i(s)$ and $w\beta^\sharp=(w\beta_1^\sharp,\ldots,w\beta_p^\sharp)$. The adjoint of $x\beta$ is $t\mapsto\sum_i\beta_i^\sharp h_T(x_i,t)$, hence
\begin{equation}\label{f1:eq:mx-pairings}
 \langle x\beta,w\rangle_1=\operatorname{Tr}_{E/F}\jmath\,(x|w\beta^\sharp),\qquad\langle x\beta,x'\beta\rangle_1=\operatorname{Tr}_{E/F}\jmath\,(x|x'G_\beta).
\end{equation}

\begin{lemma}\label{f1:lem:mx-continuity}
The pair operator $\omega$ is strongly continuous on $U(S)(\mathbb A_F)\times U(T)(\mathbb A_F)$.
\end{lemma}
\begin{proof}
By Theorem~\ref{hyp:cm-model} the coefficient $\langle V_0,\omega(q)V_0\rangle=\overline{\Delta(\iota(q))}^{-1}$ is continuous and equals one at $q=1$, so $\|\omega(q)V_0-V_0\|^2=2-2\operatorname{Re}\langle V_0,\omega(q)V_0\rangle$ tends to zero as $q\to1$. For $Y\in\mathsf W(\mathbb A_F)$ we have $\omega(q)\rho(Y)V_0=\rho(\iota(q)Y)\omega(q)V_0$, which tends to $\rho(Y)V_0$ because $\rho$ is strongly continuous. The vectors $\rho(Y)V_0$ span a dense subspace and the operators are unitary, so $\omega$ is strongly continuous at $1$, and it is a homomorphism.
\end{proof}

\begin{theorem}[Mixed model]\label{f1:thm:mx-model}
There is a unitary isomorphism of $\mathscr S$ with the space $L^2(T^p\otimes_F\mathbb A_F;\mathscr S_1)$ of square-integrable functions $\phi(x)$ with values in $\mathscr S_1$ that has the following properties.
\begin{enumerate}
\item For $(x',w,y)\in\mathsf W(\mathbb A_F)$,
\[
 \bigl(\rho(x',w,y)\phi\bigr)(x)=\psi_F\bigl(\operatorname{Tr}_{E/F}\jmath\,[(x|y)+\tfrac12(x'|y)]\bigr)\,\rho_1(w)\,\phi(x+x').
\]
\item A Schwartz--Bruhat vector is a continuous function of $x$ with values in the Schwartz--Bruhat vectors of $\mathscr S_1$. With a suitable normalization of $\theta_1$, for every Schwartz--Bruhat vector $\phi$ and every $x\in T^p\otimes_F\mathbb A_F$,
\[
 \mathcal T(\phi)=\sum_{\xi\in T^p}\theta_1(\phi(\xi)),\qquad\tau_x(\phi)=\theta_1(\phi(x)),
\]
where $\tau_x=\tau_0\circ\rho(Y_x)$ extends \eqref{f1:eq:sl-def} to adelic $x$. For Schwartz--Bruhat vectors $\phi_{\mathsf B}$ on $T^p\otimes\mathbb A_F$ and $\phi_1\in\mathscr S_1$ the vector $\phi_{\mathsf B}\otimes\phi_1$ is a Schwartz--Bruhat vector with $\tau_x(\phi_{\mathsf B}\otimes\phi_1)=\phi_{\mathsf B}(x)\theta_1(\phi_1)$.
\item For $\beta\in\operatorname{Hom}_E(S_1,E^p)\otimes\mathbb A_F$ and a skew-Hermitian adelic matrix $c$,
\[
 \bigl(\omega(n(\beta,c),1)\phi\bigr)(x)=\psi_F\Bigl(\tfrac12\operatorname{Tr}_{E/F}\bigl(\jmath\operatorname{tr}(x^*J_Tx\,c)\bigr)\Bigr)\,\rho_1(x\beta)\,\phi(x).
\]
\item For $a\in\operatorname{GL}_p(\mathbb A_E)$, $g_1\in U(S_1)(\mathbb A_F)$ and $h\in U(T)(\mathbb A_F)$,
\begin{align*}
 \bigl(\omega(m(a),1)\phi\bigr)(x)&=\upsilon(\det a)^{r}\,|\det a|^{r/2}\,\phi(xa),\\
 \bigl(\omega(g_1,h)\phi\bigr)(x)&=\tilde\lambda(\det h)^{p}\,\omega_1(g_1,h)\bigl[\phi(h^{-1}x)\bigr].
\end{align*}
\end{enumerate}
\end{theorem}
\begin{proof}
(1) and (2). By \eqref{f1:eq:mx-form} the span $\mathsf H$ of the elements $(x,0,y)$ is a symplectic subspace with the Lagrangian subspaces $\{(x,0,0)\}$ and $\mathsf A$, and its orthogonal complement is $\{(0,w,0)\}=\mathsf W_1$. The formula in (1) for $w=0$ is the Schr\"odinger representation of $\mathsf H(\mathbb A_F)$ on $L^2(T^p\otimes\mathbb A_F)$ in the normalization \eqref{f1:eq:heisenberg-law}, as in the proof of Lemma~\ref{f1:lem:sl-theta}, and its tensor product with $\rho_1$ satisfies \eqref{f1:eq:heisenberg-law} on $\mathsf W(\mathbb A_F)$. The Stone--von Neumann theorem gives the isomorphism. Smoothness for the translations and for the characters in (1) gives the regularity in $x$. The functional $\phi\mapsto\sum_\xi\theta_1(\phi(\xi))$ is invariant under $\rho(Y)$ for $Y\in\mathsf W$, because the phases in (1) are trivial at rational points and $\theta_1$ is invariant under $\rho_1(\mathsf W_1)$. By the uniqueness of $\mathcal T$ it is a multiple of $\mathcal T$, and we normalize $\theta_1$ so that the multiple is one. By (1) the function $Y\mapsto\mathcal T(\rho(Y)\phi)$ on $[\mathsf A]$ is $\sum_\xi\psi_F(\operatorname{Tr}\jmath(\xi|y))\theta_1(\phi(\xi))$, whose mean is $\theta_1(\phi(0))$. Hence $\tau_0(\phi)=\theta_1(\phi(0))$ and $\tau_x(\phi)=\theta_1((\rho(Y_x)\phi)(0))=\theta_1(\phi(x))$.

(3) Let $n=n(\beta,c)$, $c'=c-\frac12G_\beta$, and let $u(x)=\psi_F(-\frac12\operatorname{Tr}\jmath(x|xc))\rho_1(-x\beta)$. We show that the operator $(U\phi)(x)=u(x)\phi(x)$ satisfies $U\rho(Y)U^{-1}=\rho(Yn)$. By (1) and \eqref{f1:eq:mx-action} this is the identity
\[
 u(x)\,\rho_1(w)\,u(x+x')^{-1}=\psi_F\bigl(\operatorname{Tr}\jmath\,[-(x|w\beta^\sharp)+(x|x'c')-\tfrac12(x'|w\beta^\sharp)+\tfrac12(x'|x'c')]\bigr)\,\rho_1(w+x'\beta).
\]
By \eqref{f1:eq:heisenberg-law} for $\rho_1$,
\[
 \rho_1(-x\beta)\rho_1(w)\rho_1(x\beta+x'\beta)=\psi_F\bigl(-\langle x\beta,w\rangle_1-\tfrac12\langle x'\beta,w\rangle_1-\tfrac12\langle x\beta,x'\beta\rangle_1\bigr)\rho_1(w+x'\beta).
\]
With \eqref{f1:eq:mx-pairings} the terms that contain $w$ agree, and the remaining identity is
\[
 -\tfrac12\operatorname{Tr}\jmath\,[(x|xc)-(x+x'|(x+x')c)]-\tfrac12\operatorname{Tr}\jmath(x|x'G_\beta)=\operatorname{Tr}\jmath\,[(x|x'c')+\tfrac12(x'|x'c')].
\]
The number $(x'|x'G_\beta)=\operatorname{tr}(x'^*J_Tx'G_\beta)$ is the trace of a product of two Hermitian matrices, so it lies in $\mathbb A_F$ and $\operatorname{Tr}\jmath(x'|x'G_\beta)=0$. Since $c$ is skew-Hermitian, $(x'|xc)=-\overline{(x|x'c)}$ and therefore $\operatorname{Tr}\jmath(x'|xc)=\operatorname{Tr}\jmath(x|x'c)$. The left side is thus $\operatorname{Tr}\jmath[(x|x'c)+\frac12(x'|x'c)]-\frac12\operatorname{Tr}\jmath(x|x'G_\beta)$, which equals the right side. The operator $\omega(n^{-1},1)$ has the same covariance, and $\rho$ is irreducible, so $\omega(n,1)=\kappa(n)U_n$ with $|\kappa(n)|=1$ and $U_n=U^{-1}$ the operator in (3). In the same way the operator $(U_{m(a)}\phi)(x)=|\det a|^{r/2}\phi(xa)$ has the covariance of $\omega(m(a),1)$ by (1) and \eqref{f1:eq:mx-action}, so $\omega(m(a),1)$ is a scalar multiple of it, and a change of variables gives $U_{m(a)}U_{n(\beta,c)}U_{m(a)}^{-1}=U_{n(a\beta,aca^*)}$. Take $a=2$. By \eqref{f1:eq:mx-conj} the commutator $n^\natural=m(2)n(\beta,c)m(2)^{-1}n(\beta,c)^{-1}$ lies in $N_k$, and since $\omega$ is a homomorphism and the scalars cancel,
\[
 \kappa(n^\natural)U_{n^\natural}=\omega(n^\natural,1)=U_{n(2\beta,4c)}U_{n(\beta,c)}^{-1}=U_{n(\beta,3c)},
\]
where the last equality uses $\rho_1(2x\beta)\rho_1(-x\beta)=\rho_1(x\beta)$. Both $U_{n^\natural}$ and $U_{n(\beta,3c)}$ are multiplications by operators that are the identity at $x=0$, so $\kappa(n^\natural)=1$ and $U_{n^\natural}=U_{n(\beta,3c)}$. The multiplier of $U_{n(\beta',c'')}$ determines $\beta'$ and $c''$, because $T\ne0$ contains a vector of nonzero norm, hence $n^\natural=n(\beta,3c)$. Every element of $N_k(\mathbb A_F)$ has this form, which proves (3).

(4) The decomposition of $S$ into the planes spanned by $k_i,k_i^\vee$ and $S_1$ is orthogonal. Theorem~\ref{f1:thm:pair-model}(2) factors the pair operator of $(S,T)$ on $\oplus_im(z_i)\oplus g_1$ and $h$ into the pair operators of the planes and of $(S_1,T)$, and Proposition~\ref{f1:prop:linear-model} gives the operator of each plane in the model on $L^2(T\otimes\mathbb A_F)$. That model has the form (1) for $p=1$ up to the reflection $x\mapsto-x$, which commutes with the operators in question. This gives the second formula of (4), and the first for diagonal $a$. For general $a$ write $\omega(m(a),1)=\chi(a)U_{m(a)}$. Both sides are homomorphisms of $\operatorname{GL}_p(\mathbb A_E)$, so $\chi$ is a character, and it is continuous by Lemma~\ref{f1:lem:mx-continuity}. It is trivial on the commutator subgroups $\operatorname{SL}_p(E_w)$ of the local groups and by continuity on $\operatorname{SL}_p(\mathbb A_E)$. Hence $\chi(a)$ depends on $\det a$ alone, and the diagonal case gives $\chi(a)=\upsilon(\det a)^r$.
\end{proof}

\begin{corollary}[Slice laws]\label{f1:cor:mx-slices}
For every Schwartz--Bruhat vector $\phi$ and every $x\in T^p\otimes_F\mathbb A_F$,
\begin{align*}
 \tau_x\bigl(\omega(z(c),1)\phi\bigr)&=\psi_F\Bigl(\tfrac12\operatorname{Tr}_{E/F}\bigl(\jmath\operatorname{tr}(x^*J_Tx\,c)\bigr)\Bigr)\,\tau_x(\phi),\\
 \tau_x\bigl(\omega(n(\beta,c),1)\phi\bigr)&=\psi_F\Bigl(\tfrac12\operatorname{Tr}_{E/F}\bigl(\jmath\operatorname{tr}(x^*J_Tx\,c)\bigr)\Bigr)\,\tau_x\bigl(\rho(0,x\beta,0)\phi\bigr),\\
 \tau_x\bigl(\omega(m(a),1)\phi\bigr)&=\upsilon(\det a)^{r}\,|\det a|^{r/2}\,\tau_{xa}(\phi),\\
 \tau_x\bigl(\omega(g_1,h)\phi\bigr)&=\tilde\lambda(\det h)^{p}\,\theta_1\bigl(\omega_1(g_1,h)[\phi(h^{-1}x)]\bigr).
\end{align*}
The character of $Z_k(\mathbb A_F)$ in the first line is trivial exactly when the Gram matrix $x^*J_Tx$ vanishes.
\end{corollary}
\begin{proof}
The four formulas are Theorem~\ref{f1:thm:mx-model}(2),(3),(4). The pairing $(\Gamma,c)\mapsto\jmath\operatorname{tr}(\Gamma c)$ of Hermitian with skew-Hermitian matrices has values in $F$ and is nondegenerate, and $\frac12\operatorname{Tr}_{E/F}$ of it is the pairing itself.
\end{proof}

\begin{proposition}[Constant terms]\label{f1:prop:mx-constant}
Give $[Z_k]$ and $[N_k]$ the probability measures, and for a rational $\xi\in T^p$ with $\xi^*J_T\xi=0$ put
\[
 \ell_\xi(\phi)=\int_{[\operatorname{Hom}_E(S_1,E^p)]}\tau_\xi\bigl(\rho(0,\xi\beta,0)\phi\bigr)\,d\beta .
\]
For every Schwartz--Bruhat vector $\phi$ and all $g\in U(S)(\mathbb A_F)$, $h\in U(T)(\mathbb A_F)$,
\begin{align*}
 \int_{[Z_k]}\mathcal T\bigl(\omega(z g,h)\phi\bigr)\,dz&=\sum_{\xi^*J_T\xi=0}\tau_\xi\bigl(\omega(g,h)\phi\bigr),\\
 \int_{[N_k]}\mathcal T\bigl(\omega(\nu g,h)\phi\bigr)\,d\nu&=\sum_{\xi^*J_T\xi=0}\ell_\xi\bigl(\omega(g,h)\phi\bigr),
\end{align*}
with absolutely convergent sums over $\xi\in T^p$, and $\ell_0=\tau_0$. For $\xi\ne0$ and every nonzero vector $d$ in the span of the columns of $\xi$, the functional $\ell_\xi$ is invariant under $\rho(\mathsf L_d(\mathbb A_F))$.
\end{proposition}
\begin{proof}
By Proposition~\ref{f1:prop:sl-expansion}(3), $\mathcal T=\sum_\xi\tau_\xi$ with $\sum_\xi|\tau_\xi(\Phi)|<\infty$ for $\Phi=\omega(g,h)\phi$. By Corollary~\ref{f1:cor:mx-slices} the term of $\xi$ in $\mathcal T(\omega(z(c),1)\Phi)$ is $\tau_\xi(\Phi)$ times a character of $[Z_k]$ that is trivial exactly when $\xi^*J_T\xi=0$, and the absolute values of the terms do not depend on $c$. This gives the first formula. For the second, $[N_k]$ is fibered over the classes of $\beta$ with fiber $[Z_k]$, and the second line of Corollary~\ref{f1:cor:mx-slices} gives the term $\tau_\xi(\rho(0,\xi\beta,0)\Phi)$ for the surviving $\xi$. Since $n(\beta,c)=z(c)n(\beta,0)$, the first formula for the point $n(\beta,0)g$ and the second line of Corollary~\ref{f1:cor:mx-slices} give the sum of the terms $\tau_\xi(\rho(0,\xi\beta,0)\Phi)$ over the $\xi$ with $\xi^*J_T\xi=0$. For these $\xi$ the term is invariant under rational translations of $\beta$, because the elements $(0,\xi\beta,0)$ commute with each other and $\tau_\xi$ is invariant under $\rho(\mathsf N(F))$. Proposition~\ref{f1:prop:sl-moderate} bounds $\sum_\xi|\tau_\xi(\omega(n(\beta,0)g,h)\phi)|$ uniformly for $\beta$ in a compact fundamental domain, which justifies the integration term by term. Let $d=\xi u$ with $u\in E^p$ and $c\in k^\perp$. If $c\in S_1$, then $d\,h_S(c,\cdot)=(0,\xi\beta_c,0)$ with $\beta_c=u\,h_S(c,\cdot)$, and the invariance of the measure gives $\ell_\xi\circ\rho(0,\xi\beta_c,0)=\ell_\xi$, also for adelic $c$. If $c$ lies in the span of $k$, then $d\,h_S(c,\cdot)=(0,0,y)\in\mathsf A$ with columns $y_i$ that are multiples of $d$, and $\tau_\xi\circ\rho(0,0,y)=\psi_F(\operatorname{Tr}\jmath(\xi|y))\tau_\xi=\tau_\xi$, because $h_T(\xi_i,d)=0$. The elements $(0,0,y)$ commute with the elements $(0,\xi\beta,0)$.
\end{proof}

\begin{corollary}[Two regimes]\label{f1:cor:mx-regimes}
Let $\phi_f$ be a smooth finite vector that is a finite sum of vectors $\phi_{v_0}\otimes\phi^{v_0}$ with $\phi_{v_0}$ locally constant with compact support on $\mathsf W_{w_0}$, in the realization of Theorem~\ref{hyp:cm-model}(iii) at a split place $v_0=w_0\bar w_0$, and let $g\in U(S)(\mathbb A_F)$, $h\in U(T)(\mathbb A_F)$, $v\in\mathscr S_\infty$ smooth and $\Phi=\omega(g,h)(v\otimes\phi_f)$.
\begin{enumerate}
\item If $\phi_f$ and $g_f$ satisfy the support condition \eqref{f1:eq:sl-support} for the frame $k$, then $\ell_\xi(\Phi)=0$ for every $\xi\ne0$, and
\[
 \int_{[N_k]}\mathcal T\bigl(\omega(\nu g,h)(v\otimes\phi_f)\bigr)\,d\nu=\tau_0(\Phi).
\]
\item If $Zg_{w_0}^{-1}k\ne0$ for every $Z$ in the supports of the functions $\phi_{v_0}$, then $\tau_x(\Phi)=0$ for every adelic $x$ whose component at $w_0$ vanishes. In particular $\tau_0(\Phi)=0$ and
\[
 \int_{[N_k]}\mathcal T\bigl(\omega(\nu g,h)(v\otimes\phi_f)\bigr)\,d\nu=\sum_{\xi\ne0,\ \xi^*J_T\xi=0}\ell_\xi(\Phi).
\]
The hypothesis holds for every $g$ when the functions $\phi_{v_0}$ are supported on surjective maps and $p>n-r$.
\end{enumerate}
\end{corollary}
\begin{proof}
(1) follows from Proposition~\ref{f1:prop:mx-constant} and Lemma~\ref{f1:lem:sl-vanish}. For (2) let $\mathsf A_{\bar w_0}$ be the space of the elements $(0,0,y)$ with $y$ supported at $\bar w_0$. In the realization on $L^2(\mathsf W_{w_0})$ the operator $\rho(0,0,y)$ multiplies by a character of $Zk\in T^p\otimes E_{w_0}$, and in the mixed model it multiplies by the same character of the component $x_{w_0}$, up to the sign $\epsilon$, by Theorem~\ref{f1:thm:mx-model}(1). An intertwiner between the two realizations therefore commutes with the multiplication by every locally constant function of this variable. The component at $v_0$ of $\omega_f(g_f,h_f)\phi_f$ is supported on the maps $h_{w_0}Zg_{w_0}^{-1}$, so it vanishes when $Zk$ lies in a neighborhood of $0$, and its image in the mixed model vanishes for $x_{w_0}$ in a neighborhood of $0$. This gives $\tau_x(\Phi)=\theta_1(\Phi(x))=0$ for $x_{w_0}=0$. If $Z$ is surjective, its kernel has dimension $n-r<p$ and cannot contain $g_{w_0}^{-1}k$.
\end{proof}
In case (1) the constant term of the theta kernel along $N_k$ is the theta kernel of the pair $(S_1,T)$ at the slice at zero, with the factors of Corollary~\ref{f1:cor:mx-slices}. Case (2) contains the equal-rank integral, where $n=r$. There the constant term is the sum over the rational isotropic frames $\xi\ne0$, and for $p=1$ over the rational isotropic vectors of $T$. The first formula of Proposition~\ref{f1:prop:mx-constant} is the central coordinate law used before \eqref{eq:ex-constant-orbits}, with the additive character $c\mapsto\psi_F(\frac12\operatorname{Tr}_{E/F}\jmath\operatorname{tr}(\xi^*J_T\xi\,c))$.

\begin{proposition}[The fitted lifts as equivariant lifts]\label{f1:prop:mx-domain}
Let $\mathscr X$, $\mathscr V$, $\mathscr V'$, $m=a'+p$ and the twists be as in Proposition~\ref{f1:prop:ex-twists}(3), with $\nu$ unramified at the places of $S_0$ and with the vectors $V_{0,v}$ at these places. Let $\mathsf C^{\mathrm{inj}}$ be the set of injective maps in $\mathsf C$, let $\mathscr S_0^{\mathrm{inj}}$ be the space of locally constant functions with compact support in $\mathsf C^{\mathrm{inj}}$, and let $v$, $v'$ be arbitrary smooth vectors at the archimedean places. The signatures of $\mathscr X$, $\mathscr V$, $\mathscr V'$ are arbitrary.
\begin{enumerate}
\item The small integral $\mathcal D'$ is defined on $\mathscr S_0^{\mathrm{inj}}$ by absolutely convergent integrals and is an equivariant lift at $w_0$ in the sense of Definition~\ref{f1:def:ex-lift}, with $\mu'(x)=\upsilon_{w_0}(\det x)^{p}|\det x|^{p/2}$.
\item The large integral $\mathcal L$ is defined by absolutely convergent integrals on the locally constant functions $\Phi$ with compact support in the set of surjective maps, and satisfies \eqref{eq:ex-target-covariance}. Let $\mathscr S_0^{\mathrm m}$ be the space of all $\Psi\in\mathscr S_0^{\mathrm{inj}}$ that have a matched $\Phi$ of this kind. It is stable under $\operatorname{GL}_m(E_{w_0})$, the function $\mathcal L(\Phi)$ depends on $\Psi$ alone, and for every constant $C$ the matched difference $\mathcal D_C(\Psi)=\mathcal L(\Phi)-C\mathcal D'(\Psi)$ is an equivariant lift at $w_0$ on $\mathscr S_0^{\mathrm m}$ with the multiplier $\mu'$.
\item For every $\Psi\in\mathscr S_0^{\mathrm m}$, every point $g$ with $l_0g_{w_0}=l_0$ is $\Psi$-admissible, and Theorem~\ref{hyp:ex-separation} and Corollary~\ref{f1:cor:ex-minimal} apply to $\mathcal D_C(\Psi)$ whenever $\Psi_0\in\mathscr S_0^{\mathrm m}$ and the support of $\Psi$ lies in $\mathsf C^\circ$.
\end{enumerate}
\end{proposition}
\begin{proof}
Corollary~\ref{f1:cor:sl-integrals}(2) holds for every smooth archimedean vector and every signature, and it gives the convergence, the continuity in $g$ and the bound for both integrals: at $w_0$ for $\mathcal L$, and at $\bar w_0$ for $\mathcal D'$, where the adjoint of an injective $y$ is surjective. The invariance on the left under rational points and on the right under $K_v$, $v\in S_0$, and the equivariance are Propositions~\ref{f1:prop:ex-lifts} and \ref{f1:prop:ex-twists}. The space $\mathscr S_0^{\mathrm{inj}}$ is stable under $\operatorname{GL}_m(E_{w_0})$. If $(\Phi,\Psi)$ is matched, then $(\chi_0(\det x)\Phi(\cdot\,x),x\cdot\Psi)$ is matched, which gives the stability of $\mathscr S_0^{\mathrm m}$. Two functions $\Phi$ matched with the same $\Psi$ have the same image under $\mathcal L$ by \eqref{eq:ex-target-covariance}, as shown after that formula. The equivariance of $\mathcal D_C$ is Proposition~\ref{f1:prop:ex-twists}(2). Part (3) restates the definitions of Section~\ref{f1:sec:ex-adapted}.
\end{proof}

\endgroup
\endgroup

\begingroup
\begingroup
\subsection{Exchange of the two spaces, the target line and the surviving line terms}\label{f1:sec:ex-target}
We keep the notation of Sections~\ref{f1:sec:ex-slices} and \ref{f1:sec:ex-mixed}, with a source frame of rank $p=1$. Thus $k,k^\vee$ are isotropic vectors of $S$ with $h_S(k,k^\vee)=1$, $S_1$ is their orthogonal complement, $n$ and $r$ are the ranks of $S$ and $T$, and $m(u)$ maps $k$ to $ku$ and $k^\vee$ to $k^\vee\bar u^{-1}$.

\subsubsection*{Exchange of source and target}
Let $\mathsf W'=\operatorname{Hom}_E(T,S)$ be the space of the pair $(T,S)$, with the form $h_{\mathsf W'}(X',Y')=\operatorname{tr}(X'^\dagger Y')$, the Heisenberg representation $(\rho',\mathscr S')$ and the pair operator $\omega_{T,S}(h,g)$, which satisfies $\omega_{T,S}(h,g)\rho'(X')\omega_{T,S}(h,g)^{-1}=\rho'(gX'h^{-1})$. The adjoint $X\mapsto X^\dagger$ is a conjugate-linear bijection of $\mathsf W$ onto $\mathsf W'$ with
\begin{equation}\label{f1:eq:tl-adjoint}
 h_{\mathsf W'}(X^\dagger,Y^\dagger)=\overline{h_{\mathsf W}(X,Y)},\qquad\langle X^\dagger,Y^\dagger\rangle'=-\langle X,Y\rangle,\qquad(hXg^{-1})^\dagger=gX^\dagger h^{-1}.
\end{equation}
\begin{theorem}[Exchange]\label{f1:thm:tl-exchange}
There is an antiunitary map $J:\mathscr S\to\mathscr S'$, unique up to a scalar of absolute value one, with $J\rho(X)J^{-1}=\rho'(X^\dagger)$ for all $X\in\mathsf W(\mathbb A_F)$. It satisfies
\[
 J\,\omega_{S,T}(g,h)\,J^{-1}=\omega_{T,S}(h,g)\qquad(g\in U(S)(\mathbb A_F),\ h\in U(T)(\mathbb A_F)),
\]
and there is a constant $c\ne0$ with $\mathcal T_{\mathsf W'}(J\phi)=c\,\overline{\mathcal T_{\mathsf W}(\phi)}$ for every Schwartz--Bruhat vector $\phi$.
\end{theorem}
\begin{proof}
Let $C$ be an antiunitary operator on $\mathscr S'$. By \eqref{f1:eq:tl-adjoint} the operators $C^{-1}\rho'(X^\dagger)C$ satisfy \eqref{f1:eq:heisenberg-law} for $\mathsf W$, and the Stone--von Neumann theorem gives a unitary $I$ with $I\rho(X)I^{-1}=C^{-1}\rho'(X^\dagger)C$. Put $J=CI$. Uniqueness follows from the irreducibility of $\rho$. The functional $\phi\mapsto\overline{\mathcal T_{\mathsf W'}(J\phi)}$ is linear and invariant under $\rho(X)$ for $X\in\mathsf W$, hence a multiple of $\mathcal T_{\mathsf W}$.

Let $U=J\omega_{S,T}(g,h)J^{-1}$. By \eqref{f1:eq:tl-adjoint}, $U\rho'(X^\dagger)U^{-1}=\rho'(gX^\dagger h^{-1})$, which is the covariance of $\omega_{T,S}(h,g)$. By Theorem~\ref{hyp:cm-model} it remains to compare the vacuum coefficients. Let $L_v$ be the lattice of $\mathsf W$ at a finite place $v$ and $V_{0,v}$ its vacuum. The lattice $L_v^\dagger$ is the lattice of the frame of $\mathsf W'$ multiplied by the scalar $c_v=\bar\alpha_v/\alpha_v$ of norm one. A scalar of norm one is a central element of the unitary group of $\mathsf W'$, so by Lemma~\ref{f1:lem:frame-change} the operators of Theorem~\ref{hyp:cm-model} for $\mathsf W'$ are the same for the two lattices, and so are the numbers $s_w$ of \eqref{eq:cm-saturation}. We may therefore use $L_v^\dagger$. For $a\in L_v$ let $\rho^\flat(a)=\epsilon(a)\rho(a)$ be the corrected translation, with $\epsilon(a)=1$ at a nonsplit place and $\epsilon(a)=\psi_{F_v}(\frac12\langle a_w,a_{\bar w}\rangle)$ at a split place. Then $\rho'(a^\dagger)JV_{0,v}=J\rho(a)V_{0,v}=\epsilon(a)JV_{0,v}$. The adjoint exchanges the components at $w$ and $\bar w$, so the correction of $a^\dagger$ in $\mathsf W'$ is $\psi_{F_v}(\frac12\langle a_{\bar w}^\dagger,a_w^\dagger\rangle')=\epsilon(a)$, and $\rho'^\flat(a^\dagger)JV_{0,v}=\epsilon(a)^2JV_{0,v}=JV_{0,v}$, because $\psi_{F_v}(\langle a_w,a_{\bar w}\rangle)=1$ on $L_v$ by Lemma~\ref{f1:lem:lattice}. Hence $JV_{0,v}$ is a vacuum for $L_v^\dagger$. At $\tau\in\Phi$ the function $a\mapsto\langle JV_{0,\tau},\rho'(a^\dagger)JV_{0,\tau}\rangle=\overline{\langle V_{0,\tau},\rho(a)V_{0,\tau}\rangle}$ is the real function \eqref{f1:eq:real-vacuum}, and the coordinates of $a^\dagger$ in the adjoint frame are the conjugates of those of $a$. Hence $JV_0$ is a vacuum of $\mathscr S'$, and
\[
 \langle JV_0,UJV_0\rangle=\overline{\langle V_0,\omega_{S,T}(g,h)V_0\rangle}=\Delta^{\mathsf W}(\iota(g,h))^{-1}.
\]
Let $\gamma=\iota(g,h)$ and let $\gamma'$ be the map $X'\mapsto gX'h^{-1}$ of $\mathsf W'$, so that $\gamma'=\dagger\gamma\dagger^{-1}$. At $\tau\in\Phi$ the adjoint maps the negative subspace of $\mathsf W_\tau$ onto that of $\mathsf W'_\tau$ and is conjugate linear, so $\det(\gamma'_{--})=\overline{\det(\gamma_{--})}$. At a finite place the component of $\gamma'$ at $w$ is conjugate to the component of $\gamma$ at $\bar w$ by a semilinear isomorphism of the lattices, so $s_w(\gamma')=s_{\bar w}(\gamma)$. Since $\upsilon^c=\upsilon^{-1}$ and $\upsilon$ is unramified, $\upsilon_{\bar w}(\varpi_{\bar w})=\upsilon_w(\varpi_w)^{-1}=\overline{\upsilon_w(\varpi_w)}$. With \eqref{eq:cm-saturation} these give $\Delta^{\mathsf W'}(\gamma')=\overline{\Delta^{\mathsf W}(\gamma)}$. The vacuum coefficient of $U$ is therefore $\overline{\Delta^{\mathsf W'}(\gamma')}^{-1}$, the coefficient of $\omega_{T,S}(h,g)$, and the two operators are equal.
\end{proof}

\subsubsection*{The target line}
Let $x_0,x_0^\vee$ be isotropic vectors of $T$ with $h_T(x_0,x_0^\vee)=1$, let $T_1$ be their orthogonal complement, let $m_X(a)$ map $x_0$ to $x_0a$ and $x_0^\vee$ to $x_0^\vee\bar a^{-1}$ and fix $T_1$, and let $N_X$ be the unipotent radical of the stabilizer $P_X$ of the line $Ex_0$ in $U(T)$. For a pair $(S',T)$ put $\mathsf A^T=\{Y\in\operatorname{Hom}_E(S',T):Y(S')\subset Ex_0\}$, an isotropic subspace, and define the \emph{target zero slice}
\[
 \tau^T_0(\phi)=\int_{[\mathsf A^T]}\mathcal T(\rho(Y)\phi)\,dY
\]
with the probability measure.
\begin{corollary}[Target-side laws]\label{f1:cor:tl-target}
Let $(S',T)$ be a pair with $S'$ of rank $n'$, and let $\theta'$ and $\omega'$ be the theta functional and pair operator of $(S',T_1)$, with $\theta'$ suitably normalized. There is a unitary isomorphism of the Heisenberg space of $(S',T)$ with $L^2(S'\otimes_F\mathbb A_F;\mathscr S_{S',T_1})$, in the variable $x'=Y^\dagger x_0$, such that $\tau^T_0(\phi)=\theta'(\phi(0))$ and, for $a\in\mathbb A_E^\times$, $\nu\in N_X(\mathbb A_F)$, $g\in U(S')(\mathbb A_F)$ and $h_1\in U(T_1)(\mathbb A_F)$,
\begin{align*}
 \bigl(\omega(1,m_X(a))\phi\bigr)(x')&=\upsilon(a)^{-n'}\,|a|^{n'/2}\,\phi(x'a),\\
 \bigl(\omega(g,h_1)\phi\bigr)(x')&=\tilde\lambda(\det g)^{-1}\,\omega'(g,h_1)\bigl[\phi(g^{-1}x')\bigr],\\
 \bigl(\omega(1,\nu)\phi\bigr)(0)&=\phi(0).
\end{align*}
Consequently
\[
 \tau^T_0\circ\omega(1,\nu m_X(a))=\upsilon(a)^{-n'}|a|^{n'/2}\,\tau^T_0,\qquad\tau^T_0\bigl(\omega(g,h_1)\phi\bigr)=\tilde\lambda(\det g)^{-1}\,\theta'\bigl(\omega'(g,h_1)\phi(0)\bigr).
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{f1:thm:mx-model} to the pair $(T,S')$ with the source frame $x_0$. It gives a model of $\mathscr S'$ on functions of $X'x_0\in S'$ with values in the Heisenberg space of $(T_1,S')$. Let $J$ and $J_1$ be the maps of Theorem~\ref{f1:thm:tl-exchange} for $(S',T)$ and $(S',T_1)$, and put $(\Xi\phi)(x')=J_1^{-1}[(J\phi)(x')]$. This is a unitary isomorphism. Conjugation by $J$ and $J_1$ replaces the scalars in Theorem~\ref{f1:thm:mx-model}(3),(4) by their complex conjugates and, by Theorem~\ref{f1:thm:tl-exchange} for both pairs, replaces $\omega_{T,S'}(h,g)$ and $\omega_{T_1,S'}(h_1,g)$ by $\omega(g,h)$ and $\omega'(g,h_1)$. This gives the three formulas. The radical acts at $x'=0$ by the identity by Theorem~\ref{f1:thm:mx-model}(3). The space $\mathsf A^T$ is the image under $\dagger^{-1}$ of the space $\mathsf A$ of the pair $(T,S')$, and the last assertion of Theorem~\ref{f1:thm:tl-exchange} carries the zero slice of $(T,S')$ to $\tau^T_0$.
\end{proof}
At a place $v$ of $F$ that splits into $w,\bar w$, the two Levi characters can be computed directly from Theorem~\ref{hyp:cm-model}(iii). On $L^2(\mathsf W_w)$ the element $m(a)$ acts by
\[
 f(Z)\mapsto\upsilon_w(\det\gamma)^{-1}|\det\gamma|^{-1/2}f(Zm(a)_w),\qquad\det\gamma=(a_w/a_{\bar w})^{-r},
\]
and $Zm(a)_w$ has the columns $(Zk)a_w$ and $(Zk^\vee)a_{\bar w}^{-1}$. The partial Fourier transform in $Zk^\vee$ has the Jacobian $|a_{\bar w}|^{r}$, and the result is $\upsilon_w(a_w)^r\upsilon_{\bar w}(a_{\bar w})^r|a|_v^{r/2}\phi(xa)$, in agreement with Theorem~\ref{f1:thm:mx-model}(4). The same computation for $m_X(a)$, which multiplies the rows $h_T(x_0^\vee,Z\cdot)$ and $h_T(x_0,Z\cdot)$ by $a_w$ and $a_{\bar w}^{-1}$, gives $\upsilon_v(a)^{-n'}|a|_v^{n'/2}$, in agreement with Corollary~\ref{f1:cor:tl-target}. In particular the variable of Proposition~\ref{f1:prop:linear-model} is $Yk$: the other choice would give the exponent $-r/2$ of the absolute value.

\begin{lemma}[Regularity in the mixed model]\label{f1:lem:tl-regular}
In the model of Theorem~\ref{f1:thm:mx-model} with $p=1$, let $D=2rf$ be the real dimension of $T_\infty$, and let $p^{(1)}_j$ be the seminorms of $\mathscr S_{1,\infty}$. For a smooth $v\in\mathscr S_\infty$ the function $x\mapsto v(x)$ on $T_\infty$ is smooth with values in the smooth vectors of $\mathscr S_{1,\infty}$, and for all $N,j$ and every multi-index $\alpha$ there is a constant $C$ with
\[
 \sup_{x\in T_\infty}(1+|x|)^{N}\,p^{(1)}_j\bigl(\partial_x^\alpha v(x)\bigr)\le C\,p_{N+|\alpha|+j+D}(v).
\]
A smooth finite vector is a locally constant function of $x_f$ with compact support and finitely many values, which are smooth finite vectors of $\mathscr S_1$.
\end{lemma}
\begin{proof}
The seminorms $p_j$ for two bases of $\mathsf W_\infty$ bound each other, so we may use a basis that consists of elements $(x',0,0)$, $(0,w,0)$ and $(0,0,y)$. By Theorem~\ref{f1:thm:mx-model}(1) the corresponding operators $d\rho$ are the derivative along $x'$, the operator $d\rho_1(w)$ applied to the values, and the multiplication by the linear function $-2\pi i\operatorname{Tr}\jmath(x|y)_{\R}$. Hence $p_j(v)$ bounds the norms in $L^2(T_\infty;\mathscr S_{1,\infty})$ of all functions $x^\beta\partial_x^\alpha d\rho_1(Q)v$ with $|\beta|+|\alpha|+\deg Q\le j$. The Sobolev inequality for functions on $\R^D$ with values in a Hilbert space bounds the supremum of a function by the sum of the $L^2$ norms of its derivatives of order at most $D$. Applied to $(1+|x|^2)^{N/2}\partial^\alpha d\rho_1(Q)v$ it gives the estimate. A finite vector fixed by $\rho(\mathfrak L)$ is invariant under the translations by $\mathfrak L\cap\{(x',0,0)\}$ and under the characters of $\mathfrak L\cap\mathsf A$, which gives local constancy and compact support, and its values are fixed by $\rho_1(\mathfrak L\cap\mathsf W_1)$.
\end{proof}

\subsubsection*{Line terms}
Let $\tau^T_0$ be the target zero slice of the pair $(S_1,T)$, a functional on the Schwartz--Bruhat vectors of $\mathscr S_1$. For $t\in\mathbb A_E$ and a Schwartz--Bruhat vector $\Phi$ of $\mathscr S$ put $\ell^{\mathrm{ad}}_t(\Phi)=\tau^T_0(\Phi(x_0t))$ in the mixed model of Theorem~\ref{f1:thm:mx-model}. For $t\in E^\times$ this is the functional $\ell_{x_0t}$ of Proposition~\ref{f1:prop:mx-constant}, because the elements $(0,x_0t\beta,0)$ fill $\mathsf A^T$.

\begin{proposition}[Line terms]\label{f1:prop:tl-line}
Let $\phi$ be a Schwartz--Bruhat vector, $g_0\in U(S)(\mathbb A_F)$, $\phi'=\omega(g_0,1)\phi$, $u,a\in\mathbb A_E^\times$, $\nu\in N_X(\mathbb A_F)$, $h_1\in U(T_1)(\mathbb A_F)$ and $\kappa\in U(T)(\mathbb A_F)$. Put
\[
 L(t;h_1,\kappa)=\tau^T_0\Bigl(\omega_1(1,h_1\kappa)\bigl[\phi'(\kappa^{-1}x_0t)\bigr]\Bigr)\qquad(t\in\mathbb A_E).
\]
Then, for $h=\nu\,m_X(a)\,h_1\kappa$ and all $t\in\mathbb A_E$,
\[
 \ell^{\mathrm{ad}}_t\bigl(\omega(m(u)g_0,h)\phi\bigr)=\upsilon(u)^{r}|u|^{r/2}\;\upsilon(a)^{-n}|a|^{(n-2)/2}\;\tilde\lambda(\det h_1\kappa)\;L\bigl(tua^{-1};h_1,\kappa\bigr).
\]
If $g_0=g_1\in U(S_1)(\mathbb A_F)$ and $\theta_{11},\omega_{11}$ belong to the pair $(S_1,T_1)$, then
\[
 L(t;h_1,\kappa)=\tilde\lambda(\det g_1)^{-1}\,\theta_{11}\Bigl(\omega_{11}(g_1,h_1)\bigl[\omega_1(1,\kappa)\phi(\kappa^{-1}x_0t)\bigr](0)\Bigr).
\]
\end{proposition}
\begin{proof}
By Theorem~\ref{f1:thm:mx-model}(4), $(\omega(m(u)g_0,h)\phi)(x)=\upsilon(u)^r|u|^{r/2}\tilde\lambda(\det h)\,\omega_1(1,h)[\phi'(h^{-1}xu)]$. Since $\nu$ and $h_1$ fix $x_0$ and $m_X(a)^{-1}x_0=x_0a^{-1}$, we have $h^{-1}x_0tu=\kappa^{-1}x_0tua^{-1}$. Corollary~\ref{f1:cor:tl-target} for the pair $(S_1,T)$, with $n'=n-2$, gives $\tau^T_0\circ\omega_1(1,\nu m_X(a))=\upsilon(a)^{-(n-2)}|a|^{(n-2)/2}\tau^T_0$, and $\tilde\lambda(\det m_X(a))=\tilde\lambda(a/\bar a)=\upsilon(a)^{-2}$. The last assertion is the second consequence in Corollary~\ref{f1:cor:tl-target}.
\end{proof}

\begin{proposition}[The line function]\label{f1:prop:tl-function}
Let $\phi=v\otimes\phi_f$, where $\phi_f$ is a finite sum of vectors $\phi_{v_0}\otimes\phi^{v_0}$ with $\phi_{v_0}$ locally constant with compact support in the set of surjective maps in $\mathsf W_{w_0}$, at a split place $v_0=w_0\bar w_0$. Let $n\ge r$, let $K$ be a compact subset of $U(T)(\mathbb A_F)$, and let $L$ be the function of Proposition~\ref{f1:prop:tl-line}.
\begin{enumerate}
\item There are a compact set $C_f\subset\mathbb A_{E,f}$ and an open subgroup $\mathfrak o\subset\mathbb A_{E,f}$ such that, for all $h_1\in U(T_1)(\mathbb A_F)$ and $\kappa\in K$, the function $t\mapsto L(t;h_1,\kappa)$ vanishes for $t_f\notin C_f$, is invariant under the translations of $t_f$ by $\mathfrak o$, and is smooth in $t_\infty$ with
\[
 \sup_{h_1\in U(T_1)(\mathbb A_F)}\ \sup_{\kappa\in K}\ \sup_{t}\,(1+|t_\infty|)^N\bigl|\partial^\alpha_{t_\infty}L(t;h_1,\kappa)\bigr|<\infty
\]
for all $N$ and $\alpha$. The supremum is at most a constant times $p_{j}(v)$ for some $j$ that depends on $N,\alpha$ and the ranks.
\item $\int_{\mathbb A_E}L(t;h_1,\kappa)\,dt=0$.
\item If $n=r$, then $L(t;h_1,\kappa)=0$ whenever the component of $t$ at $w_0$ vanishes. In particular $L(0;h_1,\kappa)=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) By Lemma~\ref{f1:lem:tl-regular}, applied to the model of Theorem~\ref{f1:thm:mx-model} and then to the model of Corollary~\ref{f1:cor:tl-target} for $(S_1,T)$, the vector $\Psi_{t,\kappa}=[\omega_1(1,\kappa)\phi'(\kappa^{-1}x_0t)](0)$ of the pair $(S_1,T_1)$ is the tensor product of a Schwartz function of $t_\infty$ with values in the smooth vectors and a locally constant function of $t_f$ with compact support and finitely many values $e_i$. The dependence on $\kappa_f$ is locally constant and the dependence on $\kappa_\infty$ is continuous for the seminorms, by Lemma~\ref{f1:lem:sl-seminorms}(3) and Lemma~\ref{f1:lem:mx-continuity}. As $\kappa$ ranges over $K$ these finite data range over a finite set, which gives $C_f$ and $\mathfrak o$. By Corollary~\ref{f1:cor:tl-target}, $L(t;h_1,\kappa)=\theta_{11}(\omega_{11}(1,h_1)\Psi_{t,\kappa})$. We show below that each $e_i$ is supported, at $w_0$, on surjective maps of $S_1$ to $T_1$. Theorem~\ref{f1:thm:sl-bound} for the pair $(S_1,T_1)$ with $p=0$ and $N=0$ then bounds $|\theta_{11}(\omega_{11}(1,h_1)(v_1\otimes e_i))|$ by a constant times a seminorm of $v_1$, uniformly in $h_1$. Applied to the archimedean components of $\Psi_{t,\kappa}$ and of its derivatives in $t_\infty$, this gives the estimate.

For the support, let $\mathsf C\subset\mathsf W_{\bar w_0}$ be the span of the components at $\bar w_0$ of $\mathsf A$, of $\mathsf A^T$ for $(S_1,T)$, and of $\operatorname{Hom}(S_1,T_1)$. In the realization on $L^2(\mathsf W_{w_0})$ the operators $\rho(Y)$, $Y\in\mathsf C$, multiply by characters of the linear coordinates
\[
 \pi(Z)=\bigl(Zk,\ h_T(x_0,Z\,\cdot)|_{S_1},\ P_{T_1}Z|_{S_1}\bigr),
\]
and these characters separate the values of $\pi$. In the iterated model, with the pair $(S_1,T_1)$ realized on $L^2(\operatorname{Hom}(S_1,T_1)_{w_0})$, the same operators multiply by the characters of the three variables that correspond to $\pi$, namely the component of $x$ at $w_0$, the component of $x'$ at $\bar w_0$, and the variable of the last realization. An intertwiner between the two realizations commutes with these multiplications and therefore with the multiplication by every bounded Borel function of these variables. Hence the function in the iterated model vanishes outside $\pi(C_0)$, where $C_0$ is the compact support of the moved function at $v_0$, which consists of surjective maps. At $x=x_0t$ and $x'=0$ the last variable lies in the set of all $P_{T_1}Z|_{S_1}$ with $Z\in C_0$, $Zk\in E_{w_0}x_0$ and $Z(S_1)\subset x_0^\perp$. For such $Z$ the image of $k\oplus S_1$ lies in $E x_0\oplus T_1$ and has codimension at most one in $T$, so it equals $Ex_0\oplus T_1$, and $P_{T_1}Z|_{S_1}$ is surjective because $P_{T_1}Zk=0$.

(2) Let $\Lambda(\Phi)=\int_{\mathbb A_E}\ell^{\mathrm{ad}}_t(\Phi)\,dt$. The integral converges for every Schwartz--Bruhat vector $\Phi$, by Lemma~\ref{f1:lem:tl-regular} and the continuity of $\tau^T_0$ in a seminorm. Let $\mathsf R=\{Y\in\mathsf W:Y(S)\subset Ex_0\}$. It is the space $\mathsf L_{x_0}$ of Lemma~\ref{f1:lem:sl-vanish} for the frame of rank zero. An element of $\mathsf R(\mathbb A_F)$ is a sum of elements $(x_0s,0,0)$, $(0,x_0\beta,0)$ and $(0,0,x_0c)$. The first translate $t$ by $s$, the second lie in $\mathsf A^T$ for the pair $(S_1,T)$, and the third multiply the value at $x_0t$ by $\psi_F(\operatorname{Tr}\jmath(x_0t|x_0c))=1$. Hence $\Lambda\circ\rho(Y)=\Lambda$ for $Y\in\mathsf R(\mathbb A_F)$, and Lemma~\ref{f1:lem:sl-vanish} with $p=0$ gives $\Lambda(\omega(g,h)\phi)=0$ for all $g,h$. By Proposition~\ref{f1:prop:tl-line} with $u=a=1$ and $\nu=1$ this is the assertion.

(3) By Theorem~\ref{f1:thm:mx-model}(4), $\omega_1(1,h_1\kappa)[\phi'(\kappa^{-1}x_0t)]$ is a scalar multiple of the value at $x_0t$ of the vector $\omega(g_0,h_1\kappa)\phi$. The proof of Corollary~\ref{f1:cor:mx-regimes}(2), with $p=1>n-r$, shows that this value is zero when the component of $t$ at $w_0$ vanishes.
\end{proof}

\begin{theorem}[Grouped unfolding of the line terms]\label{f1:thm:tl-unfold}
Let $n=r$, let $S=S_1\perp(Ek\oplus Ek^\vee)$ and $T=T_1\perp(Ex_0\oplus Ex_0^\vee)$, let $\phi$ be as in Proposition~\ref{f1:prop:tl-function}, let $\chi$ be a continuous character of the ideles of $E$ of norm one, trivial on rational points, and let $K_T$ be a maximal compact subgroup of $U(T)(\mathbb A_F)$ with $U(T)(\mathbb A_F)=P_X(\mathbb A_F)K_T$. For $g\in U(S)(\mathbb A_F)$ put $G_g(h)=\chi(\det h)\sum_{t\in E^\times}\ell^{\mathrm{ad}}_t(\omega(g,h)\phi)$.
\begin{enumerate}
\item For every real $\sigma$ there is a constant $C_\sigma$ with $\bigl|\sum_{t\in E^\times}L(tb;h_1,\kappa)\bigr|\le C_\sigma|b|^{\sigma}$ for all $b\in\mathbb A_E^\times$, $h_1\in U(T_1)(\mathbb A_F)$ and $\kappa\in K_T$, and
\[
 \sum_{t\in E^\times}L(tb;h_1,\kappa)=|b|^{-1}\sum_{t\in E^\times}\widehat L(tb^{-1};h_1,\kappa),\qquad\widehat L(s)=\int_{\mathbb A_E}L(t)\psi_E(ts)\,dt,
\]
with the self-dual measure. The function $G_g$ is invariant on the left under $P_X(F)$ and integrable on $P_X(F)\backslash U(T)(\mathbb A_F)$.
\item For every $g$,
\[
 \int_{[N_k]}\int_{[U(T)]}\mathcal T\bigl(\omega(\nu g,h)\phi\bigr)\chi(\det h)\,dh\,d\nu=\int_{P_X(F)\backslash U(T)(\mathbb A_F)}G_g(h)\,dh,
\]
and for $g=m(u)g_0$ the right side equals
\begin{align*}
 \upsilon(u)^{r}\int_{K_T}\int_{[U(T_1)]}\int_{E^\times\backslash\mathbb A_E^\times}&\chi\bigl(\tfrac{a}{\bar a}\det h_1\kappa\bigr)\,\tilde\lambda(\det h_1\kappa)\,\upsilon(a)^{-r}\,\Bigl|\frac ua\Bigr|^{r/2}\\
 &\cdot\sum_{t\in E^\times}L\bigl(tua^{-1};h_1,\kappa\bigr)\,d^\times a\,dh_1\,d\kappa .
\end{align*}
\item The integral in (2) for $g=m(u)g_0$ equals $\chi(u/\bar u)$ times the integral for $g=g_0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) The Poisson summation formula for the Schwartz--Bruhat function $t\mapsto L(tb)$ on $\mathbb A_E$ reads $\sum_{t\in E}L(tb)=|b|^{-1}\sum_{t\in E}\widehat L(tb^{-1})$. The terms with $t=0$ are $L(0)=0$ and $\widehat L(0)=\int L=0$, by Proposition~\ref{f1:prop:tl-function}(2),(3). For a Schwartz--Bruhat function $f$ on $\mathbb A_E$ and every $N$ the sum $\sum_{t\in E^\times}|f(tb)|$ is at most a constant times $|b|^{-N}$ for $|b|\ge1$, with a constant that is bounded by a seminorm of $f$ and by the finite support \cite{f1:Tate}. Applied to $L$ for $|b|\ge1$ and to $\widehat L$ for $|b|\le1$, with the uniform bounds of Proposition~\ref{f1:prop:tl-function}(1), this gives the estimate. For $\gamma\in U(T)(F)$ we have $\tau_{\gamma x}\circ\omega(1,\gamma)=\tau_x$ and hence $\ell_{\gamma x}\circ\omega(1,\gamma)=\ell_x$. An element $\gamma\in P_X(F)$ maps $x_0$ to a rational multiple of itself, which gives the invariance of $G_g$. In the coordinates $h=\nu m_X(a)h_1\kappa$ the invariant measure of $P_X(F)\backslash U(T)(\mathbb A_F)$ is $|a|^{-(r-1)}d\nu\,d^\times a\,dh_1\,d\kappa$ on $[N_X]\times(E^\times\backslash\mathbb A_E^\times)\times[U(T_1)]\times K_T$, because the modulus of $m_X(a)$ on $N_X$ is $|a|^{r-1}$. By Proposition~\ref{f1:prop:tl-line}, $|G_g(h)|\,|a|^{-(r-1)}=|u|^{r/2}|a|^{-r/2}|\sum_tL(tua^{-1};h_1,\kappa)|$ for $g=m(u)g_0$, which is integrable by the estimate, since $[N_X]$, $[U(T_1)]$ and $K_T$ have finite volume. Every $g$ has the form $m(1)g$.

(2) By Theorem~\ref{f1:thm:sl-bound} with $p=0$ the function $|\mathcal T(\omega(\nu g,h)\phi)|$ is bounded for $\nu$ in a compact fundamental domain and all $h$, so the order of integration on the left may be exchanged. Corollary~\ref{f1:cor:mx-regimes}(2) gives $\int_{[N_k]}\mathcal T(\omega(\nu g,h)\phi)\,d\nu=\sum_{\xi}\ell_\xi(\omega(g,h)\phi)$ over the nonzero isotropic vectors $\xi$ of $T$, with an absolutely convergent sum. By Witt's theorem these vectors are the vectors $\gamma^{-1}x_0t$ with $\gamma\in P_X(F)\backslash U(T)(F)$ and $t\in E^\times$, so the sum is $\chi(\det h)^{-1}\sum_\gamma G_g(\gamma h)$. Since $G_g$ is integrable, the integral of $\sum_\gamma G_g(\gamma h)$ over $[U(T)]$ is the integral of $G_g$ over $P_X(F)\backslash U(T)(\mathbb A_F)$. The explicit form follows from Proposition~\ref{f1:prop:tl-line} and the measure in (1).

(3) In the explicit form substitute $a\mapsto ua$ in the idele class group. The integrand becomes the integrand for $u=1$ multiplied by $\chi(u/\bar u)\upsilon(u)^{-r}$, and the factor $\upsilon(u)^r$ in front cancels the second factor.
\end{proof}

\begin{theorem}[Constancy of the equal-rank integral]\label{f1:thm:tl-constant}
Let $S$ and $T$ be framed Hermitian spaces of the same rank $r\ge2$, with $S$ isotropic. Let $\gamma$ and $\xi$ be continuous characters of the ideles of $E$ of norm one, trivial on rational points, with $\gamma\xi=1$. Let $\phi=v\otimes\phi_f$ with $v$ smooth and $\phi_f$ a finite sum of vectors $\phi_{v_0}\otimes\phi^{v_0}$, where $\phi_{v_0}$ is locally constant with compact support in $\operatorname{GL}_r(E_{w_0})$ at a split place $v_0=w_0\bar w_0$. Then the function
\[
 I(g)=\gamma(\det g)\int_{[U(T)]}\mathcal T\bigl(\omega(g,h)\phi\bigr)\,\xi(\det h)\,dh
\]
on $U(S)(\mathbb A_F)$ is constant. If $T$ is anisotropic, it is zero.
\end{theorem}
\begin{proof}
The integral converges and $I$ is continuous and invariant on the left under $U(S)(F)$ by Corollary~\ref{f1:cor:sl-integrals}(2) and Theorem~\ref{f1:thm:pair-model}(1). By Proposition~\ref{f1:prop:ex-equal-rank}, $I(gx)=I(g)$ for $x\in\operatorname{GL}_r(E_{w_0})$. The group $SU(S)$ is simply connected and absolutely almost simple, and $SU(S)(F_{v_0})=\operatorname{SL}_r(E_{w_0})$ is not compact. By strong approximation \cite{PR} the group $SU(S)(F)SU(S)(F_{v_0})$ is dense in $SU(S)(\mathbb A_F)$. For $\gamma_0\in SU(S)(F)$ and $s\in SU(S)(F_{v_0})$ we have $I(\gamma_0sg)=I(g\cdot g_{v_0}^{-1}sg_{v_0})=I(g)$, so $I(g_1g)=I(g)$ for $g_1\in SU(S)(\mathbb A_F)$ by continuity, and $I=F\circ\det$ with a continuous function $F$ on the ideles of norm one. Choose isotropic $k,k^\vee$ in $S$ as above. The radical $N_k$ lies in $SU(S)$, so
\[
 I(g)=\int_{[N_k]}I(\nu g)\,d\nu=\gamma(\det g)\int_{[N_k]}\int_{[U(T)]}\mathcal T\bigl(\omega(\nu g,h)\phi\bigr)\xi(\det h)\,dh\,d\nu .
\]
If $T$ is anisotropic, Corollary~\ref{f1:cor:mx-regimes}(2) shows that the inner mean over $[N_k]$ vanishes, and $I=0$. Otherwise choose $x_0,x_0^\vee$ in $T$. Theorem~\ref{f1:thm:tl-unfold}(3) with $\chi=\xi$ gives $I(m(u)g_0)=\gamma(u/\bar u)\xi(u/\bar u)I(g_0)=I(g_0)$ for every idele $u$ of $E$, that is $F(tu/\bar u)=F(t)$. Every idele of norm one has the form $u/\bar u$, by Hilbert's Theorem 90 at each place and because $E/F$ is unramified at the finite places. Hence $F$ is constant.
\end{proof}
The twists of Proposition~\ref{f1:prop:ex-twists}(3) at equal rank satisfy $\gamma\xi=1$. In the notation of Section~\ref{sec:exchange-identity}, with $S=W'$ of rank $n+2$ and $T=V'$ of rank $r+2$, Proposition~\ref{f1:prop:tl-line} and the measure $|a|^{-(r+1)}d^\times a$ give, for the target twist $(\nu^{-1}\tilde\lambda^{-(n+2)/2})\circ\det$ and the variable $b=u/a$, the factor $\widetilde\nu(b)\,|b|^{r+1-n/2}=\widetilde\nu(b)|b|^{e+1}$ in the line integral. This is \eqref{eq:ex-line-exponent} for $\beta=1$, with $\widetilde\nu$ and not its inverse.

\endgroup
\endgroup

\subsection{Exchange of theta integrals}\label{sec:exchange-identity}
We first examine a hyperbolic plane in the source and target. Let $W'=W\perp H_0$, $V'=V\perp H_0$, where $H_0$ is a hyperbolic plane, $\operatorname{rk} W=n$ is even, $\operatorname{rk} V=r$, and $e=r-n/2$. Write $P_A$ for the parabolic stabilizing the new source line and $N_A$ for its radical. For the new frame of rank one the central coordinate $z$ acts on the slice at $x$ by the character $\psi(\operatorname{Tr}(z\langle x,x\rangle/2))$, in the Hermitian convention. The mean over the centre is therefore
\[
 \int_{[Z(N_A)]}\psi(\operatorname{Tr}(z\langle x,x\rangle/2))\,dz
 =\begin{cases}1&\langle x,x\rangle=0,\\0&\langle x,x\rangle\ne0.\end{cases}
\]
Here the trace uses the signed self-dual pairing and the centre has probability measure. For the datum of Theorem~\ref{f1:thm:tl-unfold}, the rank-zero absolute estimate on the original full-rank kernel gives an integrable bound before taking the radical mean. A positive-rank support estimate on the surviving nonzero isotropic slices is not available from this argument. In other cases the absolute convergence of the original integral and its radical mean must be verified for the fitted datum. Thus, writing $c_x(g,h)$ for the radical mean of $t_x(g,h;f)$,
\begin{equation}\label{eq:ex-constant-orbits}
 \int_{[N_A]}\int_{[U(V')]}\Theta(\omega(ng,h)f)\,dh\,dn
 =\int_{[U(V')]}\sum_{\substack{x\in V'\\\langle x,x\rangle=0}}c_x(g,h)\,dh.
\end{equation}
The plane datum has a nontrivial determinant character on the chosen unit coordinates. In the calculation below this forces the zero line slice to vanish in each of the two opposite polarizations. For the nonzero isotropic vectors, choose one $x_0$ and let $P_X$ stabilize $Ex_0$. Witt extension gives a single rational orbit of isotropic lines. For the equal-rank data of Theorem~\ref{f1:thm:tl-unfold}, its grouped unfolding gives the following identity with the identified slices and character factors. For the unequal-rank padded data, Proposition~\ref{prop:ex-actual-plane} proves the grouped unfolding at source line parameter one with the same signed measures. Its proof uses the rank-zero absolute kernel bound and uniform residual line bounds.
\begin{align}
 &\int_{[U(V')]}\sum_{\substack{x\in V'\setminus\{0\}\\\langle x,x\rangle=0}}c_x(g,h)\,dh\notag\\
 &\quad=\int_{P_X(F)\backslash U(V')(\mathbb A_F)}
                  \sum_{\xi\in E^\times}c_{\xi x_0}(g,h)\,dh .\label{eq:ex-line-unfold}
\end{align}
The sum over rational scalars on the right represents a single line. In later Mellin integrals the grouped line sum, rather than the absolute termwise sum, extends through the critical strip.

\subsection{Finite Fourier transforms and the line integral}
At $w\in R$ write $\mathcal O=\mathcal O_w$, $\varpi=\varpi_w$, $q=q_w$, and $\eta=\chi_w^{-1}$ for the nontrivial tame character of $\mathcal O^\times$. Extend $\eta$ to $\mathcal O$ by zero on nonunits. Use the additive transform with $\psi_{\rm sd,w}$ and measure $\operatorname{vol}(\mathcal O)=1$.
\begin{lemma}\label{lem:ex-gauss-line}
The transform of $\eta\one_{\mathcal O^\times}$ at $c\in E_w$ is zero unless $v_w(c)=-1$. If $c=\varpi^{-1}u$ with $u\in\mathcal O^\times$, it equals
\[
 q^{-1}G_w\eta(u)^{-1},\qquad
 G_w=\sum_{t\in(\mathcal O/\varpi)^\times}\eta(t)\psi_{\rm sd,w}(t/\varpi),
 \qquad |G_w|^2=q.
\]
\end{lemma}
\begin{proof}
For $v_w(c)\ge0$ the additive character is trivial on $\mathcal O$, and the integral of $\eta$ over the units is zero. For $v_w(c)<-1$, decompose $\mathcal O^\times$ into classes $t+\varpi\mathcal O$. Each inner integral contains $\int_{\mathcal O}\psi_{\rm sd,w}(c\varpi z)\,dz=0$. For $c=\varpi^{-1}u$ the same decomposition gives
\[
 \int_{\mathcal O^\times}\eta(t)\psi_{\rm sd,w}(ct)\,dt
 =q^{-1}\sum_{t\in(\mathcal O/\varpi)^\times}\eta(t)\psi_{\rm sd,w}(ut/\varpi)
 =q^{-1}\eta(u)^{-1}G_w.
\]
With $\Psi(t)=\psi_{\rm sd,w}(t/\varpi)$ on the residue field, substitute $t=av$ in the squared sum:
\begin{align*}
 |G_w|^2&=\sum_{t,v\in(\mathcal O/\varpi)^\times}\eta(t/v)\Psi(t-v)\\
 &=\sum_{a\in(\mathcal O/\varpi)^\times}\eta(a)
                   \sum_{v\in(\mathcal O/\varpi)^\times}\Psi((a-1)v)\\
 &=q-1-\sum_{\substack{a\in(\mathcal O/\varpi)^\times\\a\ne1}}\eta(a)=q.
\end{align*}
\end{proof}

Let $\ell_+=\ell_1$ and $\ell_-=\ell_0$ denote the residual theta values on the two signed line slices, before their Mellin powers. At a chosen pair $w,\bar w$, the adapted row calculation takes the form
\[
 \det\begin{pmatrix}a_w&*\\0&D_w\end{pmatrix}=a_w\det D_w,
\]
followed by the Fourier transform of the line factor in the conjugate coordinate. A fixed integral reordering of the rows with matrix $C_w$ contributes $\epsilon_w=\chi_w^{-1}(\det C_w)$. In the convention in which the paired Fourier coordinate is $\bar a_w$, Lemma~\ref{lem:ex-gauss-line} gives the product
\[
 \epsilon_w\frac{G_w}{q_w}\chi_w^{-1}(a_w)
                  \chi_w(\varpi_w\bar a_w)
\]
on $a_w\in\mathcal O_w^\times$, $\varpi_w\bar a_w\in\mathcal O_w^\times$, and zero elsewhere. In particular the unit character of the product is $\widetilde\nu_w^{-1}$ on the pair; the inverse character in the Fourier factor comes from $t\mapsto u^{-1}t$ in Lemma~\ref{lem:ex-gauss-line}. Put $\gamma_R=\prod_{w\in R}\epsilon_wG_w/q_w$. Then
\begin{equation}\label{eq:ex-gauss-modulus}
 |\gamma_R|^2=\prod_{w\in R}q_w^{-1}=Q_R^{-1}.
\end{equation}
At an unramified place the self-dual lattice indicator transforms to itself. Define $c\in\mathbb A_f^\times$ by $c_{\bar w}=\bar\varpi_w$ for $w\in R$, and $c_w=1$ at the remaining places. The shift $a\mapsto ac$ takes the finite support into the set of integral ideles that are units at $C_R$, and $|c|=Q_R^{-1}$. Write $\lambda^0$ for the unshifted finite function: it is the inverse unit character at $C_R$ and the integral indicator off $C_R$.

\begingroup
\begin{proposition}[The two finite line terms]\label{c9:finite-line}
Let $W'=W\perp H$ and $V'=V\perp H$ have base-adapted
splittings $A,X$, with $\dim W=n=b+r$, $\dim V=r$.
Write $a_0$ for the fixed self-dual scale idele of the common
oscillator model.  The row datum on $\operatorname{Hom}(W',V')$
is the standard determinant datum of $pI_A^\vee$, where
$p\in M_{b,n}(O_R)$ and $I_A^\vee$ reads the coordinates of $W$.
For the two line operators $\mathcal L_\beta$, $\beta\in\{0,1\}$,
there are fixed $l_\beta\ne0$ and one $\gamma_R$ for each tame
character, with $|\gamma_R|^2=Q_R^{-1}$, such that
\begin{equation}\label{c9:eq:finite-line}
 \mathcal L_\beta(aa_0)
     (v\otimes\Phi_{pI_A^\vee})
 =l_\beta\gamma_R\lambda^0(a_fc)
       \bigl(\mathcal L_{\beta,\infty}(a_\infty)v
                           \otimes\Phi_p\bigr).
\end{equation}
The finite datum on the right is the original lower standard row
function, with the original finite vacuum at every other place.
The same $\gamma_R$ works in both polarizations.  The $l_\beta$
and $a_0$ depend only on the fixed splittings and vacuum
normalizations, before the modulus, tame character, $p$ and $v$.
The formula is valid for every $n\ge r$, including unequal ranks.
\end{proposition}
\begin{proof}
We give the actual finite matrices, since a calculation of the
absolute value alone would not identify the lower kernel.
Work first over $E_R$, write $O=O_R$, and put
$\chi=\widetilde\nu|_{E_R^\times}$.  Extend
$\chi^{-1}$ by zero off $O^\times$, denoting the resulting
function by $\chi_O^{-1}$.  Let
\[
 P_A=(K_A,I_A,L_A),\qquad
 R_A=\begin{pmatrix}K_A^\vee\\ I_A^\vee\\ L_A^\vee\end{pmatrix}
       =P_A^{-1}.
\]
Both matrices are integral.  Order the source coordinates as
$\{K_A\}\sqcup W\sqcup\{L_A\}$ and the combined row indices
as the $b$ prescribed rows followed by the rows of $V'$.
With the fixed permutations of those indices understood, set
\[
 G_X=\begin{pmatrix}
 0&(1_b\ \ 0)&0\\
 K_X&(0\ \ I_X)&L_X
 \end{pmatrix}.
\]
The dual blocks of $X$ give its integral inverse.  Thus
$G_X,R_A\in\operatorname{GL}_{n+2}(O)$ and
$\epsilon=\chi^{-1}(\det(R_AG_X))$ has absolute value one.

For a lower matrix $Y\in M_{r,n}(E_R)$ let $M$ be the square
matrix with rows $p$ and $Y$, in their original order.  The
coordinates integrated in the line slice consist of a row
$z_0\in M_{1,n}(E_R)$, a column $z_1\in M_{r,1}(E_R)$,
and a last coordinate $z_*\in E_R$.  Multiplying the source
and target frame blocks gives the combined standard matrix
\[
 G_XT_\beta R_A,\qquad
 T_1=\begin{pmatrix}
 a_R&z_0&0\\
 0&M&\binom{0_b}{z_1}\\
 0&0&z_*
 \end{pmatrix},\qquad
 T_0=\begin{pmatrix}
 z_*&z_0&0\\
 0&M&\binom{0_b}{z_1}\\
 0&0&a_R
 \end{pmatrix}.
\]
This is the signed coordinate calculation for the two line
splittings: interchanging the line and its Fourier dual
interchanges the first and last diagonal entries; the lower
block $M$ and both integral frame matrices stay the same.
It follows directly that
\[
 \det T_\beta=a_Rz_*\det M,
 \qquad
 T_\beta\in M_{n+2}(O)
 \Longleftrightarrow M\in M_n(O),\ a_R\in O,\ z\in O^{n+r+1}.
\]
Multiplication by $G_X,R_A$ preserves integrality.  Moreover,
for integral matrices the product $a_Rz_*\det M$ is a unit
exactly when all three factors are units.  Consequently the
upper standard datum, in either slice, factors as
\begin{equation}\label{c9:eq:line-triangular-factor}
 \epsilon\,\chi_O^{-1}(a_R)\chi_O^{-1}(z_*)
       \Phi_p(Y)\prod_{i\ne *}\one_O(z_i).
\end{equation}
This proves equality of the actual functions, including their
zero sets; no division by a possibly zero theta value has been made.

The fixed self-dual scale makes the line Fourier character
$\psi_{\rm sd}(\bar a_Rz_*)$.  Every other integrated
coordinate has zero frequency, so its integral is
$\operatorname{vol}(O)=1$.  The final coordinate contributes
\[
 \int_O\chi_O^{-1}(z)\psi_{\rm sd}(\bar a_Rz)\,dz
 =\begin{cases}
   \gamma\,\chi(\varpi\bar a_R),&\varpi\bar a_R\in O^\times,\\
   0,&\text{otherwise},
  \end{cases}
 \qquad |\gamma|^2=Q_R^{-1},
\]
by Lemma~\ref{lem:ex-gauss-line}, applied independently at the
chosen places.  Hence the finite scalar is
\[
 \gamma_R\chi^{-1}(a_R)\chi(\varpi\bar a_R),
 \qquad\gamma_R=\epsilon\gamma,
\]
on $a_R,\varpi\bar a_R\in O^\times$, and zero otherwise.
Neither $\epsilon$ nor $\gamma$ depends on $\beta$.
Outside $R\cup\bar R$ the self-dual lattice vacuum contributes
the integral indicator of $a_f$.  This is exactly
$\gamma_R\lambda^0(a_fc)$ for the shift $c$ already fixed above.
In particular its value at zero is zero in both polarizations.

To fix the remaining constant, form the source and target mixed
models using these same adapted frames.  Their composite line
splitting has the block frame just computed.  In self-dual
coordinates its finite zero term sends the adapted vacuum to
the lower vacuum, and its real zero term is the Gaussian partial
evaluation defining $\mathcal L_{\beta,\infty}$.  The comparison
with the chosen common vacua is one nonzero fixed scalar
$l_\beta$: the source Gaussian has nonzero value and nonzero
Gaussian integral in these coordinates.  The coordinate scale is
the original $a_0$ in both cases.  The mixed-model identity
of Theorem~\ref{f1:thm:mx-model}, or direct partial Fourier
inversion on a simple tensor, now yields
\eqref{c9:eq:finite-line}.  Density and continuity extend the
identity to every real Schwartz vector.  All integrations
in this calculation are finite-place compact integrals or
Schwartz integrals; the global theta integral has not yet been
interchanged with them.
\end{proof}

\begin{corollary}[The line factor with the full pair character]
\label{c9:finite-line-kernel}
For the rank-twisted character $\nu^{-1}\upsilon_1^{(n+2)/2}$
on the upper pair, an integral finite target point fixes the
upper standard datum.  Thus after the target compact average
\eqref{c9:eq:finite-line} gives the two line values in
Section~\ref{sec:exchange} with the same lower theta kernel
and its full pair characters.  This introduces no additional
finite scalar depending on the target point.
\end{corollary}
\begin{proof}
At a chosen split place the target point $h$ sends the row
function to $\Phi(h^{-1}\,\cdot)$.  Multiplication of its
variable rows by $h^{-1}$ multiplies its inverse determinant
character by $\chi(\det h)$.  The full pair multiplier at this
integral point is $\chi(\det h)^{-1}$, so the two cancel.
Off the chosen places the integral point fixes the vacuum and
the unramified splitting character is one on its determinant.
The finite part of the target compact point can therefore be
removed before applying \eqref{c9:eq:finite-line}; its real
part changes only the real Schwartz vector.  The source and
target mixed-model Levi laws reduce the rank twist by the
one fixed splitting character contributed by the removed
plane.  The remaining pair character is exactly
$\nu^{-1}\upsilon_1^{n/2}$.  The common-model theta functional
is unchanged, proving the claimed kernel identity.
\end{proof}
\endgroup

\begin{proposition}[Signed plane comparison]\label{hyp:ex-line}
Let both one-plane splittings $W^+=H_0\perp W$ and $V^+=H_0\perp V$ be adapted, with $\operatorname{rk}W=n\ge r=\operatorname{rk}V$. For their padded standard determinant datum, the row and conjugate Fourier factors above give both signed line values with their fixed vacuum scalars. After translation by the fixed scale idele $a_0$, each has the form
\[
 \ell_\beta(aa_0;h,k)=l_\beta\gamma_R\lambda^0(a_fc)
                            K_\beta(a_\infty;h,k),\qquad\beta\in\{0,1\},
\]
with $l_\beta\ne0$ independent of the tame character. The opposite polarization uses the conjugate-inverse line coordinate; its scalar phase follows the same signed coordinate convention. At source line parameter $u=1$, the Iwasawa and Weil comparison gives the factor
\[
 |a|^{r+1}\widetilde\nu(a)|a|^{-(n+2(1-\beta))/2}
\]
in the line integral. At equal rank the same statement after the multiplicative substitution $a\mapsto au$ holds for every source line parameter $u$. At unequal rank the general direct formula has the additional factor $\upsilon(u)^{r-n}|u|^{(n-r)/2}$ displayed in \eqref{eq:ex-actual-line-factor}; every plane-removal application below uses $u=1$. The residual unipotent phases and determinant twists agree with the lower theta kernel. The real families $K_\beta$ satisfy, after integration over the residual quotient and compact group, Schwartz moment bounds of every order in each line variable (bounded near zero and rapidly decreasing at infinity). The lower period is continuous on the real Schwartz space. The two signed slices $\ell_+,\ell_-$ satisfy the partial Fourier relation after identification of the rational line and its dual: with the rational additive character and self-dual measure, $\ell_-(b;h,k)=\int_{\mathbb A}\ell_+(t;h,k)\psi(t\bar b)\,dt$. The finite scale in the identification gives the normalized pairing $\psi_{\rm sd,w}$. The quotient measures agree on the two sides.
\end{proposition}
\begin{proof}
Proposition~\ref{c9:finite-line} computes both actual finite line
functions with the same Gauss factor and fixed scale.
Proposition~\ref{prop:ex-actual-plane} proves the full pair
characters, the precise source-Levi scope, the residual support
and moment bounds, and the self-dual Poisson comparison. Its
proof establishes these inputs before applying the abstract
continuation argument of Proposition~\ref{prop:ex-line-hol}.
\end{proof}
In particular, the proposition identifies the phase and support in both polarizations, not just the norm in \eqref{eq:ex-gauss-modulus}. At equal rank the grouped unfolding is also given by Theorem~\ref{f1:thm:tl-unfold} under its full-rank support and character conditions; its use does not require a positive-rank support bound for the surviving line. The finite constants and reflected Fourier identification are computed in Proposition~\ref{c9:finite-line} and Proposition~\ref{prop:ex-actual-plane}. The row factor at zero vanishes by the unit condition; the opposite line value at zero vanishes by $\int_{\mathcal O^\times}\eta(t)\,dt=0$ at a chosen place. The Iwasawa factor simplifies to
\begin{align}
 |a|^{r+1}\widetilde\nu(a)|a|^{-(n+2(1-\beta))/2}
 &=\widetilde\nu(a)|a|^{r-n/2+\beta}\notag\\
 &=\widetilde\nu(a)|a|^{e+\beta}.\label{eq:ex-line-exponent}
\end{align}
We use $\pi_1(a)=a$ and $\pi_0(a)=\bar a^{-1}$; the conjugation and inversion preserve multiplicative Haar measure.

For the finite Mellin factor at real $s>1$, let $V_f=\operatorname{vol}(\widehat{\mathcal O}_E^\times)$ in the product multiplicative measure. The unit covariance of $\lambda^0$ makes its product with $\widetilde\nu$ constant on each unit coset. Substituting $b=a_fc$ gives
\begin{align}
 &\int_{\mathbb A_f^\times}\gamma_R\lambda^0(a_fc)\widetilde\nu_f(a_f)|a_f|^s\,d^\times a_f\notag\\
 &\quad=\gamma_R\widetilde\nu_f(c)^{-1}|c|^{-s}
          \int_{\mathbb A_f^\times}\lambda^0(b)\widetilde\nu_f(b)|b|^s\,d^\times b\notag\\
 &\quad=\gamma_R\widetilde\nu_f(c)^{-1}Q_R^s V_f
       \prod_{w\notin C_R}\left(\sum_{j\ge0}\widetilde\nu_w(\varpi_w)^jq_w^{-js}\right)\notag\\
 &\quad=\gamma_R\widetilde\nu_f(c)^{-1}Q_R^sV_f L^{C_R}(s,\nu).\label{eq:ex-finite-mellin}
\end{align}
All series here converge absolutely. The square of the modulus of the conductor factor is $Q_R^{2s-1}$. If the coordinate includes the additional scale $a_0$, the change of variable to remove it must also retain its character and norm. In comparisons at fixed $a_0$ the character has modulus one and the norm is independent of the tame character.

\begin{proposition}[Grouped line continuation]\label{prop:ex-line-hol}
Let two line families have the finite factorization, Schwartz moment bounds, self-dual Fourier relation and two vanishing zero terms stated above. Then their grouped Mellin integral extends to an entire function. On the direct half-plane $\Re s>1$ it has the finite factor \eqref{eq:ex-finite-mellin}; on the opposite half-plane it has the reflected expression at $1-s$.
\end{proposition}
\begin{proof}
Let $K$ be the compact subgroup in the line Iwasawa decomposition and set $D=(E^\times\backslash\mathbb A^\times)\times[U(V)]\times K$. In the direct coordinates define
\[
 Z_s(a,h,k)=\widetilde\nu(a)|a|^s\sum_{\xi\in E^\times}\ell_+(\xi a;h,k).
\]
We absorb the fixed idele $u$ by multiplicative translation. For $x=\Re s>1$, nonnegative unfolding over $E^\times$, followed by the finite local calculation, bounds the integral of the absolute termwise sum by a constant times
\begin{align*}
 &\prod_{w\notin C_R}(1-q_w^{-x})^{-1}\\[-2pt]
 &\quad\cdot\int_{\mathbb A_\infty^\times}\int_{[U(V)]\times K}
        |K_1(a_\infty;h,k)|\prod_{\tau\in\Phi}|a_\tau|^{2x}
          \,dh\,dk\,d^\times a_\infty.
\end{align*}
The first factor is a partial Dedekind zeta value. In the second, write $a_\tau=t_\tau e^{i\theta_\tau}$ and $d^\times a_\tau=c_\tau t_\tau^{-1}dt_\tau d\theta_\tau$. The stated moment bounds majorize each radial integral by a constant times
\[
 \int_0^1 t^{2x-1}\,dt+\int_1^\infty t^{2x-1}(1+t)^{-M}\,dt<\infty
 \qquad(M>2x).
\]
The same estimate holds for the opposite slices in the reflected coordinate, with $K_0$. Consequently both signed unfolded Mellin integrals are absolutely convergent in their respective direct regions.

For $f_a(t)=\ell_+(at;h,k)$, substitute $u=at$ in the Fourier integral:
\begin{align*}
 \widehat f_a(b)&=\int_{\mathbb A}\ell_+(at;h,k)\psi(t\bar b)\,dt\\
 &=|a|^{-1}\int_{\mathbb A}\ell_+(u;h,k)\psi(u\overline{\bar a^{-1}b})\,du\\
 &=|a|^{-1}\ell_-(\bar a^{-1}b;h,k).
\end{align*}
Poisson summation on $E$ gives $\sum_{b\in E} f_a(b)=\sum_{b\in E}\widehat f_a(b)$. Both zero terms vanish, so
\begin{equation}\label{eq:ex-poisson-line}
 |a|\sum_{\xi\in E^\times}\ell_+(\xi a;h,k)
 =\sum_{\xi\in E^\times}\ell_-(\xi\bar a^{-1};h,k).
\end{equation}
Since $\widetilde\nu(\bar a^{-1})=\widetilde\nu(a)$, multiplication of \eqref{eq:ex-poisson-line} by $\widetilde\nu(a)|a|^{s-1}$ gives the opposite Mellin integrand with exponent $1-s$. For $M_0>1$ the preceding estimates imply
\[
 \int_D |Z_0|\bigl(|a|^{M_0}+|a|^{1-M_0}\bigr)\,d\mu<\infty.
\]
For $1-M_0\le\Re s\le M_0$ this bounds $|Z_s|$ by an integrable function independent of $s$. For every triangle $\Delta$ in the strip,
\[
 \int_{\partial\Delta}\int_D Z_s\,d\mu\,ds
 =\int_D Z_0\left(\int_{\partial\Delta}\exp(s\log|a|)\,ds\right)d\mu=0.
\]
Continuity by dominated convergence and Morera's theorem prove holomorphy in the strip. As $M_0$ is arbitrary, the grouped integral is entire. In the two absolute half-planes the substitutions above give the respective Euler products.
\end{proof}
For real $x\le1$, the nonnegative termwise unfolding in either direct coordinate instead gives the product $\prod_{w\notin C_R}(1-q_w^{-x})^{-1}$ when $x>0$, and divergent local sums when $x\le0$. If the real factor is nonzero on a set of positive measure, the absolute termwise integral diverges. Thus the value at the boundary in Proposition~\ref{prop:ex-line-hol} uses the grouped sum and continuation. In particular, the two endpoint estimates do not justify termwise interchange at $x=1$.

\subsection{Prescribing the real vector in plane descent}
The constant term of an upper theta integral must reach the real vector used in the lower pair. A construction on the isotropic cone permits this choice for arbitrary Schwartz vectors. For the lower pair let $v$ be a real Schwartz vector, let $x_B$ span the new target line, and put $j=n/2$. At each real place the orbit map $g\mapsto gx_B$ of the unitary group has a smooth local section $g(x)$ on the nonzero isotropic cone, by Witt extension and the submersion theorem. Choose a nonnegative smooth function $\beta$ supported in this chart with $\beta(x_B)>0$. Extend the section and bump to a small tubular neighborhood; shrink the support so that $1/2<|a_\tau|^2<2$ whenever the cone coordinate $x=k^{-1}x_Ba$ lies in the support. Here $k$ belongs to the compact real group used in Iwasawa coordinates.

First extend $v$ from the lower pair $(W,V)$ to a real Schwartz vector
$v^B$ for $(W,V^+)$ whose target zero term is $v$. In the target mixed
model, tensor $v$ with a Schwartz function of the removed variables having
value one at zero, and apply the inverse partial Fourier transform. The
source slices of the upper pair take values in this intermediate space.
In the signed mixed model of weight $\gamma_\tau=j-\mu_\tau$ prescribe the upper slices
\[
 v'_x=\beta(x)\omega_\gamma(1,g(x))v^B.
\]
Smoothness of the real Weil action in the Schwartz topology and compact support in $x$ make these a Schwartz family. At $x=k^{-1}x_Ba$ the product $kg(x)$ preserves the line of $x_B$, with line action $a$ and residual action $h$. Its determinant is $(a/\bar a)\det h$. In the mixed action at line coordinate zero the unipotent phase is one. The removed $n$ complex coordinates contribute the half-density $|a|^j$. The difference between the weight $j$ and $\gamma$ gives the factor $\prod_{\tau\in\Phi}(a_\tau/|a_\tau|)^{-2\mu_\tau}$. The angular part of $\widetilde\nu$ cancels this factor. Thus the real cone integrand, after the residual invariant integration, is the lower functional on $v$ multiplied by
\[
 \beta(k^{-1}x_Ba)|a|^{j+s}
 \prod_{\tau\in\Phi}(a_\tau/|a_\tau|)^{2\mu_\tau-2\mu_\tau}.
\]
The average of this multiplier is
\begin{equation}\label{eq:ex-cone-positive}
 B(s)=\int_{K_\infty\times\mathbb A_\infty^\times}
              \beta(k^{-1}x_Ba)|a|^{j+s}\,dk\,d^\times a.
\end{equation}
It is entire by the compact shell support. For real $s$ the integrand is nonnegative and positive near $(1,1)$, so $B(s)>0$. In particular, the cone image of $v'$ is $B(s)v$ in the period functional. This construction uses the exact mixed zero-evaluation and half-density laws in Proposition~\ref{hyp:ex-line}; a norm comparison alone would not cancel the angular factors.

For a fixed weight, define the positive conductor products (when the indicated Hecke values are nonzero)
\begin{equation}\label{eq:ex-line-products}
 L_*(k)=Q_R^{k^2}\prod_{i=1}^k|L^{C_R}(i,\nu)|^2\quad(k\ge0),
 \qquad L_*(-k)=L_*(k)^{-1}\quad(k\ge0).
\end{equation}
For $e\ge0$ the direct line factor from \eqref{eq:ex-line-exponent} and \eqref{eq:ex-finite-mellin} has squared modulus, up to the character-independent real and Haar factors,
\[
 Q_R^{2(e+1)-1}|L^{C_R}(e+1,\nu)|^2=\frac{L_*(e+1)}{L_*(e)}.
\]
For $e=-k<0$ the reflected exponent is $1-(e+1)=k$, giving instead $Q_R^{2k-1}|L^{C_R}(k,\nu)|^2=L_*(e+1)/L_*(e)$. Both formulas account for the finite Gauss norm; using an unnormalized Gauss sum would change the exponent in the product. The plane descent of an equality of periods follows by applying \eqref{eq:ex-constant-orbits}--\eqref{eq:ex-poisson-line} on each side, when the two signed plane comparisons of Proposition~\ref{hyp:ex-line} match the prescribed lower datum. The prescribed lower vector can be retained through the full tower, as shown in Proposition~\ref{prop:ex-prescribed-core}. The two equal-rank exchanges are then applied successively: the second takes the first output as its prescribed input.

\subsection{Matched row and column data}
Use $a+b=m$ with $m$ even for the dimensions of the two complementary frames in this subsection. Write $E_R=\prod_{w\in R}E_w$, $O_R=\prod_{w\in R}\mathcal O_w$, and put $\chi_0(d)=\widetilde\nu(d)|d|^{m/2}$ on $E_R^\times$. For $k\in\operatorname{GL}_m(E_R)$ define
\[
 X(k)=(0\ I_a)k^{-1}\in M_{a,m}(E_R),\qquad
 Y(k)=k\binom{I_b}{0}\in M_{m,b}(E_R).
\]
Then $X(k)Y(k)=0$. Call a column matrix integral primitive if it has an integral left inverse; equivalently its image is a direct summand of the standard integral module. A full-rank column matrix $Z\in M_{m,d}(E_R)$ determines a lattice
\[
 L_Z=\{v\in E_R^d:Zv\in O_R^m\}.
\]
Indeed a nonzero $d\times d$ minor bounds the inverse of $Z$ on its image, and sufficiently divisible columns have integral image. Choose $r$ with $r^{-1}O_R^d=L_Z$. The matrix $Zr^{-1}$ is integral primitive: if its image has a vector divisible by a uniformizer in the ambient lattice, the inverse image of the divided vector is integral by the equality defining $L_Z$. Conversely, primitivity implies $(Zr^{-1})^{-1}(O_R^m)=O_R^d$. Thus $r$ has a unique class in $\operatorname{GL}_d(O_R)\backslash\operatorname{GL}_d(E_R)$. On the open sets where a chosen minor stays invertible the class is locally constant, because integrality and primitivity are open conditions. On a compact subset of the full-rank locus only finitely many such classes occur.

For a compactly supported function $f$ on the full-rank locus, with right covariance $f(Zu)=\chi_0(\det u)^{-1}f(Z)$ for $u\in\operatorname{GL}_d(O_R)$, define
\[
 \mathcal S f(Z)=\sum_{r\in\operatorname{GL}_d(E_R)/\operatorname{GL}_d(O_R)}
                  \chi_0(\det r)f(Zr).
\]
Here and below a sum over a coset space uses one representative per coset. The summand is independent of the representative and only finitely many summands contribute at each $Z$. The decomposition of full-rank points uses $Zr^{-1}$, with left cosets for $r$. A common system of left and right representatives can be chosen as follows. At one local factor write $g=uDv$ by Smith reduction, with $u,v$ integral invertible and $D$ diagonal. The symmetric matrix $uDu^{\mathsf T}$ belongs to $g\operatorname{GL}_d(O_R)$, since it equals $g(v^{-1}u^{\mathsf T})$. Choose a symmetric representative for every right coset, at all local factors. The automorphism $g\mapsto g^{-\mathsf T}$ preserves the integral subgroup and hence permutes the right cosets. On a symmetric representative it equals inversion. Thus the inverses of the chosen representatives also form a full right-coset system, which says exactly that the original representatives form a left-coset system. We call a row function $\Phi$ and column function $\Psi$ matched if they have the indicated covariance in their respective fibers and
\begin{equation}\label{eq:ex-matched}
 \mathcal S(\Phi^{\mathsf T})(X(k)^{\mathsf T})
 =\chi_0(\det k)\mathcal S\Psi(Y(k))
 \qquad(k\in\operatorname{GL}_m(E_R)),
\end{equation}
where $\Phi^{\mathsf T}(Z)=\Phi(Z^{\mathsf T})$.

\begin{lemma}\label{lem:ex-match}
Suppose $\Phi,\Psi$ have primitive integral support and satisfy \eqref{eq:ex-matched} for integral $k$. Then they satisfy \eqref{eq:ex-matched} for every $k\in\operatorname{GL}_m(E_R)$.
\end{lemma}
\begin{proof}
Take the two unique multiplying classes $r,u$ for which $r^{\mathsf T}X(k)$ and $Y(k)u$ are integral primitive. Put $j=k\operatorname{diag}(u,r^{-\mathsf T})$. Its complementary frames are precisely $r^{\mathsf T}X(k)$ and $Y(k)u$. The primitive column image is the kernel of the primitive row map: both are saturated of rank $b$, and the inclusion follows from $X(k)Y(k)=0$. Split the row surjection integrally and complete the column basis to $i\in\operatorname{GL}_m(O_R)$. Thus $X(i)=r^{\mathsf T}X(k)$, $Y(i)=Y(k)u$. The change from $j$ to $i$ has block form $\left(\begin{smallmatrix}I_b&B\\0&I_a\end{smallmatrix}\right)$, so
\[
 \det i=\det j=\det k\,\det u\,\det r^{-1}.
\]
The integral matching identity at $i$ becomes
\[
 \chi_0(\det r)\Phi(r^{\mathsf T}X(k))
 =\chi_0(\det k)\chi_0(\det u)\Psi(Y(k)u).
\]
Primitive support forces all other summands in \eqref{eq:ex-matched} to vanish, proving the identity.
\end{proof}

Let $\mathcal L$ and $\mathcal L'$ denote the large and small theta integral as linear maps on row and column functions. For the large target action assume the signed split formula
\begin{equation}\label{eq:ex-target-covariance}
 \chi_0(\det g)\mathcal L(\Phi(g\cdot))=\mathcal L(\Phi)
 \qquad(g\in\operatorname{GL}_a(E_R)).
\end{equation}
The target change of variable here is right translation on its quotient; the inverse determinant character and the half-density in the Weil action produce $\chi_0(\det g)$. Proposition~\ref{prop:ex-full-pair-covariance} proves this formula for the actual complementary pair characters from the signed split action. Decompose $\Phi$ into the finitely many parts $\Phi_r$ on which $Zr^{-1}$ is integral primitive for $Z=X^{\mathsf T}$. Apply \eqref{eq:ex-target-covariance} with $g=r^{\mathsf T}$ to each part. Then
\[
 \mathcal L(\Phi)=\mathcal L(P\Phi),\qquad
 (P\Phi)(X)=\one_{X^{\mathsf T}\text{ integral primitive}}
     \sum_{r\in\operatorname{GL}_a(E_R)/\operatorname{GL}_a(O_R)}
              \chi_0(\det r)\Phi(r^{\mathsf T}X).
\]
For an integral primitive $X=X(k_X)$ choose $k_X\in\operatorname{GL}_m(O_R)$. By \eqref{eq:ex-matched},
\[
 (P\Phi)(X)=\chi_0(\det k_X)\mathcal S\Psi(Y(k_X)).
\]
The left side shows that the right side is independent of the completion. Hence $\mathcal L(\Phi)$ depends only on $\Psi$ on the space of matched pairs. This proves the linear factorization without choosing an unrelated row for each translate. The difference $\mathcal D_C(\Psi)=\mathcal L(\Phi)-C\mathcal L'(\Psi)$ therefore defines a linear map on the column projection of that space for every $C\in\C$.

For $G\in\operatorname{GL}_m(E_R)$, $d=\det G$, the pair
\[
 \bigl(\chi_0(d^{-1})\Phi(\cdot G^{-1}),\ \Psi(G\cdot)\bigr)
\]
is matched: apply \eqref{eq:ex-matched} at $G^{-1}k$, where $X(G^{-1}k)=X(k)G$ and $Y(G^{-1}k)=G^{-1}Y(k)$,; for the displayed pair substitute $k\mapsto Gk$. With the indicated row and column actions the source multiplier of the large integral is
\[
 (\widetilde\nu^{-1}\upsilon^b)(d)^{-1}|d|^{a/2}\chi_0(d^{-1})
 =\upsilon(d)^{-b}|d|^{-b/2},
\]
where $\upsilon$ is the splitting character. The small model reads the inverse conjugate-transpose component and has the same multiplier $\upsilon(d)^{-b}|d|^{-b/2}$ with the prescribed twist. Proposition~\ref{prop:ex-full-pair-covariance} identifies these two factors in the actual full pair kernels. Consequently the kernel of $\mathcal D_C$ is invariant under the full semilocal linear group. In particular it is invariant under nonunit dilations. Integral invariance alone would not suffice for the next argument.

\subsection{Primitive finite Fourier coefficients}
Let $s\in M_{b,m}(O_R)$ be an integral primitive row frame, $\eta$ a determinant character of $\operatorname{GL}_b(O_R)$ extended by zero on nonunits, and
\[
 \Psi_s(y)=\one_{M_{m,b}(O_R)}(y)\eta(\det sy).
\]
For clarity we use the scalar notation $\eta$ on $O_R^\times$ inside the determinant. Let $K_R=\operatorname{GL}_m(O_R)$ have probability measure.

\begin{lemma}[Generation from one positive multiple]\label{lem:ex-cyclic}
Let $p=r\Psi_s$ be compactly supported and locally constant, with
$r\ge0$. Suppose $p(x)\ne0$ for an integral $x$ with $sx=I_b$.
Then the algebraic span of the $\operatorname{GL}_m(E_R)$-translates
of $p$ contains every locally constant function $\Psi$ supported on
the integral primitive columns and satisfying
\[
 \Psi(yu)=\eta(\det u)\Psi(y)
       \qquad(u\in\operatorname{GL}_b(O_R)).
\]
In particular it contains $\Psi_s$ and every column matched for the
character $\eta^{-1}$.
\end{lemma}
\begin{proof}
The set of integral primitive columns is compact, so $\Psi$ is a
Schwartz--Bruhat function. Choose uniformizers
$\pi=(\varpi_w)_{w\in R}$ and $c\ge1$ such that
\[
 \Psi(y+\pi^c t)=\Psi(y)
       \quad(t\in M_{m,b}(O_R),\ y\in M_{m,b}(E_R)).
\]
Such a $c$ exists by compactness of the support and local constancy.
The complementary idempotents $xs$ and $1-xs$ give
\[
 d=xs+\pi^{-c}(1-xs),\qquad d^{-1}=xs+\pi^c(1-xs).
\]
For $k\in K_R$ and $z=dky$ with $p(z)\ne0$, put
$U=sz\in\operatorname{GL}_b(O_R)$. Then
\[
 y=k^{-1}xU+\pi^c k^{-1}(z-xU).
\]
The last parenthesized matrix is integral. Translation invariance and
right covariance therefore give
$\Psi(y)=\Psi(k^{-1}x)\eta(\det U)$. On the same locus
$p(z)=r(z)\eta(\det U)$ and $|p(z)|=r(z)$, so for every $y$,
\[
 \Psi(k^{-1}x)p(dky)=|p(dky)|\Psi(y).
\]
When $p(dky)=0$ the equality is immediate. The function
$A(y)=\int_{K_R}|p(dky)|\,dk$ is constant on the primitive columns:
$K_R$ acts transitively on them, and its Haar probability is right
invariant. Also $A(x)>0$, because $dx=x$, $p(x)\ne0$, and $p$ is
locally constant. Since $\Psi$ is zero elsewhere, integration gives
\[
 A(x)\Psi(y)=\int_{K_R}\Psi(k^{-1}x)p(dky)\,dk.
\]
As a function of $k$ with values in the space of test functions, the
integrand is locally constant. Its compact average is a finite linear
combination of translates of $p$, proving the assertion. Finally,
if $(\Phi,\Psi)$ is an integral matched pair for $\chi=\eta^{-1}$,
compare $k$ and $k\operatorname{diag}(u,1)$ in the matching relation.
Their inverse last rows agree, while their first columns are $Y(k)$
and $Y(k)u$. This gives
$\Psi(Y(k)u)=\chi(\det u)^{-1}\Psi(Y(k))$, the required covariance.
\end{proof}

For one residue field $k_w=\mathcal O_w/\varpi_w$, choose a nontrivial additive character $\psi_0$ of $k_w$. For a matrix $T\in M_b(k_w)$ consider
\[
 G(T)=\sum_{r\in\operatorname{GL}_b(k_w)}\eta(\det r)\psi_0(\operatorname{tr}(Tr)).
\]
Here $\eta$ on $k_w^\times$ is nontrivial. If $T$ is singular, choose $A$ with $TA=T$ and $\eta(\det A)\ne1$, by acting nontrivially on a line of $\ker T$. Substituting $r=Ar'$ shows $G(T)=\eta(\det A)G(T)$, hence $G(T)=0$. If $T$ is invertible, $r'=Tr$ gives $G(T)=\eta(\det T)^{-1}G(I_b)$. Orthogonality on the additive matrix space gives
\begin{align*}
 \sum_{T\in M_b(k_w)}|G(T)|^2
 &=\sum_{r,r'\in\operatorname{GL}_b(k_w)}\eta(\det(r(r')^{-1}))
                  \sum_{T\in M_b(k_w)}\psi_0(\operatorname{tr}(T(r-r')))\\
 &=q_w^{b^2}|\operatorname{GL}_b(k_w)|.
\end{align*}
Consequently $|G(I_b)|^2=q_w^{b^2}$, and the multiplier detects exactly the invertible residue indices.

Use integral columns $L,K_0$ with dual rows $L',K'$ in the adapted splitting; thus $L'L=K'K_0=I_b$ and $L'K_0=K'L=0$. At a single chosen place define
\[
 p_0(y)=\sum_{r\in M_b(k_w)}\eta(\det r)
           \Psi_{K'}(y+L\varpi_w^{-1}\widetilde r K'y),
\]
where $\widetilde r$ lifts $r$ and $\eta(\det r)=0$ for singular $r$. With $g=-\varpi_w^{-1}I_m$ the argument $z=gy+L\varpi_w^{-1}\widetilde r K'gy$ of a nonzero summand satisfies
\[
 y=L\widetilde r K'z-\varpi_w z,\qquad L'y\equiv\widetilde r K'z\pmod{\varpi_w}.
\]
Thus $\eta(\det r)\Psi_{K'}(z)=\Psi_{L'}(y)$. The whole sum $p_0(gy)$ is a nonnegative integer multiple of $\Psi_{L'}(y)$. At $y_0=L-\varpi_w K_0$, the $r=I_b$ term has $z=K_0$ and value one, and $L'y_0=I_b$. Taking products at the chosen places and applying Lemma~\ref{lem:ex-cyclic} proves that the primitive projected vector generates the original standard column span. At the conductor-normalized central index, the shear $1+L\varpi_w^{-1}\widetilde rK'$ acts by $\psi_0(\operatorname{tr}(Tr))$ in the central Fourier coefficient. This last action uses the exact adapted signed coordinates: the finite Gauss calculation alone is a calculation on matrix functions, not an evaluation of a global period.

\subsection{Fourier uniqueness and reduction of the integral index}
We now work on the source with one additional hyperbolic plane, with isotropic line vectors $u,u'$ and the complementary isotropic $p$-frame $k$. Use the two line shifts $n_+(a),n_-(b)$ indexed by adelic rows $a,b\in\mathbb A^{1\times p}$. The first sends $u$ to $u-ka^*$ and both fix $k$. In the adapted central coordinate $z_D$ their commutation law is
\begin{equation}\label{eq:ex-commutator}
 n_+(a)n_-(b)=z_D(-a^*b)n_-(b)n_+(a).
\end{equation}
Here $z_D$ reads the skew central component. For a nonsingular rational skew matrix $T$ take the central Fourier coefficient $f_T$ with positive character in its defining average. Thus $f_T(z_D(M)g)=\psi(-\operatorname{Tr}(TM))f_T(g)$. Define the two means
\[
 U_g(a)=\int_{[b]} f_T(n_-(b)n_+(a)g)\,db,\quad
 V_g(b)=\int_{[a]} f_T(n_+(a)n_-(b)g)\,da.
\]
The brackets in these integrals denote $E^{1\times p}\backslash\mathbb A^{1\times p}$. We use the signed Heisenberg multiplication law \eqref{eq:ex-commutator} on the actual mixed model; its character is independent of the choices of Haar measures.

\begin{lemma}[Opposite means]\label{lem:ex-opposite}
The full adelic function $U_g$ determines the full function $V_g$, and conversely. For every adelic $a$,
\[
 V_{n_+(a)g}(b)=\psi(\operatorname{Tr}(-Ta^*b))V_g(b),\quad
 U_{n_+(a)g}(a')=U_g(a'+a).
\]
\end{lemma}
\begin{proof}
For a rational row $a_0$, commute $n_+(a_0)$ through $n_-(b)$ using \eqref{eq:ex-commutator} and use rational automorphy. The sign convention gives
\[
 U_g(a_0+a)=\int_{[b]}\psi(\operatorname{Tr}(-Ta_0^*b))
                           f_T(n_-(b)n_+(a)g)\,db .
\]
As $a_0$ runs through rational rows the characters exhaust the dual of $[b]$, since $T$ is invertible. Fourier uniqueness gives the integrand as a function on $[b]$ for each $a$, and continuity upgrades equality almost everywhere to equality everywhere. The commutation law gives the corresponding integrand in $V_g$. Interchange the two lines for the converse. Finally commute $n_+(a)$ through $n_-(b)$ in $V_{n_+(a)g}$ and translate the integrated variable $a'$ by $a$; the central factor is $\psi(\operatorname{Tr}(-Ta^*b))$. The formula for $U$ follows by the additive law of the positive line shifts.
\end{proof}

The straightening of the composite frame $(u,k)$ uses shear
invariance in both line polarizations. At a chosen split place,
let $l$ be the primitive row of the standard column datum and let
$k_1$ be a column with $lk_1=0$. The elementary family is
$S_w:y\mapsto y+k_1wly$. Lemma~\ref{f1:lem:ex-shear} proves
that invariance under this family extends to every shear
$y\mapsto y+k_1c'y$ with $c'k_1=0$, on its admissible domain.
Its proof applies compact finite averaging to the actual
signed split action, in each of the two polarizations.

For the composite central frame $(u,k)$, the skew projection of
the off-diagonal coordinates is $b-c^*$. Its quotient map sends
probability Haar measure to probability Haar measure, and the
character of the bordered index $0\oplus T$ reads only the lower
diagonal block. Thus Lemma~\ref{f1:lem:ex-bordered} gives
\begin{equation}\label{eq:ex-bordered}
 f_{0\oplus T}(g)=\int_{[z]}U_{z_A(z)g}(0)\,dz,
\end{equation}
with the corresponding formula for $V$ on the opposite frame.
Proposition~\ref{f1:prop:ex-radical} proves the required radical
invariances by additive approximation, with both endpoints
admissible. The next proposition verifies precisely these domains
and normalizations for the canonical matched difference.

\begin{proposition}[Adapted coefficient comparisons]\label{hyp:ex-separation}
For the canonical matched difference on $X=H_0^p\perp Y$, where $Y$ contains a spare hyperbolic plane, the following comparisons hold on the standard column space at the normalized coefficient points and their admissible changes in Section~\ref{f1:sec:ex-adapted}.
\begin{enumerate}
\item The factorization \eqref{eq:ex-target-covariance}, the two source multipliers following it, the central shear multiplier $\psi_0(\operatorname{tr}(Tr))$ and \eqref{eq:ex-commutator} hold with the chosen and conjugate finite coordinates. The partial means for the standard datum have the $S_w$-invariance above in both line polarizations.
\item On the domain $gk=k$ off $S_0$, the radical changes in \eqref{eq:ex-bordered} preserve the unbordered means at the two endpoints. Straightening by these changes and the integral right level gives a block point $P$ with frame factors $t,\gamma$ on $(u,k)$ and $t',\gamma$ on $(u',k)$, with $(t')^*t=1$. In each sign, after a shift with nonzero mean and a second straightening, the bottom row of the frame gives
\[
 -a^*t=\gamma'a_{21},\quad\gamma=\gamma'a_{22}
 \quad\text{or}\quad -b^*t'=\gamma'a_{21},\quad\gamma=\gamma'a_{22},
\]
with integral $a_{21},a_{22}$ on $S_0$ and with nonzero mean at the second point.
\item Integral central translations conjugated by such a point detect all entries of $\delta^{-1}\gamma^*T\gamma$ by the self-dual trace pairing. The primitive projection has no singular central indices, and the complementary finite Hermitian lattices in the two tests are the standard unimodular lattices of the prescribed local isometry class. At nonsplit places this comparison uses the unramified quadratic extension; at any other place it includes the actual normalized integral isometry.
\end{enumerate}
\end{proposition}
\begin{proof}
Proposition~\ref{prop:ex-full-pair-covariance} gives the actual
equivariant lift. Lemma~\ref{lem:ex-actual-separation} verifies
its common test space, admissible endpoints and unchanged
off-conductor level. The exact shear, bordered coefficient,
straightening and trace-pairing computations of
Theorem~\ref{rsix:thm:equivariant-comparisons} therefore apply
to these data. The split and unramified integral normalization
is proved in the finite calculation before Theorem~\ref{thm:ex-top}.
\end{proof}
\begin{theorem}[Minimal index]\label{thm:ex-minimum}
Under Proposition~\ref{hyp:ex-separation}, if a nonsingular central index has a nonzero mean, then at some nonzero straight mean the matrix $\delta^{-1}\gamma^*T\gamma$ is unimodular at every place of $S_0$.
\end{theorem}
\begin{proof}
Proposition~\ref{hyp:ex-separation} identifies the canonical
matched difference, on its common column space, with the
equivariant lift of Definition~\ref{f1:def:ex-lift}. Its admissible
radical changes and integral right level give a straight point
with a nonzero mean. If the nonzero mean is in the opposite
polarization, Lemma~\ref{lem:ex-opposite} also gives a nonzero
$U$. Choose $a$ with $U_P(a)\ne0$; the defining integral then
has a nonzero integrand for some $b$.

Apply Corollary~\ref{f1:cor:ex-minimal} to this point and these
rows. In its general lattice convention $\delta_v=c_vd_v$,
where $d_v$ generates the annihilator of the integral lattice for
the trace character. Lemma~\ref{lem:ex-actual-separation}
verifies $c_v=1$ in the actual normalized frames. Thus
$\delta_v=d_v$ is the unchanged self-dual scale here, and the
corollary's $B_P=\delta^{-1}\gamma^*T\gamma$ is exactly the
matrix in the statement in both line polarizations.
The corollary supplies a straight point $P_*$ with a nonzero
mean and $B_{P_*}$ invertible over the integral ring at every
place outside the conductor. These are precisely the places
of $S_0$ in the present notation.
\end{proof}

The translation period in this proof comes from the support of the opposite Fourier mean. A difference of two points in the support of one mean need not be a period.

\begin{proposition}[Two tests for the matched difference]\label{prop:ex-two-tests}
Use Proposition~\ref{hyp:ex-separation} and Landherr's local--global theorem for nondegenerate Hermitian forms over a quadratic extension of number fields: two such forms of the same rank are isometric over the number field if they are isometric at every completion \cite[p.~247]{Landherr}. Assume also that the two signature tests vanish after every residual radical translation needed to straighten a frame on the common column space. If the residual summand is zero, this additional condition is empty. If the central coefficients at both signature tests vanish for the standard data, then the matched difference vanishes on their cyclic span.
\end{proposition}
\begin{proof}
At the selected places the finite Gauss projection leaves only unimodular conductor-normalized indices; at the others apply Theorem~\ref{thm:ex-minimum}. Write $T=\jmath B$, $q_0=\kappa q$, where $q_0$ has the straight frame factor $\gamma$ on $S_0$ and the identity elsewhere, and $\kappa$ is the fixed scale satisfying $\delta=\jmath\kappa\bar\kappa$. Then at finite places
\[
 q^*Bq=\begin{cases}B_P&w\in S_0,\\ \delta^{-1}T&w\in C_R.\end{cases}
\]
Each form on the right is integral unimodular. The last assertion of
Theorem~\ref{rsix:thm:equivariant-comparisons}, applied at every finite
place, gives an integral orthonormal basis. Its split and unramified
lattice proof includes residue characteristic two, so the finite
normalization is standard under the stated local assumptions.

If the real signatures differ from those of the small target, use the incorrect-sign test.

Otherwise local-global classification gives $B=c^*J_{V'}c$ for a rational invertible matrix $c$. With the fixed adelic normalized frame $d$ of $V'$, the rational Levi change reduces the test to $T=\jmath J_{V'}$ and the frame $dY$, where $Y=d^{-1}cq$ and $Y$ is unitary at the finite places after the prescribed integral change of frame. This is the matching-sign test. The two tests, including their residual radical translates when the residual summand is nonzero, vanish by hypothesis. Thus all coefficients after primitive projection vanish. For indices in arbitrary matrix coordinates that are not skew, Fourier averaging on the kernel of the skew projection gives zero. Fourier uniqueness on the compact central quotient therefore gives zero of the projected lift at the points with the prescribed trivial real and chosen-place frame components.

Other finite components of the test points vary freely. The Cayley
approximation argument at the end of
Lemma~\ref{lem:ex-actual-separation} therefore applies: rational
invariance and continuity extend this zero from the normalized real
and selected-place components to every adelic point. The kernel of the matched difference contains the primitive projected vector; it is stable under the full semilocal linear group by the matched covariance. Lemma~\ref{lem:ex-cyclic} and the primitive projection computation give the standard vector in that kernel and hence its cyclic span.
\end{proof}

\subsection{A local real period calculation}\label{sec:real-period}
We next evaluate the two tests. For the incorrect-sign test, the real stabilizer of a frame acts on the residual polynomial Fock space. Let $p_t,q_t$ denote the numbers of positive and negative signs in the residual source. Suppose the frame has $b$ columns and the target has $q_s=b+q_t$ negative signs. Write $\mu_{\rm real}$ for the determinant twist in the signed real action, and assume $\mu_{\rm real}<p_t$.

\begin{lemma}[Vanishing at the incorrect signature]\label{lem:ex-negative}
If the frame contains a positive direction, every continuous invariant functional on the residual real Schwartz model vanishes under the signed rotation law described below.
\end{lemma}
\begin{proof}
Use a unitary change of coordinates to move a positive direction of the frame into a positive coordinate line. At a polynomial evaluation point $z$, the negative projections of the frame and of the $q_t$ columns of negative source sign span a space of dimension at most
\[
 (b-1)+q_t=q_s-1.
\]
Choose a unit negative vector $r$ perpendicular to this space. The circle acting by $\bar\eta$ on $r$ and identically on its orthogonal complement fixes the frame, for $|\eta|=1$. In the signed Fock coordinates the vacuum character contributes $\eta^{p_t-\mu_{\rm real}}$. The negative-source columns have zero projection on $r$ at $z$, so their substitution terms vanish. In the positive-source columns the substitution is $z\mapsto z+(\eta-1)z'$ for the fixed array $z'$ of their projections. Invariance of a polynomial vector $P$ therefore requires
\[
 P(z)=\eta^{p_t-\mu_{\rm real}}P(z+(\eta-1)z')\qquad(|\eta|=1).
\]
Since $p_t-\mu_{\rm real}>0$, the right side is a polynomial in $\eta$ with zero constant term. Integration over $|\eta|=1$ gives $P(z)=0$. This holds at every $z$.

Intersect the stabilizer of the frame (after the positive coordinate change) with the standard maximal compact group. On every finite sum of polynomial degrees its Haar average projects onto the invariant polynomial vectors, all of which vanish by the preceding rotation argument. If $\ell$ is an invariant continuous functional and $K_0$ is this compact group, then
\[
 \ell(P)=\int_{K_0}\ell(\omega(k)P)\,dk
 =\ell\left(\int_{K_0}\omega(k)P\,dk\right)=0.
\]
Finite Hermite expansions are dense in the real Schwartz topology, by rapid decay of the Hermite coefficients in the weighted square-sum seminorms. Their Bargmann images are the finite polynomial expansions. Continuity thus gives $\ell(v)=0$ for every Schwartz vector $v$.
\end{proof}
For the negative definite small target in the wrong-sign branch, the residual source has rank $n$ even and at most $n/2$ negative signs. Its twist is $n/2-\mu$ with $\mu>0$. Therefore $n/2-\mu<p_t$. The signed rotation law in Lemma~\ref{lem:ex-negative} is the one required by the model identification in Section~\ref{sec:cm-kernels}. For an unfolded coefficient functional, the absolute integration bound gives continuity, and its stabilizer invariance follows from the invariant quotient measure. At these inputs the incorrect-sign test vanishes for every Schwartz vector, not only for a selected polynomial.

For the matching-sign test we construct Schwartz vectors in a neighborhood of a fixed nondegenerate plane. Let $J$ be an invertible Hermitian matrix and $x$ a rectangular complex matrix with $b$ columns and $G=x^*Jx$ invertible.
\begin{lemma}\label{lem:witt-local}
On a neighborhood of $x$ there are smooth functions $k(y)\in U(J)$ and $c(y)\in\operatorname{GL}_b(\C)$ with $y=k(y)xc(y)$.
\end{lemma}
\begin{proof}
Put $w=G^{-1}x^*$, $P=xw$. Then $P^*=P$, $wJx=I_b$ and $PJx=x$. For a square matrix $a$ put
\[
 L(a)=(aP-Pa^*)J,\qquad T(a)=\exp(L(a))(a-L(a)).
\]
We have
\[
 L(a)^*J=J(Pa^*-aP)J=-JL(a),\qquad
 (a-L(a))x=ax-aPJx+Pa^*Jx=xwa^*Jx.
\]
Thus $\exp L(a)\in U(J)$. Since $L(I)=0$, the real derivative of $T$ at $I$ is
\[
 dT_I(h)=L(h)+h-L(h)=h.
\]
The inverse function theorem gives a smooth local inverse $A$ of $T$. For $y$ near $x$ put $z(y)=I+(y-x)wJ$. Then $z(y)x=y$ and $z(x)=I$. With $a=A(z(y))$, define $k(y)=\exp L(a)$ and $c(y)=wa^*Jx$. The two identities above give
\[
 k(y)xc(y)=\exp L(a)(a-L(a))x=T(a)x=z(y)x=y.
\]
Continuity and $c(x)=I_b$ give invertibility near $x$.
\end{proof}

Use $V_+=V'\perp W_1$ with $V'=x_0\C^b$, $x_0=\binom{I_b}{0}$ and $x_0^*Jx_0=J_{V'}$ a diagonal sign matrix. For frames $y$ in the nondegenerate locus, put
\[
 \pi(y)=y(y^*Jy)^{-1}y^*Jx_0.
\]
For $B\in\operatorname{GL}_b(\C)$,
\[
 \pi(yB)=yB(B^*y^*JyB)^{-1}B^*y^*Jx_0
 =y(y^*Jy)^{-1}y^*Jx_0=\pi(y).
\]
Take a nonnegative smooth bump $\sigma$ on the family of real frames, supported in a sufficiently small compact neighborhood of the constant frame $x_0$, with $\sigma(x_0)=1$. On the support all Gram inverses exist and Lemma~\ref{lem:witt-local} applies. The corresponding planes belong to a compact subset of the open chart of nondegenerate planes. We use $j=\operatorname{rk}(W_1)/2$ and the fixed nonnegative exponents $\mu_\tau$ of the row character. If $z_B$ has infinite components $\det B_\tau$ and finite components one, then
\begin{align}
 \widetilde\nu(z_B)&=\prod_{\tau\in\Phi}(\det B_\tau/|\det B_\tau|)^{2\mu_\tau},\notag\\
 |z_B|&=\prod_{\tau\in\Phi}|\det B_\tau|^2,\notag\\
 \frac{\bigl|\prod_{\tau\in\Phi}(\det B_\tau)^{j+\mu_\tau}\bigr|^2}
      {\widetilde\nu(z_B)|z_B|^j}
 &=\prod_{\tau\in\Phi}\frac{|\det B_\tau|^{4\mu_\tau}}{(\det B_\tau)^{2\mu_\tau}}
 =\prod_{\tau\in\Phi}\overline{\det B_\tau}^{2\mu_\tau}.\label{eq:exchange-weight}
\end{align}

For residual real Schwartz vectors $v,v_1$ on $(W_1,V')$ and $(W_1,W_1)$, respectively, prescribe the small and large slices
\begin{align}
 \Lambda[B]&=\sigma(x_0B)\kappa_1
            \prod_{\tau\in\Phi}|\det B_\tau|^{2(j+\mu_\tau)}v,\notag\\
 \Phi_1[A]&=\sigma(\pi(A))\sigma(A')\kappa_1
           \prod_{\tau\in\Phi}\overline{\det A'_{\tau,1}}^{2\mu_\tau}
           \omega_{j-\mu}(1,k(\pi(A)))(v\boxtimes v_1),\label{eq:ex-real-slices}
\end{align}
where $A'=k(\pi(A))^{-1}A$ and $A'_{\tau,1}$ is its upper square block. The real Weil action $\omega_{j-\mu}$ includes its signed determinant twist. Choose $\kappa_1$ to be the inverse of the integral of the scalar bump in $\Lambda$, in the normalized partial Fourier measure (including any fixed zero-slice constant). That integral is nonzero by positivity near $B=I_b$. Hence the opposite zero slice of $\Lambda$ is exactly $v$. Both families in \eqref{eq:ex-real-slices} have compact support in the frame coordinates: the first bump restricts the projected frame to a compact chart, its unitary section is bounded there, and the second bump bounds $A'$. They are smooth with all residual Schwartz seminorms locally bounded. The mixed tensor realization identifies these families with Schwartz vectors; its partial Fourier measure must agree with the signed model of Section~\ref{sec:cm-kernels}.

\begin{proposition}\label{prop:real-exchange}
Assume the signed mixed-model slice realization and tensor factorization. Suppose the equal-rank integral on $W_1$ has constant value $I_0(v_1)$ in the residual group variable. The large period on \eqref{eq:ex-real-slices} at $h\in U(J)_\infty$ equals the small period on $\Lambda[B]$ times
\[
 \frac{\rho(h)I_0(v_1)}{\widetilde\nu(z_B)|z_B|^j},\qquad
 \rho(h)=\sigma(\pi(h^{-1}x_0)).
\]
\end{proposition}
\begin{proof}
Put $x_1=h^{-1}x_0$ and $y=\pi(x_1)$. If $\rho(h)=0$ the large slice on every frame of this span vanishes. Otherwise $y=k(y)x_0c$, and $y$ spans $x_1$. Write $x_1=k(y)x_0u$. Since
\[
 u^*J_{V'}u=x_1^*Jx_1=x_0^*Jx_0=J_{V'},
\]
$u$ is unitary. The unitary $hk(y)$ has blocks $u^{-1}$ and $q$ on $V'$ and $W_1$. With $p=\operatorname{diag}(u,q^{-1})$ we have $phk(y)=1$. At the large frame $A=(ph)^{-1}x_0B$,
\[
 \pi(A)=y,\qquad k(y)^{-1}A=x_0B.
\]
Apply the signed action to the slice:
\begin{align*}
 \omega_{j-\mu}(1,ph)\Phi_1[A]
 &=\rho(h)\sigma(x_0B)\kappa_1
       \prod_{\tau\in\Phi}\overline{\det B_\tau}^{2\mu_\tau}
       \omega_{j-\mu}(1,phk(y))(v\boxtimes v_1)\\
 &=\rho(h)\sigma(x_0B)\kappa_1
       \prod_{\tau\in\Phi}\overline{\det B_\tau}^{2\mu_\tau}(v\boxtimes v_1)\\
 &=\frac{\rho(h)}{\widetilde\nu(z_B)|z_B|^j}\Lambda[B]\boxtimes v_1,
\end{align*}
where \eqref{eq:exchange-weight} gives the last equality. The residual Hom space decomposes as the orthogonal sum of the two Hom spaces for $V'$ and $W_1$. Under tensor factorization its theta functional is the product of the two theta functionals. Integrating the second over $[U(W_1)]$ gives $I_0(v_1)$; the first is independent of this integration variable. This proves the formula, also at zero slices.
\end{proof}

\subsection{The matching-sign coefficient and its scalar}
Let $n=\operatorname{rk}W_1$, $m=n+2b$ and $a=n+b$, and let $Y$ be the normalized adelic frame of the matching-sign test with $Yk_f$ integral unitary at the finite places for some integral $k_f$. Let $H_1=U(V')\times U(W_1)$ inside $U(V_+)$. The Fourier coefficient of the mixed kernel at a nondegenerate Gram matrix $T$ equals the sum of terms with $x^*Jx=T$, by central orthogonality. Proposition~\ref{hyp:ex-analytic} permits the integral over the target quotient to be written
\begin{align}\label{eq:ex-top-unfold}
 &\int_{[U(V_+)]}\sum_{x^*Jx=T}t_x(g,h;f)\,dh\notag\\
 &\qquad=\sum_{\mathcal O}\int_{U(x_{\mathcal O}^\perp)(\mathbb A_F)\backslash U(V_+)(\mathbb A_F)}
           \int_{[U(x_{\mathcal O}^\perp)]}t_{x_{\mathcal O}}(g,uh;f)\,du\,dh .
\end{align}
The orbits $\mathcal O$ are the rational unitary orbits of frames of Gram $T$ and $x_{\mathcal O}$ is a representative of each. Witt extension gives a single orbit when the Gram matrix is represented, and the pointwise stabilizer is the unitary group of the orthogonal complement. Lemma~\ref{lem:ex-unfold} then gives \eqref{eq:ex-top-unfold}. The small target has the frame of the identity and trivial stabilizer. The large target has the frame of the inclusion of $V'$ and stabilizer $U(W_1)$. In the large orbit integral we integrate in stages through $H_1(\mathbb A_F)$; this keeps the $U(W_1)$ quotient measure of Proposition~\ref{prop:real-exchange}.

For the equal-rank integral define the function
\[
 I_v(g)=\int_{[U(W_1)]}\theta^{W_1,W_1}(\omega(g,u)(v\otimes\phi_f))\,du,
 \qquad I_0(v)=I_v(1).
\]
In the exchange tower $W_1=H_0\perp W$ and both pair characters
are $\gamma=\nu^{-1}\upsilon_1^{n/2}$. Thus the full multiplier is
$\gamma(\det u)\gamma(\det g)^{-1}$.
Lemma~\ref{lem:ex-actual-constant} verifies the square determinant
datum and these compatible characters in
Theorem~\ref{f1:thm:tl-constant}, and gives $I_v(g)=I_0(v)$ for
every $g$. Its equal-rank line identity allows every source Levi
parameter.

\begin{proposition}[Equal-rank and matching-sign model]\label{hyp:ex-top}
In the top comparison the residual equal-rank space is $W_1=H_0\perp W$.
The signed tensor identity applies to its actual pair characters and the
finite square determinant datum. The matching and incorrect-sign tests
have the residual-translate coverage required by
Proposition~\ref{prop:ex-two-tests}. The equal-rank function $I_v$ has
the compact full-rank support and compatible characters of
Theorem~\ref{f1:thm:tl-constant}. At the matching-sign test the normalized
finite frames have integral Witt extension, the two adapted slice
determinants and the source and residual twists have the prescribed
signed actions, and the quotient measures agree with
\eqref{eq:ex-top-unfold}. The fixed vacuum and measure factors have
nonzero modulus independent of the tame character of the given weight.
For the all-vector vanishing application with negative definite small
space and residual source $Y_1=H_0\perp J_1$, where $J_1$ is positive
definite of rank $2k$ and $\mu_\tau\ge k\ge1$, the actual real stabilizer
has the signed rotation law of Lemma~\ref{lem:ex-negative}.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:ex-actual-constant} checks the determinant datum
and the two characters for equal-rank constancy.
Proposition~\ref{prop:ex-actual-top} proves the tensor identity
as an equality tested by every residual Heisenberg translation
and every Levi point. The finite calculation immediately below
proves integral transport and both slice determinants.
Lemma~\ref{lem:ex-actual-negative} computes the actual signed
circle in the stated all-vector application. Its required
strict weight inequality is checked in
Theorem~\ref{thm:ex-actual-closure}.
\end{proof}
We make the finite support and the two slice characters explicit.  All
matrices in this paragraph use the normalized finite frames, in which the
Hermitian form is the identity.  Thus
\(K_f=U_a(\mathbb A_{F,f})\cap\operatorname{GL}_a
(\widehat{\mathcal O}_E)\), where \(a=n+b\); the source has rank
\(m=n+2b\).  Write \(Z_0=\binom{I_b}{0}\).  Suppose
\(Y_fk\in U_b(\mathbb A_{F,f})\) for
\(k\in\operatorname{GL}_b(\widehat{\mathcal O}_E)\).
At a finite point \(u\in U_a(\mathbb A_{F,f})\), the large slice
can be nonzero only if
\[
 u^{-1}\operatorname{diag}(y_f^{-1},y_f'{}^{-1})Z_0Y_f
       \in M_{a,b}(\widehat{\mathcal O}_E).
\]
Put
\[
 w=\operatorname{diag}(y_f^{-1}Y_fk,y_f'{}^{-1}),
 \qquad Z=u^{-1}wZ_0.
\]
Then \(Z\) is integral and \(Z^*Z=I_b\).

Here the required integral extension follows directly from the lattice
decomposition.  Over a nonsplit finite place, \(Z^*\) is an integral
left inverse and
\[
 \mathcal O_{E_w}^{a}
   =Z\mathcal O_{E_w}^{b}\ \mathbin{\perp}\ \ker Z^*.
\]
The complement is unimodular, so the last assertion of
Theorem~\ref{rsix:thm:equivariant-comparisons} gives it an integral
orthonormal basis. The local extension is unramified by
Lemma~\ref{lem:unramified-splitting}, and that lattice calculation
includes residue characteristic two. At a split place extend the
given integral basis in one factor and take its dual in the other.
Thus the given columns of \(Z\) extend to an integral unitary basis
at every finite place.
Their product gives \(g_0\in K_f\) with \(g_0Z=Z_0\).

The unitary matrix \(g_0u^{-1}w\) fixes the first \(b\) columns.
Its off-diagonal blocks vanish by orthogonality, so it equals
\(\operatorname{diag}(I_b,w')\) for some \(w'\in U_n(\mathbb A_{F,f})\).
Hence the block diagonal element
\[
 u_0=\operatorname{diag}(I_b,w')w^{-1}\in
        U_b(\mathbb A_{F,f})\times U_n(\mathbb A_{F,f})
 \quad\hbox{satisfies}\quad u_0u=g_0\in K_f.
\]
This proves the support inclusion in \(H_1(\mathbb A_{F,f})K_f\)
for the actual integral frame, rather than only an isometry of the
rational spans.

The standard row datum is fixed by the full pair action of \(K_f\).
Indeed, at a selected split place its determinant function satisfies
\[
 \Phi_L(k_v^{-1}A)=\chi_v(\det k_v)\Phi_L(A).
\]
The full target factor is \(\nu_f(\det k_v)^{-1}\); the unramified
splitting character is one on integral determinants.  The two factors
cancel.  Outside the selected places the character is unramified and
the integral vacuum is fixed.  Thus the finite \(g_0\) above drops
out of the theta term exactly.  After this block translation both
slices vanish unless \(B_f=y_f^{-1}Y_f\) is integral.  In that case
\(B_fk\) is an integral unitary matrix, so
\[
 B_f^{-1}=k(B_fk)^*
       \in M_b(\widehat{\mathcal O}_E),
 \qquad \zeta=\det B_f\in\widehat{\mathcal O}_E^\times.
\]

To fix the row-ordering factor, let \(P=(L\ K\ I)\) be the
integral basis of the adapted frame in the prescribed order.  Its
inverse has dual-frame rows \((L^\vee;K^\vee;I^\vee)\).
Multiplying the stack \((L^\vee;A)\) by \(P\)
gives a block triangular matrix whose diagonal blocks are \(I_b\)
and \(A(K\ I)\).  Therefore the standard row datum is
\(\epsilon\chi_R^{-1}(\det A(K\ I))\), where
\[
 \epsilon=\chi_R(\det P),\qquad |\epsilon|=1.
\]
Equivalently \(\epsilon=\chi_R^{-1}(\det C_0)\) for
\(C_0=P^{-1}\).  This includes the fixed permutation of the rows
and the adapted integral change of basis.

At the slice \(\binom{B_f}{0}\), a residual matrix written as
\(\binom{C_f}{D_f}\) gives
\[
 \det\begin{pmatrix}B_f&C_f\\0&D_f\end{pmatrix}
      =\det B_f\det D_f.
\]
Multiplicativity of the inverse unit character, extended by zero
off the units, therefore identifies the actual large finite vector as
\[
 \epsilon\chi_R^{-1}(\zeta_R)\,
   V_{0,(W_1,V')}\boxtimes F_{\det,(W_1,W_1)}.
\]
The upper residual block is just its integral indicator.  At the
conjugate selected places the small column datum is read through
conjugation.  The dual-frame relation \((L^\vee)^{\mathsf T}=\bar K\)
makes its slice
\[
             \chi_R^{-1}((\bar\zeta)_R)V_{0,(W_1,V')}.
\]
These are identities of finite vectors, including their zero values;
the tensor vacuum and the two partial Fourier measures are those of
the common signed model.

For a finite unit idele \(\zeta\), the definition of the tame
character gives
\[
 \widetilde\nu_f(\zeta)
   =\chi_R(\zeta_R)\chi_R((\bar\zeta)_R)^{-1},
 \qquad
 \frac{\epsilon\chi_R^{-1}(\zeta_R)}
      {\chi_R^{-1}((\bar\zeta)_R)}
   =\epsilon\widetilde\nu_f(\zeta)^{-1}.
\]
The remaining factors \(v_L,v_S\) are the nonzero vacuum slice
constants of the fixed adapted splitting in the common model.  They
depend on the spaces, frames and measures, and not on the tame
character or its additional ramification.  Thus their modulus ratio
is the same throughout the family.  No local choice in the integral
extension introduces another modulus, because the full datum is
fixed by \(K_f\).

Write $\upsilon_1$ for the norm-one splitting character with base change $\upsilon_1^{\rm bc}=\upsilon^2$. For the two source and target twists in the comparison the rank formulas are
\[
 \alpha_L=\nu^{-1}\upsilon_1^{m/2},\quad\alpha_S=\upsilon_1^b,
 \qquad \beta_L=\nu^{-1}\upsilon_1^{n/2},\quad\beta_S=\nu\upsilon_1^{n/2},
\]
with the space-character convention $\alpha^{\rm bc}\upsilon^{-\operatorname{rk}}$ on the associated source space. The inverse space-character ratio in the Levi action at $q$ is $\widetilde\nu(\det q)$ and the half-density ratio is $|\det q|^{n/2}$. The residual small and large twists have ratio $\beta_S(\det y)/\beta_L(\det y)=\nu(\det y)^2$. The central character and residual Heisenberg shift coincide. Denote the fixed vacuum factors by $v_L,v_S$.

\begin{theorem}[Matching-sign scalar]\label{thm:ex-top}
Under Propositions~\ref{hyp:ex-analytic} and \ref{hyp:ex-top}, the matching-sign coefficient of the large theta integral on the constructed slices is $C_\nu$ times the small coefficient, where
\begin{equation}\label{eq:ex-top-scalar}
 C_\nu=R_D\frac{v_L}{v_S}|d_0|^{n/2}\epsilon\widetilde\nu(d_0)I_0(v_1).
\end{equation}
Here $d_0$ is the determinant of the fixed normalized frame $d$ and $R_D>0$ is a quotient volume independent of the tame character.
\end{theorem}
\begin{proof}
In the stage $H_1(\mathbb A_F)\backslash U(V_+)(\mathbb A_F)$ integrate the inner $[U(W_1)]$ period by Proposition~\ref{prop:real-exchange}. With $q=dY$, the product of the real, finite and source factors multiplying the small period is
\begin{align*}
 &\rho(h) I_0(v_1)\frac{v_L}{v_S}|\det q|^{n/2}\widetilde\nu(\det q)
 \frac{\epsilon\widetilde\nu_f(\zeta)^{-1}\nu(\det y)^{-2}}
      {\widetilde\nu_\infty(\det B)|\det B_\infty|^{n/2}}.
\end{align*}
This is an equality of scalar multiples, including points where the small theta value is zero. Now $\det B=\det Y/\det y$, $|\det y|=1$, and $|\zeta|=1$. Since $\det y$ is norm one, $\widetilde\nu(\det y)=\nu(\det y)^2$. In particular
\begin{align*}
 \frac{|\det q|^{n/2}}{|\det B_\infty|^{n/2}}&=|d_0|^{n/2},\\
 \frac{\widetilde\nu(\det q)\nu(\det y)^{-2}}{\widetilde\nu(\det B)}
 &=\frac{\widetilde\nu(d_0)\widetilde\nu(\det Y)\widetilde\nu(\det y)^{-1}}
         {\widetilde\nu(\det Y)\widetilde\nu(\det y)^{-1}}=\widetilde\nu(d_0).
\end{align*}
Here $\widetilde\nu(\det B)=\widetilde\nu_f(\zeta)\widetilde\nu_\infty(\det B)$. The scalar reduces to $\rho(h)I_0(v_1)(v_L/v_S)|d_0|^{n/2}\epsilon\widetilde\nu(d_0)$.

The function $\rho(h)=\sigma(\pi(h^{-1}x_0))$ depends only on the nondegenerate subspace, hence descends to the quotient by $H_1$ at infinity. It has compact support in the chosen plane chart. At finite places the support is the image of $K_f$ in the quotient. Thus, with the measure comparison factor for the staged Haar measures included, the integral $R_D$ of
\[
 \rho(h_\infty)\one_{H_1(\mathbb A_{F,f})K_f}(h_f)
\]
is finite and positive, since the integrand is nonnegative and positive near the identity. The remaining integration in \eqref{eq:ex-top-unfold} gives \eqref{eq:ex-top-scalar}. Its absolute value is $K_D|I_0(v_1)|$, where $K_D=R_D|v_L/v_S||d_0|^{n/2}>0$ is fixed before the tame character.
\end{proof}

The matching-sign scalar, the incorrect-sign vanishing and
Proposition~\ref{prop:ex-two-tests} give the exchange on the matched
column space with $C=C_\nu$. In the negative-target tower of
Proposition~\ref{hyp:ex-top}, suppose $I_0(v_1)=0$ for every
residual Schwartz vector. At the matching sign,
\eqref{eq:ex-universal-tensor} then kills the unfolded period on
every tensor $v\boxtimes v_1$. Finite sums of these tensors are dense
in the residual Schwartz space, and the period is continuous by
Lemma~\ref{lem:ex-actual-support}, so it vanishes on every slice.
Lemma~\ref{lem:ex-actual-negative} supplies wrong-sign vanishing
for every Schwartz vector. Applying the two tests gives all-vector
vanishing for every integral standard determinant datum.

\subsection{Global nonvanishing}\label{sec:exchange-nonvanishing}
\begin{lemma}\label{lem:hecke-one-nonzero}
If a unitary Hecke character $\chi$ has nonzero infinite weight, then $L^S(1,\chi)\ne0$ for every finite set $S$ of finite places.
\end{lemma}
\begin{proof}
First enlarge $S$ to include the ramified places. Each additional unramified Euler factor has a finite nonzero value at $s=1$, since $|\chi(\varpi_w)|=1<q_w$. For real $s>1$ write $\chi(\varpi_w)=e^{i\theta_w}$ at the unramified places. Expanding the logarithms of the Euler products gives
\begin{align*}
 &\log\bigl(|\zeta_E^S(s)|^3|L^S(s,\chi)|^4|L^S(s,\chi^2)|\bigr)\\
 &=\sum_{w\notin S}\sum_{j\ge1}\frac{3+4\cos(j\theta_w)+\cos(2j\theta_w)}{j q_w^{js}}\ge0,
\end{align*}
since $3+4\cos u+\cos 2u=2(1+\cos u)^2$. Hecke's analytic continuation gives holomorphy at one for $\chi$ and $\chi^2$, which have nonzero infinite weights. The partial Dedekind zeta function has a simple pole there. If $L^S(s,\chi)$ had a zero of order $d\ge1$, the product inside the logarithm would be $O((s-1)^{4d-3})$ as $s\downarrow1$, contradicting its lower bound one.
\end{proof}
The lemma and the Euler products for $s>1$ give nonzero factors in \eqref{eq:ex-line-products} at every positive integer. In particular the normalized line factors used in descent have positive squared modulus, including the reflected boundary at one.

Let $k\ge1$ and let $J_1$ be positive definite of rank $2k$, $Y_1=J_1\perp H_0$, and $v$ a real Schwartz vector for $(Y_1,Y_1)$. We use $\mu_\tau\ge k$ at every real place, and write
\[
 \mathcal R_\nu(v)=\frac{|I_0^{Y_1}(v)|^2}{L_*(k+1)}.
\]
The two residual exchanges use the triples $(J_1,J_1,0)$ and $(J_1,0,J_1)$. Their common vector is obtained successively. The first comparison produces a real vector on $(J_1,J_1)$; the second comparison is applied with that vector prescribed. Proposition~\ref{prop:ex-prescribed-core} proves the needed universal quantifier in the lower vector. Thus no simultaneous interpolation condition is needed. The following proposition records their verified application throughout these towers.

\begin{proposition}[Applicability along the plane tower]\label{hyp:ex-joint}
The comparisons of Propositions~\ref{hyp:ex-line},
\ref{hyp:ex-separation} and \ref{hyp:ex-top} apply at every signed
plane removal in the two exchanges and in the tower
$(H_0^{2k}\perp Y_1,J_1^-\perp Y_1)$, including their actual finite
and real data. In the two exchanges they apply for every prescribed
lower Schwartz vector as in Proposition~\ref{prop:ex-prescribed-core},
with cone, vacuum and Haar factors chosen before the tame character.
The negative target in the vanishing tower is $J_1^-$, and the
all-vector vanishing comparison applies at its signed tests.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:ex-actual-closure} verifies these comparisons on
the actual adapted towers, at source line parameter one, including
all residual coefficient variables and the all-vector wrong-sign
inequality. Lemma~\ref{lem:ex-actual-towers} preserves the composed
opposite zero slice. The real extensions and cone, vacuum and Haar
factors are fixed before the tame character, as required in
Proposition~\ref{prop:ex-prescribed-core}.
\end{proof}

\begin{theorem}[Equal-rank ratio]\label{thm:ex-ratio}
For the auxiliary pair $Y_1=H_0\perp J_1$ above,
$\mathcal R_\nu(v)$ is independent of the tame character of the
fixed infinite weight.
\end{theorem}
\begin{proof}
Apply Proposition~\ref{prop:ex-prescribed-core} first to
$(W,V,U)=(J_1,J_1,0)$, with $z=v$ and the prescribed rank-zero
vacuum. It gives a real Schwartz vector $y$ on $(J_1,J_1)$, chosen
before $\nu$. Apply it next to $(W,V,U)=(J_1,0,J_1)$ with this very
$y$ prescribed and with the same $z=v$. Its output on $(J_1,0)$ is
a scalar $\xi$, again chosen before $\nu$. This order of construction
ensures that both identities use exactly the same kernel.

Put $\gamma=\nu^{-1}\upsilon_1^k$, and let $T_\nu(g,h)$ be the
kernel on $(J_1,J_1)$ with pair characters $(\gamma,\gamma)$,
real vector $y$, and the standard determinant datum. In the first
exchange the character factor $\gamma(\det g)$ on its rank-zero
side cancels the same factor relating the row kernel with characters
$(\gamma,1)$ to $T_\nu$. In the second exchange the rank-zero row
kernel is simply $\xi$. Thus the two identities are
\begin{align}
 \int_{[U(J_1)]}T_\nu(g,h)\,dh
     &=c_1(\nu)\operatorname{vol}[U(0)],\notag\\
 \operatorname{vol}[U(0)]\,\xi
     &=c_2(\nu)\int_{[U(J_1)]}T_\nu(h,g)\,dh,\notag\\
 B|c_1(\nu)|^2&=L_*(k)\mathcal R_\nu(v),\notag\\
 D|c_2(\nu)|^2&=L_*(-k)\mathcal R_\nu(v).
       \label{eq:ex-double}
\end{align}
Here $B,D$ are real numbers independent of $\nu$; positivity is not
needed before the period is known to be nonzero. The quotient of the
definite group $U(J_1)$ is compact. Integrate each of the first two
identities in its remaining variable and interchange the two
integrations. The common nonzero quotient volumes cancel, giving
$\xi=c_2(\nu)c_1(\nu)$. Multiplication of the last two identities
therefore gives
\[
 \mathcal R_\nu(v)^2
   =L_*(k)L_*(-k)\mathcal R_\nu(v)^2
   =BD|\xi|^2.
\]
If the character family is nonempty, choose one $\nu_0$. The ratio
is nonnegative for every character, so equality of its square with
$\mathcal R_{\nu_0}(v)^2$ implies
$\mathcal R_\nu(v)=\mathcal R_{\nu_0}(v)$. For an empty family
the assertion is vacuous. No division by a possibly zero period or
exchange scalar has been used.
\end{proof}

\begin{theorem}[Nonzero equal-rank period]\label{thm:ex-nonzero}
For this auxiliary pair there exists a real Schwartz vector $v$
with $\mathcal R_\nu(v)>0$ for every tame character of the fixed
weight.
\end{theorem}
\begin{proof}
If the character family is empty, any real Schwartz vector satisfies
the assertion. Otherwise fix one character $\nu$ and suppose
$I_0^{Y_1}(v)=0$ for every real Schwartz vector $v$. Apply the
all-vector vanishing argument following Theorem~\ref{thm:ex-top}
to the triple
$(H_0^{2k}\perp Y_1,J_1^-\perp Y_1,J_1^-)$.
The large theta integral vanishes for every real Schwartz vector and
every integral standard determinant datum. Remove the $2k+1$
hyperbolic planes from both spaces, using
Proposition~\ref{prop:ex-vanishing-descent} at each step. The final
excess is $-k$, every intermediate excess is at least $-k$, and
$\mu_\tau\ge k\ge1$. Thus the analytic range and integer
nonvanishing hypotheses of that proposition hold throughout,
including after the excess becomes negative.

The ranks start at $(6k+2,4k+2)$ and end at $(2k,0)$. At
$(J_1,0)$ the Hom space is zero, the standard row formed from the
identity complementary frame has value one, and its vacuum theta
integral is $\operatorname{vol}[U(0)]\ne0$. This contradicts the
descended all-vector vanishing. Therefore some $v$ has positive
ratio for the fixed $\nu$. Theorem~\ref{thm:ex-ratio} transfers
that same positive ratio to every character of the fixed weight.
\end{proof}

\subsection{The rank-two period}
Let $p=(\nu,1)$ be a critical pair ramified exactly at the chosen places, and write $c_\tau$ for the positive integer such that the infinite weight of $\nu$ is $-c_\tau$. Put $k_\tau=c_\tau-1$, $h=2\sum_\tau k_\tau$ and let $I_2$ denote the standard definite plane. We use the actual determinant kernel on $(I_2,I_2)$ in the full pair action, with both pair characters
\[
 \alpha_\vartheta=\nu\vartheta\upsilon_1,
 \qquad P(Z)=\prod_{\tau\in\Phi}\det(Z_\tau)^{k_\tau}.
\]
Here $\upsilon_1$ is the splitting character on the norm-one torus; its weight is one, so $\alpha_\vartheta$ has weight $-k_\tau$. At $\mathfrak m_Q=\prod_{w\in C}w^2\prod_{w\in Q}w$ use the character $\chi_\vartheta$ induced by the tame part of $\nu\vartheta$, extended by zero on nonunits. Write $K_{Q,\alpha}[B](g)$ for the value at $(1,g)$ of the standard kernel with polynomial $P$ and residue function $B$. Set $J$ equal to the full finite integral level of $U(I_2)$, and let $g_i$ and $d_i$ be the standard-level class representatives and their stabilizer orders. Define
\[
 \Lambda_Q(\vartheta)=\sum_i d_i^{-1}K_{Q,\alpha_\vartheta}[\chi_\vartheta\circ\det](g_i).
\]
These are the native determinant periods, rather than equal-rank specializations of the convergent norm formula. The definition also makes sense when a tame character is declared at a larger modulus than its conductor.

\begin{proposition}[Prescribed rank-two period and integral measure]\label{hyp:rank-two-exchange}
For the standard definite data above, Theorem~\ref{thm:ex-complementary-complete} gives constants $C_2>0$ and $N_2\ne0$ independent of $Q$ and $\vartheta$. At every exact twist,
\[
 C_2|\Lambda_Q(\vartheta)|^2=\prod_{w\in C\cup Q}q_w\,|L^{C\cup Q}(1,(\nu\vartheta)^{-1})|^2.
\]
The multiplier $N_2$ makes the kernel for the identity residue matrix integral at arbitrary finite points and all embeddings away from $\operatorname{Nm}Q$; the same holds for the determinant datum. At a new split place $v$ at which the character is unramified, write $a_v=(\nu\vartheta)(\varpi_v/\bar\varpi_v)$, $q=q_v$, $X=(qa_v)^{-1}$. With the character unchanged,
\[
 \Lambda_{Q\cup\{v\}}(\vartheta)=(1-X)(1-qX)\Lambda_Q(\vartheta).
\]
In particular, with $G_{\rm ch}=\prod_{w\in C}|\operatorname{GL}_{rt_0}(k_w)|$,
\[
 F_{p,Q}(\vartheta)=|G_{\rm ch}N_2\Lambda_Q(\vartheta)|^2
\]
is an integral character sum at every tame modulus, nonzero at the trivial twist, with insertion exponents $\{0,1\}$ and exact-twist ratio $\operatorname{Nm}(Q)|L^{C\cup Q}(1,(\nu\vartheta)^{-1})/L^C(1,\nu^{-1})|^2$. The exchange used here is proved with its actual determinant data in Theorem~\ref{thm:ex-complementary-complete}.
\end{proposition}
\begin{proof}
First specialize the matched-partner exchange to $W=V=I_2$, $V'=0$. Thus $n=a_1=2$, $a_2=0$, $e=1$ and the negative count is zero. The exchange character is $\alpha_\vartheta^{-1}\upsilon_1=(\nu\vartheta)^{-1}$ of weight $c_\tau\ge1$, giving $2\le 2c_\tau$. The smaller real datum is $1$ in the zero-dimensional Hom space. The smaller residue datum is also $1$: for an invertible residue matrix $A$ the larger datum on $A^{-1}$ is $\chi_\vartheta(\det A)^{-1}$, precisely the matching relation for the inverse tame character; outside the invertible matrices it vanishes. At exact twists the ramification set is $C\cup Q$, so the nonempty split-tame condition is satisfied. The exchange supplies a larger real vector and a uniform scalar modulus, with the smaller theta integral equal to $1$. The character of $W$ is the rank twist $((\nu\vartheta)^{-1})^{-1}\upsilon_1=\alpha_\vartheta$; take also $\alpha_\vartheta$ on $V$.

The quotient of the definite $V$ is compact. Averaging the larger real vector over its real compact group leaves its theta integral unchanged by right invariance of the quotient measure. In the all-positive Fock realization the invariant holomorphic factor for this full pair character satisfies $f(AZ)=\det(A)^{k_\tau}f(Z)$ at each place, first for unitary $A$. Each homogeneous Taylor component satisfies that identity; since the unitary group is Zariski dense in the complex general linear group, the identity holds for all invertible $A$ on each component. Evaluation at $Z=I$ identifies the component with a multiple of $\det(Z)^{k_\tau}$, and there are no components in other degrees. Thus the invariant space is the line spanned by $P$; this also holds for a real vector represented by its convergent Fock series. The projected vector is a fixed multiple of $P$, not zero because its integral at the identity is the nonzero exchange scalar. The projection and its multiple depend on the real weights only. At the finite integral level the factor $\alpha_\vartheta(\det u)$ in the pair action cancels the factor $\chi_\vartheta(\det u)^{-1}$ from $B(u^{-1}Z)$ for $B=\chi_\vartheta\circ\det$. The resulting kernel has level $J$, regardless of $Q$. Haar integration is therefore a fixed positive multiple of the weighted class sum. Absorbing that mass and the fixed real multiple into $C_2$ gives the first identity. This is the specialization with empty complementary space of the native determinant matching, not an application of a stable-range formula at $z=1$.

For integrality, put $B_0=\one_{Z=I\bmod\mathfrak m_Q}$. In the standard Hom frame there are four entries. Fourier expansion of $B_0$ at the modulus has denominator $|\mathcal O_E/\mathfrak m_Q|^4$ and uses modulations of the vacuum in the dual residue lattice. Since $|\mathcal O_E/\mathfrak m_Q|$ divides $M^{2f}\operatorname{Nm}Q$, $M^{16f}$ clears these denominators at every embedding over $\ell\nmid\operatorname{Nm}Q$. The modulations become integral above $\ell$ after multiplication by $M^2$. This applies to any residue indicator, and to their combinations with coefficients integral away from $Q$. The same common Fourier inversion and finite vacuum sum as in Proposition~\ref{astra:c5:point-kernel} preserve the integral span of the translates of $s^4 V_0$ at points integral above $\ell$, now with translation denominator $\delta=M^2$. In particular $I_g$ in \eqref{eq:cm-vac-action} is an $\ell$-unit there. The determinant-character value is an $\ell$-unit as well: its argument is integral at all places above $\ell$, and taking a power in the finite class group of the norm-one torus writes that power as a rational norm-one element times an integral idele. The finite character on integral ideles has finite image, and the infinity-weight formula on the rational norm-one element is an $\ell$-unit. Hence the full pair action has the same finite estimate. The polynomial $P$ is integral homogeneous of degree $h$. The derivative estimate \eqref{eq:cm-general-derivative}, with $c=M^2d$, has bound $1$ for this choice of $\delta$. In the common Fock/jet coordinates take the scale $N_2=M^{16f}s^4(M^2d j_*)^h$, absorbing any fixed conversion between the normalization of the vacuum coefficient and of the theta functional into $N_2$. The latter is independent of $Q$ and of the auxiliary character. This is exactly the standard Hom-kernel scale with four coordinates and degree $h$. It proves the asserted bound at integral points.

For arbitrary $g$, choose a rational unitary point $\gamma$ making $\gamma g$ integral above $\ell$ by the Cayley parametrization and weak approximation as in Proposition~\ref{astra:c5:point-kernel}. Rational covariance replaces $P(Z)$ by $P(\tau(\gamma)^{-1}Z)$, with transpose conventions harmless for determinants, and multiplies the kernel by $\prod_\tau\tau(\det\gamma)^{k_\tau}$. Since the substitution multiplies $P$ by the inverse of this product, $K_{Q,\alpha}[B](\gamma g)=K_{Q,\alpha}[B](g)$ for every residue function $B$. This proves the integrality at arbitrary points; the bound at every embedding over a prime away from $Q$ also gives algebraicity of the scaled kernel. No integral comparison of two nontrivial value lattices is needed, because the value here is scalar.

We give the insertion calculation on the actual residue datum. At the new split place $v$, the old local vector is the matrix-lattice vacuum. For a $j$-dimensional subspace $U$ of the dual of $k_v^2$, choose the local Hecke representative whose image lattice is the inverse image of $U^\perp$ in $\mathcal O_v^2$ (and its conjugate inverse-transpose component at the other place). In the split Schr\"odinger coordinates the translated vacuum is the indicator of matrices with image modulo $v$ contained in $U^\perp$, multiplied by $(qa_v)^j$. Indeed, for the chosen matrix representative $A_U$, $|\det A_U|_v=q^{-j}$, and the split action on the two columns is
\[
 (\Omega_{\alpha_\vartheta,\alpha_\vartheta}(1,A_U)\one_{M_2(\mathcal O_v)})(Y)
 = q^j\bigl(\alpha_\vartheta(\varpi_v/\bar\varpi_v)\upsilon(\varpi_v)^{-2}\bigr)^j
 \one_{M_2(\mathcal O_v)}(A_U^{-1}Y).
\]
Here the unit part of the determinant makes no contribution, since the characters at $v$ are unramified. The relation $\upsilon_1(\varpi_v/\bar\varpi_v)=\upsilon(\varpi_v)^2$ gives the asserted scalar. Multiply this translate by $(-X)^jq^{j(j-1)/2}$. If a residue matrix has corank $u$, the sum over all such $U$ is
\[
 \sum_{j=0}^u(-1)^jq^{j(j-1)/2}\binom uj_q
 =\prod_{j=0}^{u-1}(1-q^j)=\one_{u=0}.
\]
The last identity for $u=0,1,2$ follows respectively from $1$, $1-1$, and $1-(q+1)+q$. Thus the sum of the weighted translates is exactly the new local indicator of the invertible matrices, including when the character at the retained new place is trivial. At the other places the datum is unchanged. The theta functional is linear in the datum and carries the action to right translation of the kernel. Both the old and the new determinant kernels have standard level by the character cancellation above. Their weighted class sums are proportional to integrals over the same quotient; right translation preserves those integrals. Summing the coefficients over all subspaces yields $1-(q+1)X+qX^2=(1-X)(1-qX)$. This proves the complex insertion identity before squaring. The inverse in $X$ is relative to the base change of $\nu\vartheta$, not to its inverse.

Finally choose, once for $Q$, lifts $u_A\in J$ of all $A\in\operatorname{GL}_2(\mathcal O_E/\mathfrak m_Q)$; these exist at the indicated split places. The expansion of the determinant character into residue indicators and the full pair action give
\[
 K_{Q,\alpha_\vartheta}[\chi_\vartheta\circ\det](g_i)
 =\sum_A K_{Q,\alpha_\vartheta}[B_0](g_i u_A).
\]
Indeed moving the identity indicator by $u_A$ makes the indicator of $A$ with coefficient $\chi_\vartheta(\det A)$. At the fixed modulus the twist appears only as multiplication by $\vartheta(\det g)$ in the kernel at $(1,g)$. Write $b_{i,A}=(G_{\rm ch}/d_i)N_2 K_{Q,\alpha_1}[B_0](g_i u_A)$, with the same modulus even for $\alpha_1$. Each $d_i$ divides $G_{\rm ch}$ by reduction at the two distinct chosen residue characteristics, using the stabilizer argument of Theorem~\ref{astra:c5:measure} with rank two. Thus each $b_{i,A}$ is algebraic and integral away from $Q$. Put $t_{i,A}=\det(g_i u_A)$. Then $G_{\rm ch}N_2\Lambda_Q(\vartheta)=\sum_{i,A} b_{i,A}\vartheta(t_{i,A})$. Squaring the modulus gives a finite character sum with coefficients $\bar b_{i,A}b_{i',A'}$, still integral because conjugation permutes embeddings at a fixed prime. These points and coefficients are independent of the auxiliary character. Nonvanishing follows from the exchange at the trivial twist. The first identity divided by its trivial-twist instance gives the exact-twist ratio. Squaring the insertion multiplier gives $\prod_{j=0}^1\prod_{\epsilon=\pm1}(1-a_v^\epsilon q^{-j})$ since $|a_v|=1$. In particular it is unnecessary to divide by a possibly vanishing imprimitive factor at exponent zero. This proves all the character-measure properties.
\end{proof}
For this specialization see also Sernau's equal-rank determinant class sum and its character-measure application \cite{sernau-grh}. The global identity uses Theorem~\ref{thm:ex-complementary-complete}. Section~\ref{sec:twist-measures} requires the character measure itself, and hence may use the construction above without comparison to a different period.

\subsection{Separation and descent of periods}\label{sec:period-descent}
The following elementary step treats the Hecke polynomial at its actual root. At a split place of residue cardinality $q$, let $T_i$ be the spherical Hecke operator on the group of rank $u$ given by summing over the $i$-dimensional subspaces of the residue space. Put
\[
 P_u(X)=\sum_{i=0}^u(-X)^iq^{i(i-1)/2}T_i.
\]
\begin{lemma}\label{lem:small-root}
If a bounded spherical function $F$ satisfies $P_u(X)F=0$ and $q^{u+1}|X|\le1$, then $F=0$.
\end{lemma}
\begin{proof}
Each summand of $T_i$ acts by right translation. The number of summands is the Gaussian binomial $\binom ui_q$. Since $T_0=1$, the finite $q$-binomial identity gives
\begin{align*}
 \|F\|_\infty &\le\left(\sum_{i=1}^u |X|^iq^{i(i-1)/2}\binom ui_q\right)\|F\|_\infty\\
 &=\left(\prod_{i=0}^{u-1}(1+q^i|X|)-1\right)\|F\|_\infty.
\end{align*}
The product is at most $\exp(\sum_{j\ge2}q^{-j})\le e^{1/2}<2$. Thus the coefficient is strictly less than one.
\end{proof}

Section~\ref{sec:false-lift-periods} proves the Hecke transfer and
boundedness for the actual descended kernels, for every prescribed
polynomial Fock vector, and applies Lemma~\ref{lem:small-root}
directly at the actual root.

\section{Absolute bounds and transport of periods}\label{sec:period-transport}

\begingroup
\begingroup
\subsection{Absolute bounds for theta slices}\label{f1:sec:ex-slices}
We derive the reduction and rapid bounds for intrinsic Fourier slices of the common signed model. Proposition~\ref{hyp:ex-analytic} specifies their application to the adapted mixed data. Let $S$ and $T$ be framed Hermitian spaces of ranks $n$ and $r$, let $\mathsf W=\operatorname{Hom}_E(S,T)$ with the Hermitian form $h_{\mathsf W}(X,Y)=\operatorname{tr}(X^\dagger Y)$, where $X^\dagger=J_S^{-1}X^*J_T$ is the adjoint, $h_S(X^\dagger t,s)=h_T(t,Xs)$, and let $\langle X,Y\rangle=\operatorname{Tr}_{E/F}(\jmath\,h_{\mathsf W}(X,Y))$. Let $(\rho,\mathscr S)$, $\mathcal T$ and $\omega=\omega_{S,T}$ be the Heisenberg representation, the theta functional and the pair operator of Theorem~\ref{f1:thm:pair-model}, so that $\omega(g,h)\rho(Y)\omega(g,h)^{-1}=\rho(hYg^{-1})$. Put $f=[F:\Q]$. The law \eqref{f1:eq:heisenberg-law} gives
\begin{equation}\label{f1:eq:sl-commute}
 \rho(X)\rho(Y)=\psi_F(\langle X,Y\rangle)\,\rho(Y)\rho(X),\qquad \rho(X)\rho(Y)=\rho(X+Y)\ \text{ if }\langle X,Y\rangle=0 .
\end{equation}

\subsubsection*{Seminorms}
Let $\mathsf W_\infty=\mathsf W\otimes_{\Q}\mathbb R$, fix a basis $(b_i)$ of this real vector space, and write $|Z|=\sum_i|z_i|$ for $Z=\sum_iz_ib_i$. Let $\langle X,Z\rangle_\mathbb R$ denote the trace to $\mathbb R$ of the archimedean component of $\langle X,Z\rangle$, so that $\psi_F(\langle X,Z\rangle)=e^{-2\pi i\langle X,Z\rangle_\mathbb R}$ for $X,Z\in\mathsf W_\infty$. Choose $c_0$ with $2\pi|\langle b_i,Z\rangle_\mathbb R|\le c_0|Z|$ for all $i$ and $Z$. A vector $v$ of $\mathscr S_\infty=\otimes_{\tau}\mathscr S_\tau$ is \emph{smooth} if $Z\mapsto\rho_\infty(Z)v$ is a smooth map. For a smooth vector put $d\rho(X)v=\frac{d}{dt}\rho_\infty(tX)v|_{t=0}$ and
\[
 p_j(v)=\max\bigl\{\|d\rho(b_{i_1})\cdots d\rho(b_{i_m})v\|:0\le m\le j,\ i_1,\ldots,i_m\bigr\}.
\]
A finite vector $\phi_f\in\mathscr S_f$ is \emph{smooth} if $\rho(Y)\phi_f=\phi_f$ for all $Y$ in an open subgroup of $\mathsf W(\mathbb A_{F,f})$. The Schwartz--Bruhat vectors are the finite sums of vectors $v\otimes\phi_f$ with $v$ and $\phi_f$ smooth.

\begin{lemma}\label{f1:lem:sl-seminorms}
Let $v\in\mathscr S_\infty$ be smooth and $Z\in\mathsf W_\infty$.
\begin{enumerate}
\item $d\rho(X)\rho_\infty(Z)=\rho_\infty(Z)\bigl(d\rho(X)-2\pi i\langle X,Z\rangle_\mathbb R\bigr)$ and $p_j(\rho_\infty(Z)v)\le(1+c_0|Z|)^jp_j(v)$.
\item $p_j\bigl((1-\rho_\infty(Z))v\bigr)\le|Z|\,(1+c_0|Z|)^j\,p_{j+1}(v)$.
\item Let $U$ be a unitary operator on $\mathscr S_\infty$ with $U\rho_\infty(X)U^{-1}=\rho_\infty(\gamma X)$ for an $\mathbb R$-linear automorphism $\gamma$ of $\mathsf W_\infty$, and let $\|\gamma^{-1}\|=\max_i|\gamma^{-1}b_i|$. Then $Uv$ is smooth and $p_j(Uv)\le\max(1,\|\gamma^{-1}\|)^jp_j(v)$.
\end{enumerate}
\end{lemma}
\begin{proof}
By \eqref{f1:eq:sl-commute}, $\rho_\infty(tX)\rho_\infty(Z)=e^{-2\pi it\langle X,Z\rangle_\mathbb R}\rho_\infty(Z)\rho_\infty(tX)$, and the derivative at $t=0$ is the identity in (1). Hence $d\rho(b_{i_1})\cdots d\rho(b_{i_m})\rho_\infty(Z)v=\rho_\infty(Z)\prod_s\bigl(d\rho(b_{i_s})-2\pi i\langle b_{i_s},Z\rangle_\mathbb R\bigr)v$. The expansion of the product has $\binom ml$ terms with $l$ scalar factors, each of norm at most $(c_0|Z|)^lp_{m-l}(v)$, which gives the bound in (1). For (2) write $(1-\rho_\infty(Z))v=-\int_0^1\rho_\infty(tZ)\,d\rho(Z)v\,dt$ and $d\rho(Z)=\sum_iz_id\rho(b_i)$. Part (1) for $tZ$ gives $p_j(\rho_\infty(tZ)d\rho(b_i)v)\le(1+c_0|Z|)^jp_{j+1}(v)$. In (3) the relation $\rho_\infty(tX)U=U\rho_\infty(t\gamma^{-1}X)$ gives $d\rho(X)U=U\,d\rho(\gamma^{-1}X)$ on smooth vectors. Writing $\gamma^{-1}b_i=\sum_kc_{ik}b_k$ with $\sum_k|c_{ik}|\le\|\gamma^{-1}\|$ and expanding gives $\|d\rho(b_{i_1})\cdots d\rho(b_{i_m})Uv\|\le\|\gamma^{-1}\|^mp_m(v)$.
\end{proof}

\begin{lemma}[Continuity of the theta functional]\label{f1:lem:sl-theta}
Let $j_0=3nrf$ and let $\phi_f$ be a smooth finite vector. There is a constant $C$ with $|\mathcal T(v\otimes\phi_f)|\le C\,p_{j_0}(v)$ for every smooth $v$.
\end{lemma}
\begin{proof}
Choose a decomposition $\mathsf W=\mathsf X\oplus\mathsf Y$ into Lagrangian subspaces over $F$. The Schr\"odinger representation on $L^2(\mathsf Y(\mathbb A_F))$,
\[
 \rho'(x+y)\phi(t)=\psi_F\bigl(\langle t,x\rangle+\tfrac12\langle y,x\rangle\bigr)\phi(t+y)\qquad(x\in\mathsf X(\mathbb A_F),\ y\in\mathsf Y(\mathbb A_F)),
\]
satisfies \eqref{f1:eq:heisenberg-law}, and the functional $\delta(\phi)=\sum_{\xi\in\mathsf Y(F)}\phi(\xi)$ on Schwartz--Bruhat functions is invariant under $\rho'(a)$ for $a\in\mathsf W(F)$, because $\psi_F$ is trivial on $F$. By the Stone--von Neumann theorem there is a unitary intertwiner $I$ from $\rho$ to $\rho'$, a tensor product of local intertwiners, and by the uniqueness of $\mathcal T$ \cite[\S\S20--30]{WeilRep} we have $\mathcal T=c\,\delta\circ I$ with a constant $c$. A finite vector fixed by $\rho(\mathfrak L)$ for a lattice $\mathfrak L\subset\mathsf W(\mathbb A_{F,f})$ goes to a function on $\mathsf Y(\mathbb A_{F,f})$ that is invariant under translation by $\mathfrak L\cap\mathsf Y$ and under multiplication by the characters $t\mapsto\psi_F(\langle t,x\rangle)$, $x\in\mathfrak L\cap\mathsf X$. Such a function is locally constant and has compact support. Let $\phi'_f=I\phi_f$, let $M$ bound $|\phi'_f|$, and let $\Lambda'\subset\mathsf Y_\infty$ be a lattice that contains every $\xi\in\mathsf Y(F)$ in the support of $\phi'_f$. With $u=Iv$ and $D=\dim_\mathbb R\mathsf Y_\infty=nrf$,
\[
 |\mathcal T(v\otimes\phi_f)|\le|c|M\sum_{\xi\in\Lambda'}|u(\xi)|\le|c|M\Bigl(\sum_{\xi\in\Lambda'}(1+|\xi|^2)^{-D}\Bigr)\sup_t(1+|t|^2)^D|u(t)| .
\]
In the model $\rho'$ the operators $d\rho'(y)$ and $d\rho'(x)$ are the derivative along $y$ and the multiplication by $-2\pi i\langle t,x\rangle_\mathbb R$. The Sobolev inequality on $\mathbb R^D$ bounds the supremum of a function by a constant times the sum of the $L^2$ norms of its derivatives of order at most $D$. For the function $(1+|t|^2)^Du$ these derivatives are sums of products of polynomials of degree at most $2D$ with derivatives of $u$ of order at most $D$, so the supremum is at most a constant times $p_{3D}(v)$.
\end{proof}

\subsubsection*{Slices}
Let $k:E^p\to S$ be an isotropic frame, $p\ge0$, and let $k^\perp$ be the orthogonal complement of its image. Put
\[
 \mathsf A=\{Y\in\mathsf W:Y|_{k^\perp}=0\},\qquad\mathsf N=\{Y\in\mathsf W:Yk=0\}.
\]
For $Y\in\mathsf N$ the image of $Y^\dagger$ lies in $k^\perp$, so $h_{\mathsf W}(Y,Y')=\operatorname{tr}(Y'Y^\dagger)=0$ for $Y'\in\mathsf A$. The dimensions of $\mathsf A$ and $\mathsf N$ over $E$ are $pr$ and $(n-p)r$, hence $\mathsf N$ is the orthogonal complement of $\mathsf A$ for $\langle\cdot,\cdot\rangle$, and $\mathsf A$ is isotropic. Fix an $E$-linear map $\pi_k:S\to E^p$ with $\pi_kk=1$ and put $Y_x=x\pi_k$ for $x\in\operatorname{Hom}_E(E^p,T)$. We use the probability measure on the compact group $[\mathsf A]=\mathsf A(\mathbb A_F)/\mathsf A(F)$. For a Schwartz--Bruhat vector $\phi$ put
\begin{equation}\label{f1:eq:sl-def}
 \tau_0(\phi)=\int_{[\mathsf A]}\mathcal T(\rho(Y)\phi)\,dY,\qquad\tau_x(\phi)=\tau_0(\rho(Y_x)\phi)\quad(x\in\operatorname{Hom}_E(E^p,T)).
\end{equation}
The integrand is a function on $[\mathsf A]$ by \eqref{f1:eq:sl-commute} and the invariance of $\mathcal T$ under $\rho(\mathsf A(F))$. For $p=0$ we have $\mathsf A=0$ and $\tau_0=\mathcal T$.

\begin{proposition}[Slice expansion]\label{f1:prop:sl-expansion}
Let $j_1=j_0+2prf+2$.
\begin{enumerate}
\item $\tau_0\circ\rho(Y)=\tau_0$ for $Y\in\mathsf A(\mathbb A_F)$ and for $Y\in\mathsf N(F)$, and $\tau_x\circ\rho(Y)=\tau_x$ for $Y\in\mathsf N(F)$. The functional $\tau_x$ does not depend on the choice of $\pi_k$.
\item $\tau_x(\phi)=\int_{[\mathsf A]}\psi_F(\langle Y,Y_x\rangle)\,\mathcal T(\rho(Y)\phi)\,dY$, and the characters $Y\mapsto\psi_F(\langle Y,Y_x\rangle)$, $x\in\operatorname{Hom}_E(E^p,T)$, are the characters of $[\mathsf A]$, each occurring once.
\item For every smooth finite vector $\phi_f$ there is a constant $C$ with
\[
 \sum_{x\in\operatorname{Hom}_E(E^p,T)}|\tau_x(v\otimes\phi_f)|\le C\,p_{j_1}(v),\qquad\mathcal T(v\otimes\phi_f)=\sum_x\tau_x(v\otimes\phi_f)
\]
for every smooth $v$.
\item $\tau_{\gamma x}\circ\omega(1,\gamma)=\tau_x$ for $\gamma\in U(T)(F)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) For $Y_0\in\mathsf A(\mathbb A_F)$ we have $\rho(Y)\rho(Y_0)=\rho(Y+Y_0)$, and the measure is invariant. For $Y_0\in\mathsf N(F)$ the operators $\rho(Y)$ and $\rho(Y_0)$ commute by \eqref{f1:eq:sl-commute}, and $\mathcal T\circ\rho(Y_0)=\mathcal T$. For $Y\in\mathsf N(F)$ the number $\langle Y_x,Y\rangle$ is rational, so $\tau_x\circ\rho(Y)=\tau_0\circ\rho(Y)\rho(Y_x)=\tau_x$. Two choices of $\pi_k$ give maps $Y_x$ that differ by an element of $\mathsf N(F)$.

(2) By \eqref{f1:eq:sl-commute} and the invariance of $\mathcal T$ under $\rho(Y_x)$,
\[
 \mathcal T(\rho(Y)\rho(Y_x)\phi)=\psi_F(\langle Y,Y_x\rangle)\mathcal T(\rho(Y_x)\rho(Y)\phi)=\psi_F(\langle Y,Y_x\rangle)\mathcal T(\rho(Y)\phi).
\]
The pairing $(Y,x)\mapsto\langle Y,Y_x\rangle$ of $\mathsf A$ with $\operatorname{Hom}_E(E^p,T)$ is nondegenerate over $F$, because $Y\mapsto Yk$ identifies $\mathsf W/\mathsf N$ with $\operatorname{Hom}_E(E^p,T)$ and $\mathsf N$ is the orthogonal complement of $\mathsf A$. The self-duality of $\mathbb A_F/F$ for $\psi_F$ gives the statement on characters.

(3) Let $\mathfrak L_{\mathsf A}$ be an open compact subgroup of $\mathsf A(\mathbb A_{F,f})$ with $\rho(Y)\phi_f=\phi_f$ for $Y\in\mathfrak L_{\mathsf A}$, and let $\mathfrak D\subset\mathsf A_\infty$ be a compact fundamental domain for the lattice $\mathsf A(F)\cap\mathfrak L_{\mathsf A}$.

Since $\mathsf A(\mathbb A_F)=\mathsf A(F)+\mathsf A_\infty+\mathfrak L_{\mathsf A}$, every class of $[\mathsf A]$ has a representative $Y_\infty+Y_f$ with $Y_\infty\in\mathfrak D$ and $Y_f\in\mathfrak L_{\mathsf A}$, and then $\rho(Y)(v\otimes\phi_f)=(\rho_\infty(Y_\infty)v)\otimes\phi_f$.

Lemma~\ref{f1:lem:sl-theta} and Lemma~\ref{f1:lem:sl-seminorms}(1) give
\begin{equation}\label{f1:eq:sl-sup}
 |\tau_x(v\otimes\phi_f)|\le\sup_{Y_\infty\in\mathfrak D}|\mathcal T(\rho_\infty(Y_\infty)v\otimes\phi_f)|\le C_1\,p_{j_0}(v)
\end{equation}
for all $x$. The integrand in (2) is invariant under $\mathfrak L_{\mathsf A}$, so $\tau_x(v\otimes\phi_f)=0$ unless the character of $x$ is trivial on $\mathfrak L_{\mathsf A}$. These $x$ form a lattice $M$ in the real vector space $\operatorname{Hom}_E(E^p,T)\otimes_\Q\mathbb R$ of dimension $2prf$.

Let $a\in\mathsf A_\infty$. The estimate \eqref{f1:eq:sl-sup} holds for every smooth finite vector and shows that $\tau_0$ is continuous for the seminorm $p_{j_0}$, and Lemma~\ref{f1:lem:sl-seminorms}(2) shows that $t^{-1}(\rho_\infty(ta)-1)v'$ tends to $d\rho(a)v'$ in every seminorm $p_j$. The invariance in (1) therefore gives $\tau_0(d\rho(a)v'\otimes\phi'_f)=0$ for all smooth $v'$ and $\phi'_f$.

With Lemma~\ref{f1:lem:sl-seminorms}(1) for $Z=Y_x$ we get
\[
 \tau_x(d\rho(a)v\otimes\phi_f)=\tau_0\bigl((d\rho(a)+2\pi i\langle a,Y_x\rangle_\mathbb R)\rho_\infty(Y_x)v\otimes\rho_f(Y_x)\phi_f\bigr)=2\pi i\langle a,Y_x\rangle_\mathbb R\,\tau_x(v\otimes\phi_f).
\]
Let $(a_i)$ be a basis of $\mathsf A_\infty$, $\Delta=\sum_id\rho(a_i)^2$ and $q(x)=4\pi^2\sum_i\langle a_i,Y_x\rangle_\mathbb R^2$, a positive definite quadratic form in $x$ by (2). Then $\tau_x((1-\Delta)^mv\otimes\phi_f)=(1+q(x))^m\tau_x(v\otimes\phi_f)$, and \eqref{f1:eq:sl-sup} gives
\[
 |\tau_x(v\otimes\phi_f)|\le C_1(1+q(x))^{-m}p_{j_0}((1-\Delta)^mv)\le C_2(1+q(x))^{-m}p_{j_0+2m}(v).
\]
For $m=prf+1$ the sum of $(1+q(x))^{-m}$ over $M$ converges. This is the first assertion. The function $Y\mapsto\mathcal T(\rho(Y)\phi)$ on $[\mathsf A]$ is continuous and its Fourier series converges absolutely, so its value at $Y=0$ is the sum of its Fourier coefficients.

(4) The operator $\omega(1,\gamma)$ satisfies $\omega(1,\gamma)\rho(Y)=\rho(\gamma Y)\omega(1,\gamma)$ and $\mathcal T\circ\omega(1,\gamma)=\mathcal T$ by Theorem~\ref{f1:thm:pair-model}(1). The map $Y\mapsto\gamma Y$ preserves $\mathsf A$ and the measure of $[\mathsf A]$, and $\gamma Y_x=Y_{\gamma x}$. Hence $\tau_0\circ\omega(1,\gamma)=\tau_0$ and $\tau_{\gamma x}\circ\omega(1,\gamma)=\tau_0\circ\omega(1,\gamma)\rho(Y_x)=\tau_x$.
\end{proof}
In a mixed model in which $\rho(Y)$ multiplies the slice at $x$ by $\psi_F(-\langle Y,Y_x\rangle)$, Fourier orthogonality identifies its theta evaluation with $\tau_x$. Reversing the character replaces $x$ by $-x$. The absolute bound is unchanged by that permutation. The signed constant-term identity requires the actual choice of character and slice normalization in Proposition~\ref{hyp:ex-analytic}.

\subsubsection*{Heights and reduction}
Let $q_T$ be the Witt index of $T$. Fix vectors $e_1,\ldots,e_{q_T},e_1^\vee,\ldots,e_{q_T}^\vee$ of $T$ with $h_T(e_i,e_j)=h_T(e_i^\vee,e_j^\vee)=0$ and $h_T(e_i,e_j^\vee)=\delta_{ij}$, and let $T_0$ be the orthogonal complement of their span. For $a=(a_1,\ldots,a_{q_T})$ with $a_i>0$ let $\mathbf a\in U(T)(F_\infty)$ be the element that maps $e_i$ to $a_ie_i$ and $e_i^\vee$ to $a_i^{-1}e_i^\vee$ and fixes $T_0$, at every archimedean place, and put $\|a\|=\max_i\max(a_i,a_i^{-1})$, with $\|a\|=1$ if $q_T=0$.

Fix a norm on $T_\infty=T\otimes_\Q\mathbb R$ and a lattice $L_T$ in $T\otimes_F\mathbb A_{F,f}$, and define, for $h\in U(T)(\mathbb A_F)$,
\[
 \lambda(h)=\min\{|h_\infty^{-1}\xi|:\xi\in T,\ \xi\ne0,\ h_f^{-1}\xi\in L_T\},\qquad H(h)=\max\bigl(1,\lambda(h)^{-1}\bigr).
\]
Then $H(\gamma h)=H(h)$ for $\gamma\in U(T)(F)$. For $g\in U(S)(\mathbb A_F)$ let $\varrho(g)$ be the larger of the operator norms of $g_\infty$ and $g_\infty^{-1}$ on $S_\infty$ for a fixed norm.

The elements $\mathbf a$ are the connected component of the real points of a maximal $\Q$-split torus of the restriction of scalars of $U(T)$. Reduction theory in its adelic form \cite{f1:SpringerReduction}, \cite[I.2.1]{f1:MW}, which goes back to Borel, Harish-Chandra and Godement \cite{BorelReduction}, gives a compact set $\Omega_T\subset U(T)(\mathbb A_F)$ with
\begin{equation}\label{f1:eq:sl-reduction}
 U(T)(\mathbb A_F)=\bigl\{\gamma\,\mathbf a\,z:\gamma\in U(T)(F),\ a\in\mathbb R_{>0}^{q_T},\ z\in\Omega_T\bigr\}.
\end{equation}
Indeed a Siegel set consists of products $\nu\mathbf a\kappa$ with $\nu$ in a compact subset of the adelic points of the minimal parabolic subgroup that fixes the flag of the $e_i$, with $\kappa$ in a compact set, and with the roots bounded below on $\mathbf a$. The elements $\mathbf a^{-1}\nu\mathbf a$ then remain in a compact set, and $\nu\mathbf a\kappa=\mathbf a(\mathbf a^{-1}\nu\mathbf a)\kappa$.

\begin{lemma}\label{f1:lem:sl-height}
There are constants $c_1,c_2>0$ with $c_1\|a\|\le H(\gamma\mathbf az)\le c_2\|a\|$ for all $\gamma\in U(T)(F)$, $a\in\mathbb R_{>0}^{q_T}$ and $z\in\Omega_T$.
\end{lemma}
\begin{proof}
By rational invariance of $H$, we may take $\gamma=1$. Compactness of $\Omega_T$ gives lattices $L'\subset L''$ in $T\otimes_F\mathbb A_{F,f}$ and a constant $c\ge1$ such that, for $z\in\Omega_T$,
\[
 L'\subset z_f L_T\subset L'',\qquad
 \max(\|z_\infty\|,\|z_\infty^{-1}\|)\le c.
\]
Suppose first that $q_T\ge1$. Among the vectors $e_i,e_i^\vee$ choose $d$ with $\mathbf a^{-1}d=\|a\|^{-1}d$. Choose a positive integer $m$ with $me_i,me_i^\vee\in L'$ for $1\le i\le q_T$. The vector $md$ is admissible in the minimum defining $\lambda$, so
\[
 \lambda(\mathbf a z)\le |z_\infty^{-1}\mathbf a^{-1}md|
 \le cm|d|\,\|a\|^{-1}.
\]
Conversely, every admissible nonzero $\xi$ belongs to $T\cap L''$. There is a constant $c'>0$ depending on the norm such that
\[
 |z_\infty^{-1}\mathbf a^{-1}\xi|\ge c^{-1}c'\|a\|^{-1}|\xi|.
\]
Since $T\cap L''$ is a lattice, the minimum of $|\xi|$ on its nonzero vectors is positive. The two bounds give $H(\mathbf a z)\asymp \|a\|$, uniformly in $a,z$. If $q_T=0$, the same lower bound with $\|a\|=1$ bounds $H(z)$ from above; its lower bound is one.
\end{proof}

\begin{proposition}[Moderate growth]\label{f1:prop:sl-moderate}
Let $\phi_f$ be a smooth finite vector, let $B_S\subset U(S)(\mathbb A_{F,f})$ be compact, and put $A=j_1$. There is a constant $C$ such that
\[
 \sum_x|\tau_x(\omega(g,h)(v\otimes\phi_f))|\le C\,\bigl(\varrho(g)H(h)\bigr)^{A}\,p_{A}(v)
\]
for all $h\in U(T)(\mathbb A_F)$, all $g=g_\infty g_f$ with $g_f\in B_S$, and all smooth $v$. Moreover, for $h=\gamma\mathbf az$ as in \eqref{f1:eq:sl-reduction} the finite vectors $\omega_f(g_f,z_f)\phi_f$ belong to a finite set, and $p_j(\omega_\infty(g_\infty,\mathbf az_\infty)v)\le C_j(\varrho(g)H(h))^jp_j(v)$ for every $j$.
\end{proposition}
\begin{proof}
Proposition~\ref{f1:prop:sl-expansion}(4) permits us to replace $h$ by $\gamma^{-1}h$, so assume $h=\mathbf az$. Every smooth finite vector is a finite sum of translates $\rho_f(Y)V_{0,f}$. By covariance and Theorem~\ref{hyp:cm-model}(i), each such translate is fixed by an open subgroup of $U(S)(\mathbb A_{F,f})\times U(T)(\mathbb A_{F,f})$. Thus
\[
 \mathcal F_0:=\{\omega_f(g_f,z_f)\phi_f:g_f\in B_S,
                        \ z\in\Omega_T\}
\]
is finite, because the orbit map is locally constant on a compact set.

For the real action use $\omega(g,\mathbf az)=\omega(1,\mathbf a)\omega(g,z)$. The inverse maps on $\mathsf W_\infty$ of the two factors are $Y\mapsto\mathbf a^{-1}Y$ and $Y\mapsto z_\infty^{-1}Yg_\infty$. Their norms are bounded by fixed multiples of $\|a\|$ and $\varrho(g)$, respectively. Lemmas~\ref{f1:lem:sl-seminorms}(3) and \ref{f1:lem:sl-height} therefore give
\begin{align*}
 p_j(\omega_\infty(g_\infty,\mathbf az_\infty)v)
 &\le C'_j(\varrho(g)\|a\|)^j p_j(v)\\
 &\le C_j(\varrho(g)H(h))^j p_j(v).
\end{align*}
Apply Proposition~\ref{f1:prop:sl-expansion}(3) with the finite vectors in $\mathcal F_0$ and take the largest of their finitely many constants.
\end{proof}

\subsubsection*{Vanishing of averaged slices}
For a nonzero isotropic vector $d\in T$ and $c\in k^\perp$ put $Y_c=d\,h_S(c,\cdot)\in\mathsf W$, and let $\mathsf L_d=\{Y_c:c\in k^\perp\}$. Since $h_S(c,k)=0$ we have $\mathsf L_d\subset\mathsf N$. The adjoint is $Y_c^\dagger t=c\,h_T(d,t)$, so $h_{\mathsf W}(Y_c,Y_{c'})=\operatorname{tr}(Y_{c'}Y_c^\dagger)=h_S(c',c)h_T(d,d)=0$ and $\mathsf L_d$ is isotropic. For $g\in U(S)(\mathbb A_F)$ and $h\in U(T)(\mathbb A_F)$,
\begin{equation}\label{f1:eq:sl-moved}
 \rho(Y_c)\,\omega(g,h)=\omega(g,h)\,\rho\bigl((h^{-1}d)\,h_S(g^{-1}c,\cdot)\bigr)\qquad(c\in k^\perp\otimes_F\mathbb A_F).
\end{equation}
Let $v_0$ be a finite place of $F$ that splits in $E$ into $w_0,\bar w_0$. Then $\mathsf W_{v_0}=\mathsf W_{w_0}\oplus\mathsf W_{\bar w_0}$ is a decomposition into Lagrangian subspaces. In the realization of $\rho_{v_0}$ on $L^2(\mathsf W_{w_0})$ of Theorem~\ref{hyp:cm-model}(iii) the elements of $\mathsf W_{w_0}$ act by translations, the elements $a\in\mathsf W_{\bar w_0}$ act by multiplication by characters $Z\mapsto\psi_{F_{v_0}}(\epsilon\langle Z,a\rangle)$ with a fixed sign $\epsilon$, and the smooth vectors are the locally constant functions with compact support. We say that a smooth finite vector $\phi_f$ and an element $g_f\in U(S)(\mathbb A_{F,f})$ satisfy the \emph{support condition} at $w_0$ for the frame $k$ if $\phi_f$ is a finite sum of vectors $\phi_{v_0}\otimes\phi^{v_0}$ such that
\begin{equation}\label{f1:eq:sl-support}
 Z\,g_{w_0}^{-1}\bigl(k^\perp\otimes_EE_{w_0}\bigr)=T\otimes_EE_{w_0}\qquad\text{for every }Z\text{ in the support of }\phi_{v_0}.
\end{equation}
For $p=0$ the condition says that every $Z$ in the support is surjective, and it does not involve $g_f$. In general it depends on $g_{w_0}$ through the subspace $g_{w_0}^{-1}k^\perp$, and it holds for $g_f$ if it holds for $1$ and $g_{w_0}$ preserves $k^\perp\otimes_EE_{w_0}$.

\begin{lemma}[Vanishing]\label{f1:lem:sl-vanish}
Let $d\in T$ be a nonzero isotropic vector and let $\ell$ be a linear functional on the Schwartz--Bruhat vectors with $\ell\circ\rho(Y)=\ell$ for all $Y\in\mathsf L_d(\mathbb A_F)$. If $\phi_f$ and $g_f$ satisfy the support condition at $w_0$, then $\ell(\omega(g,h)(v\otimes\phi_f))=0$ for all $g_\infty$, all $h\in U(T)(\mathbb A_F)$ and all smooth $v$.
\end{lemma}
\begin{proof}
Let $c\in k^\perp\otimes_FF_{v_0}$ have the components $(c_w,0)$ at $(w_0,\bar w_0)$. The component of $h_S(c,s)=c^*J_Ss$ at $w_0$ involves the component of $c$ at $\bar w_0$, so it vanishes, and $Y_c$ belongs to $\mathsf W_{\bar w_0}$. Put $d'=h_{v_0}^{-1}d$, $c'=g_{v_0}^{-1}c$ and $Y'=d'h_S(c',\cdot)\in\mathsf W_{\bar w_0}$. For $Z\in\mathsf W_{w_0}$ we have $h_{\mathsf W}(Z,Y')=\operatorname{tr}(Y'Z^\dagger)=h_T(Zc',d')$, and therefore
\[
 \langle Z,Y'\rangle=\jmath_{\bar w_0}\,(Zc'_w)^{\mathsf T}J_{T,\bar w_0}d'_{\bar w_0}=:\beta_c(Z)\in F_{v_0},
\]
with $c'_w=g_{w_0}^{-1}c_w$. The vector $d'_{\bar w_0}$ is not zero. By \eqref{f1:eq:sl-moved} and the hypothesis on $\ell$, the functional $\ell'=\ell\circ\omega(g,h)$ is invariant under $\rho(Y')$, which multiplies the component at $v_0$ by the function $\psi_{F_{v_0}}(\epsilon\beta_c)$. Let $\phi_{v_0}\otimes\phi^{v_0}$ be one of the terms of $\phi_f$ and let $Z_0$ be a point of the support of $\phi_{v_0}$. By \eqref{f1:eq:sl-support} the vectors $Z_0g_{w_0}^{-1}c_w$, $c_w\in k^\perp\otimes E_{w_0}$, fill $T\otimes E_{w_0}$, so there is $c_w$ with $\beta_c(Z_0)\ne0$, and after multiplying $c_w$ by a scalar we have $\psi_{F_{v_0}}(\epsilon\beta_c(Z_0))\ne1$. This function of $Z$ is locally constant. The support of $\phi_{v_0}$ is therefore a finite disjoint union of compact open sets $D_i$ with elements $c^{(i)}$ such that $\psi_{F_{v_0}}(\epsilon\beta_{c^{(i)}})$ equals a constant $\zeta_i\ne1$ on $D_i$. The invariance gives
\[
 \ell'\bigl(v\otimes\one_{D_i}\phi_{v_0}\otimes\phi^{v_0}\bigr)=\zeta_i\,\ell'\bigl(v\otimes\one_{D_i}\phi_{v_0}\otimes\phi^{v_0}\bigr)=0,
\]
and the sum over $i$ is $\ell'(v\otimes\phi_{v_0}\otimes\phi^{v_0})=0$.
\end{proof}

\subsubsection*{The absolute bound}
\begin{theorem}[Absolute slice bound]\label{f1:thm:sl-bound}
Let $k$ be an isotropic frame of rank $p\ge0$ in $S$, let $\phi_f$ be a smooth finite vector and $B_S\subset U(S)(\mathbb A_{F,f})$ a compact set such that $\phi_f$ and every $g_f\in B_S$ satisfy the support condition \eqref{f1:eq:sl-support} at a split place $w_0$. Let $A=3nrf+2prf+2$. For every integer $N\ge0$ there is a constant $C_N$ such that
\[
 \sum_{x\in\operatorname{Hom}_E(E^p,T)}\bigl|\tau_x\bigl(\omega(g,h)(v\otimes\phi_f)\bigr)\bigr|\le C_N\,\varrho(g)^{N+2A}\,H(h)^{-N}\,p_{N+2A}(v)
\]
for all $h\in U(T)(\mathbb A_F)$, all $g=g_\infty g_f$ with $g_f\in B_S$, and all smooth $v\in\mathscr S_\infty$. The constant depends on $S$, $T$, $k$, $N$, $B_S$ and $\phi_f$. It does not depend on $v$, and the exponent $A$ depends on the ranks and on $[F:\Q]$ alone.
\end{theorem}
\begin{proof}
Let $C$ be the constant of Proposition~\ref{f1:prop:sl-moderate}. If $q_T=0$, then $H(h)\le c_2$ by Lemma~\ref{f1:lem:sl-height} and the moderate bound gives the assertion with $C_N=Cc_2^{A+N}$. Let $q_T\ge1$. Both sides are invariant under $h\mapsto\gamma h$, $\gamma\in U(T)(F)$, so let $h=\mathbf az$ with $z\in\Omega_T$, and let $d$ be the vector among the $e_i,e_i^\vee$ with $\mathbf a^{-1}d=\|a\|^{-1}d$. It is isotropic.

Let $B$ be a finite set of maps $x$, let $u_x$ be numbers of absolute value one, and put $\ell=\sum_{x\in B}u_x\tau_x$. By Proposition~\ref{f1:prop:sl-expansion}(1) each $\tau_x$ is invariant under $\rho(\mathsf N(F))$, which contains $\rho(\mathsf L_d(F))$, and so is $\ell$. For a Schwartz--Bruhat vector $\phi$ the function $Y\mapsto\ell(\rho(Y)\phi)$ on $\mathsf L_d(\mathbb A_F)$ is continuous by \eqref{f1:eq:sl-sup} and invariant under $\mathsf L_d(F)$ by \eqref{f1:eq:sl-commute}. Put
\[
 (P\ell)(\phi)=\int_{[\mathsf L_d]}\ell(\rho(Y)\phi)\,dY
\]
with the probability measure. Since $\mathsf L_d$ is isotropic, $\rho$ is a homomorphism on $\mathsf L_d(\mathbb A_F)$, the functional $P\ell$ is invariant under $\rho(\mathsf L_d(\mathbb A_F))$, and Lemma~\ref{f1:lem:sl-vanish} gives $(P\ell)(\Phi)=0$ for $\Phi=\omega(g,h)(v\otimes\phi_f)$. Consequently, for every $j\ge1$,
\begin{equation}\label{f1:eq:sl-differences}
 \ell(\Phi)=\int_{[\mathsf L_d]^j}\ell\Bigl(\prod_{i=1}^j\bigl(1-\rho(Y_i)\bigr)\Phi\Bigr)\,dY_1\cdots dY_j .
\end{equation}
Indeed the expansion of the product is a sum over subsets $I$ of $\{1,\ldots,j\}$ of the terms $(-1)^{|I|}\ell(\rho(\sum_{i\in I}Y_i)\Phi)$, and for $I\ne\varnothing$ the integral of this term over one variable $Y_i$, $i\in I$, is $(-1)^{|I|}(P\ell)(\rho(Y')\Phi)=(-1)^{|I|}(P\ell)(\Phi)=0$, where $Y'$ is the sum of the other $Y_{i'}$, $i'\in I$.

We choose representatives. The vector $\phi_f$ is fixed by $\rho(\mathfrak L)$ for an open subgroup $\mathfrak L$ of $\mathsf W(\mathbb A_{F,f})$. The map $(z_f,g_f,c_f)\mapsto(z_f^{-1}d)h_S(g_f^{-1}c_f,\cdot)$ is continuous and additive in $c_f$, and $\Omega_{T,f}\times B_S$ is compact, so there is an open compact subgroup $M_f$ of $k^\perp\otimes_F\mathbb A_{F,f}$ that this map sends into $\mathfrak L$ for all $z\in\Omega_T$, all $g_f\in B_S$ and each of the $2q_T$ vectors $d$. Let $R$ bound the norm on a compact fundamental domain of the lattice $k^\perp\cap M_f$ in $k^\perp\otimes_\Q\mathbb R$. Every class of $[\mathsf L_d]$ is the class of $Y_c$ with $c=c_\infty+c_f$, $c_f\in M_f$ and $|c_\infty|\le R$. For such $c$, by \eqref{f1:eq:sl-moved},
\begin{align*}
 \rho(Y_c)\Phi&=\omega(g,h)\bigl(\rho_\infty(Y'_\infty)v\otimes\phi_f\bigr),\qquad Y'_\infty=(z_\infty^{-1}\mathbf a^{-1}d)\,h_S(g_\infty^{-1}c_\infty,\cdot),\\
 |Y'_\infty|&\le c_3\,\varrho(g)\,\|a\|^{-1}=:\varepsilon,
\end{align*}
with a constant $c_3$ that depends on $\Omega_T$, $R$ and the norms. The moved elements again lie in an isotropic subspace, so with representatives $Y_{c_i}$ of this kind
\[
 \prod_{i=1}^j\bigl(1-\rho(Y_{c_i})\bigr)\Phi=\omega(g,h)\bigl(v_j\otimes\phi_f\bigr),\qquad v_j=\prod_{i=1}^j\bigl(1-\rho_\infty(Y'_{i,\infty})\bigr)v .
\]
Lemma~\ref{f1:lem:sl-seminorms}(2), applied $j$ times, gives $p_A(v_j)\le\varepsilon^j(1+c_0\varepsilon)^{j(A+j)}p_{A+j}(v)$. The integrand of \eqref{f1:eq:sl-differences} depends on the classes of the $Y_i$ alone, and its absolute value is at most $\sum_x|\tau_x(\omega(g,h)(v_j\otimes\phi_f))|$. Proposition~\ref{f1:prop:sl-moderate} therefore gives
\[
 |\ell(\Phi)|\le C\bigl(\varrho(g)H(h)\bigr)^A\varepsilon^j(1+c_0\varepsilon)^{j(A+j)}p_{A+j}(v).
\]
Take $j=N+A$. If $\varepsilon\le1$, then Lemma~\ref{f1:lem:sl-height} gives $\varepsilon\le c_2c_3\varrho(g)H(h)^{-1}$, and the right side is at most a constant times $\varrho(g)^{N+2A}H(h)^{-N}p_{N+2A}(v)$. If $\varepsilon>1$, then $H(h)\le c_2\|a\|<c_2c_3\varrho(g)$, and Proposition~\ref{f1:prop:sl-moderate} gives directly
\[
 |\ell(\Phi)|\le C\varrho(g)^AH(h)^{A+N}H(h)^{-N}p_A(v)\le C(c_2c_3)^{A+N}\varrho(g)^{N+2A}H(h)^{-N}p_A(v).
\]
The constants do not depend on $B$ or on the numbers $u_x$. Choose $u_x$ with $u_x\tau_x(\Phi)=|\tau_x(\Phi)|$ and take the supremum over $B$.
\end{proof}

\begin{corollary}[Theta integrals]\label{f1:cor:sl-integrals}
In the setting of Theorem~\ref{f1:thm:sl-bound} let $\xi$ be a bounded measurable function on $[U(T)]$.
\begin{enumerate}
\item The function $h\mapsto\sum_x|\tau_x(\omega(g,h)(v\otimes\phi_f))|$ is invariant under $U(T)(F)$ and bounded by $C_0\varrho(g)^{2A}p_{2A}(v)$, the quotient $[U(T)]$ has finite volume, and
\[
 \int_{[U(T)]}\mathcal T\bigl(\omega(g,h)(v\otimes\phi_f)\bigr)\xi(h)\,dh=\int_{[U(T)]}\sum_x\tau_x\bigl(\omega(g,h)(v\otimes\phi_f)\bigr)\xi(h)\,dh .
\]
For every $N$ the function $H(h)^N\sum_x|\tau_x(\omega(g,h)(v\otimes\phi_f))|$ is bounded on $U(T)(\mathbb A_F)$.
\item For $p=0$ and a finite vector whose component at $v_0$ is supported on surjective maps, the integral $I(g)=\int_{[U(T)]}\mathcal T(\omega(g,h)(v\otimes\phi_f))\xi(h)\,dh$ converges absolutely for every $g\in U(S)(\mathbb A_F)$, uniformly for $g$ in compact sets, and $I$ is a continuous function of $g$.
\end{enumerate}
\end{corollary}
\begin{proof}
The invariance is Proposition~\ref{f1:prop:sl-expansion}(4), the bound is the case $N=0$ of the theorem, and the volume of $[U(T)]$ is finite \cite{BorelReduction}, because $U(T)$ has no nontrivial character defined over $F$. The displayed equality is Proposition~\ref{f1:prop:sl-expansion}(3). In (2) the support condition does not involve $g$, so the theorem applies to every compact set $B_S$. The operators $\omega_\infty(g_\infty,1)$ are strongly continuous, and with Lemma~\ref{f1:lem:sl-seminorms}(3) this gives the continuity of $g_\infty\mapsto\omega_\infty(g_\infty,1)v$ in every seminorm $p_j$. The finite part $g_f\mapsto\omega_f(g_f,1)\phi_f$ is locally constant. Hence the integrand is continuous in $g$ for each $h$ by Lemma~\ref{f1:lem:sl-theta}, and dominated convergence gives the continuity of $I$.
\end{proof}

\begin{theorem}[Reduction and support in the adapted frames]\label{rsix:thm:intrinsic-reduction}
Let $\phi_f$ be a smooth finite vector, let $B_S\subset U(S)(\mathbb A_{F,f})$ be compact, and let $\varrho(g)$, $H(h)$, the seminorms $p_j$, the elements $\mathbf a$, the set $\Omega_T$ and the slice functionals $\tau_x$ be those of Section~\ref{f1:sec:ex-slices}, so that $t_x(g,h;\phi)=\tau_x(\omega(g,h)\phi)$. Put $A=3nrf+2prf+2$, where $n$ and $r$ are the ranks of $S$ and $T$ and $f=[F:\Q]$.
\begin{enumerate}
\item Every $h\in U(T)(\mathbb A_F)$ has the form $h=\delta^{-1}\mathbf az$ with $\delta\in U(T)(F)$ and $z\in\Omega_T$, and $c_1\|a\|\le H(h)\le c_2\|a\|$ with constants $c_1,c_2>0$. For $g=g_\infty g_f$ with $g_f\in B_S$ the finite vectors $\omega_f(g_f,z_f)\phi_f$ belong to a finite set, and
\begin{align*}
 p_j\bigl(\omega_\infty(g_\infty,\mathbf az_\infty)v\bigr)&\le C_j\bigl(\varrho(g)H(h)\bigr)^jp_j(v),\\
 \sum_x|t_x(g,h;v\otimes\phi_f)|&\le C\bigl(\varrho(g)H(h)\bigr)^Ap_A(v).
\end{align*}
\item Suppose that $T$ is isotropic. For $h=\delta^{-1}\mathbf az$ there is a vector $d$ among the $2q_T$ isotropic vectors $e_i,e_i^\vee$ such that $\delta^{-1}d$ has moved length $|h_\infty^{-1}\delta^{-1}d|\le c_4H(h)^{-1}$ and moved finite coordinates $h_f^{-1}\delta^{-1}d=z_f^{-1}d$ in a fixed lattice. There is a lattice in $k^\perp$, with an $E$-basis $c_1,\ldots,c_s$ of $k^\perp$ in it, such that for every $c$ in this lattice the finite component of the moved map $(h^{-1}\delta^{-1}d)\,h_S(g^{-1}c,\cdot)$ fixes $\phi_f$ and $|g_\infty^{-1}c_j|\le c_5\varrho(g)$. If $\phi_f$ and $g_f$ satisfy the support condition \eqref{f1:eq:sl-support} at a split place $w_0$, then for every $Z$ in the support of the component of $\phi_f$ at $w_0$ the modulation pairings of $Z$ with the moved maps of $\delta^{-1}d$ and $c\in k^\perp\otimes E_{w_0}$ do not all vanish.
\end{enumerate}
\end{theorem}
\begin{proof}
Part (1) is \eqref{f1:eq:sl-reduction}, Lemma~\ref{f1:lem:sl-height} and Proposition~\ref{f1:prop:sl-moderate}. Part (2) is contained in the proofs of Lemma~\ref{f1:lem:sl-vanish} and Theorem~\ref{f1:thm:sl-bound}, applied to $\delta h$.
\end{proof}
Theorem~\ref{f1:thm:sl-bound} is intrinsic: its proof uses the
slice expansion, the moderate estimate and the vanishing of
averaged slices established in this subsection. Lemma~\ref{lem:ex-abs}
is its mixed-model application, after identification by
Theorem~\ref{f1:thm:mx-model} and verification of
\eqref{f1:eq:sl-support} on the stated source domain.

\endgroup
\endgroup

\begingroup
\begingroup
\subsection{Adapted elements, shears and straightening}\label{f1:sec:ex-adapted}
We compute the elements $n_\pm$, $z_D$, $z_A$ in \eqref{eq:ex-commutator} and the corresponding Fourier coefficients for an equivariant lift. Let $\mathscr X$ be a Hermitian space over $E$ with form $h$, conjugate-linear in the first variable, and with an orthogonal decomposition
\[
 \mathscr X=(Eu\oplus Eu')\oplus\Bigl(\bigoplus_{i=1}^pEk_i\oplus\bigoplus_{i=1}^pEk_i^\vee\Bigr)\oplus\mathscr X_0,
\]
in which $u,u',k_i,k_i^\vee$ are isotropic, $h(u,u')=1$, $h(k_i,k_j^\vee)=\delta_{ij}$, and all other pairings among these vectors vanish. Put $m=\dim\mathscr X$ and $G=U(\mathscr X)$. We write $k$ and $k^\vee$ for the rows $(k_1,\ldots,k_p)$ and $(k_1^\vee,\ldots,k_p^\vee)$, and $kc=\sum_ik_ic_i$ for a column $c$. For vectors $x,y$ with $h(x,x)=h(y,y)=h(x,y)=0$ let
\[
 E(x,y)v=v+x\,h(y,v)-y\,h(x,v).
\]
A direct expansion gives $h(E(x,y)v,E(x,y)v')=h(v,v')$, so $E(x,y)\in G$, and $gE(x,y)g^{-1}=E(gx,gy)$ for $g\in G$. For rows $a,b,\beta$ of length $p$, a matrix $S\in M_p$ with $S^*=-S$, a scalar $\sigma$ with $\bar\sigma=-\sigma$, a scalar $t\ne0$ and $\gamma\in\operatorname{GL}_p$, with entries in $E$ or in $\mathbb A_E$, define elements of $G$ that fix $\mathscr X_0$ by
\begin{align*}
 n_+(a)&=E(-ka^*,u'): & u&\mapsto u-ka^*, & k_j^\vee&\mapsto k_j^\vee+a_ju',\\
 n_-(b)&=E(-kb^*,u): & u'&\mapsto u'-kb^*, & k_j^\vee&\mapsto k_j^\vee+b_ju,\\
 r(\beta)&=E(u,k^\vee\beta^*): & k_j&\mapsto k_j+u\beta_j, & u'&\mapsto u'-k^\vee\beta^*,\\
 z(S)&: & k_j^\vee&\mapsto k_j^\vee+kSe_j, & z_A(\sigma)&:\ u'\mapsto u'+u\sigma,\\
 m(t,\gamma)&: & u&\mapsto ut,\quad u'\mapsto u'\bar t^{-1}, & k&\mapsto k\gamma,\quad k^\vee\mapsto k^\vee(\gamma^*)^{-1}.
\end{align*}
Each element fixes the basis vectors that its line does not mention. For a matrix $M\in M_p$ put $z_D(M)=z(M-M^*)$. Let $Y$ be the span of $u,k_1,\ldots,k_p$ and $Y^\vee$ the span of $u',k_1^\vee,\ldots,k_p^\vee$. For a skew-Hermitian matrix $\Sigma$ of size $p+1$ let $z_Y(\Sigma)$ fix $Y$ and $\mathscr X_0$ and map the row $(u',k^\vee)$ to $(u',k^\vee)+(u,k)\Sigma$.

\begin{lemma}\label{f1:lem:ex-elements}
The elements above belong to $G$ and satisfy the following relations.
\begin{enumerate}
\item The maps $a\mapsto n_+(a)$, $b\mapsto n_-(b)$, $\beta\mapsto r(\beta)$, $S\mapsto z(S)$ and $\sigma\mapsto z_A(\sigma)$ are homomorphisms. The elements $z(S)$ commute with $n_\pm$ and with $z_A(\sigma)$, the elements $z_A(\sigma)$ commute with $n_-(b)$ and $r(\beta)$, and
\[
 n_+(a)n_-(b)=z_D(-a^*b)\,n_-(b)n_+(a).
\]
\item For $P=m(t,\gamma)$ and $t'=\bar t^{-1}$,
\begin{align*}
 P^{-1}n_+(a)P&=n_+(a_P),\quad a_P^*=\gamma^{-1}a^*t,\qquad
 P^{-1}n_-(b)P=n_-(b_P),\quad b_P^*=\gamma^{-1}b^*t',\\
 P^{-1}z(S)P&=z\bigl(\gamma^{-1}S(\gamma^*)^{-1}\bigr).
\end{align*}
\item If $\Sigma=\left(\begin{smallmatrix}\sigma&-c^*\\c&S\end{smallmatrix}\right)$, then $z_Y(\Sigma)=z_A(\sigma)\,n_-(-c^*)\,z(S)$.
\item Let $q\in G$ preserve $Y$ and $Y^\vee$, with $q(u,k)=(u,k)G_q$. Then $q^{-1}z_Y(\Sigma)q=z_Y(G_q^{-1}\Sigma(G_q^*)^{-1})$. For $q=r(\beta)$ the matrix is $G_q=\left(\begin{smallmatrix}1&\beta\\0&1\end{smallmatrix}\right)$, and $G_q^*\left(\begin{smallmatrix}0&0\\0&T\end{smallmatrix}\right)G_q=\left(\begin{smallmatrix}0&0\\0&T\end{smallmatrix}\right)$ for every $T\in M_p$.
\item The element $n_+(a)m(t,\gamma)$ preserves $Y$ and $Y^\vee$ and acts on $(u,k)$ by the matrix $\left(\begin{smallmatrix}t&0\\-a^*t&\gamma\end{smallmatrix}\right)$. The element $n_-(b)m(t,\gamma)$ preserves the spans of $(u',k)$ and of $(u,k^\vee)$ and acts on $(u',k)$ by $\left(\begin{smallmatrix}t'&0\\-b^*t'&\gamma\end{smallmatrix}\right)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The formulas for $E(x,y)$ follow by applying the Hermitian pairing to the basis vectors; for example, $h(ka^*,k_j^\vee)=a_j$. The matrices $S$ and $\sigma$ are skew-Hermitian, and $(\gamma^*)^{-1}$ acts on the dual frame. These facts give preservation of the form by $z(S),z_A(\sigma)$ and $m(t,\gamma)$ and the asserted homomorphism and commutation properties.

For (1), both products send $u$ to $u-ka^*$ and $u'$ to $u'-kb^*$, and fix $k$. On the dual vectors they act by
\begin{align*}
 n_+(a)n_-(b)k_j^\vee
   &= k_j^\vee+a_ju'+b_j(u-ka^*),\\
 n_-(b)n_+(a)k_j^\vee
   &= k_j^\vee+b_ju+a_j(u'-kb^*).
\end{align*}
The difference is $k(-a^*b+b^*a)e_j$, which gives the commutator in (1).

For (2), conjugation of an Eichler map satisfies
\[
 P^{-1}E(x,y)P=E(P^{-1}x,P^{-1}y),\qquad
 E(x,yc)=E(x\bar c,y).
\]
Consequently
\begin{align*}
 P^{-1}n_+(a)P
 &=E(-k\gamma^{-1}a^*,u'\bar t)\\
 &=E(-k\gamma^{-1}a^*t,u').
\end{align*}
For $n_-(b)$ use the same identity with $P^{-1}u=ut^{-1}$. The action on $k^\vee$ is
\[
 z(S)Pk^\vee=k^\vee(\gamma^*)^{-1}+kS(\gamma^*)^{-1},
\]
which gives the conjugation law for $z(S)$.

In (3), both expressions fix $(u,k)$ and send the remaining basis vectors to
\[
 u'+u\sigma+kc,\qquad k_j^\vee-u\bar c_j+kSe_j.
\]
For (4), $q$ acts on $(u',k^\vee)$ by $(G_q^*)^{-1}$. Thus
\[
 q^{-1}z_Y(\Sigma)q(u',k^\vee)
 =(u',k^\vee)+(u,k)G_q^{-1}\Sigma(G_q^*)^{-1}.
\]
For $q=r(\beta)$ the matrix $G_q$ is upper unitriangular and direct multiplication gives the stated identity for $0\oplus T$. The actions in (5) are the restrictions of the displayed basis actions to the indicated subspaces.
\end{proof}

Let $\psi_E=\psi_F\circ\operatorname{Tr}_{E/F}$, and write $\operatorname{Tr}(M)=\operatorname{Tr}_{E/F}(\operatorname{tr}M)$ for a matrix $M$, so that $\psi(\operatorname{Tr}(TM))$ in the notation of this section is $\psi_E(\operatorname{tr}(TM))$. For skew-Hermitian $T$ and $S$ the number $\operatorname{tr}(TS)$ belongs to $\mathbb A_F$, and $\psi_F(\operatorname{tr}(T(M-M^*)))=\psi_E(\operatorname{tr}(TM))$. Let $f$ be a continuous function on $G(F)\backslash G(\mathbb A_F)$. For a skew-Hermitian matrix $T\in M_p(E)$, rows $a,b\in\mathbb A_E^{1\times p}$ and $g\in G(\mathbb A_F)$ put
\begin{align*}
 f_T(g)&=\int_{[S]}f(z(S)g)\psi_F(\operatorname{tr}(TS))\,dS,\\
 U_g(a)&=\int_{[b]}f_T(n_-(b)n_+(a)g)\,db,\qquad
 V_g(b)=\int_{[a]}f_T(n_+(a)n_-(b)g)\,da,
\end{align*}
with probability measures on the compact quotients of adelic skew-Hermitian matrices and adelic rows by rational ones. Then $f_T(z_D(M)g)=\psi(-\operatorname{Tr}(TM))f_T(g)$, and $f_T$ is invariant on the left under $n_\pm$ and $z_A$ at rational arguments, by Lemma~\ref{f1:lem:ex-elements}(1). These are the functions $f_T$, $U_g$ and $V_g$ of Lemma~\ref{lem:ex-opposite}. For a skew-Hermitian matrix $\Xi\in M_{p+1}(E)$ put $f_\Xi(g)=\int_{[\Sigma]}f(z_Y(\Sigma)g)\psi_F(\operatorname{tr}(\Xi\Sigma))\,d\Sigma$.

\begin{lemma}\label{f1:lem:ex-bordered}
Let $f$ be a continuous function on $G(F)\backslash G(\mathbb A_F)$ and let $T\in M_p(E)$ be skew-Hermitian. For every $g\in G(\mathbb A_F)$,
\[
 f_{0\oplus T}(g)=\int_{[\sigma]}U_{z_A(\sigma)g}(0)\,d\sigma,\qquad
 f_{0\oplus T}(r(\beta_0)g)=f_{0\oplus T}(g)\quad(\beta_0\in E^{1\times p}).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{f1:lem:ex-elements}(3) the group of the $z_Y(\Sigma)$ is the product of the three commuting groups $z_A(\sigma)$, $n_-(b)$ and $z(S)$, and $\operatorname{tr}((0\oplus T)\Sigma)=\operatorname{tr}(TS)$. Fubini's theorem on the compact quotients gives the first formula. For rational $q$ as in Lemma~\ref{f1:lem:ex-elements}(4), the invariance of $f$ under $q$ and the substitution $\Sigma\mapsto G_q\Sigma G_q^*$, which preserves the probability measure, give $f_\Xi(qg)=f_{G_q^*\Xi G_q}(g)$. For $q=r(\beta_0)$ the index $0\oplus T$ is unchanged.
\end{proof}

We now fix the integral data. Let $S_0$ be a set of finite places of $F$, and for $v\in S_0$ let $c_v\in F_v^\times$, a unit for almost all $v$, and let $L_{0,v}$ be a lattice in $\mathscr X_{0,v}$. Put
\[
 L_v=\mathcal O_vu\oplus c_v\mathcal O_vu'\oplus\bigoplus_i\mathcal O_vk_i\oplus\bigoplus_ic_v\mathcal O_vk_i^\vee\oplus L_{0,v},\qquad
 K_v=\operatorname{Stab}_{G(F_v)}(L_v),
\]
where $\mathcal O_v$ is the maximal order of $E_v=E\otimes_FF_v$. Let $d_v\in E_v^\times$ generate the module of all $x$ with $\psi_E(x\mathcal O_v)=1$, and put $\delta_v=c_vd_v$. Then
\begin{equation}\label{f1:eq:ex-integral}
\begin{aligned}
 n_+(a)\in K_v&\iff a\in\mathcal O_v^{1\times p},\qquad
 n_-(b)\in K_v\iff c_vb\in\mathcal O_v^{1\times p},\\
 z(S)\in K_v&\iff c_vS\in M_p(\mathcal O_v),
\end{aligned}
\end{equation}
by the displayed actions on the basis of $L_v$. Every element of $\operatorname{GL}_{p+1}(\mathcal O_v)$, acting on $Y_v$ in the basis $(u,k)$, on $Y_v^\vee$ by the dual matrix and trivially on $\mathscr X_{0,v}$, belongs to $K_v$, and the same holds for the span of $(c_vu',k)$ and its dual span of $(u,c_vk^\vee)$.

Let $v_0\notin S_0$ be a finite place of $F$ that splits in $E$ into $w_0,\bar w_0$. The projection to the component at $w_0$ identifies $G(F_{v_0})$ with $\operatorname{GL}(\mathscr X_{w_0})$. Fix $c_{v_0}\in F_{v_0}^\times$ and a lattice $L_{0,w_0}$ in $\mathscr X_{0,w_0}$, and use the basis $u,c_{v_0}u',k,c_{v_0}k^\vee$ together with a basis of $L_{0,w_0}$ to identify $\mathscr X_{w_0}$ with $E_{w_0}^m$. Let $\mathcal O=\mathcal O_{w_0}$, $\varpi=\varpi_{w_0}$, and let $l_0\in M_{p,m}(\mathcal O)$ be the matrix of the coordinates along $c_{v_0}k_1^\vee,\ldots,c_{v_0}k_p^\vee$. Thus $l_0u=0$. Let $\mathsf C=M_{m,p}(E_{w_0})$, with the action $(x\cdot\Psi)(y)=\Psi(x^{-1}y)$ of $\operatorname{GL}_m(E_{w_0})$ on functions on $\mathsf C$, and let $\eta$ be a character of $\mathcal O^\times$, extended by zero to $\mathcal O$. The \emph{standard vector} is
\[
 \Psi_0(y)=\one_{M_{m,p}(\mathcal O)}(y)\,\eta(\det l_0y).
\]
A \emph{$u$-shear} is an element $e=1+uc''$ of $\operatorname{GL}_m(E_{w_0})$, where $c''$ is a row with $c''u=0$. The components at $v_0$ of $z_A(\sigma)$, of $n_-(b)$ for $b$ supported at $w_0$, and of $r(\beta)$ for $\beta$ supported at $w_0$ are $u$-shears, because they add to each basis vector a multiple of $u$ and fix $u$. Let $\mathsf C^\circ$ be the open set of all $y\in\mathsf C$ with $\det(l_0y)\ne0$. It contains the supports of $\Psi_0$ and of the function $p_0$ of Lemma~\ref{f1:lem:ex-gauss}. For a locally constant function $\Psi$ with compact support on $\mathsf C$, a point $g\in G(\mathbb A_F)$ is \emph{$\Psi$-admissible} if $\det(l_0g_{w_0}y)\ne0$ for every $y$ in the support of $\Psi$. This is an open condition on $g_{w_0}$. If the support of $\Psi$ lies in $\mathsf C^\circ$, then every $g$ with $l_0g_{w_0}=l_0$ is $\Psi$-admissible. The equality $l_0g_{w_0}=l_0$ holds when $g_{v_0}k_j=k_j$ for all $j$, because $l_0$ is a scalar multiple of the row of the functionals $h(k_j,\cdot)$. Every $g$ with $l_0g_{w_0}-l_0\in\varpi M_{p,m}(\mathcal O)$ is $\Psi_0$-admissible. We say admissible when $\Psi$ is fixed. Left multiplication by $n_\pm$, $z$, $z_A$ and by $u$-shears at $v_0$ preserves admissibility, because these elements do not change the coordinates along $k^\vee$.

\begin{definition}\label{f1:def:ex-lift}
An \emph{equivariant lift} at $w_0$ is a linear map $\mathcal D$ from a space $\mathscr S_0$ of locally constant compactly supported functions on $\mathsf C$, stable under $\operatorname{GL}_m(E_{w_0})$ and containing the specific tests used below, including $\Psi_0$ whenever it is invoked, to the space of continuous functions on $G(F)\backslash G(\mathbb A_F)$ that are invariant on the right under $K_v$ for every $v\in S_0$, such that
\[
 \mathcal D(x\cdot\Psi)(g)=\mu(x)\,\mathcal D(\Psi)(gx)\qquad(x\in\operatorname{GL}_m(E_{w_0}),\ g\in G(\mathbb A_F))
\]
for a function $\mu$ with values in $\C^\times$ and with $\mu(x)=1$ for unipotent $x$.
\end{definition}
When the set $R$ of Section~\ref{sec:theta-integrals} has several places, $w_0$ is one of them, and a lift defined on products of functions over the places of $R$ gives an equivariant lift at $w_0$ for each choice of the factors at the other places of $R$. The statements below are applied in this way at one place of $R$ at a time.

For an equivariant lift $\mathcal D$ and $\Psi\in\mathscr S_0$ we write $U^\Psi_g$, $V^\Psi_g$ for the means of $f=\mathcal D(\Psi)$. If $e\in\operatorname{GL}_m(E_{w_0})$ is unipotent and $x=g_{w_0}$, then $eg=g\,(x^{-1}ex)$ in $G(\mathbb A_F)$, and the equivariance gives
\begin{equation}\label{f1:eq:ex-left-right}
 \mathcal D(\Psi)(neg)=\mathcal D\bigl((x^{-1}ex)\cdot\Psi\bigr)(ng)\qquad(n\in G(\mathbb A_F)).
\end{equation}

\begin{lemma}[Shear invariance]\label{f1:lem:ex-shear}
Let $\mathcal D$ be an equivariant lift at $w_0$, let $T\in M_p(E)$ be skew-Hermitian, let $\Psi\in\mathscr S_0$, and let $g\in G(\mathbb A_F)$ be $\Psi$-admissible. For every $u$-shear $e$ at $w_0$ the means of $f=\mathcal D(\Psi)$ satisfy $U_{eg}(0)=U_g(0)$. The same statement holds for $V$ and the shears $1+u'c''$ with $c''u'=0$, when $u$ and $u'$ exchange their roles.
\end{lemma}
\begin{proof}
Put $x=g_{w_0}$, $k_1=x^{-1}u$, $l=l_0x$ and $\mathcal F(\Phi)=U^\Phi_g(0)$ for $\Phi\in\mathscr S_0$. Then $lk_1=l_0u=0$. For a row $w\in E_{w_0}^{1\times p}$ the $u$-shear $1+uwl_0$ is the component at $v_0$ of $n_-(b')$, where $b'$ equals $c_{v_0}^{-1}w$ at $w_0$ and zero at all other places. By \eqref{f1:eq:ex-left-right} and the translation invariance of the measure on $[b]$,
\[
 \mathcal F(\Phi\circ S_w)=U^\Phi_{n_-(b')g}(0)=\mathcal F(\Phi),\qquad S_w=1-k_1wl,
\]
for every $\Phi\in\mathscr S_0$. Let $e=1+uc''$ and $c'=c''x$, so that $c'k_1=0$ and $x^{-1}e^{-1}x=1-k_1c'=:S$. By \eqref{f1:eq:ex-left-right} we have to prove $\mathcal F(\Psi\circ S)=\mathcal F(\Psi)$. The matrices $S_w$ and $S$ commute, and $S_wS=1-k_1(c'+wl)$. If $y\in\mathsf C$ and $ly$ is invertible, then $S_wSy=S_{w'}y$ with $w'=w+c'y(ly)^{-1}$. By admissibility the matrix $lz=l_0g_{w_0}z$ is invertible for every $z$ in the support of $\Psi$, and this support is compact. Choose a lattice $D\subset E_{w_0}^{1\times p}$ that contains $c'z(lz)^{-1}$ for all these $z$. Suppose that $\Psi(S_wy)\ne0$ or $\Psi(S_wSy)\ne0$ for some $w$, and let $z$ be the argument. Since $lk_1=0$ and $c'k_1=0$, we have $ly=lz$ and $c'y=c'z$, hence $ly$ is invertible and $c'y(ly)^{-1}\in D$. Translation invariance of the Haar measure of $D$ gives
\[
 \int_D\Psi(S_wSy)\,dw=\int_D\Psi(S_wy)\,dw
\]
for such $y$, and both sides vanish for all other $y$. The map $w\mapsto\Psi\circ S_w$ is locally constant, because an open subgroup of $\operatorname{GL}_m(\mathcal O)$ fixes $\Psi$. Both integrals are therefore finite sums of translates of $\Psi\circ S$ and of $\Psi$. Applying $\mathcal F$ and its invariance under every $S_w$ gives $\operatorname{vol}(D)\mathcal F(\Psi\circ S)=\operatorname{vol}(D)\mathcal F(\Psi)$. The proof for $V$ is the same with $n_+(a')$ in place of $n_-(b')$.
\end{proof}

\begin{proposition}[Radical invariance]\label{f1:prop:ex-radical}
Let $\mathcal D$ be an equivariant lift at $w_0$, let $\Psi\in\mathscr S_0$ and $f=\mathcal D(\Psi)$, let $T\in M_p(E)$ be skew-Hermitian, and let $g\in G(\mathbb A_F)$ be $\Psi$-admissible. Then
\[
 U_{z_A(\sigma)g}(0)=U_g(0),\qquad f_{0\oplus T}(g)=U_g(0),\qquad U_{r(\beta)g}(0)=U_g(0)
\]
for every adelic skew scalar $\sigma$ and every $\beta\in\mathbb A_E^{1\times p}$ whose components at $w_0$ and $\bar w_0$ vanish. The same statements hold for $V_g(0)$, with $u'$ in place of $u$, with $r'(\beta)=E(u',k^\vee\beta^*)$ in place of $r(\beta)$ and with the index $0\oplus T$ for the frame $(u',k)$.
\end{proposition}
\begin{proof}
The skew scalars of $E$ form a line over $F$, and $F+F_{v_0}$ is dense in $\mathbb A_F$. Write $\sigma=\sigma_0+\sigma_1+\sigma_2$ with $\sigma_0$ rational, $\sigma_1$ supported at $v_0$ and $\sigma_2$ with vanishing component at $v_0$. Rational invariance of $f_T$ under $z_A(\sigma_0)$ and Lemma~\ref{f1:lem:ex-shear} at the admissible point $z_A(\sigma_2)g$ give $U_{z_A(\sigma)g}(0)=U_{z_A(\sigma_2)g}(0)$. The decomposition exists with $\sigma_2$ in any prescribed neighborhood of zero, and $U_{z_A(\sigma_2)g}(0)$ is a continuous function of $\sigma_2$. This proves the first formula, and Lemma~\ref{f1:lem:ex-bordered} gives the second.

Let $\beta$ be as in the statement. The point $r(\beta)g$ has the component $g_{v_0}$ at $v_0$, so it is admissible and $U_{r(\beta)g}(0)=f_{0\oplus T}(r(\beta)g)$. The group $E^{1\times p}+E_{w_0}^{1\times p}$ is dense in $\mathbb A_E^{1\times p}$. Write $\beta=\beta_0+\beta_1+\beta_2+\beta_3$ with $\beta_0$ rational, $\beta_1$ supported at $w_0$, $\beta_2$ supported at $\bar w_0$ and $\beta_3$ with vanishing components at $w_0$ and $\bar w_0$, where $\beta_2$ and $\beta_3$ lie in a prescribed neighborhood of zero. The elements $r(\beta_i)$ commute. Put $g''=r(\beta_2)r(\beta_3)g$. The component of $r(\beta_2)$ at $w_0$ maps $c_{v_0}u'$ to $c_{v_0}u'-c_{v_0}k^\vee\epsilon$ and fixes the other basis vectors, where the column $\epsilon$ tends to zero with $\beta_2$. Let $\lambda_{u'}$ be the coordinate along $c_{v_0}u'$. Hence $l_0g''_{w_0}=l_0g_{w_0}-\epsilon\lambda_{u'}g_{w_0}$, and $g''$ is admissible when $\beta_2$ is small, because the support of $\Psi$ is compact. The same holds for $z_A(\sigma)g''$. Lemma~\ref{f1:lem:ex-bordered}, the relation $z_A(\sigma)r(\beta_1)=r(\beta_1)z_A(\sigma)$ and Lemma~\ref{f1:lem:ex-shear} for the $u$-shear $r(\beta_1)$ give
\[
 f_{0\oplus T}(r(\beta)g)=f_{0\oplus T}(r(\beta_1)g'')=\int_{[\sigma]}U_{r(\beta_1)z_A(\sigma)g''}(0)\,d\sigma=f_{0\oplus T}(g'').
\]
The function $f_{0\oplus T}$ is continuous and $g''$ tends to $g$ when $\beta_2$ and $\beta_3$ tend to zero. Hence $f_{0\oplus T}(r(\beta)g)=f_{0\oplus T}(g)=U_g(0)$.
\end{proof}

Let $\Psi\in\mathscr S_0$. A point $P\in G(\mathbb A_F)$ is \emph{straight} if it is $\Psi$-admissible and $P_v=m(t_v,\gamma_v)\,g_{0,v}$ for every $v\in S_0$, where $g_{0,v}\in U(\mathscr X_0)(F_v)$ acts as the identity on $u,u',k,k^\vee$. The elements $g_{0,v}$ commute with $n_\pm$, $z$, $z_A$, $r$, $m$ and with the elements of $K_v$ that fix $\mathscr X_{0,v}$ pointwise, and Lemma~\ref{f1:lem:ex-elements}(2) holds for $P=m(t,\gamma)g_0$. For a straight point and a skew-Hermitian $T\in\operatorname{GL}_p(E)$ put $B_P=\delta^{-1}\gamma^*T\gamma$, a matrix with components at the places of $S_0$.

\begin{proposition}[Straightening]\label{f1:prop:ex-straight}
Let $\mathcal D$ be an equivariant lift at $w_0$, let $\Psi\in\mathscr S_0$ and $f=\mathcal D(\Psi)$, let $T\in\operatorname{GL}_p(E)$ be skew-Hermitian, and let $P$ be a straight point with factors $t,\gamma$ and $t'=\bar t^{-1}$.
\begin{enumerate}
\item If $f_T(n_-(b)n_+(a)P)\ne0$ for some adelic rows $a,b$, then $B_P\in M_p(\mathcal O_v)$ for every $v\in S_0$, and $\det B_P$ is a unit at almost all $v\in S_0$.
\item Let $a\in\mathbb A_E^{1\times p}$. There are a straight point $P'$ with factors $t'',\gamma'$ and, for each $v\in S_0$, a matrix $\left(\begin{smallmatrix}a_{11}&a_{12}\\a_{21}&a_{22}\end{smallmatrix}\right)\in\operatorname{GL}_{p+1}(\mathcal O_v)$ with
\[
 -a^*t=\gamma'a_{21},\qquad\gamma=\gamma'a_{22},\qquad U_{P'}(0)=U_P(a).
\]
Consequently $B_P=a_{22}^*B_{P'}a_{22}$ and $\gamma^{-1}a^*t=-a_{22}^{-1}a_{21}$.
\item Let $b\in\mathbb A_E^{1\times p}$. There are a straight point $P'$ with factors $t'',\gamma'$ and matrices as in (2) with
\[
 -c_vb^*t'=\gamma'a_{21},\qquad\gamma=\gamma'a_{22},\qquad V_{P'}(0)=V_P(b).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
Let $S\in M_p(E_v)$ be skew-Hermitian with $c_v\gamma^{-1}S(\gamma^*)^{-1}$ integral. By Lemma~\ref{f1:lem:ex-elements}(1),(2) and \eqref{f1:eq:ex-integral}, the element $z(S)$ commutes with $n_-(b)n_+(a)$ and $P^{-1}z(S)P\in K_v$. The right invariance of $f_T$ under $K_v$ gives $\psi_F(\operatorname{tr}(TS))=1$ when $f_T(n_-(b)n_+(a)P)\ne0$. For $S=\gamma c_v^{-1}(M-M^*)\gamma^*$ with $M\in M_p(\mathcal O_v)$ this reads $\psi_E(c_v^{-1}\operatorname{tr}(\gamma^*T\gamma M))=1$, so $c_v^{-1}\gamma^*T\gamma\in d_vM_p(\mathcal O_v)$. This is the integrality in (1). At almost all $v$ the point $P_v$ lies in $K_v$, so $\gamma_v\in\operatorname{GL}_p(\mathcal O_v)$, and $\delta_v^{-1}T$ is a unit matrix.

For (2), let $v\in S_0$. By Lemma~\ref{f1:lem:ex-elements}(5) the component at $v$ of $n_+(a)P$ is the product of $g_{0,v}$ and the element of $\operatorname{GL}(Y_v)$ with the matrix $G_Y=\left(\begin{smallmatrix}t&0\\-a^*t&\gamma\end{smallmatrix}\right)$, acting on $Y_v^\vee$ by the dual matrix. The Iwasawa decomposition of $\operatorname{GL}_{p+1}(E_v)$ for the block upper triangular subgroup gives
\[
 G_Y=\begin{pmatrix}1&\beta\\0&1\end{pmatrix}\begin{pmatrix}t''&0\\0&\gamma'\end{pmatrix}\begin{pmatrix}a_{11}&a_{12}\\a_{21}&a_{22}\end{pmatrix},
\]
with the last factor in $\operatorname{GL}_{p+1}(\mathcal O_v)$. At almost all $v$ the matrix $G_Y$ lies in $\operatorname{GL}_{p+1}(\mathcal O_v)$, and we take $\beta=0$, $t''=1$, $\gamma'=1$. The three factors are the components at $v$ of $r(\beta)$, of $m(t'',\gamma')$ and of an element $\kappa_v\in K_v$. Let $P'$ have the components $m(t''_v,\gamma'_v)g_{0,v}$ at $v\in S_0$ and the components of $n_+(a)P$ at the other places. Then $n_+(a)P=r(\beta)P'\kappa$ with $\beta$ supported on $S_0$ and $\kappa\in\prod_{v\in S_0}K_v$, and $P'$ is admissible. The bottom rows of the matrix identity are the first two relations. Lemma~\ref{lem:ex-opposite}, the right invariance under $\kappa$ and Proposition~\ref{f1:prop:ex-radical} give $U_P(a)=U_{n_+(a)P}(0)=U_{r(\beta)P'}(0)=U_{P'}(0)$. The formulas for $B_P$ and $\gamma^{-1}a^*t$ follow from the two relations. The proof of (3) is the same for the frame $(c_vu',k)$, in which $n_-(b)P$ has the matrix $\left(\begin{smallmatrix}t'&0\\-c_vb^*t'&\gamma\end{smallmatrix}\right)$, with $r'$ in place of $r$.
\end{proof}

\begin{corollary}[Minimal index]\label{f1:cor:ex-minimal}
Let $\mathcal D$ be an equivariant lift at $w_0$, let $\Psi\in\mathscr S_0$ and $f=\mathcal D(\Psi)$, and let $T\in\operatorname{GL}_p(E)$ be skew-Hermitian. Suppose that $f_T(n_-(b)n_+(a)P)\ne0$ for some straight point $P$ and some adelic rows $a,b$. Then there is a straight point $P_*$ with $U_{P_*}\ne0$ for which $B_{P_*}\in\operatorname{GL}_p(\mathcal O_v)$ at every $v\in S_0$.
\end{corollary}
\begin{proof}
The numbers $U_P(a_0+a)$, for rational rows $a_0$, are the Fourier coefficients of the continuous function $b\mapsto f_T(n_-(b)n_+(a)P)$ on $[b]$, by the proof of Lemma~\ref{lem:ex-opposite}, so $U_P\ne0$. For a straight point $Q$ with $U_Q\ne0$, Proposition~\ref{f1:prop:ex-straight}(1) makes $I(Q)=\prod_{w}q_w^{v_w(\det B_Q)}$, with the product over the places $w$ of $E$ above $S_0$, a positive integer. Choose $P_*$ with $U_{P_*}\ne0$ and $I(P_*)$ minimal, with factors $t,\gamma$. Let $U_{P_*}(a)\ne0$ and let $P'$ be the point of Proposition~\ref{f1:prop:ex-straight}(2). Then $U_{P'}(0)\ne0$ and $I(P_*)=I(P')\prod_wq_w^{2v_w(\det a_{22})}$, because $v_w(\det a_{22}^*)=v_{\bar w}(\det a_{22})$ and the places above $S_0$ are stable under conjugation. Minimality gives $a_{22}\in\operatorname{GL}_p(\mathcal O_v)$, hence $\gamma^{-1}a^*t\in\mathcal O_v^p$ at every $v\in S_0$. The same argument with Proposition~\ref{f1:prop:ex-straight}(3) and $V_{P'}(0)\ne0$, which implies $U_{P'}\ne0$, gives $c_v\gamma^{-1}b^*t'\in\mathcal O_v^p$ when $V_{P_*}(b)\ne0$.

Let $v\in S_0$ and let $x\in E_v^p$ be a column with $B_{P_*}x$ integral. Let $a$ be the row supported at $v$ with $a^*=\gamma x(t')^*$. Then $\gamma^{-1}a^*t=x$. For $b$ with $V_{P_*}(b)\ne0$ put $y=c_v\gamma^{-1}b^*t'$, an integral column. Then $b=c_v^{-1}(t')^{-*}y^*\gamma^*$ and
\[
 \operatorname{tr}(Ta^*b)=c_v^{-1}\,y^*\gamma^*T\gamma x=d_v\,y^*B_{P_*}x\in d_v\mathcal O_v,
\]
so $\psi(\operatorname{Tr}(-Ta^*b))=1$. Lemma~\ref{lem:ex-opposite} gives $V_{n_+(a)P_*}=V_{P_*}$, hence $U_{n_+(a)P_*}=U_{P_*}$, which is $U_{P_*}(a'+a)=U_{P_*}(a')$ for all $a'$. Take $a'$ with $U_{P_*}(a')\ne0$. Both $\gamma^{-1}a'^*t$ and $\gamma^{-1}(a'+a)^*t$ are integral at $v$, so $x$ is integral. Applied to the columns of $B_{P_*}^{-1}$ this shows that $B_{P_*}^{-1}$ is integral at $v$.
\end{proof}

\begin{lemma}[Central shear and Gauss projection]\label{f1:lem:ex-gauss}
Let $\mathcal D$ be an equivariant lift at $w_0$, let $T\in M_p(E)$ be skew-Hermitian, and let $g\in G(\mathbb A_F)$ be a point whose component at $v_0$ commutes with $z(S)$ for every skew-Hermitian $S\in M_p(E_{v_0})$. This holds if $g_{v_0}=1$ and if $g_{v_0}$ is a product of elements $n_\pm$, $z_A$ and $z$. Let $L\in M_{m,p}(\mathcal O)$ be the matrix of the columns $k_1,\ldots,k_p$, let $d'$ generate the module of all $x\in F_{v_0}$ with $\psi_F(x\mathcal O_{F_{v_0}})=1$, and put $\tau=(c_{v_0}d')^{-1}T\in M_p(E_{w_0})$.
\begin{enumerate}
\item For $r\in M_p(E_{w_0})$ and $\Psi\in\mathscr S_0$,
\[
 \mathcal D\bigl(\Psi\circ(1+Lrl_0)\bigr)_T(g)=\psi_F\bigl(d'\operatorname{tr}(\tau r)\bigr)\,\mathcal D(\Psi)_T(g).
\]
\item If $\mathcal D(\Psi_0)_T(g)\ne0$, then $\tau\in M_p(\mathcal O)$.
\item Suppose that $\eta$ is trivial on $1+\varpi\mathcal O$ and nontrivial, and let $p_0=\sum_r\eta(\det r)\,\Psi_0\circ(1+L\varpi^{-1}\tilde rl_0)$, where $r$ runs over $M_p(\mathcal O/\varpi)$ with lifts $\tilde r$. Then $\mathcal D(p_0)_T(g)=0$ unless $\tau\in\operatorname{GL}_p(\mathcal O)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $S$ be the skew-Hermitian matrix over $E_{v_0}$ with component $c_{v_0}^{-1}r$ at $w_0$. The component at $w_0$ of $z(S)$ is $1+Lrl_0$, so $\Psi\circ(1+Lrl_0)=z(S)^{-1}\cdot\Psi$, and the equivariance with $\mu=1$ gives $\mathcal D(\Psi\circ(1+Lrl_0))(g')=\mathcal D(\Psi)(g'z(-S))$. The element $z(-S)$ commutes with $g$ and with the elements $z(S')$, and $\mathcal D(\Psi)_T(z(-S)g)=\psi_F(\operatorname{tr}(TS))\mathcal D(\Psi)_T(g)$. The component of $\operatorname{tr}(TS)$ in $F_{v_0}=E_{w_0}$ is $c_{v_0}^{-1}\operatorname{tr}(Tr)$. This is (1). For integral $r$ the matrix $1+Lrl_0$ lies in $\operatorname{GL}_m(\mathcal O)$ and $l_0(1+Lrl_0)=l_0$, so $\Psi_0\circ(1+Lrl_0)=\Psi_0$. With (1) this gives $\psi_F(d'\operatorname{tr}(\tau r))=1$ for all integral $r$ when $\mathcal D(\Psi_0)_T(g)\ne0$, which is (2). In (3) the sum does not depend on the lifts, and we may assume that $\tau$ is integral by (2). Then (1) gives $\mathcal D(p_0)_T(g)=G(\bar\tau)\mathcal D(\Psi_0)_T(g)$, where $G(\bar\tau)=\sum_r\eta(\det r)\psi_0(\operatorname{tr}(\bar\tau r))$ for the nontrivial character $\psi_0(x)=\psi_F(d'\varpi^{-1}x)$ of the residue field. The sum $G(\bar\tau)$ vanishes when $\bar\tau$ is singular, by the computation that follows Lemma~\ref{lem:ex-cyclic}.
\end{proof}

\begin{proposition}[Theta integrals as equivariant lifts]\label{f1:prop:ex-lifts}
Let $\mathscr X$, $S_0$ and $v_0$ be as above, with a frame of $\mathscr X$ whose lattice at each $v\in S_0$ is $L_v$, and let $\mathscr V'$ be a framed Hermitian space of rank $p$. Let $W'=\operatorname{Hom}_E(\mathscr X,\mathscr V')$ with the pair operator $\omega=\omega_{\mathscr X,\mathscr V'}$, and realize the Heisenberg representation of $W'_{v_0}$ on functions on $\mathsf C=\operatorname{Hom}(\mathscr V'_{w_0},\mathscr X_{w_0})$, the adjoints of the elements of $W'_{\bar w_0}$. Let $\phi^{v_0}$ be a Schwartz--Bruhat vector away from $v_0$ whose components at the places of $S_0$ are the vectors $V_{0,v}$, and let $\xi$ be a continuous character of $U(\mathscr V')(F)\backslash U(\mathscr V')(\mathbb A_F)$. Suppose that
\[
 \mathcal D(\Psi)(g)=\int_{[U(\mathscr V')]}\mathcal T\bigl(\omega(g,h)(\Psi\otimes\phi^{v_0})\bigr)\xi(h)\,dh
\]
converges absolutely and locally uniformly in $g$ for every $\Psi$ in a $\operatorname{GL}_m(E_{w_0})$-stable space $\mathscr S_0\ni\Psi_0$ on which the specified tests are defined. Then $\mathcal D$ is an equivariant lift at $w_0$ with
\[
 \mu(x)=\upsilon_{w_0}(\det x)^{-p}\,|\det x|_{w_0}^{p/2}.
\]
Let $\mathscr V$ be a framed Hermitian space of rank $a'$, let $\Phi$ run through functions on $\operatorname{Hom}(\mathscr X_{w_0},\mathscr V_{w_0})$ in the model at $w_0$ of the pair $(\mathscr X,\mathscr V)$, let $\phi_1^{v_0}$ be a Schwartz--Bruhat vector away from $v_0$ for this pair, and let $\xi_V$ and $\gamma_X$ be continuous characters of $U(\mathscr V)(\mathbb A_F)$ and $U(\mathscr X)(\mathbb A_F)$ that are trivial on rational points. Suppose that
\[
 \mathcal L(\Phi)(g)=\gamma_X(g)\int_{[U(\mathscr V)]}\mathcal T\bigl(\omega_{\mathscr X,\mathscr V}(g,h)(\Phi\otimes\phi_1^{v_0})\bigr)\xi_V(h)\,dh
\]
converges in the same sense. Then, for $x\in\operatorname{GL}(\mathscr X_{w_0})$ and $h_0\in\operatorname{GL}(\mathscr V_{w_0})$, with $d=\det x$,
\begin{align*}
 \mathcal L(\Phi(\cdot\,x))(g)&=\frac{\upsilon_{w_0}(d)^{-a'}|d|_{w_0}^{-a'/2}}{\gamma_X(x)}\,\mathcal L(\Phi)(gx),\\
 \mathcal L(\Phi(h_0^{-1}\cdot))&=\frac{\upsilon_{w_0}(\det h_0)^{m}|\det h_0|_{w_0}^{m/2}}{\xi_V(h_0)}\,\mathcal L(\Phi).
\end{align*}
In particular \eqref{eq:ex-target-covariance} holds for the character $\chi_0=\widetilde\nu|\cdot|^{m/2}$ when $\xi_V(h_0)=\upsilon_{w_0}(\det h_0)^m\widetilde\nu(\det h_0)^{-1}$ on $\operatorname{GL}(\mathscr V_{w_0})$, and for $a'+p=m$ the map $\Phi\mapsto\chi_0(d)\Phi(\cdot\,x)$ has the multiplier $\mu(x)$ of the first lift when $\gamma_X(x)=\widetilde\nu(d)\upsilon_{w_0}(d)^{-(a'-p)}$.
\end{proposition}
\begin{proof}
Theorem~\ref{f1:thm:pair-model}(1) gives $\mathcal T\circ\omega(\gamma,\delta)=\mathcal T$ at rational points, so $\mathcal D(\Psi)$ is invariant on the left under $G(F)$, and it is continuous by the uniform convergence. For $v\in S_0$ and $\kappa\in K_v$ the element $\iota(\kappa,1)$ preserves the lattice of $W'_v$, and Theorem~\ref{hyp:cm-model}(i) gives $\omega(\kappa,1)V_{0,v}=V_{0,v}$. Hence $\mathcal D(\Psi)$ is invariant on the right under $K_v$. In the model on $\mathsf C$ the element $\iota(x,1)$ acts by $y\mapsto xy$, with determinant $(\det x)^p$ on $W'_{\bar w_0}$. Theorem~\ref{hyp:cm-model}(iii), applied with $\bar w_0$ in the role of $w$, and $\upsilon_{\bar w_0}=\upsilon_{w_0}^{-1}$ on $F_{v_0}^\times$ give $\omega(x,1)\Psi=\upsilon_{w_0}(\det x)^p|\det x|_{w_0}^{-p/2}\,x\cdot\Psi$. Since $\omega(g,h)\omega(x,1)=\omega(gx,h)$, this is the equivariance with the stated $\mu$, and $\mu=1$ on unipotent elements. In the model at $w_0$ of the pair $(\mathscr X,\mathscr V)$ the element $\iota(x,h_0)$ acts on $\operatorname{Hom}(\mathscr X_{w_0},\mathscr V_{w_0})$ by $Z\mapsto h_0Zx^{-1}$ with determinant $(\det h_0)^m(\det x)^{-a'}$, and Theorem~\ref{hyp:cm-model}(iii) gives
\[
 \omega(x,h_0)\Phi(Z)=\upsilon_{w_0}(\det h_0)^{-m}\upsilon_{w_0}(d)^{a'}|\det h_0|_{w_0}^{-m/2}|d|_{w_0}^{a'/2}\,\Phi(h_0^{-1}Zx).
\]
The first formula for $\mathcal L$ follows from $\omega(g,h)\omega(x,1)=\omega(gx,h)$ and $\gamma_X(g)=\gamma_X(gx)\gamma_X(x)^{-1}$. The second follows from the substitution $h\mapsto hh_0^{-1}$ in the integral over $[U(\mathscr V)]$. The last two assertions compare these factors with $\chi_0$ and $\mu$.
\end{proof}

\begin{proposition}[Twists of the two integrals]\label{f1:prop:ex-twists}
In the setting of Proposition~\ref{f1:prop:ex-lifts} let $\gamma'_X$ be a continuous character of $U(\mathscr X)(\mathbb A_F)$, trivial on rational points, and let $\mathcal D'=\gamma'_X\cdot\mathcal D$ be the small integral with this source twist. Write $d=\det G$ for $G\in\operatorname{GL}_m(E_{w_0})$.
\begin{enumerate}
\item $\mathcal D'$ is an equivariant lift at $w_0$ with $\mu'(x)=\upsilon_{w_0}(\det x)^{-p}|\det x|_{w_0}^{p/2}\gamma'_X(x)^{-1}$, so that
\[
 \mathcal D'\bigl(\Psi(G\,\cdot)\bigr)(g)=\upsilon_{w_0}(d)^{p}\,|d|_{w_0}^{-p/2}\,\gamma'_X(G)\,\mathcal D'(\Psi)(gG^{-1}).
\]
\item For $a'+p=m$ and $\xi_V=(\nu^{-1}\tilde\lambda^{-m/2})\circ\det$ the large integral satisfies \eqref{eq:ex-target-covariance}, and it has the multiplier $\mu'$ on matched data when $\gamma_X(x)=\gamma'_X(x)\,\widetilde\nu(\det x)\,\upsilon_{w_0}(\det x)^{-(a'-p)}$ on $\operatorname{GL}(\mathscr X_{w_0})$.
\item The twists $\gamma'_X=\tilde\lambda^{p}\circ\det$ and $\gamma_X=(\nu\tilde\lambda^{m/2})\circ\det$ satisfy the condition in (2). For them the multiplier of $\Psi\mapsto\Psi(G\,\cdot)$ is $\upsilon_{w_0}(d)^{-p}|d|_{w_0}^{-p/2}$ for both integrals, and
\[
 \mathcal L\bigl(\Phi(\cdot\,G^{-1})\bigr)(g)=(\widetilde\nu^{-1}\upsilon_{w_0}^{p})(d)^{-1}\,|d|_{w_0}^{a'/2}\,\mathcal L(\Phi)(gG^{-1}).
\]
These are the expressions that follow \eqref{eq:ex-target-covariance}, with $a=a'$ and $b=p$.
\item The twists $\gamma'_X=1$ and $\gamma_X=(\nu\tilde\lambda^{(a'-p)/2})\circ\det$ also satisfy the condition in (2). The integrals of (3) are those of (4) multiplied by the character $\tilde\lambda^{p}\circ\det$ of $U(\mathscr X)(\mathbb A_F)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Part (1) follows by multiplying the transformation formula of Proposition~\ref{f1:prop:ex-lifts} by $\gamma'_X(gx)=\gamma'_X(g)\gamma'_X(x)$. If $(\Phi,\Psi)$ is matched, so is $(\chi_0(\det x)\Phi(\cdot\,x),x\cdot\Psi)$. Writing $d=\det x$, the factor for the large integral is
\begin{align*}
 \chi_0(d)\upsilon_{w_0}(d)^{-a'}|d|_{w_0}^{-a'/2}\gamma_X(x)^{-1}
 &=\widetilde\nu(d)\upsilon_{w_0}(d)^{-a'}
     |d|_{w_0}^{p/2}\gamma_X(x)^{-1},
\end{align*}
since $m-a'=p$. Condition (2) identifies this with $\mu'(x)$.

At the split place identify $d$ with the norm-one element $(d,d^{-1})$. From the defining characters,
\[
 (\tilde\lambda\circ\det)(x)=\upsilon_{w_0}(d)^{-2},\qquad
 (\nu\circ\det)(x)=\widetilde\nu(d).
\]
Substitution gives both choices of twist in (3) and (4), whose common multiplier is $\tilde\lambda^p\circ\det$.
\end{proof}
The twists of Proposition~\ref{f1:prop:ex-twists}(3) give the transformation formulas following \eqref{eq:ex-target-covariance}. For the actual difference $\mathcal D_C$ we require these characters to agree with those of Sections~\ref{sec:local-galois} and \ref{sec:seesaw}. The two choices in parts (3) and (4) differ by a nonvanishing character; Theorem~\ref{rsix:thm:equivariant-comparisons} and Corollary~\ref{f1:cor:ex-minimal} consequently apply to either choice. As $\det z(S)=1$, the same character multiplies each central coefficient:
\[
 \mathcal D_C^{(3)}(\Psi)_T(g)=\tilde\lambda(\det g)^p
                          \mathcal D_C^{(4)}(\Psi)_T(g).
\]
At $\tau\in\Phi$ we have $\tilde\lambda_\tau(t)=t^{-1}$ for $|t|=1$. Thus the compact action in (3) is the action in (4) multiplied by $(\det\kappa)^{-p}$, for $\kappa\in K_{\mathscr X,\tau}$. In the notation of Corollary~\ref{f1:cor:stage-weights}, if the weight in (4) is $(\lambda_i)_i$, the weight in (3) is $(\lambda_i-p)_i$. At the finite places of $S_0$ the character is unramified, so the $K_v$-invariance is unchanged. For $p=0$ the two choices coincide.

Corollary~\ref{f1:cor:sl-integrals}(2), applied at $\bar w_0$ and $w_0$, proves convergence for locally constant compactly supported $\Psi$ on the injective maps and $\Phi$ on the surjective maps, respectively. These spaces are stable under $\operatorname{GL}_m(E_{w_0})$ and multiplication by indicators of compact open sets.

\begin{proposition}[Right invariance at equal rank]\label{f1:prop:ex-equal-rank}
In the setting of Proposition~\ref{f1:prop:ex-lifts} let $\mathscr V$ have rank $m$, identify $\operatorname{Hom}(\mathscr X_{w_0},\mathscr V_{w_0})$ with $M_m(E_{w_0})$, and let $\Phi$ be a locally constant function with compact support contained in $\operatorname{GL}_m(E_{w_0})$. Let $\gamma_X=\gamma\circ\det$ and $\xi_V=\xi\circ\det$ for continuous characters $\gamma,\xi$ of the group of ideles of $E$ of norm one. Then
\[
 \mathcal L(\Phi)(gx)=(\gamma\xi)_{v_0}(\det x)\,\mathcal L(\Phi)(g)\qquad(x\in\operatorname{GL}_m(E_{w_0}),\ g\in U(\mathscr X)(\mathbb A_F)),
\]
where $\det x\in E_{w_0}^\times$ is identified with the element $(\det x,(\det x)^{-1})$ of norm one in $E_{v_0}^\times$. In particular $\mathcal L(\Phi)$ is invariant on the right under $\operatorname{SL}_m(E_{w_0})$. If the components of $\phi_1^{v_0}$ at the places of $S_0$ are the vectors $V_{0,v}$ and $\gamma$ is unramified there, then $\mathcal L(\Phi)$ is invariant on the right under $K_v$ for $v\in S_0$.
\end{proposition}
\begin{proof}
Put $t(h_0)=\upsilon_{w_0}(\det h_0)^m|\det h_0|_{w_0}^{m/2}\xi_V(h_0)^{-1}$, a continuous character of $\operatorname{GL}_m(E_{w_0})$, so that $\mathcal L(\Phi(h_0^{-1}\cdot))=t(h_0)\mathcal L(\Phi)$ by Proposition~\ref{f1:prop:ex-lifts}.

Choose an open subgroup $K'$ of $\operatorname{GL}_m(\mathcal O)$ on which $t$ is trivial and such that $\Phi$ is a finite sum of multiples of the indicator functions $\one_{zK'}$. Since $\one_{zK'}=\one_{K'}(z^{-1}\cdot)$, we get $\mathcal L(\one_{zK'})=t(z)\mathcal L(\one_{K'})$.

Let $x\in\operatorname{GL}_m(E_{w_0})$ and $K''=K'\cap xK'x^{-1}$. The decompositions of $K'$ and of $xK'x^{-1}$ into cosets $\kappa K''$ give
\[
 \mathcal L(\one_{K'})=[K':K'']\,\mathcal L(\one_{K''}),\qquad\mathcal L(\one_{xK'x^{-1}})=[xK'x^{-1}:K'']\,\mathcal L(\one_{K''}),
\]
because $t$ is trivial on both groups. The two indices are equal, because $K'$ and $xK'x^{-1}$ have the same Haar measure in the unimodular group $\operatorname{GL}_m(E_{w_0})$. Now $\one_{zK'}(Zx)=\one_{xK'x^{-1}}\bigl((zx^{-1})^{-1}Z\bigr)$, hence
\[
 \mathcal L\bigl(\one_{zK'}(\cdot\,x)\bigr)=t(z)t(x)^{-1}\mathcal L(\one_{xK'x^{-1}})=t(x)^{-1}\mathcal L(\one_{zK'}),
\]
and $\mathcal L(\Phi(\cdot\,x))=t(x)^{-1}\mathcal L(\Phi)$ by linearity.

The first formula of Proposition~\ref{f1:prop:ex-lifts}, with $a'=m$ and $d=\det x$, now gives
\[
 \mathcal L(\Phi)(gx)=\upsilon_{w_0}(d)^m|d|_{w_0}^{m/2}
             \gamma_X(x)t(x)^{-1}\mathcal L(\Phi)(g).
\]
Substitution of $t(x)$ yields the asserted character.

For $v\in S_0$ and $\kappa\in K_v$, Theorem~\ref{hyp:cm-model}(i) gives $\omega_{\mathscr X,\mathscr V}(\kappa,1)V_{0,v}=V_{0,v}$, and $\gamma_X(\kappa)=1$.
\end{proof}
For the square determinant datum, Proposition~\ref{f1:prop:ex-equal-rank}
provides the selected-place right invariance used in
Theorem~\ref{f1:thm:tl-constant}. Constancy also uses the isotropic
source and the trivial product of source and target characters,
verified for the exchange tower in
Lemma~\ref{lem:ex-actual-constant}. The selected-place invariance
alone does not imply independence of the line Levi parameter.

\begin{theorem}[Adapted coefficient comparisons]\label{rsix:thm:equivariant-comparisons}
Let $\mathscr X$, $S_0$, $v_0$, $w_0$ and $\Psi_0$ be as in Section~\ref{f1:sec:ex-adapted}, let $\mathcal D$ be an equivariant lift at $w_0$ in the sense of Definition~\ref{f1:def:ex-lift}, let $\Psi\in\mathscr S_0$ and $f=\mathcal D(\Psi)$, and let $T\in\operatorname{GL}_p(E)$ be skew-Hermitian. Admissible and straight points are those defined for $\Psi$ in Section~\ref{f1:sec:ex-adapted}.
\begin{enumerate}
\item The commutation law \eqref{eq:ex-commutator} holds. For every admissible $g$ and every $u$-shear $e$ at $w_0$ the mean satisfies $U_{eg}(0)=U_g(0)$, and the corresponding statement holds for $V$ and the shears $1+u'c''$. If the component of $g$ at $v_0$ commutes with the elements $z(S)$ and $r\in M_p(E_{w_0})$, then
\[
 \mathcal D\bigl(\Psi\circ(1+Lrl_0)\bigr)_T(g)=\psi_F\bigl(d'\operatorname{tr}(\tau r)\bigr)\mathcal D(\Psi)_T(g),\qquad\tau=(c_{v_0}d')^{-1}T .
\]
\item For every admissible $g$, every adelic skew scalar $\sigma$ and every adelic row $\beta$ with vanishing components above $v_0$,
\[
 U_{z_A(\sigma)g}(0)=U_{r(\beta)g}(0)=U_g(0)=f_{0\oplus T}(g).
\]
For a straight point $P$ with factors $t,\gamma$ on $(u,k)$ and $t'=\bar t^{-1},\gamma$ on $(u',k)$ and for adelic rows $a,b$ there are straight points $P',P''$ with second factors $\gamma',\gamma''$ and, at each $v\in S_0$, integral matrices $a_{21},a_{22}$ and $b_{21},b_{22}$ with
\begin{align*}
 -a^*t&=\gamma'a_{21}, & \gamma&=\gamma'a_{22}, & U_{P'}(0)&=U_P(a),\\
 -c_vb^*t'&=\gamma''b_{21}, & \gamma&=\gamma''b_{22}, & V_{P''}(0)&=V_P(b).
\end{align*}
\item If $f_T(n_-(b)n_+(a)P)\ne0$ at a straight point $P$, then $\delta^{-1}\gamma^*T\gamma$ is integral at every $v\in S_0$. If $\eta$ is a nontrivial character of $\mathcal O^\times$ trivial on $1+\varpi\mathcal O$, if the component of $g$ at $v_0$ commutes with the elements $z(S)$ and $\mathcal D(p_0)_T(g)\ne0$ for the primitive projection $p_0$ of Lemma~\ref{f1:lem:ex-gauss}, then $\tau\in\operatorname{GL}_p(\mathcal O)$. If $v$ is a finite place of $F$ and $B\in\operatorname{GL}_p(\mathcal O_v)$ is Hermitian, there is $\kappa\in\operatorname{GL}_p(\mathcal O_v)$ with $\kappa^*B\kappa=1$.
\end{enumerate}
\end{theorem}
\begin{proof}
Part (1) is Lemma~\ref{f1:lem:ex-elements}(1), Lemma~\ref{f1:lem:ex-shear} and Lemma~\ref{f1:lem:ex-gauss}(1). Part (2) is Proposition~\ref{f1:prop:ex-radical} and Proposition~\ref{f1:prop:ex-straight}(2),(3). The first two assertions of (3) are Proposition~\ref{f1:prop:ex-straight}(1) and Lemma~\ref{f1:lem:ex-gauss}(3). For the last assertion, at a place $v$ that splits into $w,\bar w$ write $B=(B_w,B_{\bar w})$ and take $\kappa=(1,(B_w^{\mathsf T})^{-1})$, for which the component of $\kappa^*B\kappa$ at $w$ is $\kappa_{\bar w}^{\mathsf T}B_w\kappa_w=1$. At a nonsplit place the extension $E_v/F_v$ is unramified, and the induction in the proof of Lemma~\ref{lem:finite-frames} gives an orthonormal basis of the unimodular lattice with Gram matrix $B$.
\end{proof}
Propositions~\ref{f1:prop:ex-lifts} and \ref{f1:prop:ex-twists}
construct the two integrals with the stated determinant characters.
For the matched difference, Proposition~\ref{f1:prop:mx-domain}
supplies a common equivariant domain for compactly supported
full-rank data. Each particular projected test must belong to this
domain. Corollary~\ref{f1:cor:ex-minimal} was proved directly from
the opposite means and the adapted-element calculations, with an
arbitrary scale $c_v$; Theorem~\ref{thm:ex-minimum} applies that
corollary to the actual normalized data.

\endgroup
\endgroup

\begingroup
\begingroup
\subsection{Partner transport and the prescribed lower vector}\label{sec:ex-partner-transport}

We give the finite and character reductions for the actual complementary
theta integrals. These reductions use the full pair action. In particular,
the modulus in a nonintegral split change of variables must be retained
even though it is invisible on residue matrices.

Let $W,V,U$ have ranks $n,a,b$, with $n=a+b$ even. Put
$\gamma=\nu^{-1}\upsilon_1^{n/2}$ and, for a character $\beta$ of the
norm-one idele class group, write
\[
 \beta[r](z)=\beta(z/\bar z)\upsilon(z)^{-r}.
\]
Thus $\gamma[n]=\widetilde\nu^{-1}$. Choose characters $\alpha,\alpha'$
such that
\begin{equation}\label{eq:ex-full-character-condition}
 \alpha[a]\alpha'[b]=\widetilde\nu^{-1}.
\end{equation}
For fixed real Schwartz vectors $x,y$, define the row and column integrals
\begin{align*}
 \mathcal I_X(\Phi)(g)
 &=\int_{[U(V)]}\Theta^{W,V}_{\gamma,\alpha}
                 (x\otimes\Phi)(g,h)\,dh,\\
 \mathcal I_Y(\Psi)(g)
 &=\int_{[U(U)]}\Theta^{U,W}_{\alpha',\gamma}
                 (y\otimes\Psi)(h,g)\,dh.
\end{align*}
Here the finite functions are read at $R$, with the vacuum elsewhere.
We use the notation $E_R,O_R,X(k),Y(k)$ of the matched-data subsection,
and set
\[
 \chi(z)=\widetilde\nu(z),\qquad
 \eta(z)=\chi(z)|z|_R^{n/2}\quad(z\in E_R^\times).
\]
The character $\eta$ is $\chi_0$ in that subsection. All the integrals
below are on compactly supported full-rank finite data; their convergence
and continuity follow from Corollary~\ref{f1:cor:sl-integrals}(2).

\begin{proposition}[The full pair covariance]\label{prop:ex-full-pair-covariance}
For $h\in\operatorname{GL}_a(E_R)$ and
$l\in\operatorname{GL}_b(E_R)$,
\begin{equation}\label{eq:ex-integrated-covariances}
 \eta(\det h)\mathcal I_X(\Phi(h\,\cdot))=\mathcal I_X(\Phi),
 \qquad
 \eta(\det l)\mathcal I_Y(\Psi(\cdot\,l))=\mathcal I_Y(\Psi).
\end{equation}
For $s\in\operatorname{GL}_n(E_R)$, viewed as a finite unitary point
supported on $R\cup\bar R$, put
\[
 m_X(s)=\alpha[a](\det s)^{-1}|\det s|_R^{a/2},\qquad
 m_Y(s)=\alpha'[b](\det s)|\det s|_R^{-b/2}.
\]
Then
\begin{align}
 \mathcal I_X(\Phi)(gs)
   &=m_X(s)\mathcal I_X(\Phi(\cdot\,s))(g),\notag\\
 \mathcal I_Y(\Psi)(gs)
   &=m_Y(s)\mathcal I_Y(\Psi(s^{-1}\,\cdot))(g),\label{eq:ex-exterior-covariances}\\
 m_X(s)/m_Y(s)&=\eta(\det s).\notag
\end{align}
Consequently, on the column projection $M$ of the same-section pairs
\eqref{eq:ex-matched}, the expression
\[
 \mathcal D_c(\Psi)=\mathcal I_X(\Phi)-c\mathcal I_Y(\Psi)
\]
is independent of the row partner $\Phi$, is linear, and satisfies
\begin{equation}\label{eq:ex-actual-difference-covariance}
 \mathcal D_c(\Psi(s^{-1}\,\cdot))(g)
     =m_Y(s)^{-1}\mathcal D_c(\Psi)(gs).
\end{equation}
In particular its kernel is stable under the full semilocal linear group.
For the canonical characters $(\alpha,\alpha')=(1,\gamma)$,
$\mathcal D_c(\Psi)$ has the standard integral right level away from
$R\cup\bar R$, so it is an equivariant lift of
Definition~\ref{f1:def:ex-lift} at each chosen split place.
\end{proposition}
\begin{proof}
For a pair of ranks $r,s$, a split finite point $(g,h)$ acts on the
matrix space by $Z\mapsto hZg^{-1}$. Its determinant is
$(\det h)^r(\det g)^{-s}$. Apply
\eqref{eq:cm-split-action} and multiply by the pair character
$A(\det h)B(\det g)^{-1}$. In the chosen split coordinates this gives
\begin{equation}\label{eq:ex-split-pair-action}
 \omega^{r,s}_{A,B}(g,h)f(Z)
  =\frac{A[r](\det h)}{B[s](\det g)}
       \frac{|\det g|_R^{s/2}}{|\det h|_R^{r/2}}
       f(h^{-1}Zg).
\end{equation}
The characters in this formula include their unramified values on
uniformizers. Thus it holds for nonintegral $g,h$ as well as for units.

Apply \eqref{eq:ex-split-pair-action} to the integrated factor of the
first pair, using $\gamma[n]=\chi^{-1}$. It gives
\[
 \omega^{W,V}_{\gamma,\alpha}(1,h^{-1})\Phi
       =\eta(\det h)\Phi(h\,\cdot).
\]
Right invariance of the measure on $[U(V)]$ proves the first formula in
\eqref{eq:ex-integrated-covariances}. On the integrated factor of the
second pair the formula is
\[
 \omega^{U,W}_{\alpha',\gamma}(l,1)\Psi
       =\eta(\det l)\Psi(\cdot\,l),
\]
which proves the second. The two exterior formulas follow by applying
\eqref{eq:ex-split-pair-action} to $(s,1)$ and $(1,s)$ respectively.
Since $a+b=n$, condition~\eqref{eq:ex-full-character-condition} gives
\[
 \frac{m_X(s)}{m_Y(s)}
 =\bigl(\alpha[a]\alpha'[b]\bigr)(\det s)^{-1}
                       |\det s|_R^{(a+b)/2}
 =\chi(\det s)|\det s|_R^{n/2}.
\]

The finite-coset decomposition following
\eqref{eq:ex-target-covariance}, now with its covariance proved by
\eqref{eq:ex-integrated-covariances}, gives
$\mathcal I_X(\Phi)=\mathcal I_X(P\Phi)$. For every primitive row
$X=X(k_X)$ the value of $P\Phi$ is
$\eta(\det k_X)\mathcal S\Psi(Y(k_X))$; hence it depends on $\Psi$
alone. This proves the asserted factorization and linearity. A
same-section pair is carried to the same-section pair
\[
 \bigl(\eta(\det s)\Phi(\cdot\,s),\,
                  \Psi(s^{-1}\,\cdot)\bigr),
\]
as one sees by evaluating \eqref{eq:ex-matched} at $s^{-1}k$.
Thus $M$ is stable. Apply \eqref{eq:ex-exterior-covariances} to this
pair and use $\eta(\det s)/m_X(s)=1/m_Y(s)$ to obtain
\eqref{eq:ex-actual-difference-covariance}. For a determinant-one
unipotent $s$ its multiplier is one.

At an unchosen finite place the datum is the vacuum. An integral
unitary element fixes this vacuum, and both $\nu$ and $\upsilon$ are
unramified there. Its determinant therefore has character value one
for the canonical pair characters. This gives the asserted right
level for each integral and hence for their difference. Rational
invariance of theta and the quotient measure give left rational
invariance. The absolute locally uniform bounds already stated give
continuity. These verify all parts of
Definition~\ref{f1:def:ex-lift}.
\end{proof}

\begin{lemma}[Adjoints and the opposite space]\label{lem:ex-adjoint-phase}
Use the common normalization of the theta functional. The constant in
Theorem~\ref{f1:thm:tl-exchange} has absolute value one. Negation of
one space also admits an antiunitary transport with a theta constant
of absolute value one. Consequently, with
$\delta=\nu\upsilon_1^{n/2}$, there is a scalar $d_\nu$ of absolute
value one such that
\begin{equation}\label{eq:ex-adjoint-integral}
 \gamma(\det g)
 \int_{[U(U^-)]}\Theta^{W,U^-}_{\delta,\upsilon_1^b}
       (y^\dagger\otimes\Psi^{\mathsf T})(g,h)\,dh
   =d_\nu\mathcal I_Y(\Psi)(g).
\end{equation}
Here $\mathcal I_Y$ has characters $(\gamma,\gamma)$,
$\Psi^{\mathsf T}$ is read at the conjugate places, and
$y^\dagger$ is a fixed norm-preserving transform of $y$, independent
of $\nu$. The same $d_\nu$ works for all matched partners $\Psi$.
\end{lemma}
\begin{proof}
For a rational symplectic space $\mathscr V$, the normalization in
Section~\ref{sec:coherent-realization} gives
\begin{equation}\label{eq:ex-theta-mean-square}
 \int_{\mathscr V(\mathbb A_F)/\mathscr V(F)}
       |\mathcal T(\rho(v)f)|^2\,dv=\|f\|^2,
\end{equation}
with probability quotient measure. The theta-normalization
calculation in the proof of
Theorem~\ref{astra:c3:global-norm} proves this identity for every
Schwartz--Bruhat vector in a rational polarization. It uses only
additive Fourier orthogonality, self-dual measures and the
mean-square normalization of the unit vacuum, all fixed here.
Unitary model transport gives the displayed formula for $\mathscr V$.

The rational adjoint map induces a measure-preserving bijection of
these additive quotients. Write the assertion of
Theorem~\ref{f1:thm:tl-exchange} as
$\mathcal T'(Jf)=d\overline{\mathcal T(f)}$. Apply it to $\rho(v)f$
and use $J\rho(v)=\rho'(v^\dagger)J$. Integrating absolute squares
and using \eqref{eq:ex-theta-mean-square} gives
\[
 \|Jf\|^2=|d|^2\|f\|^2.
\]
Since $J$ is antiunitary, $|d|=1$. This argument precedes the choice
of pair characters. The identity on the rational Hom space reverses
the symplectic form upon negating one of its forms; it gives an
antiunitary transport in the same way. We specify the composite
adjoint transport, including the finite scale, rather than choose
its two phases separately.

Let $\alpha_f$ be the fixed finite scale in the Weil data, and choose
an integral unit $\varepsilon$ with
$\varepsilon\bar\varepsilon=-1$. Put
\[
 d=(1,\varepsilon\alpha_f/\bar\alpha_f)\in\mathbb A_E^\times.
\]
Give $U^-$ the rational form $-J_U$ and the normalized frame
$x_{U^-}=\bar d\,x_U$. At infinity its sign matrix is the negative
of that for $U$; at finite places the frame is orthonormal since
$d\bar d=-1$. In the global normalized coordinates the adjoint
change is
\[
 Z\longmapsto d\,J_W^{\rm std}Z^*J_U^{\rm std}.
\]
In the self-dual finite coordinates its expression is simply
$Z\mapsto\varepsilon Z^*$: the factors $\alpha_f$ and
$\bar\alpha_f$ cancel in passing from global to self-dual
coordinates. This map preserves the finite vacuum, and its real
part preserves the Gaussian. It induces a linear unitary map $M$
from the model of $(U,W)$ to that of $(W,U^-)$.

The rational lattice is carried to the rational adjoint lattice:
in unnormalized rational coordinates the map is
$Z\mapsto J_U^{-1}Z^*J_W$. Thus the two theta functionals are
proportional, and \eqref{eq:ex-theta-mean-square} shows that the
constant has absolute value one. If another normalized point for
the same opposite rational form is prescribed, write
$x_{U^-}l=\bar d\,x_U$ with a fixed unitary point $l$. Translation
by $l$ identifies the rational quotients and adds only the unit
character value at $\det l$. All these choices precede $\nu$.

We also verify the pair characters. The complementary-minor
identity
$\det G_{--}=\det G\,\overline{\det G_{++}}$ and the unchanged
finite lattice indices give
\[
 \overline{\Delta(G)}=\upsilon_1(\det G)\Delta(G^-).
\]
Transposition and inversion in the adjoint change therefore send
the pair characters $(A,B)$ for $(U,W)$ to
$(B^{-1}\upsilon_1^n,A^{-1}\upsilon_1^b)$ for $(W,U^-)$. For
$(A,B)=(\gamma,\gamma)$ this gives
\[
 M\omega^{U,W}_{\gamma,\gamma}(h,g)
   =\gamma(\det g)
       \omega^{W,U^-}_{\delta,\upsilon_1^b}(g,h)M,
 \qquad \delta=\gamma^{-1}\upsilon_1^n.
\]
Its theta constant has absolute value one and is independent of the
pair characters, apart from the explicitly unitary point factor
when $l$ is used. For every matched column,
\[
 \Psi(\varepsilon Y)=\chi(\varepsilon)^{-b}\Psi(Y).
\]
Indeed this is its right covariance under
$\varepsilon I_b\in\operatorname{GL}_b(O_R)$.
Hence the named transpose datum equals
$\chi(\varepsilon)^b$ times the transported datum. This additional
factor has absolute value one, is independent of the partner, and
is the only character dependence in this finite identification.
Integrate over the common unitary quotient to obtain
\eqref{eq:ex-adjoint-integral}.
\end{proof}

\paragraph{The integral tests in the common domain.}
On $O_R^\times$ the modulus is one, so $\eta=\chi$. For an integral
matrix $P\in M_{b,n}(O_R)$, the two standard data are
\[
 \Phi_P(X)=\one_{M_{a,n}(O_R)}(X)
       \chi^{-1}\!\left(\det\binom{P}{X}\right),\qquad
 \Psi_P(Y)=\one_{M_{n,b}(O_R)}(Y)\chi^{-1}(\det PY),
\]
with the chosen ordering of the rows and with the determinant character
extended by zero on nonunits. The complementary-minor identity
\[
 \det\binom{P}{X(k)}\det k=\det(PY(k))
\]
proves integral matching. Both supports are primitive: the stacked
matrix supplies a right inverse of $X$, and $(PY)^{-1}P$ is an integral
left inverse of $Y$. Lemma~\ref{lem:ex-match} therefore makes them a
same-section pair, so $\Psi_P\in M$.

Every central shear, scalar dilation, and integral translate used in
the primitive projection is a translate by
$\operatorname{GL}_n(E_R)$. Each finite Gauss projection is a finite
linear combination of such translates. The compact averages in
Lemma~\ref{lem:ex-cyclic} are also finite linear combinations, because
the finite datum and its scalar weight are locally constant on a
compact group. They all lie in $M$. Thus their membership follows from
the stable domain just constructed; it does not require that arbitrary
compact-open restrictions of a matched column possess row partners.
When the finite frame, Fourier scale and source domain are those of
Section~\ref{f1:sec:ex-adapted}, the shear, central-multiplier and
straightening assertions of
Theorem~\ref{rsix:thm:equivariant-comparisons} now apply to the actual
matched difference.

\begin{lemma}[The retained-frame rank test]\label{lem:ex-retained-rank}
Let $(K,I,L)$ be an integral invertible frame and let $P$ be its row
block dual to $L$. On the support of $\Phi_P$, the restriction
$X(K\mid I)$ is invertible. On the support of $\Psi_P$, the conjugate
row matrix $Y^*$ has invertible restriction to the retained block
$P^*$, since $Y^*P^*=(PY)^*$. These properties are unchanged by
invertible changes of the retained frames or by the fixed integral
units in the opposite-space identification.
\end{lemma}
\begin{proof}
Multiply the invertible stacked matrix $(P;X)$ by the integral frame
matrix. Its first block row is $(0,0,1)$. Expansion in that block row
shows that $\det X(K\mid I)$ is a unit. For the second assertion
$\det PY$ is a unit by the definition of $\Psi_P$; conjugate transpose
preserves invertibility. Multiplication on either side by an
invertible matrix preserves rank.
\end{proof}
In particular the finite support cancellation required for the top
row and conjugate-column tests is a rank statement about their actual
determinant blocks. For a fixed source point in the frame parabolic,
the retained frame changes by an invertible triangular matrix, so the
same assertion applies to the translated test. The lower row data in
the line calculation have full row rank because their stacked matrix
is invertible. These are the finite support checks for the uses of the
absolute slice bound at these points.

\begin{lemma}[Passage from residue functions]\label{lem:ex-residue-lift}
Let $\mathfrak m$ have nonempty support $R$, with
$R\cap\bar R=\varnothing$, and put $A=\mathcal O_E/\mathfrak m$.
Suppose the residue character $\bar\chi$ pulls back to $\chi$ on
$O_R^\times$. If $\bar\Phi,\bar\Psi$ are matched over $A$, their
pullbacks to integral matrices, extended by zero outside the integral
matrices, are locally constant compactly supported matched functions
over $O_R$. The associated finite theta vectors are exactly the
vectors named by $\bar\Phi,\bar\Psi$ modulo $\mathfrak m$.
\end{lemma}
\begin{proof}
The Chinese remainder map $\pi:O_R\to A$ is surjective and its kernel
lies in the product of the maximal ideals. Every invertible matrix
over $A$ lifts to an invertible matrix over $O_R$: lift its entries,
and observe in each local factor that its determinant has nonzero
residue. Its inverse reduces to the inverse of the given matrix.
If an integral column reduces to a primitive column, it is primitive
over $O_R$. Indeed in each local factor one of its maximal minors is a
unit, so elementary row operations give an integral left inverse and
complete its columns to an integral basis. The row assertion is the
transpose of this argument. Consequently the pulled-back functions
vanish off the requisite primitive loci.

For $k\in\operatorname{GL}_n(O_R)$ the identities
$\pi(X(k))=X(\pi(k))$ and $\pi(Y(k))=Y(\pi(k))$ give
\[
 \Phi(X(k))=\bar\chi(\det\pi(k))\Psi(Y(k))
            =\chi(\det k)\Psi(Y(k)).
\]
The kernels of reduction on the finite matrix spaces are compact open;
the pullbacks are therefore locally constant and compactly supported.
Finally, refining a residue class gives a disjoint sum of its finer
class indicators, each with the same coefficient. Both definitions of
the finite vector apply the same linear Schr\"odinger naming map to
this identical finite function and use the same vacuum away from $R$.
There is no change of Haar measure or averaging factor in this step.
\end{proof}

\begin{lemma}[Hecke values in the descent range]\label{lem:ex-integer-range}
Let the infinite angular weights of $\widetilde\nu$ be
$2\mu_\tau$, with $\mu_\tau\ge k\ge0$ at every infinite place
and at least one $\mu_\tau>0$. Suppose its finite ramification is
exactly $C_R$. The function $L^{C_R}(s,\nu)$ is holomorphic on
$\operatorname{Re}s>-k$ and is nonzero at every integer $j>-k$.
\end{lemma}
\begin{proof}
The removed Euler factors are precisely the ramified factors, which
are one in the primitive finite Hecke function. Tate's continuation
and functional equation apply to this nontrivial unitary character
\cite[\S2.5, Theorem 4.4.1 and \S4.5]{f1:Tate}. In the complex
local integral, the angular factor $(z/|z|)^{2\mu_\tau}$ pairs with
$\bar z^{2\mu_\tau}e^{-2\pi|z|^2}$. Polar coordinates give a
nonzero constant times
$(2\pi)^{-(s+\mu_\tau)}\Gamma(s+\mu_\tau)$.
Consequently the completed function has the form
\[
 \Lambda(s)=A^{s/2}
       \prod_{\tau\in\Phi}\Gamma_{\C}(s+\mu_\tau)
       L^{C_R}(s,\nu),\qquad A>0,
\]
and its functional equation relates it, by a nonzero scalar, to the
completed function of the inverse character at $1-s$. There are no
poles from a trivial character, since the infinite weight is nonzero.
This proves the stated holomorphy.

For an integer $j\ge1$, nonvanishing follows from the Euler product
when $j>1$ and from Lemma~\ref{lem:hecke-one-nonzero} when $j=1$.
If $-k<j\le0$, then $j+\mu_\tau>0$ at every infinite place, so
every gamma factor at $j$ is finite and nonzero. The reflected integer
$1-j$ is at least one, and the same is true of the inverse character
there. The functional equation therefore gives
$L^{C_R}(j,\nu)\ne0$. This argument uses integer values only; it
makes no assertion about zeros at nonintegral points of the critical
strip.
\end{proof}

\begin{proposition}[Descent of all-vector vanishing]\label{prop:ex-vanishing-descent}
Let $W$ have even rank $n$, let $V$ have rank $r$, and put
$e=r-n/2\ge-k$, with the weights as in
Lemma~\ref{lem:ex-integer-range}. Use adapted splittings
$W'=H_0\perp W$, $V'=H_0\perp V$.
Assume the grouped line identity of
Proposition~\ref{prop:ex-line-hol} and the cone identity
\eqref{eq:ex-cone-positive} for the determinant data of these
splittings. If every upper theta integral vanishes, for every real
Schwartz vector and every integral standard determinant datum, the
same assertion holds for the lower pair.
\end{proposition}
\begin{proof}
Fix a lower Schwartz vector $v$, an integral standard row datum and
an exterior point $g$, and denote their lower integral by $I$.
The direct cone construction gives an upper vector $v'$ and an
entire function $B(s)$ with $B(x)>0$ for every real $x$, such that
the lower integral of its direct cone at $x>0$ is $B(x)I$.
The grouped line integral of $v'$ is an entire function
$\mathcal Z(s)$. Its value at $s=e+1$ is the constant term of the
upper theta integral at line parameter one. On
$\operatorname{Re}s>1$ the finite line calculation gives
\begin{equation}\label{eq:ex-vanishing-product}
 \mathcal Z(s)=\epsilon_+ P(s)L^{C_R}(s,\nu)B(s)I,
 \quad
 P(s)=|\alpha_0|^s\prod_{w\in R}q_w^{s-1/2},
\end{equation}
where $\epsilon_+\ne0$. All factors other than the Hecke function
are entire, and $P(x)>0$ for real $x$. The two sides of
\eqref{eq:ex-vanishing-product} are holomorphic on the connected
half-plane $\operatorname{Re}s>-k$. The identity theorem extends
their equality to that half-plane.

The integer $e+1$ satisfies $e+1>-k$. The upper vanishing assumption
gives $\mathcal Z(e+1)=0$: the upper determinant row is the chosen
lower row composed with the integral projection to the retained
frame, hence is among the assumed data. Evaluation of
\eqref{eq:ex-vanishing-product} gives
\[
 0=\epsilon_+P(e+1)L^{C_R}(e+1,\nu)B(e+1)I.
\]
The first factor is nonzero, the second and fourth are positive, and
the third is nonzero by Lemma~\ref{lem:ex-integer-range}. Therefore
$I=0$. The lower vector, row and exterior point were arbitrary.
The proof also covers $e<0$ by continuation of the direct cone
identity; no assertion about a reflected cone preimage is used.
\end{proof}

\begin{proposition}[Prescribing the small real vector]\label{prop:ex-prescribed-core}
Assume the top coefficient comparison, separation by the two
signature tests, and the signed one-plane comparisons of this
section for their actual determinant data throughout the tower below.
Let $q(W)=q(V)+q(U)$ and $n=a+b$ be even, and put $Y=H_0\perp W$.
For every real Schwartz vector $z$ on $(Y,Y)$ and every prescribed
real Schwartz vector $y$ on $(U,W)$ there are a real Schwartz vector
$x$ on $(W,V)$ and a real number $B$, chosen before the tame character,
such that for every tame $\nu$ of the fixed weight there is $c_\nu$
with
\begin{align}
 B|c_\nu|^2
    &=L_*(a-n/2)\mathcal R^Y_\nu(z),\notag\\
 \mathcal I_X(\Phi)&=c_\nu\mathcal I_Y(\Psi)
       \quad\hbox{for every matched pair }(\Phi,\Psi),
       \label{eq:ex-prescribed-core}
\end{align}
where initially $(\alpha,\alpha')=(1,\gamma)$ and
$\mathcal R^Y_\nu(z)=|I^Y_0(z)|^2/L_*(n/2+1)$.
No positivity of $B$ and no nonvanishing of $c_\nu$ is required for
this assertion.
\end{proposition}
\begin{proof}
First pass to the opposite space $U^-$ by
Lemma~\ref{lem:ex-adjoint-phase}. Its real transform sends the
prescribed $y$ to a fixed Schwartz vector $y^\dagger$ on $(W,U^-)$.
Formula~\eqref{eq:ex-adjoint-integral} accounts for both the full pair
characters and the unit factor in the finite transpose. It changes
the scalar by absolute value one and preserves the quotient measure,
so it does not change the first equation of
\eqref{eq:ex-prescribed-core}.

Let $A_1$ be the canonical splitting of $Y=H_0\perp W$ over $W$.
In its real mixed model extend $y^\dagger$ to a
Schwartz vector $w$ whose zero slice is $y^\dagger$: tensor with a
Schwartz function of the removed variables having value one at zero,
and apply inverse partial Fourier transformation. Use the top
comparison for
\[
 X=H_0^b\perp Y,\qquad V_+=U^-\perp Y,\qquad U^-.
\]
Let $D$ be the canonical splitting of $X$ over $Y$ and let
$D^{\mathrm{op}}$ interchange its two isotropic frames. The real
chart construction prescribes the zero slice along $D^{\mathrm{op}}$
of the small vector to be $w$. It supplies vectors $x_+,y_+$ for which the
matching-sign coefficients are proportional, with $y_+$ having
that zero slice and with the top scalar measured by
$\mathcal R^Y_\nu(z)$. The incorrect-sign coefficients vanish.
Apply Proposition~\ref{prop:ex-two-tests}, including its
residual-translate hypothesis, to obtain the standard-data
comparison. Its cyclic-span conclusion and
Lemma~\ref{lem:ex-cyclic} give that comparison for every integral
standard row, with the same scalar and the same two real vectors.
Thus it applies in particular to all the padded rows in the
following descent. These are the two uses of coefficient separation
in the assumptions of the proposition.

There are $b+1$ planes between $X$ and $W$. The large target has
\[
 \operatorname{rk}V_+=b+n+2=a+2(b+1),\qquad
 q(V_+)=(b-q(U))+(q(W)+1)=q(V)+b+1.
\]
It therefore has precisely the rank and signatures of $H_0^{b+1}\perp V$.
With the prescribed local integral normalizations, the Hermitian
isometry comparison identifies these spaces and transports the
measures and vacua. Use the composite source splitting
$A=D^{\mathrm{op}}\circ A_1$; both factors are adapted, and its
retained inclusion is the original inclusion of $W$ into $X$.
Remove its $b+1$ planes successively. On the large
side use the direct or reflected cone according to the sign of the
current excess; on the small side take the zero slice in this same
splitting. In a
composite mixed model, zero evaluation in separate variables satisfies
\[
 (f[0]_{D^{\mathrm{op}}})[0]_{A_1}=f[0]_{A}.
\]
This follows first on Schwartz tensors and then for all Schwartz
vectors by continuity of restriction and partial Fourier
transformation. Thus the final small vector is exactly
$y^\dagger$, as prescribed, and return by adjoint coordinates gives
exactly $y$.

The standard finite datum at a plane step is obtained by composing its
row $P$ with the integral projection to the retained frame. The
integral inverse of the adapted frame shows that this is again an
integral row. The nonzero determinant blocks and the full-row support
needed in each comparison are those of
Lemma~\ref{lem:ex-retained-rank}. All real extensions, bumps and cone
operators are chosen using the spaces and the fixed infinite weight.
Their choices precede $\nu$.

At every removal, the ratio of the squared line scalars is
$L_*(e+1)/L_*(e)$, with $e$ the lower excess, by
\eqref{eq:ex-line-products}. These ratios telescope from the top
excess $n/2+1$ to the final excess $a-n/2$, including negative values.
The remaining real and measure factors give the single real $B$ in
\eqref{eq:ex-prescribed-core}. This proves the identity for all
standard pairs. Proposition~\ref{prop:ex-full-pair-covariance} makes
its difference an equivariant lift. Its kernel contains a standard
column, so Lemma~\ref{lem:ex-cyclic}, in its all-partners form, puts
every matched column in that kernel. This proves the second equation
for every matched pair.
\end{proof}

\begin{corollary}[The final character and residue reductions]\label{cor:ex-final-reductions}
Suppose the hypotheses of Proposition~\ref{prop:ex-prescribed-core}
hold and a real vector $z$ has
$\mathcal R^Y_\nu(z)=R_0>0$ for every tame character of the fixed
weight. Then for every prescribed $y$ there are $x$ and $C>0$, chosen
before the modulus and tame character, such that for every matching
residue pair
\[
 \mathcal I_X(\bar\Phi)=c_\nu\mathcal I_Y(\bar\Psi),\qquad
 c_\nu\ne0,\qquad |c_\nu|^2=C L_*(a-n/2).
\]
The same $c_\nu$ works for every choice of $\alpha,\alpha'$
satisfying \eqref{eq:ex-full-character-condition}.
\end{corollary}
\begin{proof}
If the character family is nonempty, the first equation of
\eqref{eq:ex-prescribed-core} and positivity of $L_*$ give
$B|c_\nu|^2>0$. Hence $B>0$ and $c_\nu\ne0$, and one may take
$C=R_0/B$. In the empty-family case choose any $C>0$; the assertion
about characters is vacuous. Lemma~\ref{lem:ex-residue-lift} gives
the asserted finite residue identity without a further scalar.

From \eqref{eq:ex-full-character-condition},
$(\alpha\alpha')^{\rm bc}=\gamma^{\rm bc}$, because $a+b=n$.
Adelic Hilbert 90 makes the map $z\mapsto z/\bar z$ onto the
norm-one ideles, so $\alpha\alpha'=\gamma$. On the row side,
changing the pair characters from $(\gamma,1)$ to
$(\gamma,\alpha)$ multiplies the kernel by
$\alpha(\det g)^{-1}$. On the column side, changing them from
$(\gamma,\gamma)$ to $(\alpha',\gamma)$ multiplies the kernel by
\[
 (\alpha'/\gamma)(\det g)=\alpha(\det g)^{-1}.
\]
Both multipliers are independent of the integrated variable, and are
identical. The scalar $c_\nu$ therefore stays the same, for all
choices of the pair characters.
\end{proof}

The results of this subsection prove the matching, finite depth and
character reductions. Section~\ref{sec:ex-actual-data} verifies the
analytic top and line comparisons at their prescribed determinant
data, and proves the all-vector vanishing needed for a positive
equal-rank ratio. This separates the elementary transport argument
from the concrete verification of its analytic premises.

\endgroup
\endgroup

\begingroup
\begingroup
\subsection{The comparisons for the prescribed determinant data}
\label{sec:ex-actual-data}

We now check the domains and the signed comparisons used above. Throughout
this subsection an adapted frame is formed in the fixed normalized
adelic coordinates: its columns are orthonormal for the positive
Euclidean metric at infinity and its matrix and inverse are integral at
the finite places. This qualification applies to both splittings at a
plane step. A rational hyperbolic decomposition alone does not impose it.

\begin{lemma}[Support on the coefficient domain]
\label{lem:ex-actual-support}
Let $X=H_0^b\perp Y$, with adapted isotropic columns $K,L$, residual
columns $I$, and $P=L^\vee$ in the ordering $(L,K,I)$. In the top
comparison the large row datum and the conjugate small column datum
satisfy the support condition \eqref{f1:eq:sl-support} at every source
point in the parabolic stabilizing $K$. They also satisfy it at every
point whose component at one selected split place is the identity.
Consequently their intrinsic slices have the absolute, continuous
integrals used in \eqref{eq:ex-top-unfold}, including every residual
radical translate and every residual Levi point.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:ex-retained-rank} makes $Z(K\mid I)$ invertible
on the large row support.
Since $(K,I)$ spans $K^\perp$, its restriction to $K^\perp$
is onto the large target. For the small column $C$, the same
lemma gives $C^*P^*=(PC)^*$ invertible. Here $P$ is a fixed
nonzero scalar times $K^*J_X$, so in the conjugate row
polarization $ZK$ differs from $(PC)^*$ by fixed invertible
metric factors. Thus the restriction to $K$ is onto the small
target.

A source parabolic element preserves both $K$ and $K^\perp$;
an arbitrary target element preserves surjectivity by left
multiplication. These rank assertions therefore hold after the
specified actions. At a point with identity selected component
they hold without a source change at that place.

These are exactly the retained-rank assertions in
\eqref{f1:eq:sl-support}. The source heights and reduction estimates
are supplied by Theorem~\ref{rsix:thm:intrinsic-reduction}; the
intrinsic and signed mixed slices are identified by
Theorem~\ref{f1:thm:mx-model}. Theorem~\ref{f1:thm:sl-bound} now
gives absolute integrability, locally uniformly in the source
variables. The parabolic elements include $n(c,z)m(q)g$ for arbitrary
residual $c,z,q,g$. Hence the claim includes, rather than omits, the
residual translations in coefficient separation. At each fixed
finite stage the bound is a continuous seminorm in the real vector.
\end{proof}

\begin{lemma}[The actual adapted difference]
\label{lem:ex-actual-separation}
For the canonical complementary characters, the adapted comparisons
of Proposition~\ref{hyp:ex-separation} apply to the actual matched
difference and to the finite Gauss projections used to test it.
The coefficient reduction requires values with identity real and
selected-place components; all other finite components are free.
\end{lemma}
\begin{proof}
Proposition~\ref{prop:ex-full-pair-covariance} constructs the
equivariant lift on the linear space $M$ of column members of
same-section pairs. This space contains every integral standard
column $\Psi_P$ and is stable under the full semilocal linear group.
The central Gauss projections and all compact averages in the
comparison are finite sums of translates of these vectors. Thus
they belong to $M$. No closure under arbitrary support restrictions
is being inferred from the matching relation.

For the adapted notation of Section~\ref{f1:sec:ex-adapted}, the
chosen row $l_0$ is the dual row of $K$, with its prescribed scalar.
The support of $\Psi_0$ is contained in $\det(l_0C)\ne0$.
The Gauss projection precomposes with matrices $1+Lrl_0$ with
$l_0L=0$; these leave $l_0C$ unchanged. Hence its support has the
same property. At an initial coefficient point the selected
component is the identity. More generally, if that component fixes
$K$, then $l_0g=l_0$, so the point is admissible in
Definition~\ref{f1:def:ex-lift} and the preceding definition of
admissibility. A Levi matrix preserving $K$ replaces $l_0$ by an
invertible left multiple, which also preserves admissibility.

The elements $n_\pm,z,z_A$ fix $K$ and therefore preserve this
domain. The $u$-shears supported at the chosen component satisfy
$l_0u=0$ and preserve $l_0C$ exactly. In the approximation step for
a complementary radical, a small component at the conjugate place
can change $l_0$; it is handled by openness, not by claiming that
this change is zero. Indeed on the compact support of the current
finite vector the matrices $l_0gC$ are invertible, and their
determinants have a positive lower bound in the local absolute
value. A sufficiently small perturbation of $g$ preserves that
lower bound. This verifies both admissible endpoints in the proof
of Proposition~\ref{f1:prop:ex-radical}. Straightening uses right
integral elements only at $S_0$, so it leaves the selected component
and this admissibility condition unchanged.

Theorem~\ref{rsix:thm:equivariant-comparisons} consequently applies
to these actual tests: its shear averaging gives the two partial
means, its bordered coefficient gives the radical invariance, and
its integral frame calculation gives the two bottom-row identities
used in Theorem~\ref{thm:ex-minimum}. In these actual finite frames
$K^*J_XL=1$, and the frame and its inverse are integral. Thus their
lattice is
$O u\oplus O u'\oplus O k\oplus O k^\vee\oplus L_0$:
the lattice parameter $c_v$ of Section~\ref{f1:sec:ex-adapted}
is $1$. Its self-dual trace calculation therefore uses the
unchanged scale $\delta$ of the finite action, and the unscaled
bottom-row formulas in Theorem~\ref{thm:ex-minimum} are precisely
this specialization. At the selected
places the Gauss projector eliminates singular indices. At $S_0$
the equivariant domain, admissible endpoints and integral level
just verified are the hypotheses of
Corollary~\ref{f1:cor:ex-minimal}; that corollary is proved from
the adapted-element computations independently of this application.
The integral Hermitian normalization is the split or unramified
lattice argument given before Theorem~\ref{thm:ex-top}; it also
applies in residue characteristic two.

In the internal row--column normalization the difference is
$\theta_{\rm large}-c\theta_{\rm small}$. The original row and
column integrals of Proposition~\ref{prop:ex-full-pair-covariance}
give this difference multiplied by $\gamma(\det g)$ and a fixed
unit phase from Lemma~\ref{lem:ex-adjoint-phase}. All the unipotent
elements in the comparison have determinant one. Thus their means
and zero sets are unchanged, and the unramified right level on
$S_0$ is unchanged as well.

Finally the extension from the normalized coefficient points to
arbitrary adelic points is valid with these exact domains. Let $g$
be arbitrary. Weak approximation for the rational unitary group at
the real and selected places gives rational $\gamma_j$ for which
$(\gamma_jg)$ tends to $1$ at those places. Put $s_j$ equal to
$(\gamma_jg)$ there and to $1$ elsewhere. Then $s_j\to1$ adelically
and $h_j=\gamma_jg s_j^{-1}$ has identity selected and real
components. The other components of $h_j$ are allowed to vary.
If the coefficient argument gives zero at every such $h_j$, rational
invariance gives $f(gs_j^{-1})=f(h_j)=0$, and continuity gives
$f(g)=0$. For completeness, the weak approximation used here
follows from the Cayley parametrization
$A\mapsto(1-A)(1+A)^{-1}$ of the unitary group by skew-adjoint
matrices on its open domain. Rational approximation in that vector
space gives density on the Cayley open set, and this set is dense
in every local unitary group.
\end{proof}

\begin{lemma}[Constancy on the auxiliary equal-rank pair]
\label{lem:ex-actual-constant}
Let $Y=H_0\perp W$ have even rank and let the pair characters on
$(Y,Y)$ both be $\gamma=\nu^{-1}\upsilon_1^{\operatorname{rk}Y/2}$.
For the standard square determinant datum the function
$I^Y_v(g)$ is constant in $g$, for every real Schwartz vector $v$.
\end{lemma}
\begin{proof}
The datum at each selected split place is
$\chi^{-1}(\det Z)\one_{\operatorname{GL}_{\operatorname{rk}Y}(O)}(Z)$.
It is locally constant and compactly supported inside the full-rank
locus. The full pair character is
$\gamma(\det h)\gamma(\det g)^{-1}$. Thus the two characters
called $\xi$ and $\gamma$ in
Theorem~\ref{f1:thm:tl-constant} are here $\gamma$ and
$\gamma^{-1}$, whose product is one. The source contains $H_0$
and has rank at least two. All the hypotheses of that theorem
are therefore satisfied. This proves constancy for every auxiliary
equal-rank space used in the exchange tower. No constancy assertion
for a definite source is needed in the two integrations in
Theorem~\ref{thm:ex-ratio}.
\end{proof}

\begin{proposition}[The orbit comparison with all residual variables]
\label{prop:ex-actual-top}
Take $X=H_0^b\perp Y$, $V_+=U\perp Y$, with $Y$ as in
Lemma~\ref{lem:ex-actual-constant}. The vectors constructed in
\eqref{eq:ex-real-slices} give the matching-sign coefficient of
Theorem~\ref{thm:ex-top} at every source point
$n(c,z)m(q)g$, for arbitrary residual variables $c,z,g$ and the
normalized frame $q$ in that theorem. They have zero coefficients
at every other nonsingular real signature. Thus the two-test
comparison applies on its full required domain.
\end{proposition}
\begin{proof}
The real chart calculation in Proposition~\ref{prop:real-exchange}
is an equality of Schwartz vectors in the residual tensor model:
after the block adjustment $p=p(h)$ it reads
\begin{equation}\label{eq:ex-universal-real-vector}
 \omega_{n/2-\mu}(1,ph)\Phi_1[(ph)^{-1}x_0B]
   =\frac{\rho(h)}{\widetilde\nu(z_B)|z_B|^{n/2}}
                  \Lambda[B]\boxtimes v_1.
\end{equation}
The equality is established before applying a theta functional.
It can therefore be tested by any continuous linear functional,
including every Heisenberg translation and every residual Weil
operator. We spell out the resulting test, since the identity only
at $c=z=0$ would not suffice.

Put $\gamma=\nu^{-1}\upsilon_1^{n/2}$. For an arbitrary character
$\beta$, finite vector $f$ on $\operatorname{Hom}(Y,U)$,
adelic matrix $x\in\operatorname{Hom}(Y,U)$, and points
$g\in U(Y)(\mathbb A_F)$, $y\in U(U)(\mathbb A_F)$, the tensor
factorization of the common Heisenberg model gives
\begin{align}
 &\Theta^{Y,U\perp Y}_{\gamma,\gamma\beta}
   \bigl(\rho((x,0))\omega(g,(y,u))
          [(v\otimes f)\boxtimes(v_1\otimes f_{\det})]\bigr)
       \notag\\
 &\qquad=
 \Theta^{Y,U}_{\gamma,\beta}
       \bigl(\rho(x)\omega(g,y)(v\otimes f)\bigr)
 \Theta^{Y,Y}_{\gamma,\gamma}
       \bigl(\omega(g,u)(v_1\otimes f_{\det})\bigr).
       \label{eq:ex-universal-tensor}
\end{align}
The source determinant factors multiply to $(\gamma\beta)^{-1}$;
the two target factors are both $\gamma$. This verifies the full
pair characters in the tensor equality. The rational lattice is
the direct sum of the two rational Hom lattices, so its theta sum
factors with the same normalization. The Heisenberg element
$(x,0)$ acts only on the first factor. Integrating in $u$ replaces
the second factor by $I^Y_0(v_1)$, independently of $g$, by
Lemma~\ref{lem:ex-actual-constant}. This proves the real period
identity for every $B,\beta,f,x,g,y$.

The finite slice calculation preceding Theorem~\ref{thm:ex-top}
applies to its actual determinant datum: integral frame completion
places every contributing finite target point in
$(U(U)\times U(Y))K_f$, and the full pair action of $K_f$ fixes
the datum. On that block locus the finite residual vector is
$\epsilon\chi^{-1}(\det B_f)\,V_{0,(Y,U)}\boxtimes f_{\det}$;
the corresponding small vector has scalar
$\chi^{-1}(\overline{\det B_f})$ and the same first vacuum.
Their ratio is $\epsilon\widetilde\nu_f(\det B_f)^{-1}$.
Combining this with \eqref{eq:ex-universal-real-vector} and
\eqref{eq:ex-universal-tensor} gives the asserted orbit integral,
with its scalar in \eqref{eq:ex-top-scalar}.

For a source radical element the mixed-model formula is a phase
depending on the Gram matrix of the slice, followed by a residual
Heisenberg translation. At a frame $(x_0B,0)$ that translation is
of the form $(x,0)$. The two phases agree because their Gram
matrices agree, and the remaining translation is exactly one of
the arbitrary $x$ in \eqref{eq:ex-universal-tensor}. A residual
Levi point gives the arbitrary $g$ in that formula. A frame Levi
change replaces the Gram matrix by congruence. This proves the
identity for all $c,z,q,g$ asserted in the statement. Absolute
integrability and the required quotient Fubini are justified by
Lemma~\ref{lem:ex-actual-support}.

The chart supporting $\Phi_1$ consists of planes with the signature
of $U$; multiplying its frame on the right by an invertible matrix
does not change this signature. Every nonsingular real Gram matrix
of a different signature therefore has zero large slice, also
after the parabolic changes just described. The small space $U$
does not represent such a full-rank Gram matrix, so its coefficient
is zero as well. This proves the second test for the constructed
vectors, for arbitrary signatures of $U$. The stronger all-vector
assertion when $U$ is negative definite is proved next.
\end{proof}

\begin{lemma}[The signed circle in the wrong-sign coefficient]
\label{lem:ex-actual-negative}
In the all-vector vanishing argument with negative definite small
space of rank $b$, the signed rotation law of
Lemma~\ref{lem:ex-negative} is the law of the actual residual model.
If its residual source has rank $n$ and $q_t$ negative signs, its
target has $b+q_t$ negative signs, and
$n/2-\mu_\tau<n-q_t$, every wrong-sign nonsingular coefficient is
zero for every real Schwartz vector.
\end{lemma}
\begin{proof}
Write $t,s$ for the sign matrices of the residual source and target,
and put $\lambda_\tau=n/2-\mu_\tau$. The upper source rank is
$n+2b$. Its rank twist is
$\nu^{-1}\upsilon_1^{n/2+b}$. The source mixed slice removes the
factor $\upsilon_1^b$, leaving determinant weight
$\lambda_\tau$ on the residual target. Thus this is the weight to
use in the signed Fock operator, rather than the upper rank twist.

A nonsingular Gram matrix which is not negative definite at a real
place has a positive direction. Move that direction to a positive
coordinate by a real unitary isometry. For a unit vector $r$ in the
negative target subspace, let $P_r$ be the orthogonal projection on
its line and put
$c_\eta=1+(\bar\eta-1)P_r$, $|\eta|=1$.
The positive block of $c_\eta$ is the identity and its negative
block has determinant $\bar\eta$. On the Hom space the negative
block affected by this circle has one copy for each positive
source coordinate. The real vacuum coefficient is consequently
$\eta^{p_t}$, where $p_t=n-q_t$. Multiplication by the full target
character gives $\bar\eta^{\lambda_\tau}$, so the actual factor is
\[
                         \eta^{p_t-\lambda_\tau}.
\]
The signed holomorphic coordinates conjugate the raw Hom coordinate
when its Hom sign is negative. Therefore the substitution on the
projection along $r$ is multiplication by $\eta$ in a
positive-source column and by $\bar\eta$ in a negative-source
column. These statements follow as well by applying the operator
to each coordinate monomial and multiplying by its vacuum factor.

These are the rotation laws of Lemma~\ref{lem:ex-negative}
with $\mu_{\rm real}=\lambda_\tau$ and $p_t=n-q_t$; the
assumed inequality gives $p_t-\lambda_\tau>0$.

The unfolded coefficient functional is continuous by
Lemma~\ref{lem:ex-actual-support}. It is invariant under the
compact stabilizer of the frame: right translation preserves the
quotient measure because the modular character is trivial on a
compact group. The proof of Lemma~\ref{lem:ex-negative} uses
exactly this compact invariance, and therefore kills the functional
on every real Schwartz vector. If there is no rational frame of
the specified Gram matrix, the coefficient is an empty sum and
is already zero.
\end{proof}

\begin{proposition}[The two actual plane constant terms]
\label{prop:ex-actual-plane}
Let $W^+=H_0\perp W$ and $V^+=H_0\perp V$ be supplied with
adapted splittings, put $n=\operatorname{rk}W$, $r=\operatorname{rk}V$,
and suppose $n\ge r$. For the padded standard row and conjugate
column data the signed line comparisons hold at source line
parameter $u=1$, for both Poisson polarizations. At equal rank they
hold for arbitrary $u$. Their finite scalar is the common scalar
of Proposition~\ref{c9:finite-line}, and their squared one-plane
factor is $L_*(e+1)/L_*(e)$, where $e=r-n/2$.
The small-side constant term is its fixed nonzero vacuum factor
times the lower small integral with the opposite zero slice of its
real vector.
\end{proposition}
\begin{proof}
First consider the large row. Its prescribed row is
$P^+=P\operatorname{pr}_W$, so $P^+K=0$ for the removed source
line. If $Z$ belongs to its support, the matrix $\binom{P^+}{Z}$
is invertible. Hence $ZK\ne0$. More strongly, compactness of this
finite support makes $ZK$ avoid a neighborhood of zero. This
property survives the source residual group, which fixes $K$, and
the compact target action. It gives $L(0)=0$ for the line function
of Proposition~\ref{f1:prop:tl-function} in every rank $n\ge r$.

The upper finite datum is supported on surjections and
$n+2\ge r+2$. Proposition~\ref{f1:prop:tl-function}(1),(2)
therefore gives the other two assertions in these unequal ranks:
$L$ is uniformly Schwartz in the line variable over the residual
target and compact group, and $\int L=0$. Its proof establishes
both the residual surjectivity and the target-line cancellation
under exactly these hypotheses.

Thus both zero terms in Poisson summation vanish for the actual
padded datum. The proof of Theorem~\ref{f1:thm:tl-unfold} now
applies with these verified zero terms: the grouped line sum is
rapidly decreasing in both norm directions, and the group quotient
integral is absolutely convergent. It can be exchanged with the
compact source radical integral. In the two absolute Mellin
half-planes the termwise unfolding is legitimate; on the boundary
and between them Proposition~\ref{prop:ex-line-hol} supplies the
grouped continuation. This is the precise continuation used here.

We record the complete character calculation. Set $N=n+2$,
$R'=r+2$, and $\gamma_N=\nu^{-1}\upsilon_1^{N/2}$.
The bare line formula of Proposition~\ref{f1:prop:tl-line}, including
the target Iwasawa measure, contributes
\[
 \upsilon(u)^{R'}|u|^{R'/2}\,
 \upsilon(a)^{-N}|a|^{N/2-R'}
 \tilde\lambda(\det h_1\kappa).
\]
Multiplying by the full pair character at the line Levis contributes
$\gamma_N(a/\bar a)\gamma_N(u/\bar u)^{-1}$.
With $b=u/a$ their product in the line variables is
\begin{equation}\label{eq:ex-actual-line-factor}
 \upsilon(u)^{R'-N}|u|^{(N-R')/2}\,
       \widetilde\nu(b)|b|^{R'-N/2}
 =\upsilon(u)^{r-n}|u|^{(n-r)/2}\,
       \widetilde\nu(b)|b|^{e+1}.
\end{equation}
The first factor is one when $u=1$ or $n=r$, which is the stated
scope. The residual target factor is
$\gamma_N\tilde\lambda=\nu^{-1}\upsilon_1^{n/2}$.
The second assertion of Proposition~\ref{f1:prop:tl-line} gives
the inverse of this same character on the residual source. The
remaining kernel therefore has exactly the lower full pair
characters. Proposition~\ref{c9:finite-line} identifies its actual
finite datum in both polarizations, with the same $\gamma_R$ and
the original scale $a_0$; Corollary~\ref{c9:finite-line-kernel}
removes the finite target compact action with no extra scalar.
Partial Fourier inversion in the common mixed model gives
\eqref{eq:ex-poisson-line} with its fixed sign and self-dual measure.

The real line values have Schwartz bounds in every residual
Schwartz seminorm. For $s>0$ their angular-character weighted
integrals against $|a_\infty|^s\,d^\times a_\infty$ converge in
that Schwartz space. Indeed each radial integral is bounded by
\[
 \int_0^1 t^{2s-1}\,dt+
       \int_1^\infty t^{2s-1}(1+t)^{-M}\,dt<\infty
       \quad(M>2s).
\]
The same bound holds for every residual derivative and polynomial
weight. Denote the operators from the first and second Poisson
polarizations by $\mathcal C_{1,s}$ and $\mathcal C_{0,s}$.
Their angular character is
$\prod_\tau(a_\tau/|a_\tau|)^{2\mu_\tau}$, and the compact
target action has weight $N/2-\mu$. Both operators are chosen
before the tame character. If $e\ge0$ use
$\mathcal C_{1,e+1}$; if $e=-k<0$ use
$\mathcal C_{0,k}$. The finite factors in
\eqref{eq:ex-finite-mellin}, their reflected counterparts, and
$|\gamma_R|^2=Q_R^{-1}$ give exactly
$L_*(e+1)/L_*(e)$ as in \eqref{eq:ex-line-products}.

On the small side the prescribed column is $\Psi_{P\operatorname{pr}_W}$,
read on transposes at the conjugate chosen places. In an adapted
source mixed slice its finite function depends only on the retained
columns. The dual-inclusion identity
\[
 (\operatorname{pr}_W)_R=(I_{\bar R})^{\mathsf T}
\]
shows this directly in the two conjugate coordinates. Evaluation
of the removed coordinates gives the integral indicator of the
slice frame, multiplied by the fixed nonzero vacuum factor, and
leaves exactly $\Psi_P$ in the residual model. At slice zero the
real vector is its opposite zero slice and the indicator is one.

Every nonzero rational source-line term is zero. A nonisotropic
frame is killed by the central average. For a nonzero isotropic
frame $x$ in the small target, choose a rational complementary
hyperbolic line and consider the target zero-term functional on
the residual model. At an arbitrary target point $h$, pull the
functional back through its Weil action. It is invariant under
all Heisenberg translations with image in $E h^{-1}x$. The
residual finite datum is supported on full-row-rank matrices $Z$,
and therefore $(h^{-1}x)^*Z\ne0$ in the conjugate chosen
coordinates. These translations act there by modulation through
this nonzero row.
Apply Lemma~\ref{f1:lem:sl-vanish} with source frame rank zero:
before pullback its invariant line is the rational line $Ex$,
and full row rank is the required finite support condition.
The lemma allows the arbitrary target point $h$ and gives zero.
Hence only the zero source-line term remains, with the
vacuum factor stated in the proposition. The compact radical
integral may be interchanged with the target integral by the
full-rank bound. This completes both sides of the plane step.
\end{proof}

\begin{lemma}[Adapted towers and change of framed space]
\label{lem:ex-actual-towers}
All source and target splittings in
Proposition~\ref{prop:ex-prescribed-core} can be chosen adapted
before the modulus and tame character. Replacing a framed space by
another one with the same signatures and standard finite local
forms changes its theta integrals only by a fixed change of source
point and character factors of absolute value one. These factors
are uniform in the real and finite test vectors.
\end{lemma}
\begin{proof}
Start with the fixed canonical hyperbolic-sum model $H_0^d\perp V$.
Its removal frame is orthonormal at infinity and integral with
integral inverse at finite places. A permutation matching its signs
to any prescribed ordering preserves both properties. Successively
separating the $d$ pairs of hyperbolic columns gives the required
one-plane splittings. The matrix for a composite splitting is the
product of these block frame matrices. It remains orthonormal at
infinity and integral with integral inverse at the finite places.
This gives adapted source and target splittings simultaneously.

Landherr's local--global theorem \cite[p.~247]{Landherr}, as stated in
Proposition~\ref{prop:ex-two-tests}, identifies a space with these
signatures and standard finite local forms with the specified
rational space. More explicitly, if $J,J_1$ are their rational forms
and $x,x_1$ their normalized points, choose a rational isometry
$c$ with $c^*J_1c=J$. Then
\[
                 x=c^{-1}x_1k
\]
for an adelic unitary point $k$. The isometry and $k$ depend only
on these framed spaces. For a target change use similarly
$x_V=c_V^{-1}x_{V_1}k_V$. In rational Hom coordinates the change is
$Z\mapsto c_V Zc^{-1}$; it carries the rational Hom lattice onto
the other rational Hom lattice. In normalized coordinates the
data and the Heisenberg actions depend only on the common signs.
Their theta kernels therefore obey the exact change-of-point law
\[
 \Theta^{W,V}_{A,B}(f)(g,h)
  =\frac{B(\det k)}{A(\det k_V)}
       \Theta^{W_1,V_1}_{A,B}(f)(kg,k_Vh),
\]
up to the one fixed common theta-normalization phase, which has
modulus one by \eqref{eq:ex-theta-mean-square}. Left translation
by $k_V$ identifies the rational target quotients: their rational
subgroups are conjugate by $k_V$. It preserves the compatible
quotient Haar measures. The same formula therefore holds after
target integration, with a unit factor independent of $f$ and $g$.
For a target change alone there is no source translation. Thus
each large target can first be replaced by an adapted copy of
$H_0\perp V$ before applying Proposition~\ref{prop:ex-actual-plane}.

Finally zero slices compose in the stated order. In the tensor
mixed model restriction in separate variables satisfies
$(f[0]_{H_0^{d-1}})[0]_{H_0}=f[0]_{H_0^d}$. The partial Fourier
transform in disjoint dual variables commutes with these successive
restrictions. This proves the equality first for Schwartz tensors
and then for all Schwartz vectors by continuity. Permuting the
hyperbolic columns only permutes these zero variables. The prescribed
small vector is consequently retained exactly through the tower.
\end{proof}

\begin{theorem}[Closure for the exchange data]
\label{thm:ex-actual-closure}
For the standard determinant data and the plane towers used in
Proposition~\ref{prop:ex-prescribed-core} and
Theorems~\ref{thm:ex-ratio}--\ref{thm:ex-nonzero}, the analytic,
coefficient, top and plane comparisons required there hold. The
plane formula is used at $u=1$ except in the equal-rank constancy
argument, where arbitrary $u$ is valid.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:ex-actual-support} verifies the finite support
condition for the established intrinsic reduction and slice bounds.
Lemma~\ref{lem:ex-actual-separation} verifies the actual
equivariant-lift domain and the admissible endpoints in the two
coefficient comparisons. Proposition~\ref{prop:ex-actual-top}
proves the matching test and the support vanishing at every other
real signature, including all residual radical and Levi variables.
The auxiliary equal-rank pair in that proposition contains a
hyperbolic plane, so Lemma~\ref{lem:ex-actual-constant} applies.
The two finite slice characters and the integral target transport
were computed before Theorem~\ref{thm:ex-top}.

For the all-vector vanishing step the small space is negative
definite. Its residual source is $Y_1=H_0\perp J_1$, where
$\operatorname{rk}J_1=2k$ and $J_1$ is positive definite. Thus
$n=2k+2$, $q_t=1$, and
$n/2-\mu_\tau=k+1-\mu_\tau<2k+1=n-q_t$ whenever
$\mu_\tau\ge k\ge1$. Lemma~\ref{lem:ex-actual-negative}
therefore proves wrong-sign vanishing for all real vectors. At
the matching sign, if $I^Y_0$ vanishes on every real vector, the
universal tensor identity \eqref{eq:ex-universal-tensor} kills
every finite sum of tensor vectors. Such sums are dense in the
residual Schwartz space and the unfolded functional is continuous;
it is zero on every vector. This is the all-vector premise used
by Proposition~\ref{prop:ex-vanishing-descent}.

Proposition~\ref{prop:ex-actual-plane} proves both signed large
line terms and the exact small zero term. Lemma~\ref{lem:ex-actual-towers}
supplies the adapted splittings at every step. The inequalities
$n\ge r$ are preserved during simultaneous removal of one plane
from source and large target. The negative-excess vanishing
argument uses analytic continuation and the integer nonvanishing
of Lemma~\ref{lem:ex-integer-range}, rather than absolute termwise
integration at a nonpositive exponent. All the frame choices,
real cone operators and vacuum and measure factors were made from
the spaces and fixed infinite weight. They are independent of the
tame modulus and character, as required.
\end{proof}

\begin{proposition}[A positive equal-rank ratio for every required signature]
\label{prop:ex-general-positive-ratio}
Let $W$ have rank $n=2k+2q$ and $q$ negative signs at every infinite
place, where $k\ge1$ and $\mu_\tau\ge k$. There are a real
Schwartz vector $z$ for $(H_0\perp W,H_0\perp W)$ and $R_0>0$,
chosen before the tame character, such that
\[
 \frac{|I^{H_0\perp W}_0(z)|^2}{L_*(n/2+1)}=R_0
\]
for every split-tame character of the given weight.
\end{proposition}
\begin{proof}
Theorems~\ref{thm:ex-ratio} and \ref{thm:ex-nonzero}, whose
comparison premises are verified by
Theorem~\ref{thm:ex-actual-closure}, prove this for
$Y_1=H_0\perp J_1$ with $J_1$ positive definite of rank $2k$.
We show that adding one adapted hyperbolic plane multiplies such
a ratio by a fixed positive number.

Let $Y$ have rank $2d$ and let $Y^+=H_0\perp Y$. For a given
real vector $v$ on $(Y,Y)$, the positive cone construction supplies
$v^+$ for $(Y^+,Y^+)$ whose cone integral at $d+1$, tested by
every lower standard-data theta integral, is a fixed positive
scalar $B(d+1)$ times that integral on $v$. This is the functional
identity proved in \eqref{eq:ex-cone-positive}; equality of the
two Schwartz vectors themselves is not needed. Divide $v^+$ by
that scalar.
Proposition~\ref{prop:ex-actual-plane} then gives
\[
 \operatorname{CT}I^{Y^+}(v^+)=\kappa_\nu I^Y(v),
 \qquad |\kappa_\nu|^2=C_0
                \frac{L_*(d+1)}{L_*(d)},\quad C_0>0,
\]
where $C_0$ is independent of the tame character. The upper
equal-rank integral is constant by
Lemma~\ref{lem:ex-actual-constant}; its constant term, with
probability radical measure, is its value. Hence
\[
 \frac{|I^{Y^+}_0(v^+)|^2}{L_*(d+1)}
      =C_0\frac{|I^Y_0(v)|^2}{L_*(d)}.
\]
Iterate this identity $q$ times. The resulting space
$H_0^{q+1}\perp J_1$ has the rank and signatures of $H_0\perp W$
and the same standard finite local forms. Apply
Lemma~\ref{lem:ex-actual-towers}. Its fixed source point change
does not alter a constant equal-rank integral, and its scalar has
absolute value one. Thus its ratio is the same as the ratio on
$H_0\perp W$. The product of the $q$ positive constants and the
positive first ratio is the required $R_0$.
\end{proof}

\begin{theorem}[Complementary exchange]
\label{thm:ex-complementary-complete}
Under the rank, signature and weight conditions at the beginning of
Section~\ref{sec:exchange}, the complementary exchange identity
displayed there holds with its stated quantifier order, for every
matching residue pair. The same nonzero scalar works for every
choice of partner space characters whose product is
$\widetilde\nu^{-1}$ in the space-character convention.
\end{theorem}
\begin{proof}
Put $k=n/2-q$. The lower rank inequality gives $k\ge1$, and the
upper inequality gives $k\le\mu_\tau$. Proposition~\ref{prop:ex-general-positive-ratio}
supplies $z$ and $R_0>0$ for $Y=H_0\perp W$. The comparison
premises of Proposition~\ref{prop:ex-prescribed-core} are verified
by Theorem~\ref{thm:ex-actual-closure}. Apply that proposition with
the small real vector prescribed, and then apply
Corollary~\ref{cor:ex-final-reductions}. Since
$a_1-n/2=e\ge0$, its factor $L_*(a_1-n/2)$ is exactly
$Q_R^{e^2}\prod_{j=1}^e|L^{C_R}(j,\nu)|^2$.
\end{proof}

\endgroup
\endgroup

\section{Periods and integral images of theta-lift chains}\label{sec:theta-chains}

\subsection{Unitary spaces, weights and levels}\label{sec:chain-spaces}
Let $F=E^+$ and let $Y_0$ have rank $r=k+m-1$. Write $Y_0=X'\oplus Ey\oplus S$, where $X'$ has the standard positive form of rank $k-1$, $y$ has norm one, and $S$ has ordered basis $e_0,\ldots,e_{m-2}$. Put $z=e_{m/2-1}$. The string has anti-diagonal pairings one except for $\langle z,z\rangle=-N$, and all other pairings zero. Thus $Y_0$ has signature $(r-m/2,m/2)$ at each infinite place. Let $W_j$ denote the rank-$r$ signed Hermitian spaces for the single lifts, with $W_m$ definite. Their finite lattices have diagonal forms with entries $\pm1$. The spaces $G_j$ comprise the good forms on $W_j$; the target $V$ comprises the good forms on $Y_0$. The weights of the adjacent lifts must satisfy \eqref{eq:terminal-weight-conditions} with the rational Gram matrices of Section~\ref{sec:integral-petersson}.

\begin{lemma}\label{lem:finite-frames}
The graded lattice on $Y_0$ and the signed lattices on $W_j$ admit orthonormal bases at every finite place.
\end{lemma}
\begin{proof}
Write $\pi$ for the idele of $\pi_N$ and $u$ for the norm-one idele of the graded basis. The graded basis consists of the standard basis of $X'$, the vector $y'=\bar\pi^{-1}y+uN^{-1}z$, and $ue_a$ for all $a$. The identities $\pi\bar\pi=N$ and $u\bar u=1$ give the Gram block on $y',uz$ as
\[
 \begin{pmatrix}0&-1\\-1&-N\end{pmatrix}.
\]
The remaining blocks consist of hyperbolic planes and the identity matrix. Thus every Gram block is integral with unit determinant, even above $N$. The diagonal signed lattices likewise have unit determinant.

The extension $E/F$ is unramified at all finite places. Otherwise complex conjugation would lie in an inertia group and invert a root of unity of order prime to the residue characteristic. The roots $\zeta_3,\zeta_5\in E$ exclude this possibility. At a split place the two factors of a unimodular Hermitian lattice pair perfectly, so dual bases give an orthonormal basis. At an inert place the unramified quadratic extension has surjective residue trace and surjective unit norm. Unimodularity gives $v,w$ whose pairing is a unit. If neither has unit norm, choose $c$ so that the reduction of $\operatorname{Tr}(c\langle v,w\rangle)$ is nonzero. Then $v+cw$ has unit norm. Split off its orthogonal line, rescale by a unit of prescribed norm and induct on the rank. The argument applies also at residue characteristic two.
\end{proof}

For $Y_0$ choose the frame $x_{Y_0}=x_f=L_{\rm gr}q_f$ of Theorem~\ref{f3:thm:graded-frame}, using the norm-one idele $u_{\rm gr}=u$ of the graded basis above. Choose orthonormal finite frames $x_V$ for the remaining spaces of Lemma~\ref{lem:finite-frames}. At every chosen place above $N$ use the convention $v_w(\pi_N)=1$. At a chosen split place we may prescribe the change of basis at the chosen factor: reduction from the integral general linear group onto its residue group is surjective. The dual basis determines the change at the conjugate factor. In particular, the basis at the chosen factor can match the residue coordinates of Section~\ref{sec:near-spanning}. The isometry $x_{V'}x_V^{-1}$ identifies the lattices, their stabilizers, the principal levels and the residue groups. We use this identification in every finite Hecke action below.

\subsection{The good residue space}\label{sec:near-spanning}
Write $H=H_0\times H_1$, with $H_i=\prod_{w\mid p_i}^{\rm chosen}\operatorname{GL}_r(\mathbb F_{p_i})$. We use the orthogonal representation of $H$ on the Hilbert space $\mathscr H$ of level forms containing $V$. For a monic squarefree polynomial $c\in\mathbb F_q[T]$ of degree $r$ with $c(0)\ne0$, let $e_c$ denote the central idempotent for the Green representation of $\operatorname{GL}_r(\mathbb F_q)$ with semisimple label $c$. Call $c$ allowed if it has no root of $T^{q_2}-1$, and primitive if it is the minimal polynomial of a generator of $\mathbb F_{q^r}^\times$. At each of the two level primes define $e^{(i)}$ as the sum of the tensor idempotents with all $f$ labels allowed and at least one primitive label. Then $e_0=e^{(0)}e^{(1)}$ and $V=e_0\mathscr H$.

\subsection{Equal multiplicities}\label{sec:equal-multiplicities}
Let $\lambda$ denote the common regular Harish--Chandra parameter of the good forms, and let $\delta_J$ be the discrete series of the sign assignment on a space $J$ among $Y_0,W_1,\ldots,W_m$. On a definite group $\delta_J$ is the finite-dimensional representation of Weyl dimension $\mathfrak d$. Select one unit vector in its minimal compact type (and the corresponding type for each indefinite group). More explicitly, at every infinite place the common parameter is
$\lambda_{\tau,a}=\varsigma_a$ of Proposition~\ref{astra:c6:descent-fit}.
On $W_j$ the first $k+j-1$ signs are positive; on $Y_0$ the first
$k-1$ are positive and the remaining signs alternate, beginning with
positive.  These are respectively the signed row parameter and the
zero-block grid parameter in Proposition~\ref{c9:grid-matching}.
Proposition~\ref{c9:coefficient} identifies their normalized compact-average
kernels with the unit highest-line matrix coefficients, including the
compact-type dimension. For integrable discrete series the formal-degree multiple of the conjugate matrix coefficient acts as an idempotent onto the selected vector by Schur orthogonality. We use the integrable-discrete-series criterion at the large gap of the prescribed parameter.

For the spectral comparison it is enough to use cuspidal base change at two split places and the multiplicity formula for generic packets. The two places already occur in the definition of the good projector in Section~\ref{sec:near-spanning}. No support assertion for a nongeneric packet at a ramified place is needed.
\begin{theorem}[Equal multiplicities]\label{thm:equal-multiplicities}
With the common regular real parameter and real-line projectors specified above, the good spaces on $Y_0$ and $W_j$ are isomorphic as modules for the common finite Hecke algebra and $H$.
\end{theorem}
\begin{proof}
At each of the two distinct rational level primes $p_0,p_1$, the projector $e^{(i)}$ of Section~\ref{sec:near-spanning} selects tuples of residue representations with at least one primitive label. Thus every good constituent has a primitive Green type at a chosen split place over each prime. These two places of $F$ are distinct. A primitive polynomial is irreducible, and its Green representation $\tau$ is cuspidal \cite[Theorems~12--14]{Green}. If the local representation were a subquotient of proper parabolic induction, Iwasawa decomposition and invariants under the principal congruence subgroup reduce that induction to induction from a proper parabolic of the residue group. In characteristic zero the invariants functor is exact. For a finite Levi module $\eta$,
\[
 \operatorname{Hom}_{\operatorname{GL}_r(k_w)}
 (\tau,\operatorname{Ind}_{P(k_w)}^{\operatorname{GL}_r(k_w)}\eta)
 \simeq\operatorname{Hom}_{M(k_w)}(\tau_{U(k_w)},\eta)=0.
\]
The last equality is finite-group cuspidality. Hence the two local components are supercuspidal; the Eisenstein constituents, including the noncuspidal discrete constituents, are excluded by proper parabolic support at either supercuspidal place (\cite{f1:MW}). Every good constituent is therefore cuspidal.

The rank $r=3^{\lceil\log_3(x^5)\rceil}$ is odd. Each group is the unitary group of a global Hermitian form, and the two supercuspidal places are split, so its local Jacquet--Langlands transfer there is just the general linear representation. Harris and Labesse \cite[Theorem 2.2.2]{HarrisLabesse} therefore give a conjugate-self-dual \emph{cuspidal} weak base change $\Pi$ to $\operatorname{GL}_r(\mathbb A_E)$. Their theorem also identifies the base change at split places. Independently, the near-equivalence decomposition of Chen and Zou \cite[Theorem 2.1]{ChenZouAMF} attaches an elliptic parameter $\psi=\boxplus_a\Pi_a[d_a]$ to the constituent. This theorem applies to the odd unitary groups in question and does not require $\psi$ to be generic. Its weak transfer has the unramified components of the isobaric sum
\[
 \boxplus_a\ \boxplus_{j=0}^{d_a-1}\Pi_a|\det|^{(d_a-1)/2-j}.
\]
At almost every place these are the components of $\Pi$. Uniqueness of isobaric cuspidal support for general linear groups \cite[Theorem 4.4]{JacquetShalikaII} implies that the displayed sum has just one cuspidal summand, namely $\Pi$ itself. Thus $\psi=\Pi[1]$ is simple and generic. This argument does not use the ramified local description of nongeneric Arthur packets.

Apply the generic multiplicity formula for pure inner forms \cite[Theorem 2.6]{ChenZouAMF}. In the full component group convention of that theorem, a simple parameter has a single generator represented by the scalar $-1$. Its global Arthur sign character is trivial, since its defining products have no pairs of distinct summands. Its localization is the central scalar at each nonsplit place. By the compatibility with the Kottwitz isomorphism in the local packet parametrization (\cite[\S2.2, (2.5)]{ChenZouAMF}), its local character value on a packet member for $J$ is the sign of the local Hermitian pure inner form relative to the quasi-split form. At a split place the component group is trivial. The product of these signs is one because $J$ is a global Hermitian form (the local-global principle recalled in \cite[\S2]{ChenZouAMF}). The character condition of the generic multiplicity formula is therefore satisfied by every restricted tensor product of relevant local packet members. Each occurs with multiplicity one. Equivalently, in the convention with the invariant center divided out, the global component group of this parameter is trivial.

By this explicit real parameter and the real discrete-series packet parametrization, the discrete series $\delta_J$ of the specified sign assignment belongs to the localized packet on $J$ at each real place. Lemma~\ref{lem:finite-frames} identifies the finite local groups, levels, and residue groups for all $J$. The identifications can be made by isometries of the local Hermitian forms, so the local packets for the common parameter correspond under them. For any good constituent on one space, replace its real discrete series by the specified ones on another space, retaining its finite component. The resulting restricted tensor product is relevant everywhere, hence occurs once by the preceding character calculation. This operation is reversible. With $\mathcal P$ indexing the pairs of simple parameter and allowed finite component, we obtain
\[
 V_J\simeq\bigoplus_{(\psi,\pi_f)\in\mathcal P}
 \C e_{\delta_J}\otimes e_0\pi_f^{K_f},\qquad
 \dim V_J=\sum_{(\psi,\pi_f)\in\mathcal P}\dim(e_0\pi_f^{K_f}).
\]
Here $K_f$ is the level before the residue projector and $e_{\delta_J}$ spans the selected real line. The map between two summands is the identity on the finite factor and carries one selected real vector to the other. It intertwines both the common Hecke algebra and $H$. This is a spectral identification; it does not identify a theta operator, its integral image, or a norm on that image.
\end{proof}

Let $\mu_r$ be the mass of $W_m$ at maximal level, the sum of reciprocals of its finite class stabilizer orders. Lemma~\ref{lem:free-level} gives trivial stabilizers at the principal level. Each maximal-level class with stabilizer $\Gamma_c$ splits into $|H|/|\Gamma_c|$ classes, since $\Gamma_c$ acts freely on the finite level quotient. Peter--Weyl on each definite class gives $\mathfrak d$ vectors with the chosen real matrix coefficient. Consequently the dimension of the entire definite level space and that of its good part satisfy
\[
 \dim \mathscr H_{W_m}=\sum_c\frac{|H|}{|\Gamma_c|}\mathfrak d
   =|H|\mathfrak d\mu_r,\qquad D=\dim V_{W_m}\le |H|\mathfrak d\mu_r.
\] It also identifies determinants of operators acting by a scalar on each finite eigensystem, with multiplicities. A stable real test function comparing the sum over the entire discrete-series packet does not give this conclusion: it introduces the factor $\binom r{m/2}$, whereas Section~\ref{sec:upper-covolume} needs relative error of order $b^{-2}$.

\subsection{Real projections and the single-lift norm}\label{sec:real-edge-projection}
For an infinite place write $G=U(p,q)$ and $G'=U(p',q')$ for the two members of a fitted pair, and $\omega_1,\omega_2$ for their commuting actions on the oscillator representation. Let $\pi_\lambda$ denote the source discrete series, $e$ a unit vector in its selected minimal compact type and $d_\lambda$ its formal degree for the prescribed Haar. Put
\[
 E_\lambda=\int_G d_\lambda\overline{\langle e,\pi_\lambda(g)e\rangle}\,\omega_1(g)\,dg.
\]
For a compact source one uses the dimension in place of the formal degree. Schur orthogonality identifies this operator on a copy of $\pi_\lambda$ with the rank-one projection onto $\C e$, and on an inequivalent irreducible with zero. In the following local argument we use the integrable matrix-coefficient theorem for the actual large-gap parameters. We also need the joint harmonic assertion for the specified polynomial, not just the existence of some nonzero local theta correspondence.

For the real Hom space use the negative summands $\operatorname{Hom}(S_+,T_-)\oplus\operatorname{Hom}(S_-,T_+)$ of Section~\ref{f1:sec:common-model-proof} and the inverse determinant character of the vacuum in Theorem~\ref{hyp:cm-model}. The selected harmonic type must use this character as well as its polynomial weight.

\begin{proposition}[Positive real contraction]\label{astra:c6:positive-real}
Let $\pi$ be an integrable discrete series of a real unitary group $G$, let $\tau$ be its lowest compact type, and let $e\in\tau$ be a unit highest vector. Suppose a nonzero polynomial $P$ in the full signed pair model is highest of the same compact weight, and is killed by every mixed second derivative in two variables in the same opposite-space coordinate and of opposite signs for $G$. Then the real contraction
\[
 \int_G\overline{\langle e,\pi(g)e\rangle}\langle P,\omega_1(g)P\rangle\,dg
\]
is strictly positive. Only absolute integrability of the discrete-series coefficient is needed here, not convergence of the projected polynomial in the Schwartz topology.
\end{proposition}
\begin{proof}
The compact group $K_G$ preserves the indicated space of polynomials: its substitutions mix coordinates only inside the separate signature blocks. In particular every vector of the compact type generated by $P$ satisfies the same mixed derivative equations. Normalize $P$ temporarily in the Hilbert space and identify this compact type isometrically with $\tau$, by an intertwiner $J$ sending $e$ to $P/\|P\|$. Write
\[
 A(a)=\operatorname{pr}_{\tau}\pi(a)|_\tau,\qquad B(a)=J^*\omega_1(a)J.
\]
In the Cartan decomposition take $a$ in the positive diagonal boost chamber. The minimal compact type of a discrete series is Li positive (Sun \cite[\S7.5]{SunLiPos}); thus $A(a)$ is positive semidefinite. For the unitary group with compact center, apply this statement on its derived special unitary group: the central character has no effect on the boosts, and the restriction of the compact type is irreducible, since the omitted circle is central. The inner product on this type is unique up to scale.

For completeness, positivity of $B(a)$ follows directly in the common Fock model. Each boost on a positive and a negative coordinate, repeated independently over the opposite-space coordinates, acts on its two variables $X,Y$ by the exponential of $\pm(XY-\partial_X\partial_Y)$. These are the signed creation and annihilation operators of Theorem~\ref{hyp:cm-model}. For a boost of length $s$ the factorization is
\[
 e^{s(XY-\partial_X\partial_Y)}=
 e^{\tanh(s)XY}(\cosh s)^{-(X\partial_X+Y\partial_Y+1)}
 e^{-\tanh(s)\partial_X\partial_Y}.
\]
Indeed $[\partial_X\partial_Y,XY]=X\partial_X+Y\partial_Y+1$, and commuting this last operator with multiplication and differentiation gives twice multiplication and minus twice differentiation. Differentiation of the right side gives the indicated generator and its value at zero is the identity. This is an identity of matrix coefficients on polynomial vectors (the middle Gaussian factor also fixes the vacuum coefficient to $1/\cosh s$). The inverse boost replaces $s$ by $-s$. All the determinant characters of the full pair have value one on these boosts. Between two polynomials killed by the paired second derivatives, the right exponential acts as the identity and the left exponential can be removed by adjointness for the Fischer inner product. The remaining coefficient is that of the positive diagonal monomial operator in the middle. Taking the product over disjoint boost pairs gives a strictly positive quadratic form on every nonzero polynomial of the compact type. Hence $B(a)$ is positive definite. The compact case has no boosts and $A(1)=B(1)=1$.

Put $d_K=\dim\tau$. Compact Schur orthogonality, with probability Haar on $K_G$, gives
\[
 \int_{K_G^2}\!\overline{\langle e,\pi(k_1ak_2)e\rangle}
 \langle Je,\omega_1(k_1ak_2)Je\rangle\,dk_1dk_2
 =d_K^{-2}\operatorname{tr}(A(a)^*B(a)).
\]
For example, average first the rank-one projector of $\pi(k_2)e$, and then that of $\pi(k_1)^{-1}e$; both averages are $1/d_K$ times the identity. The trace is nonnegative, since $A$ and $B$ are positive, and is strictly positive in a neighborhood of $a=1$ by continuity. Integrate over the Cartan chamber with its positive Haar density. All these integrals are justified by the $L^1$ coefficient of $\pi$ and the bound $|\langle P,\omega_1(g)P\rangle|\leq\|P\|^2$. Restoring $\|P\|^2$ preserves strict positivity. No new scalar is inserted into the lift.
\end{proof}

\begin{proposition}[The single-descent highest polynomial]\label{astra:c6:descent-fit}
For the signed-minor realization of the native single-descent data at each infinite place, the highest polynomial has the lowest compact weight of the contragredient source parameter and the highest weight of the definite target parameter. It satisfies the mixed derivative equations of Proposition~\ref{astra:c6:positive-real}. In particular its real norm contraction is positive.
\end{proposition}
\begin{proof}
We give the weight check, retaining the original highest vector and its normalization. Write $t=t_0$, $n=r+t$, $p=k+j-1$, $q=m-j$ (so $p+q=r$), and suppress the infinite place. The native ordered parameter $\varsigma_i$ and stage weight $w_j$ are
\[
 w_j=\kappa+(j+\tfrac12)\Delta,\qquad
 \varsigma_i=\begin{cases}k/2-1-i,&i<k-1,\\
 \Delta/2-w_{i+2-k},&i\geq k-1.
 \end{cases}
\]
In the last expression the stage weights are defined for every nonnegative index, even when a boundary index lies just beyond the chain. This is the staircase in the native weight and row definitions \cite{sernau-grh}. Its two sides satisfy $\varsigma_i+w_j\geq\Delta/2$ for $i<p$ and $\varsigma_i+w_j\leq-\Delta/2$ for $i\geq p$; on the first block this uses $\kappa>0$ and $\Delta/2>k$. All these inequalities hold for the standing sufficiently large $x$.

Put $w=w_j$ and $T=(t-1)/2$. In the sign frame of the descent pair the positive and negative column counts, respectively, are
\begin{align*}
 c_h^+&=(\varsigma_{h-1}-\max(\varsigma_h,T-w)-1)_+,&&1\leq h\leq p,\\
 c_h^-&=(\min(\varsigma_{r-h-1},-w-T)-\varsigma_{r-h}-1)_+,&&1\leq h\leq q.
\end{align*}
These are precisely the column counts of the original descent pair; the positive and negative minors are the leading and trailing minors in the respective signature blocks. With target rows in descending parameter order and source columns in descending $\varsigma$ order, let $D_h^+$ use the first $h$ target rows and positive source columns and $D_h^-$ the last $h$ target rows and negative source columns (reverse both orders in the latter if using the native negative numbering). Thus the signed highest line is represented by
\[
 \prod_{h=1}^p(D_h^+)^{c_h^+}\prod_{h=1}^q(D_h^-)^{c_h^-}.
\]
The complementary minor convention for the negative columns absorbs the determinant twist of the target Weyl highest vector. We keep the scalar of the actual highest-vector embedding in this line; positivity does not require choosing it to be one. Empty products are one. Each determinant is a nonzero polynomial. Positive and negative minors occupy disjoint row sets and column sets. Consequently all mixed opposite-sign derivatives along a row or a column vanish. The raising operators within the compact blocks either act trivially or replace a selected row or column by another selected row or column, giving a determinant with a repeated row or column. This proves the highest-vector assertion once the weights are checked.

At a positive source index $i<p$ the sum of its degrees is $d_i^+=\varsigma_i+w-T-p+i$. At a negative source index $i\geq p$ it is $d_i^-=-w-T-\varsigma_i-(i-p+1)$. To obtain the first formula, telescope $\sum_{h=i+1}^p c_h^+$; the last maximum is $T-w$, and each earlier one is $\varsigma_h$. For the second telescope $\sum_{h=r-i}^q c_h^-$; the last minimum is $-w-T$, and each earlier one is $\varsigma_{r-h-1}$. The gap inequalities ensure the boundary terms are positive and the interior differences minus one are nonnegative.

The full pair acts on the source by the determinant power $w-n/2$, and on the target by $q$, in addition to the oscillator. By the vacuum law \eqref{f1:eq:fock-k-action}, the target vacuum weight is zero and the source vacuum weights are $w-n/2$ and $w+n/2$ on its positive and negative columns. The resulting source weights are therefore $w-n/2-d_i^+$ and $w+n/2+d_i^-$. They are the negatives of the original source's lowest compact weights: with $\rho_i=(r-1)/2-i$ and $\rho_{K,i}$ the half sum in the signature block, those weights are $\varsigma_i+\rho_i-2\rho_{K,i}$. Substitution of the two formulas for $d_i^\pm$ proves the equality. The dual ordering is used for the compact raising operators of the contragredient source.

The target parameter list is obtained by inserting $-w+T,-w+T-1,\ldots,-w-T$ between the two groups of $\varsigma_i$ and adding $q+w-r/2$ to the entire list. This follows also by taking the successive differences of the displayed column counts: the steps are the corresponding column counts plus one, with the middle block having zero column counts. Subtract the compact half sum $(n-1)/2-u$ at target index $u$. The result is exactly $d_i^+$ on the initial block, zero on the inserted block and $-d_i^-$ on the final block, as required. The source projection must thus use the dual parameter $-\varsigma$; using the automorphic parameter $\varsigma$ in the oscillator projection would not prove this assertion. The opposite-sign gaps in the source are at least $\Delta$, which dominates the integrability bound for rank $r$; the target is compact. Proposition~\ref{astra:c6:positive-real} proves the claimed strict positivity for this very polynomial. Complex conjugation gives the corresponding positive contraction in the conjugate data, and projection from the definite member uses compact Schur orthogonality.
\end{proof}

\begingroup
\subsection{The real joint harmonic and its two projectors}\label{c9:sec:local}
The following argument keeps the determinant twists, the highest line and the
original Haar measure.  The local assertions apply to every pair satisfying the
explicit matching equations below.  The passage from these equations to each
prescribed grid edge is stated separately.

\subsubsection{The coefficient, its normalization, and the required moments}
Let $G=U(p,q)$, $n=p+q$, and order coordinates by a regular
Harish--Chandra parameter $\lambda$.  Its entries lie in
$(n-1)/2+\mathbb Z$.  Let $\rho$ and $\rho_c$ be the half sums of
positive roots and positive compact roots in this order, and put
$\Lambda=\lambda+\rho-2\rho_c$, $w=\lambda+\rho$.
For an integral vector $\nu$ define
\[
 m_\nu(A)=\det(A)^{\min_i\nu_i}
       \prod_{a=\min_i\nu_i+1}^{\max_i\nu_i}
          \det(A_{\{i:\nu_i\ge a\}}).
\]
Empty minors are one.  In this formula only positive Hermitian matrices
or the compact highest-vector matrix coefficient are used, so the
negative determinant powers have nonzero denominators.

\begin{proposition}[The exact highest-line coefficient]\label{c9:coefficient}
Let $v$ be the unit highest vector of the lowest compact type
$\tau_\Lambda$ in the discrete series of parameter $\lambda$.
For $g=kz$, $k\in K=U(p)\times U(q)$ and $z>0$ in $G$,
\begin{equation}
 c_\lambda(kz)=\langle v,\pi_\lambda(kz)v\rangle
 =\dim(\tau_\Lambda)\int_K
   \frac{m_\Lambda(ku)\overline{m_\Lambda(u)}}
        {m_{-w}(u^*zu)}\,du,\qquad c_\lambda(1)=1.
\label{c9:eq:coefficient}
\end{equation}
Here $du$ is probability Haar on $K$.
\end{proposition}
\begin{proof}
Use the Borel case of cohomological induction with torus weight
$\lambda-\rho$.  Its good-range inequalities are
$\lambda_i-\lambda_j>0$ for positive roots $e_i-e_j$; its bottom
compact weight is $\Lambda$.  Apply the bottom-layer coefficient formula
of Sun \cite[Theorem 6.3 and (26)]{Sun07}.  In the triangular
decomposition $ux=n_udu_0$, $x^2=z$, its inducing and modulus
characters multiply to $d^{2w}$.  The terminal minors of
$uzu^*=n_ud^2n_u^*$ are products of the corresponding entries of
$d^2$.  Their threshold product is $m_{-w}(uzu^*)=d^{-2w}$.
Taking the highest-line entry and replacing $u$ by $u^{-1}$ gives
\eqref{c9:eq:coefficient}.  Compact Schur orthogonality gives
$\int_K|m_\Lambda(u)|^2du=1/\dim\tau_\Lambda$, fixing the scalar.
The compact central character descends because $\lambda-\rho$ is
integral; it contributes no factor on $z$.
\end{proof}

\begin{proposition}[Coefficient decay and Haar growth]\label{c9:coefficient-decay}
If $|\lambda_i-\lambda_j|\ge h$ whenever the coordinate signs differ,
then, for every integer $0\le a\le h$,
\begin{equation}
 |c_\lambda(g)|^2|\det a_g|^a\le1,\qquad
 |c_\lambda(g)|\le(2/\|g\|_{\mathrm{op}})^a,
\label{c9:eq:decay}
\end{equation}
where $a_g$ is the equal-sign block diagonal part of $g$.
Haar measure on $G$ has $\operatorname{vol}\{\|g\|_{\mathrm{op}}\le R\}
\le C_nR^{4n^2}$ for $R\ge1$.  In particular the coefficient has every
polynomial moment of order $A$ with $h>A+8n^2$.
\end{proposition}
\begin{proof}
First let $z>0$ in $G$; then $a_z=(z+z^{-1})/2>0$.
Put $v_0=w+a$.  At each integer threshold $t$ the set
$\{i:w_i<t\le (v_0)_i\}$ has only one coordinate sign, since
opposite-sign entries of $w$ differ by at least $h$.
Fischer's inequality for the two positive principal blocks, followed
by Jacobi's complementary-minor identity for $z^{-1}=JzJ$, gives
\[
 |\det_{v_0\ge t}a_z|
 \le |\det_{w\ge t}a_z|\,
      |\det_{w\ge t}z|\,|\det_{v_0<t}z|.
\]
Multiplication over the thresholds cancels the intermediate minors
and gives $|\det a_z|^a\le |m_{-w}(z)|^2$.
All canceled minors are positive.  Conjugation by $u\in K$ leaves
$|\det a_z|$ unchanged.  In \eqref{c9:eq:coefficient}, bound the
numerator by $(|m_\Lambda(ku)|^2+|m_\Lambda(u)|^2)/2$ and use
compact Schur orthogonality.  This proves the first inequality,
also for $g=kz$.  In Cartan coordinates the noncompact blocks have
singular values $e^{t_j},e^{-t_j}$ and the corresponding entries of
$a_g$ have modulus $\cosh t_j$ twice.  Hence
$|\det a_g|\ge(\|g\|_{\mathrm{op}}/2)^2$, proving the second.

For the Haar bound cover the operator-norm ball of radius $R$ in the
real space of complex $n$ by $n$ matrices by at most
$(1+2R^2)^{2n^2}$ balls of radius $R^{-1}$.  Intersect the balls with
$G$ and select a group element in every nonempty one.  If $g_1,g_2$
belong to one such ball then $\|g_1g_2^{-1}-1\|\le2$, since
$\|g_2^{-1}\|=\|g_2\|\le R$.  Right invariance therefore bounds
each intersection by the measure of one fixed compact neighborhood
of the identity.  This proves the stated growth bound.  Sum
\eqref{c9:eq:decay} over dyadic shells; the stronger displayed
inequality $h>A+8n^2$ leaves room to choose an integral exponent.
\end{proof}

\begin{lemma}[The minimal kernel in every unitary representation]\label{c9:minimal-kernel}
When $c_\lambda\in L^1(G)$ and $d_\lambda$ is the formal degree for
the chosen Haar measure, put $e_\lambda=d_\lambda\overline{c_\lambda}$.
Then $e_\lambda^*=e_\lambda$, $e_\lambda*e_\lambda=e_\lambda$, and
$e_\lambda*\delta_g*e_\lambda=c_\lambda(g)e_\lambda$ with the
convolution convention of $E_\lambda$ above. Consequently in any
unitary representation, $E_\lambda$ is the orthogonal projection
onto the selected highest line in each copy of $\pi_\lambda$.
There is also $\alpha_\lambda\in C_c^\infty(G)$ with
$\alpha_\lambda*e_\lambda=e_\lambda$.
\end{lemma}
\begin{proof}
The three convolution identities are Schur orthogonality applied
to the unit highest-vector coefficient, with one or two translates.
All products lie in $L^1$ by the assumed integrability. Applying
any integrated unitary representation preserves products and
adjoints. A vector in the range therefore has matrix coefficient
$c_\lambda$ times its squared norm. The cyclic unitary representation
is determined by this positive coefficient: the map between the
spans of its group translates preserves every Gram matrix. It
extends to the corresponding discrete series, and proves the
assertion without assuming beforehand that the original
representation has a discrete-series decomposition.

For the last assertion let $Q$ be the compact matrix-coefficient
measure selecting the chosen highest line in its multiplicity-one
lowest compact type, with the same convolution convention.
Compact Schur orthogonality gives $Q*e_\lambda=e_\lambda$ and
$Q*\beta*Q*e_\lambda=b_\beta e_\lambda$ for a smooth compactly
supported $\beta$. For a smooth approximate identity $\beta$,
$b_\beta\to1$; choose one with $b_\beta\ne0$ and put
$\alpha_\lambda=b_\beta^{-1}Q*\beta*Q$.
Compactness of $K$ makes this a compactly supported smooth
function, and the displayed identity proves the claim.
\end{proof}

\subsubsection{A quadratic Casimir recognizes the required highest line}

Let $G=U(p,q)$, $n=p+q$, and order its diagonal coordinates so that
the entries of a regular Harish--Chandra parameter $\lambda$ decrease.
They lie in $(n-1)/2+\mathbb Z$.  Let $\rho,\rho_c,\rho_n=\rho-\rho_c$
be the half sums of all positive, compact positive, and noncompact
positive roots in this order.  Put
\begin{equation}
 \Lambda=\lambda+\rho_n-\rho_c,\qquad
 \kappa_\lambda=\|\lambda\|^2-\|\rho\|^2.
\label{c9:eq:lowest}
\end{equation}
The trace-form Casimir is $\Omega=\sum_{a,b}E_{ab}E_{ba}$.
The coefficient $c_\lambda$ and kernel
$e_\lambda=d_\lambda\overline{c_\lambda}$ are exactly those of
Theorem~\ref{c9:coefficient}, with the original Haar measure.

We use the following precise classical representation-theoretic inputs.  The
finite-dimensional PRV extremal-component theorem says that
$\tau_{\operatorname{dom}_K(\mu+w_0\nu)}$ occurs in
$\tau_\mu\otimes\tau_\nu$ for dominant compact weights $\mu,\nu$
\cite[Lemma~2.26]{PRV1967}.
The unitary minimal-type recognition theorem of Parthasarathy,
\cite[Theorem~1.1 and \S1.1.2, p.~168]{Parthasarathy2015},
says that an irreducible unitary representation
containing $\tau_\Lambda$ is the discrete series of parameter
$\lambda$ if none of the compact-dominant weights
$\Lambda-\alpha$, $\alpha$ a positive noncompact root, occurs.
The sharper formulation 1.1.2 only requires this exclusion in the
first Lie-algebra step from that compact type.
This theorem does not assume a prescribed full infinitesimal
character.  We apply it below after proving the exclusions from
the quadratic Casimir alone.  For arbitrary unitary multiplicities
we use the direct-integral decomposition of a separable unitary
representation into irreducible representations
\cite[Theorem~1.2]{Mautner1950}.  The groups $U(p,q)$
are of type I by \cite[Theorem~1, p.~326]{Dixmier1957};
no uniqueness or Plancherel formula for that decomposition is used.
The spin weights below are taken on the compact spin cover when
necessary; the ordinary compact types and norm comparisons are unchanged.

\begin{lemma}[The forbidden neighbours have smaller Casimir]
\label{c9:lem:neighbours}
Suppose opposite-sign entries of $\lambda$ differ by more than
$2n+1$.  A unitary representation on which $\Omega$ acts by a real
scalar $\kappa\ge\kappa_\lambda$ contains no compact type of dominant
highest weight $\Lambda-\alpha$, where $\alpha$ is a positive
noncompact root.
\end{lemma}
\begin{proof}
We include the inequality and its sorting step.  The spin module
$S$ of the even-dimensional real space $\mathfrak p$ has weights
$\rho_n-\sum_{\beta\in A}\beta$, $A\subset P_n$.
Its highest weight $\rho_n$ is compact dominant: between two
successive coordinates of one sign, the change of $\rho$ is at
least the change of $\rho_c$.  Thus $S$ contains $\tau_{\rho_n}$.
The full spin module is self-dual, so it also contains
$\tau_{-w_0\rho_n}$, whose lowest weight is $-\rho_n$.
Consequently, if $\tau_\mu$ occurs in the representation, the PRV
component
\begin{equation}
       \tau_\nu\subset\tau_\mu\otimes S,\qquad
       \nu=\operatorname{dom}_K(\mu-\rho_n),
\label{c9:eq:spin-component}
\end{equation}
occurs in its tensor product with $S$.

For clarity, the Dirac inequality used here depends only on
$\Omega$.  With an orthonormal real basis $X_i$ of $\mathfrak p$
and Clifford operators satisfying
$c(X)c(Y)+c(Y)c(X)=-2(X,Y)$, put
$D=\sum_i d\pi(X_i)\otimes c(X_i)$.
The two factors in each summand are skew adjoint and commute,
so $D$ is symmetric on the smooth compact-finite vectors.
Expansion of its square, using the Clifford anticommutators
and $[X_i,X_j]\in\mathfrak k$, gives
\begin{equation}
 D^2=-\Omega\otimes1+\Omega_{K,\mathrm{diag}}
                    +\|\rho_c\|^2-\|\rho\|^2.
\label{c9:eq:dirac-square}
\end{equation}
Here the mixed terms are the diagonal compact action, and the
remaining scalar is the difference of the two half-root squares;
equivalently it is obtained by grouping the root pairs
$\{\beta,-\beta\}$ in the Clifford expansion.  This fixes the
trace-form convention, including the compact centre.  On the
compact type of highest weight $\nu$,
$\Omega_K$ acts by $\|\nu+\rho_c\|^2-\|\rho_c\|^2$.
Taking the inner product with a smooth vector and using
$\langle D^2v,v\rangle=\|Dv\|^2\ge0$ yields
\begin{equation}
              \kappa\le\|\nu+\rho_c\|^2-\|\rho\|^2.
\label{c9:eq:dirac-bound}
\end{equation}

Now let $\alpha=e_a-e_b$, where $\lambda_a>\lambda_b$ and
the signs at $a,b$ differ, and put $\mu=\Lambda-\alpha$.
The vector $\delta=\lambda-\rho_c$ is weakly decreasing within
each sign block, and all its differences in one block are integers.
Sorting $\delta-e_a+e_b$ within those blocks has an exact simple
description.  The decreased entry moves to the last coordinate
$a'$ of the plateau of $\delta_a$; the increased entry moves to
the first coordinate $b'$ of the plateau of $\delta_b$.
Entries at the next integer value may tie, which does not change
the resulting vector.  Hence
\[
 \nu=\delta-e_{a'}+e_{b'},\qquad
 \nu+\rho_c=\lambda-e_{a'}+e_{b'}.
\]
Within a plateau, differences of $\lambda$ are differences of
$\rho_c$.  In particular
$\lambda_{a'}\ge\lambda_a-n$ and
$\lambda_{b'}\le\lambda_b+n$.  Therefore
\[
 \|\nu+\rho_c\|^2
 =\|\lambda\|^2-2(\lambda_{a'}-\lambda_{b'})+2
 <\|\lambda\|^2,
\]
by the assumed opposite-sign gap.  This contradicts
\eqref{c9:eq:dirac-bound} and $\kappa\ge\kappa_\lambda$.
No other central eigenvalue has been used.
\end{proof}

\begin{lemma}[Highest-line rigidity with arbitrary multiplicities]
\label{c9:lem:rigidity}
Let $\pi$ be a strongly continuous unitary representation of $G$
on a Hilbert space, and let $v$ be a smooth compact-highest vector
of weight $\Lambda$.  Suppose
$\Omega v=\kappa_\lambda v$ and the gap of the preceding lemma holds.
Then
\begin{equation}
        \langle v,\pi(g)v\rangle=\|v\|^2c_\lambda(g),
        \qquad \pi(e_\lambda)v=v.
\label{c9:eq:rigidity}
\end{equation}
The same conclusion is valid for $v=0$.
\end{lemma}
\begin{proof}
Restrict to the closed cyclic space generated by $v$; it is
separable because $G$ is second countable.  Decompose this unitary
representation into irreducible unitary representations with their
possibly arbitrary multiplicity spaces.  Compact projection and
the compact highest equations are decomposable bounded identities,
so almost every nonzero component of $v$ is highest of weight
$\Lambda$.

The Casimir equation also passes to those components without
presuming admissibility of the whole representation.  For
$f\in C_c^\infty(G)$ its integrated form is
$\pi(\Omega f)v=\kappa_\lambda\pi(f)v$.
Both operators are bounded and decomposable.  Apply this to a
countable dense test family.  In each fibre the vectors $w$
satisfying all these test identities form a closed invariant
subspace: closedness follows because the integrated operators
are bounded, and invariance follows from centrality of $\Omega$
by conjugating the test function.  If the component of $v$ is
nonzero, irreducibility makes this subspace the entire fibre.
Differentiating a compact smooth convolution then shows that
$\Omega$ acts by $\kappa_\lambda$ on its G\aa rding space.
Compact projection preserves smoothness, so the same scalar
identity holds on the smooth compact types used in the Dirac
inequality.  Thus no scalar full infinitesimal character, or
admissibility of the original cyclic representation, has been
assumed here.
Lemma~\ref{c9:lem:neighbours} therefore excludes every forbidden
neighbour in that fibre.  Parthasarathy's theorem identifies it
with the discrete series of parameter $\lambda$.
For $U(p,q)$ this follows by restriction to $SU(p,q)$ and
restoration of the compact central character fixed by $\Lambda$;
the finite central quotient descends because $\Lambda$ is an
integral weight.  More explicitly, the trace-form Casimir splits
into the $SU(p,q)$ Casimir and the square of the scalar central
weight divided by $n$.  The latter scalar is fixed by
$\sum_i\Lambda_i=\sum_i\lambda_i$ in every relevant fibre.
Subtracting it preserves the Casimir comparison.  Restriction
of an irreducible representation to $SU(p,q)$ is irreducible
here: the remaining central circle acts by scalars and together
they cover $U(p,q)$.  In the compact case ordinary compact
highest-weight theory gives the same conclusion directly.

The closed cyclic representation is thus made of copies of this
one discrete series.  Its lowest compact type has multiplicity
one in each copy.  Consequently $v=v_\Lambda\otimes u$ in its
isotypic realization, with $v_\Lambda$ the normalized highest
vector.  This proves the coefficient identity.  The retained
minimal-kernel identity, with its exact formal degree, says that
$\pi(e_\lambda)$ projects to this highest line in every copy.
It therefore fixes $v$.  This argument allows arbitrary
multiplicities and does not infer a full infinitesimal character
from its quadratic part.
\end{proof}

\subsubsection{The finite polynomial construction}

We record the construction so that no local correspondence assertion
is hidden in the choice of a joint harmonic.  Let $R,C$ be row and
column sets of sizes $n,n'$, with signs $\epsilon_r,\epsilon'_c$.
The oscillator pair has sign $\varsigma\in\{1,-1\}$ and integral
diagonal shifts $\gamma,\gamma'\in\mathbb Z$.
The regular doubled parameters satisfy
$l_r\equiv n-1\pmod2$ and $l'_c\equiv n'-1\pmod2$.
Consequently the centred parameters below have the parity of
$n-n'-1$, all relative lowest weights are integral, and the
integer counts used in the construction have their stated parity.
Put
\begin{equation}
 \eta_{rc}=\varsigma\epsilon_r\epsilon'_c,\quad
 \alpha_r=l_r-2\gamma+n',\quad
 \beta_c=l'_c-2\gamma'+n,
 \qquad l=2\lambda,\quad l'=2\lambda'.
\label{c9:eq:matching-data}
\end{equation}
A match is the partial bijection characterized by
\[
 \alpha_r=-\beta_c,\qquad
 \eta_{rc}\alpha_r>|n-n'|.
\]
Every remaining row has $|\alpha_r|<n-n'$ and every remaining
column has $|\beta_c|<n'-n$.  The regularity of $l,l'$ makes
partners unique.  We assume the matching gap
$500(n+n')^3$ for both parameters.

Write $v_r=\gamma-\#\{c:\eta_{rc}=-1\}$ for the row vacuum
weight, and $R_r=\Lambda_r-v_r$ for its relative lowest weight.
Use primes for the analogous column quantities, with the
exchanged pair of sign $-\varsigma$.

\begin{lemma}[The layers produce the actual joint-harmonic predicate]
\label{c9:lem:minors}
For these matching parameters there is a nonzero polynomial
which is compact-highest of weight $\Lambda$ in the rows and
$\Lambda'$ in the columns, and which contains no monomial using
opposite-sign rows in one column or opposite-sign columns in
one row.  Every prescribed joint harmonic satisfying these weight and mixed-derivative equations is covered by the projector theorem below.
\end{lemma}
\begin{proof}
Here are the finite counts needed for the construction.  Expanding
the two half-root sums and the vacuum weight gives
\begin{equation}
 2R_r=\alpha_r+
       \sum_j\epsilon_r\epsilon_j\operatorname{sgn}(\alpha_j-\alpha_r)
       -\sum_c\eta_{rc}.
\label{c9:eq:relative-weight}
\end{equation}
For a matched pair $(r,c)$ this formula and its column version
give $R_r=-R'_c$.  To verify the cancellation explicitly, pair
each matched $j,d$ in the two sums and use
\[
 \operatorname{sgn}(a)\operatorname{sgn}(b)
          \operatorname{sgn}(b-a)+\operatorname{sgn}(b)
 =\operatorname{sgn}(a)+\operatorname{sgn}(b-a)
 \quad(a,b\ne0).
\]
The signs of the matched variables are the signs of their
centred parameters.  Each unmatched term is zero: its centred
parameter lies strictly between $-|n-n'|$ and $|n-n'|$, whereas
the parameter of the fixed matched pair lies outside this
interval.

We also need that $R_r$ has the sign of a matched variable, or
is zero, and that an unmatched row has $R_r=0$.  The following
count proves both assertions.  Fix $s\in\{1,-1\}$ with
$s\alpha_r>n'-n$, and let
\[
  u_j=\frac{s\alpha_j+n-n'-1}{2}\in\mathbb Z,\qquad
  S=\{j:0\le u_j\le u_r\}.
\]
The integrality follows from the parameter parity.  The $u_j$
are distinct and $u_r\ge0$, so $\#S\le u_r+1$.
For matched $j,c$ compare
\[
 F_j=s\epsilon_r\epsilon_j\operatorname{sgn}(\alpha_j-\alpha_r)
                      +2\,1_S(j)-1,\qquad
 G_c=s\eta_{rc}-1.
\]
One has $G_c\le F_j$.  Indeed a change between the signs of
$s\alpha_j$ and $s(\alpha_j-\alpha_r)$ can only occur when
$0<s\alpha_j\le s\alpha_r$; in that case $j\in S$ and the
added two covers the change.  In the other cases the two sign
terms agree.  For a free row, either $j\in S$ and $F_j\ge0$,
or $u_j>u_r$.  In the latter case its parameter differs from
$\alpha_r$ by less than $2n$; the opposite-sign gap forces
$\epsilon_j=\epsilon_r$, and $F_j=0$.
Every free column has $G_c\le0$.  Summing over the partial
bijection, then using \eqref{c9:eq:relative-weight}, gives
\[
       2sR_r\ge2u_r+1-2\#S\ge-1.
\]
It is an even integer, hence $sR_r\ge0$.  On a matched row
take $s=\eta_{rc}$.  On an unmatched row both choices of $s$
are permitted, giving $R_r=0$.

For a matched pair assign the height $h_{rc}=|R_r|=|R'_c|$;
assign height zero to all other pairs.  For each positive
integer $a$ and each pair of row and column signs, take all
matched pairs of that sign pair with $h_{rc}\ge a$.
They give equally sized sets of distinct rows and columns.
Let $D_a$ be the determinant of the corresponding generic
submatrix, and take the product of all these determinants.
Only finitely many factors are nonempty.  Every factor is a
nonzero generic minor, so their product $\Phi$ is nonzero.

The row sets in a sign quadrant are nested highest-weight
sets in the appropriate direction.  To see this, if $R_r>0$,
a row of the same sign with larger $l$ has relative weight
at least $R_r$, by compact dominance of $\Lambda$ and the
constant vacuum weight on that sign block.  It is matched
to a column of the same sign as the partner of $r$.
If $R_r<0$, use a row further out in the opposite direction;
its relative weight is at most $R_r$.  The same argument
applies to columns since the relative weights on a match
are opposite.

A compact raising operator is the difference of the two
polarizations $\sum_c X_{ac}\partial_{bc}$ on positive variables
and $\sum_c X_{bc}\partial_{ac}$ on negative variables.
On a factor containing the differentiated row, the replacement
row is already present by this nesting; its determinant is
zero.  On a factor without that row, the derivative is zero.
Thus every compact raising operator kills $\Phi$.
The diagonal operator counts each row with sign $\eta_{rc}$
once at every level up to $|R_r|$.  Together with its vacuum
weight this gives exactly $\Lambda_r$.  The column calculation
is identical, with sign $-\eta_{rc}$, and gives $\Lambda'_c$.
Finally, a row can appear only in the quadrant of its unique
partner, so no monomial uses opposite-sign columns in that
row; the column assertion follows in the same way.

This constructs a nonzero polynomial with the stated equations. Every polynomial satisfying those equations,
not merely the displayed product of minors, has the highest
weights needed below.  No normalization or uniqueness of
that polynomial is being inferred.
\end{proof}

\subsubsection{The two centred Casimirs}

For each variable put $(x_{rc},d_{rc})=(X_{rc},\partial_{rc})$
when $\eta_{rc}=1$, and
$(x_{rc},d_{rc})=(-\partial_{rc},X_{rc})$ when $\eta_{rc}=-1$.
Thus $[d_{rc},x_{ab}]=\delta_{ra}\delta_{cb}$ and all $x$'s
and all $d$'s commute.  The actual derived oscillator actions
have row matrix units
\[
 \rho(E_{ab})=
  \begin{cases}1&\epsilon_a=\epsilon_b,\\
                \varsigma&\epsilon_a\ne\epsilon_b
  \end{cases}
       \sum_c x_{ac}d_{bc}+\gamma\delta_{ab}
\]
and column matrix units
\[
 \rho'(E_{cd})=-
  \begin{cases}1&\epsilon'_c=\epsilon'_d,\\
                \varsigma&\epsilon'_c\ne\epsilon'_d
  \end{cases}
       \sum_r d_{rc}x_{rd}+\gamma'\delta_{cd}.
\]
These are differentiation of the prescribed Gaussian oscillator
model; the determinant twists supply the displayed scalar shifts.
Set $w=\gamma-n'/2$ and $w'=\gamma'-n/2$.

\begin{lemma}[Exact centred Casimir transport]
\label{c9:lem:casimir}
On the polynomial space,
\begin{equation}
 \Omega'_{w'}-\Omega_w=\frac{nn'(n-n')}{4}\,1,
 \quad
 \Omega_w=\sum_{a,b}(\rho(E_{ab})-w\delta_{ab})
                         (\rho(E_{ba})-w\delta_{ba}).
\label{c9:eq:casimir-operator}
\end{equation}
For matching parameters the spectral values have precisely the
same difference:
\begin{equation}
 \begin{split}
 &\sum_c(\lambda'_c-w')^2-\frac{n'(n'^2-1)}{12}\\
 &\quad=\sum_r(\lambda_r-w)^2-\frac{n(n^2-1)}{12}
                       +\frac{nn'(n-n')}{4}.
 \end{split}
\label{c9:eq:casimir-values}
\end{equation}
\end{lemma}
\begin{proof}
Put
$D_2=\sum_{r,c}x_{rc}d_{rc}$ and
$D_4=\sum_{a,b,c,d}x_{ac}x_{bd}d_{bc}d_{ad}$.
The two off-diagonal sign factors cancel in each Casimir
product.  Moving one $d$ past one $x$ gives
\[
 \Omega_w=D_4+(n+n')D_2+\frac{nn'^2}{4},\qquad
 \Omega'_{w'}=D_4+(n+n')D_2+\frac{n^2n'}4.
\]
For example, in the row expression the normal-ordering
commutator contributes $nD_2$, and the two diagonal shifts
contribute $n'D_2$; the diagonal constants contribute $nn'^2/4$.
Interchanging rows and columns gives the other formula.
This proves \eqref{c9:eq:casimir-operator}.

All coordinates on the smaller side are matched, so their
centred squares cancel.  On the larger side the unmatched
doubled parameters are distinct, have the parity of
$|n-n'|-1$, and have modulus smaller than $|n-n'|$.
Their number is $|n-n'|$, so they are exactly
$1-|n-n'|,3-|n-n'|,\ldots,|n-n'|-1$.
Their squared sum is
$|n-n'|((n-n')^2-1)/3$.
Divide by four and subtract the two half-root squared norms,
$n(n^2-1)/12$ and $n'(n'^2-1)/12$.
The identity
$n^3-n'^3-(n-n')^3=3nn'(n-n')$
gives \eqref{c9:eq:casimir-values}, with the stated sign
also when $n<n'$.
\end{proof}

\subsubsection{Banach moments and the local projector}
\label{c9:subsec:banach}

The original oscillator space is the Banach space with the
$L^1$ reproducing-profile norm.  We retain that space for every
Bochner integral.  Its positive Fock pairing embeds it
continuously and injectively into its Hilbert completion.
This completion is used only to apply unitary recognition;
equality returns to the original space by injectivity.

\begin{lemma}[The actual oscillator moment is paid]
\label{c9:local-moments}
Let $d=nn'$ be the number of Fock variables.  For either real
group action on the prescribed Banach space,
$\|\pi(g)\|_{\rm op}\le C_d\|g\|_{\rm op}^{d}$.
For matching parameters,
\begin{equation}
 \int_G |e_\lambda(g)|\|g\|_{\rm op}^{d}\,dg<\infty,
 \qquad
 \int_{G'} |e_{\lambda'}(g')|\|g'\|_{\rm op}^{d}\,dg'<\infty.
\label{c9:eq:moment}
\end{equation}
These moments also hold for the conjugate kernels.
\end{lemma}
\begin{proof}
This growth bound is a model calculation, not a bound on a
theta integral.  In the Gaussian realization, the profile is
$F_v(z)=\langle\rho(z)v_0,v\rangle$ and its $L^1$ norm defines
the Banach norm.  The reproducing integral expresses $v$ as
an integral of $F_v(z)\rho(z)v_0$, with a fixed model constant.
Covariance bounds the norm of $\pi(g)$ by a fixed multiple
of the $L^1$ norm of the Gaussian profile of $\pi(g)v_0$.
If $S$ is the corresponding real symplectic matrix on the
$2d$-dimensional phase space, Gaussian integration gives
a fixed multiple of
$\det((1+SS^t)/2)^{1/4}$.
Since $\|S\|\ge1$, this is at most a fixed multiple of
$\|S\|^d$.  On a row or column action,
$\|S\|\le\|g\|_{\rm op}$: it is the same matrix acting on
the copies indexed by the other coordinate, with Euclidean
unitary frame changes.  The determinant characters have
modulus one.  This proves the operator bound.
The same reproducing integral shows continuity into the
Hilbert norm, and its positive Fock pairing is nondegenerate.

Proposition~\ref{c9:coefficient-decay} gives decay with exponent
$500(n+n')^3$ for both coefficients.
The packing argument in Proposition~\ref{c9:coefficient-decay} has polynomial exponent at most $8n^2$ for $G$ and $8n'^2$ for $G'$.
Since
\[
 500(n+n')^3-d>8\max(n^2,n'^2),
\]
geometric shell summation proves \eqref{c9:eq:moment}.
The formal degree is a fixed finite factor.
Negating a parameter conjugates its kernel and does not
change these estimates.
\end{proof}

\begin{theorem}[The precise local identity needed by the arrows]
\label{c9:local-projectors}
Let $\Phi$ be any joint-harmonic choice for matching parameters
of an oscillator pair.  In the original Banach space put
$P=\pi(e_\lambda)$ and $Q=\pi'(e_{\lambda'})$.  Then
\begin{equation}
                       QP\Phi=P\Phi,\qquad
                       PQ\Phi=Q\Phi.
\label{c9:eq:projectors}
\end{equation}
In particular $P\Phi=Q\Phi=PQ\Phi$.  The assertion does not
require prior nonvanishing of the common vector.
\end{theorem}
\begin{proof}
Lemma~\ref{c9:local-moments} defines $P,Q$ as bounded Bochner
operators and justifies moving one through the commuting
action of the other group.  Their images in the Hilbert
completion are the usual integrated unitary operators.
Lemma~\ref{c9:minimal-kernel} gives
$P\pi(g)P=c_\lambda(g)P$.  Its precise scope is the
$L^1(G)$ convolution identities
$e_\lambda^*=e_\lambda$, $e_\lambda*e_\lambda=e_\lambda$
and $e_\lambda*\delta_g*e_\lambda=c_\lambda(g)e_\lambda$,
with the same convolution orientation fixed above.  Thus the
identity holds in every strongly continuous unitary representation,
including the Hilbert completion here; it is not confined to an
already identified discrete-series summand.  By positivity, the cyclic
representation generated by a vector in the range of $P$
is a copy, or a multiple, of the discrete series of
parameter $\lambda$.  Therefore on polynomial vectors
\[
                    P\rho(\Omega)\Phi=\kappa_\lambda P\Phi.
\]
This does not require differentiating a Bochner integral:
pair with $Py$, which is a smooth discrete-series vector,
and move the symmetric Casimir across the Hilbert pairing.
The identity holds against every $y$.

Put $v=P\Phi$.  Commutation with the column group and its
polynomial derived action makes $v$ a smooth column-highest
vector of weight $\Lambda'$.  On a row-weight vector of
weight $\Lambda$, subtracting the centre changes $\Omega$ to
$\Omega-2w\sum_r\Lambda_r+nw^2$.
Since $\sum_r\Lambda_r=\sum_r\lambda_r$, the operator and
spectral identities of Lemma~\ref{c9:lem:casimir} transport
this eigenvalue to the column centred Casimir.
Restoring its centre, using
$\sum_c\Lambda'_c=\sum_c\lambda'_c$, gives
\[
                       \rho'(\Omega')v=\kappa_{\lambda'}v.
\]
Lemma~\ref{c9:lem:rigidity} now gives $Qv=v$ in the Hilbert
completion.  Both sides are in the original Banach space;
nondegeneracy of its positive pairing gives equality there.
Swapping the pair proves the other identity.
No assertion about all projected polynomials or Howe
generation has been used.
\end{proof}

\subsubsection{Block insertion with the actual parity corrections}
At one infinite place let $S$ be a finite stem of doubled parameters,
and let $C$ be a set of centres.  A centre $c$ has an integer value,
a length $d_c>0$, and a direction, up or down.  Put
\[
 [c,d_c]_2=\{2c+d_c-1,2c+d_c-3,\ldots,2c-d_c+1\},\quad
 E_B=S\cup\bigcup_{c\in B}[c,d_c]_2,
\]
for $B\subset C$, and $n_B=|S|+\sum_{c\in B}d_c$.
Assume all $d_c$ have the parity of $|S|$, the stem entries have
parity $|S|-1$, and each centre is separated from the stem and the
other blocks by
\begin{equation}
 |y-2c|\ge h+d_c.
\label{c9:eq:block-separation}
\end{equation}
The doubled parameter is $E_B-\ell_B$, where
$\ell_B=1$ if both $|S|$ and $|B|$ are odd and is zero otherwise.
The sign of its coordinate with unlowered entry $y$ is
\begin{equation}
 \sigma(-1)^{N_B(y)},\qquad
 N_B(y)=\#\{c\in C\setminus B:
       c\text{ down and }y<2c,\text{ or }c\text{ up and }y>2c\},
\label{c9:eq:block-signs}
\end{equation}
where $\sigma$ is a common sign.

\begin{proposition}[The block rule]\label{c9:block-rule}
Let $c\notin B$ and $B'=B\cup\{c\}$, with ranks $n,n'$.  If
$h\ge500(n+n')^3$, the local matching conditions
\eqref{c9:eq:matching-data} hold for the following automorphic
parameters and character weights:
\begin{equation}
\begin{array}{c|c|c|c}
 &\text{parameters}&\gamma&\gamma'\\ \hline
 c\text{ down}&(l_B,l_{B'})&c+\lfloor n/2\rfloor&c+\lfloor n'/2\rfloor\\
 c\text{ up}&(-l_B,-l_{B'})&-c+\lceil n/2\rceil&-c+\lceil n'/2\rceil.
\end{array}
\label{c9:eq:block-weights}
\end{equation}
For these rows the oscillator has target parameter $l_{B'}$ and
contragredient source parameter $-l_B$, or their simultaneous negatives,
with its actual determinant shifts.
\end{proposition}
\begin{proof}
The sets in $E_B$ are disjoint by \eqref{c9:eq:block-separation}.
Moreover $n'=n+d_c$, $\ell_B=n'\bmod2$ and
$\ell_{B'}=n\bmod2$.  In the down case the two shifted lists are
\[
 l_B-2\gamma'+n'=E_B-2c,
 \qquad l_{B'}-2\gamma+n=E_{B'}-2c.
\]
Thus the second is the first together with
$d_c-1,d_c-3,\ldots,1-d_c$.  Common entries have modulus greater
than $d_c$.  Removing $c$ from the count in
\eqref{c9:eq:block-signs} reverses a sign exactly below $2c$,
which is precisely the negative shifted-entry case.  For an up
centre negate both lists; replacing floors by ceilings gives
$-E_B+2c$ and $-E_{B'}+2c$.  A sign changes exactly for $y>2c$,
again precisely on negative shifted entries.

Within an inserted block the signs are constant, since another
centre cannot lie inside it.  If two stem or block entries have
opposite signs, one missing centre lies between them; separation
from that centre bounds their distance below by the required gap.
Distinctness and the rank parity follow directly from the disjoint
lists and $\ell_B$.  Finally the full standard pair has row shift
$\gamma$ and column shift $n'-\gamma'$, with target rows and source
columns.  Its centred row entries are $l_{B'}-2\gamma+n$ and its
centred column entries are the negatives of $l_B-2\gamma'+n'$.
The preceding sign rule is therefore exactly the matching rule
\eqref{c9:eq:matching-data}, including the source contragredient.
\end{proof}

\begin{proposition}[The parameters on both grids and the triangles]\label{c9:grid-matching}
All oriented edges of the two prescribed grids and their triangular
intervals satisfy Proposition~\ref{c9:block-rule}.  The same joint
harmonic and real pair characters therefore satisfy
Theorem~\ref{c9:local-projectors}; reversing an edge uses the swapped
pair and conjugate parameter.
\end{proposition}
\begin{proof}
Write $t=t_0$, and let $z=0,1$ distinguish the two grids.  The
stem has $r+z$ entries $2\varsigma_a+z$, $0\le a<r+z$.
There are up centres $w_l$ with length $t+z$, and down centres
$-w_l$ with length $t-z$, $1\le l\le m$.  At a node $(i,j)$ of
offset $o$, take the up indices $1,\ldots,i$ and down indices
$o+1,\ldots,o+j$.  The rank is
\[
 n_z(i,j)=r+z+i(t+z)+j(t-z).
\]
For $z=0$ subtract one from every doubled entry when $i+j$ is
odd; for $z=1$ no lowering is needed.  The second physical grid
uses the negative of this latter doubled list.  Every added block
has sign $+1$, and the base coordinate $a$ has sign
\begin{equation}
 (-1)^{o+u+\min((u-o)_+,j)},\qquad u=(a+1-k)_+.
\label{c9:eq:grid-signs}
\end{equation}

These are exactly \eqref{c9:eq:block-signs} with $\sigma=(-1)^o$.
For a base entry the down centres above it have indices less than
$u$ in zero-based numbering.  Removing the interval $[o,o+j)$
leaves $u-\min((u-o)_+,j)$ such centres; reduction modulo two
is the exponent in \eqref{c9:eq:grid-signs}.  No up centre lies
below a base entry.  An up block occurs only when $o=0$; every up
centre below it is already present, so its sign is positive.
For a down block the only missing down centres above it are
$1,\ldots,o$; the common factor $(-1)^o$ cancels them.
These observations cover the grids ($o=0$) and the triangles ($i=0$).

The stem inequalities proved in Proposition~\ref{astra:c6:descent-fit}
put it at least $\Delta/2$ from every down centre.  It lies below
every up centre, whose least value exceeds $\Delta$; consecutive
centres differ by $\Delta$.  Thus the doubled separation
\eqref{c9:eq:block-separation} holds with $h=\Delta-t-2$.
All ranks are at most $r+1+2m(t+1)$, and the standing size
conditions give
\begin{equation}
 500\bigl(2(r+1+2m(t+1))\bigr)^3<\Delta-t-2.
\label{c9:eq:grid-gap}
\end{equation}
Indeed the left side is $O(x^{33/2})$ whereas $\Delta\ge2x^{40}$.
The parity assumptions hold because $r,t$ are odd and the
$\varsigma_a$ are integers.  The up-step character at rank $n$
is $\lceil n/2\rceil-w_{i+1}$; the down-step character is
$\lfloor n/2\rfloor-w_{o+j+1}$.  In grid $z=1$ every rank is even,
so both roundings agree.  These are the determinant weights of
the full pair, hence \eqref{c9:eq:block-weights} applies.

For the remaining triangular edge, insert the first block of
$[o+1,o+j+1]$ into $[o+2,o+j+1]$.  The common sign factors of
the two interval presentations differ by $-1$.  First reverse the
sign of the smaller space, apply the down insertion just proved,
and then take the opposite pair.  At rank $n$ the character becomes
$n-(\lfloor n/2\rfloor-w_{o+1})$, and both parameter lists are
negated.  This is the actual left triangular pair.  Swapping its
two members proves the reverse orientation.  Thus no assertion
about a fitted edge has been inferred merely from its ranks.
\end{proof}

\subsubsection{Exact polynomial generation and compact smoothing}
Write $\mathcal P$ for the polynomial Fock space with Fischer inner
product $\langle X^a,X^b\rangle=\delta_{ab}a!$.
The joint harmonic space is multiplicity free for the two compact
groups: the compact type on one side determines the other, and their
joint highest space is one dimensional.  We use this precise form
of the harmonic correspondence, as in Howe \cite{HoweRemarks} and
Paul \cite[Theorem 2.2]{PaulFirstOccurrence}; it is invariant under
all determinant characters already included in the pair action.

\begin{lemma}[The Fischer induction]\label{c9:fischer-induction}
Let $\Phi$ be the joint harmonic of a matching pair.  A subspace
$D\subset\mathcal P$ equals $\mathcal P$ if it is stable under the
column Lie algebra, contains $\Phi$, and contains the following
row-action images:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $(\rho(E_{aa})-\Lambda_a)P$ for every $a,P$;
\item $\rho(E_{ba})P$ when $a,b$ have the same sign and $l_b<l_a$;
\item $\rho(X)P$ for every matrix $X$ and every row compact-highest
$P$ of weight $\nu$ for which $\nu-\Lambda$ lies outside the cone
spanned by the positive roots in the order of $l$.
\end{enumerate}
\end{lemma}
\begin{proof}
Induct on total degree.  If all lower degrees lie in $D$ but some
polynomial of degree at most $d$ does not, the Fischer orthogonal
complement of $D\cap\mathcal P_{\le d}$ in $\mathcal P_{\le d}$
contains a nonzero column compact-highest vector $Q$.  Compact
column operators preserve degree, their Fischer adjoints are the
opposite compact operators, and $D$ is stable under both; hence
that complement is indeed a compact module.  Taking adjoints in
(i) and (ii) makes $Q$ row highest of weight $\Lambda$.
The column contraction operators kill $Q$: their adjoints are
quadratic creation operators, modulo column actions and lower
degree terms, which lie in $D$ by stability and the induction
hypothesis.

We spell out the sign step needed for the row contractions.
For rows $a,b$ of the same sign put
$U^s_{ab}Q=\sum_{c:\eta_{bc}=s}X_{ac}\partial_{bc}Q$.
The compact raising equation says
$U^+_{ab}Q=U^-_{ba}Q$ in the appropriate order.
Fischer adjointness gives
\begin{equation}
 \langle U^{-s}_{ba}Q,U^s_{ab}Q\rangle
 =\sum_{\eta_{ac}=s,\,\eta_{ad}=-s}
   \langle\partial_{ac}\partial_{ad}Q,
           \partial_{bc}\partial_{bd}Q\rangle.
\label{c9:eq:polarization}
\end{equation}
For fixed $a$, sum over $b$ of its sign.  The sum is zero by
the column contraction equations.  Each term is nonnegative:
for $a=b$ it is a sum of squared norms.  For $l_b<l_a$ the
raising equation makes it the squared norm of one polarization.
In the opposite order the pairing is the complex conjugate of the
one with $a,b$ exchanged: move the two multiplication operators by
Fischer adjointness and commute derivatives in the distinct,
opposite-sign columns.  Thus it is the same nonnegative real number.
Thus every such pairing vanishes and the two equal raising
polarizations vanish separately.  On the diagonal put
$k=s(\Lambda_a-v_a)\ge0$.  The weight equation and
\eqref{c9:eq:polarization} give, with $R=U^{-s}_{aa}Q$,
\[
 \|R\|^2+k\sum_{\eta_{ac}=-s}\|\partial_{ac}Q\|^2=0.
\]
Consequently $R=0$; pairing $R$ with $Q$ then makes every
indicated derivative zero, including when $k=0$.

The weight count in Lemma~\ref{c9:lem:minors} shows that
$s(\Lambda_a-v_a)\ge0$ whenever
$s\alpha_a>n'-n$.  For $l_b\le l_a$, matching implies either
$-\alpha_b>n'-n$ or $\alpha_a>n'-n$.
To see the only potentially nontrivial case, if neither held,
then both entries would lie in the unmatched interval of the
larger column side; but all rows on the smaller side are matched.
If the row side is larger, the two failed inequalities are
inconsistent with $\alpha_b\le\alpha_a$.
Therefore a row contraction of weight $e_a-e_b$ with $l_b\le l_a$
vanishes: one of its two differentiated rows has no variables of
the required sign.  If the row contractions do not all vanish,
choose a nonzero $L_{ab}Q$ for which $l_b-l_a$ is least.
For a compact raising operator $E_{xz}$, the creation and
annihilation commutators give
\[
 \rho(E_{xz})L_{ab}Q
 =L_{ab}\rho(E_{xz})Q
       +\delta_{za}L_{xb}Q-\delta_{bx}L_{az}Q.
\]
The first term is zero since $Q$ is compact highest.  Each remaining
contraction has smaller $l_b-l_a$, so it is zero by the choice of
$a,b$.  Thus this very $L_{ab}Q$ is compact highest, of weight
$\Lambda+e_a-e_b$.  Its difference from $\Lambda$ is outside
the positive-root cone, since the other contractions have already
been shown to vanish.  Condition (iii), Fischer adjointness and
the lower-degree induction now apply as for the column
contractions and contradict $L_{ab}Q\ne0$.

Thus $Q$ is joint harmonic, row highest of weight $\Lambda$ and
column highest.  The multiplicity-free harmonic correspondence
makes $Q$ a scalar multiple of $\Phi$.  It belongs to $D$ and is
orthogonal to $D$, a contradiction.
\end{proof}

\begin{theorem}[Compact smoothing on the projected polynomial space]\label{c9:smoothing}
Let $P=\omega_1(e_\lambda)$ and let $\Phi$ be the prescribed joint
harmonic of a matching pair.  For every polynomial $F$ there is
$a\in C_c^\infty(G')$ such that
\begin{equation}
                  PF=\omega_2(a)P\Phi.
\label{c9:eq:smoothing}
\end{equation}
The function $a$ depends on the real pair and $F$, and is independent
of every finite adelic datum.
\end{theorem}
\begin{proof}
Let $D$ consist of the polynomials for which
\eqref{c9:eq:smoothing} holds.  Differentiation of a compactly
supported smooth test function proves column Lie algebra stability.
By Theorem~\ref{c9:local-projectors}, $v=P\Phi$ has the target
lowest compact type and coefficient $\|v\|^2c_{\lambda'}$.
The compact reproducer $\alpha_{\lambda'}$ of
Lemma~\ref{c9:minimal-kernel} fixes $v$, including when $v=0$.
Thus $\Phi\in D$.

The row diagonal and compact lowering images in
Lemma~\ref{c9:fischer-induction} lie in $\ker P$ by adjointness
against the source highest vector.  For the remaining condition,
the compact highest weights $\nu$ of $\pi_\lambda$ satisfy
$\nu-\Lambda$ in the positive-root cone.  This follows directly
from the Blattner formula \cite{HechtSchmid}: a nonzero partition
term writes $w(\nu+\rho_c)-(\lambda+\rho_n)$ as a sum of positive
noncompact roots, and
$\nu+\rho_c-w(\nu+\rho_c)$ is a sum of positive compact roots.
Adding gives the assertion.  Hence a compact-highest polynomial
of a weight outside that cone has no component in the entire
$\pi_\lambda$ isotypic subspace of the unitary row representation.
That isotypic subspace is invariant, so all of its row derivatives
are still killed by $P$.  All three image conditions hold, and
Lemma~\ref{c9:fischer-induction} gives $D=\mathcal P$.
The argument takes place at infinity and commutes with tensoring
an arbitrary fixed finite vector.  At several infinite places use
a finite sum of decomposable polynomials and the corresponding
finite sum of products of the test functions.
\end{proof}

\endgroup

We use the local correspondence in the form actually needed by the theta integral, rather than an assertion of convergence in the full Schwartz topology. In this paragraph a \emph{native fitted pair} means the pair with the signed parameters, determinant characters, joint harmonic and real convolution kernels of Sernau's construction \cite{sernau-grh}. This includes the single descents and the oriented edges of the two grids and their triangles. At the source the oscillator parameter is the negative of the automorphic parameter. We retain the finite datum when taking real convolutions.

\begin{proposition}[Local correspondence on the native fitted pairs]\label{hyp:real-harmonic}
For a native fitted pair and its prescribed joint harmonic $P_0$, the discrete-series projection of $P_0$ is nonzero. The theta lift with $P_0$ has the prescribed target type whenever it has the required finite level. The same assertions hold for the swapped pair with conjugate types. The projection and the theta integration can be composed in the weighted vacuum-coefficient space; convergence in the full Schwartz topology and an irreducibility assertion for the projected Hilbert space are not needed.
\end{proposition}
\begin{proof}
Proposition~\ref{c9:grid-matching} checks the parameter lists, determinant shifts,
sign changes and half-rank roundings on every grid and triangular edge.
For the single descents use the signed-minor calculation of
Proposition~\ref{astra:c6:descent-fit}.  Lemma~\ref{c9:lem:minors}
constructs the joint harmonic in the general case, and
Theorem~\ref{c9:local-projectors} proves that its source projection is
fixed by the target discrete-series kernel.  The monomial support in
Lemma~\ref{c9:lem:minors} gives the termwise mixed-derivative equations
of Proposition~\ref{astra:c6:positive-real}; they hold throughout
the compact span of the prescribed highest line.  That proposition
therefore makes this projection nonzero on every matching pair,
including the triangular edges.  Applying the same argument to the swapped
pair proves the reverse assertion with the conjugate types.

Lemma~\ref{c9:local-moments} defines the projections as bounded Bochner
operators in the $L^1$ vacuum-profile norm and proves the required weighted
moments.  The theta-functional and cusp estimates of
Lemmas~\ref{ss:theta-growth} and~\ref{ss:absolute-transpose} allow those
operators to pass through the theta integral.  The source projector fixes
the prescribed source form; the partner projector therefore fixes the
lift.  Together with the stipulated finite level, this is precisely its
target type.  These are identities for the actual pair action and the
chosen highest line; no change of their normalizing scalars has been made.
\end{proof}

\begin{lemma}[Polynomial convolution]\label{lem:polynomial-convolution}
For the pairs of Proposition~\ref{hyp:real-harmonic}, every polynomial Fock vector $P$ admits a compactly supported smooth function $a$ on $G'$ such that
\[
 E_\lambda P=\omega_2(a)E_\lambda P_0.
\]
The same $a$ works for all finite data in the theta lifts of the prescribed source type and real pair action.
\end{lemma}
\begin{proof}
This is Theorem~\ref{c9:smoothing}.  Its Fischer induction proves exact
polynomial generation; the compact matrix-coefficient convolution makes
the test function compactly supported and smooth.  The construction is
entirely at infinity, so the same function works for every finite datum.
\end{proof}

For the lift write $B_y(F)(h)=\int_{[G]}\theta(\omega(g,h)F)y(g)\,dg$, where $y$ has the dual source type. The source kernel fixes $y$. Changing variable $g\mapsto gx^{-1}$ in the quotient, integrating against the source kernel, and using its inverse-argument convention gives $B_y(F)=B_y(E_\lambda F)$. The weighted-norm estimate of the preceding proposition justifies Fubini; it does not require a Schwartz-valued projection. Moving the compactly supported target convolution through this continuous functional gives
\[
 B_y(P\otimes f)(h)=\int_{G'}a(x) B_y(P_0\otimes f)(hx)\,dx.
\]
Thus vanishing of the prescribed lift implies vanishing for every polynomial on this same real edge. Schur orthogonality gives
\begin{equation}\label{eq:real-edge-zeta}
 \int_G\langle P_0,\omega_1(g)P_0\rangle
          \overline{\langle e,\pi_\lambda(g)e\rangle}\,dg
 =d_\lambda^{-1}\|E_\lambda P_0\|^2>0.
\end{equation}
This proves the local-projection assertion for the pairs of Proposition~\ref{hyp:real-harmonic}. An application to given theta kernels must identify their real action and selected highest line with those of these pairs. In particular this result does not identify the finite cut measures or the global maps in the triangle and seesaw comparisons.

\begin{lemma}[Cuspidality of the good forms]\label{lem:good-cusp}
Every good form on a rank-$r$ source $W_j$ is cuspidal.
\end{lemma}
\begin{proof}
The first paragraph of the proof of Theorem~\ref{thm:equal-multiplicities}
shows that every good constituent is cuspidal: the primitive residue
type makes its local component supercuspidal at a chosen split place,
excluding proper parabolic support.  Hence every form in the good
space has all proper constant terms zero.
\end{proof}

For $1\le j\le m$, let $u_{j,\vartheta}:G_j\to F_{j,\vartheta}$ be the prescribed single theta lift with twist $\vartheta$, where $F_{j,\vartheta}$ is the space of forms on its definite target $V_j$. Its source rank is $r$ and its target rank is $n=r+t_0=6r$. Put
\begin{gather*}
 \mathfrak a_j=\upsilon_1^{r_-(W_j)},\qquad
 \mathfrak b_{j,\vartheta}=\mu_{j,\vartheta}\upsilon_1^{n/2},\\
 \Omega_{j,\vartheta}(g,h)
 =\mathfrak a_j(\det h)\mathfrak b_{j,\vartheta}(\det g)^{-1}
       \omega_W(\iota(g,h)),\qquad \iota(g,h)Y=hYg^{-1}.
\end{gather*}
Here $\mu_{j,\vartheta}$ is the prescribed norm-one stage character,
$r_-(W_j)$ is the negative signature count (locally at infinity in the
weight convention), and all characters retain their specified infinite
types. This is the full pair action of Sernau's construction \cite{sernau-grh}.
The source is the original principal-level form. On integral
determinants at a twist place, $\mathfrak b_{j,\vartheta}$ is the residue
character of the upper block; at a chosen place it is trivial on the
principal congruence group; elsewhere it is unramified. These same pair
characters enter the real projection, reverse arrows and final restriction. In the doubled source $W_j\oplus W_j^-$ the target has rank $6r>2r$. The target $V_j$ is definite. Theorem~\ref{astra:c3:global-norm} applies to the sharp finite datum (full column rank at a chosen split place), polynomial real vector and cuspidal good forms of Lemma~\ref{lem:good-cusp}; its coefficient is absolutely integrable by that theorem and the finite estimates below. In particular the rank-two period of Section~\ref{sec:exchange} does not enter this application. With the original full pair action and quotient measures the inner product is
\begin{align*}
 \langle u_{j,\vartheta}x,u_{j,\vartheta}y\rangle_{\rm Pet}
 &=\operatorname{vol}[U(V_j)]\int_{U(W_j)(\mathbb A_F)}
     \langle P_0\otimes\Psi,\Omega_{j,\vartheta}(g,1)(P_0\otimes\Psi)\rangle
     \langle x,R(g)y\rangle\,dg.
\end{align*}
Here the source coefficient on the original real line is the conjugate of the coefficient of the oscillator parameter, as in Proposition~\ref{astra:c6:descent-fit}. That proposition supplies the positive real factor without a separate local-projection assumption. The target is compact: equivariance of the lift on the compact span of the highest polynomial puts it in the prescribed compact representation, without a general local theta-partner theorem. The non-graph terms vanish by the split support calculation, rather than by an unverified identification of their stabilizer periods.

The finite normalization can be computed on the residue matrix cell. Write
\[
 f_{r,t_0}(q)=\prod_{a=1}^{r}(1-q^{-t_0-a}),\qquad
 c_Q=\operatorname{Nm}(Q)^{rt_0}\prod_{w\in Q}f_{r,t_0}(q_w).
\]
At each chosen or twist place the stabilizer of the $r$ ordered columns in $\operatorname{GL}_{r+t_0}(k_w)$ has index
\begin{equation}\label{eq:edge-column-index}
 \prod_{i=0}^{r-1}(q^{r+t_0}-q^i)
 =q^{(r+t_0)r}f_{r,t_0}(q).
\end{equation}
For the sharp block function at a chosen place the prescribed local mass, including the source level normalization, is $f_{r,t_0}(q)/|\operatorname{GL}_r(k_w)|$; at a twist place it is $q^{rt_0}f_{r,t_0}(q)$. To see the latter factor, a prescribed invertible $r\times r$ block and free $t_0\times r$ block give $|\operatorname{GL}_r(k_w)|q^{rt_0}$ matrices. The target level index is \eqref{eq:edge-column-index} divided by $|\operatorname{GL}_r(k_w)|$. Multiplying the count divided by $q^{(r+t_0)r}$ by this index gives $q^{rt_0}f_{r,t_0}(q)$. At chosen places the fixed block has mass $q^{-(r+t_0)r}$ before the same level conversion, giving the chosen-place factor. The sharpness assertion concerns the support of the matrix coefficient itself, not just this count.

\begingroup
\subsection{The local factors of the doubling integral}\label{o55:sec:doubling-factors}
\begingroup
We compute the finite local factors for framed Hermitian spaces $W,V$ of ranks $r,n$ in the common model. Their real signatures do not enter this calculation; it applies both to the single lifts $u_{j,\vartheta}$ and to the first triangular edges. Let $G_v=U(W)(F_v)$, and let $L_W=\prod_vL_{W,v}$ be the frame lattice, with stabilizer $K_v\subseteq G_v$ normalized by $\operatorname{vol}(K_v)=1$. The lattice of $\operatorname{Hom}(W,V)$ is $L=\operatorname{Hom}(L_W,L_V)$, scaled by the scalar $\alpha$ of Theorem~\ref{hyp:cm-model}. For $g\in G_v$ put $\iota(g)Y=Yg^{-1}$ and, for a finite vector $\Psi_v$,
\begin{equation}\label{o55:eq:local-coefficient}
 c_{\Psi_v}(g)=\langle\Psi_v,\omega_W(\iota(g))\Psi_v\rangle,\qquad
 R_{\Psi_v}=\int_{G_v}c_{\Psi_v}(g)\,R(g)\,dg ,
\end{equation}
where $R$ is right translation on $L^2([U(W)])$. These are the bare oscillator coefficients. The full pair coefficient multiplies $c_{\Psi_v}(g)$ by the inverse prescribed source determinant character; the target character is one at $(g,1)$. For the single lift this multiplier is $\mathfrak b_{j,\vartheta,v}(\det g)^{-1}$. For an $O$-lattice $M$ in $W_v$ put $J(M)=[L_{W,v}:L_{W,v}\cap M]$.

\paragraph{The source character.} For the native single lifts take $n=r+t_0$ and fix $j$. Let $Q$ be the twist places of $\vartheta$, and for $w\in Q$ let $\Psi_{\vartheta,w}(X)=\vartheta_w(\det A)\one_{\operatorname{GL}_r(\mathcal O_w)}(A)\one_{M_{t_0\times r}(\mathcal O_w)}(B)$ for $X=\binom{A}{B}$. We retain the native source space. On $K_w$ the character $\mathfrak b_{j,\vartheta}(\det g)$ equals $\vartheta_w(\det g)$ in these residue coordinates. At a chosen place its restriction to $K_w(1)$ is trivial. Thus the full coefficient, not the bare one, acts on the principal-level source. Equivalently one may move the entire inverse pair character into the source integrand when using the bare oscillator; the target factor must still be retained. One must not additionally twist a lift defined with the full pair kernel.

\begin{lemma}\label{o55:lem:vacuum-coefficient}
Let $v$ be a finite place. For $g\in G_v$,
\[
 |c_{V_{0,v}}(g)|=J(gL_{W,v})^{-n/2},\qquad c_{V_{0,v}}(k)=1\quad(k\in K_v),\qquad c_{V_{0,v}}(g^{-1})=\overline{c_{V_{0,v}}(g)}.
\]
\end{lemma}
\begin{proof}
Apply \eqref{f1:eq:model-characterization} to the element of $U(\operatorname{Hom}(W,V))(\mathbb A_F)$ that is $\iota(g)$ at $v$ and $1$ elsewhere. The local vacua at the other places are unit vectors fixed by the identity, so $c_{V_{0,v}}(g)=\overline{\Delta_f(\iota(g))}^{\,-1}$. By \eqref{eq:cm-saturation}, $|\Delta_f(k)|=\prod_wq_w^{s_w/2}=I_k^{1/2}$, where $I_k=\prod_wq_w^{s_w}$ and $s_w$ sums the negative parts of the elementary divisors of $k$ on $L$. On $L=\operatorname{Hom}(L_W,L_V)$ the map $\iota(g)$ is the transpose of $g^{-1}$ on each of the $n$ copies of the dual lattice of $L_{W,v}$. If $d_1,\dots,d_r$ are the elementary divisors of $g$ on $L_{W,v}$ at a place $w$, those of $\iota(g)$ are $-d_1,\dots,-d_r$, each with multiplicity $n$. Hence
\[
 I_{\iota(g)}=\prod_w q_w^{\,n\sum_{i}\max(0,d_{wi})}=[L_{W,v}:L_{W,v}\cap gL_{W,v}]^n=J(gL_{W,v})^n ,
\]
which gives the first formula. For $k\in K_v$ the element $\iota(k)$ preserves $L$, so Theorem~\ref{hyp:cm-model}(i) gives $\omega_W(\iota(k))V_{0,v}=V_{0,v}$. Finally $c(g^{-1})=\langle\omega_W(\iota(g))V_{0,v},V_{0,v}\rangle=\overline{c(g)}$ by unitarity.
\end{proof}

\begin{lemma}\label{o55:lem:lattice-count}
Let $\mathcal O$ be a complete discrete valuation ring with residue field of order $Q$, and $N_0\cong\mathcal O^r$. The number of $\mathcal O$-sublattices of $N_0$ of index $Q^a$ is at most $\binom{a+r-1}{r-1}Q^{(r-1)a}$, and so is the number of $\mathcal O$-lattices containing $N_0$ with index $Q^a$.
\end{lemma}
\begin{proof}
Each sublattice of finite index has exactly one basis in Hermite normal form: an upper triangular matrix with diagonal $\varpi^{e_1},\dots,\varpi^{e_r}$, $e_i\ge0$, whose entries in row $i$ to the right of the diagonal lie in a fixed set of representatives of $\mathcal O/\varpi^{e_i}$. The index is $Q^{\sum_ie_i}$. For fixed $(e_i)$ there are $\prod_iQ^{(r-i)e_i}\le Q^{(r-1)a}$ matrices, and there are $\binom{a+r-1}{r-1}$ tuples with $\sum_ie_i=a$. A lattice $M\supseteq N_0$ of index $Q^a$ corresponds to its dual $M^\vee\subseteq N_0^\vee$ for a perfect $\mathcal O$-bilinear pairing on $N_0$, of the same index, which reduces the second count to the first.
\end{proof}

\begin{proposition}\label{o55:prop:spherical-local}
Assume $n\ge4r$. Let $v$ be a finite place, put $q=q_v$, and let
\[
 \varepsilon_v=\begin{cases}(1-q^{-(n/2-r+1)})^{-2r}-1,&v\text{ split in }E,\\
 (1-q^{-2(n/2-2r+1)})^{-r}-1,&v\text{ inert in }E.\end{cases}
\]
Then $\int_{G_v\setminus K_v}|c_{V_{0,v}}(g)|\,dg\le\varepsilon_v$. Consequently, for every character $\lambda$ of $G_v$ of absolute value one that is trivial on $K_v$ and every unitary representation $R$ of $G_v$, the operator $R_v(\lambda)=\int_{G_v}c_{V_{0,v}}(g)\lambda(g)R(g)\,dg$ preserves the $K_v$-fixed vectors and satisfies there
\[
 \|R_v(\lambda)-1\|\le\varepsilon_v,\qquad R_v(\lambda)^*=R_v(\lambda).
\]
For $n=6r$ and every $r\ge1$, $\varepsilon_v\le\min\bigl(\tfrac12,\,4r\,q_v^{-(2r+1)}\bigr)$.
\end{proposition}
\begin{proof}
Since $|c|$ is right $K_v$-invariant and $\operatorname{vol}(K_v)=1$, Lemma~\ref{o55:lem:vacuum-coefficient} gives
\begin{equation}\label{o55:eq:orbit-sum}
 \int_{G_v\setminus K_v}|c_{V_{0,v}}(g)|\,dg=\sum_{M\in G_vL_{W,v},\,M\ne L_{W,v}}J(M)^{-n/2}.
\end{equation}
Write $L_0=L_{W,v}$.

\emph{Split place.} Let $v=w\bar w$. Then $G_v\cong\operatorname{GL}_r(E_w)$, the frame lattice is $L_{0,w}\oplus L_{0,\bar w}$ with $L_{0,\bar w}$ dual to $L_{0,w}$ (Lemma~\ref{lem:finite-frames}), and $gL_0=M_w\oplus M_w^\vee$ where $M_w=gL_{0,w}$ runs over all lattices of $E_w^r$. Since $L_{0,\bar w}\cap M_w^\vee=(L_{0,w}+M_w)^\vee$,
\[
 J(gL_0)=[L_{0,w}:L_{0,w}\cap M_w]\,[L_{0,w}+M_w:L_{0,w}]=q^{a+b}.
\]
Given $(a,b)$, the lattice $M_w$ is determined by the sublattice $N=L_{0,w}\cap M_w$ of index $q^a$ in $L_{0,w}$ and by $M_w\supseteq N$ of index $[M_w:N]=[L_{0,w}+M_w:L_{0,w}]=q^b$. Lemma~\ref{o55:lem:lattice-count} and Vandermonde's identity bound the number of $M_w$ with $J=q^k$ by
\[
 \sum_{a+b=k}\binom{a+r-1}{r-1}\binom{b+r-1}{r-1}q^{(r-1)k}=\binom{k+2r-1}{2r-1}q^{(r-1)k}.
\]
With $x=q^{-(n/2-r+1)}$, the sum \eqref{o55:eq:orbit-sum} is at most $\sum_{k\ge1}\binom{k+2r-1}{2r-1}x^k=(1-x)^{-2r}-1$.

\emph{Inert place.} Let $\mathcal O$ be the ring of integers of $E_w$, with residue field of order $Q=q^2$. Every $M\in G_vL_0$ is self-dual. Let $N=L_0\cap M$, of index $Q^k$ in $L_0$. Duality gives $[N^\#:L_0]=[L_0:N]$ and $M\subseteq N^\#$, and the covolumes of $M$ and $L_0$ agree, so $|M/N|=|L_0/N|=Q^k$ and $|N^\#/N|=Q^{2k}$. The submodules $L_0/N$ and $M/N$ of $N^\#/N$ meet in zero, so $M/N$ is a complement of $L_0/N$. The complements of a fixed submodule $A$ in a finite module $B$, if one exists, form a torsor under $\operatorname{Hom}_{\mathcal O}(B/A,A)$. Here $B/A=N^\#/L_0$ is a quotient of $N^\#\cong\mathcal O^r$, so it has at most $r$ cyclic factors $\mathcal O/\varpi^{c_i}$, and each contributes $|A[\varpi^{c_i}]|\le Q^k$. Hence there are at most $Q^{rk}$ complements, and Lemma~\ref{o55:lem:lattice-count} bounds the number of $M$ with $J(M)=Q^k$ by $\binom{k+r-1}{r-1}Q^{(2r-1)k}$. With $y=Q^{-(n/2-2r+1)}$, the sum \eqref{o55:eq:orbit-sum} is at most $(1-y)^{-r}-1$.

For the operator bound, $K_v$-invariance of $c\lambda$ on both sides shows that $R_v(\lambda)$ preserves the $K_v$-fixed vectors, and $\int_{K_v}c\lambda R\,dg$ acts there as the identity. Since $R(g)$ is unitary,
\[
 \|R_v(\lambda)-1\|\le\int_{G_v\setminus K_v}|c(g)|\,dg\le\varepsilon_v .
\]
Lemma~\ref{o55:lem:vacuum-coefficient} and $\lambda(g^{-1})=\overline{\lambda(g)}$ give $R_v(\lambda)^*=\int\overline{c\lambda(g)}R(g^{-1})\,dg=\int c\lambda(g^{-1})R(g^{-1})\,dg=R_v(\lambda)$ by unimodularity.

For $n=6r$ the split exponent is $2r+1$ and the inert exponent is $2(r+1)$. For $0\le x\le\frac18$ and $N\ge1$ the mean value theorem gives $(1-x)^{-N}-1\le Nx(1-x)^{-N-1}$. At a split place $x\le2^{-(2r+1)}$ and $(1-x)^{-(2r+1)}\le\exp(\tfrac87(2r+1)2^{-(2r+1)})\le e^{3/7}<2$, so $\varepsilon_v\le4r\,q^{-(2r+1)}\le2r\,4^{-r}\le\frac12$. At an inert place $y\le4^{-(r+1)}\le\frac1{16}$ and the same estimate gives $\varepsilon_v\le2r\,q^{-2(r+1)}\le\min(\frac12,4r\,q^{-(2r+1)})$.
\end{proof}

\begin{theorem}\label{o55:thm:spherical-global}
Let $n=6r$ with $r\ge1$, let $S$ be a finite set of finite places containing the chosen and twist places and every place at which the source forms are not fixed by $K_v$, and let $\mathcal G$ be a finite-dimensional space of forms on $U(W)$ fixed by $K_v$ for $v\notin S$ and stable under the unramified Hecke algebras at these places. For a character $\lambda=\prod_v\lambda_v$ of $U(W)(\mathbb A_{F,f})$ of absolute value one with $\lambda_v$ trivial on $K_v$ for $v\notin S$, the integral
\[
 \mathcal R^S(\lambda)=\int_{U(W)(\mathbb A_{F,f}^S)}\prod_{v\notin S}c_{V_{0,v}}(g_v)\lambda_v(g_v)\,R(g)\,dg
\]
converges absolutely and equals the limit of the finite products of the commuting operators $R_v(\lambda_v)$ of Proposition~\ref{o55:prop:spherical-local}. On $\mathcal G$ it is self-adjoint, and with $\eta_r=rf\,2^{2-2r}$, $f=[F:\Q]$, its spectrum lies in $[e^{-2\eta_r},e^{\eta_r}]$. In particular $\mathcal R^S(\lambda)$ is positive definite and invertible on $\mathcal G$, and
\[
 e^{-2\eta_r\dim\mathcal G}\le\det\bigl(\mathcal R^S(\lambda)|_{\mathcal G}\bigr)\le e^{\eta_r\dim\mathcal G},
\]
uniformly in $\lambda$, $S$ and $\mathcal G$.
\end{theorem}
\begin{proof}
The local coefficient $c_{V_{0,v}}$ equals one on $K_v$, so for a finite set $T$ of places outside $S$ the integral over $\prod_{v\in T}G_v\times\prod_{v\notin S\cup T}K_v$ of the absolute integrand is $\prod_{v\in T}\int_{G_v}|c_{V_{0,v}}|\le\prod_{v\in T}(1+\varepsilon_v)$. By Proposition~\ref{o55:prop:spherical-local}, $\varepsilon_v\le4r\,q_v^{-(2r+1)}$. Each rational prime $p$ has at most $f$ places of $F$ above it, each with $q_v\ge p$, and $\sum_pp^{-s}\le2^{1-s}$ for $s\ge3$. Hence
\[
 \sum_{v\notin S}\varepsilon_v\le4rf\sum_pp^{-(2r+1)}\le4rf\,2^{-2r}=\eta_r ,
\]
and monotone convergence gives absolute convergence of the global integral, with value the limit over $T$ of $\prod_{v\in T}R_v(\lambda_v)$ on $\mathcal G$. The operators at distinct places commute and are self-adjoint with spectrum in $[1-\varepsilon_v,1+\varepsilon_v]$ on $\mathcal G$, so they have a common orthonormal eigenbasis. On it each eigenvalue of the product over $T$ lies between $\prod_{v\in T}(1-\varepsilon_v)$ and $\prod_{v\in T}(1+\varepsilon_v)$. Since $\varepsilon_v\le\frac12$, $\log(1-\varepsilon_v)\ge-2\varepsilon_v$ and $\log(1+\varepsilon_v)\le\varepsilon_v$, so every eigenvalue of the limit lies in $[e^{-2\eta_r},e^{\eta_r}]$. The determinant bounds follow.
\end{proof}

\begin{proposition}\label{o55:prop:sharp}
Assume $n\ge r$. Let $w$ be a split place, let $K_w(1)$ be the kernel of reduction on $K_w=\operatorname{GL}_r(\mathcal O_w)$, and suppose the full source character is trivial on $K_w(1)$. Take the datum $\one_T$ to be the indicator of the residue class modulo $\varpi_w$ of the inclusion matrix $X_0=\binom{I_r}{0}$. For the native specialization $n=r+t_0$, let $w'$ be a twist place with datum $\Psi_{\vartheta,w'}$. Then
\[
 c_{\one_T}(g)=q_w^{-nr}\,\one_{K_w(1)}(g),\qquad
 c_{\Psi_{\vartheta,w'}}(g)=\frac{|\operatorname{GL}_r(k_{w'})|}{q_{w'}^{r^2}}\,\vartheta_{w'}(\det g)\,\one_{K_{w'}}(g).
\]
On forms fixed by $K_w(1)$, $R_{\one_T}$ acts by the positive scalar $q_w^{-nr}\operatorname{vol}(K_w(1))$. On the principal-level source the full pair coefficient at $w'$ acts by the positive scalar $|\operatorname{GL}_r(k_{w'})|q_{w'}^{-r^2}$. The bare oscillator coefficient alone acts by zero on $K_{w'}$-fixed vectors if the local residue character is nontrivial.
\end{proposition}
\begin{proof}
By \eqref{eq:cm-split-action}, $\iota(g)$ acts on the component at $w$ by $Y\mapsto Yg^{-1}$, a linear map of determinant $\det(g)^{-n}$. Hence $\omega_W(\iota(g))f(X)=\upsilon_w(\det g)^n|\det g|^{n/2}f(Xg)$. For $g\in K_w$ the prefactor is one because $\upsilon$ is unramified (Lemma~\ref{lem:unramified-splitting}). Write $X=\binom AB$ with $A$ the top $r\times r$ block.

If $X\in T$ and $Xg\in T$, then $A\equiv I$ and $Ag\equiv I$ modulo $\varpi_w$, both integral, so $g=A^{-1}(Ag)$ is integral and congruent to $I$. Thus the integrand of $c_{\one_T}(g)=\int\one_T(X)\one_T(Xg)\,dX$ vanishes unless $g\in K_w(1)$. Conversely, for $g\in K_w(1)$ we have $Tg=T$, and $c_{\one_T}(g)=\operatorname{vol}(T)=q_w^{-nr}$, since $T$ is one residue class modulo $\varpi_w$ in $M_{n\times r}(\mathcal O_w)$, a lattice of volume one.

At $w'$ the integrand $\overline{\Psi(X)}\Psi(Xg)$ requires $A\in\operatorname{GL}_r(\mathcal O_{w'})$ and $Ag\in\operatorname{GL}_r(\mathcal O_{w'})$, hence $g\in K_{w'}$. Then $Bg$ is integral and $\Psi(Xg)=\vartheta_{w'}(\det A)\vartheta_{w'}(\det g)$, so $c_\Psi(g)=\vartheta_{w'}(\det g)\|\Psi\|^2$ with $\|\Psi\|^2=|\operatorname{GL}_r(k_{w'})|q_{w'}^{-r^2}$.

On a form fixed by $K_w(1)$ the full pair coefficient agrees with the bare coefficient on its support, so the operator is $q_w^{-nr}\operatorname{vol}(K_w(1))$ times the identity. At $w'$ the phase in the bare coefficient cancels the factor $\mathfrak b_{j,\vartheta,w'}(\det g)^{-1}$, giving $\|\Psi\|^2\one_{K_{w'}}$. On a $K_{w'}$-fixed form its integral is $\|\Psi\|^2$ times the form. Without the pair character the integral is zero for a nontrivial residue character, since the determinant maps $K_{w'}$ onto the units and the integral of a nontrivial compact-group character is zero.
\end{proof}

Proposition~\ref{o55:prop:sharp} proves the sharp local support and masses for the full pair coefficients: $q_w^{-nr}$ at a chosen place before integration against the source level, and $|\operatorname{GL}_r(k_{w'})|q_{w'}^{-r^2}$ at a twist place. The level conversion is \eqref{eq:edge-column-index}. At a place outside the chosen and twist sets the operator on the unchanged good space is $R_v((\mathfrak b_{j,\vartheta,v}\circ\det)^{-1})$. The unramified splitting and the untwisted part of the pair character belong in this expression as well as the twist. Theorem~\ref{o55:thm:spherical-global} is uniform in this full character.

\begin{corollary}\label{o55:cor:edge-factors}
Let $n=6r$, and take the sharp data at the chosen and twist places and the vacuum elsewhere, with the full pair character specified above. In the displayed convergent doubling identity the finite coefficient has the support and masses of Proposition~\ref{o55:prop:sharp}. The normalized spherical series on the original good space is
\[
 \mathcal R_j(\vartheta)=\mathcal R^{S_\vartheta}\bigl((\mathfrak b_{j,\vartheta}\circ\det)^{-1}\bigr),
\]
where $S_\vartheta$ consists of the chosen and twist places. It is self-adjoint and positive definite, with eigenvalues in $[e^{-2\eta_r},e^{\eta_r}]$, uniformly in $\vartheta$.
\end{corollary}
\begin{proof}
The finite factors at $S_\vartheta$ act by the positive scalars just proved. At other places the full character is unitary and trivial on the maximal compact subgroup. The spherical operators preserve the good space because the residue projector at the chosen places commutes with these unramified Hecke operators. Theorem~\ref{o55:thm:spherical-global} therefore applies directly on $G_j$.
\end{proof}

The estimate of Theorem~\ref{o55:thm:spherical-global} is archimedean. It bounds $\det\mathcal R_j(\vartheta)$ at the identity embedding only. It does not bound the Galois conjugates or the finite valuations of this determinant, which enter the family height of \eqref{eq:height-definition}. Theorem~\ref{thm:chain-determinant-factorization} uses the exact cancellation of $\det\mathcal R_j(\xi^j)$ between $Z(\xi)$ and $Z_j(\xi^j)$, together with the equality $\dim G_j=D$ from Theorem~\ref{thm:equal-multiplicities}. The spherical estimate supplies the invertibility needed for that cancellation.

\endgroup
\endgroup

\begin{proposition}[Local doubling factors]\label{hyp:edge-factors}
For the prescribed local data and full pair character of Section~\ref{o55:sec:doubling-factors}, the finite coefficient in the displayed doubling integral has the sharp support, the two local masses just calculated, and the spherical vacuum coefficients at the remaining places. The resulting normalized series $\mathcal R_j(\vartheta)$ acts on the good space and is invertible there.
\end{proposition}
\begin{proof}
This is Corollary~\ref{o55:cor:edge-factors}, with Proposition~\ref{o55:prop:sharp} and Lemma~\ref{o55:lem:vacuum-coefficient} for the local coefficients.
\end{proof}
The single-lift comparison of Section~\ref{sec:comparison-operators} requires $Z_j(\vartheta)=\det(u_{j,\vartheta}^*u_{j,\vartheta})$ for these very lifts; the common chain comparison must identify its maps with them. Invertibility is a statement about the actual spherical series, and absolute convergence of a series of operators does not imply it. Corollary~\ref{o55:cor:edge-factors} proves it, with the spectrum of $\mathcal R_j(\vartheta)$ in $[e^{-2\eta_r},e^{\eta_r}]$ uniformly in the twist.

\begin{proposition}[Single-lift norm]\label{prop:edge-norm}
For the single descents of Proposition~\ref{astra:c6:descent-fit}, on the prescribed dual source line and with the same real, compact-target class and level normalizations, there is a positive constant $A_j$ independent of the twist such that
\[
 u_{j,\vartheta}^*u_{j,\vartheta}=A_jc_Q\mathcal R_j(\vartheta).
\]
In particular the single lift is injective.
\end{proposition}
\begin{proof}
Factor the open-orbit integral into the real contraction of Proposition~\ref{astra:c6:descent-fit}, the sharp matrix coefficients and the spherical vacuum coefficients. The identity \eqref{eq:real-edge-zeta} in the Hilbert representation follows from the integrable coefficient and Schur orthogonality; for this use no Schwartz-valued projection is needed. Let $d_j$ be the dimension of the target compact representation and $I_j$ the level index converting its Petersson metric to the class metric. The chosen-place part of $I_j$ times the local mass is the first factor after \eqref{eq:edge-column-index}; the twist-place part is $c_Q$. The remaining constant factors, including the Haar mass and the real contraction, do not depend on $\vartheta$, whose weight at infinity is zero. Thus in the class metric
\begin{align*}
 \langle u_{j,\vartheta}x,u_{j,\vartheta}y\rangle
 &=\operatorname{vol}[U(V_j)]d_j
    \left(\prod_{\tau\in\Phi}d_{\lambda_\tau}^{-1}\|E_{\lambda_\tau}P_{0,\tau}\|^2\right)
    C_j c_Q\langle x,\mathcal R_j(\vartheta)y\rangle,
\end{align*}
where $C_j>0$ is the fixed remaining level and chosen-place factor. This proves the identity with $A_j$ equal to the displayed twist-independent multiplier. If $u_{j,\vartheta}y=0$, the identity implies $\mathcal R_j(\vartheta)y=0$. Proposition~\ref{hyp:edge-factors} gives $y=0$.
\end{proof}

\begingroup
\paragraph{The first triangular norm.}
The first lift in a row has source rank \(r\) and target rank
\(r+t_0=6r\), with arbitrary target signature. Apply case~(ii) of
Theorem~\ref{astra:c3:global-norm} to \(f=P\otimes f_f\), with the same
full pair characters, rational theta functional and quotient measures.
The chosen inclusion cell has full column rank. The polynomial real
factor and the sharp and spherical finite factors satisfy the \(L^1\)
conditions verified in that theorem. For cuspidal source forms of the
specified type this gives
\[
 \langle A_f x,A_f y\rangle_{[U(T)]}
 =b_T\int_{U(S)(\mathbb A_F)}
      \langle f,\Omega(g,1)f\rangle\langle x,R(g)y\rangle\,dg,
 \qquad b_T=\operatorname{vol}[U(T)]>0.
\]
Thus \(b_T\) depends only on the target and its original quotient Haar
measure, and is one for probability Haar. The arbitrary-signature
Siegel--Weil and noncompact-target Fubini arguments are part of that
theorem's proof. The identity concerns the original theta integral;
its target-type and real nonvanishing assertions are supplied separately
by Proposition~\ref{hyp:real-harmonic}.

Here is its normalization for the first edge. Put \(t=t_0\), let \(C\) be the
fixed chosen places, let \(Q=Q_\xi\) be the auxiliary places and put
\[
 R_*=\prod_{w\in C\cup Q}k_w,\qquad
 H_\xi=|R_*|^{r(r+t)},\qquad
 N_n(\xi)=|\operatorname{GL}_{r+nt}(R_*)|.
\]
At every place of \(C\cup Q\) the datum is the inclusion-cell indicator,
with the vacuum at its conjugate; the full source character is trivial
on the principal subgroup. The inclusion-cell formula of
Proposition~\ref{o55:prop:sharp}, with \(n=r+t\), therefore gives the
sharp source factor
\[
 q_w^{-r(r+t)}|\operatorname{GL}_r(k_w)|^{-1}.
\]
Its product is \((H_\xi N_0(\xi))^{-1}\). At the auxiliary places this
uses the same inclusion datum as at the chosen places.

Let \(a_{i,0}\) be the actual first lift of row \(i\), and let \(\jmath_i\) be the
isometric identification of the corner with that row's signed copy. The
finite actions are transported by the same frames. Write
\(\mathcal R_{i+1}^{V}(\xi^{i+1})\) for the unramified spherical operator on
the corner, with precisely the source character of that edge. The
opposite-space identification intertwines the finite translations.
After the real source-type projection, the norm formula becomes
\begin{equation}\label{eq:triangle-actual-first}
 N_0(\xi)\langle a_{i,0}\jmath_i x,a_{i,0}\jmath_i y\rangle
 =C_i\langle x,H_\xi^{-1}
       \mathcal R_{i+1}^{V}(\xi^{i+1})y\rangle .
\end{equation}
The constant is
\(C_i=b_{T_i}\prod_{\tau}d_{\lambda_{i,\tau}}^{-1}
\|E_{\lambda_{i,\tau}}P_{i,\tau}\|^2\) in the probability compact-type
normalizations, with any fixed real Haar conversions included. Thus
\(C_i>0\) once the prescribed first-edge harmonic has nonzero source
projection. This is the particular real assertion required from
Proposition~\ref{hyp:real-harmonic}; the argument above does not replace it.

The same equality holds with \(x\) an arbitrary form of the corner's real
type and \(y\) in the good principal-level space. Indeed the sharp factors
act on \(y\) by its existing level invariance, and the spherical operator is
supported away from the chosen and twist places. It commutes with the good
idempotent and preserves the good space. Defining \(d_{i,0}\) by the exact
first-edge transposed kernel, or equivalently by its adjunction on these
pairings, therefore gives
\[
 d_{i,0}a_{i,0}\jmath_i y
 =\jmath_{i+1}\frac{C_i}{N_0(\xi)H_\xi}
       \mathcal R_{i+1}^{V}(\xi^{i+1})y .
\]
This proves the return to the same good base. The operator is invertible
there by Proposition~\ref{hyp:edge-factors}. In particular the first edge
and this first ascent--descent composite are injective.
\endgroup

\subsection{Forward and reverse squares}\label{sec:chain-squares}
The square comparison moves a descent across two successive lifts. The pointwise exchange of Section~\ref{sec:exchange} first relates the two point kernels. One must then sum them with the actual finite weights. We record the finite calculation, including the nonunitary scalar in the reverse direction.

Let $R_0$ be the squarefree residue ring at the chosen and twist places, $q_0=|R_0|$, and let $\chi:R_0^\times\to\C^\times$ and $\psi_0:R_0\to\C^\times$ be primitive multiplicative and additive characters, with $\chi$ extended by zero on nonunits. Given $p:M_{n\times a}(R_0)\to\C$, put
\[
 p^+\begin{pmatrix}\eta&s\\0&I_b\end{pmatrix}=q_0^{-nb}p(-\eta),
 \qquad s\in M_{n\times b}(R_0),
\]
and put $p^+=0$ outside this block cell. For matched point kernels $L,L'$ satisfying the signed graph identity with scalar $c$ and determinant covariance under changes of frame, the forward comparison is
\begin{equation}\label{eq:forward-square}
 \begin{split}
 |\operatorname{GL}_a(R_0)|\sum_{y\in M_{n\times a}(R_0)}p(y)L'\begin{pmatrix}y\\I_a\\0\end{pmatrix}
 ={}&c|\operatorname{GL}_{n+b}(R_0)|\\[-2pt]
 &\times\sum_{x\in M_{(n+b)\times(a+b)}(R_0)}p^+(x)L((I_n;0)\ \ x).
 \end{split}
\end{equation}
Here the scalar $c$ includes the fixed real contraction. Write $w=(y;0)\in M_{(n+b)\times a}(R_0)$ in the order with the $a$ distinguished rows last. The two frames in the graph and its annihilator have the form
\[
 \binom{w}{I_a}g,\qquad h(I_{n+b},-w),
 \qquad g\in\operatorname{GL}_a(R_0),\quad h\in\operatorname{GL}_{n+b}(R_0).
\]
Their product is zero. The completion has determinant ratio $\det h/\det g$ in the signed frame identity. The corresponding character weights cancel the frame covariances. Thus the signed sums over the two bases multiply the normalized point values by $|\operatorname{GL}_a(R_0)|$ and $|\operatorname{GL}_{n+b}(R_0)|$, respectively. Reorder the rows to place the $a$ distinguished rows between the $n$ and $b$ blocks. The signed graph identity, including its determinant phase, then compares the first point with the opposite cell $\left(\begin{smallmatrix}-y&s\\0&I_b\end{smallmatrix}\right)$. The shear $\left(\begin{smallmatrix}I_n&s\\0&I_b\end{smallmatrix}\right)$ has determinant one. The weighted average on that cell is
\[
 \sum_x p^+(x)L((I_n;0)\ \ x)
 =q_0^{-nb}\sum_{y\in M_{n\times a}(R_0)}\sum_{s\in M_{n\times b}(R_0)}
 p(y)L\left((I_n;0)\ \ \begin{pmatrix}-y&s\\0&I_b\end{pmatrix}\right),
\]
where the first sum ranges over $M_{(n+b)\times(a+b)}(R_0)$. Inserting the signed graph identity for this average gives \eqref{eq:forward-square}.

For the reverse square put \(a=N\), \(n=N+t\) and \(b=t\) in the extension above. Thus \(p\) has size \((N+t)\times N\). Use the raw Fourier transform
\[
 \widehat p(A)=\sum_{\eta\in M_{(N+t)\times N}(R_0)}
                  p(\eta)\psi_0(\operatorname{tr}(A\eta)),
 \qquad A\in M_{N\times(N+t)}(R_0).
\]
In the dual block matrix \(A\) has this size, \(B\) has size \(N\times t\),
\(C\) has size \(t\times(N+t)\), and \(D\) has size \(t\times t\).
The Fourier transform of the extended weight is
\begin{align*}
 \widehat {p^+}\begin{pmatrix}A&B\\C&D\end{pmatrix}
 &=q_0^{-(N+t)t}
   \sum_{\eta\in M_{(N+t)\times N}(R_0)}
   \sum_{s\in M_{(N+t)\times t}(R_0)}
   p(-\eta)\psi_0\bigl(\operatorname{tr}(A\eta)
                    +\operatorname{tr}(Cs)+\operatorname{tr}D\bigr)\\
 &=\one_{C=0}\widehat p(-A)\psi_0(\operatorname{tr}D).
\end{align*}
The sum over \(s\) is \(q_0^{(N+t)t}\) for \(C=0\) and zero otherwise.
The free block remaining after this summation is \(B\), of size
\(N\times t\). Define
\[
 G_t=\sum_{D\in M_t(R_0)}\chi(\det D)\psi_0(\operatorname{tr}D).
\]
Over a residue field, for a singular $D$ a left stabilizer of its image has arbitrary determinant. A function with left covariance $\chi\circ\det$ therefore vanishes there. The same applies on each factor of $R_0$. For the covariant kernel with the bottom block $D$ free, the sum in $D$ thus equals $G_t$ times its value at $I_t$.

Apply the matrix Gauss calculation following Lemma~\ref{lem:ex-cyclic}
on each residue-field factor, with matrix size $t$, multiplicative
character $\chi$ and the same raw trace Fourier character $\psi_0$.
Primitivity makes both local characters nontrivial, as that calculation
requires. Multiplication of its identities gives $|G_t|^2=q_0^{t^2}$.
Conjugation commutes with the extension $p\mapsto p^+$. The sum weighted by $\widehat{\overline{p^+}}$ is consequently $q_0^{Nt}G_t$ times the sum with $(\widehat{\bar p})^+$: the factor $G_t$ comes from $D$, and $q_0^{Nt}$ converts the free $B$ sum to the normalized extension on the reversed rectangle. The two middle group orders in the reverse square agree. The additional reverse multiplier is therefore
\begin{equation}\label{eq:reverse-square-gauss}
 \gamma_0=(q_0^{Nt}G_t)^{-1},\qquad |\gamma_0|^2=q_0^{-t(t+2N)}.
\end{equation}
It multiplies the reverse real contraction and exchange scalar; it is not the reciprocal of the forward square scalar.

For the real point comparison in the native fitted pairs let $P'_1,P'_2$ be the two lower polynomials, in disjoint row blocks. The lower tensor is the Fock vector of $P'_1(X_1)P'_2(X_2)$; in the factorial metric the squared norm of $X_1^\alpha X_2^\beta$ is $\alpha!\beta!$. For an upper polynomial $Q_1(X_1)Q_2(X_2)$, the signed tensor law factors the upper integral into the pairing of the two edge lifts. By Lemma~\ref{lem:polynomial-convolution} these lifts are convolutions of the fixed lifts with real functions $a_1,a_2$. The invariant bilinear form $B$ between the two prescribed dual types gives the scalar
\[
 \int\!\!\int a_1(g_1)a_2(g_2)
 \frac{B(\pi(g_1)v_1,\pi^\vee(g_2)v_2)}{B(v_1,v_2)}\,dg_1\,dg_2,
\]
Here $B(v_1,v_2)\ne0$ is the pairing of the prescribed dual types. Schur orthogonality makes the scalar independent of the finite twist and point data. Every polynomial is a finite sum of the tensor products to which the calculation applies.

To pass to the exchange Schwartz vector $w$, index the allowed data by $j\in J_0$ and write $L_j$ for their period functionals and $p_j$ for the corresponding path pairings. The polynomial calculation gives
\[
 p_k L_j(Q)-p_j L_k(Q)=0
 \qquad(j,k\in J_0)
\]
for each polynomial Fock vector $Q$. The functionals are continuous in the Schwartz topology, and these vectors are dense. Hence the same equality holds for $Q=w$. If $p_k\ne0$ for some $k$, take $\kappa=L_k(w)/p_k$; then $L_j(w)=\kappa p_j$ for every $j\in J_0$. If all $p_j=0$, we need the separate vanishing $L_j(Q)=0$ on polynomial vectors, after which continuity gives $L_j(w)=0$.

This proves independence of the real contraction from the finite data in the stated comparison. Its nonvanishing on the good base follows from the first-edge norm and the row induction below.

\begingroup

\paragraph{Kernel reversal and the adjoint square.}
Keep the raw finite Fourier transform above. For an edge from rank \(N_0\)
to rank \(N_1\), let \(\mathcal C\) be coefficient conjugation followed by the
signed transpose in the full pair model. The real map is an isometry: it
permutes monomials, multiplies them by signs and conjugates their
coefficients, so it preserves the factorial metric. It exchanges the two
commuting actions with their conjugate determinant characters. In the
finite model it exchanges the position and momentum subgroups. If \(p\)
is the residue datum, character orthogonality gives
\[
 \sum_A|\widehat{\bar p}(A)|^2
      =|R_*|^{N_0N_1}\sum_X|p(X)|^2.
\]
The unitary change of Schr\"odinger model therefore has coefficient of
modulus \(|R_*|^{-N_0N_1/2}\) when it is written with this raw Fourier sum.
The rational theta functional is transported up to a unit scalar. To see
the modulus, write \(\mathcal T'(Jf)=d\,\overline{\mathcal T(f)}\) for the
antiunitary adjoint transport of Theorem~\ref{f1:thm:tl-exchange}. The
self-dual Poisson calculation in
Theorem~\ref{astra:c3:global-norm} gives
\[
 \int_{\mathscr V(\mathbb A_F)/\mathscr V(F)}
       |\mathcal T(\rho(v)f)|^2\,dv=\|f\|^2
\]
with probability Haar on the additive quotient. The rational adjoint
\(v\mapsto v^\dagger\) transports this probability measure to the one for
the swapped Hom space and intertwines the two Heisenberg actions through
\(J\). Applying the same identity there gives
\(\|Jf\|^2=|d|^2\|f\|^2\). Antiunitarity implies \(|d|=1\).
The determinant characters are unitary and contribute only their
specified unit values. The finite Fourier sign is carried by the
central finite translation \(u_{N_0}\) of the fixed signed model. Thus the
kernel identity has the form
\begin{equation}\label{eq:triangle-kernel-reversal}
 \overline{K_{p,P}(g,h)}
 =\tau_{N_0,N_1}(\xi)
   K_{\widehat{\bar p},\mathcal C P}(h,g u_{N_0}),
 \qquad
 |\tau_{N_0,N_1}(\xi)|^2=|R_*|^{-N_0N_1}.
\end{equation}
The central translation and the full determinant characters are retained;
they are not suppressed by taking absolute values.

Replacing \(\mathcal C P\) by the prescribed polynomial on the reversed
edge uses Lemma~\ref{lem:polynomial-convolution}. In pairings with the fixed
real type, the replacement has a scalar independent of \(p\), \(\xi\) and the
automorphic vectors. For consecutive columns put
\(N_0=r+nt\), \(N_1=N_0+t\), \(N_2=N_0+2t\), and let \(A_n\) denote the lift along
the reversed left edge with datum \(\widehat{\bar p}\). Kernel reversal and
its inverse give
\begin{align*}
 \langle d_{i,n}x,y\rangle
  &=c_{0,i,n}(\xi)
       \langle x,A_nR(u_{N_0}^{-1})y\rangle,\\
 \langle x,A_{n+1}R(u_{N_1}^{-1})y\rangle
  &=c_{1,i,n}(\xi)\langle d_{i,n+1}x,y\rangle .
\end{align*}
Their squared moduli are fixed multiples of
\(|R_*|^{-N_0N_1}\) and \(|R_*|^{N_1N_2}\), respectively. The reverse exchange
has equal intermediate ranks, hence its exchange parameter is \(e=0\).
It contributes no Hecke values. Its remaining finite multiplier is
\eqref{eq:reverse-square-gauss}. Finally simultaneous central translation
of a pair acts on the kernel by the unitary determinant character of
that pair. Moving \(R(u_{N_0}^{-1})\) through the intervening lift therefore
introduces only a scalar \(\eta_{i,n}(\xi)\) of modulus one.

Apply these identities in order to the pairing
\(\langle d_{i,n}a_{i,n+1}^*x,y\rangle\). Reverse \(d_{i,n}\), move the adjoint
to the second argument, apply the reversed square, commute the central
translation, and reverse the remaining left edge back. The resulting
identity is
\[
 \langle d_{i,n}a_{i,n+1}^*x,y\rangle
   =\epsilon_{i,n}(\xi)
      \langle d_{i,n+1}x,a_{i+1,n}y\rangle .
\]
This is \eqref{eq:triangle-adj} below in the convention conjugate-linear
in the first variable. Its modulus is
\begin{align}
 |\epsilon_{i,n}(\xi)|^2
  &=B_{i,n}|R_*|^{-N_0N_1-t(t+2N_0)+N_1N_2}\notag\\
  &=B_{i,n}|R_*|^{t^2},\label{eq:triangle-adjoint-modulus}
\end{align}
with a fixed \(B_{i,n}\ge0\). The nonzero base argument below proves
\(B_{i,n}>0\) whenever \(D>0\). Thus the adjoint scalar is generally not a
phase. Its power of the auxiliary norm must remain in the Gram recursion.

\paragraph{The factors from one forward square.}
Let \(\nu_j\) be the actual untwisted character of the \(j\)th lift and put
\(\nu_{uv}=\nu_v/\nu_u\) for \(1\le u<v\le m\). Define
\begin{equation}\label{eq:triangle-quotient-ratio}
 \rho^{\rm quot}_{uv}(\xi)=
 \prod_{z=1}^{t}
 \left|
 \frac{L^{C\cup Q_\xi}
       (z,(\nu_{uv}\xi^{v-u})^{-1})}
      {L^C(z,\nu_{uv}^{-1})}
 \right| .
\end{equation}
The notation for a set of split places omits both members of each split
pair, as in Section~\ref{sec:exchange}. All factors are nonzero: the
values with \(z\ge2\) are in the absolutely convergent range, and at \(z=1\)
the quotient character has nonzero infinite weight, so
Lemma~\ref{lem:hecke-one-nonzero} applies. These are positive ratios and
their value at \(\xi=1\) is one.

The forward square at \((i,n)\) compares ranks \(N_0\) and \(N_0+2t\), with
intermediate rank \(N_0+t\); its exchange parameter is \(e=t\). The product
of the two full pair characters, after the same rank splitting
correction, gives the exchange character
\((\nu_{i+1,i+n+2}\xi^{n+1})^{-1}\). The powers of \(\xi\) are obtained by
subtracting the two stage indices:
\((i+n+2)-(i+1)=n+1\). The untwisted stage weights form the prescribed
arithmetic progression, so the quotient character depends on this same
difference. No source character is added a second time.

Write \(c_{i,n}^{\rm ex}(\xi)\) for the point-exchange scalar and
\(k_{i,n}\) for the fixed real replacement scalar. Before division, the
weighted finite sum has coefficient \(k_{i,n}/c_{i,n}^{\rm ex}(\xi)\).
Once its nonvanishing has been proved below, set
\(\beta_{i,n}(\xi)=
\overline{c_{i,n}^{\rm ex}(\xi)/k_{i,n}}\).
The exchange modulus and \eqref{eq:forward-square} then give
\begin{equation}\label{eq:triangle-forward-modulus}
 \left|\frac{\beta_{i,n}(\xi)}{\beta_{i,n}(1)}\right|^2
  =\operatorname{Nm}(Q_\xi)^{t^2}
     \rho^{\rm quot}_{i+1,i+n+2}(\xi)^2 .
\end{equation}
The chosen-place norm and the real replacement scalar cancel in this
ratio. Equation~\eqref{eq:triangle-adjoint-modulus} similarly gives
\(|\epsilon_{i,n}(\xi)/\epsilon_{i,n}(1)|^2
=\operatorname{Nm}(Q_\xi)^{t^2}\) in the raw-Fourier convention.
In conventions that retain additional fixed powers in their finite
normalizations, the two exponents may instead be recorded as fixed
integers. The determinant argument below requires their independence of
\(\xi\) and retains every such power.
\endgroup

\subsection{Composition of the lifts}\label{sec:chain-composition}
We pass from the two square comparisons to the Gram form of the actual
weighted row. All inner products are conjugate-linear in their first
variable. Let \(F_{i,n}\) be the forms at the triangular node \((i,n)\),
\(0\le i\le m\), \(0\le n\le m-i\), with the original quotient metric, and write
\[
 a_{i,n}:F_{i,n}\longrightarrow F_{i,n+1},\qquad
 d_{i,n}:F_{i,n+1}\longrightarrow F_{i+1,n}
 \quad(i+n<m).
\]
The descent \(d_{i,0}\) is the first-edge transpose specified above. Its
finite datum is extended successively by the operation \(p\mapsto p^+\) of
Section~\ref{sec:chain-squares}; this gives \(d_{i,n}\) for \(n>0\).
In particular the same descent datum occurs in both orientations of a
square. Let \(\jmath_i:V\to F_{i,0}\) be the signed-copy isometries. For
positive weights \(w_0,\ldots,w_m\) put
\[
 X_{i,0}=1,\qquad
 X_{i,n}=w_{n-1}a_{i,n-1}\cdots w_0a_{i,0}
 \quad(1\le n\le m-i).
\]
The two square laws, once the forward scalar is nonzero, read
\begin{align}
 w_na_{i+1,n}d_{i,n}
   &=\frac{w_{n+2}}{\bar\beta_{i,n}}d_{i,n+1}a_{i,n+1},
       \label{eq:triangle-square}\\
 d_{i,n}a_{i,n+1}^*
   &=\bar\epsilon_{i,n}a_{i+1,n}^*d_{i,n+1}
       \label{eq:triangle-adj}
\end{align}
for \(i+n+2\le m\). We retain the moduli of both \(\beta_{i,n}\) and
\(\epsilon_{i,n}\). At the first edge suppose
\(\jmath_{i+1}^*d_{i,0}=\jmath_i^*a_{i,0}^*\),
\(d_{i,0}a_{i,0}\jmath_i(V)\subseteq\jmath_{i+1}(V)\), and
\begin{equation}\label{eq:triangle-first}
 w_0\langle a_{i,0}\jmath_i x,a_{i,0}\jmath_i y\rangle
   =C_i\langle x,S_i y\rangle ,
 \qquad C_i\ne0,\quad S_i\in\operatorname{GL}(V).
\end{equation}
For the automorphic spaces the adjoints in these formulas may equivalently
be specified by their pairings on the indicated vectors.

The nonvanishing needed for the division in
\eqref{eq:triangle-square} follows from the first-edge norm, rather than
from an extra assertion about a real convolution scalar. Initially write
the square without division as
\[
 w_na_{i+1,n}d_{i,n}
       =s_{i,n}w_{n+2}d_{i,n+1}a_{i,n+1},
 \qquad s_{i,n}=k_{i,n}/c_{i,n}^{\rm ex}.
\]
The exchange scalar is nonzero, but \(k_{i,n}\) has not yet been assumed
nonzero. Put \(s_i^{(n)}=\prod_{k=0}^{n-1}s_{i,k}\). Successive substitution
in this equality gives
\[
 X_{i+1,n}d_{i,0}a_{i,0}
   =\frac{w_{n+1}s_i^{(n)}}{w_1w_0}d_{i,n}X_{i,n+1}.
\]
The first-edge identities imply that
\(d_{i,0}a_{i,0}\jmath_i\) is injective: if its value at \(x\) is zero, pairing
against \(\jmath_{i+1}y\) and using \eqref{eq:triangle-first} gives
\(\langle x,S_i y\rangle=0\) for all \(y\), hence \(x=0\).
Induct on the row length. The length-zero row is the isometry \(\jmath_i\).
If rows of length \(n\) are injective on their bases, the left side of the
last display, restricted to \(\jmath_i(V)\), is injective. For \(D>0\) it is
nonzero. Hence \(s_i^{(n)}\ne0\) and \(X_{i,n+1}\jmath_i\) is injective.
All the forward scalars used in the triangle are consequently nonzero,
and \eqref{eq:triangle-square} follows with
\(s_{i,n}=1/\bar\beta_{i,n}\). When \(D=0\) all the determinant statements
below are the empty-determinant identity \(1=1\).

\begin{lemma}[Moving a descent across a row]\label{lem:chain-commute}
Put \(b_{i,n}=\prod_{k=0}^{n-1}\beta_{i,k}\) and
\(e_{i,n}=\prod_{k=0}^{n-1}\epsilon_{i,k}\), with empty products one.
For \(i+n<m\),
\begin{align*}
 X_{i+1,n}d_{i,0}a_{i,0}
   &=\frac{w_{n+1}}{w_1w_0\bar b_{i,n}}d_{i,n}X_{i,n+1},\\
 \langle v,a_{i,n}X_{i,n}\jmath_i y\rangle
   &=e_{i,n}\langle d_{i,n}v,X_{i+1,n}\jmath_{i+1}y\rangle .
\end{align*}
\end{lemma}
\begin{proof}
For \(n=0\) the first formula is \(X_{i,1}=w_0a_{i,0}\) and the second is
the first-edge adjunction. If the first formula holds at \(n\), then
\eqref{eq:triangle-square} gives
\begin{align*}
 X_{i+1,n+1}d_{i,0}a_{i,0}
 &=\frac{w_{n+1}}{w_1w_0\bar b_{i,n}}\,
          w_na_{i+1,n}d_{i,n}X_{i,n+1}\\
 &=\frac{w_{n+1}w_{n+2}}
          {w_1w_0\overline{b_{i,n}\beta_{i,n}}}
          d_{i,n+1}a_{i,n+1}X_{i,n+1}\\
 &=\frac{w_{n+2}}{w_1w_0\bar b_{i,n+1}}d_{i,n+1}X_{i,n+2}.
\end{align*}
For the second formula, move the next upward arrow to the first argument
and then use \eqref{eq:triangle-adj}:
\begin{align*}
 \langle v,a_{i,n+1}X_{i,n+1}\jmath_i y\rangle
 &=w_n\langle a_{i,n+1}^*v,a_{i,n}X_{i,n}\jmath_i y\rangle\\
 &=w_ne_{i,n}\langle d_{i,n}a_{i,n+1}^*v,
                          X_{i+1,n}\jmath_{i+1}y\rangle\\
 &=e_{i,n}\epsilon_{i,n}
      \langle d_{i,n+1}v,w_na_{i+1,n}X_{i+1,n}\jmath_{i+1}y\rangle .
\end{align*}
The conjugation of \(\bar\epsilon_{i,n}\) in the first argument accounts
for the factor \(\epsilon_{i,n}\) in the last line.
\end{proof}

If \(D>0\), this second identity also proves \(e_{i,n}\ne0\). Take a nonzero
\(y\in V\) and \(v=a_{i,n}X_{i,n}\jmath_i y\). Its left side is strictly
positive by the injectivity just proved. Thus all adjoint factors used
in the triangle are nonzero as well.

\Needspace{12\baselineskip}
\begin{proposition}[Triangular Gram recursion]\label{prop:triangular-gram}
For \(i+n=m\) the weighted row has Gram form
\[
 \langle X_{i,n}\jmath_i x,X_{i,n}\jmath_i y\rangle
   =\kappa_i\frac{w_0w_1^n}{w_n}
             \langle x,S_iS_{i+1}\cdots S_{m-1}y\rangle ,
\]
where \(\kappa_m=1\) and
\[
 |\kappa_i|=
   \prod_{l=i}^{m-1}|C_l|
   \prod_{l=i}^{m-2}\prod_{k=0}^{m-l-2}
                |\epsilon_{l,k}\beta_{l,k}|.
\]
Each row restricted to \(\jmath_i(V)\) is injective.
\end{proposition}
\begin{proof}
The case \(i=m\) is the isometry condition. Suppose the formula holds at
\(i+1\), and put \(n=m-i-1\), \(T=S_{i+1}\cdots S_{m-1}\). Choose \(x'\) with
\(\jmath_{i+1}x'=d_{i,0}a_{i,0}\jmath_i x\). For
\(v=X_{i,n+1}\jmath_i x\), the two identities of
Lemma~\ref{lem:chain-commute} give
\begin{align*}
 \langle v,X_{i,n+1}\jmath_i y\rangle
 &=w_ne_{i,n}\langle d_{i,n}v,
                         X_{i+1,n}\jmath_{i+1}y\rangle\\
 &=e_{i,n}b_{i,n}\frac{w_nw_1w_0}{w_{n+1}}
       \langle X_{i+1,n}\jmath_{i+1}x',
               X_{i+1,n}\jmath_{i+1}y\rangle\\
 &=e_{i,n}b_{i,n}\kappa_{i+1}
       \frac{w_0^2w_1^{n+1}}{w_{n+1}}\langle x',Ty\rangle .
\end{align*}
First-edge adjunction and \eqref{eq:triangle-first} yield
\[
 \langle x',Ty\rangle
 =\langle a_{i,0}\jmath_i x,a_{i,0}\jmath_i Ty\rangle
 =\frac{C_i}{w_0}\langle x,S_iTy\rangle .
\]
Thus \(\kappa_i=e_{i,n}b_{i,n}\kappa_{i+1}C_i\). Its iterated modulus is the
stated product. The product of the \(S_l\) is kept in its indicated order;
no simultaneous diagonalization or additional commutation assumption is
used. Injectivity was proved before division by the square factors.
\end{proof}

\begingroup

\paragraph{The actual row and its last level.}
For the lower chain take \(w_n=N_n(\xi)\) and
\(S_i=H_\xi^{-1}\mathcal R_{i+1}^V(\xi^{i+1})\) in the recursion. Write
\(\kappa(\xi)=\kappa_0\) and
\(\mathcal R(\xi)=\mathcal R_1^V(\xi)\cdots\mathcal R_m^V(\xi^m)\).
Then
\begin{equation}\label{eq:chain-weighted-gram}
 \langle X_{0,m}\jmath_0x,X_{0,m}\jmath_0y\rangle_{\rm Pet}
  =\kappa(\xi)\frac{N_0(\xi)N_1(\xi)^m}
                       {N_m(\xi)H_\xi^m}
       \langle x,\mathcal R(\xi)y\rangle .
\end{equation}
Each cell \((i,n)\) in this product has \(0\le i\le m-2\) and
\(0\le n\le m-i-2\). The correspondence
\((i,n)\mapsto(i+1,i+n+2)\) is a bijection with
\(\{(u,v):1\le u<v\le m\}\). Consequently the product of its quotient
ratios is exactly the one in \eqref{eq:chain-factorization}; there are
\(\binom m2\) cells.

The final map \(\Theta_\xi\) is the restriction to the good space of the
same lower chain, regarded as an algebraic form at its last level.
Its automorphic realization is \(X_{0,m}\jmath_0\), point by point. This is
a statement about the defining maps: each upward arrow has the
principal-level index \(N_n(\xi)\), and the last operation changes the
realization and the level while preserving the theta integral.

Let \(\mathfrak d_{\rm end}\) be the dimension of the prescribed terminal
Weyl representation and let \(I_\xi\) be the index of the last level in the
maximal integral level. Compact Schur orthogonality and the class mass
formula give
\begin{equation}\label{eq:chain-class-metric}
 \langle\Theta_\xi x,\Theta_\xi y\rangle_{\rm class}
   =\mathfrak d_{\rm end}I_\xi
         \langle X_{0,m}\jmath_0x,X_{0,m}\jmath_0y\rangle_{\rm Pet}.
\end{equation}
Indeed a class with stabilizer \(\Gamma_h\) has quotient mass
\(1/(I_\xi|\Gamma_h|)\) in these conventions. For a unit selected real
coefficient, compact Schur orthogonality contributes
\(1/\mathfrak d_{\rm end}\). Multiplying the Petersson sum by the two
displayed factors recovers exactly the rational class metric. The unitary
character of the last level does not change these masses.

We calculate \(I_\xi\) explicitly. Put \(G_a(q)=|\operatorname{GL}_a(k_q)|\)
and
\[
 h_m=mrt+\binom m2t^2.
\]
At a chosen place the last level is principal, so its factor is
\(G_{r+mt}(q)\). At a twist place it is the inverse image of the upper block
parabolic with block sizes \(r,t,\ldots,t\), with \(m\) blocks of size \(t\).
Its diagonal blocks have order \(G_r(q)G_t(q)^m\). The strictly upper blocks
contain \(mrt+\binom m2t^2\) independent field entries. Hence
\begin{equation}\label{eq:chain-terminal-index}
 I_\xi=
 \prod_{w\in C}G_{r+mt}(q_w)
 \prod_{w\in Q_\xi}
   \frac{G_{r+mt}(q_w)}
        {G_r(q_w)G_t(q_w)^m q_w^{h_m}} .
\end{equation}

Let \(\delta_\xi\) be the first-descent finite Gram factor before the
matrix-cell denominator. In the notation already used for a single
lift it is
\[
 \delta_\xi=
 \prod_{w\in C}
   \frac{G_{r+t}(q_w)}
        {q_w^{rt}G_t(q_w)G_r(q_w)}
 \prod_{w\in Q_\xi}\frac{G_{r+t}(q_w)}{G_t(q_w)} .
\]
For the chosen factor, the stabilizer of the ordered first \(r\) columns
has order \(q^{rt}G_t(q)\); divide its index by the source group order
\(G_r(q)\). For the twist factor, the two-block parabolic has order
\(q^{rt}G_r(q)G_t(q)\), and the sharp coefficient supplies
\(q^{rt}G_r(q)\) times its index. Both formulas follow directly from
counting the same matrix blocks.
Set
\[
 c_C=\prod_{w\in C}\frac{f_{r,t}(q_w)}{G_r(q_w)},
 \qquad
 c_Q=\operatorname{Nm}(Q_\xi)^{rt}
                   \prod_{w\in Q_\xi}f_{r,t}(q_w),
 \qquad
 \gamma=N_0(1)\left(\frac{N_1(1)}{\delta_1}\right)^m .
\]
The ordered-column count \eqref{eq:edge-column-index} gives
\begin{equation}\label{eq:chain-delta-over-cell}
 \frac{\delta_\xi}{H_\xi}=c_Cc_Q .
\end{equation}
Moreover the local factor at a twist place in
\(\delta_\xi^mN_m/(N_0N_1^m)\) is
\(G_{r+mt}(q)/(G_r(q)G_t(q)^m)\).
At the chosen places \(\gamma\) cancels the extra fixed factors. Thus
\begin{equation}\label{eq:chain-level-cancellation}
 I_\xi=\gamma\,\operatorname{Nm}(Q_\xi)^{-h_m}
             \delta_\xi^m
             \frac{N_m(\xi)}{N_0(\xi)N_1(\xi)^m}.
\end{equation}
Combining \eqref{eq:chain-weighted-gram}--\eqref{eq:chain-level-cancellation}
cancels every row group order and the matrix-cell denominators:
\begin{equation}\label{eq:chain-actual-gram}
 \Theta_\xi^*\Theta_\xi=c(\xi)c_Q^m\mathcal R(\xi),\qquad
 c(\xi)=\kappa(\xi)\mathfrak d_{\rm end}\gamma c_C^m
                         \operatorname{Nm}(Q_\xi)^{-h_m}.
\end{equation}
The finite-group orders in the last-level index have cancelled against
the row weights.
\endgroup

\begin{proposition}[Matched-partner exchange on the triangular data]
\label{hyp:chain-identity}
The full pair characters, real vectors and finite point data of the two
triangles satisfy the complementary exchange theorem.  At a forward
cell in triangle $z=0,1$ the exchange parameter is $t_0-z$; in the
reversed square of triangle $z=0$ it is zero.  The forward and adjoint
comparisons consequently have the moduli
\eqref{eq:triangle-forward-modulus} and
\eqref{eq:triangle-adjoint-modulus}, with their displayed raw Fourier
normalizations.
\end{proposition}
\begin{proof}
We verify the characters as well as the ranks.  Put
$d_z=t_0-z$ and $N_z(j)=r+z+jd_z$.  For a cell $(i,n)$ with
$i+n+2\le m$, let $U_1,U_2$ be its two middle nodes
$(i,n+1),(i+1,n+1)$, let $A$ be $(i,n+2)$, and let $A'$ be
$(i+1,n)$.  Thus their respective ranks are
$N_z(n+1),N_z(n+1),N_z(n+2),N_z(n)$.

Write $q_{z,i}(j)$ for the negative count at a node.  Every added
block is positive.  By \eqref{c9:eq:grid-signs}, the base coordinate
indexed by $a$ has sign
\[
 \varepsilon_i(j,u)=(-1)^{i+u+\min((u-i)_+,j)},
 \qquad u=(a+1-k)_+.
\]
For each $u$, the sum of the negative indicators at $(i,n+1)$ and
$(i+1,n+1)$ equals that at $(i,n+2)$ and $(i+1,n)$: if $u\le i$
or $u\ge i+n+2$, each pair has one positive and one negative sign;
if $i<u\le i+n+1$, all four signs are positive.  Hence
\[
 q_{z,i}(n+1)+q_{z,i+1}(n+1)
   =q_{z,i}(n+2)+q_{z,i+1}(n).
\]
This gives the required signature additivity for $W=U_1\perp U_2$.
Each negative count is at most $r+z$, while $d_z>r+z$.  If $q$
is the negative count of $W$, then
\[
 q\le2(r+z)<N_z(n+1),\qquad
 2q+2\le\operatorname{rk}W=2N_z(n+1).
\]
Also $N_z(n)+N_z(n+2)=2N_z(n+1)$ and
$N_z(n+2)-N_z(n)=2d_z$.  The forward excess is therefore $e=d_z$.

Let $\xi_z=\xi$ when $z=0$ and $\xi_z=1$ when $z=1$, and set
$u=i+1$, $v=i+n+2$.  With $\nu_j$ the untwisted stage character,
the two character families on a space of rank $d$ are
\[
 \mathsf A_z(d)=\nu_v\xi_z^v
                  \upsilon_1^{\lfloor(d+z)/2\rfloor},
 \qquad
 \mathsf B_z(d)=\nu_u^{-1}\xi_z^{-u}
                  \upsilon_1^{d-\lfloor(d+z)/2\rfloor}.
\]
Here $\mathsf A_z$ is the character of the down insertion with
index $v$, and $\mathsf B_z$ is the inverse of the corresponding
index-$u$ character times $\upsilon_1^d$, as required by the
opposite left pair.  For the full pair convention
$\Omega_{A,B}(g,h)=A(\det h)B(\det g)^{-1}\omega_0(g,h)$, the
four pairs use the following families at their two ends:
\[
\begin{array}{c|c|c}
 \text{pair}&\text{character at its source rank}
                   &\text{character at its target rank}\\ \hline
 (U_1,A)&\mathsf A_z(N_z(n+1))&\mathsf A_z(N_z(n+2))\\
 (U_2,A)&\mathsf B_z(N_z(n+1))&\mathsf B_z(N_z(n+2))\\
 (A',U_1)&\mathsf B_z(N_z(n))&\mathsf B_z(N_z(n+1))\\
 (A',U_2)&\mathsf A_z(N_z(n))&\mathsf A_z(N_z(n+1)).
\end{array}
\]
The conjugate types on the second and third edges are exactly the
ones in Proposition~\ref{c9:grid-matching}.

For any $p+q'=2N_z(n+1)$, the two integers $p,q'$ have the same
parity, and
\[
 \left\lfloor\frac{p+z}{2}\right\rfloor
       +q'-\left\lfloor\frac{q'+z}{2}\right\rfloor
       =N_z(n+1).
\]
Consequently, with
$\eta_\xi=(\nu_v\nu_u^{-1}\xi_z^{v-u})^{-1}$,
\[
 \mathsf A_z(p)\mathsf B_z(q')
   =\eta_\xi^{-1}\upsilon_1^{N_z(n+1)}.
\]
Taking base change and multiplying by the two rank corrections
$\upsilon^{-p}$ and $\upsilon^{-q'}$ shows that the two
space characters multiply to $\widetilde\eta_\xi^{-1}$.
This verifies all four complementary character products, at
$U_1\perp U_2$ and at both pairs of partner ranks.  It also gives
the common exterior character required by
Theorem~\ref{thm:ex-complementary-complete}.

The stage weights form an arithmetic progression with gap $\Delta$.
Thus $\eta_\xi$ has positive infinite weight
$\mu_\tau=(v-u)\Delta=(n+1)\Delta$.  The bound
\eqref{c9:eq:grid-gap} implies
$N_z(n+1)\le(n+1)\Delta$, and hence
$2N_z(n+1)\le2\mu_\tau+2q$.
At a chosen place the quotient's tame part is
$\omega_w^{\,v-u}$, where the fixed character $\omega_w$ has
order $q_2>8m$.  Since $1\le v-u\le m$, this part is nontrivial.
At an auxiliary place the $m$-fold twist condition says exactly
that $\xi^{v-u}$ is nontrivial.  The chosen and auxiliary places
are disjoint, so no cancellation is possible between these two
parts.  Their union, with one member from each split pair, is
the exact nonempty tame conductor used in Section~\ref{sec:exchange}.
For $z=1$ it is just the chosen set.

We now identify the point kernels to which the theorem is applied.
The lower real vector is the Fock vector of
$P'_1(X_1)P'_2(X_2)$ in the disjoint row blocks for
$A'\to U_1\perp U_2$.  Theorem~\ref{thm:ex-complementary-complete}
supplies an upper Schwartz vector $w$, chosen before $\xi$, and
one nonzero scalar $c_\xi^{\rm ex}$ for every matching pair
$\Psi,\Psi'$.  In the fixed ordering of the exterior index set,
$\Psi$ is on the last $\operatorname{rk}A$ rows of $k^{-1}$ and
$\Psi'$ is on the first $\operatorname{rk}A'$ columns of the same
invertible residue matrix $k$; their values differ by
$\chi_{\eta_\xi}(\det k)$.  Thus the match is precisely the
inverse-row/forward-column match of Section~\ref{sec:chain-squares},
including its determinant sign.  Expanding these residue functions
in point indicators gives the upper and lower block point data
used there.  A point with nonzero upper weight has full row rank,
and one with nonzero lower weight has full column rank.

For completeness, the character needed when the two upper edge
kernels are multiplied is also common to the two lower edges.
Write $b_1,b_2$ for their characters on $A$, and $b'_1,b'_2$
for the characters on $A'$ in the third and fourth rows of the
table.  The products just proved give
$b_1b'_1=b_2b'_2$.  Therefore
$\chi_0=b_1/b_2$ satisfies
$b_2\chi_0=b_1$ and $b'_1\chi_0=b'_2$.
Evaluate exchange at $g_1\oplus g_2$, multiply by the two
automorphic forms and $\chi_0(\det g_2)$, and integrate.
The full-rank support, the rank-zero bound of
Proposition~\ref{hyp:ex-analytic}, and the rapid decay of the
forms justify this operation.  Equivalently, the estimates in
Lemmas~\ref{ss:theta-growth} and \ref{ss:absolute-transpose}
justify both orders of integration.  The residue sums are finite.
The signed tensor identity now identifies the two integrals with
the pairings of the two composites of lifts.

Proposition~\ref{c9:grid-matching} and
Theorem~\ref{c9:local-projectors} verify the prescribed real
types on all four edges.  The polynomial convolution calculation
in Section~\ref{sec:chain-squares}, extended from polynomial
vectors to $w$ by Schwartz continuity, replaces the upper real
vector by the prescribed one with a scalar $k_{i,n}$ independent
of the twist, point data and automorphic vectors.  Before any
division by that scalar the resulting identity is
\[
 \sum_y\Psi'(y)\Theta'_y
       =\frac{k_{i,n}}{c_\xi^{\rm ex}}
          \sum_x\Psi(x)\Theta_x.
\]
This establishes the actual square.  Applying the finite weighted
graph calculation \eqref{eq:forward-square} gives its stated row
weights.  Its exchange modulus is
\[
 |c_\xi^{\rm ex}|^2
   =C Q_R^{d_z^2}\prod_{\ell=1}^{d_z}
                 |L^{C_R}(\ell,\eta_\xi)|^2,\qquad C>0,
\]
with $C$ independent of $\xi$.  In triangle $z=0$, dividing by
the untwisted formula gives
\eqref{eq:triangle-forward-modulus}.  Nonvanishing of $k_{i,n}$
on a nonzero good base is then proved by the first-edge and row
induction in Section~\ref{sec:chain-composition}; it has not been
assumed in obtaining the square.

For the reversed square, the exterior space is the sum of the
nodes $(i+1,n)$ and $(i,n+2)$, and both partners have rank
$N_0(n+1)$.  The sign identity gives the same exterior negative
count, and the weight and character calculations above apply with
the same total rank.  Here $e=0$, so the exchange modulus is
independent of the twist.  Passing to the actual adjoint uses the
two kernel reversals \eqref{eq:triangle-kernel-reversal} and the
raw finite Fourier multiplier \eqref{eq:reverse-square-gauss}.
Their exponents are
$-N_0N_1-t_0(t_0+2N_0)+N_1N_2=t_0^2$.
This gives \eqref{eq:triangle-adjoint-modulus}, retaining the
central translations and all unitary determinant characters.
\end{proof}

The real projections, forward and adjoint square laws, first-edge
norm, row recursion and finite level cancellation used above are
therefore established for the prescribed triangular data.  The signed
turn comparison for the integral complement is treated separately in
Section~\ref{sec:auxiliary-forms}.

\Needspace{12\baselineskip}
\begin{theorem}[Chain determinant]\label{thm:chain-determinant-factorization}
For the actual lower chain and single lifts, their Gram determinants are positive.
There is an integer \(e\) such that, for every \(m\)-fold twist,
\begin{equation}\label{eq:chain-factorization}
 \frac{Z(\xi)}{Z(1)}
 =\left(\operatorname{Nm}\mathfrak q(\xi)^{e/2}
        \prod_{1\le i<j\le m}\rho^{\rm quot}_{ij}(\xi)\right)^D
       \prod_{j=1}^m\frac{Z_j(\xi^j)}{Z_j(1)},
\end{equation}
where \(Z(\xi)=\det(\Theta_\xi^*\Theta_\xi)\) and
\(Z_j(\vartheta)=\det(u_{j,\vartheta}^*u_{j,\vartheta})\) in the original
Hermitian metrics.
\end{theorem}
\begin{proof}
If \(D=0\), use the empty determinant convention and take any integer \(e\).
Assume \(D>0\). The first-edge norm and the forward induction prove that
\(\Theta_\xi\) is injective; its last-level realization is injective by
\eqref{eq:chain-class-metric}. The single lifts are injective by
Proposition~\ref{prop:edge-norm}. All their Gram determinants are therefore
positive.

Put \(t=t_0\). By \eqref{eq:triangle-forward-modulus} and
\eqref{eq:triangle-adjoint-modulus}, each cell contributes
\[
 \frac{|\epsilon_{i,n}(\xi)\beta_{i,n}(\xi)|}
      {|\epsilon_{i,n}(1)\beta_{i,n}(1)|}
 =\operatorname{Nm}(Q_\xi)^{t^2}
           \rho^{\rm quot}_{i+1,i+n+2}(\xi).
\]
The cell bijection after \eqref{eq:chain-weighted-gram} and
Proposition~\ref{prop:triangular-gram} therefore give
\[
 \left|\frac{\kappa(\xi)}{\kappa(1)}\right|
 =\operatorname{Nm}(Q_\xi)^{\binom m2t^2}
           \prod_{1\le i<j\le m}\rho^{\rm quot}_{ij}(\xi).
\]
The first-edge constants and chosen-place factors cancel. Since
\(h_m=mrt+\binom m2t^2\), equation~\eqref{eq:chain-actual-gram} gives
\[
 \left|\frac{c(\xi)}{c(1)}\right|
 =\operatorname{Nm}(Q_\xi)^{-mrt}
           \prod_{1\le i<j\le m}\rho^{\rm quot}_{ij}(\xi),
 \qquad e=-2mrt.
\]
Neither \(c(1)\) nor any \(c(\xi)\) is zero, since
\eqref{eq:chain-actual-gram} has invertible left side.

On the common finite Hecke module, equal multiplicities identify
\(\det\mathcal R_j^V(\xi^j)\) with the determinant of
\(\mathcal R_j(\xi^j)\) on \(G_j\). Taking determinants in
\eqref{eq:chain-actual-gram} and in the single-lift norm formula gives
\begin{align*}
 Z(\xi)&=|c(\xi)|^D c_Q^{mD}
                   \prod_{j=1}^m\det\mathcal R_j(\xi^j),\\
 Z_j(\xi^j)&=(A_jc_Q)^D\det\mathcal R_j(\xi^j).
\end{align*}
The \(A_j\) are positive and twist-independent. The use of \(|c(\xi)|\) in
the first line is justified by taking the absolute value of the
determinant equality; the determinants of the individual spherical
operators are positive by the second line. An \(m\)-fold twist retains
the same conductor in each power \(1,\ldots,m\), so the same \(c_Q\) occurs
in all these formulas. Dividing cancels the sharp finite factor:
\[
 \frac{Z(\xi)}{\prod_jZ_j(\xi^j)}
       =\left|\frac{c(\xi)}{\prod_j A_j}\right|^D.
\]
Divide once more by this identity at the trivial twist and insert the
displayed modulus ratio. This proves \eqref{eq:chain-factorization}.
\end{proof}

The signed height estimate uses only that the auxiliary norm has valuation zero at the
permitted embedding and that there are at most \(m^2t_0\) ramified ratio
factors in this product. Both statements hold in the present convention.

\subsection{Vanishing periods and integral frames}\label{sec:false-lift-periods}
Let $W$ have rank $r_0$ and let $V=I_n$.  Write $C$ for the
chosen split places, $Q$ for the twist places and
$\Sigma=C\cup Q\cup\bar C\cup\bar Q$.  The test space consists of
Schwartz vectors whose finite components off $\Sigma$ are the prescribed
vacua.  All forms in this subsection have the level and character of the
actual descent pair.  In particular their scalar coefficient functions
are right invariant under the integral group off $\Sigma$.

We first identify the finite action used in extending a vanishing
statement from the block datum.  At a selected place write
$Z=(A;B)\in M_{n\times r_0}(E_w)$, where $A$ comprises the chosen
$r_0$ rows.  The block function is
\[
 \Psi_{\rm bl}(Z)=
 \one_{Z\text{ integral at }C\cup Q}
 \prod_{w\in C}\one_{Z\equiv(I_{r_0};0)\bmod w}
 \prod_{w\in Q}\chi_w(\det A\bmod w).
\]
Characters are extended by zero on nonunits.  The finite target
character in the descent pairing is unramified; it is a power of
$\upsilon_1$.  Thus the full pair operator of an integral target point
$k$ sends $\Psi(Z)$ to $\Psi(k^{-1}Z)$ and fixes the off-level vacuum.
There is no determinant half-density at such a point, since
$|\det k|=1$, and the unramified splitting character is one on its
determinant.  If $\mathcal R(k)$ is right translation of the algebraic
form and $B(\Psi,y)$ denotes its descent pairing with a fixed real
polynomial and source point, equivariance gives
\[
 B\bigl(\Psi(k^{-1}\,\cdot),\mathcal R(k)y\bigr)=B(\Psi,y).
\]
Here $B$ is linear in $\Psi$ and conjugate-linear in $y$.
For the actual level group $J$, with level character $\eta$, this becomes
\[
 B\bigl(\bar\eta(k)\Psi(k^{-1}\,\cdot),y\bigr)=B(\Psi,y),
 \qquad k\in J.
\]
The level fixes the inclusion column block at $C$ and is block lower
triangular at $Q$; on its top block $s_w$ its character is
$\chi_w(\det s_w)^{-1}$.  More generally a maximal-level element with
first columns $(s_w;0)$ at $C$ and top rows $(s_w,0)$ at $Q$ acts by
\[
 \mathcal A(s)y=
 \left(\prod_{w\in C\cup Q}\chi_w(\det s_w)^{-1}\right)
             \mathcal R_C((s_w)_{w\in C})y,
\]
where $\mathcal R_C$ is the chosen residue-group action, including its
specified character.  To verify this equality, divide the element by a
lift of $\operatorname{diag}(s_w,I)$ at each chosen place.  The quotient
fixes the inclusion columns there, has the indicated triangular form at
$Q$, and belongs to $J$.  Applying its level character gives exactly the
displayed factors.  These are identities for the signed data, not
additional covariance hypotheses.

Call $Z$ admissible for the block orbit if $A$ is invertible and
$BA^{-1}$ is integral, and is zero modulo $w$ when $w\in C$.
\begin{lemma}[Hyperplane extension]\label{lem:hyperplane-extension}
Suppose the descent pairing for the prescribed block datum vanishes for
every real polynomial and every source point.  Suppose the weighted
hyperplane sums at the chosen places kill the form, and that
$\chi_w\ne1$ at every $w\in Q$.  Then the pairing vanishes for every
Schwartz--Bruhat datum at the selected finite places, with the prescribed
vacuum elsewhere.
\end{lemma}
\begin{proof}
It suffices to treat indicators of sufficiently small scalar-lattice
cosets.  If $A$ is singular, choose a primitive integral row $u$ with
$uA=0$ and put $u'=0$.  If $C_0=BA^{-1}$ is nonintegral, take a row of
minimum entry valuation $-h<0$ and put
\[
 u=-\varpi_w^h(C_0)_j,\qquad u'=\varpi_w^h e_j^{\mathsf T}.
\]
Then $uA+u'B=0$, $u$ is primitive and $u'\equiv0\pmod w$.
At a chosen place, if $C_0$ is integral with nonzero reduction, the same
construction with $h=0$ applies.  Put $\lambda=\bar u\ne0$ and
\[
 H_\lambda=\{I+v\lambda:1+\lambda v\ne0\}.
\]
For a lift $\widetilde v$, the full target shear
\[
 k_v=I+\binom{\widetilde v}{0}(u,u')
\]
fixes $Z$, has determinant $1+u\widetilde v\in\mathcal O_w^\times$,
and preserves every scalar-lattice coset centered at $Z$.  At a chosen
place its first columns have top block $I+v\lambda$; at a twist place
$u'\equiv0$ gives the required top rows as well.  Choose the identity at
the other selected places and the dual inverse at the conjugate place.
This produces an actual integral unitary point.  The covariance just
proved identifies its action on the form with $\mathcal A(I+v\lambda)$.
Every term in the pairing of the corresponding sum is consequently the
original pairing.  At a chosen place the sum kills the form by
hypothesis.  At a twist place its chosen action is trivial and
\[
 \sum_{s\in H_\lambda}\chi_w(\det s)^{-1}
 =|k_w|^{r_0-1}\sum_{a\in k_w^\times}\chi_w(a)^{-1}=0.
\]
Thus $|H_\lambda|$ times the original pairing is zero.  This proves
vanishing on every bad coset.

For an admissible center, right multiplication by $A^{-1}$ gives
$(I;C_0)$.  The source point effecting this change is supported on the
selected places and their conjugates.  In the full pair model its
scalar is
\[
 \widetilde1_n(\det A^{-1})^{-1}|\det A^{-1}|_{\mathbb A_E}^{n/2}\ne0,
 \qquad \widetilde1_n(z)=\upsilon(z)^{-n},
\]
with determinants taken in the selected polarization.  Thus this change
preserves vanishing.  Integral completion of columns shows that the
orbit $\mathcal O=J(I;0)$ consists exactly of the integral matrices
congruent to $(I;0)$ at $C$ and having invertible top block at $Q$.
The completion matrix is $(A\ 0;B\ I)$; its determinant is $\det A$.
The function $\Psi_{\rm bl}$ on this orbit satisfies
$\Psi_{\rm bl}(j(I;0))=\bar\eta(j)$, and $\eta$ is trivial on the
stabilizer of $(I;0)$.

Average a test function supported in $\mathcal O$ by
\[
 (P_\eta f)(Z)=\int_J\bar\eta(j)f(j^{-1}Z)\,dj,
 \qquad \operatorname{vol}(J)=1.
\]
For $j_0\in J$, substitution $j=j_0k^{-1}$ gives
\[
 (P_\eta f)(j_0(I;0))
 =\bar\eta(j_0)\int_J\eta(k)f(k(I;0))\,dk.
\]
The average is therefore a scalar multiple of the actual block function,
and covariance leaves its pairing unchanged.  The block vanishing
hypothesis kills this average.  Small enough neighborhoods of every
admissible center are contained in the source translate of this orbit.
A finite partition of the compact support into such cosets, followed by
tensoring at the finitely many selected places, proves the lemma.
\end{proof}

\paragraph{The bottom and the adapted zero term.}
Let $y$ be an algebraic form with normalized descent zero, and let $Y$
be the conjugate of one of its scalar matrix coefficients.  The fitted
real types and Lemma~\ref{lem:polynomial-convolution} give vanishing with
the block datum for every real polynomial.  At rank one this is also
immediate from compact Fourier projection: the selected source circle
character fixes the polynomial degree at every infinite place and the
target representation is the corresponding one-row Schur module.
Lemma~\ref{lem:hyperplane-extension}, polynomial density and continuity
of theta integration over the compact quotient $[U(I_n)]$ now give
vanishing for every test vector in the stated space.  The continuity
follows from Lemma~\ref{f1:lem:sl-theta} and its uniform versions on a
compact set of representatives; hence density is used in the Schwartz
topology in which the integral is continuous.

For $W_p=W\oplus\mathbb H^p$ use the tautological adapted splitting over
$W$, and for successive steps its splitting over $W_{p-1}$.  The finite
frames have integral entries and integral inverses; their real frames
are orthonormal.  On the Hom space the induced change of coordinates is
the Kronecker product of that frame with the conjugate dual frame of
$I_n$.  It has the same two properties.  The mixed model is consequently
the actual model of Theorem~\ref{f1:thm:mx-model}, with its fixed
self-dual measures.

In these coordinates the zero slice $C_D$ consists of a partial Fourier
transform followed by evaluation at zero in the split variables.
The finite vacuum is the self-dual lattice indicator with its prescribed
Heisenberg characteristic.  Fourier inversion on the self-dual lattice
and evaluation at zero give the lower vacuum multiplied by a nonzero
fixed scalar.  Equivalently, the whole vacuum slice is
\[
 C_D(x)V_{0,W_p\!,V}
   =c_D\,|\operatorname{vac}(t_D^*x)|^2V_{0,W_{p-1}\!,V},
 \qquad c_D\ne0.
\]
Here $t_D$ is the just-described Hom coordinate matrix.  The finite
factor of $|\operatorname{vac}|^2$ is the integral-lattice indicator and
its real factor is a positive Gaussian.  This formula follows on a
simple tensor by Fourier inversion and the Gaussian integral; the
normalization of the common model fixes $c_D$.  In particular
\[
 C_D\,\operatorname{pr}_{\Sigma^c}
   =\operatorname{pr}_{\Sigma^c}C_D.
\]
Thus the zero slice preserves the prescribed off-level test space.

The unipotent center acts on a mixed term indexed by
$x\in\operatorname{Hom}_E(E^p,I_n)$ through its Gram character.  Fourier
orthogonality gives
\[
 \int_{[Z]}\psi\bigl(\operatorname{Tr}(Zx^*x)\bigr)\,dZ
       =\one_{x^*x=0}=\one_{x=0};
\]
the last equality follows from definiteness.  The fixed sign and
imaginary element in the central character multiply both its frequency
and the Fourier coefficient, so the zero-frequency assertion is
unchanged.  This proves the zero-term law in the signed model.

Here is its precise use at an arbitrary source point.  Write, by
Iwasawa decomposition for this splitting,
$g\kappa=n_Dm_D(u,g_0)$, with $\kappa$ in the standard compact group,
and put $\Phi'=\omega(\kappa^{-1},1)\Phi$.  The zero-slice laws are
\[
 C_D\omega^{a\upsilon_1,1}(g,h)\Phi
 =\widetilde1_n(\det u)^{-1}|\det u|_{\mathbb A_E}^{n/2}
       \omega^{a,1}(g_0,h)C_D\Phi'.
\]
The unipotent acts trivially at the zero slice; the displayed
half-density and character are its Levi factors.  The compact point
preserves the off-level vacuum, as does $C_D$.  Therefore, if all
descents to $W_{p-1}$ vanish, the integral against $Y$ of this zero term
is zero for every $g$ and every allowed $\Phi$.

\paragraph{Boundedness at a plane step.}
We give the bound needed for the Hecke argument directly.  Put
$\theta_D^0=\theta_{W_{p-1}\!,V}\circ C_D$.  The preceding identity
allows the descent to be written, for every rational $\gamma\in U(W_p)(F)$,
as
\[
 F_\Phi(g)=\int_{[U(I_n)]}
   (\theta_{W_p\!,V}-\theta_D^0)
          \bigl(\omega(\gamma g,h)\Phi\bigr)Y(h)\,dh.
\]
It suffices first to take $\Phi=v\otimes\phi_f$ with polynomial $v$
and fixed Schwartz--Bruhat $\phi_f$.  The target quotient is compact,
so $Y$ is bounded and its points $h$ can be restricted to a compact set
of representatives.  Let $H(g)$ be the inverse first minimum, cut off
at one, of the source lattice moved by $g$, as in
Section~\ref{f1:sec:ex-slices}.  Reduction and
Lemma~\ref{f1:lem:sl-theta} give constants $A,C$ with
\[
 |\theta_{W_p\!,V}(\omega(g,h)(v'\otimes\phi_f))|
       \le C H(g)^A p_A(v')
\]
uniformly for these $h$.  This is the moderate-growth proof of
Proposition~\ref{f1:prop:sl-moderate} with the varying group in the
source position; it uses rational invariance and the same pair
covariance.

When $H(g)$ is large, the moved source lattice has a nonzero short
isotropic vector.  Indeed its Hermitian norm is an algebraic integer;
if the vector is sufficiently short at all real places, the absolute
norm of a nonzero such integer would be less than one.  Witt extension
carries that vector to the fixed isotropic vector $k_D$ of $D$.
After a rational translation $\gamma$, $k_D$ belongs to the moved
finite lattice and
$|g_\infty^{-1}\gamma^{-1}k_D|\le c/H(g)$.
The finitely many bounded-height cases are covered by reduction and the
moderate bound.

For $b\in I_n(\mathbb A_E)$ put
$L_b=b\langle k_D,\cdot\rangle$.  These maps form an isotropic
Heisenberg subgroup.  The zero term is its probability average:
\[
 \theta_D^0(\Psi)=\int_{I_n(E)\backslash I_n(\mathbb A_E)}
                           \theta_{W_p\!,V}(\rho(L_b)\Psi)\,db.
\]
Consequently, for every positive integer $j$,
\[
 (\theta-\theta_D^0)(\Psi)=
 \int_{[I_n]^j}\theta\left(
             \prod_{a=1}^j(1-\rho(L_{b_a}))\Psi\right)\,d\mathbf b.
\]
To check this formula, expand the product.  Every nonempty subset of
translations averages to the same zero term, and their coefficients sum
to $-1$.

Choose representatives $b=b_\infty+b_f$ with $b_\infty$ bounded and
$b_f$ in a fixed sufficiently small integral lattice.  Such
representatives exist by additive strong approximation.  Since
$k_D$ is integral in the moved source lattice and $h$ stays in a compact
set, the finite part of
\[
 h^{-1}L_b\gamma g=(h^{-1}b)
               \langle g^{-1}\gamma^{-1}k_D,\cdot\rangle
\]
fixes $\phi_f$ after this one fixed choice of the lattice of $b_f$.
Its real norm is at most $c'/H(g)$.  Move these operators across
$\omega(\gamma g,h)$ and apply
Lemma~\ref{f1:lem:sl-seminorms}(2) repeatedly.  The integrand is bounded
by
\[
 C_j H(g)^{A-j}p_{A+j}(v).
\]
Taking $j\ge A$ proves a uniform bound for the theta kernel minus its
zero term.  Integration against the bounded $Y$ on the compact target
quotient proves that $F_\Phi$ is bounded.  No assertion that a tower
descent is already cuspidal is needed in this step.

\paragraph{The signed spherical transfer.}
Let $w\notin\Sigma$ be split, $q=|k_w|$, $m'=r_0+2p$, and
$h=n-m'$.  For a norm-one character $a$ define
\[
 \widetilde a_d(z)=a(z/\bar z)\upsilon(z)^{-d},\qquad
 \alpha=q^{m'/2}\widetilde a_{m'}(\varpi_{\bar w}),\qquad
 \beta=q^{n/2}\widetilde1_n(\varpi_{\bar w}),
\]
where here $a$ is the character of the $p$th tower pair.  It is
unramified at $w,\bar w$, so $|\alpha|=q^{m'/2}$ and
$|\beta|=q^{n/2}$.  These are the full signed characters and
half-densities, not bare oscillator multipliers.

For a residue subspace $U$ of dimension $i$, choose its elementary
coset matrix $\gamma_U$, whose determinant has valuation $i$ and whose
reduction has kernel $U$.  In the selected Schr\"odinger polarization,
the target action of $\gamma_U^{\mathsf T}$ on the vacuum is
\[
 \alpha^i\one_{X^{\mathsf T}\gamma_U^{-1}\text{ integral}},
\]
and the source action of $\gamma_U^{-1}$ is
\[
 \beta^i\one_{X\gamma_U^{-1}\text{ integral}}.
\]
These follow from the change-of-variables formula for the signed
Schr\"odinger action: a determinant of valuation $i$ contributes its
unramified character times $q^{di/2}$.  For an integral residue matrix
$X$ of rank $d$, the respective conditions mean that $U$ lies in the
kernels of $X^{\mathsf T}$ and $X$.  Their counts are
$\genfrac{[}{]}{0pt}{}{n-d}{i}_q$ and
$\genfrac{[}{]}{0pt}{}{m'-d}{i}_q$.  For a nonintegral $X$ both sides
vanish.  Thus the pointwise vacuum identity is the finite identity
\[
 \prod_{a=0}^{n-d-1}(1-q^a Z)
 =\prod_{a=0}^{h-1}(1-q^a Z)
       \prod_{a=0}^{m'-d-1}(1-q^{h+a}Z).
\]

Move the target Hecke sum through the theta integral by changing
$h\mapsto h\gamma_U^{-1}$.  Unitary inversion interchanges $w$ and
$\bar w$ and transposes the split matrix, exactly as in the two vacuum
formulas.  Thus the scalar coefficient $Y$, if killed by $P_n(X)$ at
$w$, has descent satisfying
\[
 \prod_{a=0}^{h-1}(1-q^aX_0)P_{m'}(X')F_\Phi=0,
 \qquad X_0=\alpha X,\qquad X'=q^h\alpha\beta^{-1}X.
\]
In the application $Y$ is a conjugated algebraic coefficient, so $X$ is
the conjugate of its algebraic Hecke root.  This accounts for the
conjugation in the Hermitian adjoint; the bilinear integral just used
requires no additional conjugation of $X$.

The actual root has modulus $|X|=q^{1-n+r_0/2}$.  For $1\le p\le N$,
the numerical condition $2r_0+2N+3<n$ gives
\[
 q^h|X_0|=q^{1-p}\le1,\qquad
 q^{m'+1}|X'|=q^{(2r_0+2p+4-n)/2}\le1.
\]
Every factor $1-q^aX_0$, $a<h$, is nonzero.  The boundedness just proved
and Lemma~\ref{lem:small-root} kill $F_\Phi$.  Polynomial density and
continuity of each fixed-point theta integral extend this to all
Schwartz data.  Induction proves vanishing through $W\oplus\mathbb H^N$
with the exact character $a_W\upsilon_1^N$.

\begin{lemma}[Integral orthonormal frames]\label{lem:integral-frame-orbit}
At every finite place of $F$, integral ordered frames with Gram matrix $I_N$ in the standard rank-$n$ unimodular Hermitian lattice belong to one integral unitary orbit.
\end{lemma}
\begin{proof}
At a split place represent the frame by $(X,X')$ with $X'^{\mathsf T}X=I_N$. The left inverse $X'^{\mathsf T}$ makes the columns of $X$ primitive. Extend them to an integral basis $g$. Applying $(g^{-1},g^{\mathsf T})$ sends the pair to $(\binom{I_N}{0},\binom{I_N}{C})$ for an integral $C$. The element
\[
 h=\begin{pmatrix}I_N&C^{\mathsf T}\\0&I_{n-N}\end{pmatrix},\qquad
 h^{-\mathsf T}=\begin{pmatrix}I_N&0\\-C&I_{n-N}\end{pmatrix}
\]
fixes the first matrix and sends the second to $\binom{I_N}{0}$. At an inert place the frame spans a unimodular direct summand, and its orthogonal complement is unimodular of rank $n-N$. The orthonormal basis argument of Lemma~\ref{lem:finite-frames} identifies the two complements and extends the isometry of frames. There are no ramified finite places of $E/F$. In particular every place above two splits because $2$ splits in $K$ and $E=FK$.
\end{proof}

\begin{proposition}[Separation on the frame orbit]\label{prop:frame-orbit-separation}
Let $V=I_N\oplus I_l=I_n$.  Suppose a continuous automorphic function
$Y$ is right invariant under the integral group off $\Sigma$, and all
its descents to $\mathbb H^N$, with full pair character
$(\upsilon_1^N,1)$, vanish for arbitrary test vectors at $\Sigma$ and
infinity and the vacuum elsewhere.  Then for every
$h_1\in U(I_N)(\mathbb A_F)$,
\[
 \int_{[U(I_l)]}Y(\operatorname{diag}(h_1,h_2))\,dh_2=0.
\]
\end{proposition}
\begin{proof}
For the tautological splitting of $\mathbb H^N$ the residual space is
zero.  Its mixed model is the scalar Schr\"odinger model on
$M_{n\times N}(\mathbb A_E)$.  Fix the common model's self-dual scaling
idele $\alpha_0$.  At the Siegel Levi point with matrix $\alpha_0 h_1$,
the rational summand indexed by a frame $\xi$ has mixed argument
$\alpha_0 h^{-1}\xi h_1$.  Its scalar is the nonzero Levi factor
\[
 \widetilde1_n(\det(\alpha_0h_1))^{-1}
               |\det(\alpha_0h_1)|_{\mathbb A_E}^{n/2}.
\]
The residual pair action is the identity, because its source has rank
zero.  The rank twist $\upsilon_1^N$ is exactly the one removed by these
$N$ hyperbolic planes.  The vacuum formula above shows that, after
rescaling its argument by $\alpha_0$, the finite test function off
$\Sigma$ is the indicator of integral matrices.  At the other places
the mixed realization allows every Schwartz--Bruhat function, and at
infinity every Schwartz function.  Thus all functions $\phi$ of this
form are actual mixed test vectors, up to the fixed nonzero scalar.

Take the central Fourier coefficient at Gram matrix $I_N$.  The signed
central law proved above selects exactly $\xi^*\xi=I_N$.  Rational Witt
extension gives
\[
 \{\xi\in M_{n\times N}(E):\xi^*\xi=I_N\}
       =U(I_n)(F)\xi_0,
\]
where $\xi_0$ is the standard inclusion and its stabilizer is
$U(I_l)(F)$.  The sum of absolute values of the mixed terms is uniformly
bounded on the compact target quotient for every fixed test vector, by
Proposition~\ref{f1:prop:sl-expansion}.  We may therefore interchange
the Fourier integral, theta sum and target integral.  Cancelling the
nonzero Levi factor and unfolding gives
\begin{align*}
 0&=\int_{[U(I_n)]}Y(h)
             \sum_{\xi^*\xi=I_N}\phi(h^{-1}\xi h_1)\,dh\\
  &=\int_{U(I_l)(\mathbb A_F)\backslash U(I_n)(\mathbb A_F)}
           \phi(h^{-1}\xi_0 h_1)I_Y(h)\,d\dot h,\\
 I_Y(h)&=\int_{[U(I_l)]}Y(h_2h)\,dh_2.
\end{align*}
The quotient measure $d\dot h$ is defined by disintegrating the fixed
Haar of $U(I_n)$ over the fixed Haar of $U(I_l)$.  Hence this equality
has no unrecorded quotient-volume scalar.

First take $h_1=1$.  Off $\Sigma$ the support is the integral frame
orbit; Lemma~\ref{lem:integral-frame-orbit} makes it one integral
unitary orbit.  The function $I_Y$ is right invariant under that group.
At the remaining finite places every compactly supported locally
constant test on the frame orbit extends to an ambient
Schwartz--Bruhat function: cover its support by finitely many clopen
sets on which it is constant and refine them disjointly.  At infinity
the frame orbit is a compact smooth submanifold; a tubular neighborhood
and a smooth compactly supported cutoff extend its smooth functions to
ambient Schwartz functions.  Tensor products of these tests separate
continuous functions on the quotient by the off-level integral group.
Indeed a nonzero value of $I_Y$ has a neighborhood on which a test of
constant phase gives a nonzero integral.  Therefore $I_Y$ vanishes on
the orbit integral off $\Sigma$, in particular at $1$.

For general $h_1$, put $a=\operatorname{diag}(h_1,1)$, so
$a\xi_0=\xi_0h_1$.  Substitute $h=ah'$ in the last integral.  The two
blocks commute, and left translation preserves the quotient measure.
The tests become $\phi(h'^{-1}\xi_0)$ and the function becomes
$I_Y(ah')$.  It retains the same right off-level invariance.  The
preceding separation gives $I_Y(a)=0$, which is the required period.
\end{proof}

\paragraph{The false-lift block period.}
Take a last-block datum $\phi_2$ for $(W,I_l)$ with full pair characters
$(a_W,b)$, and fix its source point $g$.  There is a datum $\phi_1$ for
$(W,I_N)$ with characters $(a_W,b^{-1})$, vacuum off $\Sigma$, such
that $\theta_{\phi_1}(g,h_1)\ne0$.  Here is a proof which does not
require a vacuum theta constant to be nonzero.  The image of the vacuum
under $\omega(g,h_1)$ is a nonzero vector.  If its theta evaluation
vanished after every real Heisenberg translation, rational invariance
would imply vanishing after every real-plus-rational translation.
These translations are dense adelically, so continuity would imply
vanishing after every Heisenberg translation.  In the Schr\"odinger
model these evaluations separate vectors, by Fourier inversion of the
lattice sum.  This contradicts the vector's being nonzero.  Pull the
chosen real translation back through $\omega(g,h_1)$.  It is again
real and so leaves every finite vacuum condition intact.

Let $\gamma$ be any finite target translation supported on $\Sigma$.
The product vector $\phi_1\boxtimes\phi_2$ has characters $(a_W,1)$
on $(W,I_n)$: the two source determinant characters $b^{-1},b$
cancel.  Put
\[
 Y_1(h)=Y(h\gamma)\theta_{\phi_1\boxtimes\phi_2}(g,h).
\]
It is automorphic and right invariant off $\Sigma$.  Multiplying its
theta factor by an arbitrary split-source kernel for $\mathbb H^N$
gives the kernel for $W\oplus\mathbb H^N$ with characters
$(a_W\upsilon_1^N,1)$.  This is the tensor identity of the fixed
oscillator model: the Hom spaces are an orthogonal direct sum, the
vacua tensor, the determinant exponents add, and the rational theta
sum is the product of the two sums.  Translation by $\gamma$ moves
only an allowed finite datum.  The tower vanishing therefore kills all
split-source descents of $Y_1$.

Apply Proposition~\ref{prop:frame-orbit-separation} and factor the
block-diagonal theta value.  It gives
\[
 0=\theta_{\phi_1}(g,h_1)
       \int_{[U(I_l)]}
          Y(\operatorname{diag}(h_1,h_2)\gamma)
                         \theta_{\phi_2}(g,h_2)\,dh_2.
\]
Division by the chosen nonzero first factor proves the last-block
period.  Conjugating gives the equivalent formula with the conjugate
theta kernel and the un-conjugated algebraic coefficient.  All
products and integrals are absolutely convergent over the definite
target quotient.  In the four-block application $r_0=1$, $N=20$, and
the rank condition is exactly $45<2z$.

\subsection{Period pairings and integral images}\label{sec:period-pairings}
Consider the actual rank-one main pair with target rank $n=2z$ and row
lengths $l_\tau$.  Divide its ordered coordinates into blocks of lengths
$12,4,4,n-20$.  The last three pairs are flat: their row lengths and
determinant exponents are zero.  Denote their ranks by
$b_1=n-20$, $b_2=b_3=4$ and their full source characters by
$b_1^{\rm char},b_2^{\rm char},b_3^{\rm char}$.  Only the second block
carries the auxiliary twist $\vartheta$.  The first block has character
$b_{12}$, and the prescribed factorization is
\[
 b_{12}b_2^{\rm char}b_3^{\rm char}b_1^{\rm char}=b_X.
\]
Every target character is one.  These are the characters of the full
pair action, including the splitting characters of
Section~\ref{sec:kernel-norms}.

\paragraph{The integral point form.}
For exponents $\alpha_{\tau i}$ supported on the first twelve coordinates
and with $\sum_i\alpha_{\tau i}=l_\tau$, put
\[
 A_\alpha=\prod_{\tau\in\Phi}\frac{l_\tau!}{\prod_{i=1}^{12}\alpha_{\tau i}!}.
\]
In the actual flag-minor basis $p_T$ of the one-row value representation,
let $c_\alpha$ have coordinates $[X^\alpha]p_T(X)$.  They are integers.
Equivalently, in the monomial indexing of \eqref{eq:one-row-weyl} this
is the coordinate unit vector at $\alpha$.  Its polynomial is
\[
 \mathcal P(c_\alpha)=A_\alpha X^\alpha.
\]
In a tensor-word realization its image is the sum of all words of that
content.  This description does not replace the Weyl value lattice by
the monomial-coefficient lattice.  The representation fixes
$c_\alpha$ whenever the first twelve columns of its matrix are the
corresponding columns of the identity.  Indeed the transposed
substitution fixes the monomial, and the coefficient-vector action is
the dual of that substitution; the determinant exponent here is zero.
This argument works over every characteristic-zero field.

At a chosen place take the residue column
\[
 Y_w=(x_{0,w};e_2;e_3;e_1),
\]
where the three $e_j$ are the standard inclusion columns of the flat
blocks.  The column is nonzero, since its last block is $e_1$.
At every twist place choose the distinguished row $e$ in the second
four-dimensional block.  Extend $Y_w$ to a residue basis at the chosen
places, and take a permutation matrix with $e^{\mathsf T}k_0$ equal to
the original inclusion row at the twist places.  Lifting these
matrices integrally, and taking the dual inverse at each conjugate
place, gives
\[
 k_0\in U(I_n)(\mathbb A_{F,f}),\qquad
 k_0=1\text{ off }\Sigma,\qquad
 k_0E_{\rm incl}=Y_w\text{ at }C,\qquad
 e^{\mathsf T}k_0=E_{\rm incl}^{\mathsf T}\text{ at }Q.
\]
Thus the block datum $\Psi_{\rm bl}(k_0^{-1}Z)$ is exactly the
indicator of $Y_w$ at the chosen places times
$\prod_{w\in Q}\chi_w(e^{\mathsf T}Z)$ at the twist places.  This
identity is an equality of finite functions, including their values
zero on nonunits.

Here is the point-form construction with its stabilizers included.
For the actual level $K$, level character $\eta$, and rational weight
action $\rho(\gamma)=R((\tau(\bar\gamma))_\tau)$, define
\[
 \delta_x(v)(g)=
 \sum_{\substack{\gamma\in U(I_n)(F)\\x^{-1}\gamma g\in K}}
       \eta(x^{-1}\gamma g)\rho(\gamma^{-1})v.
\]
The sum is finite, since the definite rational group meets a compact
finite-adelic set in finitely many points.  Changing the summation
variable proves \eqref{eq:form-equivariance}.  If
$\Gamma_x=U(I_n)(F)\cap xKx^{-1}$ and $d_x=|\Gamma_x|$, then for
any form $Y$ of this weight and character each of the $d_x$ terms at
$x$ satisfies
\[
 \bigl\langle\eta(x^{-1}\gamma x)\rho(\gamma^{-1})v,Y(x)\bigr\rangle_G
       =\langle v,Y(x)\rangle_G.
\]
This follows from the unitarity of $\rho$ and the relation
$\rho(\gamma)Y(x)=\eta(x^{-1}\gamma x)Y(x)$.
The factor $d_x$ cancels the reciprocal stabilizer weight in the class
pairing.  Consequently
\[
 \langle\delta_x(v),Y\rangle=\langle v,Y(x)\rangle_G.
\]
The stabilizer sum, rather than its average, is what gives both this
identity and integrality.  No condition that $v$ itself be fixed by the
stabilizer is required.

For completeness, fix a finite embedding $\iota$ and a summand at
$g=\gamma^{-1}xk$.  Its transported value is
\[
 \iota(\eta(k))R(A_\iota(k^{-1}))
                    R(A_\iota(x^{-1}))\iota(v).
\]
The first factor is a root of unity, and the second factor and its
inverse have integral entries.  The ultrametric inequality therefore
bounds the gauge of the entire sum by the gauge of $v$ at $x$.
For
\[
 h=\operatorname{diag}(I_{12},h_2,h_3,h_1),\qquad
 F(h_1,h_2,h_3)=\delta_{hk_0}(c_\alpha),
\]
the point $h^{-1}$ fixes $c_\alpha$ at every embedding, and $k_0$ is
integral.  Thus every $F(h_1,h_2,h_3)$ is an integral algebraic form at
every finite embedding.

Apply the point-pairing identity to the actual kernel form $k_g$.
The polynomial is $A_\alpha X^\alpha$ in the first block; the other
three polynomial factors are one.  The just-computed finite datum is
the product of the four block data.  In the common model the Hom space
is their orthogonal direct sum, the vacua tensor, and the full source
characters multiply to $b_X$.  For $J=\{12,2,3,1\}$, put $V_{12}=I_{12}$, $V_j=I_{b_j}$
for $j=1,2,3$, and $h_{12}=1$.  The rational theta sum consequently
factors, with its fixed measures, as
\begin{align*}
 \theta_X\left(\bigotimes_{i\in J}\omega_i(g,h_i)f_i\right)
 &=\sum_{(x_i)_i\in\prod_{i\in J}\operatorname{Hom}_E(E,V_i)}
             \prod_{i\in J}(\omega_i(g,h_i)f_i)(x_i)\\
 &=\prod_{i\in J}\theta_i(\omega_i(g,h_i)f_i).
\end{align*}
The sums are absolutely convergent.  All four finite functions may be
read modulo the main modulus $M^2Q$: pulling back to that common
residue ring changes no function and contributes no averaging factor.
The normalization of the common model and the ordinary derivatives in
Section~\ref{sec:kernel-norms} therefore give the exact equality
\[
 \langle F(h_1,h_2,h_3),k_g\rangle
 =A_\alpha K_{12,\alpha,x_0}(g)
               K_2(g,h_2)K_3(g,h_3)K_1(g,h_1).
\]
Here $k_g,K_j$ are the unscaled point kernels; the vacuum factor $s^{b_j}$
will occur in the normalized flat lift.  The first kernel uses only the
chosen residue modulus, the monomial $X^\alpha$, and $b_{12}$.

\paragraph{The flat contractions and their integrality.}
For a flat block of rank $b_0$, let $C_{\rm ch}$ be the norm-one source
class group at the principal chosen level, and put
\[
 N_c=|C_{\rm ch}|,\qquad T=\sum_{u\in C_{\rm ch}}k_u,\qquad A=s^{b_0}T.
\]
Its stabilizers are trivial by Lemma~\ref{lem:free-level}.  This is the
same source quotient for all four pairs, including the twisted pair;
its admissibility was checked in Section~\ref{sec:kernel-norms}.
If $b^{\rm char}$ is this block's full source character and
$z_u=uI_{b_0}$, set
\[
 (C_uf)(h)=b^{\rm char}(u)f(hz_u).
\]
The simultaneous scalar pair $(u^{-1},z_u^{-1})$ acts trivially on the
Hom coordinates and by $b^{\rm char}(u)$ on the finite vector.  Moving
this scalar pair through the theta evaluation gives
\[
 C_{u^{-1}}k_g=k_{gu}.
\]
The operator is unitary: central translation permutes target classes
with the same stabilizer orders, and $|b^{\rm char}(u)|=1$.  Summing the
last identity over the full source class group gives $C_uT=T$.
It follows that
\[
 \langle T,k_g\rangle=\frac{\|T\|^2}{N_c}.
\]
This proof determines the character in $C_u$ and applies to the actual
finite datum, including the retained twist places.

For the three flat pairs put $Q_1=Q_3=\varnothing$, $Q_2=Q$, and choose
the common point-kernel denominators of
Proposition~\ref{astra:c5:point-kernel}:
\[
 D_j=M^{2fb_j},\qquad
 c_j=\frac{G_{\rm ch}D_j^2}{\operatorname{Nm}(Q_j)^{b_j-1}},\qquad
 I_j=c_j\|A_j\|^2.
\]
The normalized lift is $A_j=s^{b_j}T_j$, since its row degree is zero.
Thus $I_j$ is exactly the integral algebraic part of
Theorem~\ref{astra:c5:measure}, with this fixed denominator.  In
particular
\[
 c_j\langle A_j,k_g^{(j)}\rangle
       =\frac{I_j}{N_cs^{b_j}}.
\]
The three $I_j$ are nonzero by Proposition~\ref{prop:rank-one-norm}:
$b_j/2\ge2$, so its absolutely convergent Euler product is nonzero and
the real and finite local factors are positive.  The denominators $D_j$
are unchanged when a class character or the auxiliary character varies.

Let $\mathcal C_j$ be the target class set of the $j$th pair and
$w_{j,h}=d_{j,h}^{-1}$ its reciprocal stabilizer weight.  Define
\[
 \mathcal C_j^{\rm op}(F)
       =c_j\sum_{h\in\mathcal C_j}w_{j,h}A_j(h)F(h).
\]
The superscript distinguishes this linear contraction from the class
set.  Each scalar coefficient is integral at every embedding above
$\ell\nmid\operatorname{Nm}(Q_j)$.  Indeed reduction of the conjugated
stabilizer gives an injection
\[
 \Gamma_{j,h}\lhook\joinrel\longrightarrow
                 \prod_{w\in C}\operatorname{GL}_{b_j}(k_w).
\]
The kernel has principal congruence conditions at the two distinct
rational residue characteristics and is trivial by
Lemma~\ref{lem:free-level}.  The ranks in the prescribed data satisfy
$b_j\le rt_0$, so block inclusion gives $d_{j,h}\mid G_{\rm ch}$.
Moreover $D_jA_j$ is integral by
Proposition~\ref{astra:c5:point-kernel} and its character expansion in
Theorem~\ref{astra:c5:measure}.  The weight is zero, so this is ordinary
scalar integrality.  Finally
\[
 \frac{c_jA_j(h)}{d_{j,h}}
 =\frac{G_{\rm ch}}{d_{j,h}}
   \frac{D_j}{\operatorname{Nm}(Q_j)^{b_j-1}}
                  \bigl(D_jA_j(h)\bigr)\in\mathcal O_\iota.
\]
Thus each contraction preserves every $\mathcal O_\iota$-submodule of
forms containing its input values.  This proves integrality for the
actual class sum, including its stabilizers, rather than for a freely
chosen vector with the same complex pairing.

\paragraph{Orthogonality to the false lifts.}
Take a false lift $Y$ for the actual main pair: it is in the chosen
residue-unit mean's image, its normalized descent is zero, and the
specified off-level Hecke polynomial kills it at its lift root.  At
rank one a hyperplane group is the residue multiplicative group.
On the image of the residue-unit mean its weighted sum is
\[
 \left(\sum_{a\in k_w^\times}\chi_w(a)^{-1}\right)Y=0.
\]
The chosen character is nontrivial by the main pair's ramification
condition.  The character at every twist place is nontrivial by the
definition of the prescribed twist.  These are precisely the finite
hypotheses of Lemma~\ref{lem:hyperplane-extension}; the rank-one real
type was verified immediately after that lemma.  With $r_0=1$ and
$N=20$, the tower range is $45<n$.  The standing main-pair parameters
satisfy it, since $z>m\ge10000$.

The last-block period from Section~\ref{sec:false-lift-periods} applies
to $Y$ translated by $k_0$.  Its coefficient vector is $c_\alpha$,
which is fixed by the last block, and the flat kernel there has weight
zero.  The required finite invariance can also be checked directly.
At a chosen place an element $k_1$ of the last block's level fixes
$e_1$.  Hence $\operatorname{diag}(I_{20},k_1)$ fixes $Y_w$, and
$k_0^{-1}\operatorname{diag}(I_{20},k_1)k_0$ fixes the main inclusion
column.  At a twist place its distinguished row $e$ lies in the first
twenty coordinates and is fixed; conjugating by $k_0$ gives the
original inclusion row with eigenvalue one.  The conjugated point is
therefore in the main level with character one.  At all remaining
places it preserves the integral vacuum.  The flat last-block datum
is fixed by $k_1$ for the same inclusion-column reason.  Thus the
integrand descends to the actual last-block class quotient.

The real coefficient pairing is invariant under that block because
$c_\alpha$ is fixed and the flat representation is trivial.
Integrating over the compact real group and the finite quotient turns
the vanishing period into the reciprocal-stabilizer class sum
\[
 \sum_{h_1\in\mathcal C_1}w_{1,h_1}\,
     \overline{K_1(g,h_1)}
           \langle F(h_1,h_2,h_3),Y\rangle=0
       \qquad\text{for every }g,h_2,h_3.
\]
There is no need to compare the overall Haar volume with the class
metric: it is a fixed nonzero factor multiplying a zero integral.
Since $A_1=s^{b_1}\sum_gK_1(g,\cdot)$ and the pairing is
conjugate-linear in the first variable, the displayed equality proves
\[
 \langle\mathcal C_1^{\rm op}(F),Y\rangle=0.
\]
The subsequent two contractions preserve this orthogonality, being
linear combinations of forms already orthogonal to every false lift.
They also preserve integrality by the preceding calculation.

\begin{proposition}\label{prop:four-block}
For the actual main and flat pairs above, with $45<n$ and the stated
nontrivial chosen and twist characters, the test
\[
 \Xi=\left(\prod_{j=1}^3c_j\right)
 \sum_{(h_1,h_2,h_3)\in\prod_j\mathcal C_j}
       \left(\prod_{j=1}^3w_{j,h_j}A_j(h_j)\right)F(h_1,h_2,h_3)
\]
is integral at every embedding above $\ell\nmid\operatorname{Nm}(Q)$
and orthogonal to the false lifts.  At every source point $g$ it satisfies
\[
 N_c^3s^{n-12}\langle\Xi,k_g\rangle
  =A_\alpha I_q(1)I_{q_3}(1)I_{q_2}(\vartheta)
                          K_{12,\alpha,x_0}(g).
\]
Here $I_q(1)=I_1$, $I_{q_3}(1)=I_3$ and
$I_{q_2}(\vartheta)=I_2$, with the fixed denominators above.
\end{proposition}
\begin{proof}
Perform the last-block contraction first.  Its integrality and
false-lift orthogonality have just been proved; the other two
contractions preserve both properties.  The point factorization and
conjugate-linearity show that the $j$th contraction contributes
\[
 c_j\langle A_j,k_g^{(j)}\rangle=I_j/(N_cs^{b_j}).
\]
Multiplying these three factors gives the formula, since
$b_1+b_2+b_3=n-12$.  Only the second block carries the auxiliary twist.
\end{proof}

\paragraph{The paired integral coordinates.}
Apply Lemma~\ref{lem:paired-definite} at a marked main-target class $h$,
with $A_h=A_\iota(h)$ and the integral rational Gram matrix $G$ of the
actual Weyl value representation. For values $v_-,v_+$ integral at
$\bar\iota,\iota$, respectively, its transported coordinates are
\[
 x_h=R(A_h^{\mathsf T})\iota(\bar v_-),\qquad
 y_h=R(A_h^{-1})\iota(v_+).
\]
They are integral and satisfy
\[
 \iota(v_-^*Gv_+)=x_h^{\mathsf T}Gy_h.
\]
Thus the actual paired contribution is $d_h^{-1}x_h^{\mathsf T}Gy_h$.
The maps back to the original values are
\[
 T_{-,h}=R(A_h^{\mathsf T})^{-1},\qquad T_{+,h}=R(A_h),\qquad
 T_{-,h}^{\mathsf T}GT_{+,h}=G,
\]
by the transpose-adjoint identity in that lemma. As in the preceding
flat contractions, reduction at the chosen places gives
$d_h\mid G_{\rm ch}$ for $n\le rt_0$. Hence
\[
 G_{\rm ch}\sum_h d_h^{-1}x_h^{\mathsf T}Gy_h\in\mathcal O_\iota.
\]
This uses one stabilizer-clearing factor for the actual pairing.
The three factors $G_{\rm ch}$ inside $\Xi$ clear its three separate
class contractions; $N_c$ is the source class mass.

\begin{lemma}\label{lem:class-character-selection}
Let $a(g)$ be a function on a finite abelian group $C_1$. At every finite
embedding some character $\psi$ satisfies
$|\sum_g\psi(g)a(g)|_\iota\ge |\#C_1\,a(1)|_\iota$.
If $P^{|C_1|}=\prod_\chi x_\chi y_\chi$, some factorization
$\psi=\psi_1\psi_3$ satisfies
$|x_{\psi_1}y_{\psi_3}|_\iota\ge|P|_\iota$.
\end{lemma}
\begin{proof}
Character orthogonality gives the sum over $\psi$ of the character sums
as $\#C_1\,a(1)$. Apply the ultrametric inequality. For a fixed $\psi$,
the map $\psi_1\mapsto\psi_3=\psi\psi_1^{-1}$ permutes all characters,
so the product of the paired factors is $P^{|C_1|}$. At least one factor
has the asserted absolute value.
\end{proof}
Together with Corollary~\ref{cor:common-twelve}, this selects the
monomial, residue $x_0$ and class characters within the actual integral
test space.  If the chosen source representatives do not put the
identity class at $1$, translate every representative by its inverse
before applying the first character identity; the central formula
above preserves the calculation.  For the second identity take the
flat integral algebraic parts as $x_\chi,y_\chi$.  Their finite
products are nonzero by Proposition~\ref{prop:rank-one-norm}, and all
use the same denominators $D_1,D_3$ and the same chosen levels.
The selected factorization therefore gives the actual flat factors
in Proposition~\ref{prop:four-block}, not unrestricted substitute
tests.  The quantitative estimates and any signed-turn complement
used subsequently are separate from this construction and integral
pairing identity.

\section{Real coefficient estimates}\label{sec:real-coefficient-estimates}

\subsection{Initial Hermitian spaces and discrete-series coefficients}\label{det-sec:setting}

\paragraph{Groups.} For signs $\varepsilon=(\varepsilon_1,\dots,\varepsilon_{n_{\mathrm{det}}})\in\{\pm1\}^{n_{\mathrm{det}}}$ put $J=\mathrm{diag}(\varepsilon)$ and $U(J)=\{g\in\mathrm{GL}_{n_{\mathrm{det}}}(\mathbb C):g^*Jg=J\}$. Then $U(J)$ is closed under $g\mapsto g^*$ and $g^{-1}=Jg^*J$, so $\lVert g^{-1}\rVert=\lVert g\rVert\ge1$ for the operator norm. We write $\lVert\cdot\rVert_F$ for the Frobenius norm. $K=U(J)\cap U({n_{\mathrm{det}}})$ is the group of unitary matrices that are block diagonal for $\varepsilon$. For a matrix $g$, $a_g$ denotes its block-diagonal part (the entries $g_{ij}$ with $\varepsilon_i=\varepsilon_j$). Haar measures on $U(J)$ are fixed arbitrarily; every statement below is a ratio or is stated relative to $\mathrm{vol}(B_1)$, where
\[
B_\rho=\{h\in U(J):\lVert h-1\rVert\le\rho\}.
\]
The Haar probability measure on $K$ is $dk$.

\paragraph{Parameters.} In the local coefficient estimates and the Gaussian calculation only, $L$ denotes an upper bound for the absolute Harish--Chandra coordinates, rather than $\log b$. A parameter is $\lambda\in(\tfrac{{n_{\mathrm{det}}}-1}2+\mathbb Z)^{n_{\mathrm{det}}}$ with distinct entries. Its gap is $\gamma(\lambda)=\min\{\lvert\lambda_i-\lambda_j\rvert:\varepsilon_i\ne\varepsilon_j\}$, with the minimum of the empty set interpreted as $+\infty$ in the definite case. Put $\rho_i=\tfrac12(\#\{j:\lambda_j<\lambda_i\}-\#\{j:\lambda_j>\lambda_i\})$, let $\rho_{c,i}$ be the same count over the $j$ with $\varepsilon_j=\varepsilon_i$, and set $\mu=\lambda+\rho\in\mathbb Z^{n_{\mathrm{det}}}$ and $\Lambda=\mu-2\rho_c$, the lowest $K$-type. If $L\ge\max_i\lvert\lambda_i\rvert$ then $\lvert\mu_i\rvert,\lvert\Lambda_i\rvert\le L+{n_{\mathrm{det}}}$.

\paragraph{Weight minors.} For $S\subset\{1,\dots,{n_{\mathrm{det}}}\}$ let $\Delta_S(Z)=\det(Z_{ij})_{i,j\in S}$, with $\Delta_\emptyset=1$. For $w\in\mathbb Z^{n_{\mathrm{det}}}$ put
\[
m_w(Z)=\prod_{\min(0,\min_i w_i)<t\le\max(0,\max_i w_i)}\Delta_{\{i:w_i\ge t\}}(Z)\,(\det Z)^{-[t\le0]},
\]
a finite product. On $K$, $m_\Lambda$ is the coefficient of a unit highest-weight vector of the irreducible representation of $K$ of highest weight $\Lambda$, so $\lvert m_\Lambda\rvert\le1$ on $K$; put $c_\Lambda=\int_K\lvert m_\Lambda(k)\rvert^2\,dk>0$.

\paragraph{Flensted-Jensen's function.} For $p,q\in K$ and $z\in U(J)$ positive definite,
\begin{equation}\label{det-eq:FJ}
\psi_\lambda(pzq^{-1})=c_\Lambda^{-1}\int_K\frac{m_\Lambda(pu)\,\overline{m_\Lambda(qu)}}{m_{-\mu}(u^*zu)}\,du .
\end{equation}
Every $g\in U(J)$ has a polar decomposition $g=kz$ with $k\in K$ and $z$ positive definite in $U(J)$.

\subsection{Decay of the lowest compact-type coefficient}\label{det-sec:A1}

\begin{lemma}\label{det-lem:minors}
Let $y\in U(J)$ be positive definite.
\begin{itemize}
\item[(i)] $\det y=1$, and $\Delta_S(y)=\Delta_{S^c}(y)\ge1$ for every $S$.
\item[(ii)] Let $B_1,\dots,B_s$ be consecutive intervals partitioning an ordering of the indices, each of constant sign, and $T_j=B_1\cup\dots\cup B_j$. Then $\prod_{j=1}^{s-1}\Delta_{T_j}(y)^2\ge\det(a_y)$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) $\det y>0$ and $\lvert\det y\rvert=1$. Jacobi's complementary-minor identity gives $\Delta_{S^c}(y^{-1})=\Delta_S(y)/\det y$, and $y^{-1}=Jy^*J=JyJ$ has the same principal minors as $y$. Fischer's inequality $\det y\le\Delta_S(y)\Delta_{S^c}(y)=\Delta_S(y)^2$ gives $\Delta_S(y)\ge1$.

(ii) Put $U_j=B_j\cup\dots\cup B_s$, so $T_j^c=U_{j+1}$, $T_j\cup U_j$ is everything and $T_j\cap U_j=B_j$. By (i), $\Delta_{T_j}^2=\Delta_{T_j}\Delta_{U_{j+1}}$, so
\[
\prod_{j=1}^{s-1}\Delta_{T_j}^2=\Delta_{T_1}\Bigl(\prod_{j=2}^{s-1}\Delta_{T_j}\Delta_{U_j}\Bigr)\Delta_{U_s}\ge\prod_{j=1}^s\Delta_{B_j},
\]
by the Koteljanskii inequality $\Delta_{S\cup T}\Delta_{S\cap T}\le\Delta_S\Delta_T$ for positive definite matrices \cite[Theorem~7.8.9]{HJ13} and $T_1=B_1$, $U_s=B_s$. The same inequality with disjoint sets (Fischer) gives $\prod_{B_j\subset P}\Delta_{B_j}\ge\Delta_P(y)$ for the set $P$ of positive indices and likewise for the negative ones, and $\Delta_P(y)\Delta_N(y)=\det(a_y)$.
\end{proof}

\begin{proposition}[Coefficient decay]\label{det-prop:A1}
Let $\lambda$ be a parameter with $\gamma(\lambda)\ge c\ge0$. For every $g\in U(J)$,
\[
\lvert\psi_\lambda(g)\rvert^2\,\lvert\det a_g\rvert^{c}\le1 .
\]
Consequently $\lvert\psi_\lambda(g)\rvert\le(2/\lVert g\rVert)^{c}$, $\lvert\psi_\lambda(g)\rvert^4\le(1+\lVert g-a_g\rVert_F^2)^{-c}$, and $\lvert\psi_\lambda\rvert\le1$.
\end{proposition}

\begin{proof}
Write $g=kz$ with $k\in K$, $z$ positive definite. Since $k$ is block diagonal, $a_g=ka_z$ and $\lvert\det a_g\rvert=\det a_z$. For $u\in K$ put $y=u^*zu$, positive definite in $U(J)$ with $a_y=u^*a_zu$, so $\det a_y=\det a_z$. Order the indices by increasing $\mu$, and write $[k]$ for the first $k$. Since $\det y=1$,
\[
m_{-\mu}(y)=\prod_{k=1}^{{n_{\mathrm{det}}}-1}\Delta_{[k]}(y)^{d_k},\qquad d_k=\mu_{(k+1)}-\mu_{(k)}=\lambda_{(k+1)}-\lambda_{(k)}+1 ,
\]
because $\{i:-\mu_i\ge t\}=\{i:\mu_i\le-t\}$ runs through the sets $[k]$, each $d_k$ times, and $\rho$ increases by exactly $1$ between consecutive indices. If consecutive indices $(k),(k+1)$ have different signs then $d_k\ge\gamma(\lambda)+1\ge c$. Let $C$ be the set of such $k$; the maximal runs of constant sign are blocks as in Lemma~\ref{det-lem:minors}(ii), with $T_j=[k]$ for $k\in C$. Since every $\Delta_{[k]}(y)\ge1$,
\[
m_{-\mu}(y)\ge\prod_{k\in C}\Delta_{[k]}(y)^{c}\ge\det(a_y)^{c/2}=\det(a_z)^{c/2}.
\]
In \eqref{det-eq:FJ} with $p=k$, $q=1$, bound $\lvert m_\Lambda(ku)\overline{m_\Lambda(u)}\rvert\le\tfrac12(\lvert m_\Lambda(ku)\rvert^2+\lvert m_\Lambda(u)\rvert^2)$; both integrate to $c_\Lambda$ by invariance of $du$. Hence $\lvert\psi_\lambda(g)\rvert\le\det(a_z)^{-c/2}$.

For the consequences, use the Cartan decomposition $g=k_1a_tk_2$, where $a_t$ acts by $\begin{psmallmatrix}\cosh t_i&\sinh t_i\\\sinh t_i&\cosh t_i\end{psmallmatrix}$ on $r$ pairs of indices of opposite sign and trivially elsewhere. Then $\lvert\det a_g\rvert=\prod_i\cosh^2t_i\ge\cosh^2t_{\max}\ge e^{2t_{\max}}/4=\lVert g\rVert^2/4$. Also, writing $g=\begin{psmallmatrix}A&B\\C&D\end{psmallmatrix}$ by sign, $g^*Jg=J$ gives $A^*A=1+C^*C$ and $D^*D=1+B^*B$, so $a_g^*a_g=1+(g-a_g)^*(g-a_g)$ and $\lvert\det a_g\rvert^2\ge1+\lVert g-a_g\rVert_F^2$. Finally $c=0$ gives $\lvert\psi_\lambda\rvert\le1$.
\end{proof}

\subsection{Volume and integral estimates}\label{det-sec:measure}

Here $U(J)$ has rank ${n_{\mathrm{det}}}$ and sits in $M_{n_{\mathrm{det}}}(\mathbb C)\cong\mathbb R^{2{n_{\mathrm{det}}}^2}$. A ball of radius $R$ in a norm on $\mathbb R^d$ is covered by at most $(1+2R/\epsilon)^d$ balls of radius $\epsilon$ centred in it.

\begin{lemma}[Covering]\label{det-lem:cover}
For $R\ge1$, $\mathrm{vol}\{h:\lVert h\rVert\le R\}\le(1+4R^2)^{2{n_{\mathrm{det}}}^2}\mathrm{vol}(B_1)$. For $0<\rho\le1$, $\mathrm{vol}(B_1)\le(1+16/\rho)^{2{n_{\mathrm{det}}}^2}\mathrm{vol}(B_\rho)$.
\end{lemma}

\begin{proof}
Cover $\{\lVert h\rVert\le R\}\subset M_{n_{\mathrm{det}}}(\mathbb C)$ by $(1+4R^2)^{2{n_{\mathrm{det}}}^2}$ operator-norm balls of radius $1/(2R)$. If such a ball meets $U(J)$ at $h_0$, every $h\in U(J)$ in it has $\lVert h_0^{-1}h-1\rVert\le\lVert h_0^{-1}\rVert\cdot2\cdot\frac1{2R}\le1$, so $h\in h_0B_1$. The second claim is the same with $\{\lVert h\rVert\le2\}\supset B_1$ and balls of radius $\rho/4$.
\end{proof}

\begin{lemma}[Uniform decay integral]\label{det-lem:decayint}
Let $H=U(J)$ of rank ${n_{\mathrm{det}}}$ embed in $G=U(J\oplus J')$ by $h\mapsto h\oplus1$, and let $c\ge8{n_{\mathrm{det}}}^2+1$. For every $y\in G$,
\[
\int_H\Bigl(\frac2{\lVert(h\oplus1)y\rVert}\Bigr)^c dh\le16^c\,\mathrm{vol}_H(B_1).
\]
\end{lemma}

\begin{proof}
Let $E_R=\{h:\lVert(h\oplus1)y\rVert\le R\}$. If $h,h_1\in E_R$ then $\lVert hh_1^{-1}\rVert\le\lVert(h\oplus1)y\rVert\,\lVert((h_1\oplus1)y)^{-1}\rVert\le R^2$, since inverses in $G$ have the same norm. So $E_R\subset\{\lVert h'\rVert\le R^2\}h_1$ and, $H$ being unimodular, $\mathrm{vol}(E_R)\le(1+4R^4)^{2{n_{\mathrm{det}}}^2}\mathrm{vol}(B_1)$ by Lemma~\ref{det-lem:cover}. Since $\lVert(h\oplus1)y\rVert\ge1$, splitting into the layers $2^k\le\lVert\cdot\rVert<2^{k+1}$ gives
\[
\int\le\mathrm{vol}(B_1)\sum_{k=0}^\infty2^{c(1-k)}(1+4\cdot16^{k+1})^{2{n_{\mathrm{det}}}^2}\le\mathrm{vol}(B_1)\,2^{c+14{n_{\mathrm{det}}}^2}\sum_{k=0}^\infty2^{k(8{n_{\mathrm{det}}}^2-c)}\le16^c\,\mathrm{vol}(B_1).
\]
\end{proof}

\paragraph{Gaussian shape near the identity}

\begin{lemma}[Gaussian shape]\label{det-lem:G}
Let $\lambda$ be a parameter on $U(J)$ of rank ${n_{\mathrm{det}}}$, with $\gamma(\lambda)>2{n_{\mathrm{det}}}$ and $\lvert\lambda_i\rvert\le L$. Let $T\ge\max(1,{n_{\mathrm{det}}}^2,{n_{\mathrm{det}}}^2\log({n_{\mathrm{det}}}+L+1))$, and let $g\in U(J)$ with $\lVert g-1\rVert_F\le\delta$, $10^{12}\delta T\le1$. Then there is $\kappa_g\in[0,1]$ with
\[
\Bigl\lvert\psi_\lambda(g)\,e^{-\mathrm{tr}(\Lambda\log g)}-\kappa_g\Bigr\rvert\le\frac{\kappa_g}{10}+e^{-100T}.
\]
\end{lemma}

Section~\ref{det-sec:Gproof} proves this lemma.
\subsection{The local Gaussian calculation}\label{det-sec:Gproof}

We prove Lemma~\ref{det-lem:G}. Throughout, $\lVert\cdot\rVert$ is the Frobenius norm and $\lVert\cdot\rVert_{\mathrm{op}}$ the operator norm. We use $\lvert\mathrm{tr}(MN)\rvert\le\lVert M\rVert\lVert N\rVert$ and $\lVert MN\rVert\le\lVert M\rVert_{\mathrm{op}}\lVert N\rVert$. For $\lVert X\rVert_{\mathrm{op}}<1$ put $\log(1+X)=\int_0^1(1+sX)^{-1}X\,ds=\sum_{j\ge1}(-1)^{j+1}X^j/j$. Then $e^{\log(1+X)}=1+X$, $\det(1+X)=e^{\mathrm{tr}\log(1+X)}$, $\log(1+\omega^{-1}X\omega)=\omega^{-1}\log(1+X)\omega$, and $\lVert\log(1+X)\rVert\le2\lVert X\rVert$ when $\lVert X\rVert_{\mathrm{op}}\le\frac12$. A matrix $x$ is accretive if $x+x^*$ is positive definite. Every principal submatrix of an accretive matrix is accretive, hence invertible, and $\lVert x-1\rVert_{\mathrm{op}}<1$ implies that $x$ is accretive.

\paragraph{Equivariance of weight minors}

Let $K_{\mathbb C}$ be the group of invertible block-diagonal matrices. Order the indices of each block by $\lambda$. Let $B^+\subset K_{\mathbb C}$ be the subgroup of matrices $b$ with $b_{ij}=0$ unless $i=j$ or ($\varepsilon_i=\varepsilon_j$ and $\lambda_i>\lambda_j$), and $B^-=(B^+)^{\mathsf T}$. Let $N^\pm\subset B^\pm$ be the unipotent elements, $\mathfrak n^\pm$ their Lie algebras, and $\mathfrak t$ the diagonal matrices. For $b\in B^\pm$ put $\chi_w(b)=\prod_ib_{ii}^{w_i}$.

\begin{lemma}\label{det-lem:equiv}
\begin{itemize}
\item[(i)] $m_w(Z^{\mathsf T})=m_w(Z)$. If $b_{ij}=0$ whenever $w_i<w_j$, then $m_w(Zb)=m_w(Z)\chi_w(b)$. If $b_{ij}=0$ whenever $w_i>w_j$, then $m_w(bZ)=\chi_w(b)m_w(Z)$.
\item[(ii)] Within each block, $\Lambda$ is weakly increasing and $\mu$ strictly increasing in $\lambda$.
\item[(iii)] $m_\Lambda(Zb)=m_\Lambda(Z)\chi_\Lambda(b)$ for $b\in B^+$, $m_\Lambda(bZ)=\chi_\Lambda(b)m_\Lambda(Z)$ for $b\in B^-$, $m_{-\mu}(bZ)=\chi_{-\mu}(b)m_{-\mu}(Z)$ for $b\in B^+$, and $m_{-\mu}(Zb)=m_{-\mu}(Z)\chi_{-\mu}(b)$ for $b\in B^-$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) Principal minors are invariant under transposition. For $S=\{i:w_i\ge t\}$, $(Zb)_{SS}=Z_{SS}b_{SS}+Z_{S,S^c}b_{S^c,S}$, and $b_{S^c,S}=0$ under the hypothesis, so $\Delta_S(Zb)=\Delta_S(Z)\prod_{i\in S}b_{ii}$. Multiplying over $t$, the exponent of $b_{ii}$ is $\#\{t:t\le w_i\}-\#\{t:t\le0\}=w_i$. The left case is the same with $(bZ)_{SS}=b_{SS}Z_{SS}+b_{S,S^c}Z_{S^c,S}$.

(ii) Let $\lambda_i>\lambda_j$ in one block, with $s$ indices strictly between them in the $\lambda$-order, $s_c$ of them in the block. Then $\rho_i-\rho_j=s+1$, $\rho_{c,i}-\rho_{c,j}=s_c+1$, and $\lambda_i-\lambda_j\ge s+1$. So $\mu_i-\mu_j\ge2s+2>0$ and $\Lambda_i-\Lambda_j\ge2(s-s_c)\ge0$.

(iii) follows from (i) and (ii).
\end{proof}

\paragraph{The holomorphic shift}

For $k_1,k_2\in K_{\mathbb C}$ and $x$ accretive put
\[
\Psi(k_1,x,k_2)=c_\Lambda^{-1}\int_K\frac{m_\Lambda(k_1u)\,m_\Lambda(u^*k_2)}{m_{-\mu}(u^*xu)}\,du ,
\]
which is holomorphic in $(k_1,x,k_2)$. Since $m_\Lambda$ has integer coefficients and is invariant under transposition, $m_\Lambda(u^*q^{*})=\overline{m_\Lambda(qu)}$ for $q\in K$. So \eqref{det-eq:FJ} reads
\begin{equation}\label{det-eq:FJPsi}
\psi_\lambda(k_1zk_2)=\Psi(k_1,z,k_2)\qquad(k_1,k_2\in K,\ z\in U(J)\text{ positive definite}).
\end{equation}
Substituting $v=\bar u$ (an automorphism of $K$ that preserves $du$) gives $\Psi(k_1,x,k_2)=\Psi(k_2^{\mathsf T},x^{\mathsf T},k_1^{\mathsf T})$.

\begin{lemma}[Shift invariance]\label{det-lem:shift}
Let $a:[0,1]\to K_{\mathbb C}$ be a smooth path with $a_s^{-1}x$ accretive for all $s$. Then $\Psi(k_1a_1,a_1^{-1}x,k_2)=\Psi(k_1a_0,a_0^{-1}x,k_2)$.
\end{lemma}

\begin{proof}
The function $\Theta(a)=\Psi(k_1a,a^{-1}x,k_2)$ is holomorphic on the open set of $a$ with $a^{-1}x$ accretive. It suffices to show that its derivative in the direction $aY$ vanishes for $Y\in\mathfrak k$, the anti-Hermitian block-diagonal matrices, because $\mathfrak k\otimes\mathbb C$ is the Lie algebra of $K_{\mathbb C}$ and the derivative is complex linear. Substituting $u=e^{-tY}w$,
\[
\Theta(ae^{tY})=c_\Lambda^{-1}\int_K\frac{m_\Lambda(k_1aw)\,m_\Lambda(e^{tY_w}w^*k_2)}{m_{-\mu}(W e^{-tY_w})}\,dw,\qquad Y_w=w^*Yw,\quad W=w^*a^{-1}xw .
\]
For holomorphic $f$ write $L_Nf(M)=\frac d{dt}f(e^{tN}M)|_0$ and $R_Nf(M)=\frac d{dt}f(Me^{tN})|_0$, complex linear in $N$. Decompose $Y_w=N_++D+N_-$ with $N_\pm\in\mathfrak n^\pm$ and $D\in\mathfrak t$. By Lemma~\ref{det-lem:equiv}(iii), $L_{N_-}m_\Lambda=0$, $L_Dm_\Lambda=\mathrm{tr}(\Lambda D)m_\Lambda$, $R_{N_-}m_{-\mu}=0$ and $R_Dm_{-\mu}=-\mathrm{tr}(\mu D)m_{-\mu}$. Hence
\begin{multline*}
\frac d{dt}\Theta(ae^{tY})\Big|_0=c_\Lambda^{-1}\int_Km_\Lambda(k_1aw)\Bigl[\frac{L_{N_+}m_\Lambda(w^*k_2)}{m_{-\mu}(W)}+\frac{m_\Lambda(w^*k_2)R_{N_+}m_{-\mu}(W)}{m_{-\mu}(W)^2}\Bigr]dw\\
+c_\Lambda^{-1}\int_K\mathrm{tr}\bigl((\Lambda-\mu)D\bigr)\mathcal G\,dw ,
\end{multline*}
where $\mathcal G(w)=m_\Lambda(k_1aw)m_\Lambda(w^*k_2)/m_{-\mu}(w^*a^{-1}xw)$ and $N_+,D$ depend on $w$.

For $X\in\mathfrak k$ let $V_X\mathcal G(w)=\frac d{ds}\mathcal G(we^{sX})|_0$. Since $(we^{sX})^*=e^{-sX}w^*$,
\begin{multline*}
V_X\mathcal G=\frac{R_Xm_\Lambda(k_1aw)\,m_\Lambda(w^*k_2)}{m_{-\mu}(W)}-\frac{m_\Lambda(k_1aw)L_Xm_\Lambda(w^*k_2)}{m_{-\mu}(W)}\\
-\frac{m_\Lambda(k_1aw)m_\Lambda(w^*k_2)\bigl(R_Xm_{-\mu}(W)-L_Xm_{-\mu}(W)\bigr)}{m_{-\mu}(W)^2},
\end{multline*}
which is complex linear in $X$, so it defines $V_N\mathcal G$ for $N\in\mathfrak k\otimes\mathbb C$. By Lemma~\ref{det-lem:equiv}(iii), $R_{N_+}m_\Lambda=0$ and $L_{N_+}m_{-\mu}=0$, so the bracket above equals $-V_{N_+(w)}\mathcal G(w)/m_\Lambda(k_1aw)$.

Let $(Z_\alpha)$ be a basis of $\mathfrak k$ orthonormal for $\langle A,B\rangle=-\mathrm{tr}(AB)$, extended bilinearly to $\mathfrak k\otimes\mathbb C$, and write $N_+(w)=\sum_\alpha\varphi_\alpha(w)Z_\alpha$ with $\varphi_\alpha=\langle N_+(w),Z_\alpha\rangle$. Right invariance of $dw$ gives $\int_KV_{Z_\alpha}F\,dw=0$ for smooth $F$, so
\[
\int_KV_{N_+(w)}\mathcal G\,dw=-\int_K\mathcal G\sum_\alpha V_{Z_\alpha}\varphi_\alpha\,dw .
\]
Since $Y_{we^{sZ}}=e^{-sZ}Y_we^{sZ}$, $V_{Z}\varphi_\alpha=\langle\pi_+[Y_w,Z],Z_\alpha\rangle$, where $\pi_+$ is the projection onto $\mathfrak n^+$ along $\mathfrak t\oplus\mathfrak n^-$. So $\sum_\alpha V_{Z_\alpha}\varphi_\alpha=\mathrm{tr}(\pi_+\circ\mathrm{ad}\,Y_w)$. In the basis of matrix units, the coefficient of $E_{ij}$ in $[Y_w,E_{ij}]$ is $D_i-D_j$, so
\[
\mathrm{tr}(\pi_+\circ\mathrm{ad}\,Y_w)=\sum_{\varepsilon_i=\varepsilon_j,\ \lambda_i>\lambda_j}(D_i-D_j)=\mathrm{tr}(2\rho_cD).
\]
Altogether the derivative is $c_\Lambda^{-1}\int_K\mathcal G\,\mathrm{tr}((2\rho_c+\Lambda-\mu)D)\,dw=0$, since $\Lambda=\mu-2\rho_c$.
\end{proof}

\begin{proposition}[Shifted formula]\label{det-prop:shift}
Let $\gamma(\lambda)>2{n_{\mathrm{det}}}$ and $g\in U(J)$ with $X=g-1$, $\lVert X\rVert\le\frac1{16}$. Let $u$ (resp.\ $r$) keep the entries $X_{ij}$ with $\varepsilon_i=\varepsilon_j$ and $\lambda_i<\lambda_j$ (resp.\ $\lambda_i>\lambda_j$), and zero elsewhere. Put $y=(1-u)g(1-r)$. Then
\[
\psi_\lambda(g)=c_\Lambda^{-1}\int_K\frac{\lvert m_\Lambda(k)\rvert^2}{m_{-\mu}(k^*yk)}\,dk .
\]
\end{proposition}

\begin{proof}
Every matrix below lies within operator distance $\frac12$ of $1$, hence is accretive. Write $g=e^Az$ with $A\in\mathfrak k$ small and $z$ positive definite (polar decomposition). By \eqref{det-eq:FJPsi}, $\psi_\lambda(g)=\Psi(e^A,z,1)$, and Lemma~\ref{det-lem:shift} along $a_s=e^{-sA}$ gives $\Psi(1,g,1)$. Along $a_s=(1-su)^{-1}$ it gives $\Psi((1-u)^{-1},(1-u)g,1)=\Psi(1,g,1)$; since $(1-u)^{-1}\in N^-$, Lemma~\ref{det-lem:equiv}(iii) gives $\Psi(1,(1-u)g,1)=\Psi(1,g,1)$. Put $x=(1-u)g$. By transposition $\Psi(1,x(1-r),1)=\Psi(1,(1-r)^{\mathsf T}x^{\mathsf T},1)$, and $(1-r)^{\mathsf T}\in N^-$, so the same argument gives $\Psi(1,x^{\mathsf T},1)=\Psi(1,x,1)$. Finally $m_\Lambda(u^*)=\overline{m_\Lambda(u)}$.
\end{proof}

\paragraph{A determinant expansion}

\begin{lemma}\label{det-lem:DC}
Let $P,Q$ be orthogonal projections and $X,Y$ matrices with $\lVert X\rVert\le\delta\le\frac14$, $\mathrm{tr}([P,Q]Y)=0$, $\lVert[P,X]-Y\rVert\le\delta c$, $\lVert Y\rVert\le c$ and $\lVert Q-P\rVert\le c$. Then
\[
\det(1+PX)=\exp\bigl(\mathrm{tr}(Q\log(1+X))-\tfrac14\mathrm{tr}(Y^2)+\varrho\bigr),\qquad\lvert\varrho\rvert\le20\,\delta c^2 .
\]
\end{lemma}

\begin{proof}
Put $V_s=(1+sPX)^{-1}$, $W_s=(1+sX)^{-1}$ and $D=Q-P$. Since $\frac d{ds}\log\det(1+sPX)=\mathrm{tr}(V_sPX)$ and $\frac d{ds}\mathrm{tr}(Q\log(1+sX))=\mathrm{tr}(QW_sX)$, the claim holds with
\[
\varrho=\int_0^1\Bigl[\mathrm{tr}(V_sPX)-\mathrm{tr}(PW_sX)-\mathrm{tr}(DW_sX)+\tfrac s2\mathrm{tr}(Y^2)\Bigr]ds .
\]
Use blocks for $P=\mathrm{diag}(1,0)$, with $R=(1+sX_{22})^{-1}$. Then $\mathrm{tr}(V_sPX)=\mathrm{tr}((1+sX_{11})^{-1}X_{11})$, and by Schur complements $W_{11}=(1+sX_{11}-s^2X_{12}RX_{21})^{-1}$, $W_{12}=-sW_{11}X_{12}R$ and $W_{21}=-sRX_{21}W_{11}$. With $\lVert R-1\rVert_{\mathrm{op}}\le\frac43\delta$ and $\lVert W_{11}-1\rVert_{\mathrm{op}}\le2\delta$,
\begin{align*}
\mathrm{tr}(V_sPX)-\mathrm{tr}(PW_sX)&=s\,\mathrm{tr}(W_{11}X_{12}RX_{21})-s^2\mathrm{tr}\bigl((1+sX_{11})^{-1}X_{12}RX_{21}W_{11}X_{11}\bigr)\\
&=s\,\mathrm{tr}(X_{12}X_{21})+e_1 ,
\end{align*}
with $\lvert e_1\rvert\le8\delta\lVert X_{12}\rVert\lVert X_{21}\rVert\le4\delta\lVert[P,X]\rVert^2$. Since $[P,X]=\begin{psmallmatrix}0&X_{12}\\-X_{21}&0\end{psmallmatrix}$, $s\,\mathrm{tr}(X_{12}X_{21})=-\frac s2\mathrm{tr}([P,X]^2)$. Then
\[
\bigl\lvert\tfrac s2\bigl(\mathrm{tr}(Y^2)-\mathrm{tr}([P,X]^2)\bigr)\bigr\rvert=\tfrac s2\bigl\lvert\mathrm{tr}\bigl((Y-[P,X])(Y+[P,X])\bigr)\bigr\rvert\le1.2\,\delta c^2 .
\]
From $Q^2=Q$ we get $PDP=-PD^2P$ and $(1-P)D(1-P)=(1-P)D^2(1-P)$, so $\lVert D_{11}\rVert+\lVert D_{22}\rVert\le\sqrt2c^2$. With $\lVert W_sX\rVert\le\frac43\delta$ the diagonal blocks give $\lvert\mathrm{tr}(D_{11}(W_sX)_{11})+\mathrm{tr}(D_{22}(W_sX)_{22})\rvert\le1.9\,\delta c^2$. For the off-diagonal blocks, $W_sX=X-sXW_sX$, and
\[
\mathrm{tr}(D_{12}X_{21})+\mathrm{tr}(D_{21}X_{12})=-\mathrm{tr}([P,D][P,X])=-\mathrm{tr}\bigl([P,D]([P,X]-Y)\bigr),
\]
because $\mathrm{tr}([P,D]Y)=\mathrm{tr}([P,Q]Y)=0$; this is at most $\delta c^2$. From $(XW_sX)_{21}=X_{21}(W_sX)_{11}+X_{22}(W_sX)_{21}$ and $\lVert(W_sX)_{21}\rVert\le2\lVert X_{21}\rVert$ we get $\lVert(XW_sX)_{21}\rVert\le4\delta\lVert X_{21}\rVert$, and likewise for the $(1,2)$ block. So the remaining terms are at most $4\delta\lVert D\rVert\lVert[P,X]\rVert\le5\delta c^2$, using $\lVert[P,X]\rVert\le\frac54c$. The sum of the bounds is at most $20\delta c^2$.
\end{proof}

\paragraph{Principal minors at the shifted point}

\begin{lemma}\label{det-lem:minorexp}
In the setting of Proposition~\ref{det-prop:shift} let $\lVert X\rVert\le\delta$ with $\delta\le\frac1{16}$ and ${n_{\mathrm{det}}}\delta\le\frac1{100}$, let $S$ be a set of indices with $\lambda_i<\lambda_j$ for all $i\in S$, $j\notin S$, and let $P$ be the coordinate projection onto $S$. For every $k\in K$,
\[
\Delta_S(k^*yk)=\exp\bigl(\mathrm{tr}(P\log g)+\tfrac14\lVert[P,X]\rVert^2+\varrho\bigr),\qquad\lvert\varrho\rvert\le1000\,\delta\bigl(\lVert[P,X]\rVert^2+\lVert[P,k]\rVert^2\bigr).
\]
\end{lemma}

\begin{proof}
Put $m=y-1=X-u-r-uX-Xr+ur+uXr$, so $\lVert m\rVert\le4\delta$. Put $A=[P,X]$, $B=[P,u]$, $C=[P,r]$. Since $[P,\cdot]$ multiplies entries, $B+C=A_{\mathrm i}$ is the block-diagonal part of $A$, $A_{\mathrm o}=A-B-C$ is its off-block part, and $\lVert B\rVert,\lVert C\rVert\le\lVert A\rVert$. Expanding the commutators of the products in $m$ gives $\lVert[P,m]-A_{\mathrm o}\rVert\le7\delta\lVert A\rVert$.

The complement $T=S^c$ satisfies $\lambda_i>\lambda_j$ for $i\in T$, $j\notin T$. Since $u_{ij}\ne0$ only if $\lambda_i<\lambda_j$ and $r_{ij}\ne0$ only if $\lambda_i>\lambda_j$, we get $(1-u)_{T,T^c}=0$ and $(1-r)_{T^c,T}=0$, so $\Delta_T(y)=\Delta_T(g)$. Also $\det y=\det g$. Lemma~\ref{det-lem:DC} with the projection $1-P$ in both places gives
\[
\Delta_T(g)=e^{\mathrm{tr}((1-P)\log g)-\frac14\mathrm{tr}(A^2)+x_1},\qquad\Delta_T(y)=e^{\mathrm{tr}((1-P)\log y)-\frac14\mathrm{tr}(A_{\mathrm o}^2)+x_2},
\]
with $(\delta,c,Y)=(\delta,\lVert A\rVert,-A)$ and $(4\delta,2\lVert A\rVert,-A_{\mathrm o})$, so $\lvert x_1\rvert\le20\delta\lVert A\rVert^2$ and $\lvert x_2\rvert\le320\delta\lVert A\rVert^2$. Every exponent here has absolute value below $\pi$, because $\lvert\mathrm{tr}\,M\rvert\le\sqrt {n_{\mathrm{det}}}\lVert M\rVert$ and ${n_{\mathrm{det}}}\delta\le\frac1{100}$, so equal exponentials have equal exponents. With $\mathrm{tr}\log y=\mathrm{tr}\log g$ this gives
\[
\mathrm{tr}(P\log y)=\mathrm{tr}(P\log g)+\tfrac14\mathrm{tr}(A^2)-\tfrac14\mathrm{tr}(A_{\mathrm o}^2)+x_2-x_1 .
\]
Next, $\Delta_S(k^*yk)=\det(1+Pk^*mk)=\det(1+Q_km)$ with $Q_k=kPk^*$. Apply Lemma~\ref{det-lem:DC} with $(P,Q)=(Q_k,P)$, $X=m$, $Y=A_{\mathrm o}$, $4\delta$ and $c=2(\lVert A\rVert+\lVert[P,k]\rVert)$. The hypotheses hold: $[Q_k,P]$ is block diagonal and $A_{\mathrm o}$ is off-block, so $\mathrm{tr}([Q_k,P]A_{\mathrm o})=0$; $\lVert Q_k-P\rVert=\lVert[k,P]\rVert$; and $\lVert[Q_k,m]-A_{\mathrm o}\rVert\le2\lVert[k,P]\rVert\cdot4\delta+7\delta\lVert A\rVert\le4\delta c$. So $\Delta_S(k^*yk)=\exp(\mathrm{tr}(P\log y)-\frac14\mathrm{tr}(A_{\mathrm o}^2)+x_3)$ with $\lvert x_3\rvert\le640\delta(\lVert A\rVert^2+\lVert[P,k]\rVert^2)$. Combining, and using $\mathrm{tr}(A_{\mathrm i}A_{\mathrm o})=0$,
\[
\Delta_S(k^*yk)=\exp\bigl(\mathrm{tr}(P\log g)+\tfrac14\mathrm{tr}(A_{\mathrm i}^2)-\tfrac14\mathrm{tr}(A_{\mathrm o}^2)+x_2-x_1+x_3\bigr).
\]
Finally, $g^*Jg=J$ gives $X+JX^*J=-JX^*JX$. On the diagonal blocks $JX^*J$ agrees with $X^*$, and off them with $-X^*$. Hence $\lVert A_{\mathrm i}-A_{\mathrm i}^*\rVert\le2\delta\lVert A\rVert$ and $\lVert A_{\mathrm o}+A_{\mathrm o}^*\rVert\le2\delta\lVert A\rVert$, which give $\lvert\mathrm{tr}(A_{\mathrm i}^2)-\lVert A_{\mathrm i}\rVert^2\rvert\le2\delta\lVert A\rVert^2$ and $\lvert\mathrm{tr}(A_{\mathrm o}^2)+\lVert A_{\mathrm o}\rVert^2\rvert\le2\delta\lVert A\rVert^2$. Since $\lVert A_{\mathrm i}\rVert^2+\lVert A_{\mathrm o}\rVert^2=\lVert A\rVert^2$, the exponent is $\mathrm{tr}(P\log g)+\frac14\lVert A\rVert^2+\varrho$ with $\lvert\varrho\rvert\le(20+320+640+1)\delta(\lVert A\rVert^2+\lVert[P,k]\rVert^2)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{det-lem:G}]

Let $\lVert X\rVert\le\delta$ with $10^{12}\delta T\le1$, so $\delta\le10^{-12}$ and ${n_{\mathrm{det}}}^2\delta\le10^{-12}$. The sets $S_t=\{i:-\mu_i\ge t\}$ are of the kind in Lemma~\ref{det-lem:minorexp}, by Lemma~\ref{det-lem:equiv}(ii). Each $i$ lies in $S_t$ for $t\le-\mu_i$, and exactly one of $i,j$ lies in $S_t$ for $\lvert\mu_i-\mu_j\rvert$ values of $t$. Multiplying Lemma~\ref{det-lem:minorexp} over $t$ gives
\[
\frac1{m_{-\mu}(k^*yk)}=\exp\bigl(\mathrm{tr}(\mathrm{diag}(\mu)\log g)-q-\varrho_k\bigr),\qquad q=\tfrac14\sum_{i,j}\lvert\mu_i-\mu_j\rvert\lvert X_{ij}\rvert^2\ge0,
\]
with $\lvert\varrho_k\rvert\le1000\delta(4q+G'_k)$ and $G'_k=\sum_{i,j}\lvert\mu_i-\mu_j\rvert\lvert k_{ij}\rvert^2$. Write $\mathrm{diag}(\mu)=\mathrm{diag}(\Lambda)+\mathrm{diag}(2\rho_c)$ and $\sigma=\mathrm{tr}(\mathrm{diag}(2\rho_c)\log g)$; then $\lvert\sigma\rvert\le {n_{\mathrm{det}}}\cdot\sqrt {n_{\mathrm{det}}}\cdot2\delta\le2\cdot10^{-12}$. Put $G_k=\sum_{i,j}\lvert\Lambda_i-\Lambda_j\rvert\lvert k_{ij}\rvert^2$. Since $k$ is block diagonal and $\lvert\mu_i-\mu_j\rvert\le\lvert\Lambda_i-\Lambda_j\rvert+2{n_{\mathrm{det}}}$ within a block, $G'_k\le G_k+2{n_{\mathrm{det}}}^2$.

For $k\in K$ and the sets $S'_t=\{i:\Lambda_i\ge t\}$ with projections $P'_t$, unitarity gives $\lvert\Delta_{S'_t}(k)\rvert^2=\det(1-P'_tk^*(1-P'_t)kP'_t)\le\exp(-\lVert(1-P'_t)kP'_t\rVert^2)=\exp(-\frac12\lVert[P'_t,k]\rVert^2)$. Since $\lvert\det k\rvert=1$, $\lvert m_\Lambda(k)\rvert^2\le e^{-G_k/2}$. By Schur orthogonality and Weyl's dimension formula, $c_\Lambda=1/\dim\tau_\Lambda\ge(2L+2{n_{\mathrm{det}}}+1)^{-{n_{\mathrm{det}}}^2/2}\ge e^{-T}$.

Put $\kappa_g=e^{-q}\in(0,1]$. By Proposition~\ref{det-prop:shift},
\[
\psi_\lambda(g)e^{-\mathrm{tr}(\Lambda\log g)}-\kappa_g=\kappa_g\,c_\Lambda^{-1}\int_K\lvert m_\Lambda(k)\rvert^2\bigl(e^{\sigma-\varrho_k}-1\bigr)\,dk .
\]
On the set where $1000\delta(4q+G'_k)\le\frac1{50}$, $\lvert e^{\sigma-\varrho_k}-1\rvert\le\frac1{10}$, and since $c_\Lambda^{-1}\int\lvert m_\Lambda\rvert^2=1$ this part is at most $\kappa_g/10$. On the complement, $4q+G'_k\ge(5\cdot10^4\delta)^{-1}\ge2\cdot10^7T$ and $\lvert\varrho_k\rvert\le10^{-9}(4q+G'_k)$. Since $q+G_k/2\ge(4q+G'_k)/8-{n_{\mathrm{det}}}^2/4$, the integrand is at most
\[
2\exp\bigl(-(4q+G'_k)(\tfrac18-10^{-9})+\tfrac{{n_{\mathrm{det}}}^2}4+1\bigr)\le e^{-10^6T},
\]
and with $c_\Lambda^{-1}\le e^T$ this part is at most $e^{-100T}$.

\end{proof}
\subsection{The discrete series coefficient}\label{f3:sec:real-coefficient}
This subsection identifies the function $\psi_\lambda$ of \eqref{det-eq:FJ} with a matrix coefficient of a discrete series representation. We use the conventions of Section~\ref{det-sec:setting} for a diagonal sign matrix $J=\operatorname{diag}(\varepsilon)$ of size $n$. These are the group $U(J)$ with its block-diagonal unitary subgroup $K$, a parameter $\lambda$ with gap $\gamma(\lambda)$, the weights $\rho$, $\rho_c$, $\mu=\lambda+\rho$ and $\Lambda=\mu-2\rho_c$, the weight minors $m_w$, the constant $c_\Lambda$ and the function $\psi_\lambda$. We write $\|g\|$ for the operator norm and $\|g\|_F$ for the Frobenius norm. Inner products are conjugate-linear in the first variable.

Let $\mathfrak g=\mathfrak{gl}_n(\C)$, which is the complexification of the Lie algebra $\mathfrak u(J)$ of $U(J)$, let $\mathfrak h\subset\mathfrak g$ be the diagonal matrices and let $Z(\mathfrak g)$ be the center of the enveloping algebra $U(\mathfrak g)$. A parameter $\lambda$ defines the linear form $H\mapsto\sum_i\lambda_iH_{ii}$ on $\mathfrak h$ and the positive system
\[
 \Delta^+_\lambda=\{e_i-e_j:\lambda_i>\lambda_j\},
\]
whose half sum is $\rho$. The compact roots are the $e_i-e_j$ with $\varepsilon_i=\varepsilon_j$, and $\rho_c$ is the half sum of the compact roots in $\Delta_\lambda^+$. Let $\mathfrak u^+$ and $\mathfrak u^-$ be the spans of the matrix units $E_{ij}$ with $\lambda_i>\lambda_j$ and with $\lambda_i<\lambda_j$. For a linear form $\nu$ on $\mathfrak h$ let $\chi_\nu:Z(\mathfrak g)\to\C$ be the character by which $Z(\mathfrak g)$ acts on a $\mathfrak g$-module generated by a vector of weight $\nu-\rho$ that $\mathfrak u^+$ annihilates. The Harish-Chandra isomorphism gives $\chi_\nu=\chi_{\nu'}$ exactly when $\nu'$ is a permutation of $\nu$. A vector of weight $\nu+\rho$ that $\mathfrak u^-$ annihilates is a highest weight vector for the opposite positive system, whose half sum is $-\rho$, so $Z(\mathfrak g)$ acts on it by $\chi_\nu$ as well.

We use three classical theorems. The group $U(J)$ is the product of $SU(J)$ and its compact center, and their intersection is finite. The statements below therefore follow from the statements for the connected semisimple group $SU(J)$ with finite center by fixing the central character.
\begin{description}[leftmargin=2.2em,style=nextline]
\item[(D1)] Harish-Chandra's parametrization of the discrete series \cite[Theorems~9.20 and~12.21]{KnappRT}. For every parameter $\lambda$ there is an irreducible unitary representation $\pi_\lambda$ of $U(J)$ on a closed invariant subspace of $L^2(U(J))$, with infinitesimal character $\chi_\lambda$. The $K$-type of highest weight $\Lambda=\lambda+\rho-2\rho_c$ occurs in $\pi_\lambda$ with multiplicity one, and every $K$-type of $\pi_\lambda$ has a highest weight of the form $\Lambda+\sum_{\alpha\in\Delta_\lambda^+}n_\alpha\alpha$ with integers $n_\alpha\ge0$. Two parameters give equivalent representations exactly when they differ by a permutation of the indices that preserves $\varepsilon$. Every irreducible closed invariant subspace of the right regular representation on $L^2(U(J))$ is equivalent to some $\pi_\lambda$.
\item[(D2)] The orthogonality relations for a square-integrable irreducible representation $\pi$ \cite[Chapter~IX]{KnappRT}. There is a number $\mathfrak d_\pi>0$, the formal degree for the fixed Haar measure, with
\[
 \int_{U(J)}\langle\xi_1,\pi(g)\eta_1\rangle\overline{\langle\xi_2,\pi(g)\eta_2\rangle}\,dg
 =\mathfrak d_\pi^{-1}\langle\xi_1,\xi_2\rangle\langle\eta_2,\eta_1\rangle .
\]
\item[(D3)] Harish-Chandra's finiteness theorem \cite[Lemma~77]{HC66}. If a smooth function in $L^2(U(J))$ is right $K$-finite and $Z(\mathfrak g)$-finite, then the smallest closed subspace of $L^2(U(J))$ that contains it and is invariant under right translation is an orthogonal sum of finitely many irreducible closed invariant subspaces.
\end{description}
Here $Z(\mathfrak g)$ acts on smooth functions by the left-invariant differential operators $R(z)$, where $(R(X)\varphi)(g)=\frac{d}{dt}\varphi(ge^{tX})|_{t=0}$ for $X\in\mathfrak u(J)$ and $R$ extends complex-linearly and multiplicatively to $U(\mathfrak g)$.

\begin{lemma}[Holomorphic form and infinitesimal character]\label{f3:lem:central}
Let $\lambda$ be a parameter on $U(J)$. For every $g_0\in U(J)$ there are $a\in K$ and a neighborhood $\Omega_0$ of $g_0$ in $\operatorname{GL}_n(\C)$ such that

\begin{equation}\label{f3:eq:holomorphic-form}
 \psi_\lambda(g)=c_\Lambda^{-1}\int_K m_\Lambda(au)\,\overline{m_\Lambda(u)}\;\frac{du}{m_{-\mu}\bigl((au)^{-1}gu\bigr)}\qquad(g\in\Omega_0\cap U(J)),
\end{equation}
and the right side is a holomorphic function of $g\in\Omega_0$. Consequently $\psi_\lambda$ is real analytic and
\[
 R(z)\psi_\lambda=\chi_\lambda(z)\psi_\lambda\qquad(z\in Z(\mathfrak g)).
\]
\end{lemma}
\begin{proof}
Write $g_0=pz$ with $p\in K$ and $z$ positive definite in $U(J)$, and put $a=p$. Then $a^{-1}g_0=z$ is accretive, so $a^{-1}g$ is accretive for $g$ in a neighborhood $\Omega_0$ of $g_0$. Let $g\in\Omega_0\cap U(J)$ have the polar decomposition $g=p'z'$. In the notation of Section~\ref{det-sec:Gproof}, equation \eqref{det-eq:FJPsi} gives $\psi_\lambda(g)=\Psi(p',p'^{-1}g,1)$. A block-diagonal matrix $a'$ satisfies the condition that $a'^{-1}g$ is accretive exactly when $g^{-1}a'$ is accretive, because the inverse of an accretive matrix is accretive. This condition is convex in $a'$ and it forces $a'$ to be invertible. The segment from $p'$ to $a$ therefore stays in the set of $a'\in K_{\C}$ with $a'^{-1}g$ accretive, and Lemma~\ref{det-lem:shift} gives $\Psi(p',p'^{-1}g,1)=\Psi(a,a^{-1}g,1)$. Since $m_\Lambda(u^*)=\overline{m_\Lambda(u)}$ and $u^*a^{-1}gu=(au)^{-1}gu$, this is \eqref{f3:eq:holomorphic-form}. For $g\in\Omega_0$ and $u\in K$ the matrix $u^*a^{-1}gu$ is accretive. Its principal minors do not vanish, so the integrand is continuous in $(g,u)$ and holomorphic in $g$, and the integral is holomorphic on $\Omega_0$.

Put $\Phi(Z)=m_{-\mu}(Z)^{-1}$ on the open set $\mathcal V\subset\operatorname{GL}_n(\C)$ where the principal minors in $m_{-\mu}$ do not vanish. Lemma~\ref{det-lem:equiv}(i) with $w=-\mu$ gives $\Phi(Zb)=\Phi(Z)\prod_ib_{ii}^{\mu_i}$ for every invertible $b$ with $b_{ij}=0$ unless $i=j$ or $\lambda_i<\lambda_j$, since $\mu$ is strictly increasing in $\lambda$. For the holomorphic right derivatives $R(X)\Phi(Z)=\frac{d}{dt}\Phi(Ze^{tX})|_{t=0}$, $X\in\mathfrak g$, this gives $R(X)\Phi=0$ for $X\in\mathfrak u^-$ and $R(H)\Phi=\operatorname{tr}(\mu H)\Phi$ for $H\in\mathfrak h$. The operators $R(X)$ act by holomorphic differential operators on $\mathcal V$ and give a representation of $\mathfrak g$ there, and in it $\Phi$ is a vector of weight $\mu=\lambda+\rho$ that $\mathfrak u^-$ annihilates. Hence $R(z)\Phi=\chi_\lambda(z)\Phi$ for $z\in Z(\mathfrak g)$. For fixed invertible $A_1,A_2$ the function $\Phi_{A_1,A_2}(Z)=\Phi(A_1ZA_2)$ satisfies $R(X)\Phi_{A_1,A_2}=(R(\operatorname{Ad}(A_2^{-1})X)\Phi)_{A_1,A_2}$, and $\operatorname{Ad}(A_2^{-1})$ fixes $Z(\mathfrak g)$, so $R(z)\Phi_{A_1,A_2}=\chi_\lambda(z)\Phi_{A_1,A_2}$. The integrand of \eqref{f3:eq:holomorphic-form} is a multiple of $\Phi_{(au)^{-1},u}(g)$. Differentiation under the integral sign gives $R(z)\psi_\lambda=\chi_\lambda(z)\psi_\lambda$ for the holomorphic extension on $\Omega_0$. On $U(J)$ the holomorphic derivative along $X\in\mathfrak u(J)$ is the derivative of the restriction, which proves the assertion.
\end{proof}

\begin{lemma}[Exclusion of the lowest type]\label{f3:lem:ktype}
Let $\lambda$ and $\lambda'$ be parameters on $U(J)$ such that $\lambda'$ is a permutation of $\lambda$ and both are decreasing along the same ordering of the indices of each sign. If the $K$-type of highest weight $\Lambda=\lambda+\rho-2\rho_c$ occurs in $\pi_{\lambda'}$, then $\lambda'=\lambda$.
\end{lemma}
\begin{proof}
Let $\rho'$ be the half sum of $\Delta^+_{\lambda'}$. The two positive systems contain the same compact roots, so $\rho_c$ is the same for both, and the lowest type of $\pi_{\lambda'}$ is $\lambda'+\rho'-2\rho_c$. By (D1) there are integers $n_\alpha\ge0$ with
\[
 \lambda+\rho=\lambda'+\rho'+\sum_{\alpha\in\Delta^+_{\lambda'}}n_\alpha\alpha .
\]
Take the standard inner product with $\lambda'$. Every $\alpha\in\Delta^+_{\lambda'}$ has $\langle\alpha,\lambda'\rangle>0$, so $\langle\lambda-\lambda',\lambda'\rangle+\langle\rho-\rho',\lambda'\rangle\ge0$. The vectors $\lambda$ and $\lambda'$ have the same length, so $\langle\lambda-\lambda',\lambda'\rangle\le0$ by the Cauchy--Schwarz inequality, with equality exactly when $\lambda=\lambda'$. The difference $\rho'-\rho$ is the sum of the roots in $\Delta^+_{\lambda'}$ that are negative for $\Delta^+_\lambda$, so $\langle\rho-\rho',\lambda'\rangle\le0$. Both terms therefore vanish and $\lambda=\lambda'$.
\end{proof}

\begin{theorem}[The real coefficient]\label{f3:thm:real-coefficient}
Let $\lambda$ be a parameter on $U(J)$ with $\gamma(\lambda)\ge8n^2+1$ and $|\lambda_i|\le L_\lambda$ for all $i$. Let $v_\lambda$ be a unit highest weight vector of the $K$-type $\Lambda$ of the discrete series representation $\pi_\lambda$.
\begin{enumerate}[label=(\roman*)]
\item For all $g\in U(J)$ we have $\psi_\lambda(g)=\langle v_\lambda,\pi_\lambda(g)v_\lambda\rangle$.
\item For every integer $0\le A\le\gamma(\lambda)$ we have $|\psi_\lambda(g)|\le(2/\|g\|)^A$, and $\psi_\lambda$ is integrable.
\item The number $\mathfrak d_\lambda=(\int_{U(J)}|\psi_\lambda|^2)^{-1}$ is the formal degree of $\pi_\lambda$, and $e=\mathfrak d_\lambda\psi_\lambda$ satisfies $e*e=e$ and $e(g^{-1})=\overline{e(g)}$, where $(\varphi*\varphi')(x)=\int\varphi(xg^{-1})\varphi'(g)\,dg$.
\item Let $(X_\alpha)$ be an orthonormal basis of the off-block part of $\mathfrak u(J)$ for the trace form. Then $\sum_\alpha\|d\pi_\lambda(X_\alpha)v_\lambda\|^2$ is at most $2n(L_\lambda+n)^2$.
\end{enumerate}
Proposition~\ref{det-hyp:real-det} applies these assertions to the initial types.
\end{theorem}
\begin{proof}
Proposition~\ref{det-prop:A1} gives $|\psi_\lambda(g)|\le(2/\|g\|)^c$ for real $0\le c\le\gamma(\lambda)$, which is the bound in (ii). Lemma~\ref{det-lem:decayint}, applied to $U(J)$ inside $U(J\oplus1)$ at $y=1$, gives $\int_{U(J)}(2/\|g\|)^c\,dg<\infty$ for $c\ge8n^2+1$. Hence $\psi_\lambda$ is integrable, and it is square integrable since $|\psi_\lambda|\le1$.

We next record the behavior under $K$. Let $(\tau_\Lambda,V_\Lambda)$ be the irreducible representation of $K$ of highest weight $\Lambda$ with unit highest weight vector $v$, so that $m_\Lambda(k)=\langle v,\tau_\Lambda(k)v\rangle$ on $K$. For $u_1\in V_\Lambda$ and $g=pz$ with $p\in K$ and $z$ positive definite put
\begin{align*}
 \psi^{u_1}(pz)&=c_\Lambda^{-1}\int_Km_\Lambda(pu)\,\langle\tau_\Lambda(u)v,u_1\rangle\,\frac{du}{m_{-\mu}(u^*zu)} ,\\
 \psi_{u_1}(pz)&=c_\Lambda^{-1}\int_K\langle u_1,\tau_\Lambda(pu)v\rangle\,\overline{m_\Lambda(u)}\,\frac{du}{m_{-\mu}(u^*zu)} .
\end{align*}
Then $\psi^v=\psi_v=\psi_\lambda$. The map $u_1\mapsto\psi^{u_1}$ is linear and $u_1\mapsto\psi_{u_1}$ is conjugate-linear. For $k\in K$ we have $pzk=(pk)(k^{-1}zk)$, and the substitution $u\mapsto k^{-1}u$ gives

\begin{equation}\label{f3:eq:k-covariance}
 \psi^{u_1}(gk)=\psi^{\tau_\Lambda(k)u_1}(g),\qquad\psi_{u_1}(k^{-1}g)=\psi_{\tau_\Lambda(k)u_1}(g).
\end{equation}
In particular the right translates of $\psi_\lambda$ by $K$ span a finite-dimensional space, and in it $\psi_\lambda$ is the image of the highest weight vector $v$ under a $K$-equivariant linear map from $V_\Lambda$.

By Lemma~\ref{f3:lem:central} the function $\psi_\lambda$ is smooth and $Z(\mathfrak g)$-finite. Let $\mathcal H$ be the closed span of its right translates. By (D3), $\mathcal H$ is an orthogonal sum of irreducible closed invariant subspaces $\mathcal H_1,\ldots,\mathcal H_q$, and by (D1) each $\mathcal H_j$ is equivalent to $\pi_{\lambda_j}$ for a parameter $\lambda_j$, which we take decreasing along the ordering of each sign that makes $\lambda$ decreasing. Let $\psi_j$ be the orthogonal projection of $\psi_\lambda$ to $\mathcal H_j$. The projection commutes with right translation and $\psi_\lambda$ generates $\mathcal H$, so $\psi_j\ne0$. For $\varphi\in C_c^\infty(U(J))$ the function $R(\varphi)\psi_\lambda=\int\varphi(g)\psi_\lambda(\,\cdot\,g)\,dg$ is a smooth vector of $\mathcal H$ and a smooth function, and $R(z)$ commutes with right translation for central $z$, so $R(z)R(\varphi)\psi_\lambda=\chi_\lambda(z)R(\varphi)\psi_\lambda$. Projecting to $\mathcal H_j$ and choosing $\varphi$ with $R(\varphi)\psi_j\ne0$ shows that $\mathcal H_j$ has infinitesimal character $\chi_\lambda$. Hence $\lambda_j$ is a permutation of $\lambda$. By \eqref{f3:eq:k-covariance} the vector $\psi_j$ is a highest weight vector of weight $\Lambda$ for the right action of $K$, so the $K$-type $\Lambda$ occurs in $\pi_{\lambda_j}$. Lemma~\ref{f3:lem:ktype} gives $\lambda_j=\lambda$ for every $j$.

Write $\pi=\pi_\lambda$ on a Hilbert space $H_\pi$ and
$c_{\xi,\eta}(g)=\langle\xi,\pi(g)\eta\rangle$.
Let $T:H_\pi\to\mathcal H_j$ be a unitary intertwining operator
for right translation. Choose nonnegative functions
$\varphi_n\in C_c^\infty(U(J))$ of integral one whose supports shrink
to the identity, and define
\[
 (L_nf)(x)=\int_{U(J)}\varphi_n(g)f(gx)\,dg.
\]
Left translations act strongly continuously on $L^2(U(J))$, so
$L_nf\to f$ in $L^2$ for every $f\in L^2(U(J))$.
For each $n$, the functional
\[
 \eta\longmapsto\int_{U(J)}\varphi_n(g)(T\eta)(g)\,dg
\]
is bounded and linear. Since the inner product is conjugate-linear
in the first variable, there is a unique $\xi_n\in H_\pi$ for which
this functional equals $\langle\xi_n,\eta\rangle$.
The intertwining identity $T\pi(x)\eta=R(x)T\eta$ gives
\[
 (L_nT\eta)(x)
 =\int_{U(J)}\varphi_n(g)(T\pi(x)\eta)(g)\,dg
 =\langle\xi_n,\pi(x)\eta\rangle=c_{\xi_n,\eta}(x).
\]
Fix a unit vector $\eta_0\in H_\pi$. By (D2),
\[
 \|\xi_n-\xi_l\|^2
 =\mathfrak d_\pi\|L_nT\eta_0-L_lT\eta_0\|_{L^2}^2.
\]
Thus $(\xi_n)$ is Cauchy; write $\xi$ for its limit. Applying (D2)
again, for every $\eta\in H_\pi$ we have
$c_{\xi_n,\eta}\to c_{\xi,\eta}$ in $L^2$. Comparison with
$L_nT\eta\to T\eta$ proves $T\eta=c_{\xi,\eta}$ in $L^2$.
Consequently $\psi_j=c_{\xi_j,\eta_j}$ for suitable
$\xi_j,\eta_j\in H_\pi$, and $\eta_j$ is a highest weight vector
of weight $\Lambda$ for $K$. The multiplicity-one assertion in (D1)
gives $\eta_j\in\C v_\lambda$. Summing the finitely many components
and absorbing these scalars into their first vectors yields
$\psi_\lambda=c_{\xi,v_\lambda}$ in $L^2$ for some $\xi\in H_\pi$.
Both functions are continuous, so this equality holds at every group
element.

Left translation gives $c_{\xi,v_\lambda}(k^{-1}g)=c_{\pi(k)\xi,v_\lambda}(g)$, and $\xi'\mapsto c_{\xi',v_\lambda}$ is conjugate-linear and injective by (D2). Comparing with the second relation in \eqref{f3:eq:k-covariance}, we obtain a linear $K$-equivariant map $V_\Lambda\to H_\pi$ that sends $v$ to $\xi$. Hence $\xi$ is a highest weight vector of weight $\Lambda$, and $\xi\in\C v_\lambda$. Since $\psi_\lambda(1)=1$, this proves (i).

For (iii), (D2) with all four vectors equal to $v_\lambda$ gives $\int|\psi_\lambda|^2=\mathfrak d_\pi^{-1}$. The identity $\psi_\lambda(g^{-1})=\langle\pi(g)v_\lambda,v_\lambda\rangle=\overline{\psi_\lambda(g)}$ gives the symmetry of $e$, and
\[
 (\psi_\lambda*\psi_\lambda)(x)=\int\langle v_\lambda,\pi(g)v_\lambda\rangle\overline{\langle v_\lambda,\pi(g)\pi(x)^{-1}v_\lambda\rangle}\,dg
 =\mathfrak d_\pi^{-1}\langle\pi(x)^{-1}v_\lambda,v_\lambda\rangle=\mathfrak d_\pi^{-1}\psi_\lambda(x)
\]
gives $e*e=e$.

For (iv), let $(Y_\beta)$ be a basis of the block-diagonal part of $\mathfrak u(J)$ that is orthonormal for $-\operatorname{tr}(XY)$. The Casimir elements for the trace form are $\Omega=\sum_\alpha X_\alpha^2-\sum_\beta Y_\beta^2=\sum_{i,j}E_{ij}E_{ji}$ and $\Omega_K=-\sum_\beta Y_\beta^2$. Modulo $U(\mathfrak g)\mathfrak u^+$ we have $\Omega\equiv\sum_iE_{ii}^2+\sum_{\lambda_i>\lambda_j}(E_{ii}-E_{jj})$, so $\Omega$ acts on a highest weight vector of weight $\nu$ by $\langle\nu,\nu+2\rho\rangle$ and $\chi_\lambda(\Omega)=\|\lambda\|^2-\|\rho\|^2$. The same computation in $K$ shows that $\Omega_K$ acts on $v_\lambda$ by $\|\Lambda+\rho_c\|^2-\|\rho_c\|^2$. The operators $d\pi(X_\alpha)$ are skew-adjoint and $\Lambda+\rho_c=\lambda+\rho-\rho_c$, so
\[
 \sum_\alpha\|d\pi(X_\alpha)v_\lambda\|^2=\langle v_\lambda,d\pi(\Omega_K-\Omega)v_\lambda\rangle
 =2\langle\lambda,\rho-\rho_c\rangle+\|\rho-\rho_c\|^2+\|\rho\|^2-\|\rho_c\|^2 .
\]
The entries of $\rho$ and of $\rho-\rho_c$ have absolute value at most $(n-1)/2$. The right side is therefore at most $n^2L_\lambda+n^3/2\le2n(L_\lambda+n)^2$.

The integrability, coefficient identity, multiplicity and derivative bound now concern the discrete series with parameter $\lambda$. The compatibility of the global lifts with their types is treated in the chain comparison.
\end{proof}
The theorem rests on (D1), (D2) and (D3) and on the results of Sections~\ref{det-sec:A1} and~\ref{det-sec:Gproof} namely Proposition~\ref{det-prop:A1} and Lemmas~\ref{det-lem:decayint}, \ref{det-lem:equiv} and~\ref{det-lem:shift}. The uniqueness argument gives the coefficient identity independently of the integral formulas of \cite{FJ80} and \cite{Sun07}. Lemma~\ref{det-lem:near1} now holds for every parameter with $\gamma(\lambda)\ge8n^2+1$.

\begin{lemma}[Near the identity]\label{det-lem:near1}
Let $\lambda$ satisfy $\gamma(\lambda)\ge8n_{\mathrm{det}}^2+1$ and $\lvert\lambda_i\rvert\le L$. For $X$ in the Lie algebra of $U(J)$, $\lvert\psi_\lambda(e^X)-1\rvert\le3{n_{\mathrm{det}}}({n_{\mathrm{det}}}+L)\lVert X\rVert_F$. In particular $\lvert\psi_\lambda(g)\rvert\ge1/2$ when $\lVert g-1\rVert_F\le\rho_0({n_{\mathrm{det}}},L):=(12{n_{\mathrm{det}}}({n_{\mathrm{det}}}+L))^{-1}$.
\end{lemma}

\begin{proof}
$\lvert\psi(e^X)-1\rvert\le\lVert(\pi(e^X)-1)v\rVert\le\int_0^1\lVert\pi(e^{sX})d\pi(X)v\rVert ds=\lVert d\pi(X)v\rVert$. Write $X=X_{\mathfrak k}+X_{\mathfrak p}$ (block-diagonal and off-block parts). On the lowest $K$-type, $\lVert d\pi(X_{\mathfrak k})v\rVert\le\sum_i\lvert\Lambda_i\rvert\,\lVert X_{\mathfrak k}\rVert\le {n_{\mathrm{det}}}(L+{n_{\mathrm{det}}})\lVert X\rVert_F$, since the weights of the $K$-type lie in the convex hull of the Weyl orbit of $\Lambda$. For an orthonormal basis $(X_\alpha)$ of $\mathfrak p$ for the trace form, Theorem~\ref{f3:thm:real-coefficient}(iv) gives $\sum_\alpha\lVert d\pi(X_\alpha)v\rVert^2\le2{n_{\mathrm{det}}}(L+{n_{\mathrm{det}}})^2$, so $\lVert d\pi(X_{\mathfrak p})v\rVert\le\sqrt{2{n_{\mathrm{det}}}}(L+{n_{\mathrm{det}}})\lVert X\rVert_F$. Adding gives the bound. If $\lVert g-1\rVert_F\le\rho_0\le\tfrac1{12}$ then $\lVert\log g\rVert_F\le2\lVert g-1\rVert_F$, which gives the last claim.
\end{proof}

\subsection{The initial spaces and parameters}\label{sec:initial-spaces}
Write $d_\lambda=(\int_{U(J)}\lvert\psi_\lambda\rvert^2)^{-1}$ for the formal degree and $e_\lambda=d_\lambda\overline{\psi_\lambda}$. By Schur orthogonality $\pi_\lambda(e_\lambda)$ is the orthogonal projection onto $\mathbb Cv_\lambda$, where $\pi(f)=\int f(g)\pi(g)\,dg$, and $e_\lambda\ast f\ast e_\lambda=(\int f\psi_\lambda)\,e_\lambda$ for $f\in L^1$. A form of type $e_\lambda$ is an automorphic function $F$ with $R(e_\lambda)F=F$, where $R(f)F(x)=\int f(g)F(xg)\,dg$.

\paragraph{The initial spaces.} In the restriction calculation write $V_0=Y_0$, $Z_0=V_0\oplus E\tilde e$ with $\langle\tilde e,\tilde e\rangle=1$, and $H_0=U(V_0)$, $G_0=U(Z_0)$. In the following real and adelic calculations we abbreviate $H_0,G_0$ to $H,G$ (neither denotes the finite translate group or rational Gram matrix). Write $\mathbb A=\mathbb A_F$. The initial rank is ${n_{\mathrm{det}}}=r$; at each real place the signature of $V_0$ is $(r-m/2,m/2)$. Use the graded finite lattice $\widehat L$ of Lemma~\ref{lem:finite-frames} on $V_0$, and $\widehat L\oplus\widehat{\mathcal O}_E\tilde e$ on $Z_0$. The Hermitian matrix in rational coordinates is $J_E$; in real orthonormal frames it is the diagonal sign matrix $J$. In finite integral frames the Hermitian matrix is unimodular. The initial forms have type $e_\lambda=\prod_{w\in\Phi}e_{\lambda_w}$ and the forms on $Z_0$ have type $e_\kappa=\prod_{w\in\Phi}e_{\kappa_w}$, with parameters specified below.

For a real coefficient kernel $e$ and a compact open finite level $J_f$, let $\mathcal P(e,J_f)$ denote the full space of bounded continuous automorphic functions fixed by right convolution with $e$ and by right translation by $J_f$. This is the form-space convention of \cite{sernau-grh}. At the initial node set $P=\mathcal P(e_\lambda,K_{H_0}(M))$. At the initial node of the second grid set $P^\flat_0=\mathcal P(e_\kappa,K_{G_0}(\overline{\pi_M}^{\,b}\mathcal O_E))$. Neither space is defined as the image of a lift.
\subsection{Restriction at the prescribed indefinite signature}\label{det-sec:A3}

\paragraph{The actual parameters}

At a real place $w$ write $B=w_0(w)$ for the smallest weight of the place. The index set of $V_0=Y_0$ is $X\sqcup M_H$ with $\lvert X\rvert=k-1$ and $\lvert M_H\rvert=m$, and that of $Z_0=Z_{0,0}$ is $X\sqcup M_G$, $M_G=M_H\sqcup\{*\}$. We number $M_G$ by $a=0,\dots,m$, with $*$ the last index $a=m$. The signs are $+$ on $X$ and $(-1)^a$ on $M_G$. The grid parameters are, for $i=0,\dots,k-2$ indexing $X$ and $a$ indexing $M_G$,
\[
\begin{aligned}\lambda_{X,i}&=\tfrac k2-1-i,&\lambda_{M,a}&=h_2-w_{a+1}\quad(0\le a<m),\\\lambda^Z_{X,i}&=\lambda_{X,i}+\tfrac12,&\lambda^Z_{M,a}&=h_2-w_{a+1}+\tfrac12\quad(0\le a\le m),\end{aligned}
\]
where $w_j=b_\bullet+jh+h_2$, $h=2h_2$, $h_2=r^8$, and $b_\bullet=\kappa_w$ is the weight of Section~\ref{sec:parameters} at the place $w$. The forms on $V_0$ have type $e_\lambda$, and the forms on $Z_0$ have type $e_\kappa$ with $\kappa=-\lambda^Z$.

\begin{lemma}[Steep parameters]\label{det-lem:steep}
The lowest $K$-types satisfy: $\Lambda_\lambda=0$ on $X$; on $M_H$, $\Lambda_\lambda\in[-3B,-B]$ and is strictly decreasing in $a$; $\Lambda_\kappa=0$ on $X$; on $M_G$, $\Lambda_\kappa\in[B,3B]$ and is strictly increasing in $a$. Moreover $\gamma(\lambda),\gamma(\kappa)\ge h-{n_{\mathrm{det}}}\ge r^8$, and $\lvert\lambda_i\rvert,\lvert\kappa_i\rvert\le3B$.
\end{lemma}

\begin{proof}
Every $X$-parameter exceeds every $M$-parameter. For $i\in X$ (on $V_0$), $\#\{j:\lambda_j<\lambda_i\}=(k-2-i)+m$ and $\#\{\lambda_j>\lambda_i\}=i$; among indices of sign $+$ the counts are $(k-2-i)+m/2$ and $i$. So $\rho_i=\tfrac12(k-2-2i+m)$, $\rho_{c,i}=\tfrac12(k-2-2i+m/2)$, and
\[
\Lambda_i=\bigl(\tfrac k2-1-i\bigr)+\tfrac12(k-2-2i+m)-(k-2-2i+\tfrac m2)=0 .
\]
On $Z$ the extra index $*$ adds one to both lower counts and $\lambda^Z_i=\tfrac k2-\tfrac12-i$; the same computation gives $\Lambda^Z_i=0$, hence $\Lambda_\kappa=-\Lambda^Z=0$ on $X$. For both initial ranks, which are at most ${n_{\mathrm{det}}}+1$, we have $\lvert\rho_a\rvert\le\frac{{n_{\mathrm{det}}}}2$ and $\lvert2\rho_{c,a}\rvert\le {n_{\mathrm{det}}}$ on $M$, so $\lvert\Lambda_a-\lambda_a\rvert\le\frac32{n_{\mathrm{det}}}$. With $\lambda_a=h_2-w_{a+1}$ (plus $\frac12$ on $Z_0$), the bounds $w_1-w_0=h\ge h_2+2{n_{\mathrm{det}}}$ and $w_{m+1}=w_0+(m+1)h\le2w_0$ give $\Lambda_a\in[-3B,-B]$. Consecutive $\lambda_a$ differ by $-h$, $\rho$ changes by $-1$, and $2\rho_c$ by at most ${n_{\mathrm{det}}}$ in absolute value, so $\Lambda_a$ is strictly decreasing. Negation gives the claims for $\kappa$. Opposite signs occur only between $X$ and $M$, or between distinct $a$, so the gaps are at least $h-{n_{\mathrm{det}}}$; and $\lvert\lambda_a\rvert\le w_{m+1}\le2w_0$.
\end{proof}

\begin{proposition}[Identification of the initial coefficients]\label{det-hyp:real-det}
The prescribed real kernels at the two initial nodes are the formal-degree idempotents of the discrete series with the signed parameters of Lemma~\ref{det-lem:steep}. Their normalized coefficients are \eqref{det-eq:FJ}; the lowest compact types have multiplicity one and the derivative and integrability estimates of Theorem~\ref{f3:thm:real-coefficient} apply to them.
\end{proposition}
\begin{proof}
We use the original parameter and form-space conventions \cite{sernau-grh}. Number the base indices by $0,\ldots,r-1$, and append index $r$ in the second grid. At the first node the signed doubled parameter is twice the target parameter, with signs $+$ on the stem of length $k-1$ and $(-1)^a$ on the remaining indices $k-1+a$. At the second node the base parameter acquires $1$ in doubled coordinates, and the form kernel in that grid uses its negative. The extra index has sign $+$ because $m$ is even. Substituting $w_j=\kappa_\tau+jh+h_2$, $h=2h_2$ gives exactly the two parameters of Section~\ref{det-sec:A3}, including the shift by $1/2$ and the conjugation on $Z_0$. In particular their parity, regularity and opposite-sign gaps are those of Lemma~\ref{det-lem:steep}; for sufficiently large $x$, $r^8\ge8(r+1)^2+1$.

The kernel at a parameter is defined using the normalized Flensted--Jensen integral, not a separate cohomologically induced module. Its polar-decomposition expression is \eqref{det-eq:FJ}: in the original definitions of \cite{sernau-grh}, the independence of the accretive splitting gives this expression by taking $g=pzq^*$ with $p,q\in K$ and $z$ positive. The weights in the integral are $\lambda+\rho$ and $\lambda+\rho-2\rho_c$, in undoubled notation, and compact Haar has mass one. Thus the normalized integral is the one of Theorem~\ref{f3:thm:real-coefficient}, not merely a function with the same infinitesimal character. Apply that theorem, retaining its classical discrete-series inputs (D1)--(D3). The convolution projectors are unaffected by a common Haar rescaling, since the formal degree rescales inversely. This identifies the initial kernels. Propositions~\ref{hyp:real-harmonic} and~\ref{hyp:chain-identity} identify the prescribed theta arrows with these types.
\end{proof}
\paragraph{A phase-cancelling point}

\begin{lemma}\label{det-lem:omega}
There is $\omega=1_X\oplus\omega_M\in G_w$ with $\lVert\omega\rVert\le(m+1)(6B)^{m+1}$ such that the $V_0\times V_0$ block of $\omega\,\mathrm{diag}(\Lambda_\kappa)\,\omega^{-1}$ is $\mathrm{diag}(\Lambda_\lambda)$. Consequently, for every $s\in H_w$ and $s'=\omega^{-1}(s\oplus1)\omega$,
\[
\mathrm{tr}\bigl(\Lambda_\lambda\,\ell(s-1)\bigr)=\mathrm{tr}\bigl(\Lambda_\kappa\,\ell(s'-1)\bigr)
\]
for $\ell=\mathrm{id}$, and for $\ell(X)=\log(1+X)$ whenever both $\|s-1\|$ and $\|s'-1\|$ are less than one.
\end{lemma}

\begin{proof}
Let $b_a=\Lambda_{\lambda,a}$ ($a<m$), strictly decreasing in $[-3B,-B]$, and $a_0>a_1>\dots>a_m$ the values of $\Lambda_\kappa$ on $M_G$ in decreasing order, in $[B,3B]$; the value $\Lambda_{\kappa,a}$ is $a_{m-a}$. Let $J_M=\mathrm{diag}((-1)^a)_{a\le m}$ and look for a $J_M$-Hermitian matrix
\[
A=\begin{pmatrix}\mathrm{diag}(b)&z\\ \tilde z^{\mathsf T}&\alpha\end{pmatrix},\qquad\tilde z_a=(-1)^a\bar z_a,\ \alpha\in\mathbb R,
\]
with eigenvalues $a_0,\dots,a_m$. Its characteristic polynomial is
\[
 (t-\alpha)\prod_{0\le a<m}(t-b_a)
 -\sum_{0\le a<m}(-1)^a|z_a|^2\prod_{a'\ne a}(t-b_{a'}).
\] It equals $\prod_j(t-a_j)$ if $\alpha=\sum a_j-\sum b_a$ and $(-1)^a\lvert z_a\rvert^2=-\prod_j(b_a-a_j)/\prod_{a'\ne a}(b_a-b_{a'})$: the difference then has degree below $m$ and vanishes at the $m$ points $b_a$. The right side has sign $-(-1)^{m+1}(-1)^a=(-1)^a$ ($m$ even), so $z_a$ exists, and $\lvert z_a\rvert^2\le(6B)^{m+1}$.

An eigenvector for $a_j$ is $v_j=(z_a/(a_j-b_a))_a\oplus1$, and its $J_M$-norm is
\[
\langle v_j,v_j\rangle=1+\sum_a\frac{(-1)^a\lvert z_a\rvert^2}{(a_j-b_a)^2}=\frac{\prod_{i\ne j}(a_j-a_i)}{\prod_a(a_j-b_a)},
\]
the derivative at $a_j$ of $t-\alpha-\sum_a(-1)^a\lvert z_a\rvert^2/(t-b_a)=\prod_i(t-a_i)/\prod_a(t-b_a)$. Its sign is $(-1)^j$, which is the sign $(-1)^{m-j}$ of the index carrying $a_j$. Eigenvectors of distinct eigenvalues of a $J_M$-Hermitian matrix are $J_M$-orthogonal. So the matrix $\omega_M$ whose column at index $a$ is $v_{m-a}/\lvert\langle v_{m-a},v_{m-a}\rangle\rvert^{1/2}$ satisfies $\omega_M^*J_M\omega_M=J_M$ and $A\omega_M=\omega_M\mathrm{diag}(\Lambda_\kappa)$. Entries of $v_j$ are at most $(6B)^{(m+1)/2}$ (since $a_j-b_a\ge2B\ge1$), and $\lvert\langle v_j,v_j\rangle\rvert\ge(6B)^{-m}$, which gives the norm bound. The $M_H$ block of $A$ is $\mathrm{diag}(b)$; on $X$ both weights vanish and $\omega$ is the identity. For the consequence, $s'-1=\omega^{-1}((s-1)\oplus0)\omega$, so $\ell(s'-1)=\omega^{-1}(\ell(s-1)\oplus0)\omega$, and $\mathrm{tr}(\Lambda_\kappa\omega^{-1}(Y\oplus0)\omega)=\mathrm{tr}([\omega\Lambda_\kappa\omega^{-1}]_{V_0\times V_0}Y)=\mathrm{tr}(\Lambda_\lambda Y)$.
\end{proof}

\paragraph{Near-diagonal points can be moved near the identity}

For $s\in H_w$ write $s'=\omega^{-1}(s\oplus1)\omega$ and $\theta(s)=\psi_\lambda(s)\overline{\psi_\kappa(s')}$.

\begin{lemma}[Transport]\label{det-lem:transport}
Let $s\in H_w$ with $\lVert s-a_s\rVert_F^2+\lVert s'-a_{s'}\rVert_F^2\le r_s^2$, $r_s\le1/100$. There is $u\in U(X)\subset K_H$ with $\theta(us)=\theta(s)$, $\lVert us-1\rVert_F\le5r_s$ and $\lVert(us)'-1\rVert_F\le5r_s$.
\end{lemma}

\begin{proof}
Put $X_0=s-1$ and $X_0'=s'-1$. For a real diagonal $W$ and $g=1+Y\in U(J)$, expanding $g^*Jg=J$ gives $Y+JY^*J=-JY^*JY$, hence
\[
\mathrm{Re}\,\mathrm{tr}(WY)=-\tfrac12\sum_{i,k}W_i\varepsilon_i\varepsilon_k\lvert Y_{ki}\rvert^2 .
\]
Take real parts in Lemma~\ref{det-lem:omega} with $\ell=\mathrm{id}$, use $\Lambda_\lambda=0=\Lambda_\kappa$ on $X$, $\Lambda_\lambda\le-B$ on $M_H$ and $\Lambda_\kappa\ge B$ on $M_G$, both at most $3B$ in size, and note that the entries with $\varepsilon_i\ne\varepsilon_k$ are entries of $s-a_s$ (resp.\ $s'-a_{s'}$). This gives
\[
\tfrac B2\Bigl(\sum_{i\in M_H}\sum_{k:\varepsilon_k=\varepsilon_i}\lvert(X_0)_{ki}\rvert^2+\sum_{i\in M_G}\sum_{k:\varepsilon_k=\varepsilon_i}\lvert(X_0')_{ki}\rvert^2\Bigr)\le\tfrac{3B}2r_s^2 ,
\]
so the $M_H$-columns of $X_0$ and the $M_G$-columns of $X_0'$ have Frobenius norm at most $2r_s$. Next, $\lVert s\rVert\le\lVert a_s\rVert+r_s\le1+2r_s$. For $i\in M_H$ we also have $\lvert s_{ii}\rvert\ge1-2r_s$. For $i\in M_H$, the $(i,j)$ entries of $s^*Js=J$ with $j\in X$ give $\varepsilon_i\bar s_{ii}s_{ij}=-\sum_{k\ne i}\varepsilon_k\overline{(X_0)_{ki}}s_{kj}$, so the row $(s_{ij})_{j\in X}$ has norm at most $\frac{1+2r_s}{1-2r_s}\lVert(X_0)_{\cdot i}\rVert$; hence $\lVert s_{M_H,X}\rVert_F^2\le5r_s^2$. Then $s_{XX}^*s_{XX}=1-s_{M_H,X}^*J_Ms_{M_H,X}$, so $s_{XX}=u_0P_0$ with $u_0$ unitary and $\lVert P_0-1\rVert_F\le\lVert s_{M_H,X}^*J_Ms_{M_H,X}\rVert_F\le5r_s^2$. Put $u=u_0^{-1}\oplus1$. The $X$-columns of $us-1$ are $(P_0-1;s_{M_H,X})$ and its $M_H$-columns are $u(X_0)_{\cdot,M_H}$, so $\lVert us-1\rVert_F\le5r_s$.

Since $\omega=1_X\oplus\omega_M$ commutes with $u\oplus1$, $(us)'=(u\oplus1)s'$ and $s'_{XX}=s_{XX}$. The same argument applied to $s'$, whose $M_G$-columns are controlled, bounds $\lVert(us)'-1\rVert_F\le5r_s$, with no dependence on $\omega$. Finally $U(X)$ lies in the Levi subgroup of $K$ that fixes the highest-weight line of the lowest $K$-type, and it acts there by $\det^{0}=1$ because the weight vanishes on $X$. So $\pi_\lambda(u)v_\lambda=v_\lambda$, $\pi_\kappa(u\oplus1)v_\kappa=v_\kappa$, and $\theta(us)=\theta(s)$.
\end{proof}

\section{Bessel kernels and Poincar\'e series}\label{sec:bessel-construction}

\subsection{The ramified source and local lattices}\label{sec:ramified-source}
Let $X$ be the full source space of dimension $d_X$. We use the standard definite space of rank $k$, the one-row Weyl weight of degree $a$ at each $\tau\in A$ and weight zero elsewhere, with determinant exponent zero throughout. Its level $K_X$ imposes principal congruences at the chosen places above $p_0,p_1$ and fixes the last row modulo the primes $w\in\mathcal W_N:=\{w\mid N:v_w(\pi_N)=1\}$. Away from $MN$ the level is maximal. The two principal congruences give trivial stabilizers by Lemma~\ref{lem:free-level}. The source is unramified away from the stated level.

For each place $w$ of the last-row level, the scalar residue group $C_w\cong\mathbb F_N^\times$ acts by right translations on the source. Let $X^{\rm ram}$ be the intersection of the kernels of $\sum_{u\in C_w}R(u)$ over these places, and put $d_S=\dim X^{\rm ram}$.
\begin{lemma}\label{lem:ramified-source-codim}
At the specified source level,
\begin{equation}\label{eq:ramified-codim}
 d_X-d_S\le d_Xf/(N-1).
\end{equation}
\end{lemma}
\begin{proof}
Adjoin the scalar units at a selected place $w$ to $K_X$. They normalize $K_X$, and their quotient by the units already in $K_X$ is $C_w$. The enlarged level retains both principal congruences, so its rational stabilizers are trivial. If a scalar residue class $u$ fixes a class $g$ for the original level, then $gu=\gamma gk'$ for some rational $\gamma$ and $k'\in K_X$. Thus $g^{-1}\gamma g=uk'^{-1}$ lies in the enlarged level. Triviality of the stabilizer forces $\gamma=1$ and $u\in K_X$. The action on classes is therefore free.

On each orbit of $N-1$ classes, a scalar-invariant form has its value determined by one value: the other values follow from the equivariance of the form. Conversely, any value at one class extends to an invariant form on the orbit since the scalar quotient acts with order $N-1$. The invariant space has dimension $d_X/(N-1)$. The average $|C_w|^{-1}\sum_{u\in C_w}R(u)$ projects onto that space. Taking the intersection of the kernels of at most $f$ such projections gives \eqref{eq:ramified-codim} by the dimension inequality for intersections.
\end{proof}

At a finite embedding $\iota$ above $p$, let $M_\iota$ be the module of source forms integral in the transported Weyl values of \eqref{eq:transported-value}. Put $M_\iota^S=M_\iota\cap X^{\rm ram}$. For two modules $M_1,M_2$ we write $[M_1:M_2]\mid p^c$ when every finite list in $M_1$ admits row combinations in $M_2$ by an integral square matrix whose determinant has valuation at most $c$. This definition permits nonnested modules over valuation rings of arbitrary rank-one value group. Products of such matrices add their determinant valuations. Intersecting the target module with a vector subspace that contains the original list does not increase the bound, since row combinations stay in that subspace.

\subsection{The Poincar\'e map and the Bessel subgroup}\label{sec:bessel-poincare}
Put $n_B=m/2$, $\rho=n_B-1$. The rational decomposition of $Y_0$ in Section~\ref{sec:chain-spaces} is the orthogonal sum of $\rho$ hyperbolic planes, the definite $k$-space $X_0$, and the line $Ez$ with $h(z,z)=-N$. Order the basis by the isotropic vectors $e_0,\ldots,e_{\rho-1}$, a basis of $X_0$, $z$, and the dual isotropic vectors $e_a^*$. Let $G_Y=U(Y_0)$, $U$ be the unipotent radical of the parabolic preserving the isotropic flag, and $R=U\rtimes U(X_0)$, where the definite factor acts trivially on the remaining summands. At a chosen finite place the graded lattice of Section~\ref{sec:chain-spaces} gives a reduction map to $H$. Write $R_B$ for the reduction of the integral Bessel subgroup $R$ at the two level primes.

The simple-root character uses the inverse different of $E/\Q$. Write $P(T)=\Phi_{q_1}(T)$, $\zeta=\zeta_{q_1}$ and
\[
 \Delta_E=i\zeta^{1-f/2}\sqrt{-d}\,P'(\zeta),\qquad
 t_\tau=\frac{M\tau(\Delta_E)}{2\pi i}\quad(\tau\in\Phi).
\]
The tower formula and $\mathcal O_E=\mathcal O_K[\zeta]$ of the CM construction give $(\Delta_E)=\mathfrak D_{E/\Q}$. The reciprocal polynomial identity $T^fP(T^{-1})=P(T)$ yields
\[
 P'(\zeta^{-1})=-\zeta^{2-f}P'(\zeta),\qquad \overline{\Delta_E}=-\Delta_E.
\]
In particular $t_\tau$ is real and nonzero. With $J$ the rational Gram matrix, let $d_\tau$ act diagonally by
\[
 d_\tau e_a=N^{-1/2}t_\tau^{\rho-a}e_a,\quad
 d_\tau e_a^*=N^{1/2}t_\tau^{a-\rho}e_a^*,\quad
 d_\tau|_{X_0}=1,\quad d_\tau z=N^{-1/2}z.
\]
The product of the two scaling entries in each hyperbolic pair is one, and the norm of $d_\tau z$ is $-1$. Hence $d_\tau^*Jd_\tau$ has middle block $\operatorname{diag}(I_k,-1)$ and the original hyperbolic blocks. Use this real coordinate change for the Bessel function.

\subsubsection{The different and the Fourier scale}\label{sec:fourier-scale}
The scale of the Fourier variables depends on the different, not just on the conductor of the field. Put $\mathfrak d_E=|\operatorname{disc}(E)|$, $w_E=\operatorname{rd}(E)$ and $V_E=(2/w_E)^f$. We use the additive measures that give $E\backslash\mathbb A_E$ volume one: Lebesgue measure on $\C^\Phi$ and volume $V_E$ on $\widehat{\mathcal O}_E$. Indeed the Minkowski lattice has covolume $2^{-f}\mathfrak d_E^{1/2}=V_E^{-1}$. The different generator in Section~\ref{sec:bessel-poincare} satisfies
\[
 \prod_{\tau\in\Phi}|\tau(\Delta_E)|=w_E^f,
 \qquad \prod_{\tau\in\Phi}|t_\tau|=(Mw_E/(2\pi))^f.
\]
To bound each factor, write $q_1=q_0 q'$ with $q'=3l_0 2^s$; the sets of prime divisors of $q_1$ and $q_0$ coincide. The cyclotomic identity $\Phi_{q_1}(T)=\Phi_{q_0}(T^{q'})$ gives
\[
 |\tau(\Delta_E)|=\sqrt d\,q'|\Phi_{q_0}'(\tau(\zeta)^{q'})|.
\]
The finitely many derivative values on the right are nonzero. With $d$ fixed, $x^{10}\le|\tau(\Delta_E)|\le x^{13}$ for sufficiently large $x$ by the bounds on $q'$ in Section~\ref{sec:scales}. In particular $1\le |t_\tau|\le b^{23}$. We use $r_{\tau a}=|t_\tau|^{2(\rho-a)}/N$ for $0\le a\le\rho$, and write $C_a=V_E\prod_{\tau\in\Phi}r_{\tau a}^{-2}$, $\mathcal C_i=\prod_{0\le a<i}C_a$.

Let $K_f$ be the finite principal level of the target, $\mathcal C_X$ the source classes at level $K_X$, and $h_c$ their rational-block finite representatives in the Bessel coordinates, $c\in\mathcal C_X$. Write $I_X$ for an orthonormal coefficient index set of the full source value space. Let $\nu$ be the unipotent covolume in the prescribed rational and archimedean coordinates. For the cut-series map $\mathcal P$ constructed from the seeds in Lemma~\ref{lem:bessel-unfold-blocks}, set

\begin{equation}\label{eq:bessel-normalized-map}
 B=(\operatorname{vol}(K_f)\nu)^{-1/2}\mathcal P,
 \qquad B_s=B^*sB\quad(s\in H).
\end{equation}
The source metric for $B^*$ is the full Bessel coefficient metric pulled back to $X$. The adjoint in this subsection concerns the moment calculation; the conjugate metric of Section~\ref{sec:twisted-lattices} concerns the separate norm calculation of Proposition~\ref{prop:short-normalized}.

For each pair of classes and residue define the rational set
\[
 \mathcal G(c,s,c'):=\{\gamma\in G_Y(F):h_c^{-1}\gamma_fh_{c'}\text{ is integral and has residue }s\},
\]
where integrality includes the prescribed source and target levels away from $M$. Put $U_c=\{u\in U(F):h_c^{-1}u_fh_c\in K_f\}$. Let $W=(W_i)_{i\in I_X}$ be the full real Bessel vector at the prescribed type, transported by the $d_\tau$. Its unipotent character is the infinite part of the global Bessel character, whose finite part is $\chi_f(u)=\psi_{E,f}(-\sigma_0(u)/(M\Delta_E))$ in the simple-root coordinate $\sigma_0$ of the Bessel flag. Choose cutoffs $\beta_c$ with $\sum_{u\in U_c}\beta_c(u_\infty y)=1$. The amplitude of a rational element is the matrix

\begin{equation}\label{eq:bessel-amplitude}
 F_\gamma(c,c')_{ij}=\int_{G_Y(F\otimes\mathbb R)}
 \beta_c(y)\beta_{c'}(\gamma_\infty^{-1}y)
 W_i(y)\overline{W_j(\gamma_\infty^{-1}y)}\,dy.
\end{equation}
The integral uses the full $W$, not an approximation by a truncated vector.

\subsubsection{The graded lattice and the finite frame}\label{f3:sec:graded-frame}
We make the finite coordinates of the target explicit. Write $\widehat{\mathcal O}_E=\prod_{w<\infty}\mathcal O_{E_w}$ and $X_0=X'\oplus Ey$. Let $x'_1,\ldots,x'_{k-1}$ be the standard basis of $X'$ and put $e_a^*=e_{m-2-a}$ for $0\le a<\rho$, so that $h(e_a,e_b^*)=\delta_{ab}$ and $z=e_\rho$. Let $J$ be the Gram matrix of $h$ in the rational basis $e_0,\ldots,e_{\rho-1},x'_1,\ldots,x'_{k-1},y,z,e_0^*,\ldots,e_{\rho-1}^*$. The form is conjugate-linear in its first variable, and for adelic vectors we write $h(v,v')=v^*Jv'$, where the star denotes the conjugate transpose and conjugation interchanges the components at $w$ and $\bar w$. Let $\pi$ be the finite idele of $\pi_N$ and let $u_{\rm gr}$ be the norm-one finite idele of Lemma~\ref{lem:finite-frames}. In each conjugate pair of places above $N$ we call chosen the place $w$ with $v_w(\pi_N)=1$, and $\mathcal W_N$ consists of these $f$ places. Put

\begin{equation}\label{f3:eq:graded-lattice}
 y':=\bar\pi^{-1}y+u_{\rm gr}N^{-1}z,\qquad
 \Lambda_{\rm gr}:=\bigoplus_{i=1}^{k-1}\widehat{\mathcal O}_Ex'_i\oplus\widehat{\mathcal O}_Ey'
 \oplus\bigoplus_{a=0}^{m-2}\widehat{\mathcal O}_Eu_{\rm gr}e_a .
\end{equation}
Let $L_{\rm gr}\in\operatorname{GL}_r(\mathbb A_{E,f})$ be the matrix whose columns are the vectors $u_{\rm gr}e_a$ $(a<\rho)$, $x'_i$, $y'$, $u_{\rm gr}z$, $u_{\rm gr}e_a^*$ $(a<\rho)$ in the rational basis, and let $B_{\rm gr}$ be the matrix with columns $e_a$, $x'_i$, $\bar\pi^{-1}y+N^{-1}z$, $z$, $e_a^*$. For a matrix $a$ acting on $X_0$ let $j_X(a)$ act by $a$ on $X_0$ and by the identity on the string, and put $\eta_0=u_{\rm gr}^{-1}\one_{X_0}$.

\begin{theorem}[The graded frame]\label{f3:thm:graded-frame}
Let $E$, $N$, $\pi$, $u_{\rm gr}$, $J$, $L_{\rm gr}$, $B_{\rm gr}$ and $\eta_0$ be as above, with $\pi\bar\pi=N$ and $u_{\rm gr}\bar u_{\rm gr}=1$. Then
\[
 L_{\rm gr}=u_{\rm gr}\,j_X(\eta_0)B_{\rm gr},\qquad
 L_{\rm gr}^*JL_{\rm gr}\in\operatorname{GL}_r(\widehat{\mathcal O}_E).
\]
The Gram matrix $L_{\rm gr}^*JL_{\rm gr}$ is the orthogonal sum of $\rho$ hyperbolic planes on the pairs $(u_{\rm gr}e_a,u_{\rm gr}e_a^*)$, the identity on $X'$, and the block $\left(\begin{smallmatrix}0&-1\\-1&-N\end{smallmatrix}\right)$ on $(y',u_{\rm gr}z)$. There is a matrix $q_f\in\operatorname{GL}_r(\widehat{\mathcal O}_E)$ with $q_f\equiv1$ modulo every chosen place above $p_0p_1$ such that

\begin{equation}\label{f3:eq:fit}
 x_f:=L_{\rm gr}q_f=u_{\rm gr}\,j_X(\eta_0)B_{\rm gr}q_f,\qquad x_f^*Jx_f=\one_r .
\end{equation}
\end{theorem}
\begin{proof}
The operator $u_{\rm gr}j_X(\eta_0)$ multiplies $X_0$ by $u_{\rm gr}u_{\rm gr}^{-1}=1$ and the string by $u_{\rm gr}$. It therefore sends the columns of $B_{\rm gr}$ to the columns of $L_{\rm gr}$. For the Gram matrix we compute the three products in the middle block,
\begin{align*}
 h(y',y')&=\pi^{-1}\bar\pi^{-1}-\bar u_{\rm gr}u_{\rm gr}N^{-2}N=N^{-1}-N^{-1}=0,\\
 h(y',u_{\rm gr}z)&=-\bar u_{\rm gr}u_{\rm gr}N^{-1}N=-1,\qquad
 h(u_{\rm gr}z,u_{\rm gr}z)=-N .
\end{align*}
The pairs satisfy $h(u_{\rm gr}e_a,u_{\rm gr}e_b^*)=\bar u_{\rm gr}u_{\rm gr}\delta_{ab}=\delta_{ab}$, the vectors $x'_i$ are orthonormal, and all other products vanish. The middle block has determinant $-1$, so the Gram matrix and its inverse are integral.

Lemma~\ref{lem:finite-frames} gives, at every finite place of $F$, an integral basis of the lattice in which the Gram matrix is the identity. Collecting the local changes of basis gives $C\in\operatorname{GL}_r(\widehat{\mathcal O}_E)$ with $C^*(L_{\rm gr}^*JL_{\rm gr})C=\one_r$. Let $w$ be a chosen place above $p_0p_1$. The prime below $w$ splits in $E$, so the components at $w$ and $\bar w$ are independent, and conjugation gives an isomorphism $c_w:E_{\bar w}\to E_w$. Reduction $\operatorname{GL}_r(\mathcal O_{E_w})\to\operatorname{GL}_r(\mathbb F_{p_i})$ is surjective, since a matrix that lifts an invertible residue matrix entry by entry has unit determinant. Choose $k_w\in\operatorname{GL}_r(\mathcal O_{E_w})$ whose reduction is the inverse of the reduction of $C_w$, and define $k\in\operatorname{GL}_r(\widehat{\mathcal O}_E)$ by
\[
 k_w\text{ as chosen},\qquad k_{\bar w}=c_w^{-1}\bigl((k_w^{-1})^{\mathsf T}\bigr),\qquad
 k_{w'}=\one_r\ \text{ at all other places }w' .
\]
The component of $k^*k$ at $w$ is $c_w(k_{\bar w})^{\mathsf T}k_w=k_w^{-1}k_w=\one_r$, and the component at $\bar w$ is its conjugate. Hence $k^*k=\one_r$. Put $q_f=Ck$. Then $q_f\equiv C_wC_w^{-1}=1$ modulo each chosen $w$, and
\[
 (L_{\rm gr}q_f)^*J(L_{\rm gr}q_f)=k^*\bigl(C^*L_{\rm gr}^*JL_{\rm gr}C\bigr)k=k^*k=\one_r .
\]
\end{proof}
We take the frame $x_f$ of \eqref{f3:eq:fit} as the orthonormal finite frame of $Y_0$ in Section~\ref{sec:chain-spaces}. Its columns span $\Lambda_{\rm gr}$, and at each chosen place above $p_0p_1$ its residue coordinates are those of the graded basis. The construction follows the finite row frames of \cite{sernau-grh} and does not use the integrality of $u_{\rm gr}$.

\subsubsection{The integral Bessel level}\label{f3:sec:bessel-level}
In the rational coordinates of $Y_0$ the integral group and the principal level are

\begin{equation}\label{f3:eq:levels}
\begin{aligned}
 K&:=\{g\in G_Y(\mathbb A_{F,f}):g\Lambda_{\rm gr}=\Lambda_{\rm gr}\},\\
 K_f&:=\{g\in K:(g-1)\Lambda_{\rm gr}\subseteq\mathfrak p_w\Lambda_{\rm gr}\text{ at every chosen place }w\mid p_0p_1\}.
\end{aligned}
\end{equation}
Conjugation by $x_f$ identifies $K$ with the integral unitary group of the form $\one_r$ and $K_f$ with its principal congruence subgroup. The reduction $g\mapsto(x_f^{-1}gx_f\bmod\mathfrak p_w)_w$ maps $K$ onto $H$ with kernel $K_f$, by the lifting argument in the proof of Theorem~\ref{f3:thm:graded-frame}. Choose representatives $a_c\in U(X_0)(\mathbb A_{F,f})$ of the classes $c\in\mathcal C_X$ and put $h_c=j_X(a_c)$. In these coordinates the condition that $h_c^{-1}\gamma_fh_{c'}$ is integral with residue $s$ means $h_c^{-1}\gamma_fh_{c'}\in K$ with reduction $s$. We now determine the part of $K$ in the Bessel subgroup. Put
\[
 \Lambda_{\rm mid}:=\bigoplus_{i=1}^{k-1}\widehat{\mathcal O}_Ex'_i\oplus\widehat{\mathcal O}_Ey'\oplus\widehat{\mathcal O}_Eu_{\rm gr}z
 \subset(X_0\oplus Ez)\otimes_E\mathbb A_{E,f}.
\]
\begin{lemma}[Structure of the graded lattice]\label{f3:lem:lattice}
The lattice $\Lambda_{\rm gr}$ of \eqref{f3:eq:graded-lattice} is the orthogonal sum of $\Lambda_{\rm mid}$ and the $\rho$ unimodular hyperbolic planes $\widehat{\mathcal O}_Eu_{\rm gr}e_a\oplus\widehat{\mathcal O}_Eu_{\rm gr}e_a^*$, $0\le a<\rho$. The lattice $\Lambda_{\rm mid}$ is unimodular and

\begin{equation}\label{f3:eq:mid-intersection}
 \Lambda_{\rm mid}\cap(X_0\otimes_E\mathbb A_{E,f})
 =\bigoplus_{i=1}^{k-1}\widehat{\mathcal O}_Ex'_i\oplus\pi\widehat{\mathcal O}_Ey .
\end{equation}
The matrix of the basis $x'_1,\ldots,x'_{k-1},y',u_{\rm gr}z$ of $\Lambda_{\rm mid}$ in the rational basis $x'_1,\ldots,x'_{k-1},y,z$ has determinant $u_{\rm gr}\bar\pi^{-1}$.
\end{lemma}
\begin{proof}
The decomposition regroups the summands of \eqref{f3:eq:graded-lattice}, using $z=e_\rho$ and $e_a^*=e_{m-2-a}$. Theorem~\ref{f3:thm:graded-frame} gives the orthogonality and the unimodularity of each summand. A vector $\sum_i c_ix'_i+cy'+du_{\rm gr}z$ of $\Lambda_{\rm mid}$ has $z$-coordinate $u_{\rm gr}(cN^{-1}+d)$. This coordinate vanishes exactly when $d=-c/N$, and $d$ is integral exactly when $c\in N\widehat{\mathcal O}_E$. The vector is then $\sum_ic_ix'_i+c\bar\pi^{-1}y$ with $c\bar\pi^{-1}\in N\bar\pi^{-1}\widehat{\mathcal O}_E=\pi\widehat{\mathcal O}_E$, which proves \eqref{f3:eq:mid-intersection}. The change of basis is the identity on the $x'_i$ and has the triangular block $\left(\begin{smallmatrix}\bar\pi^{-1}&0\\u_{\rm gr}N^{-1}&u_{\rm gr}\end{smallmatrix}\right)$ on $(y,z)$.
\end{proof}

\begin{proposition}[The Bessel part of the integral level]\label{f3:prop:bessel-level}
Let $\Lambda_{\rm gr}$, $K$ and $K_f$ be as in \eqref{f3:eq:graded-lattice} and \eqref{f3:eq:levels}. Let $a\in U(X_0)(\mathbb A_{F,f})$ have the block form $\left(\begin{smallmatrix}A&b\\c&d\end{smallmatrix}\right)$ in the basis $x'_1,\ldots,x'_{k-1},y$, with $c$ a row of length $k-1$.
\begin{enumerate}[label=(\roman*)]
\item The element $j_X(a)$ belongs to $K$ exactly when $a$ has entries in $\widehat{\mathcal O}_E$ and its last row satisfies $c\equiv0$ and $d\equiv1$ modulo every $w\in\mathcal W_N$.
\item The element $j_X(a)$ belongs to $K_f$ exactly when, in addition, $a\equiv1$ modulo every chosen place above $p_0p_1$. Consequently $j_X^{-1}(K_f)=K_X$.
\item Every $g\in R(\mathbb A_{F,f})\cap K$ has a unique factorization $g=n\,j_X(a)$ with $n\in U(\mathbb A_{F,f})\cap K$ and $j_X(a)\in K$. If $g\in K_f$, then both factors belong to $K_f$.
\end{enumerate}
\end{proposition}
\begin{proof}
The operator $j_X(a)$ fixes every $u_{\rm gr}e_a$. It therefore maps $\Lambda_{\rm gr}$ into itself exactly when $ax'_i\in\Lambda_{\rm gr}$ for all $i$ and $j_X(a)y'\in\Lambda_{\rm gr}$. We have $ax'_i=Ax'_i+c_iy\in X_0\otimes\mathbb A_{E,f}$ and
\[
 j_X(a)y'-y'=\bar\pi^{-1}(a-1)y=\bar\pi^{-1}\bigl(b+(d-1)y\bigr)\in X_0\otimes\mathbb A_{E,f}.
\]
By Lemma~\ref{f3:lem:lattice} and \eqref{f3:eq:mid-intersection} the two conditions are

\begin{equation}\label{f3:eq:row-conditions}
 A\text{ integral},\quad c\in\pi\widehat{\mathcal O}_E^{\,k-1},\qquad
 b\in\bar\pi\widehat{\mathcal O}_E^{\,k-1},\quad d-1\in N\widehat{\mathcal O}_E .
\end{equation}
At a place that does not divide $N$ these conditions say that $a$ is integral. At $w\in\mathcal W_N$ the element $\pi$ is a uniformizer and $\bar\pi$ is a unit, so \eqref{f3:eq:row-conditions} says that $a_w$ is integral with last row congruent to $(0,\ldots,0,1)$. At $\bar w$ it says that $a_{\bar w}$ is integral with last column congruent to $(0,\ldots,0,1)^{\mathsf T}$. The integral matrices over $\mathcal O_{E_w}$ whose last row has this reduction form a group, and unitarity gives $a_{\bar w}=c_w^{-1}((a_w^{-1})^{\mathsf T})$. The condition at $\bar w$ therefore follows from the condition at $w$. The same group property shows that $a^{-1}$ satisfies \eqref{f3:eq:row-conditions} whenever $a$ does, so $j_X(a)\Lambda_{\rm gr}=\Lambda_{\rm gr}$. This proves (i).

At a chosen place $w$ above $p_0p_1$ both $\pi$ and $\bar\pi$ are units, and \eqref{f3:eq:mid-intersection} gives $\Lambda_{\rm gr}\cap X_0=\bigoplus_i\mathcal O_{E_w}x'_i\oplus\mathcal O_{E_w}y$ at $w$. The operator $j_X(a)-1$ maps $\Lambda_{\rm gr}$ into $\mathfrak p_w\Lambda_{\rm gr}$ exactly when $(a-1)x'_i$ and $\bar\pi^{-1}(a-1)y$ lie in $\mathfrak p_w(\Lambda_{\rm gr}\cap X_0)$, that is, when $a\equiv1$ modulo $w$. Together with (i) this is the definition of $K_X$ in Section~\ref{sec:ramified-source}, which proves (ii).

For (iii), the semidirect product $R=U\rtimes U(X_0)$ gives a unique factorization $g=n\,j_X(a)$ with $n\in U(\mathbb A_{F,f})$. Put $A_\rho=\operatorname{span}\{e_a:a<\rho\}$, so that $A_\rho^\perp=A_\rho\oplus X_0\oplus Ez$. The element $g$ preserves $A_\rho$ and $A_\rho^\perp$ and induces $a\oplus1$ on $A_\rho^\perp/A_\rho\cong X_0\oplus Ez$, since $n$ acts trivially on this quotient. Lemma~\ref{f3:lem:lattice} gives $\Lambda_{\rm gr}\cap A_\rho^\perp=\bigoplus_{a<\rho}\widehat{\mathcal O}_Eu_{\rm gr}e_a\oplus\Lambda_{\rm mid}$, whose image in the quotient is $\Lambda_{\rm mid}$. Hence $(a\oplus1)\Lambda_{\rm mid}=\Lambda_{\rm mid}$. The vectors $ax'_i$ and $(a\oplus1)y'-y'$ then lie in $\Lambda_{\rm mid}\cap X_0$, which is \eqref{f3:eq:row-conditions}. By (i), $j_X(a)\in K$ and $n=g\,j_X(a)^{-1}\in K$. If $g\in K_f$, the induced map is trivial on $\Lambda_{\rm mid}/\mathfrak p_w\Lambda_{\rm mid}$ at each chosen $w\mid p_0p_1$, so $a\equiv1$ modulo $w$ by the computation for (ii), and then $j_X(a)$ and $n$ belong to $K_f$.
\end{proof}
Proposition~\ref{f3:prop:bessel-level} identifies the projection of the integral Bessel level $R(\mathbb A_{F,f})\cap K_f$ to the definite quotient with $K_X$, including the last-row condition at $\mathcal W_N$. The group $R_B$ is the reduction of $R(\mathbb A_{F,f})\cap K$, so every $s\in R_B$ has a lift $\widetilde s=n\,j_X(a)$ with both factors in $K$. The matrix $a$ satisfies (i) and normalizes $K_X$, since the principal congruence at $p_0p_1$ is a normal condition. Right multiplication by $a$ therefore permutes $\mathcal C_X$. The index of $K_X$ in the group of (i) is $|H_X|$, which is the index $H_0$ of Section~\ref{sec:open-pairing}.

\subsubsection{The rational unipotent lattices and their covolume}\label{f3:sec:covolume}
We use the coordinates of Section~\ref{sec:finite-mass-proof} on $U$ over an arbitrary commutative $F$-algebra $\mathbb A'$. Put $V_{a+1}=\operatorname{span}\{e_b,e_b^*:b\le a\}^\perp$ and $d_a=\dim_EV_{a+1}=k-1+2(\rho-a)$ for $0\le a<\rho$, and let $\tau_0=-\zeta_3\in\mathcal O_E$, so that $\tau_0+\bar\tau_0=1$. For $\omega\in V_{a+1}\otimes_F\mathbb A'$ and $\beta\in E\otimes_F\mathbb A'$ with $\bar\beta=-\beta$ define

\begin{equation}\label{f3:eq:eichler}
 n_a(\omega,\beta)x:=x-h(\omega,x)e_a+h(e_a,x)\omega+\bigl(\beta-\tau_0h(\omega,\omega)\bigr)h(e_a,x)e_a .
\end{equation}
These maps are unitary and form a group $N_a$ with

\begin{equation}\label{f3:eq:eichler-law}
 n_a(\omega,\beta)n_a(\omega',\beta')
 =n_a\bigl(\omega+\omega',\ \beta+\beta'+\tau_0\overline{h(\omega,\omega')}-\bar\tau_0h(\omega,\omega')\bigr).
\end{equation}
The group $N_a$ consists of the elements of $G^{(a)}$ that fix $e_a$ and act trivially on $e_a^\perp/Ee_a$, and the stabilizer of $e_a$ in $G^{(a)}$ is $N_a\rtimes G^{(a+1)}$. An element of $U$ fixes $e_0$ and induces on $e_0^\perp/Ee_0\cong V_1$ an element of the corresponding unipotent radical of $G^{(1)}$. Induction on $\rho$ therefore gives the unique factorization

\begin{equation}\label{f3:eq:unipotent-product}
 u=n_0(\omega_0,\beta_0)n_1(\omega_1,\beta_1)\cdots n_{\rho-1}(\omega_{\rho-1},\beta_{\rho-1})\qquad(u\in U(\mathbb A')).
\end{equation}
The identity $ue_0^*=e_0^*+\omega_0+(\beta_0-\tau_0h(\omega_0,\omega_0))e_0$ determines $(\omega_0,\beta_0)$, since the later factors fix $e_0^*$. Conjugation by $j_X(a)$ acts by $n_a(\omega,\beta)\mapsto n_a(j_X(a)\omega,\beta)$, and the simple-root coordinate is $\sigma_0(u)=-\sum_{a<\rho}h(\omega_a,e_{a+1})$, with $e_\rho=z$.

For a class $c$ put $\Lambda_c=h_c\Lambda_{\rm gr}$. Since $h_c$ fixes the string, Lemma~\ref{f3:lem:lattice} gives the orthogonal decomposition of $\Lambda_c$ into the same hyperbolic planes and the unimodular lattice $j_X(a_c)\Lambda_{\rm mid}$. The group of Section~\ref{sec:bessel-poincare} is
\[
 U_c=\{u\in U(F):h_c^{-1}u_fh_c\in K_f\}
 =\{u\in U(F):u\Lambda_c=\Lambda_c,\ (u-1)\Lambda_c\subseteq M\Lambda_c\}.
\]
The second description uses unitarity and the unimodularity of $\Lambda_c$. If $(u-1)\Lambda_c\subseteq\mathfrak p_w\Lambda_c$ at a chosen place $w$, then $h((u^{-1}-1)v,v')=h(v,(u-1)v')\in\mathfrak p_w$ for $v$ in the component of $\Lambda_c$ at $\bar w$ and $v'$ in the component at $w$, so the perfect pairing between these components gives the congruence for $u^{-1}$, hence for $u$, at $\bar w$. The primes $p_0,p_1$ split completely in $E$, so the congruences at all places above $M$ amount to $(u-1)\Lambda_c\subseteq M\Lambda_c$.

\begin{lemma}[Coordinates of the rational unipotent lattice]\label{f3:lem:unipotent-lattice}
Let $c\in\mathcal C_X$ and let $u\in U(F)$ have the coordinates $(\omega_a,\beta_a)_{0\le a<\rho}$ of \eqref{f3:eq:unipotent-product}. Then $u\in U_c$ exactly when

\begin{equation}\label{f3:eq:lattice-coordinates}
 u_{\rm gr}\omega_a\in M\bigl(\Lambda_c\cap(V_{a+1}\otimes_E\mathbb A_{E,f})\bigr)\quad\text{and}\quad
 \beta_a\in M\,i\,\mathcal O_F\qquad(0\le a<\rho).
\end{equation}
For $u\in U_c$ every factor $n_a(\omega_a,\beta_a)$ belongs to $U_c$, and $\sigma_0(u)\in M\mathcal O_E$.
\end{lemma}
\begin{proof}
Suppose first that $n=n_a(\omega,\beta)$ satisfies \eqref{f3:eq:lattice-coordinates}, and put $\gamma=\beta-\tau_0h(\omega,\omega)$. Since $\bar u_{\rm gr}^{-1}=u_{\rm gr}$, we have $h(\omega,x)=u_{\rm gr}h(u_{\rm gr}\omega,x)$ for every $x$, and $h(\omega,\omega)=h(u_{\rm gr}\omega,u_{\rm gr}\omega)\in M^2\widehat{\mathcal O}_E$, so $\gamma\in M\widehat{\mathcal O}_E$. The lattice $\Lambda_c$ is the orthogonal sum of $\widehat{\mathcal O}_Eu_{\rm gr}e_b\oplus\widehat{\mathcal O}_Eu_{\rm gr}e_b^*$ for $b\le a$ and the unimodular lattice $\Lambda_c\cap V_{a+1}$. On these summands \eqref{f3:eq:eichler} gives
\begin{align*}
 (n-1)u_{\rm gr}e_a^*&=u_{\rm gr}\omega+\gamma u_{\rm gr}e_a\in M\Lambda_c,\\
 (n-1)x&=-u_{\rm gr}h(u_{\rm gr}\omega,x)e_a\in M\widehat{\mathcal O}_Eu_{\rm gr}e_a\qquad(x\in\Lambda_c\cap V_{a+1}),
\end{align*}
and $n-1$ vanishes on $u_{\rm gr}e_a$ and on the planes with $b<a$. Thus $(n-1)\Lambda_c\subseteq M\Lambda_c$. By \eqref{f3:eq:eichler-law} the inverse is $n_a(-\omega,-\beta+(\tau_0-\bar\tau_0)h(\omega,\omega))$. Its second coordinate is skew and lies in $M\widehat{\mathcal O}_E$, so the inverse satisfies the same conditions. Hence $n\Lambda_c=\Lambda_c$ and $n\in U_c$, and products of such factors belong to $U_c$.

Conversely let $u\in U_c$ and write $u=n_0(\omega_0,\beta_0)u'$ with $u'=n_1\cdots n_{\rho-1}$. The element $u'$ fixes $e_0^*$, so
\[
 (u-1)u_{\rm gr}e_0^*=u_{\rm gr}\omega_0+\gamma_0u_{\rm gr}e_0\in M\Lambda_c,\qquad\gamma_0=\beta_0-\tau_0h(\omega_0,\omega_0).
\]
The decomposition of $\Lambda_c$ gives $u_{\rm gr}\omega_0\in M(\Lambda_c\cap V_1)$ and $\gamma_0\in M\widehat{\mathcal O}_E$. Then $h(\omega_0,\omega_0)\in M^2\widehat{\mathcal O}_E$ and $\beta_0\in M\widehat{\mathcal O}_E$. The element $\beta_0/i$ is fixed by conjugation and integral, so $\beta_0\in M\,i\,\mathcal O_F$. The first part shows $n_0(\omega_0,\beta_0)\in U_c$, hence $u'\in U_c$. The element $u'$ preserves $V_1$ and $\Lambda_c\cap V_1$ with the same congruence, and $V_1$ with this lattice has the structure of $Y_0$ with $\rho-1$ hyperbolic planes. Induction on $\rho$ proves \eqref{f3:eq:lattice-coordinates} for all $a$. Finally $\bar u_{\rm gr}u_{\rm gr}=1$ gives $h(\omega_a,e_{a+1})=h(u_{\rm gr}\omega_a,u_{\rm gr}e_{a+1})$. The vector $u_{\rm gr}e_{a+1}$ belongs to $\Lambda_c\cap V_{a+1}$, also for $a+1=\rho$, where it is $u_{\rm gr}z$. The integrality of $\Lambda_c$ therefore gives $h(\omega_a,e_{a+1})\in M\widehat{\mathcal O}_E$ and $\sigma_0(u)\in M\widehat{\mathcal O}_E\cap E=M\mathcal O_E$.
\end{proof}
In particular the finite Bessel character $\chi_f(u)=\psi_{E,f}(-\sigma_0(u)/(M\Delta_E))$ is trivial on $U_c$, since $\Delta_E^{-1}\mathcal O_E$ is the inverse different.

We next fix the measures at the real places. Put $\mathfrak d_E=|\operatorname{disc}(E)|$ and $V_E=2^f\mathfrak d_E^{-1/2}$, so that the image of $\mathcal O_E$ in $E\otimes_\Q\mathbb R=\C^\Phi$ has covolume $V_E^{-1}$ for Lebesgue measure. For $\tau\in\Phi$ and $0\le a\le\rho$ put $r_{\tau a}=|t_\tau|^{2(\rho-a)}/N$. Let $J_1=d_\tau^*Jd_\tau$ be the real Bessel Gram matrix of Section~\ref{sec:bessel-poincare}, which does not depend on $\tau$, let $G_1=U(J_1)$ and let $U_1\subset G_1$ be the unipotent radical of the flag stabilizer. We identify $G_Y(F\otimes_\Q\mathbb R)$ with $G_\infty:=\prod_{\tau\in\Phi}G_1$ by $g\mapsto(d_\tau^{-1}g_\tau d_\tau)_{\tau\in\Phi}$ and write $\gamma_\infty$ for the image of a rational element. Rational left translation becomes $y\mapsto\gamma_\infty y$ in this coordinate. Formula \eqref{f3:eq:eichler} with $h_1(x,x')=x^*J_1x'$ in place of $h$ defines the Eichler maps of $J_1$, and \eqref{f3:eq:unipotent-product} gives coordinates $(\omega'_{\tau a},\beta'_{\tau a})\in\C^{d_a}\times i\mathbb R$ on each factor $U_1$. We write $du$ for the product of the Lebesgue measures in these coordinates on $U_\infty:=\prod_{\tau\in\Phi}U_1$. The triangular multiplication law \eqref{f3:eq:unipotent-product} has Jacobian one in these successive coordinates, so this is a Haar measure. For a fixed Haar measure $dy$ on $G_\infty$ the quotient measure $d\dot y$ on $U_\infty\backslash G_\infty$ satisfies $\int_{G_\infty}q\,dy=\int_{U_\infty\backslash G_\infty}\int_{U_\infty}q(uy)\,du\,d\dot y$.

\begin{proposition}[Unipotent covolume and the fiber integral]\label{f3:prop:covolume}
Let $c\in\mathcal C_X$. The image of $U_c$ in $U_\infty$ is a discrete cocompact subgroup. Its covolume for the measure $du$ is

\begin{equation}\label{f3:eq:covolume}
 \nu=M^{f\rho(2k+2\rho+1)}\,V_E^{-\rho(k+\rho)}\,\mathfrak d_E^{\rho/4}
 \prod_{\tau\in\Phi}\prod_{a=0}^{\rho-1}r_{\tau a}^{-(k+2(\rho-a))} ,
\end{equation}
which does not depend on $c$. If $\beta_c\ge0$ is a measurable function on $G_\infty$ with $\sum_{u\in U_c}\beta_c(u_\infty y)=1$ for every $y$, then

\begin{equation}\label{f3:eq:fiber-integral}
 \int_{U_\infty}\beta_c(uy)\,du=\nu\qquad(y\in G_\infty).
\end{equation}
\end{proposition}
\begin{proof}
We first compute the transport of one factor. Put $c_{\tau a}=N^{-1/2}t_\tau^{\rho-a}$, so that $d_\tau e_a=c_{\tau a}e_a$. Since $h(v,d_\tau x)=h_1(d_\tau^{-1}v,x)$ and $h(e_a,d_\tau x)=c_{\tau a}^{-1}h_1(e_a,x)$, formula \eqref{f3:eq:eichler} gives

\begin{equation}\label{f3:eq:transport}
 d_\tau^{-1}n_a(\omega,\beta)d_\tau=n_a(\omega',\beta'),\qquad
 \omega'=c_{\tau a}^{-1}d_\tau^{-1}\omega,\quad\beta'=c_{\tau a}^{-2}\beta ,
\end{equation}
where the right side is the Eichler map of $J_1$. On $V_{a+1}$ the matrix $d_\tau$ has determinant $N^{-1/2}$. The entries on each later hyperbolic pair multiply to one, the entries on $X_0$ equal one, and the entry on $z$ is $N^{-1/2}$. The complex-linear map $\omega\mapsto\omega'$ on $\C^{d_a}$ therefore has determinant $c_{\tau a}^{-d_a}N^{1/2}$, and the real Jacobian of $(\omega,\beta)\mapsto(\omega',\beta')$ is

\begin{equation}\label{f3:eq:floor-jacobian}
 \bigl(c_{\tau a}^{-d_a}N^{1/2}\bigr)^2c_{\tau a}^{-2}
 =N^{d_a+2}|t_\tau|^{-2(\rho-a)(d_a+1)}=N\,r_{\tau a}^{-(k+2(\rho-a))},
\end{equation}
since $d_a+1=k+2(\rho-a)$.

Next we compute two covolumes in the rational coordinates. For $T\in\operatorname{GL}_q(\mathbb A_{E,f})$ put $|T|=\prod_w|\det T_w|_w$, with the absolute values normalized by the residue cardinalities. The lattice $E^q\cap T\widehat{\mathcal O}_E^{\,q}$ in $\C^{\Phi\times q}$ has covolume $V_E^{-q}|T|^{-1}$. Indeed, choose a positive integer $n_0$ with $n_0\widehat{\mathcal O}_E^{\,q}\subseteq T\widehat{\mathcal O}_E^{\,q}$. The Chinese remainder theorem identifies the quotient of the two rational lattices with $\prod_wT_w\mathcal O_{E_w}^q/n_0\mathcal O_{E_w}^q$, of order $\prod_w|n_0|_w^{-q}|\det T_w|_w=n_0^{2fq}|T|$, while $n_0\mathcal O_E^q$ has covolume $n_0^{2fq}V_E^{-q}$. By Lemma~\ref{f3:lem:unipotent-lattice} the coordinate $\omega_a$ of $U_c$ ranges over the lattice
\[
 \mathfrak L_{c,a}:=\{\omega\in V_{a+1}:u_{\rm gr}\omega\in M(\Lambda_c\cap V_{a+1})\}.
\]
Its matrix $T$ is $u_{\rm gr}^{-1}M$ times the matrix of a basis of $\Lambda_c\cap V_{a+1}$. By Lemma~\ref{f3:lem:lattice} the latter has determinant $u_{\rm gr}^{2(\rho-a-1)}\det(a_c)\,u_{\rm gr}\bar\pi^{-1}$. An idele $t$ with $t\bar t=1$ satisfies $\prod_w|t_w|_w=1$, because conjugation permutes the places. This applies to $u_{\rm gr}$ and to $\det a_c$, while $\prod_w|M|_w=M^{-2f}$ and $\prod_w|\bar\pi|_w=N^{-f}$. Hence

\begin{equation}\label{f3:eq:free-covolume}
 \operatorname{covol}(\mathfrak L_{c,a})=V_E^{-d_a}M^{2fd_a}N^{-f}.
\end{equation}
The coordinate $\beta_a$ ranges over $M\,i\,\mathcal O_F\subset(i\mathbb R)^\Phi$. The extension $E/F$ is unramified at all finite places by Lemma~\ref{lem:finite-frames}, so $\mathfrak d_E=\operatorname{disc}(F)^2$, and

\begin{equation}\label{f3:eq:skew-covolume}
 \operatorname{covol}(M\,i\,\mathcal O_F)=M^f\operatorname{disc}(F)^{1/2}=M^f\mathfrak d_E^{1/4}.
\end{equation}

By Lemma~\ref{f3:lem:unipotent-lattice}, $U_c\cap N_a$ corresponds to $\mathfrak L_{c,a}\times M\,i\,\mathcal O_F$. Choose half-open fundamental parallelepipeds $\mathfrak F_\omega$ and $\mathfrak F_\beta$ for the two lattices. For $(\omega,\beta)$ in the real points of $N_a$, the law \eqref{f3:eq:eichler-law} shows that a unique $\omega_0\in\mathfrak L_{c,a}$ moves the first coordinate of $n_a(\omega_0,\beta_0)n_a(\omega,\beta)$ into $\mathfrak F_\omega$, and then a unique $\beta_0$ moves the second coordinate into $\mathfrak F_\beta$. Thus $\mathfrak F_\omega\times\mathfrak F_\beta$ is a fundamental domain for $U_c\cap N_a$ in $N_a(F\otimes\mathbb R)$. The same lemma and \eqref{f3:eq:unipotent-product} give $U_c=(U_c\cap N_0)\rtimes(U_c\cap U')$, where $U'=N_1\cdots N_{\rho-1}$ normalizes $N_0$ and preserves its Haar measure. If $\mathfrak F_0$ and $\mathfrak F'$ are fundamental domains for the two factors, then for $u=nu'$ a unique element of $U_c\cap U'$ moves $u'$ into $\mathfrak F'$ and a unique element of $U_c\cap N_0$ then moves the $N_0$-coordinate into $\mathfrak F_0$. Induction on $\rho$ gives a fundamental domain for $U_c$ that is a product of the parallelepipeds in the coordinates \eqref{f3:eq:unipotent-product}. In particular the image of $U_c$ is discrete and cocompact. By \eqref{f3:eq:transport} and \eqref{f3:eq:floor-jacobian} the measure $du$ of this domain is
\begin{align*}
 \nu&=\prod_{a=0}^{\rho-1}\Bigl[V_E^{-d_a}M^{2fd_a}N^{-f}\cdot M^f\mathfrak d_E^{1/4}\cdot
 \prod_{\tau\in\Phi}N\,r_{\tau a}^{-(k+2(\rho-a))}\Bigr]\\
 &=M^{f\sum_a(2d_a+1)}V_E^{-\sum_ad_a}\mathfrak d_E^{\rho/4}
 \prod_{\tau\in\Phi}\prod_{a=0}^{\rho-1}r_{\tau a}^{-(k+2(\rho-a))}.
\end{align*}
The factors $N^{-f}$ and $N^{f}$ cancel at each floor. The sums are $\sum_{a<\rho}d_a=\rho(k+\rho)$ and $\sum_{a<\rho}(2d_a+1)=\rho(2k+2\rho+1)$, which proves \eqref{f3:eq:covolume}.

For \eqref{f3:eq:fiber-integral}, let $\mathfrak F$ be the fundamental domain. Tonelli's theorem and the partition identity give
\[
 \int_{U_\infty}\beta_c(uy)\,du=\int_{\mathfrak F}\sum_{\gamma\in U_c}\beta_c(\gamma_\infty uy)\,du=\operatorname{vol}(\mathfrak F)=\nu .
\]
\end{proof}
Since $r_{\tau\rho}=1/N$, the product in \eqref{f3:eq:covolume} equals $N^{-kf}\Lambda^{-1}$ with $\Lambda=\prod_{\tau\in\Phi}\prod_{a=0}^{\rho}r_{\tau a}^{k+2(\rho-a)}$, so that

\begin{equation}\label{f3:eq:covolume-lambda}
 \nu=U_0N^{-kf}V_E^{-\rho(k+\rho)}\mathfrak d_E^{\rho/4}\Lambda^{-1},\qquad U_0=M^{f\rho(2k+2\rho+1)} .
\end{equation}
This is the value of $\nu$ in the normalization \eqref{eq:bessel-normalized-map} and in Section~\ref{sec:open-pairing}. A measurable fundamental domain for the free action of $U_c$ on $G_\infty$ gives a cutoff $\beta_c$ with the partition property, and \eqref{f3:eq:fiber-integral} holds for every such cutoff.

\subsubsection{The real Bessel vector}\label{f3:sec:real-bessel}
We work at one real place and write $H_1=U(k)\subset G_1$ for the unitary group of $X_0\otimes\C$, embedded by $j_X$, and $R_1=U_1\rtimes H_1$. The real Bessel character is $\psi_1(u)=\exp(\sigma(u)-\overline{\sigma(u)})$, where $\sigma$ is the simple-root coordinate of $U_1$ in the basis of $J_1$. It is invariant under conjugation by $H_1$. Let $\tau_1$ be an irreducible unitary representation of $H_1$ on $\C^{I_1}$ and put $\pi_1(uh)=\psi_1(u)\tau_1(h)$, a unitary representation of $R_1$. Let $dh$ be the probability Haar measure on $H_1$ and $ds=du\,dh$ the Haar measure on $R_1$. Conjugation by $H_1$ preserves $du$, because it acts unitarily on the $X_0$-coordinates of each $\omega$ and trivially on the others. The group $R_1$ is therefore unimodular, and for measurable $q\ge0$ and $x\in G_1$

\begin{equation}\label{f3:eq:bessel-unfold}
 \int_{U_1\backslash G_1}\int_{R_1}q(xsy)\,ds\,d\dot y
 =\int_{H_1}\int_{G_1}q(xhg)\,dg\,dh=\int_{G_1}q(g)\,dg .
\end{equation}
We use the operator norm $\|g\|$ of $g\in G_1$ on $\C^r$ with its standard Euclidean norm. Since $J_1=J_1^*=J_1^{-1}$ and $g^{-1}=J_1g^*J_1$, we have $\|g^{-1}\|=\|g\|\ge1$.

\begin{lemma}[Packing]\label{f3:lem:packing}
Let $S$ be a closed subgroup of $G_1$ with right Haar measure $\mu_S$, let $x,z\in G_1$, and put $B_x=\{s\in S:\|x^{-1}sx-1\|\le1\}$. For every integer $A>8r^2$,
\[
 \int_S\bigl(2/\|x^{-1}sxz\|\bigr)^A\,d\mu_S(s)\le16^A\mu_S(B_x)<\infty .
\]
\end{lemma}
\begin{proof}
Write $j(s)=x^{-1}sx$ and fix $T\ge1$. Choose a maximal subset $\{j(s_i)z\}$ of $\{j(s)z:\|j(s)z\|\le T\}$ whose points have mutual distance greater than $T^{-1}$ in the operator norm. The balls of radius $(2T)^{-1}$ about these points are disjoint and lie in the ball of radius $T+1$ in the real vector space $M_r(\C)$ of dimension $2r^2$, so there are at most $(2T(T+1)+1)^{2r^2}\le(5T^2)^{2r^2}$ points. For $s$ with $\|j(s)z\|\le T$ choose $i$ with $\|j(s)z-j(s_i)z\|\le T^{-1}$. Then
\[
 \|j(ss_i^{-1})-1\|\le\|j(s)z-j(s_i)z\|\,\|(j(s_i)z)^{-1}\|\le T^{-1}T=1,
\]
so $s\in B_xs_i$. Right invariance gives $\mu_S\{s:\|j(s)z\|\le T\}\le(5T^2)^{2r^2}\mu_S(B_x)$. The set $B_x$ is compact because $S$ is closed. Since $\|j(s)z\|\ge1$,
\begin{align*}
 \int_S\|j(s)z\|^{-A}d\mu_S(s)
 &=\int_1^\infty At^{-A-1}\mu_S\{s:\|j(s)z\|\le t\}\,dt\\
 &\le5^{2r^2}\frac{A}{A-4r^2}\mu_S(B_x)\le2\cdot5^{2r^2}\mu_S(B_x).
\end{align*}
Multiplying by $2^A$ and using $2\cdot5^{2r^2}\le8^{A}$ proves the bound.
\end{proof}

\begin{proposition}[Bessel average of an integrable idempotent]\label{f3:prop:bessel-average}
Let $c$ be a continuous function on $G_1$ and $\mathfrak d_1>0$. Suppose that for some integer $A>8r^2$

\begin{equation}\label{f3:eq:kernel-hypotheses}
 |c(g)|\le(2/\|g\|)^A,\qquad e*e=e,\qquad e(g^{-1})=\overline{e(g)}\qquad(e:=\mathfrak d_1c),
\end{equation}
where $(\varphi*\varphi')(x)=\int_{G_1}\varphi(xg^{-1})\varphi'(g)\,dg$. For $x\in G_1$ and a unit vector $e_0\in\C^{I_1}$ put
\[
 W_x(y):=\int_{R_1}c(x^{-1}sy)\,\pi_1(s)^{-1}e_0\,ds\qquad(y\in G_1).
\]
The integral converges absolutely and $W_x$ is bounded and continuous. Moreover

\begin{gather}
 W_x(sy)=\pi_1(s)W_x(y)\quad(s\in R_1),\qquad W_x*e=W_x,\label{f3:eq:bessel-law}\\
 \mathfrak d_1\int_{U_1\backslash G_1}\|W_x(y)\|^2\,d\dot y=\langle e_0,W_x(x)\rangle .\label{f3:eq:period-identity}
\end{gather}
\end{proposition}
\begin{proof}
Lemma~\ref{f3:lem:packing} with $S=R_1$ and $z=x^{-1}y$ gives
\[
 \int_{R_1}|c(x^{-1}sy)|\,ds\le16^A\mu_{R_1}(B_x)=:C_x\qquad(y\in G_1),
\]
so the integral converges absolutely and $\|W_x(y)\|\le C_x$. For $y$ near $y_0$ the inequality $\|x^{-1}sy_0\|\le\|x^{-1}sy\|\,\|y^{-1}y_0\|$ bounds the integrand at $y$ by $\|y^{-1}y_0\|^A(2/\|x^{-1}sy_0\|)^A$, and dominated convergence gives continuity. The substitution $s\mapsto ss'^{-1}$ in the defining integral, with the right invariance of $ds$, gives the first identity of \eqref{f3:eq:bessel-law}.

The same lemma with $S=G_1$ shows $c\in L^1(G_1)$. For the second identity we have
\[
 \int_{G_1}\int_{R_1}|c(x^{-1}syg^{-1})|\,|e(g)|\,ds\,dg\le C_x\|e\|_1<\infty ,
\]
so Fubini's theorem applies to $(W_x*e)(y)$. The inner integral in $g$ is $(c*e)(x^{-1}sy)$, and $c*e=\mathfrak d_1^{-1}e*e=c$. This gives $W_x*e=W_x$.

Put $\Phi(g)=\overline{e(x^{-1}g)}\langle e_0,W_x(g)\rangle$, an integrable function on $G_1$ with $\int|\Phi|\le C_x\|e\|_1$. The inner product is conjugate-linear in its first variable. By the first identity of \eqref{f3:eq:bessel-law} and unitarity of $\pi_1$,
\begin{align*}
 \int_{R_1}\Phi(sy)\,ds
 &=\mathfrak d_1\int_{R_1}\overline{c(x^{-1}sy)}\,\langle\pi_1(s)^{-1}e_0,W_x(y)\rangle\,ds\\
 &=\mathfrak d_1\langle W_x(y),W_x(y)\rangle .
\end{align*}
Integrate over $U_1\backslash G_1$ and apply \eqref{f3:eq:bessel-unfold} with $x=1$. The substitution $g=xa$ and the relation $\overline{e(a)}=e(a^{-1})$ give
\[
 \mathfrak d_1\int_{U_1\backslash G_1}\|W_x\|^2d\dot y=\int_{G_1}\Phi
 =\Bigl\langle e_0,\int_{G_1}W_x(xa)e(a^{-1})\,da\Bigr\rangle=\langle e_0,(W_x*e)(x)\rangle ,
\]
which equals $\langle e_0,W_x(x)\rangle$ by the second identity of \eqref{f3:eq:bessel-law}.
\end{proof}

\begin{lemma}[Orthonormality from the Bessel law]\label{f3:lem:schur}
Let $\tau_1$ be an irreducible unitary representation of the compact group $H_1$ on $\C^{I_1}$. Let $W:G_1\to\C^{I_1}$ be a continuous function with $W(uhy)=\psi_1(u)\tau_1(h)W(y)$ for $u\in U_1$, $h\in H_1$, and with $0<\|W\|_2^2:=\int_{U_1\backslash G_1}\|W\|^2d\dot y<\infty$. Then
\[
 \int_{U_1\backslash G_1}W_i(y)\overline{W_j(y)}\,d\dot y=\frac{\|W\|_2^2}{|I_1|}\,\delta_{ij}\qquad(i,j\in I_1).
\]
\end{lemma}
\begin{proof}
The matrix $\mathcal G=\int_{U_1\backslash G_1}W(y)W(y)^*d\dot y$ is well defined because $|\psi_1|=1$. Conjugation by $h\in H_1$ preserves $du$ and left translation preserves $dy$, so $\dot y\mapsto h\dot y$ preserves $d\dot y$. The transformation law gives
\[
 \mathcal G=\int_{U_1\backslash G_1}W(hy)W(hy)^*d\dot y=\tau_1(h)\,\mathcal G\,\tau_1(h)^* .
\]
Thus $\mathcal G$ commutes with $\tau_1(H_1)$. Schur's lemma makes $\mathcal G$ a scalar matrix, and its trace is $\|W\|_2^2$.
\end{proof}

\begin{corollary}[The normalized Bessel vector]\label{f3:cor:normalized-bessel}
For each $\tau\in\Phi$ let $\tau_{X,\tau}$ be an irreducible unitary representation of $H_1$ on $\C^{I_\tau}$, and let $c_\tau$, $\mathfrak d_\tau$ satisfy \eqref{f3:eq:kernel-hypotheses}. Suppose that for each $\tau$ some $x_\tau\in G_1$ and unit vector $e_{0,\tau}$ satisfy $\langle e_{0,\tau},W_{x_\tau}(x_\tau)\rangle\ne0$. Put $I_X=\prod_{\tau\in\Phi}I_\tau$ and
\[
 W(y):=\bigotimes_{\tau\in\Phi}\left(\frac{|I_\tau|\,\mathfrak d_\tau}{\langle e_{0,\tau},W_{x_\tau}(x_\tau)\rangle}\right)^{1/2}W_{x_\tau}(y_\tau)\qquad(y\in G_\infty).
\]
Then $W$ is bounded and continuous, $W(uhy)=\prod_\tau\psi_1(u_\tau)\bigotimes_\tau\tau_{X,\tau}(h_\tau)W(y)$, the coordinates of $W$ are orthonormal in $L^2(U_\infty\backslash G_\infty,d\dot y)$, and $W*\bigotimes_\tau\mathfrak d_\tau c_\tau=W$.
\end{corollary}
\begin{proof}
By \eqref{f3:eq:period-identity} the number $\langle e_{0,\tau},W_{x_\tau}(x_\tau)\rangle$ equals $\mathfrak d_\tau\|W_{x_\tau}\|_2^2$, so it is positive and the factor at $\tau$ has squared norm $|I_\tau|$. Proposition~\ref{f3:prop:bessel-average} gives the transformation law and the reproducing identity at each place, and Lemma~\ref{f3:lem:schur} gives the orthonormality of the coordinates at each place. The quotient measure on $U_\infty\backslash G_\infty$ is the product of the local quotient measures, so the tensor product has orthonormal coordinates.
\end{proof}
For a rational element $\gamma=u\delta$ with $u\in U(F)$ and $\delta\in U(X_0)(F)$, the matrix $d_\tau$ commutes with $j_X(\tau(\delta))$, and conjugation by $d_\tau$ multiplies each simple-root coordinate by $t_\tau^{-1}$. With the standard additive character $\psi_E=\psi_\Q\circ\operatorname{Tr}_{E/\Q}$, $\psi_{\Q,\infty}(x)=e^{-2\pi ix}$, this gives
\[
 \prod_{\tau\in\Phi}\psi_1\bigl((d_\tau^{-1}ud_\tau)\bigr)
 =\prod_{\tau\in\Phi}\exp\Bigl(4\pi i\operatorname{Re}\tau\Bigl(\frac{\sigma_0(u)}{M\Delta_E}\Bigr)\Bigr)
 =\psi_{E,\infty}\Bigl(-\frac{\sigma_0(u)}{M\Delta_E}\Bigr)=\chi_f(u_f)^{-1},
\]
by the product formula for $\psi_E$. The law of Corollary~\ref{f3:cor:normalized-bessel} is therefore $W(\gamma_\infty y)=M_\gamma W(y)$ with the matrix $M_\gamma$ of Proposition~\ref{prop:bessel-covariance}.

We also fix the coordinates on the source. For each $\tau\in\Phi$ the Gram matrix $G_{\lambda_\tau}$ of the value space is positive definite, and we choose an invertible matrix $\mathcal A_\tau$ with $\mathcal A_\tau^*\mathcal A_\tau=G_{\lambda_\tau}$. The value representation satisfies $R_{\lambda_\tau}(g)^*G_{\lambda_\tau}R_{\lambda_\tau}(g)=G_{\lambda_\tau}$ for unitary $g$, by the defining unitary invariance of the Weyl Gram form. Hence
\[
 \tau_{X,\tau}(g):=\overline{\mathcal A_\tau R_{\lambda_\tau}(\bar g)\mathcal A_\tau^{-1}}\qquad(g\in H_1)
\]
is a unitary representation of $H_1$ on $\C^{I_\tau}$, where $I_\tau$ indexes the value coordinates. It is irreducible, since $R_{\lambda_\tau}$ is a one-row Weyl module or the trivial representation. With $\mathcal A=\bigotimes_{\tau\in\Phi}\mathcal A_\tau$ this choice gives $\mathcal AR((\tau(\bar\delta))_\tau)=\overline{M_\delta}\mathcal A$ for $\delta\in U(X_0)(F)$. The classes at level $K_X$ have trivial stabilizers by Lemma~\ref{lem:free-level}, so
\[
 X\longrightarrow\C^{\mathcal C_X\times I_X},\qquad\phi\longmapsto(\mathcal A\phi(a_c))_{c\in\mathcal C_X}
\]
is a linear isomorphism. It is an isometry for the Petersson product \eqref{eq:definite-petersson} on $X$ and the standard metric on the coefficient space. We use this metric for the adjoint $B^*$, and the Poincar\'e map $\mathcal P$ of Section~\ref{sec:bessel-poincare} is the map with $\mathcal Pe_{ci}=\sum_{\gamma\in G_Y(F)}f_{ci}(\gamma\,\cdot)$ in these coordinates.

Put $a_*=r^3f$ for the decay exponent used in the following estimates.

\subsubsection{The prescribed coefficient and the stationary frame}\label{f3:sec:stationary}
Fix $\tau\in\Phi$. We use the parameter of Section~\ref{det-sec:A3} at the place $w=\tau$. Its index set is $X\sqcup M$ with $X=\{0,\ldots,k-2\}$ and $M=\{0,\ldots,m-1\}$, the sign is $+$ on $X$ and $(-1)^a$ at $a\in M$, and $J$ denotes the diagonal sign matrix on $\C^{X\sqcup M}$, of size $r$. The parameter is
\[
 \lambda_{X,i}=\tfrac k2-1-i\quad(0\le i\le k-2),\qquad\lambda_{M,a}=-\kappa_\tau-2(a+1)r^8\quad(0\le a<m).
\]
Put $\varkappa_\tau=\kappa_\tau+r^8$, which is the number $B$ of Section~\ref{det-sec:A3}. By Lemma~\ref{det-lem:steep}, the lowest type $\Lambda$ of $\lambda$ vanishes on $X$, its values $\Lambda_a$ at $a\in M$ are integers with $-\varkappa_\tau\ge\Lambda_0>\Lambda_1>\cdots>\Lambda_{m-1}\ge-3\varkappa_\tau$, and $\gamma(\lambda)\ge r^8$, $|\lambda_i|\le3\varkappa_\tau$. We write $\Lambda$ also for the diagonal matrix with these entries and $\Lambda_M$ for its block on $\C^M$. Let $J_M=\operatorname{diag}((-1)^a)$ and $\langle u,u'\rangle=u^*Ju'$.

We transport this parameter to the real Bessel group $G_1=U(J_1)$ of Section~\ref{f3:sec:covolume}. The matrix $J_1$ is Hermitian with $J_1^2=1$. Its eigenvalue $+1$ has the eigenvectors $x'_i$, $y$ and $2^{-1/2}(e_a+e_a^*)$, and its eigenvalue $-1$ has the eigenvectors $z$ and $2^{-1/2}(e_a-e_a^*)$. Choose a unitary matrix $C$ from $\C^r$ in the Bessel basis to $\C^{X\sqcup M}$ with $C^*JC=J_1$ and $Cx'_i$ equal to the basis vector with index $i-1\in X$. Then $g\mapsto CgC^{-1}$ is an isomorphism $G_1\to U(J)$ that preserves the operator norm. The discrete series of $G_1$ used to construct the Bessel vector is $\pi_\lambda\circ\operatorname{Ad}(C)$, and its coefficient at the selected vector of minimal compact type is

\begin{equation}\label{f3:eq:prescribed-coefficient}
 c_\tau(g):=\psi_\lambda(CgC^{-1})\qquad(g\in G_1).
\end{equation}
Another choice of $C$ changes $c_\tau$ by a conjugation with an element of the maximal compact subgroup, which does not change the equivalence class of the representation. Let $\mathfrak d_\tau=(\int_{G_1}|c_\tau|^2dy)^{-1}$.

The value representation $\tau_{X,\tau}$ of Section~\ref{f3:sec:real-bessel} has a distinguished vector. The Gram matrix $G_{\lambda_\tau}$ of the one-row Weyl space of degree $a_\tau$ is the diagonal matrix \eqref{eq:one-row-weyl}, with entry one at the monomial $\alpha_y$ of the last variable. Write $\mathcal A_\tau=U_\tau G_{\lambda_\tau}^{1/2}$ with $U_\tau$ unitary. The entries of $S_{\lambda_\tau}$ are integer polynomials, so $\tau_{X,\tau}(h)=\overline{U_\tau}\,G_{\lambda_\tau}^{1/2}S_{\lambda_\tau}(h)G_{\lambda_\tau}^{-1/2}\,\overline{U_\tau}^{-1}$. For the unit vector $e_{0,\tau}=\overline{U_\tau}e_{\alpha_y}$ and $h\in H_1$ with matrix $(h_{ij})$ in the basis $x'_1,\ldots,x'_{k-1},y$ we obtain

\begin{equation}\label{f3:eq:source-coefficient}
 \langle e_{0,\tau},\tau_{X,\tau}(h)e_{0,\tau}\rangle=S_{\lambda_\tau}(h)_{\alpha_y\alpha_y}=h_{yy}^{\,a_\tau},
\end{equation}
because the coefficient of $Y_y^{a_\tau}$ in $(\sum_ih_{yi}Y_i)^{a_\tau}$ is $h_{yy}^{a_\tau}$. Let $\Lambda'$ be the diagonal matrix on $X_0\otimes\C$ with entry $a_\tau$ at $y$ and zero on $X'$. On the compact group $H_1=U(k)$ the function \eqref{f3:eq:source-coefficient} is $m_{\Lambda'}$. By the orthogonality relations of $H_1$ this is the function $\psi_{\lambda'}$ of \eqref{det-eq:FJ} for the definite sign matrix and the parameter $\lambda'$ with $\lambda'_y=a_\tau+\frac{k-1}2$ and $\lambda'_{x'_i}=\frac{k-1}2-i$. Its entries have absolute value at most $a_\tau+k$.

\begin{lemma}[The stationary frame]\label{f3:lem:stationary-frame}
Put $D_*=a_\tau+3\varkappa_\tau$. There are vectors $v_0,\ldots,v_{2\rho}$ and $y_*$ in $\mathbb R^M\subset\C^M$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item $\langle v_a,v_b\rangle=0$ for $a+b<2\rho$ and $\langle v_a,v_{2\rho-a}\rangle=-1$ for $0\le a\le2\rho$.
\item $\langle y_*,y_*\rangle=1$ and $\langle y_*,v_a\rangle=0$ for $0\le a\le2\rho$.
\item $\Lambda_Mv_a=v_{a+1}$ for $0\le a<2\rho$, and $\langle y_*,\Lambda_My_*\rangle=a_\tau$.
\item The Euclidean norms satisfy $\|v_a\|^2\le mD_*^{2m}$ and $\|y_*\|^2\le mD_*^{2m}$.
\end{enumerate}
There is a linear isomorphism $\Xi:\C^r\to\C^{X\sqcup M}$ with $\Xi^*J\Xi=J_1$ such that $\Xi x'_i$ is the basis vector with index $i-1\in X$, and

\begin{equation}\label{f3:eq:frame-isometry}
 \Xi y=y_*,\quad\Xi e_a=v_a\ (a<\rho),\quad\Xi z=v_\rho,\quad
 \Xi e_a^*\in-v_{2\rho-a}+\operatorname{span}\{v_c:c<2\rho-a\}\ (a<\rho).
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathsf p(t)=\prod_{a\in M}(t-\Lambda_a)$ and $\mathsf q(t)=t-a_\tau$. For a real polynomial $F$ let $[F]\in\mathbb R^M$ be the vector with coordinates $F(\Lambda_a)\,|\mathsf p'(\Lambda_a)\mathsf q(\Lambda_a)|^{-1/2}$. The numbers $\Lambda_a$ decrease, so $\mathsf p'(\Lambda_a)$ has the sign $(-1)^a$, and $\mathsf q(\Lambda_a)<0$ because $\Lambda_a<0\le a_\tau$. Hence
\[
 \langle[F],[G]\rangle=-\sum_{a\in M}\frac{F(\Lambda_a)G(\Lambda_a)}{\mathsf p'(\Lambda_a)\mathsf q(\Lambda_a)} .
\]
We use the partial fraction identities

\begin{equation}\label{f3:eq:partial-fractions}
 \sum_{a\in M}\frac{A(\Lambda_a)}{\mathsf p'(\Lambda_a)}=\text{the coefficient of }t^{m-1}\text{ in }A\quad(\deg A\le m-1),\qquad
 \sum_{a\in M}\frac1{\mathsf p'(\Lambda_a)(t-\Lambda_a)}=\frac1{\mathsf p(t)} .
\end{equation}
Put $v_a=[t^a\mathsf q]$ for $0\le a\le2\rho$ and $y_*=\mathsf p(a_\tau)^{1/2}[1]$, where $\mathsf p(a_\tau)>0$. For $a+b\le2\rho$ the polynomial $t^{a+b}\mathsf q$ has degree at most $2\rho+1=m-1$, so $\langle v_a,v_b\rangle$ is minus the coefficient of $t^{m-1}$ in $t^{a+b}\mathsf q$, which proves (i). Likewise $\langle y_*,v_a\rangle=-\mathsf p(a_\tau)^{1/2}\sum_{j\in M}\Lambda_j^a/\mathsf p'(\Lambda_j)=0$, since $a\le2\rho<m-1$. The second identity in \eqref{f3:eq:partial-fractions} at $t=a_\tau$ gives
\[
 \langle y_*,y_*\rangle=-\mathsf p(a_\tau)\sum_{a\in M}\frac1{\mathsf p'(\Lambda_a)(\Lambda_a-a_\tau)}=1 .
\]
Multiplication by $t$ corresponds to $\Lambda_M$, that is, $\Lambda_M[F]=[tF]$. This gives the first part of (iii), and with $t=(t-a_\tau)+a_\tau$ and $m\ge2$,
\[
 \langle y_*,\Lambda_My_*\rangle=-\mathsf p(a_\tau)\sum_{a\in M}\frac1{\mathsf p'(\Lambda_a)}+a_\tau\langle y_*,y_*\rangle=a_\tau .
\]
The numbers $\Lambda_a$ are distinct integers, so $|\mathsf p'(\Lambda_a)|\ge1$, and $1\le|\mathsf q(\Lambda_a)|\le D_*$, $|\Lambda_a|\le D_*$, $\mathsf p(a_\tau)\le D_*^m$. This gives (iv).

The vectors $v_0,\ldots,v_{2\rho}$ are linearly independent, because a polynomial of degree at most $m-1$ that vanishes at the $m$ points $\Lambda_a$ is zero. We define $v'_c$ for $0\le c\le2\rho$ with $v'_c\in v_c+\operatorname{span}\{v_d:d<c\}$ and $\langle v'_c,v'_d\rangle=-\delta_{c+d,2\rho}$ for all $c,d$. Put $v'_c=v_c$ for $c\le\rho$, which is consistent with (i). For $c>\rho$ suppose the $v'_d$ with $d<c$ have this property and put $v'_c=v_c+\sum_{d<c}t_dv'_d$ with real $t_d$. For $e<c$ we get $\langle v'_c,v'_e\rangle=\langle v_c,v'_e\rangle-t_{2\rho-e}$, where the last term is absent when $2\rho-e\ge c$. For $e<2\rho-c$ the product $\langle v_c,v'_e\rangle$ vanishes by (i), and for $e=2\rho-c$ it equals $-1$. For $2\rho-c<e<c$ we choose $t_{2\rho-e}=\langle v_c,v'_e\rangle$. The remaining coefficients are zero except $t_{2\rho-c}$, which changes $\langle v'_c,v'_c\rangle$ by $-2t_{2\rho-c}$ because $\langle v'_{2\rho-c},v'_{2\rho-c}\rangle=0$, and we choose it so that $\langle v'_c,v'_c\rangle=0$. Define $\Xi$ by the first three relations in \eqref{f3:eq:frame-isometry}, by $\Xi x'_i$ as stated and by $\Xi e_a^*=-v'_{2\rho-a}$. The Gram matrix of the images is $J_1$ by (i), (ii) and the construction, and it is nondegenerate, so $\Xi$ is an isomorphism with $\Xi^*J\Xi=J_1$.
\end{proof}

For $s=uh\in R_1$ with $u\in U_1$ and $h\in H_1$ put $g_s=\Xi s\Xi^{-1}\in U(J)$ and write $h_s=h$. Let $\sigma(s)$ be the simple-root coordinate of $u$, that is, the sum over $0\le a<\rho$ of the coefficient of $e_a$ in $se_{a+1}$, with $e_\rho=z$. It is additive on $R_1$ and $\psi_1(u)=\exp(\sigma(s)-\overline{\sigma(s)})$.

\begin{lemma}[Cancellation of the phases]\label{f3:lem:phase}
For every $s\in R_1$,

\begin{equation}\label{f3:eq:phase}
 \operatorname{tr}\bigl(\Lambda(g_s-1)\bigr)-\operatorname{tr}\bigl(\Lambda'(h_s-1)\bigr)=\sigma(s)-\overline{\sigma(s)} .
\end{equation}
Suppose $\|g_s-1\|<1$, and $\|h_s-1\|<1$ in the case $a_\tau>0$. Then the same identity holds with $\log g_s$ and $\log h_s$ in place of $g_s-1$ and $h_s-1$, where the term with $\Lambda'$ is absent for $a_\tau=0$.
\end{lemma}
\begin{proof}
Let $(f_j)$ be the Bessel basis and $(f_j^\vee)$ the dual basis for $h_1$, so that $e_a^\vee=e_a^*$, $(e_a^*)^\vee=e_a$, $z^\vee=-z$ and $x^\vee=x$ for the orthonormal basis vectors of $X_0$. Since $\Xi$ is an isometry and $\Lambda$ is real and diagonal,
\[
 \operatorname{tr}\bigl(\Lambda(g_s-1)\bigr)=\sum_j\langle\Xi f_j^\vee,\Lambda\,\Xi(s-1)f_j\rangle=\sum_j\langle\Lambda\,\Xi f_j^\vee,\Xi(s-1)f_j\rangle .
\]
We evaluate the terms with Lemma~\ref{f3:lem:stationary-frame}. The operator $s-1$ maps $e_a$ into $\operatorname{span}\{e_b:b<a\}$ and maps $z$ into $\operatorname{span}\{e_b:b<\rho\}$. By (iii), $\Lambda\Xi(s-1)e_a$ lies in the span of the $v_c$ with $1\le c\le a$, and its coefficient at $v_a$ is the coefficient of $e_{a-1}$ in $se_a$. Since $\Xi e_a^*\in-v_{2\rho-a}+\operatorname{span}\{v_c:c<2\rho-a\}$, property (i) shows that the term $j=e_a$ equals this coefficient. In the same way the term $j=z$ is the coefficient of $e_{\rho-1}$ in $sz$. These terms add up to $\sigma(s)$. The terms with $f_j=x'_i$ vanish because $\Lambda\Xi x'_i=0$. For $f_j=y$ we have $(s-1)y\in(h-1)y+\operatorname{span}\{e_b\}$, the vector $\Lambda y_*$ is orthogonal to $\C^X$, and $\langle\Lambda y_*,v_b\rangle=\langle y_*,v_{b+1}\rangle=0$, so (iii) gives the value $a_\tau(h_{yy}-1)=\operatorname{tr}(\Lambda'(h-1))$.

It remains to treat $f_j=e_a^*$, where the term is $\langle v_{a+1},\Xi(s-1)e_a^*\rangle$. Expand $(s-1)e_a^*$ in the Bessel basis. By (i), (ii) and \eqref{f3:eq:frame-isometry}, the vector $v_{a+1}$ is orthogonal to $\Xi e_b$ for $b<\rho$ and to $\Xi X_0$, and $\langle v_{a+1},\Xi e_c^*\rangle=\delta_{c,a+1}$ for $c>a$, while $\langle v_{a+1},\Xi z\rangle=-\delta_{a+1,\rho}$. For $a<\rho-1$ the term is therefore the coefficient $\sigma_a^*$ of $e_{a+1}^*$ in $se_a^*$, and for $a=\rho-1$ it is minus the coefficient $\varsigma$ of $z$ in $se_{\rho-1}^*$. The relations $h_1(se_a^*,se_{a+1})=0$ and $h_1(se_{\rho-1}^*,sz)=0$ give $\overline{\sigma_a^*}+\sigma_a=0$ and $\sigma_{\rho-1}-\overline{\varsigma}=0$, where $\sigma_a$ is the coefficient of $e_a$ in $se_{a+1}$. These terms add up to $-\overline{\sigma(s)}$, which proves \eqref{f3:eq:phase}.

For the last assertion let $\mathcal F(A,A')=\operatorname{tr}(\Lambda A)-\operatorname{tr}(\Lambda'A')$. The map $s\mapsto(g_s,h_s)$ is a homomorphism, so \eqref{f3:eq:phase} applied to $s^j$ gives $\mathcal F(g_s^j-1,h_s^j-1)=j(\sigma(s)-\overline{\sigma(s)})$. For $q\ge2$ the binomial theorem gives $(g_s-1)^q=\sum_j\binom qj(-1)^{q-j}(g_s^j-1)$, and the same for $h_s$, hence $\mathcal F((g_s-1)^q,(h_s-1)^q)=(\sigma(s)-\overline{\sigma(s)})\sum_j\binom qj(-1)^{q-j}j=0$. Summing the logarithmic series proves the claim.
\end{proof}

For $s\in R_1$ put
\[
 \theta(s)=\psi_\lambda(g_s)\,\overline{h_{s,yy}^{\,a_\tau}}\;\overline{\psi_1(s)},
\]
where $\psi_1(s)$ denotes the value of the Bessel character at the unipotent part of $s$. We fix the constants $n_1=4r^2$ and $T_1=3n_1L$ with $L=\log b$, and $\eta=b^{-150n_1}$. The scales of Section~\ref{sec:scales} give, for sufficiently large $x$,

\begin{equation}\label{f3:eq:scale-conditions}
 \begin{gathered}
 b\ge2^{72},\qquad\varkappa_\tau\le a,\qquad a_\tau+3\varkappa_\tau\le b^2,\qquad 300r^{3/2}(r+3\varkappa_\tau)+40(a_\tau+1)\le b^3,\\
 r^8\ge10^{33}T_1^3,\qquad r^8\ge9r^2+3r^3f .
 \end{gathered}
\end{equation}

\begin{lemma}[Transport to the identity]\label{f3:lem:bessel-transport}
Let $s\in R_1$ with $\|g_s-a_{g_s}\|_F\le r_s\le1/100$, where $a_g$ denotes the block-diagonal part. There is $u\in U(X')\subset H_1$ with $\theta(us)=\theta(s)$ and $\|g_{us}-1\|_F\le5r_s$. If $a_\tau>0$, then also $\|h_{us}-1\|_F\le5r_s$.
\end{lemma}
\begin{proof}
Write $g=g_s$, $h=h_s$ and $Y=g-1$. For a real diagonal matrix $W$ the relation $g^*Jg=J$ gives $\operatorname{Re}\operatorname{tr}(WY)=-\frac12\sum_{i,l}W_i\varepsilon_i\varepsilon_l|Y_{li}|^2$, as in the proof of Lemma~\ref{det-lem:transport}. Unitarity of $h$ gives $2\operatorname{Re}(h_{yy}-1)=-\|(h-1)e_y\|^2$. The real part of \eqref{f3:eq:phase} is therefore
\[
 \sum_{i\in M}\sum_l(-\Lambda_i)\varepsilon_i\varepsilon_l|Y_{li}|^2+a_\tau\|(h-1)e_y\|^2=0 .
\]
The terms with $\varepsilon_l\ne\varepsilon_i$ involve entries of $g-a_g$, and $\varkappa_\tau\le-\Lambda_i\le3\varkappa_\tau$. Hence
\[
 \varkappa_\tau\sum_{i\in M}\sum_{l:\varepsilon_l=\varepsilon_i}|Y_{li}|^2+a_\tau\|(h-1)e_y\|^2\le3\varkappa_\tau r_s^2 .
\]
The columns of $Y$ with index in $M$ therefore have Frobenius norm at most $2r_s$. The argument in the proof of Lemma~\ref{det-lem:transport} applies without change to the columns with index in $X$. It gives $\|g_{M,X}\|_F^2\le5r_s^2$ and $g_{XX}=u_0P_0$ with $u_0$ unitary, $P_0$ positive and $\|P_0-1\|_F\le5r_s^2$, and with $u=u_0^{-1}\in U(X')$ it gives $\|g_{us}-1\|_F\le5r_s$. Here $g_u$ is $u_0^{-1}$ on $\C^X$ and the identity on $\C^M$, because $\Xi$ maps $X'$ to $\C^X$.

For $x'\in X'$ we have $sx'\in hx'+\operatorname{span}\{e_b\}$, and $\Xi$ maps $y$ and the $e_b$ into $\C^M$, so $g_{XX}$ is the block of $h$ on $X'$. The matrix $h'=uh$ then has the block $P_0$ on $X'$. Unitarity of $h'$ gives $\|h'_{y,X'}\|^2=\operatorname{tr}(1-P_0^2)=\operatorname{tr}(g_{M,X}^*J_Mg_{M,X})\le5r_s^2$, and $\|(h'-1)e_y\|^2=\|(h-1)e_y\|^2\le3r_s^2$ when $a_\tau\ge\varkappa_\tau$. By \eqref{f3:eq:scale-conditions} this holds whenever $a_\tau>0$, since then $a_\tau=a$. Hence $\|h'-1\|_F^2\le25r_s^4+8r_s^2\le25r_s^2$.

The group $U(X')$ fixes $v_\lambda$, because it lies in the Levi subgroup of $K$ that stabilizes the highest weight line and $\Lambda$ vanishes on $X$. It fixes $e_{0,\tau}$ by \eqref{f3:eq:source-coefficient}, and conjugation by $H_1$ does not change $\psi_1$. Hence $\theta(us)=\theta(s)$.
\end{proof}

\begin{proposition}[Cone inequality]\label{f3:prop:bessel-cone}
Assume \eqref{f3:eq:scale-conditions}. For every $s\in R_1$,
\[
 |\theta(s)|\le2\operatorname{Re}\theta(s)+4\eta\,(2/\|g_s\|)^{8n_1}.
\]
\end{proposition}
\begin{proof}
Put $\mathsf g=2/\|g_s\|$. If $|\theta(s)|\le\eta\mathsf g^{8n_1}$ there is nothing to prove. Otherwise Theorem~\ref{f3:thm:real-coefficient}(ii) with $A=18n_1\le\gamma(\lambda)$ gives $\mathsf g^{18n_1}\ge|\psi_\lambda(g_s)|\ge|\theta(s)|>\eta\mathsf g^{8n_1}$, so $\mathsf g^{10n_1}>\eta$ and $|\psi_\lambda(g_s)|>\eta^{9/5}=b^{-270n_1}$. The third bound of Proposition~\ref{det-prop:A1} gives $(1+\|g_s-a_{g_s}\|_F^2)^{\gamma(\lambda)}<b^{1080n_1}$, hence $\|g_s-a_{g_s}\|_F^2\le720T_1/\gamma(\lambda)=:r_s^2$. Lemma~\ref{f3:lem:bessel-transport} gives $t=us$ with $\theta(t)=\theta(s)$ and with $g_t-1$ and, for $a_\tau>0$, $h_t-1$ of Frobenius norm at most $\delta=5r_s$. By \eqref{f3:eq:scale-conditions}, $10^{12}\delta T_1\le1$ and $T_1\ge r^2\log(r+a_\tau+3\varkappa_\tau+k+1)$. Lemma~\ref{det-lem:G} applies to $\lambda$ at $g_t$ and, on the compact group $H_1$, to $\lambda'$ at $h_t$. With $\eta'=e^{-100T_1}=b^{-300n_1}$ it gives
\[
 \psi_\lambda(g_t)=e^{\operatorname{tr}(\Lambda\log g_t)}(\kappa_1+E_1),\qquad
 h_{t,yy}^{\,a_\tau}=e^{\operatorname{tr}(\Lambda'\log h_t)}(\kappa_2+E_2),\qquad|E_i|\le\tfrac{\kappa_i}{10}+\eta',
\]
with $\kappa_i\in[0,1]$. For $a_\tau=0$ the second factor is one. The traces are purely imaginary, and Lemma~\ref{f3:lem:phase} shows that the exponents cancel against $\overline{\psi_1(t)}$. Hence $\theta(t)=(\kappa_1+E_1)\overline{(\kappa_2+E_2)}$, so $\operatorname{Re}\theta(t)\ge0.79\kappa_1\kappa_2-3.2\eta'$ and $|\theta(t)|\le1.21\kappa_1\kappa_2+3.2\eta'$. These give $|\theta|\le2\operatorname{Re}\theta+25\eta'$, and $25\eta'\le4\eta^{9/5}<4\eta\mathsf g^{8n_1}$.
\end{proof}

\begin{theorem}[The Bessel period at the stationary point]\label{f3:thm:bessel-period}
Assume \eqref{f3:eq:scale-conditions}. Let $c_\tau$ be the coefficient \eqref{f3:eq:prescribed-coefficient}, let $e_{0,\tau}$ be the vector of \eqref{f3:eq:source-coefficient}, and put $x_\tau=\Xi^{-1}C\in G_1$. Let $W_{x_\tau}$ be the Bessel average of Proposition~\ref{f3:prop:bessel-average} for $c_\tau$, $\tau_{X,\tau}$ and $e_{0,\tau}$, and $B_{x_\tau}=\{s\in R_1:\|x_\tau^{-1}sx_\tau-1\|\le1\}$.
\begin{enumerate}[label=(\roman*)]
\item The pair $(c_\tau,\mathfrak d_\tau)$ satisfies \eqref{f3:eq:kernel-hypotheses} for every integer $A$ with $8r^2<A\le r^8$.
\item $\mu_{R_1}(B_{x_\tau})\le b^{13r^2}\langle e_{0,\tau},W_{x_\tau}(x_\tau)\rangle$. In particular $\langle e_{0,\tau},W_{x_\tau}(x_\tau)\rangle>0$.
\item $\inf_{s\in R_1}(1+\|sx_\tau\|)\le b^{5n_B}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Conjugation by the unitary matrix $C$ preserves operator norms and Haar measures, so this is Theorem~\ref{f3:thm:real-coefficient}(ii) and (iii), with $\gamma(\lambda)\ge r^8\ge8r^2+1$.

(ii) We have $x_\tau^{-1}sx_\tau=C^{-1}g_sC$, so $c_\tau(x_\tau^{-1}sx_\tau)=\psi_\lambda(g_s)$ and $\|x_\tau^{-1}sx_\tau-1\|=\|g_s-1\|$. By the definition of $W_{x_\tau}$ and \eqref{f3:eq:source-coefficient},
\[
 P:=\langle e_{0,\tau},W_{x_\tau}(x_\tau)\rangle=\int_{R_1}c_\tau(x_\tau^{-1}sx_\tau)\langle e_{0,\tau},\pi_1(s)^{-1}e_{0,\tau}\rangle\,ds=\int_{R_1}\theta(s)\,ds ,
\]
and $P\ge0$ by \eqref{f3:eq:period-identity}. Let $\varrho=\min\bigl((12r^{3/2}(r+3\varkappa_\tau))^{-1},(2a_\tau+2)^{-1}\bigr)$ and $B^\varrho=\{s:\|g_s-1\|\le\varrho,\ \|h_s-1\|\le\varrho\}$. On $B^\varrho$, Lemma~\ref{det-lem:near1} gives $|\psi_\lambda(g_s)|\ge\frac12$, and $|h_{s,yy}|^{a_\tau}\ge1-a_\tau\varrho\ge\frac12$, so $|\theta|\ge\frac14$. Proposition~\ref{f3:prop:bessel-cone} and Lemma~\ref{f3:lem:packing} with $S=R_1$, $z=1$ and $A=8n_1$ give
\[
 \tfrac14\mu_{R_1}(B^\varrho)\le\int_{R_1}|\theta|\le2P+4\eta\,16^{8n_1}\mu_{R_1}(B_{x_\tau}).
\]
Cover the set of pairs of matrices of operator norm at most two in $M_r(\C)\times M_k(\C)$ by at most $(1+20/\varrho)^{2r^2+2k^2}$ balls of radius $\varrho/5$ for the maximum of the two operator norms. If such a ball contains $(g_{s_0},h_{s_0})$ and $(g_s,h_s)$, then $\|g_{s_0}^{-1}g_s-1\|\le\|g_{s_0}\|\,\|g_s-g_{s_0}\|\le\varrho$ and $\|h_{s_0}^{-1}h_s-1\|\le\varrho$, so $s\in s_0B^\varrho$. Every $s\in B_{x_\tau}$ has $\|g_s\|\le2$ and $\|h_s\|=1$. Hence $\mu_{R_1}(B_{x_\tau})\le(1+20/\varrho)^{4r^2}\mu_{R_1}(B^\varrho)\le b^{12r^2}\mu_{R_1}(B^\varrho)$ by \eqref{f3:eq:scale-conditions}. Since $16\,b^{12r^2}\eta\,16^{8n_1}\le\frac12$, we obtain $\mu_{R_1}(B_{x_\tau})\le16b^{12r^2}P\le b^{13r^2}P$. The set $B_{x_\tau}$ contains a neighborhood of the identity, so $P>0$.

(iii) Let $f_0,\ldots,f_{\rho-1}$ be the Gram--Schmidt orthogonalization of $v_0,\ldots,v_{\rho-1}$ for the Euclidean inner product, so that $f_a\in v_a+\operatorname{span}\{v_b:b<a\}$ and $\|f_a\|\le\|v_a\|$. The span $\mathsf A$ of the $v_a$ with $a<\rho$ is totally isotropic. The vectors $f_a^\vee=Jf_a/\|f_a\|^2$ satisfy $\langle f_a^\vee,f_b\rangle=\delta_{ab}$ and $\langle f_a^\vee,f_b^\vee\rangle=\langle f_a,f_b\rangle\|f_a\|^{-2}\|f_b\|^{-2}=0$. Lemma~\ref{f3:lem:stationary-frame}(i) gives $\langle v_{2\rho-a},f_a\rangle=-1$, hence $\|f_a\|\ge\|v_{2\rho-a}\|^{-1}$ and $\|f_a^\vee\|\le\|v_{2\rho-a}\|$. The space $\mathsf A\oplus J\mathsf A$ is stable under $J$, so its orthogonal complement for the Hermitian form is its Euclidean orthogonal complement. Let $\mathsf P$ be the orthogonal projection to this complement. Define $\Xi'$ by $\Xi'e_a=f_a$, $\Xi'e_a^*=f_a^\vee$ and $\Xi'x=\mathsf P\Xi x$ for $x\in X_0\oplus\C z$. For such $x$ the vector $\Xi x$ is orthogonal to $\mathsf A$ for the Hermitian form, so $\mathsf P\Xi x\in\Xi x+\mathsf A$, and $\Xi'$ is an isometry for the Hermitian forms. The element $\Xi^{-1}\Xi'\in G_1$ preserves the flag of the $e_a$, acts unipotently on it and acts trivially on $X_0\oplus\C z$ modulo the span of the $e_a$, so it lies in $U_1$. Hence $x':=\Xi'^{-1}C\in U_1x_\tau$. The identity $\Xi'J_1\Xi'^*=J$ gives $\|\Xi'\|^2\le1+\|\Xi'(1-J_1)\|\,\|\Xi'\|$, and $1-J_1$ vanishes on $X_0$ and maps $e_a\mapsto e_a-e_a^*$, $e_a^*\mapsto e_a^*-e_a$, $z\mapsto2z$. With $M_*^2=mD_*^{2m}$ from Lemma~\ref{f3:lem:stationary-frame}(iv) and $\|\mathsf P\Xi z\|\le\|v_\rho\|$ we get $\|\Xi'(1-J_1)\|_F^2\le(8\rho+4)M_*^2$. Therefore $1+\|x'\|=1+\|\Xi'\|\le2+3n_B^{1/2}M_*\le b^{5n_B}$, by $D_*\le b^2$ and $m=2n_B$.
\end{proof}

\subsubsection{The normalized length and the majorants}\label{f3:sec:majorants}
For $y\in G_1$ let $\ell_1(y)=\inf_{s\in R_1}(1+\|sy\|)$, and put

\begin{equation}\label{f3:eq:normalized-length}
 L_1(y)=\max\bigl(1,\ell_1(y)\,b^{-6n_B}\bigr),\qquad
 \ell(y)=\prod_{\tau\in\Phi}L_1(y_\tau)\quad(y\in G_\infty).
\end{equation}
The function $\ell\ge1$ is the normalized length. It is invariant under left translation by $\prod_\tau R_1$. Let $\chi(t)=\max(0,\min(1,2-2tb^{-6n_B-2}))$ and

\begin{equation}\label{f3:eq:cut}
 \zeta(y)=\prod_{\tau\in\Phi}\chi\bigl(\ell_1(y_\tau)\bigr),\qquad W^\flat=\zeta W .
\end{equation}
Then $0\le\zeta\le1$, $\zeta(y)=1$ when $\ell(y)<b$, and $\zeta(y)=0$ when $\ell_1(y_\tau)\ge b^{6n_B+2}$ for some $\tau$.

The normalization in \eqref{f3:eq:normalized-length} is necessary. Let $\ell^\circ(y)=\prod_\tau\ell_1(y_\tau)$ be the length without normalization, so that $\ell^\circ\ge2^f$. Suppose that $w$ and $A_0$ satisfy the first two bounds of Lemma~\ref{f3:lem:absolute} with $\ell^\circ$ in place of $\ell$, for a vector $W$ with orthonormal coordinates on $U_\infty\backslash G_\infty$. The functions $\ell^\circ$ and $\|W\|$ are left $U_\infty$-invariant, so \eqref{f3:eq:fiber-integral} gives
\begin{align*}
 |I_X|=\int_{U_\infty\backslash G_\infty}\|W\|^2d\dot y
 &\le A_02^{-6a_*f}\int_{U_\infty\backslash G_\infty}(\ell^\circ)^{3a_*}\|W\|\,d\dot y\\
 &\le2^{-6a_*f}\nu^{-1}A_0\int\beta_cw\,dy\le2^{-6r^3f^2}b^{400r^2f}|I_X| .
\end{align*}
This forces $6rf\log2\le400L$, which fails at the scales of Section~\ref{sec:scales}. The three bounds therefore refer to the normalized length, as in the source of the argument.

\begin{proposition}[The first two majorant bounds]\label{f3:prop:majorant}
Assume \eqref{f3:eq:scale-conditions}. Let $W$ be the normalized Bessel vector of Corollary~\ref{f3:cor:normalized-bessel} for the data $c_\tau$, $\mathfrak d_\tau$, $x_\tau$, $e_{0,\tau}$ of Theorem~\ref{f3:thm:bessel-period}. There are a continuous function $w\ge0$ on $G_\infty$, invariant under left translation by $U_\infty$, and a constant $A_0$ such that
\[
 \ell(y)^{3a_*}\|W(y)\|\le w(y)\le A_0\quad(y\in G_\infty),\qquad
 A_0\int_{G_\infty}\beta_c(y)w(y)\,dy\le\nu\,b^{25r^2f}|I_X|
\]
for every measurable $\beta_c\ge0$ with $\sum_{u\in U_c}\beta_c(u_\infty y)=1$.
\end{proposition}
\begin{proof}
Fix $\tau$ and write $x=x_\tau$, $c=c_\tau$, $M_0=9r^2$ and $A=M_0+3a_*$, an integer with $A\le r^8$ by \eqref{f3:eq:scale-conditions}. For $y\in G_1$ and $s,s'\in R_1$ we have $1+\|s'sy\|\le(1+\|s'x\|)\|x^{-1}sy\|$, because $\|x^{-1}sy\|\ge1$. Taking the infimum over $s'$ and using Theorem~\ref{f3:thm:bessel-period}(iii) gives $\ell_1(y)\le b^{5n_B}\|x^{-1}sy\|$, hence $L_1(y)\le\max(1,\|x^{-1}sy\|/2)$. Theorem~\ref{f3:thm:bessel-period}(i) gives $|c(g)|\le\min(1,(2/\|g\|)^A)$. If $L_1(y)=1$ this gives $L_1(y)^{3a_*}|c(x^{-1}sy)|\le(2/\|x^{-1}sy\|)^{M_0}$, and if $L_1(y)>1$ the same bound follows from $L_1(y)\le\|x^{-1}sy\|/2$. Put
\[
 \Phi_\tau(y)=\int_{R_1}\bigl(2/\|x^{-1}sy\|\bigr)^{M_0}ds .
\]
Then $L_1(y)^{3a_*}\|W_x(y)\|\le\Phi_\tau(y)$. Lemma~\ref{f3:lem:packing} gives $\Phi_\tau\le16^{M_0}\mu_{R_1}(B_x)$, the function $\Phi_\tau$ is continuous and left $R_1$-invariant, and \eqref{f3:eq:bessel-unfold} gives $\int_{U_1\backslash G_1}\Phi_\tau\,d\dot y=\int_{G_1}(2/\|g\|)^{M_0}dg\le16^{M_0}\operatorname{vol}(B_1)$, where $B_\varrho=\{g\in G_1:\|g-1\|\le\varrho\}$.

Let $P_\tau=\langle e_{0,\tau},W_x(x)\rangle$ and $C_\tau=(|I_\tau|\mathfrak d_\tau/P_\tau)^{1/2}$, so that $W=\bigotimes_\tau C_\tau W_{x_\tau}$. Put $w(y)=\prod_\tau C_\tau\Phi_\tau(y_\tau)$ and $A_0=\prod_\tau C_\tau16^{M_0}\mu_{R_1}(B_{x_\tau})$. The first assertion holds by construction. The function $w$ is left $U_\infty$-invariant, so \eqref{f3:eq:fiber-integral} gives $\int\beta_cw\,dy=\nu\int_{U_\infty\backslash G_\infty}w\,d\dot y$ and
\[
 A_0\int\beta_cw\,dy\le\nu\prod_{\tau\in\Phi}|I_\tau|\,\frac{\mu_{R_1}(B_{x_\tau})}{P_\tau}\,16^{2M_0}\,\mathfrak d_\tau\operatorname{vol}(B_1).
\]
Theorem~\ref{f3:thm:bessel-period}(ii) bounds the quotient by $b^{13r^2}$. With $\varrho_0=(12r^{3/2}(r+3\varkappa_\tau))^{-1}$, Lemma~\ref{det-lem:near1} gives $|c|\ge\frac12$ on $B_{\varrho_0}$, so $\mathfrak d_\tau^{-1}\ge\frac14\operatorname{vol}(B_{\varrho_0})$, and Lemma~\ref{det-lem:cover} gives $\operatorname{vol}(B_1)\le(1+16/\varrho_0)^{2r^2}\operatorname{vol}(B_{\varrho_0})$. Hence $\mathfrak d_\tau\operatorname{vol}(B_1)\le4b^{6r^2}$ by \eqref{f3:eq:scale-conditions}. Since $16^{2M_0}=2^{72r^2}\le b^{r^2}$, the factor at each $\tau$ is at most $|I_\tau|b^{25r^2}$.
\end{proof}

We now construct the cutoffs. The group $U_1$ preserves the span of $e_0,\ldots,e_{\rho-1},z$, and we write $\mathsf T(u)$ for the matrix of $u\in U_1$ on this basis, an upper unitriangular matrix of size $\rho+1=n_B$. We use the same notation for $u\in U(F)$ in the rational basis. Put $e_\rho=z$.

\begin{lemma}[Reduced cutoffs]\label{f3:lem:reduced-cutoff}
Let $x$ be so large that $2\pi f(1+\sqrt d)\le x^{10}b$ and $2n_B\le b$. For every $c\in\mathcal C_X$ there is a Borel set $\mathfrak F_c\subset G_\infty$ that meets every orbit of $U_c$ under left translation in exactly one point and such that
\[
 \|y_\tau^{-1}e_a\|\le b^2\,\ell_1(y_\tau)\qquad(y\in\mathfrak F_c,\ \tau\in\Phi,\ 0\le a\le\rho).
\]
The function $\beta_c=\one_{\mathfrak F_c}$ is measurable and satisfies $\sum_{u\in U_c}\beta_c(u_\infty y)=1$ for every $y\in G_\infty$.
\end{lemma}
\begin{proof}
We first show $\mathsf T(U_c)=\{1+X:X\text{ strictly upper triangular with entries in }M\mathcal O_E\}$. For $u\in U_c$ with the coordinates of Lemma~\ref{f3:lem:unipotent-lattice}, the factor $n_b(\omega_b,\beta_b)$ maps $e_a$ to $e_a-h(\omega_b,e_a)e_b$ for $b<a\le\rho$, and $h(\omega_b,e_a)=h(u_{\rm gr}\omega_b,u_{\rm gr}e_a)\in M\widehat{\mathcal O}_E\cap E$ because $u_{\rm gr}e_a\in\Lambda_c$. Hence $\mathsf T(u)$ has the stated form. Conversely let $m_0\in M\mathcal O_E$ and $b<a\le\rho$. For $a<\rho$ the element $n_b(-\bar m_0e_a^*,0)$ lies in $U_c$ by \eqref{f3:eq:lattice-coordinates} and has $\mathsf T=1+m_0E_{ba}$. For $a=\rho$ consider the rational lattice of all $\omega\in X_0\oplus Ez$ with $u_{\rm gr}\omega\in j_X(a_c)\Lambda_{\rm mid}$ and the $\mathcal O_E$-linear map $\omega\mapsto\overline{h(\omega,z)}=\overline{h(u_{\rm gr}\omega,u_{\rm gr}z)}$ to $E$. Its image is a fractional ideal. At every finite place the image is the full local ring, because $u_{\rm gr}z\in j_X(a_c)\Lambda_{\rm mid}$ and $h(j_X(a_c)y',u_{\rm gr}z)=-1$ by Theorem~\ref{f3:thm:graded-frame}. The image is therefore $\mathcal O_E$, and there is $\omega_0$ in the lattice with $h(\omega_0,z)=1$. The element $n_b(-\bar m_0\omega_0,0)$ lies in $U_c$ and has $\mathsf T=1+m_0E_{b\rho}$. These elementary matrices generate the group on the right.

For $\delta\in U(F)$ the element $\delta_\tau=d_\tau^{-1}\tau(\delta)d_\tau$ has $\mathsf T(\delta_\tau)_{ba}=t_\tau^{\,b-a}\tau(\mathsf T(\delta)_{ba})$, since $d_\tau e_a=N^{-1/2}t_\tau^{\rho-a}e_a$ for $a\le\rho$. For $j\ge1$ the entries at distance $j$ from the diagonal therefore range over the lattice $\mathfrak L_j=\{(t_\tau^{-j}M\tau(m_1))_\tau:m_1\in\mathcal O_E\}$ in $\C^\Phi$. The ring $\mathcal O_E=\mathcal O_K[\zeta]$ has the $\Z$-basis $\omega_K^\epsilon\zeta^i$ with $\epsilon\in\{0,1\}$, $0\le i<f$ and $\omega_K=(1+\sqrt{-d})/2$, whose conjugates have absolute value at most $(1+\sqrt d)/2$. Rounding the real coordinates in this basis shows that every point of $\C^\Phi$ differs from a point of $\mathfrak L_j$ by a vector whose coordinate at $\tau$ has absolute value at most $|t_\tau|^{-j}Mf(1+\sqrt d)/2$. Since $|t_\tau|=M|\tau(\Delta_E)|/(2\pi)\ge Mx^{10}/(2\pi)\ge1$ by Section~\ref{sec:fourier-scale}, this bound is at most $b/2$.

Let $y\in G_\infty$. For each $\tau$ choose $s_\tau=u_\tau h_\tau\in R_1$ with $1+\|s_\tau y_\tau\|\le2\ell_1(y_\tau)$. The vector $s_\tau^{-1}e_a=u_\tau^{-1}e_a$ lies in $e_a+\operatorname{span}\{e_b:b<a\}$, and $\|y_\tau^{-1}u_\tau^{-1}e_a\|\le\|s_\tau y_\tau\|\le2\ell_1(y_\tau)$. Right multiplication of a unitriangular matrix by $1-\epsilon E_{b,b+j}$ changes its entry at $(b,b+j)$ by $-\epsilon$ and otherwise changes entries at distance greater than $j$. Treating the distances $j=1,2,\ldots,\rho$ in turn, we find $\delta\in U_c$ such that all entries of $\mathsf T(u_\tau\delta_\tau^{-1})$ above the diagonal have absolute value at most $b/2$, for every $\tau$. Then $\delta_\tau^{-1}e_a=u_\tau^{-1}(e_a+\sum_{b<a}\mathsf T(u_\tau\delta_\tau^{-1})_{ba}e_b)$ and
\[
 \|(\delta_\tau y_\tau)^{-1}e_a\|\le2\ell_1(y_\tau)\bigl(1+\rho b/2\bigr)\le b^2\ell_1(\delta_\tau y_\tau).
\]
Let $\mathfrak S$ be the set of $y\in G_\infty$ that satisfy the inequalities of the lemma. It is a Borel set, since $\ell_1$ is upper semicontinuous, and we have shown $U_c\mathfrak S=G_\infty$. The discrete group $U_c$ acts freely and properly on $G_\infty$, so it has a Borel fundamental domain $\mathfrak F_0$. Enumerate $U_c=\{u_1,u_2,\ldots\}$, let $i(y)$ be the least index with $u_{i(y),\infty}y\in\mathfrak S$, and put $\mathfrak F_c=\{u_{i(y),\infty}y:y\in\mathfrak F_0\}$. This set has the required properties.
\end{proof}

\begin{theorem}[Rational packing]\label{f3:thm:packing}
Let $x$ be so large that the conditions of Lemma~\ref{f3:lem:reduced-cutoff} hold, $n_B\ge11$, $N\le b^{50n_B}$ and $a_*\ge4rfn_B+1$. Let $\beta_c=\one_{\mathfrak F_c}$ be the cutoffs of that lemma and $\ell$ the normalized length \eqref{f3:eq:normalized-length}. Then for all $c\in\mathcal C_X$, $s\in H$ and $y\in G_\infty$,
\[
 \sum_{c'\in\mathcal C_X}\sum_{\gamma\in\mathcal G(c,s,c')}\beta_{c'}(\gamma_\infty^{-1}y)\,\ell(\gamma_\infty^{-1}y)^{-a_*}\le2b^{12n_B^3rf}.
\]
\end{theorem}
\begin{proof}
Fix $c$, $s$ and $y$. We call a pair $(c',\gamma)$ with $\gamma\in\mathcal G(c,s,c')$ and $\gamma_\infty^{-1}y\in\mathfrak F_{c'}$ a term, and we write $y'=\gamma_\infty^{-1}y$. For a term and $0\le a\le\rho$ put
\[
 \mathsf w_a(\gamma)=\bigl(y_\tau^{-1}\gamma_\tau e_a\bigr)_{\tau\in\Phi}
 =\bigl(c_{\tau a}\,y_\tau^{-1}d_\tau^{-1}\tau(\gamma e_a)\bigr)_{\tau\in\Phi},
\]
a vector of $(\C^r)^\Phi$,
where $c_{\tau a}=N^{-1/2}t_\tau^{\rho-a}$,
so that $\mathsf w_a(\gamma)_\tau=y_\tau'^{-1}e_a$. The tuple $\mathsf w(\gamma)=(\mathsf w_a(\gamma))_{a\le\rho}$ lies in a real vector space of dimension $d_0=2rfn_B$, which we give the norm $\max_{\tau,a}\|\cdot\|$. It determines the rational vectors $\gamma e_a$.

\emph{Terms with the same frame coincide.} Let $(c',\gamma)$ and $(c'',\gamma')$ be terms with $\gamma e_a=\gamma'e_a$ for all $a\le\rho$. Then $g=\gamma^{-1}\gamma'$ fixes $e_0,\ldots,e_{\rho-1}$ and $z$. It preserves $A_\rho=\operatorname{span}\{e_a:a<\rho\}$ and induces on $A_\rho^\perp/A_\rho\cong X_0\oplus Ez$ a unitary map that fixes $z$, so $g=n\,j_X(\delta)$ with $\delta\in U(X_0)(F)$ and $n\in U(F)$, $\mathsf T(n)=1$. Both $h_c^{-1}\gamma_fh_{c'}$ and $h_c^{-1}\gamma'_fh_{c''}$ lie in $K$ with reduction $s$, so $h_{c'}^{-1}g_fh_{c''}=(h_{c'}^{-1}n_fh_{c'})\,j_X(a_{c'}^{-1}\delta a_{c''})$ lies in $K_f$. Proposition~\ref{f3:prop:bessel-level}(iii) and (ii) give $h_{c'}^{-1}n_fh_{c'}\in K_f$ and $a_{c'}^{-1}\delta a_{c''}\in K_X$. Hence $c'=c''$, and $\delta=1$ by Lemma~\ref{lem:free-level}. Thus $\gamma'=\gamma n$ with $n\in U_{c'}$, and the points $y'$ and $n_\infty^{-1}y'$ both lie in $\mathfrak F_{c'}$. This gives $n=1$.

\emph{Separation.} Let $\mathsf L\ge1$ and consider terms with $\ell(y')\le\mathsf L$. Then $\ell_1(y'_\tau)\le b^{6n_B}\mathsf L$ for every $\tau$, and Lemma~\ref{f3:lem:reduced-cutoff} gives $\|\mathsf w_a(\gamma)_\tau\|\le R_1:=b^{6n_B+2}\mathsf L$. Put $\epsilon_*=(b^{50n_B}R_1)^{-1}$, so that $NR_1\epsilon_*\le1$. Let $(c',\gamma)$ and $(c'',\gamma')$ be two such terms with $\|\mathsf w(\gamma)-\mathsf w(\gamma')\|<\epsilon_*$. The vectors $u_{\rm gr}\gamma e_a$ and $u_{\rm gr}\gamma'e_a$ lie in $\Lambda_c$, because $\gamma_f\Lambda_{c'}=\Lambda_c$ and $u_{\rm gr}e_a\in\Lambda_{c'}$. Hence $\beta_{ba}=h(\gamma e_b,\gamma'e_a-\gamma e_a)$ is an element of $\mathcal O_E$ for $a,b\le\rho$. The relations $d_\tau^*Jd_\tau=J_1$ and $y_\tau\in U(J_1)$ give
\[
 \tau(\beta_{ba})=(c_{\tau b}c_{\tau a})^{-1}\,\mathsf w_b(\gamma)_\tau^*J_1\bigl(\mathsf w_a(\gamma')_\tau-\mathsf w_a(\gamma)_\tau\bigr),
\]
and $|c_{\tau a}|^{-1}\le N^{1/2}$ since $|t_\tau|\ge1$. Therefore $|\tau(\beta_{ba})|<NR_1\epsilon_*\le1$ for every $\tau$, and the same holds at the conjugate embeddings. An algebraic integer whose conjugates all have absolute value less than one is zero, so $\beta_{ba}=0$. With $g=\gamma^{-1}\gamma'$ this says that $ge_a-e_a$ is orthogonal to $A_\rho\oplus Ez$, that is, $ge_a=e_a+\alpha_a+\xi_a$ with $\alpha_a\in A_\rho$ and $\xi_a\in X_0$. The equality $h(ge_a,ge_a)=h(e_a,e_a)$ gives $h(\xi_a,\xi_a)=0$, and $\xi_a=0$ because $X_0$ is positive definite. Write $\alpha_a=\sum_{b<\rho}\alpha_{ba}e_b$. The vector $u_{\rm gr}\alpha_a$ lies in $\Lambda_{c'}\cap(A_\rho\otimes\mathbb A_{E,f})=\bigoplus_b\widehat{\mathcal O}_Eu_{\rm gr}e_b$, so $\alpha_{ba}\in\mathcal O_E$.

Suppose some $\alpha_{ba}\ne0$ and let $b_0$ be the largest such $b$ for this $a$. Put $v_\tau=\sum_b\tau(\alpha_{ba})t_\tau^{\,b-a}e_b$. Then $\mathsf w_a(\gamma')_\tau-\mathsf w_a(\gamma)_\tau=y_\tau'^{-1}v_\tau$. Choose $s_\tau\in R_1$ with $\|s_\tau y'_\tau\|\le2\ell_1(y'_\tau)$. Then $\|s_\tau v_\tau\|\le2\ell_1(y'_\tau)\epsilon_*$, and the coefficient of $e_{b_0}$ in $s_\tau v_\tau$ is $\tau(\alpha_{b_0a})t_\tau^{\,b_0-a}$, because $s_\tau$ acts on the $e_b$ by a unitriangular matrix. With $|t_\tau|\le b^{23}$ from Section~\ref{sec:fourier-scale} this gives
\[
 |\tau(\alpha_{b_0a})|\le2b^{6n_B}\mathsf L\,b^{23\rho}\epsilon_*=2b^{23\rho-2-50n_B}<1
\]
for every $\tau$, so $\alpha_{b_0a}=0$, a contradiction. Hence $\gamma'e_a=\gamma e_a$ for all $a\le\rho$, and the two terms coincide by the first step.

\emph{Counting.} The points $\mathsf w(\gamma)$ of the terms with $\ell(y')\le\mathsf L$ lie in the ball of radius $R_1$ and have mutual distance at least $\epsilon_*$. The balls of radius $\epsilon_*/2$ around them are disjoint, so the number of these terms is at most
\[
 (1+2R_1/\epsilon_*)^{d_0}=(1+2b^{50n_B}R_1^2)^{d_0}\le\bigl(b^{62n_B+5}\mathsf L^2\bigr)^{d_0}\le\bigl(b^{6n_B^2-1}\mathsf L^2\bigr)^{d_0},
\]
by $R_1=b^{6n_B+2}\mathsf L$ and $n_B\ge11$. Every term has $\beta_{c'}(y')=1$ and $\ell(y')\ge1$. Splitting the terms according to $2^j\le\ell(y')<2^{j+1}$, $j\ge0$, we obtain
\[
 \sum_{c',\gamma}\beta_{c'}(y')\ell(y')^{-a_*}\le\sum_{j\ge0}\bigl(4b^{6n_B^2-1}\bigr)^{d_0}2^{j(2d_0-a_*)}\le2\,(4/b)^{d_0}b^{6n_B^2d_0}\le2b^{12n_B^3rf},
\]
since $a_*-2d_0\ge1$ and $6n_B^2d_0=12n_B^3rf$.
\end{proof}

\begin{lemma}[Absolute convergence from the majorant bounds]\label{f3:lem:absolute}
Let $W:G_\infty\to\C^{I_X}$ be continuous and let $\beta_c\ge0$ be measurable cutoffs with $\sum_{u\in U_c}\beta_c(u_\infty y)=1$ for all $c$ and $y$. Suppose a function $w\ge0$ and a constant $A_0$ satisfy, for all $y\in G_\infty$, $c\in\mathcal C_X$ and $s\in H$,
\begin{align*}
 \ell(y)^{3a_*}\|W(y)\|&\le w(y)\le A_0,\\
 A_0\int_{G_\infty}\beta_c(y)w(y)\,dy&\le\nu b^{400r^2f}|I_X|,\\
 \sum_{c'\in\mathcal C_X}\sum_{\gamma\in\mathcal G(c,s,c')}\beta_{c'}(\gamma_\infty^{-1}y)\,\ell(\gamma_\infty^{-1}y)^{-a_*}&\le2b^{12n_B^3rf}.
\end{align*}
Then, for $f_{ci}(g)=\one_{K_f}(h_c^{-1}g_f)\beta_c(g_\infty)W_i(g_\infty)$,
\begin{align*}
 \sum_{\gamma\in G_Y(F)}|f_{ci}(\gamma g)|&\le2A_0b^{12n_B^3rf}\qquad(g\in G_Y(\mathbb A_F)),\\
 \sum_{c'\in\mathcal C_X}\sum_{\gamma\in\mathcal G(c,s,c')}\int_{G_\infty}\beta_c(y)\beta_{c'}(\gamma_\infty^{-1}y)\|W(y)\|\,\|W(\gamma_\infty^{-1}y)\|\,dy
 &\le2\nu b^{12n_B^3rf+400r^2f}|I_X| .
\end{align*}
\end{lemma}
\begin{proof}
If no $\gamma$ satisfies $h_c^{-1}\gamma_fg_f\in K_f$, the first sum is zero. Otherwise fix such an element $\gamma_0$ and put $y_0=\gamma_{0,\infty}g_\infty$. For $\gamma\in G_Y(F)$ the condition $h_c^{-1}\gamma_fg_f\in K_f$ is equivalent to $h_c^{-1}(\gamma\gamma_0^{-1})_fh_c\in K_f$, that is, to $\gamma\gamma_0^{-1}\in\mathcal G(c,1,c)$. This set is a group, so we may sum over $\delta^{-1}=\gamma\gamma_0^{-1}$. Since $\ell\ge1$, the first hypothesis gives $\|W\|\le A_0\ell^{-a_*}$, and the third hypothesis at $s=1$ gives
\[
 \sum_{\gamma}|f_{ci}(\gamma g)|\le A_0\sum_{\delta\in\mathcal G(c,1,c)}\beta_c(\delta_\infty^{-1}y_0)\,\ell(\delta_\infty^{-1}y_0)^{-a_*}\le2A_0b^{12n_B^3rf}.
\]
For the second bound, the first hypothesis gives $\|W(y)\|\,\|W(z)\|\le w(y)A_0\ell(z)^{-a_*}$ with $z=\gamma_\infty^{-1}y$. Summing over $(c',\gamma)$ by the third hypothesis and integrating against $\beta_c(y)\,dy$ by the second hypothesis proves the claim, by Tonelli's theorem.
\end{proof}

\begin{theorem}[Bessel kernels, period and majorants]\label{hyp:bessel-period-coordinates}
Let $x$ be sufficiently large. For each $\tau\in\Phi$ let $c_\tau$ be the coefficient \eqref{f3:eq:prescribed-coefficient} of the discrete series of $G_1$ with the parameter of Section~\ref{f3:sec:stationary} at its selected unit vector of minimal compact type, $\mathfrak d_\tau$ its formal degree for the Haar measure $dy$, and $x_\tau$, $e_{0,\tau}$ the stationary point and the vector of Theorem~\ref{f3:thm:bessel-period}. Assume the classical theorems (D1), (D2) and (D3) of Section~\ref{f3:sec:real-coefficient}.
\begin{enumerate}[label=(\roman*)]
\item For every integer $A$ with $8r^2<A\le r^8$ the pairs $(c_\tau,\mathfrak d_\tau)$ satisfy the decay and idempotent conditions \eqref{f3:eq:kernel-hypotheses}.
\item For each $\tau$ we have $\langle e_{0,\tau},W_{x_\tau}(x_\tau)\rangle>0$. The normalized Bessel vector $W$ of Corollary~\ref{f3:cor:normalized-bessel} for these data and the representations $\tau_{X,\tau}$ of Section~\ref{f3:sec:real-bessel} is bounded and continuous, it satisfies $W(\gamma_\infty y)=M_\gamma W(y)$ for rational $\gamma\in R(F)$, its coordinates are orthonormal on $U_\infty\backslash G_\infty$, and $W*\bigotimes_\tau\mathfrak d_\tau c_\tau=W$.
\item The cutoffs $\beta_c=\one_{\mathfrak F_c}$ of Lemma~\ref{f3:lem:reduced-cutoff}, the function $w$ and the constant $A_0$ of Proposition~\ref{f3:prop:majorant} satisfy the three majorant bounds of Lemma~\ref{f3:lem:absolute} for the normalized length \eqref{f3:eq:normalized-length}.
\end{enumerate}
\end{theorem}
\begin{proof}
The scales of Section~\ref{sec:scales} give \eqref{f3:eq:scale-conditions} and the size conditions of Lemma~\ref{f3:lem:reduced-cutoff} and Theorem~\ref{f3:thm:packing} for large $x$. Indeed $\kappa_\tau\le b$, $a=xb$, $r\le3x^5$ and $n_B\ge\sqrt x/2$, while $L=\log b\ge x^{\varepsilon}/2$ and $f\le x^{12}$, Proposition~\ref{prop:level-N} gives $\log N\le25mL$, and $a_*=r^3f\ge4rfn_B+1$. Assertion (i) is Theorem~\ref{f3:thm:bessel-period}(i). The positivity in (ii) is Theorem~\ref{f3:thm:bessel-period}(ii), and the remaining statements of (ii) are Corollary~\ref{f3:cor:normalized-bessel} and the character identity of Section~\ref{f3:sec:real-bessel}. Proposition~\ref{det-hyp:real-det} identifies the initial coefficient kernel. Proposition~\ref{f3:prop:majorant} gives the first two bounds of (iii), with $b^{25r^2f}\le b^{400r^2f}$, and Theorem~\ref{f3:thm:packing} gives the third.
\end{proof}
Lemma~\ref{f3:lem:absolute} therefore bounds the absolute sum of each periodized cut seed uniformly and makes the sum of the integrals of absolute products in \eqref{eq:bessel-amplitude} finite. From here on $W$, $\beta_c$, $\ell$ and $\zeta$ denote the objects of Theorem~\ref{hyp:bessel-period-coordinates} and of \eqref{f3:eq:normalized-length} and \eqref{f3:eq:cut}. The coordinate statements of Sections~\ref{f3:sec:graded-frame} to~\ref{f3:sec:covolume} do not depend on (D1) to (D3). Theorem~\ref{f3:thm:graded-frame} identifies the target level with $K_f$ and the class points with $h_cK_f$, Proposition~\ref{f3:prop:bessel-level} identifies the middle projection of the integral Bessel level with $K_X$ and lifts the residue group $R_B$, and Proposition~\ref{f3:prop:covolume} computes $\nu$ and the unipotent fiber integral of $\beta_c$.

For the finite coordinates in the frame of Theorem~\ref{f3:thm:graded-frame}, put $\iota_X(a)=B_{\rm gr}^{-1}j_X(a)B_{\rm gr}$. The fit \eqref{f3:eq:fit} reads
\[
 x_f=u_{\rm gr}\,j_X(\eta_0)B_{\rm gr}q_f,\qquad q_f\in\operatorname{GL}_r(\widehat{\mathcal O}_E),\quad \operatorname{red}_M(q_f)=1,
\]
where $u_{\rm gr}$ is scalar and $\eta_0$ is central in the source unitary group. The finite coordinate map from the frame coordinates to the graded lattice coordinates is therefore
\begin{align*}
 \Psi(g_f)&=\iota_X(\eta_0)^{-1}B_{\rm gr}^{-1}x_f g_f x_f^{-1} B_{\rm gr}\iota_X(\eta_0)\\
 &=q_f g_f q_f^{-1}.
\end{align*}
In particular $\Psi$ preserves integrality, the principal kernel and the prescribed residues. For $a$ in the source unitary group, substitution into the same formula gives $\Psi(x_f^{-1}j_X(a)x_f)=\iota_X(a)$. Thus the class points in the frame coordinates corresponding to $\iota_X(\eta_0)^{-1}\iota_X(a_c)$ are $x_f^{-1}j_X(a_c\eta_0^{-1})x_f$, where $a_c$ are the source representatives. Multiplication by $\eta_0^{-1}$ permutes the definite source classes. If the restriction formula evaluates the translated source representatives, use those representatives consistently in the period map: writing $h_c'=h_cj_X(\eta_0^{-1})$, one has
\[
 (h_c')^{-1}\gamma_fh_{c'}'=j_X(\eta_0)(h_c^{-1}\gamma_f h_{c'})j_X(\eta_0)^{-1}.
\]
We use the original representatives $h_c=j_X(a_c)$ and the source values $\phi(a_c)$ throughout. In the orthonormal frame their coordinates are $x_f^{-1}j_X(a_c)x_f$. Lemma~\ref{ss:poincare-identification} uses these same representatives and source values.

\begin{lemma}[Unfolding in the class coordinates]\label{lem:bessel-unfold-blocks}
With the data of Theorem~\ref{hyp:bessel-period-coordinates}, the Poincar\'e map defined by the cut seeds has the normalized matrix blocks
\[
 (B_s)_{c,c'}=\nu^{-1}\overline{\sum_{\gamma\in\mathcal G(c,s,c')}F_\gamma(c,c')}.
\]
Changing the right cutoff to another nonnegative partition of unity for $U_{c'}$ leaves the block sum unchanged.
\end{lemma}
\begin{proof}
Write $[G_Y]=G_Y(F)\backslash G_Y(\mathbb A_F)$, and $e_{ci}$ for the coordinate vector with entry one at $(c,i)$. In the coordinates of Theorem~\ref{hyp:bessel-period-coordinates} the cut seed and its series are
\begin{align*}
 f_{ci}(g)&=\one_{K_f}(h_c^{-1}g_f)\beta_c(g_\infty) W_i(g_\infty),\\
 \mathcal P e_{ci}(g)&=\sum_{\gamma\in G_Y(F)} f_{ci}(\gamma g).
\end{align*}
Here the real argument denotes the transported coordinate. The uniform absolute bound and finite volume of $[G_Y]$ give, by Tonelli,
\[
 \int_{G_Y(\mathbb A_F)}|f_{ci}(g)|\,dg
 =\int_{[G_Y]}\sum_{\gamma\in G_Y(F)}|f_{ci}(\gamma g)|\,dg<\infty.
\]
In particular the series defines a bounded level-$K_f$ function. Group the terms by left $U_c$-cosets. The finite indicator stays fixed on each coset and $W_i(u_\infty y)=W_i(y)$ for $u\in U_c$ by rational invariance of the Bessel character. Thus the sum within the coset with representative $\gamma$ is
\[
 \one_{K_f}(h_c^{-1}\gamma_f g_f)W_i(\gamma_\infty g_\infty)
 \sum_{u\in U_c}\beta_c(u_\infty\gamma_\infty g_\infty)
 =\one_{K_f}(h_c^{-1}\gamma_f g_f)W_i(\gamma_\infty g_\infty).
\]
Right convolution with the reproducing kernel fixes each coset sum. The uniform absolute bound and integrability of the kernel justify convolution under the sum, so the series has the prescribed real type. Translation continuity of the kernel in $L^1$ gives continuity of the convolved bounded function.

For a bounded level-$K_f$ test function $z$ on $[G_Y]$, absolute integrability gives the unfolding
\begin{align*}
 \int_{[G_Y]}z(g)\mathcal P e_{ci}(g)\,dg
 &=\int_{G_Y(\mathbb A_F)} z(g)f_{ci}(g)\,dg\\
 &=\operatorname{vol}(K_f)\int_{G_Y(F\otimes\mathbb R)}z(y,h_c)\beta_c(y)W_i(y)\,dy.
\end{align*}
Fix an integral lift $k_s$ of $s$. The term indexed by $\gamma^{-1}$ of $(s\mathcal P e_{c'j})(y,h_c)$ survives precisely when
\begin{align*}
 h_{c'}^{-1}\gamma_f^{-1}h_c k_s\in K_f
 &\iff h_c^{-1}\gamma_fh_{c'}\in k_s K_f\\
 &\iff \gamma\in\mathcal G(c,s,c').
\end{align*}
Here $K_f$ is normal in the integral group at the residue places. Take $z=\overline{s\mathcal P e_{c'j}}$ in the unfolding formula. In the convention that the first argument of the inner product is conjugate-linear, we obtain
\begin{align*}
 \langle s\mathcal P e_{c'j},\mathcal P e_{ci}\rangle
 &=\operatorname{vol}(K_f)\sum_{\gamma\in\mathcal G(c,s,c')}\int_{G_Y(F\otimes\mathbb R)}
 \beta_c(y)W_i(y)\\[-2pt]
 &\hspace{35mm}\cdot\beta_{c'}(\gamma_\infty^{-1}y)\overline{W_j(\gamma_\infty^{-1}y)}\,dy\\
 &=\operatorname{vol}(K_f)\sum_{\gamma\in\mathcal G(c,s,c')}F_\gamma(c,c')_{ij}.
\end{align*}
The absolute product bound justifies the interchange. Multiply by $(\operatorname{vol}(K_f)\nu)^{-1}$ and take the conjugate to obtain the column-matrix entries in the assertion.

For the cutoff assertion, $\mathcal G(c,s,c')$ is invariant under right multiplication by $U_{c'}$. Fix representatives $\gamma$ of its right $U_{c'}$-orbits. For each such representative,
\[
 \sum_{u\in U_{c'}}\beta_{c'}(u_\infty^{-1}\gamma_\infty^{-1}y)
 \overline{W_j(u_\infty^{-1}\gamma_\infty^{-1}y)}
 =\overline{W_j(\gamma_\infty^{-1}y)}.
\]
The same partition identity holds for the replacement cutoff. Since both cutoffs are nonnegative, the corresponding identity for the absolute products also holds, with $|W_j|$ replacing $\overline{W_j}$. Tonelli gives the same finite bound for the replacement series and hence justifies the equality of block sums.
\end{proof}
Theorem~\ref{hyp:bessel-period-coordinates} gives the kernels and the three majorant bounds for this construction. The block identity and the cutoff change use the same source metric and the same finite level.

\section{The common integral seesaw}\label{sec:seesaw}
Write $X_{\mathrm{ram}}$ for the ramified subspace of the definite source in
Section~\ref{sec:ramified-source}.  The Poincar\'e map $\mathcal P$ is
the cut-series map of Section~\ref{sec:bessel-poincare}; its seeds,
quotient measures and source level are retained.  Lemma~\ref{ss:poincare-identification}
identifies it with the period map $\mathcal P_{g_0,t_{\mathcal P}}$
at its actual stationary real point and an explicitly fixed coefficient
functional.  Put
$P_s=|H|e_0s\mathcal P$.  The growing lower row is
$Y_0,\ldots,Y_m$, with $\dim Y_j=r+jt_0$; it is the boundary row of the
theta diagram defining $\Theta_\vartheta$.  On full principal
forms we use the same symbol for this row composite before restriction
to the good subspace; its restriction is the determinant map already
defined above.  The definite upper row is
$X_0,\ldots,X_m$, and $n_j=\dim X_j$.  In particular $Y_m$ has rank
$n_m-1$.  Identifying their maps includes the terminal conversion between
automorphic and algebraic forms; it does not identify their two metrics.
Fix the initial graded frame of Section~\ref{f3:sec:graded-frame}
with the standing scale $u=(a_{\rm fr}/\overline{a_{\rm fr}})^{m/2}$, where
$a_{\rm fr}=\alpha/\bar a_M$ and $a_M$ generates the chosen modulus.
Use the finite frames extending this choice throughout the growing row.
Its string
scale at length $s$ is $(a_{\rm fr}/\overline{a_{\rm fr}})^{\lfloor(s+2)/2\rfloor}$, where
$a_{\rm fr}$ is expressed in the self-dual Hom coordinates.
Thus the idele $u$ in Section~\ref{sec:chain-spaces} is this
fixed initial scale.
The displayed standard string bases in Lemma~\ref{ss:support} and
the paired inclusions in Lemma~\ref{ss:finite-evaluation} use these
same frames.  The upper vacuum is $s^{n_jn_{j+1}}V_0$, for the fixed
$s$ of Proposition~\ref{prop:cm-integral-vacuum}.

For a tame twist $\vartheta$ put $q=\operatorname{Nm}Q_\vartheta$ and
$B=M^{fn_m^2}$.  Write $\mathcal T$ for the tuples of finite translation
matrices on the $m$ upper arrows.  A tuple $t$ is admissible if
$\bar\pi_Mt_j$ is integral away from $q$ for every $j$; it is supported
at $Mq$ if its components vanish at all finite places not over $Mq$.
The operator $\mathcal G(t)$ is the tensor of the $m/2$ prescribed paired
vacua, including the unnormalized level-$N$ gluing on each pair.
For a finitely supported function $\Psi$ on $\mathcal T$, set
\[
 \mathcal G(\Psi)=\sum_t\Psi(t)\mathcal G(t),\qquad
 \mathcal U_{\vartheta,\Psi}
 =\operatorname{Res}_{Y_m}\circ
       \operatorname{Upper}_{\vartheta,\mathcal G(\Psi)}.
\]
The restriction in this formula is the original branching map divided
by $c_N=\prod_{\tau\in\Phi}\tau(\bar\pi_N)^{n_\tau}$, with
$b_\tau=n_\tau$ as in \eqref{eq:terminal-weight-conditions}.
Thus its multiplier is exactly $c_N^{-1}$ in \eqref{eq:terminal-restriction}.

\begin{theorem}[Common integral seesaw]\label{hyp:seesaw}
There is one $c_{\rm ss}\in\C^\times$, chosen before every tame twist,
and a finitely supported function $\Psi_\vartheta$ for every allowed
$\vartheta$, such that
\begin{equation}\label{ss:eq:final}
 \Theta_\vartheta\mathcal P(c_{\rm ss}^{-1}\phi)
       =\mathcal U_{\vartheta,\Psi_\vartheta}\phi
       \qquad(\phi\in X_{\mathrm{ram}}).
\end{equation}
Its support consists of admissible tuples supported at $Mq$, and its
coefficients are integral at every prime not dividing $q$.
The tensor $\mathcal G(\Psi_\vartheta)$ is invariant under the joint
action of the original upper levels, with last component equal to one.
For the trivial twist it satisfies
\begin{equation}\label{ss:eq:coefficient-bound}
 \sum_t|\sigma\Psi_1(t)|\le B^{3m}
                  =M^{3fmn_m^2}
       \qquad(\sigma\in\operatorname{Aut}(\C)).
\end{equation}
The chosen-place covariance of this identity is exact: if $s\in H$ and
$k_j(s)=\operatorname{diag}(k_0(s),1_{jt_0})$ is a coherent integral
lift on the growing row, then
\[
 \Theta_\vartheta(sz)=R(k_m(s))\Theta_\vartheta z.
\]
Consequently the same $c_{\rm ss}$ applies to every $P_s$.
\end{theorem}
\begin{proof}
The supporting construction below produces the actual cut tensor
$V_\vartheta$, a constant $c_0$ independent of $\vartheta$, and one
constant $C$ independent also of the cut representatives, with
\[
 \Theta_\vartheta\mathcal P\phi
  =c_0\operatorname{Res}_{Y_m}
           \operatorname{Upper}_{\vartheta,V_\vartheta}\phi,
 \qquad
 V_\vartheta=C\sum_ta_\vartheta(t)\mathcal G(t).
\]
Here $B^{2m}a_\vartheta(t)$ is integral away from $q$, and
$\sum_t|\sigma a_1(t)|\le B^m$.  These are the conclusions of
Lemmas~\ref{ss:finite-assembly} and~\ref{ss:global-descent};
Lemma~\ref{ss:cut-invariance} gives the joint invariance.
Put $d=B^{2m}$.  If $c_0C\ne0$, take
$c_{\rm ss}=c_0C/d$ and initially $\Psi_\vartheta=da_\vartheta$.
If $c_0C=0$, the displayed identities make the lower composite zero
on $X_{\mathrm{ram}}$; take $c_{\rm ss}=1$ and
$\Psi_\vartheta=0$.  This is the allowed zero-datum branch.
It asserts no positive rank for the Poincar\'e image.

Every admissible translation can be truncated outside $Mq$ without
altering its glued vacuum.  The discarded component is integral and
fixes the corrected finite vacuum; its support is disjoint from that
of the retained component, so their Heisenberg phase is one.  Push the
coefficients forward under this truncation.  Grouping finite sums
preserves integrality and cannot increase their conjugate absolute
sum.  This proves the support assertion and
$dB^m=B^{3m}$.  Scalar multiplication preserves joint invariance,
and linearity proves \eqref{ss:eq:final}.

At a chosen split place, the lower finite datum is exactly the
indicator of the integral inclusion $i_j:Y_j\hookrightarrow Y_{j+1}$
modulo $\pi_MQ_\vartheta$, in the integral matrix lattice.  The
coherent lifts satisfy $k_{j+1}(s)i_j=i_jk_j(s)$ and
$\det k_{j+1}(s)=\det k_j(s)$.  In the full signed pair action the
two determinant characters have the same tame part; their other
finite splitting factors are one on these integral units.  Hence
their quotient is one.  The inclusion indicator and all remaining
vacua are fixed.  In the convergent theta integral, substitution
$g=vk_j(s)$ gives
$R(k_{j+1}(s))L_{j,\vartheta}=L_{j,\vartheta}R(k_j(s))$ with
the same source index on both sides.  Iteration and terminal algebraic
conversion prove covariance.  Applying the fixed finite sum
$|H|e_0s$ introduces no new choice of scalar.
\end{proof}

The proof uses ramification precisely to eliminate splitting lattices
at the auxiliary primes of $N$, as explained in Lemma~\ref{ss:support}.
It therefore does not assert \eqref{ss:eq:final} on the whole
unramified definite source.  The support restriction at $Mq$ concerns
the translation labels; the fixed level-$N$ poles remain inside
$\mathcal G$.

\begingroup
\subsection{Finite cuts and proof of the common seesaw}
\label{ss:section}
\begingroup

\subsubsection{The common model and absolute convergence}
Let $G_j=U(Y_j)(\mathbb A)$, $A_j$ its standard finite lattice
stabilizer, and $J_{j,\vartheta}\subset A_j$ the lower level.  The
finite Haar gives $A_j$ volume one.  Set
$I_{j,\vartheta}=[A_j:J_{j,\vartheta}]$.  If $F_{j,\vartheta}$ is
the prescribed joint harmonic tensored with its inclusion-point
datum, write
\[
 K_{j,\vartheta}(g,h)
       =\mathcal T_j(\omega_j(g,h)F_{j,\vartheta}),\qquad
 L_{j,\vartheta}y(h)=I_{j,\vartheta}
             \int_{[G_j]}K_{j,\vartheta}(g,h)y(g)\,dg.
\]
The full pair character is the rank twist of the original chain
character at stage $j+1$.  A swapped kernel uses the same functional
and the action $(h,g)\mapsto\omega_j(g,h)$.

We use the vacuum-profile completion in Lemma~\ref{c9:local-moments}.
An element of this space has a reproducing representation
$F=\int c_F(z)\rho(z)v_0\,dz$ with
$\int|c_F(z)|dz\le C\|F\|_{\mathrm{vp}}$.  The symbol $v_0$ here
includes the finite compact vacuum and real Gaussian.  This is a
normed completion of the common oscillator model, with its fixed
Heisenberg and theta phases; no new normalization of a theta
functional is made.

\begin{lemma}[Rapid decay of all intermediate types]\label{ss:rapid}
Every bounded continuous automorphic form reproduced by the actual
type kernel on $Y_j$, and every form of its conjugate type, is
cuspidal and rapidly decreasing.  If $H_j(g)$ is the reciprocal
of the first minimum of its hermitian lattice, cut off below by one,
then for each integer $a\ge0$ it satisfies
$|y(g)|H_j(g)^a\le C_{a,y}$.  At a fixed finite level the constant
is a fixed multiple of $\|y\|_\infty$, and that level's space
of bounded forms of the type is finite dimensional.
\end{lemma}
\begin{proof}
Use the actual doubled parameter on the boundary node $(0,j)$ of
the growing grid, including its prescribed central stem and its
inserted blocks of length $t_0$.  Lemma~\ref{c9:grid-matching}
checks the signed correspondence and the large-gap bound for
these parameters at every stage and for their conjugates.
Lemmas~\ref{c9:minimal-kernel}, \ref{c9:local-projectors}
and~\ref{c9:local-moments} give a self-adjoint convolution
idempotent $e_j$, a compact smooth reproducer $\alpha_j$, and
\[
 e_j*e_j=e_j,\quad \alpha_j*e_j=e_j,\qquad
 \int|e_j(g)|\ell(g)\,dg<\infty,
 \quad \ell(g)=\prod_{\tau}\|g_\tau\|_{\mathrm{op}}.
\]
The same properties hold for $\bar e_j$. The coefficient is that
of the actual discrete series and selected highest line, including
its determinant shift.

Here is the radical exclusion.  For a nonzero isotropic subspace
$A$ at each real place, let $N$ fix $A$ pointwise and act trivially
on $A^\perp/A$.  Right convolution $T$ by $e_j$ is a bounded
idempotent on bounded continuous functions.  Let $V$ be its fixed
space among functions left invariant under $N$.  Choose a matrix
whose columns span $A$ at one place and put
$h(x)=\log\|x^{-1}A\|$.  If $a$ scales $A$ by $c>1$ and acts
trivially on the orthogonal quotient, then
\[
 h(ax)=h(x)-\log c,\qquad
 |h(xg)-h(x)|\le\log\|g\|\le\ell(g).
\]
Such a dilation can be made uniformly small in every conjugate
frame: if $P$ is the Euclidean projection to $x^{-1}A$ and $J$
is the sign matrix, then
$b_x=cP+c^{-1}JPJ+(1-P-JPJ)$ is unitary, since $PJP=0$, and
$xb_xx^{-1}$ has the required action on $A$.
Thus left translation $U\phi(x)=\phi(ax)$ on $V$ satisfies
$\|1-U\|\le1/2$ for sufficiently small $c-1$, by $L^1$
translation continuity of $e_j$ and $\phi(ax)=\phi(xb_x)$.

Let $L=\int|e_j|\ell$ and choose an integer
$n>\pi L/|\log c|$.  On $V$ the operator
$S\phi=T(\exp(-i\pi h/(n\log c))\phi)$ satisfies
$US=e^{i\pi/n}SU$, whence $US^n=-S^nU$.  An operator $X$
with $UX=-XU$ satisfies
$2X=(1-U)X+X(1-U)$, and hence $X=0$; therefore $S^n=0$.
On the other hand, $S\phi=0$ and $T\phi=\phi$ imply
$\|\phi\|_\infty\le\pi L(n|\log c|)^{-1}\|\phi\|_\infty$.
Thus $S$ is injective and $V=0$.  Taking the mean of an
automorphic $y$ along a rational unipotent radical gives a bounded
left $N$-invariant function reproduced by $e_j$.  Its quotient
is compact, since its successive additive quotients are adelic
vector spaces modulo rational vectors.  Boundedness and $e_j\in L^1$
justify commuting this mean with $T$.  The mean consequently
vanishes.  This proves cuspidality without assuming it initially.

We give the lattice estimate needed for rapid decay.  For a fixed
field and rank $n$ there is $\kappa\ge1$ such that a pointed
unimodular hermitian lattice of first minimum $\lambda$ satisfies
\begin{equation}\label{ss:eq:small-radical}
 \lambda<\bigl(\delta/(M_1\kappa^2)\bigr)^n
 \quad\Longrightarrow\quad
 N_A(\mathbb A)\subset N_A(E)Z_\delta K(M_1)
\end{equation}
for some nonzero rational isotropic $A$; $Z_\delta$ is the real
matrix ball of radius $\delta\le1$.  To see this, Minkowski's
second theorem supplies independent lattice vectors of ordered
lengths $a_0,\ldots,a_{n-1}$ with $\prod a_i\le\kappa^n$.
A nonzero short vector pairs nontrivially with one of them, so
$1\le\lambda a_{n-1}$.  For
$\eta=\delta/(M_1\kappa^2)$ this gives
$\prod_{i<n-1}a_i<(\eta\kappa)^n$.  Pairing the factors from
the two ends gives an $i$ with
$a_i\le a_{n-2-i}$ and $a_i a_{n-2-i}<\eta\kappa$.
The first $i+1$ vectors span an isotropic $A$ and the first
$n-i-1$ span $A^\perp$: their pairings are algebraic integers
of absolute value less than one at every embedding, hence zero.

Write these column matrices as $X,Y$, their length bounds as
$x\le y$, and choose rational $E,B_1$ with
$YE+2M_1B_1X^*J=1$.  The radical is parametrized by
\[
 R_J(T)=1+2(T-T^*-T^*JT)J,
 \qquad T=PX^*,\quad X^*JP=X^*JX=0.
\]
After multiplication by a rational radical point, its remaining
parameter has the form
$M_1(Y(c-\lfloor c\rfloor)-X(d-\lfloor d\rfloor))X^*$.
This follows by expanding the displayed splitting and the identity
\[
 R_J(wX^*)R_J(zX^*)
  =R_J((w+z-Xw^*Jz)X^*).
\]
For explicit parameters one may take
$c=E(u-1-X(M_1B_1)^*Ju)B_1$ and
$d=-(Y\lfloor c\rfloor M_1)^*JYc$; substitution uses
$uX=X$ and $u|_{A^\perp/A}=1$.
Adelic additive reduction chooses the remainders finite-integral
and bounded by a field constant $B_E$ at every real place.
Choose $\kappa\ge12n^6B_E+1$.  The residual $T$ has
$\|T\|\le2n^6B_Exy\le\delta/(6M_1)$, so
$\|R_J(M_1T)-1\|\le4M_1\|T\|+2M_1^2\|T\|^2\le\delta$.
It is congruent to one modulo $M_1$ at finite places.  This
proves \eqref{ss:eq:small-radical}.

Fix $M_1$ with $K(M_1)$ in the level of $y$.
The compact reproducing function $\alpha_j$ implies the following
oscillation bound for each integer $b$: for some $\delta_0>0$,
\[
 |y(gv)|\le C\ell(v)^{2b}\ (v\in G_\infty),\quad
 \|u-1\|\le\delta_0
 \quad\Longrightarrow\quad |y(gu)-y(g)|\le C/2.
\]
Indeed use $y=R(\alpha_j)y$, the boundedness of $\ell$ on a
compact neighborhood of $\operatorname{supp}\alpha_j$, and its
$L^1$ translation continuity.  If \eqref{ss:eq:small-radical}
holds at $g$, the zero radical mean and finite level invariance
give this oscillation bound at $gz$ whenever
$\delta\ell(z)^2\le\delta_0$.  Put
$C_* =\sup_z|y(gz)|/\ell(z)^{2b}$.  On the complementary region
the same quotient is at most
$(\delta/\delta_0)^b\|y\|_\infty$.  Thus
$C_*\le\max(C_*/2,(\delta/\delta_0)^b\|y\|_\infty)$.
Take $\delta^n=2(M_1\kappa^2)^n/H_j(g)$ and $b=na$.
When $\delta\le1$ this proves the asserted rapid bound; when
$\delta>1$ boundedness suffices.  Conjugating the kernels proves
the assertion for conjugate types too.

For the last assertion, the compact reproducing function makes
the supremum-norm unit ball of the fixed-level type space
equicontinuous on every compact subset of the automorphic
quotient.  Mahler compactness makes every bounded-height region
compact at that level.  The uniform rapid bound makes the whole
unit ball uniformly small outside such a region.  Arzel\`a--Ascoli
on the compact region, followed by this tail bound, therefore
makes the unit ball totally bounded in the supremum norm.
The type and automorphic conditions are closed under uniform
limits, so that unit ball is compact.  A normed vector space
with compact unit ball is finite dimensional.
\end{proof}

\begin{lemma}[Theta continuity and polynomial growth]\label{ss:theta-growth}
The original theta functional is continuous in the vacuum-profile
norm.  For each fixed kernel there are $C,A$ with
\[
 |\mathcal T(\omega(g,h)F)|
   \le C\|F\|_{\mathrm{vp}}H_j(g)^AH_{j+1}(h)^A.
\]
The constants need not be uniform in the tame twist.
\end{lemma}
\begin{proof}
In rational Schr\"odinger coordinates the Gaussian and finite
vacuum are Schwartz--Bruhat.  The periodization of their absolute
value is uniformly bounded on the compact additive adelic quotient:
finite support leaves finitely many lattice classes and real rapid
decay makes the remaining lattice sum locally uniformly convergent.
A Heisenberg modulation has absolute value one; translation merely
translates this periodization.  Thus
$\sup_z|\mathcal T(\rho(z)v_0)|<\infty$.
The reproducing integral and Tonelli prove continuity, with the
original fixed theta phase, on the completion.

We recall the height reduction used for the operator bound.  Vectors
of length less than one in a unimodular hermitian lattice span an
isotropic subspace, by the integral pairing argument in the preceding
proof.  A real unitary dilation, formed from its Euclidean projection
and its $J$-image, doubles this subspace and shrinks its complement
by at most two.  Moving the frame in the inverse direction makes
the new height at most $\max(H/2,2)$.  Iteration and Mahler
compactness therefore give
$\gamma g=z(y_1,1)\cdots(y_k,1)$, where $z$ is in a fixed
compact set, $\|y_{i,\tau}\|\le2$ and $2^k\le H_j(g)$.
Strong continuity and the uniform boundedness principle bound
operator norms on these two compact sets.  Choosing $A$ with
their bounds at most $2^A$ gives
$\|\omega(\gamma g,1)\|\le2^AH_j(g)^A$.
Apply the same reduction on the other group.  Rational invariance
of $\mathcal T$ removes the two rational factors, and continuity
of $\mathcal T$ proves the estimate.
\end{proof}

\begin{lemma}[Continuity of the theta integral against a form]
\label{ss:theta-pairing-continuity}
For a rapidly decreasing source form $y$ and fixed target point
$h$, the functional
\[
 F\longmapsto \int_{[G_j]}
       \mathcal T(\omega(g,h)F)y(g)\,dg
\]
is continuous in the vacuum-profile norm.  For the same exponent
$A$ as in Lemma~\ref{ss:theta-growth} it is bounded in absolute
value by $C_yH_{j+1}(h)^A\|F\|_{\mathrm{vp}}$.
Its integrand, in absolute value, is bounded by the same
expression up to a fixed quotient-volume factor.  Pairing also
with a rapidly decreasing target form gives a continuous
functional of $F$ on the product quotient.
\end{lemma}
\begin{proof}
Rapid decay gives $|y(g)|H_j(g)^A\le C'_y$.  Multiply this
by the estimate in Lemma~\ref{ss:theta-growth} and integrate
over the finite-volume source quotient.  This proves both
absolute convergence and the displayed norm bound.  The same
estimate after multiplication by
$|z(h)|H_{j+1}(h)^A\le C'_z$ proves the product assertion.
It also gives continuity of the lift in $h$: move the target
point into $F$ and use strong continuity of the oscillator
action and the continuous functional at a fixed target point.
\end{proof}

\begin{lemma}[The exact integral transpose]\label{ss:absolute-transpose}
For a form $y$ of the source type and a form $z$ of the conjugate
target type, the two theta integrals and their bilinear pairing
converge absolutely, and
\[
 \int_{[G_{j+1}]}z(h)L_{j,\vartheta}y(h)\,dh
       =\int_{[G_j]}D_{j,\vartheta}z(g)y(g)\,dg,
 \qquad
 D_{j,\vartheta}z(g)=I_{j,\vartheta}
       \int_{[G_{j+1}]}K_{j,\vartheta}(g,h)z(h)\,dh.
\]
Both maps use the source index $I_{j,\vartheta}$.
\end{lemma}
\begin{proof}
Lemma~\ref{ss:rapid} makes both forms rapidly decreasing, so
Lemma~\ref{ss:theta-pairing-continuity} gives pointwise and product
absolute convergence. Fubini gives the equality with the displayed
common source index.
The local projector identities of Lemma~\ref{c9:local-projectors}
and their bounded action in Lemma~\ref{c9:local-moments} identify
these integral maps with the actual lower lift and swapped lift:
insert the reproducing source convolution and move its variable
from the form into the datum.  Lemma~\ref{ss:theta-pairing-continuity}
and the integrable operator-norm moments of
Lemma~\ref{c9:local-moments} justify this interchange, and the
commuting partner projector then reproduces the resulting lift.
The finite datum is fixed by a product of open compact groups;
thus the lift has one fixed target level.  It is continuous by
the preceding lemma and is automorphic by rational invariance.

To verify boundedness, let $F$ denote this continuous target
function and $e$ its target type kernel.  We have proved
$R(e)F=F$, with the convolution absolutely convergent at every
point.  Set $F_T=1_{\{|F|\le T\}}F$.  The functions
$R(e)F_T$ are bounded and continuous, have the same finite
level, and are fixed by $R(e)$; these facts follow from
$e\in L^1$, translation continuity in $L^1$, and idempotence.
They belong to the finite-dimensional space proved in
Lemma~\ref{ss:rapid}.  Dominated convergence in the absolutely
convergent convolution gives $R(e)F_T\to F$ pointwise.
A finite-dimensional subspace of the space of functions,
with its product topology, is closed, so $F$ belongs to this
bounded type space.  This argument also applies to the swapped
lift and hence makes Lemma~\ref{ss:rapid} applicable at every
successive stage.
The swapped integrand is identical, without an additional conjugate
or separately chosen scalar.  For the Hermitian pairing the
adjoint is $z\mapsto\overline{D_{j,\vartheta}(\bar z)}$.
\end{proof}

\subsubsection{One Bessel step and its Fourier coefficients}
Use the fixed rational grading of $Y_j$ into its definite part and
a string of length $s_j=(m-1-j)_+$, whose weights are
$s_j-1,s_j-3,\ldots,1-s_j$.  Gram matrices pair reversed indices.
The terminal grading of $Y_m$ has no string and definite part
$Y_m$ itself.  Between consecutive gradings let $T_j$ be the
prescribed degree $-1$ string map, zero on the definite part and
last string vector.  Its nonzero entries give
\begin{equation}\label{ss:eq:string-moments}
 T_j^\dagger T_j=\mathsf e_j,
 \qquad T_jT_j^\dagger=\mathsf e_{j+1},
\end{equation}
where the shift entries are the original $c,-Nc,-Nc^2$.
They follow by multiplying the unique nonzero entry in each
string column.  At a string of length zero the identities read zero.
The Bessel subgroup $R_j$ is the unitary group of the definite
part extended by the upper grading unipotent group.  Its quotient
$[R_j]$ is compact: the Levi is definite and the radical has
successive additive adelic quotients modulo rational points.
Its generic character on elements raising weights by at least two is
$\psi_j(u)=\psi_E((\jmath/2)\operatorname{tr}(T_j^\dagger T_ju))$,
with the original $\bar\jmath=-\jmath$.

For a target grading $d$, let $C_d(F,w)$ be the probability mean
of $\mathcal T(\rho(w+u)F)$, with its Heisenberg phase, over the
positive-degree hom coordinates $d(b)>h(a)$ modulo rational
coordinates.  Equivalently it is the theta constant term of
$\rho(w)F$.  It is indexed by
$w\in\operatorname{Hom}(Y,Y')(E)/\operatorname{Hom}^{\ge0}_d(E)$.

\begin{lemma}[Absolute constant-term expansion]\label{ss:absolute-Fourier}
For every vector in the vacuum-profile space,
\[
 \mathcal T(F)=\sum_{[w]}C_d(F,w),\qquad
 \sum_{[w]}|C_d(F,w)|\le A_d\|F\|_{\mathrm{vp}}.
\]
The commutator character in this expansion is the full pairing,
the square of the half-form bicharacter.
\end{lemma}
\begin{proof}
The positive-degree coordinates are isotropic, since the Gram
matrix pairs only opposite degrees.  Their rational dual is exactly
the quotient of rational maps by the nonnegative-degree maps; the
reversed Gram basis gives this identification without an index.
The coefficients are therefore the Fourier coefficients on the
compact additive quotient, with the full commutator character.
For a Heisenberg translate of the vacuum their absolute sum is
bounded by the same uniformly bounded Schwartz periodization used
in Lemma~\ref{ss:theta-growth}, now grouped into slices in these
coordinates.  The reproducing integral and Tonelli give the
displayed uniform $\ell^1$ bound.  Fourier inversion for
Schwartz--Bruhat vectors is absolute.  Density and the bound extend
it to the vacuum-profile completion.  Translation of the compact
mean also gives the exact phase identity
$C_d(F,w')=\beta(w,w')C_d(F,w)$ whenever $w-w'$ has positive
degree, where $\rho(v)\rho(w)=\beta(v,w)\rho(v+w)$.
\end{proof}

\begin{lemma}[The surviving orbit and one-step unfolding]\label{ss:bessel-step}
Let $W$ be continuous, rational Bessel invariant, and satisfy
$W(ur)=\psi_j(u)W(r)$ on the indicated unipotent subgroup.  Put
\[
 W'(h)=\int_{[R_j]}W(r)C_{h'}(\omega(r,h)F,T_j)\,dr.
\]
For a conjugate target form $z$ one has the absolutely convergent
identity
\begin{equation}\label{ss:eq:one-step}
 \int_{[R_j]}W(r)\int_{[G_{j+1}]}
          \mathcal T(\omega(r,h)F)z(h)\,dh\,dr
       =\int_{R_{j+1}(E)\backslash G_{j+1}}W'(h)z(h)\,dh.
\end{equation}
There is no scalar or index in this identity.  The resulting $W'$
has the Bessel equivariance of the next grading.
\end{lemma}
\begin{proof}
We describe the orbit calculation to fix its multiplicity.  With
the source grading denoted by $h$, call a rational map $w$
agreeing when
$w_{ba}=T_{ba}$ for $h(a)>0$ and $h'(b)<h(a)$.
If $u-1$ raises weights by at least two and $w(u-1)$ has positive
degree, the integrand of its constant term acquires the phase
\begin{equation}\label{ss:eq:survival-phase}
 \beta(Tu,T)/\beta(wu,w).
\end{equation}
The numerator is the generic character by
\eqref{ss:eq:string-moments}; determinant twists are trivial on
these unipotents.  Call $w$ surviving if every such phase is one.

The needed moment test is elementary.  For a vector $v$ and source
index $k$, suppose
\[
\begin{aligned}
 v_a&=0 &&\text{for }h(a)<\max(1,2+h(k)),\\
 (wv)_b&=0 &&\text{for }d(b)\le\max(h(k),-1),\\
 w_{b,k^\vee}v_a&=0 &&\text{for }d(b)+h(a)\le0.
\end{aligned}
\]
Choose $x_t$ supported at $k^\vee$, with entry
$\overline{\jmath^{-1}(J^{-1})_{k,k^\vee}t}$, and set
$u_t=1+vx_t^*J-x_tv^*J-\tfrac12(x_t^*Jx_t)vv^*J$.
The support conditions give $v^*Jv=v^*Jx_t=0$ and verify that
$u_t$ is unitary and is an allowed unipotent in
\eqref{ss:eq:survival-phase}.  For a map $y$, direct expansion
of $\operatorname{tr}(J^{-1}y^*J'yu_t)$ gives its original trace
plus $A-\bar A-\tfrac12(x_t^*Jx_t)(v^*y^*J'yv)$, where
$A=x_t^*y^*J'yv$.  The first and last terms are hermitian and
disappear under the trace character multiplied by $\jmath/2$.
Thus the phase is $\psi_E(\jmath A)$.  Nondegeneracy of the
adelic additive character proves
\begin{equation}\label{ss:eq:moment-test}
 (T^\dagger Tv)_k=(w^\dagger wv)_k
\end{equation}
for every surviving $w$.

For $d=0$, apply this test to the last nonzero coordinate of a
vector in the positive string killed by $w$, using the next string
index for $k$.  The left side is that coordinate times one of
$c,-Nc,-Nc^2$, while the right side is zero.  Thus $w$ is injective
on the positive string.  Applying the test to two positive string
coordinates shows that its Gram matrix there equals that of $T$.
Rational Witt extension consequently makes $w$ agree with $T$ by
a target unitary transformation.  For an agreeing survivor with
$d=h'$, induction on the target row weight removes every
negative-degree entry of $w-T$: for a putative entry $(b,a)$
with $h'(b)<h(a)\le0$, choose the positive source index $i$
mapping under $T$ to $b^\vee$ and apply
\eqref{ss:eq:moment-test} with $v=e_i,k=a^\vee$.
Lower rows are already settled; all other contributions vanish
by agreement.  The nonzero string coefficient cancels, giving
$w_{ba}=T_{ba}$.  Finally the target transforms preserving
agreement are exactly $R_{j+1}$: descending through its string
columns, the same nonzero coefficient forces the entries of
$\delta-1$ to have the defining Bessel zeros.  The definite
block remains unrestricted.  Thus surviving blocks occur with
the single coset multiplicity
$R_{j+1}(E)\backslash G_{j+1}(E)$.

The agreeing Fourier sum is the same for $d=0$ and $d=h'$.
Indeed average the translated theta function against the character
of $T$ on the coordinates $h(a)>\max(0,h'(b))$.
Commuting these translations with a rational $w$ multiplies the
coefficient by $\psi_E(\jmath\operatorname{tr}(yw))$.
Character orthogonality keeps exactly the agreeing entries, for
either grading.  Lemma~\ref{ss:absolute-Fourier} justifies the
averaging, so this argument requires no nesting of the two
positive-coordinate subspaces.

For clarity, the cancellation of a nonsurviving orbit does not
assume its stabilizer is normalized by the testing unipotent.
If an integrable left $\Gamma$-invariant function $F$ on a group
satisfies $F(ug)=zF(g)$ with $|z|=1,z\ne1$, form the closed
subgroup $H$ preserving
$D(s,t)=|F(sut)-zF(st)|$ under left translation of $s$.
It contains $\Gamma$ and $u$, and $F(sut)=zF(st)$ for $s\in H$.
A Bruhat cutoff for $H\backslash G$ and cutoffs for the discrete
$\Gamma$ actions disintegrate the absolutely convergent integral
through $\Gamma\backslash H$.  Right translation by $u$ on this
inner quotient scales Haar by a positive number $a$, whereas the
function scales by $z$; therefore $(a-z)I=0$ and $I=0$.
The cutoff formula follows by inserting
$\int_H\beta(s^{-1}x)ds=1$ and
$\sum_{\gamma\in\Gamma}a_H(\gamma s)=1$; Tonelli first applies
to $|F|$.  No invariant measure on $H\backslash G$ is required.

Expand first at $d=0$, unfold each rational Bessel orbit and
discard the nonsurvivors by this cancellation.  Pass each agreeing
block to $d=h'$ by the preceding character average; the moment
test leaves exactly the class of $T$.  This proves
$\int_{[R_j]}W(r)\mathcal T(\omega(r,h)F)dr
=\sum_{R_{j+1}(E)\backslash G_{j+1}(E)}W'(\gamma h)$.
Absolute summability holds uniformly on compact Bessel
representatives by Lemma~\ref{ss:absolute-Fourier}.  Rational
height reduction as in Lemma~\ref{ss:theta-growth} bounds this
absolute sum by a power of $H_{j+1}(h)$.  Multiplication by the
rapid $z$ makes it bounded on the finite-measure target quotient.
Tonelli and Fubini now give \eqref{ss:eq:one-step}.
Changing the target by a next unipotent gives the phase
$\beta(u'T,T)=\psi_E((\jmath/2)\operatorname{tr}(TT^\dagger u'))$;
\eqref{ss:eq:string-moments} identifies it with the next generic
character.  Rational invariance and continuity follow directly
from the compact mean.  This proves the last assertion.
\end{proof}

\subsubsection{The evaluated tensor and its finite arithmetic}
For a consecutive pair starting with odd string length, form
$Y^-\oplus Y''$ and stack the string maps as
$S=(T^\dagger,T')^{\mathsf T}$.  Removing positive weights and
then the isotropic halves of the remaining hyperbolic planes gives
the prescribed rational splitting into $X^-\oplus X''$.
For the last pair the last string line supplies the additional
definite vector $z/\pi_N$, of norm one.  Its endpoint embedding
fixes this line.  Let $Z$ be the corresponding zero-term map and
$f\boxtimes_a f'$ the fixed arrow-product coordinate map.  Define
the finite evaluator to be the finite component of
\begin{equation}\label{ss:eq:evaluator}
                  Z\rho(S)(f\boxtimes_a f').
\end{equation}
This definition retains the semicharacter-corrected finite
Heisenberg operator and the adapted vacuum used in the common
model.  For finite outer points $y=(y_0,\ldots,y_m)$, $y_m=1$,
let $v_\vartheta(y)$ be the tensor of these $m/2$ evaluations of
the moved lower data.

\begin{lemma}[Finite evaluation in the actual lattice]\label{ss:finite-evaluation}
One scalar $C$, chosen before every twist and every outer tuple
integral away from $q$, gives a finite expansion
\begin{equation}\label{ss:eq:finite-expansion}
 v_\vartheta(y)=C\sum_t a_{\vartheta,y}(t)\mathcal G(t).
\end{equation}
The translations are admissible,
$B^{2m}a_{\vartheta,y}(t)$ is integral away from $q$, and for the
trivial twist
$\sum_t|\sigma a_{1,y}(t)|\le1$ for every complex automorphism.
\end{lemma}
\begin{proof}
Write $\beta=\pi_M$, $R=\widehat{\mathcal O}_E$, and let $T_x$
denote the corrected finite Heisenberg action.  A residue inclusion
indicator on a lower Hom space of rank $e_j=(\dim Y_j)(\dim Y_{j+1})$
has the exact Fourier expansion
\begin{equation}\label{ss:eq:residue-expansion}
 \Phi_{j,\vartheta}
  =\frac1{J_j}\sum_D\psi_{\mathfrak m}(-i_j\cdot D)T_{t_D}v_j,
 \quad J_j=(M^fq)^{e_j},\quad
 t_D=\overline{1_{\operatorname{supp}\mathfrak m}
                       a_{\mathfrak m}^{-1}\widetilde D},
 \quad\mathfrak m=(\beta)Q_\vartheta.
\end{equation}
The perfect pairing includes the fixed different factor.  For an
integral matrix $X$, character orthogonality makes the sum equal
to $J_j$ exactly when $X=i_j$ modulo $\mathfrak m$, and to zero
otherwise.  Thus $\bar\beta t_D$ is integral away from $q$,
and the coefficients have denominator $M^{fe_j}$ there and
conjugate absolute sum one.

For the outer action use the finite vacuum formula
\[
 \omega(g)T_xv=
  \frac{\Delta(g)}{I_g}
      \sum_{u\in L/(L\cap g^{-1}L)}\zeta_{g,x,u}T_{g(x+u)}v,
 \qquad I_g=[L:L\cap g^{-1}L],\quad |\Delta(g)|^2=I_g.
\]
All $\zeta$ are roots of unity, with the prescribed quadratic
correction.  If $g$ is integral away from $q$, $I_g$ has prime
factors only over $q$ and its determinant-character multipliers
are units elsewhere.  For the latter assertion, a power of any
idele which is a unit at a given prime is a principal idele
times a compact unit.  Its algebraic character value is a product
of units at that prime, while the compact factor is of finite
order.  For $q=1$ this action has one term and a finite-order
multiplier.  Thus the same denominator and the absolute-sum
bound survive the outer action.  The arrow product sends two
translation matrices to $-\eta\bar t_1^{\mathsf T}$ on the
source block and $t_2$ on the target block, for the fixed finite
unit $\eta\bar\eta=-1$.  Their row denominators are respectively
$\beta$ and $\bar\beta$.

We verify the integral lattice needed by \eqref{ss:eq:evaluator}.
Put $\pi=\pi_N$, let $P$ be its selected split places, and let
$j_P$ be their characteristic idempotent.  Set
$a=\alpha/\bar c$ and $s=\bar\eta\bar\alpha/\alpha$, where
$\alpha$ is the self-dual Hom-coordinate idele and $c$ is the
chosen-place idele with the valuations of $\beta$, equal to one
off the chosen places.  Then $s\bar s=-1$, and the row scales
obey $su_{2i}=\bar\eta\delta_Mu_{2i+2}$, with
$\delta_M=c/\bar c$.  In an odd row the two relevant basis
vectors are $e/\bar\pi+uz/N$ and $uz$; hence
$(x_{A_0},x_e;uhz)$ is integral exactly when
$x_{A_0},\bar\pi x_e,h-\pi^{-1}x_e$ are integral.

Let $A,C$ be the reduced definite index sets, with last vectors
$e,e''$, and $D$ the middle definite index set.  On $A\oplus C$
put
\[
 \rho=e+\bar\eta\bar j_Pe'',\quad
 A_0=j_P(\pi-1)+\bar j_P(\bar\pi^{-1}-1),\quad
 \gamma=1+A_0\rho\rho^*,\quad
 U_0=(\operatorname{diag}(\kappa)\gamma)\otimes1_D.
\]
The diagonal $\kappa$ is one except at the final $e''$, where
it is $\delta_M$.  Since $\rho^*\rho=1$ and $1+A_0$ has norm
one, $U_0$ is unitary.  Its distinguished blocks at $P$ and
$\bar P$ are
\[
 \begin{pmatrix}\pi&\eta(\pi-1)\\0&1\end{pmatrix},\qquad
 \begin{pmatrix}\bar\pi^{-1}&0\\
        \bar\eta(\bar\pi^{-1}-1)&1\end{pmatrix}.
\]
For $x_b=\gamma e_b$ set
$c_e=A_0\pi^{-1}\bar j_P$,
$c_{e''}=A_0\pi^{-1}\eta j_P$, and $c_b=0$ otherwise.
The two row tests
$c_b-\pi^{-1}(x_b)_e$ and
$\bar\eta c_b-\pi^{-1}(x_b)_{e''}$ are integral: their column
values are $(-1,0),(0,-1)$ at $P$ and
$(-\pi^{-1},0),(0,-\pi^{-1})$ at $\bar P$.

If $i,k$ are respectively the reduced and isotropic inclusion
matrices in the fixed splitting, this constructs an integral
matrix $B_L$ with
\begin{equation}\label{ss:eq:integral-inclusion}
 B_L=iU_0+kH,\quad i^*i=1,\quad i^*k=k^*k=0,
 \quad H\text{ supported above }N.
\end{equation}
Explicitly the columns before applying the finite row frames are
\[
 (s(x_b)_A,suc_bz)\oplus((x_b)_C,suc_bz'')
\]
in a middle pair; in the last pair they are
\[
 (s(x_b)_A,\delta_M\pi^{-1}(x_b)_{e''}z)
             \oplus(x_b)_{C\setminus\{e''\}}.
\]
The preceding row tests prove their integrality.  Subtracting
the reduced inclusion leaves only the isotropic column $z+z''$
with coefficient $suc_b$, and leaves zero in the last pair.
The middle definite inclusion is integral, so tensoring these
columns with it proves \eqref{ss:eq:integral-inclusion} on the
Hom space.  Orthogonality follows from the forms $N,-N$ on the
two middle string lines and from the norm-one line $z/\pi_N$
in the last pair.  It follows that the zero-term lattice is exactly
\[
 \{w:\text{some }t\text{ has }iw+kt\in L\}=U_0L_0.
\]
One inclusion is supplied by $B_L$.  Conversely, any integral
lift pairs integrally with every column of $B_L$, so its reduced
coordinate pairs integrally with the self-dual lattice $U_0L_0$;
this gives the reverse inclusion.  The stacked string translation
$\tau$ satisfies $B_L^*\tau=0$, because it kills the middle
definite coordinates.  For $y$ vanishing above $N$,
\begin{equation}\label{ss:eq:projection-weight}
                         i^*y=U_0B_L^*y.
\end{equation}
Off $N$ the inclusion has the prescribed block incidence.  At
the last pair the identity
$\operatorname{ord}_w(\bar\beta\delta_M)
 =\operatorname{ord}_w(\beta)$ gives precisely the required
source and target row weights.  Thus \eqref{ss:eq:projection-weight}
preserves the two translation denominators; it does not assert
that the unweighted adjoint inclusion is integral.

Let $\mathcal J$ be the finite zero term.  Its covariance is
$\mathcal JT_{iw+kt}=T_w\mathcal J$.  Commuting with integral
isotropic translations shows that a nonzero
$\mathcal JT_yv$ requires $y\in L+(\operatorname{im}k)^\perp$.
This annihilator equality follows by extending the integral
pairing functional on the primitive module
$L\cap\operatorname{im}k$ to $L$ and using self-duality.
Consequently, for every $y$,
\[
 \mathcal JT_yv=\zeta_yT_{U_0B_L^*y}\mathcal Jv,
                       \qquad\zeta_y\in\{0\}\cup\boldsymbol\mu_\infty.
\]
The $U_0L_0$-invariant subspace is the one-dimensional vacuum
line: in split coordinates translations force constant values
on its support and modulations force that support; conjugation
by $U_0$ gives the assertion for this lattice.  Hence the finite
vacuum formula writes $\mathcal Jv$ as one fixed scalar times
the sum over $U_0L_0/(U_0L_0\cap L_0)$, with its prescribed
finite phases.  This scalar may be zero; the displayed covariance
then makes all the finite evaluations zero as well.

At $\bar P$ this quotient has one residue parameter per middle
coordinate, in direction $(1,\bar\eta)$; at $P$ it has none.
Representatives may be chosen as
\[
 n(r)_e=\eta\overline{\widetilde r/N},\qquad
 n(r)_{e''}=-\overline{\widetilde r/N}.
\]
The inverse arrow map gives exactly the prescribed level-$N$
gluing: a source-column translation $-\widetilde r/N$ on its
first edge and a target-row translation
$-\overline{\widetilde r/N}$ on its second.  This is an
unnormalized sum; no factor $N^{-1}$ is introduced.
The remaining representatives vanish above $N$ and form a finite
quotient of order $K_0$ dividing
$M^{f(|A|+|C|)|D|}$.  Its lattice is contained in
$\bar\beta^{-1}R^{(A\oplus C)\times D}$, with the paired row
weights just checked.  Extract the fixed scalar $C_i=c_iK_0$
from the resulting sum.  Its coefficients are zero or roots of
unity divided by $K_0$, so their conjugate absolute sum is at
most one.  The datum translations above $N$ may first be removed:
they are integral there, since $q$ is prime to $N$, and change
only the finite phase.

Combining this calculation with the two expansions
\eqref{ss:eq:residue-expansion}, the denominator on a pair divides
\[
 M^{f(e_{2i}+e_{2i+1}+(|A|+|C|)|D|)}\mid B^4,
\]
since all these ranks are at most $n_m$.  Tensoring the $m/2$
pairs gives $B^{2m}$.  If the integral vacuum on arrow $j$ is
$\kappa_j$ times its raw vacuum, use
$C=\prod_i C_i/(\kappa_{2i}\kappa_{2i+1})$.
These factors are fixed before the finite data and twists; no
algebraicity or bound for $C$ is needed.  This proves all the
assertions of \eqref{ss:eq:finite-expansion}.
\end{proof}

\begin{lemma}[The literal Schur jet coordinates]\label{ss:jet-coordinates}
Let $\kappa_\tau(h)$ be the column counts of the upper row and let
$e_{j,\tau}$ be its determinant exponent.  On the arrow of ranks
$n_j<n_{j+1}$ one has
\[
 \kappa_\tau(h)=0\quad(n_j<h<n_{j+1}),\qquad
 e_{j,\tau}=e_{b,j,\tau}+\kappa_\tau(n_j),
\]
where $e_{b,j}$ is the weight of the target-rank twist of the
stage character.  In the integral Weyl value coordinates of
Section~\ref{sec:branching}, expand the rectangular Schur matrix as
\[
 S_{\kappa}(Z)_{I,J}=\sum_\alpha s^\alpha_{I,J}Z^\alpha,
 \qquad s^\alpha_{I,J}\in\Z.
\]
The actual upper kernel, evaluated at finite points $g,h$ with
translation label $t_j$, has entries
\begin{equation}\label{ss:eq:literal-jet}
 k_{j,\vartheta}(g,h;t_j)_{I,J}
 =\sum_\alpha s^\alpha_{I,J}\alpha!\,[Z^\alpha]
 J\!\left(\pi_Mj_*,
   \omega_{j,\vartheta,f}(g,h)
       T_{t_j}(s^{n_jn_{j+1}}V_0)\right).
\end{equation}
Here $J(c,F)$ is the Taylor series from the common model of
Section~\ref{sec:cm-kernels}, and $\omega_{j,\vartheta,f}$ uses the two rank twists
of the same character $\nu_{j+1}\vartheta^{j+1}$.
Every factor in this formula is fixed: in particular
\[
 j_* =\frac{s_{\rm vac}}{u_{\rm CS}}
             \frac{(2\pi/\sqrt d)^{1/2}}{\Omega_0},
 \qquad s_{\rm vac}^{f}=\chi_{\rm fin}(\alpha)^{-1},
\]
with the root, unit, marked curve and period already chosen in
Section~\ref{sec:cm-kernels}.  Formula~\eqref{ss:eq:literal-jet} has no unspecified
scalar and remains valid for a glued tensor by multilinearity.
\end{lemma}
\begin{proof}
The column counts are constant in $j$ and their noninitial
nonzero heights are precisely the permitted upper ranks.
The formula for the last weight entry gives
$e_{j,\tau}=\lfloor n_{j+1}/2\rfloor-w_{j+1,\tau}
+\kappa_\tau(n_j)$, whereas the character weight is
$e_{b,j,\tau}=\lfloor n_{j+1}/2\rfloor-w_{j+1,\tau}$.
These are the two displayed lift-weight identities, including
the determinant columns at height $n_j$.

The polynomial kernel of Lemma~\ref{lem:polynomial-kernel} defines $S_\kappa$ on the
Weyl value lattice by Cauchy--Binet and integral straightening.
Thus its matrix coefficients are the integer polynomials above.
Applying the corresponding differential operator to a Taylor
series $F(Z)$ at zero gives exactly
\[
 S_\kappa(\partial)_{I,J}F(0)
       =\sum_\alpha s^\alpha_{I,J}\alpha!\,[Z^\alpha]F.
\]
The finite kernel is this differential matrix applied to the
finite signed Weil translate of its datum.  Its datum is
$T_{t_j}(s^{n_jn_{j+1}}V_0)$, and its derivative scale is
$\pi_Mj_*$.  Substitution proves \eqref{ss:eq:literal-jet}.
The metric $G_\lambda$ identifies a vector with a covector only
when forming an inner product; it inserts no additional factor
in this matrix acting on value coordinates.

For an explicit comparison with the source notation, the period
factor is $s_{\rm vac}/u_{\rm CS}$, the area scale is
$(2\pi/\sqrt d)^{1/2}$, the CM period is $\Omega_0$, and the
integer denoted there by $\operatorname{piMBar}$ is $\bar\pi_M$.
Consequently its expression
$\overline{\operatorname{piMBar}}\operatorname{jetScale}$
is the very number $\pi_Mj_*$ in this formula.  This comparison
uses the common chosen root and marked period, not merely an
equality of their absolute values.  The integral vacuum uses the
fixed $s$ of Proposition~\ref{prop:cm-integral-vacuum}; changing
from a unit vacuum to this vector is already accounted for by
the factors $\kappa_j=s^{n_jn_{j+1}}$ in
Lemma~\ref{ss:finite-evaluation}.  No such factor is silently
moved into a new upper map.  Finally, the signed pair action,
the jet map and each lift are linear in the finite datum.
Expanding the prescribed $N$-gluing and then a finite sum of
translation labels proves the assertion for the actual glued
tensor.
\end{proof}

\begin{lemma}[The even-stage coefficient is the prescribed upper lift]
\label{ss:even-junction}
Fix the initial coefficient functional and all real outer points.
After every even number of Bessel steps, its restriction to the
definite subgroup is a coefficient of the composite of the actual
upper lifts with the finite data \eqref{ss:eq:evaluator}.  The
coefficient functional is chosen before all finite outer points,
twists and source forms.  At the last stage the subgroup embedding
is the block embedding fixing the additional definite line.
\end{lemma}
\begin{proof}
For two consecutive steps, \eqref{ss:eq:string-moments} gives
$S^\dagger S=-TT^\dagger+T'^\dagger T'=0$.
The product of the two constant terms equals
$z_R^{-1}$ times the positive zero term of the arrow product
translated by $S$.  Here $z_R\ne0$ is the single fixed phase
in $\mathcal T(f\boxtimes_a f')=z_R\mathcal T(f)\mathcal T(f')$.
Indeed the map between the two sets of positive coordinates is
$(u,u')\mapsto(u^\dagger,u')$; it is a surjective rational
map, and pushes their probability means to the probability mean.
It introduces no volume or lattice index.

For a middle unipotent $u$, the joined frequency is $Su$.
The degree-zero part of $S(u-1)$ is
$c\operatorname{row}_1(u-1)$ in the isotropic half of the
remaining hyperbolic block.  This follows by checking the only
possible degree-zero coordinate: the middle row has weight one
and its string-map entry is $c$.  All other terms have positive
degree.  The phase of this translation is one by $S^\dagger S=0$.
Unitary elementary shears make the indicated row map surjective;
their quadratic correction has degree at least two.  Its compact
mean therefore removes precisely this isotropic half.  On the
first group the string is odd, so all positive unipotent degrees
are at least two.  Its character cancels the character of the
first source coefficient.  Its remaining mean is over the
definite subgroup.  The two Bessel integrals consequently equal
a fixed nonzero scalar times
\begin{equation}\label{ss:eq:compact-double}
 \int_{[U(X)]}t(\phi(a))
       \int_{[U(X')]}\mathcal T
        \bigl(\omega^{(3)}(a,b,e_Rh)
            Z\rho(S)(f\boxtimes_a f')\bigr)\,db\,da.
\end{equation}
That scalar is $\kappa_Y\kappa_{Y'}z_R^{-1}$, where
$\kappa_Y=\operatorname{vol}[R_Y]/\operatorname{vol}[U(X)]$;
the quotient measures have not been rescaled.

For the splitting-character check, let $A,B_1,C_1$ be the
three lower ranks and $A_0,B_0,C_0$ their reduced definite ranks.
The exponents of the fixed splitting character on the three
determinants are
$(\lceil B_1/2\rceil,-\lceil A/2\rceil-\lfloor C_1/2\rfloor,
\lfloor B_1/2\rfloor)$.
The first zero term adds $(-s'/2,r_+, -s'/2)$, and removing
the remaining hyperbolic planes adds $(0,p,0)$.
Here $s'$ is even,
$B_1=B_0+s'$ and $A+C_1=A_0+C_0+2r_++2p$.
Substitution gives exactly the exponents for the reduced triple.
The base determinant characters are unchanged, including on the
extra fixed line.  Thus \eqref{ss:eq:compact-double} uses the
actual full pair characters with no surviving finite multiplier.

Real and finite parts of \eqref{ss:eq:evaluator} separate in the
same adapted frame.  In that frame real zero term is Gaussian
partial evaluation, bounded in the vacuum-profile norm by
integrating its Gaussian reproducing kernel.  Its finite part is
exactly the finite zero term used above.  Every tensor-coordinate
phase remains in the real factor, which depends only on the real
outer points, fixed weights and fixed maps; tame twists have
weight zero.  This proves independence of the real vector from
all finite variables.

It remains to identify the compact integral with the stated
algebraic lift, including its derivative normalization.  Let
$W,W'$ be the source and target Weyl spaces on one upper edge,
and let $c_{\rm jet}=\pi_Mj_*$ be its original derivative scalar,
with its literal coordinates fixed in Lemma~\ref{ss:jet-coordinates}.
For a polynomial of
the corresponding Schur type write
$P_{A,\xi}(Z)=A(S_\lambda(Z)\xi)$.
The usual symmetric-power decomposition follows by decomposing
the two tensor powers into Schur modules and Specht modules and
taking diagonal symmetric-group invariants.  Distinct Specht
modules have no invariant pairing, while equal ones have a
one-dimensional pairing.  It identifies the source-type
isotypic component with $(W')^*\otimes W$: the lift-weight
identities of Lemma~\ref{ss:jet-coordinates} exclude intermediate
column heights and include all full source determinant columns.
For an arbitrary polynomial, first average over the compact
source group to project to this component.  The other components
pair to zero against the source form; this projection is chosen
before all finite variables.  The signed determinant
twists give
\[
 \omega(a,b)P_{A,\xi}
           =P_{A\rho'(b^{-1}),\rho(a)\xi}.
\]
Differentiating the theta function gives the exact jet identity
\[
 c_{\rm jet}^{\deg P}\mathcal T
       (\omega((a,g),(b,h))\operatorname{Int}(P_{A,\xi},f))
     =A\rho'(b^{-1})J_{c_{\rm jet}}(g,h;f)\rho(a)\xi.
\]
It uses derivatives, not divided Taylor coefficients, in the
rational Weyl metric.  Compact Schur orthogonality gives the
source averaging factor $1/\dim W$; the finite class integral
has the actual source-level factor $I_K$.  Thus for
$P=\sum_\nu P_{A_\nu,\xi_\nu}$ the coefficient functional of
the actual lift is
\[
       (\dim W\,I_K c_{\rm jet}^{\deg P})^{-1}
                  \sum_\nu t(\xi_\nu)A_\nu.
\]
The powers and indices are independent of the tame twist.
This verifies the compact identity for the very Schur-jet
kernels used by the upper row, without replacing them by
proportional kernels.  Applying it to each edge proves
\eqref{ss:eq:compact-double} for a polynomial real vector.

For an arbitrary real vector after zero term, put all tuples of
twist, finite data, source form and target point into one index
set $\mathcal I$.  Endpoint functionals give a linear map
$(W'')^*\to\C^{\mathcal I}$ whose image is finite dimensional
and therefore closed in the product topology.  The compact
integral is continuous in the real vacuum-profile norm in
each coordinate, by compactness and Lemma~\ref{ss:theta-growth}.
Gaussian polynomials are dense there.  The polynomial result
therefore places the whole family in that one closed image.
Its representing endpoint functional works simultaneously for
every finite variable.  Induction through the pairs proves the
claim.  At the last pair the normalized vector $z/\pi_N$ is
fixed, so the resulting coefficient uses exactly the claimed
block embedding.  No nonzero branching component is required.
\end{proof}

\subsubsection{The ramified support and the finite cuts}
Let $\mathcal W_0=W_\phi$ be the original Bessel source coefficient,
and obtain $\mathcal W_j$ by successive applications of
Lemma~\ref{ss:bessel-step}, inserting the prescribed real and finite
outer points at each step.  In the following statements those
earlier points may vary.  Put
$\Lambda_x=F_jx\widehat{\mathcal O}_E^{\dim Y_j}$ in the rational
graded frame, and denote its string intersection and projection
by $\Lambda_x^-$ and $\Lambda_x^+$.
Write $\mathfrak q$ for the twist idele and $q$ for its norm.

\begin{lemma}[The ramified lattice support]\label{ss:support}
If $\phi\in X_{\mathrm{ram}}$, $y_0$ is in the fixed chosen source
level $J_M$, and $\mathcal W_j$ is nonzero at a finite outer point
$x$, $1\le j<m$, then its Bessel orbit has a graded representative.
Every such representative satisfies
\begin{equation}\label{ss:eq:support-sandwich}
 \bar{\mathfrak q}^{j}\Lambda_1^-
           \subset\Lambda_{rx}^-,\qquad
 \mathfrak q^{j}\Lambda_{rx}^-\subset\Lambda_1^-.
\end{equation}
\end{lemma}
\begin{proof}
First a finite zero term along an isotropic subspace $U$ of a
datum fixed by a compact open Heisenberg lattice $L$ can be
nonzero at a translation $z$ only if
$z\in L^\perp+U^\perp$.  Commutation with every $u\in U\cap L$
forces the full pairing of $u$ and $z$ to be one.  Pontryagin
duality gives $(U\cap L)^\perp=L^\perp+U^\perp$; the sum is
closed since $L^\perp$ is open.  This uses the corrected finite
operator, whose semicharacter is one on the isotropic subspace,
also above two.

The point datum is fixed by translations in
$bR^{(\dim Y_{j+1})(\dim Y_j)}$, where $b$ generates
$(\pi_M)Q_\vartheta$, by \eqref{ss:eq:residue-expansion} and
the exact integral vacuum invariance.  In the rational Hom
coordinates the preceding annihilator assertion says that there
is a lattice-preserving map $A$ with
\[
 A-(\bar b/\alpha)T_j\text{ of degree at least zero}.
\]
Indeed $L^\perp=\bar b^{-1}gR^{\dim\operatorname{Hom}}$ for
the moved datum, and orthogonality to the positive-coordinate
frame selects exactly the negative-degree coordinates.  In the
actual self-dual convention $\alpha=\bar a_Ma_{\rm fr}$ and
$b=a_M\mathfrak q$, so $\bar b/\alpha=\bar{\mathfrak q}/a_{\rm fr}$.
For graded lattices the degree $-1$ part of a lattice-preserving
map preserves the lattice, by projection onto its homogeneous
components.  Consequently
\begin{equation}\label{ss:eq:frequency}
 (\bar{\mathfrak q}/a_{\rm fr})T_j\Lambda_{rx}^+
                           \subset\Lambda_{r'x'}^-.
\end{equation}
Finite Bessel conjugation changes $T_j$ only in nonnegative
degree, so the assertion holds for every graded representative.

We justify the two integral lattice facts used here.  In the
actual field complex conjugation has no finite inertia, since
$i$ detects it outside residue characteristic two and $\zeta_3$
detects it at two.  Thus every local quadratic algebra is split
or unramified.  Its unimodular hermitian lattices are orthonormal:
over the residue field choose a vector of unit norm, lift and
scale its norm using surjectivity of the norm on units, then
split off the line.  Successive approximation uses the surjective
residue trace, including at two.  An isometry of primitive
submodules extends integrally.  Start with residue Witt extension;
lift a unitary matrix by solving $Z+Z^*=C$ at each successive
power.  For each off-diagonal pair choose one entry freely and solve for
the other; the diagonal uses the trace map.  If a primitive frame is correct modulo
$\varpi^k$ with error $D$, its Gram equality gives
$P^*D+D^*P=0$.  Extend $P$ to a basis; this condition is exactly
what is needed to complete its prescribed columns to a
skew-adjoint endomorphism $Z$ with $ZP=D$.  Lift $1+\varpi^kZ$
unitarily, preserving it modulo $\varpi^{k+1}$, and iterate.
This also handles submodules whose restricted form is degenerate.
For a split algebra the same argument chooses dual bases on its
two factors.  Local matrices assemble adelically.

Second, Hermite elimination along the grading flag supplies a
basis $b$ of any lattice such that $b,b^{-1}$ preserve the
filtration.  Put $G=b^*Jb$ and let $G_0$ retain only entries
whose weights sum to zero.  Both $J^{-1}G$ and $G^{-1}J$
preserve the filtration, so their degree-zero parts are inverse.
Thus $G_0$ and $G_0^{-1}$ are integral.  The forms $G,G_0$
agree on the primitive nonnegative-weight span.  Integral extension
gives $n^*Gn=G_0$, fixing that span.  Moreover $n-1$ has positive
degree.  For a negative column $j$, expand
$n-1=G^{-1}(Gn-G)$; a possibly nonzero row $i$ with
$h(i)\le h(j)$ forces a positive intermediate index $a$.
Since $ne_a=e_a$, that row of $Gn$ equals the row of $G_0$,
which equals the row of $G$ in the indicated columns.  It
therefore vanishes.  If $b_0$ is the degree-zero part of $b$,
then $bn b_0^{-1}$ is unitary and is one in degree zero.  Its
inverse carries the original lattice to the graded lattice
with basis $b_0$.  This lies in the required finite Bessel
unipotent group and proves the existence of a graded representative.

The standard string lines are generated by
\[
 \ell_b=u\begin{cases}
 1,&s\text{ odd},\\
 a_{\rm fr}^{-1},&s\text{ even},\ 2b<s,\\
 \overline{a_{\rm fr}},&s\text{ even},\ 2b\ge s,
 \end{cases}
 \qquad u=(a_{\rm fr}/\overline{a_{\rm fr}})^{\lfloor(s+2)/2\rfloor}.
\]
For odd $s$ the last definite vector is replaced by
$e_0/\bar\pi_N+u e_{\rm mid}/N$.
Solving for the coordinates gives
\[
 \Lambda_1^-=\bigoplus_b\ell_bRe_b,
 \qquad
 \Lambda_1^+=\bigoplus_b\ell_bN^{-1_{\{b=b^\vee\}}}Re_b,
 \qquad T_j\Lambda_1^+=a_{\rm fr}\Lambda_{1,j+1}^-.
\]
The last equality follows line by line on the string-power
basis: its ideal is generated by $a_{\rm fr}^{s-i}\overline{a_{\rm fr}}^{-1-i}$,
with the displayed middle $N$ factor, and reducing $s$ by
one removes exactly one $a_{\rm fr}$.  Since $N$ is split and squarefree,
the quotient $\Lambda_1^+/\Lambda_1^-$ is zero for an even
string and is one residue line at each place over $N$ for
an odd string.

Self-duality identifies the dual of a string intersection with
its projection.  Thus a lower bound
$\bar{\mathfrak q}^{j}\Lambda_1^-\subset\Lambda_x^-$ implies
$\mathfrak q^{j}\Lambda_x^+\subset\Lambda_1^+$.
If the corresponding upper bound in
\eqref{ss:eq:support-sandwich} fails, a vector of $\Lambda_x^-$
generates the one-dimensional residue defect at a place over
$N$.  There $\mathfrak q$ is a unit, and the two inclusions
force $\Lambda_x^- =\Lambda_x^+$.  The same holds at the
conjugate place by duality: the lattice splits into definite
and string parts there.  Any integral unitary scalar on the
definite part supported at these two places preserves that
lattice, by applying the string projection and its complement.

This splitting possibility occurs at an even stage, because
the standard string then has odd length.  By
Lemma~\ref{ss:even-junction}, its value is a coefficient of
the evaluated upper chain $T$.  The central scaling $z_w$
used to impose ramification fixes its last datum when the
outer lattice splits.  The upper chain's central covariance
gives $TU_0(z_w)=U_j(z_w)T=T$, since the two determinant
characters have their prescribed common central action.
Hence $T(1-U_0(z_w))=0$.  Choose $z_w$ whose residue generates $C_w\cong\mathbb F_N^\times$.
In a complex representation of this finite cyclic group,
$\ker(\sum_{u\in C_w}R(u))=\operatorname{im}(1-R(z_w))$: on a
character line the sum is either $|C_w|$ or zero, and $1-R(z_w)$
is respectively zero or invertible.  This is the ramified source
definition in Section~\ref{sec:ramified-source}; it therefore lies
in the indicated image and the value is zero.
This reasoning applies after any finite Bessel translation.

Now induct on the stage.  The initial point $y_0\in J_M$
has the standard lattice.  A nonzero next compact Bessel
integral has a point where both the preceding coefficient
and its constant term are nonzero.  The upper bound at the
preceding stage, duality, \eqref{ss:eq:frequency} and
$T_j\Lambda_1^+=a_{\rm fr}\Lambda_{1,j+1}^-$ give the lower bound
at the next stage, with exponent $j+1$.  The sandwich argument
gives its upper bound unless the lattice splits; ramification
has just excluded that alternative.  Existence of graded
representatives was proved above, and the frequency statement
holds for all of them.  This completes the induction.
\end{proof}

\begin{lemma}[The actual cuts and their multiplicities]\label{ss:cuts}
For $1\le j<m$ there is a finite subset
$\Omega_{j,\vartheta}\subset G_{j,f}/J_{j,\vartheta}$,
stable under $R_{j,f}\cap A_j$, integral away from $q$, which
meets every Bessel orbit satisfying
\eqref{ss:eq:support-sandwich}.  If
\[
 \nu_j(t)=\#\{r(R_{j,f}\cap A_j):r^{-1}t\in\Omega_{j,\vartheta}\},
\]
then $\nu_j$ is finite, constant on $R_{j,f}$-orbits, positive
on the required support, and on the cut divides a power of $q$.
For $q=1$, $\nu_j=1$ and $|\Omega_{j,1}|\le B$.
At stage zero take $\Omega_{0,\vartheta}=J_M/J_{0,\vartheta}$
and $\nu_0=1$; its trivial-twist cardinality also is at most $B$.
\end{lemma}
\begin{proof}
There are finitely many lattices between the two bounds in
\eqref{ss:eq:support-sandwich}, because their quotient is a
finite group.  Two self-dual lattices with the same string
intersection are carried to one another by the unitary group
fixing the string.  Indeed their intersections are primitive;
extend the identity isometry by the integral extension proved
above, in their respective lattice bases.  This group is the
definite Levi of $R_{j,f}$.  Outside $Q\cup\bar Q$ the
intersection is the standard one; the representative may thus
be chosen to be the identity there.

Choose a finite set of such representatives $C$ modulo $A_j$.
The compact set $CA_j$ has finite image modulo the open level
$J=J_{j,\vartheta}$.  Choose one point in each Bessel orbit
of that image and saturate it under $R_{j,f}\cap A_j$.
The result is still finite (its preimage is contained modulo
$J$ in $A_jCA_j$) and has the asserted coverage and integrality.
At a selected point $t=xJ$, direct coset counting gives
\begin{equation}\label{ss:eq:cover-index}
 \nu_j(t)=[Z:Z\cap A_j],\qquad
                      Z=R_{j,f}\cap xJx^{-1}.
\end{equation}
It is constant along the orbit by translating the counting
variable.  The index is finite by compactness of $Z$.

At a twist place every $u\in J$ is one modulo its maximal
ideal.  Raising such a matrix to the integer $q$ increases
its congruence depth: the linear binomial term gains one
power, and each higher term has at least twice the old depth.
Since $Q$ is finite, some common exponent $e$ makes
$(xux^{-1})^{q^e}$ integral for every $u\in J$.
At conjugate places use the unitary relation, and elsewhere
$x,u$ are already integral.  Thus $z^{q^e}\in Z\cap A_j$
for every $z\in Z$, and the same statement for every conjugate
of $z$ puts this power in the normal core of $Z\cap A_j$.
Every element of the resulting finite quotient has order
dividing $q^e$.  Cauchy's theorem shows that its order, and
hence \eqref{ss:eq:cover-index}, has only primes dividing $q$.
For $q=1$ the index is one.  The cut then lies in $A_j/J$,
and the principal $\pi_M$ level lies in $J$.  Reduction into
the actual matrix residue ring bounds its cardinality by
$M^{f(\dim Y_j)^2}\le B$.
The initial cut is already the prescribed finite trace from
$J_{0,\vartheta}$ to $J_M$, so its weights are one.
\end{proof}

Define, with representatives of the cut classes and $y_m=1$,
\begin{equation}\label{ss:eq:cut-tensor}
 V_\vartheta=
 \sum_{y\in\prod_{j=0}^{m-1}\Omega_{j,\vartheta}}
          \left(\prod_{j=0}^{m-1}\nu_j(y_j)^{-1}\right)v_\vartheta(y).
\end{equation}
These weights are finite covering multiplicities
\eqref{ss:eq:cover-index}; they are not orders of rational
stabilizers of definite classes.

\begin{lemma}[Joint invariance of the actual cut tensor]
\label{ss:cut-invariance}
The tensor \eqref{ss:eq:cut-tensor} is independent of its
representatives and invariant under the joint upper-level action.
\end{lemma}
\begin{proof}
Changing a representative on the right by $J_{j,\vartheta}$
does not change either adjacent point datum.  Its inclusion
indicator is fixed and its determinant characters are one on
that principal residue level.  This proves representative
independence before performing the zero terms.

An upper-level element $b_j$ embeds in the definite part of
the lower grading and hence lies in $R_{j,f}$.  Its integrality
in the original glued lattice is an exact row calculation.
For an odd string its matrix minus one is
\[
 R^*D_{\pi_N}^{-1}(b_j-1)D_{\bar\pi_N}^{-1}R;
\]
for an even string it is $R^*(b_j-1)R$.
Here, if $F_j$ is the fixed orthonormal finite frame and $p_X$
is projection onto its definite coordinates, then
$R=D_{\bar\pi_N}p_XF_j$ for an odd string and $R=p_XF_j$
for an even string.  These matrices are integral by the displayed
standard lattice basis.  The identity follows from
$F_j^{-1}=F_j^*J$ and the fact that the definite Gram block is
one.  The diagonal $D_\pi$ differs from one only at the last
definite coordinate.  The upper level makes the
last row of $b_j-1$ divisible by $\pi_N$.  Multiplying by
$b_j^{-1}$ and taking the unitary adjoint makes the last
column divisible by $\bar\pi_N$.  The two ideals have
disjoint support, so both divisions, including the corner,
are integral.  Thus the image lies in $R_{j,f}\cap A_j$.
At the chosen places both diagonal factors are units, and
the upper principal congruence implies the lower chosen
congruence; at $j=0$ the image lies in $J_M$.

The finite arrow-product and zero-term covariance, with the
splitting exponents computed in Lemma~\ref{ss:even-junction},
therefore gives
\[
 v_\vartheta((\iota_j(b_j)y_j)_j)
          =\omega_{\rm upper}(b)v_\vartheta(y).
\]
The last upper component is one.  Left multiplication by
the displayed images permutes the cuts and preserves
$\nu_j$; at zero it permutes $J_M/J_{0,\vartheta}$.
Reindexing \eqref{ss:eq:cut-tensor} proves invariance.
\end{proof}

\begin{lemma}[The normalized finite assembly]\label{ss:finite-assembly}
For the same fixed $C$ as in Lemma~\ref{ss:finite-evaluation},
there are finite coefficients $a_\vartheta(t)$ with
\[
 V_\vartheta=C\sum_ta_\vartheta(t)\mathcal G(t),\qquad
 B^{2m}a_\vartheta(t)\in\overline{\mathbb Z}[1/q],\qquad
 \sum_t|\sigma a_1(t)|\le B^m.
\]
Their translations are admissible.
\end{lemma}
\begin{proof}
Every representative of each cut is integral away from $q$,
so substitute \eqref{ss:eq:finite-expansion} into
\eqref{ss:eq:cut-tensor} and collect its finitely many equal
translations.  The inverse multiplicities are integral away
from $q$ by Lemma~\ref{ss:cuts}, so introduce no additional
denominator there.  For $q=1$ all multiplicities are one,
each summand has conjugate absolute coefficient sum at most
one, and the product of the $m$ cut cardinalities is at most
$B^m$.  The triangle inequality proves the bound after
collection.  This fixes the actual witness used in
Theorem~\ref{hyp:seesaw}; no choice based on an upper norm
estimate is involved.
\end{proof}

\subsubsection{The Poincar\'e map and one scalar before all twists}
The first real point $g_0$ and source coefficient must correspond
to the cut-series map actually used in the moment calculation.
We record that correspondence, rather than replacing that map
by an unspecified Riesz representative.

\begin{lemma}[The cut-series map is the required period map]
\label{ss:poincare-identification}
Use the cut seeds and the normalized real Bessel vector of
Section~\ref{sec:bessel-poincare}, with the actual initial type.
There is a fixed linear functional $t_{\mathcal P}$ on the source Weyl
space such that, for every source form $\phi$ and every
conjugate-type form $z$ of level $J_M$,
\begin{equation}\label{ss:eq:riesz}
 \int_{[G_0]}z(g)\mathcal P\phi(g)\,dg
       =\int_{[R_0]}W_{t_{\mathcal P},\phi}(r)z(r(g_0,1))\,dr.
\end{equation}
The finite class representatives on the right are
$h_c=j_X(a_c)$, paired with the same source values $\phi(a_c)$
as on the left.
\end{lemma}
\begin{proof}
All coordinates and finite levels in this proof are the rational
graded coordinates of Section~\ref{f3:sec:graded-frame}.  Thus
$K_f=J_M$ is the principal subgroup in the lattice
$\Lambda_{\rm gr}$, and
$j_X^{-1}(K_f)=K_X$ by Proposition~\ref{f3:prop:bessel-level}.
The finite Bessel level is $K_R=R_{0,f}\cap K_f$.
Its unipotent character is trivial there, and its projection to
the definite factor is $K_X$.  Strong approximation for the
successive additive coordinates of the unipotent radical and
the free source class decomposition give the disintegration
\begin{equation}\label{ss:eq:bessel-class-disintegration}
 \int_{[R_0]}F(r)\,dr
   =\operatorname{vol}_{R_f}(K_R)
        \sum_c\int_{U_c\backslash R_{0,\infty}}F(r,h_c)\,dr
\end{equation}
for a right $K_R$-invariant integrand.  There is no residual
definite stabilizer because the source principal level is free.
The unipotent Haar is unchanged by conjugation by a definite
unitary point: its determinant on each real or finite additive
coordinate has absolute value one.  Consequently the finite
volume in \eqref{ss:eq:bessel-class-disintegration} is the same
for every $c$.

Let $\mathcal A^*\mathcal A$ be the source value Gram matrix,
$e_0$ the tensor of the stationary unit vectors, and
$\pi_R(uh)=\psi_\infty(u)\pi_X(h)$ the real Bessel
representation in the coefficient coordinates.  The representation
chosen in Section~\ref{f3:sec:real-bessel} satisfies
$\pi_X(h)=\overline{\mathcal A\rho(h)\mathcal A^{-1}}$,
where $\rho$ is the real action on algebraic form values.
Unitarity therefore gives, by transposing the inverse matrix,
\[
 (\mathcal A\phi(a_c))^{\mathsf T}\pi_R(r)e_0
       =\psi_\infty(u)\,e_0^{\mathsf T}\mathcal A
                               \rho(h^{-1})\phi(a_c)
       \quad(r=uh).
\]
This is the source coefficient $W_{t_*,\phi}(r,h_c)$ with
$t_*=e_0^{\mathsf T}\mathcal A$.

Write $d_\infty$ for the product of the actual formal degrees
and $c_\infty$ for the product coefficient appearing in the
Bessel average.  If $\gamma_\infty>0$ is the fixed
normalization factor making its coordinates orthonormal, the
real Bessel vector is
\[
 W(y)=\gamma_\infty\int_{R_{0,\infty}}
       c_\infty(g_0^{-1}r y)\pi_R(r)^{-1}e_0\,dr.
\]
For a conjugate-type test form the reproducing identity, with
its inverse-argument convention, reads
\[
 \int_{G_{0,\infty}}c_\infty(v)z(gv,h_c)\,dv
                              =d_\infty^{-1}z(g,h_c).
\]
This uses the same actual type coefficient, rather than a
coefficient merely having a nearby or isomorphic parameter.

Unfold the absolutely convergent cut-series and sum its source
coordinates.  The partition
$\sum_{u\in U_c}\beta_c(uy)=1$ changes its real integral to
the quotient by $U_c$, giving
\[
 \int_{[G_0]}z\mathcal P\phi
  =\operatorname{vol}_{G_f}(K_f)
     \sum_c\int_{U_c\backslash G_{0,\infty}}
       z(y,h_c)(\mathcal A\phi(a_c))^{\mathsf T}W(y)\,dy.
\]
Insert the preceding formula for $W$ and put $r=s^{-1}$.
Unfolding the simultaneous left $U_c$ action on $s,y$ turns
the inner integral over $y$ into an integral over the full real
group, while $s$ ranges over $U_c\backslash R_{0,\infty}$.
That quotient is compact.  Boundedness of $z$, integrability
of $c_\infty$, and the bounded source coefficient justify
Tonelli for the absolute values and then Fubini.  Substitution
$y=sg_0v$ and the reproducing identity yield
\[
 \int_{[G_0]}z\mathcal P\phi
  =\frac{\operatorname{vol}_{G_f}(K_f)\gamma_\infty}{d_\infty}
     \sum_c\int_{U_c\backslash R_{0,\infty}}
           W_{t_*,\phi}(s,h_c)z(sg_0,h_c)\,ds.
\]
Compare with \eqref{ss:eq:bessel-class-disintegration}.  Taking
\begin{equation}\label{ss:eq:initial-functional}
 t_{\mathcal P}=\frac{\operatorname{vol}_{G_f}(K_f)\gamma_\infty}
             {d_\infty\operatorname{vol}_{R_f}(K_R)}\,t_*
\end{equation}
proves \eqref{ss:eq:riesz}.  All factors are fixed, so this
identifies the existing map without rescaling it afterward.

The coordinate comparison does not conjugate the rational
representatives by $j_X(\eta_0)$.  The finite frame is
$x_f=L_{\rm gr}q_f$, and $x_f^{-1}j_X(a_c)x_f$ is its
expression for the very same $h_c$.  Rewriting it using
$B_{\rm gr}$ must retain this expression, or simultaneously
replace the class labels and their source values.  No claim
that $j_X(\eta_0)$ is central in $G_0$ is used.
\end{proof}

\begin{lemma}[Weighted quotient integration]\label{ss:cut-integration}
Fix one Bessel pair $R\subset G$, the finite standard level
$A$ of volume one, and a function $a:G_\infty\to\C$.
There is a scalar $\kappa_R(a)$, chosen before every finite
level, cut and datum, with this property.  Suppose $J\subset A$,
$\Omega\subset G_f/J$ is a cut stable under $R_f\cap A$ with
multiplicity $\nu$, and $f$ is continuous, left $R(E)$-invariant,
absolutely integrable on $R(E)\backslash G$, and zero where
$\nu=0$.  If
\[
 \int_{[R]}f(r(x,y))\,dr=[A:J]a(x)b(yJ)
                         \qquad(yJ\in\Omega),
\]
then
\begin{equation}\label{ss:eq:weighted-integral}
 \int_{R(E)\backslash G}f(g)\,dg
             =\kappa_R(a)\sum_{yJ\in\Omega}\frac{b(yJ)}{\nu(yJ)}.
\end{equation}
No nonvanishing or size bound for $\kappa_R(a)$ is required.
\end{lemma}
\begin{proof}
Normalize finite Haar $d\eta$ on $R_f$ by
$\eta(R_f\cap A)=1$ and choose the real factor $d\mu_\infty$
so their product is the original Haar on $R$.  Choose a
nonnegative real Bruhat function $\alpha$ satisfying
$\int_{R_\infty}\alpha(rx)d\mu_\infty(r)=1$.
A partition of unity on $R_\infty\backslash G_\infty$ and
compactly supported probability functions on its local fibers
constructs it using only the real groups and measures.
Set $\psi(y)=1_\Omega(yJ)/\nu(yJ)$, with value zero off the
covered orbits.  The definition of $\nu$ gives
$\int_{R_f}\psi(u^{-1}y)d\eta(u)=1_{\{\nu\ne0\}}(y)$.
All the groups here are unimodular; the unitary Levi acts
with modulus one on the unipotent coordinates.

Thus $w(x,y)=\alpha(x)\psi(y)$ has integral one along each
$R$-orbit on the support of $f$.  Haar integration in stages
gives
\begin{equation}\label{ss:eq:disintegration}
 \int_{R(E)\backslash G}f
           =\int_Gw(t)\int_{[R]}f(rt)\,dr\,dt.
\end{equation}
Apply this first to $|f|$; its finite integral justifies all
interchanges for $f$.  The finite coset $yJ$ has volume
$[A:J]^{-1}$.  Substituting the assumed period identity
cancels its source index exactly.  If
$\int\alpha|a|<\infty$, take
$\kappa_R(a)=\int\alpha a$ and obtain
\eqref{ss:eq:weighted-integral}.

For a possibly nonmeasurable $a$, or one not integrable for
$\alpha dx$, define $\kappa_R(a)=0$.  In any admissible
instance a nonzero $b(yJ)$ would make $a$ continuous by the
period identity (the Bessel quotient is compact), and the
absolute version of \eqref{ss:eq:disintegration} on that
positive-measure coset would give $\int\alpha|a|<\infty$.
Therefore all its $b$ vanish and both sides of
\eqref{ss:eq:weighted-integral} are zero.  This verifies the
claimed uniform order of quantifiers, also when the endpoint
functional is selected only pointwise in the real variables.
\end{proof}

\begin{lemma}[The terminal restriction with its original scalar]
\label{ss:top-restriction}
Let $t$ be an endpoint coefficient functional on the upper
value space.  There is a scalar $C_t$, depending only on $t$
and the fixed real data, such that
\[
 \int_{[G_m]}\operatorname{Coeff}_t(\psi)(\operatorname{diag}(g,1))
                       \overline{x(g)}\,dg
          =C_t\langle x,\operatorname{Res}_{Y_m}\psi\rangle.
\]
If $D_m$ is the dimension of the lower Weyl space and
$c_N=\prod_\tau\tau(\bar\pi_N)^{b_\tau}$, then
$C_t=\lambda_tD_mc_N$ for the compact branching coefficient
$\lambda_t$ below.  It may be zero.
\end{lemma}
\begin{proof}
Let $B:W_{X_m}\to W_{Y_m}$ be the original rational branching
map and $v_+$ the selected unit highest vector on $Y_m$.
Compact averaging, with probability Haar at infinity, makes
\[
 J_t=\int_{U(Y_m)_\infty}
          \rho_Y(h)(v_+\otimes t)
                   \rho_X(\operatorname{diag}(h^{-1},1))\,dh
\]
an intertwiner.  The branching rule in Section~\ref{sec:branching}
makes this intertwining line the line of $B$; hence
$J_t=\lambda_tB$.  This is a finite-dimensional compact
average, fixed before any finite character or form.
The terminal real compact group has probability Haar, and its
standard finite compact group has volume one, as in the definite
class measure used throughout the paper.  More explicitly choose
one compact open $K$ fixing both finite integrands.  With
$\Gamma_h=G_m(E)\cap hKh^{-1}$ and $x_{\rm alg}$ the algebraic
form associated to $x$, put
\[
 A(x,\psi)=\sum_{[h]}\frac{\operatorname{vol}_{G_f}(K)}{|\Gamma_h|}
        \langle x_{\rm alg}(h),B\psi(\operatorname{diag}(h,1))\rangle.
\]
The sum is over the finite double classes at $K$.  Refining $K$
repeats a term by exactly the index which divides its coset
volume, so the average is independent of this common refinement.
The displayed integral is $\lambda_tA(x,\psi)$.
The definite automorphic-to-algebraic identity and compact
Schur orthogonality give
\[
 \langle x,\operatorname{Res}_{Y_m}\psi\rangle
                  =D_m^{-1}c_N^{-1}A(x,\psi).
\]
The finite class measures and stabilizer factors are identical
in both averages; the final lower group is the standard
definite group and its Bessel subgroup is the whole group.
The restriction is $c_N^{-1}B$ by definition.
Both $D_m$ and $c_N$ are nonzero.  Multiplication gives the
stated $C_t$ with the indicated direction of its scalar.
\end{proof}

\begin{lemma}[The actual global descent]\label{ss:global-descent}
There is one $c_0\in\C$, fixed before all tame twists and
ramified source forms, such that
\begin{equation}\label{ss:eq:global}
 \Theta_\vartheta\mathcal P\phi
       =c_0\operatorname{Res}_{Y_m}
                        \operatorname{Upper}_{\vartheta,V_\vartheta}\phi
                    \qquad(\phi\in X_{\mathrm{ram}}).
\end{equation}
Its tensor is exactly \eqref{ss:eq:cut-tensor}.
\end{lemma}
\begin{proof}
For a conjugate form $z$ on $Y_j$, let
\[
 \Xi_j(z;\xi,y,\phi)=\int_{R_j(E)\backslash G_j}
                 \mathcal W_j(h;\xi,y,\phi)z(h)\,dh.
\]
Lemma~\ref{ss:bessel-step} and its rapid-decay majorant prove
absolute convergence at every step.  For $1\le j<m$,
the definition of the transpose and the one-step identity give
\begin{align}
 &\int_{[R_j]}\mathcal W_j(rx;\xi,y,\phi)
                              D_{j,\vartheta}z(rx)\,dr\nonumber\\
 &\hspace{10mm}=I_{j,\vartheta}
       \Xi_{j+1}(z;\xi[j\leftarrow x_\infty],
                            y[j\leftarrow x_f],\phi).
 \label{ss:eq:period-recursion}
\end{align}
There is no scalar at this step beyond its displayed source
index.  Its integrand has support in the covered finite
orbits by Lemmas~\ref{ss:support} and~\ref{ss:cuts}.

At the endpoint Lemma~\ref{ss:even-junction} gives a functional
$\ell_\xi$, fixed before all finite variables, such that
$\mathcal W_m$ is the coefficient of the evaluated upper
chain at the specified block embedding.  By
Lemma~\ref{ss:top-restriction},
\[
 \Xi_m(\bar x;\xi,y,\phi)=a_m(\xi)
       \langle x,\operatorname{Res}_{Y_m}
                    \operatorname{Upper}_{\vartheta,v_\vartheta(y)}\phi\rangle,
 \qquad a_m(\xi)=C_{\ell_\xi}.
\]
The function $a_m$ depends only on the real tuple.
Suppose at stage $j+1$ the corresponding expression is
$a_{j+1}(\xi)S(y)$.  Apply Lemma~\ref{ss:cut-integration}
to $f=\mathcal W_jD_{j,\vartheta}z$ using
\eqref{ss:eq:period-recursion}.  The result is
\[
 \Xi_j(D_{j,\vartheta}z;\xi,y,\phi)
       =a_j(\xi)\sum_{c_j\in\Omega_{j,\vartheta}}
              \frac{S(y[j\leftarrow c_j])}{\nu_j(c_j)},
 \quad
 a_j(\xi)=\kappa_{R_j}
       \bigl(u\mapsto a_{j+1}(\xi[j\leftarrow u])\bigr).
\]
Every $a_j$ is chosen before the finite variables, twist and
forms.  The zero case in the integration lemma covers any
nonmeasurable endpoint choice without making a datum-dependent
normalization.  Move each actual lower lift across its
pairing by Lemma~\ref{ss:absolute-transpose}, and descend
from $j=m-1$ to $1$.  This creates exactly the reciprocal
weights in \eqref{ss:eq:cut-tensor}.

At zero, trace a conjugate form from
$J=J_{0,\vartheta}\subset J_M$ to $J_M$ and apply
Lemma~\ref{ss:poincare-identification}.  Right translation
preserves the quotient measure, so
\[
 [J_M:J]\int_{[G_0]}D_{0,\vartheta}z\,\mathcal P\phi
   =\sum_{c_0\in J_M/J}\int_{[R_0]}
       W_{t_{\mathcal P},\phi}(r)D_{0,\vartheta}z(r(g_0,c_0))\,dr.
\]
One-step unfolding replaces each period by
$I_{0,\vartheta}\Xi_1(z;\xi_0,y[c_0],\phi)$.
Since
$I_{0,\vartheta}/[J_M:J]=[A_0:J_M]$,
the remaining scalar is
\begin{equation}\label{ss:eq:common-real-scalar}
                         c_0=[A_0:J_M]a_1(\xi_0),
 \qquad \xi_0=(g_0,1,\ldots).
\end{equation}
It is independent of the twist.  The finite sums commute
with the linear upper lifts and restriction.  Pairing with
every $x$ and using nondegeneracy gives \eqref{ss:eq:global},
including the terminal automorphic-to-algebraic conversion.
All interchanges have been justified by the absolute
estimates above; the argument never assumes the intermediate
real scalar in \eqref{ss:eq:common-real-scalar} is nonzero.
\end{proof}

\endgroup
\endgroup

\section{Character measures and Galois representations}\label{sec:regular-twists}

Write $\mathfrak q(\xi)$ for the auxiliary modulus of a twist $\xi$. We permit $\xi$ at $\ell$ if $\ell\nmid\operatorname{Nm}\mathfrak q(\xi)$. Put

\begin{equation}\label{eq:twist-budgets}
 \beta_* = \frac{faL^3}{mk},\qquad J_0=J-F_0=\frac{\Main}{mk}.
\end{equation}
For a critical pair $p=(\nu,z)$ and a sign $s\in\{-1,1\}$ use the positive ratio
\[
 R_p(\vartheta,s)=\left|\frac{L^{C\cup Q_\vartheta}(z,(\nu\vartheta^s)^{-1})}{L^C(z,\nu^{-1})}\right|.
\]
For main pairs omit the sign when the exchange uses the positive power. At $z=1$ the pair has nonzero infinite weight. Lemma~\ref{lem:hecke-one-nonzero} and absolute convergence for $z\ge2$ give nonvanishing.

\subsection{Integral character measures}\label{sec:twist-measures}
Let $G_{\rm ch}=\prod_{w\in C}|\operatorname{GL}_{rt_0}(k_w)|$, where $k_w$ is the residue field at the chosen place $w$. Let $h_1$ denote the number of norm-one idele classes at the chosen level. For $p=(\nu,z)$ ramified exactly at the chosen places, set $(I_p,u_p)=(\{z\},0)$ if $z\ge2$ and $(I_p,u_p)=(\{0,1\},1)$ if $z=1$. An integral twist measure consists of values $F_p(\vartheta)$ with the following properties:
\begin{enumerate}
\item $F_p(1)\ne0$. For each tame modulus $Q$ there is a finite expansion $F_p(\vartheta)=\sum_a c_a\vartheta(u_a)$ on the norm-one idele classes at that modulus, with $|c_a|_\iota\le1$ at every $\iota$ above $\ell\nmid\operatorname{Nm}Q$.
\item At insertion of a split place $v$ of norm $q$, for a character that factors through the old modulus, the value changes by $\prod_{h\in I_p}\prod_{\epsilon=\pm1}(1-a_v^\epsilon q^{-h})$, where $a_v$ is the value of the base change of $\nu\vartheta$ at $v$.
\item At a twist of exact modulus $Q$,
\[
 F_p(\vartheta)=F_p(1)\operatorname{Nm}(Q)^{u_p}R_p(\vartheta,1)^{u_p+1}.
\]
\end{enumerate}
\begin{proposition}\label{prop:twist-measure}
For every prescribed critical pair ramified at the chosen places, the actual coherent kernels define an integral twist measure with the three properties above. The same normalization is used at every tame modulus, including when the character is inflated from a smaller modulus.
\end{proposition}
\begin{proof}
We first check the data for the integral character measure of Theorem~\ref{astra:c5:measure} and Proposition~\ref{astra:c5:point-kernel}. For $z\ge2$ the pair is the standard framed line and the standard framed definite space of rank $n=2z\le2r\le rt_0$, with full source character $\nu\upsilon_1^z$, trivial target character, and row lengths $l_\tau=c_\tau-z$. The finite datum is the inclusion-column indicator at the chosen places. At a retained auxiliary place it is the character of the first entry, extended by zero on nonunits. These definitions also specify the datum for an imprimitive character at that retained place. The lift uses $s^n$ and the scale $\pi_Mj_*$ at every modulus.

To verify its integral normalization directly, Fourier-expand the identity-block indicator before inserting the auxiliary character. Its coefficients become integral away from $Q$ after multiplication by $D_0=M^{2fn}$: the chosen-place Fourier denominator divides $\prod_{w\in C}q_w^n\mid M^{2fn}$, and the auxiliary denominators are powers of norms in $Q$. Its translation vectors have denominator dividing the rational integer $M$ at every embedding away from $Q$. The derivative estimate \eqref{eq:cm-general-derivative} with $\delta=M$ and $c=\pi_M$ gives, in total degree $J_p=\sum_\tau l_\tau$,
\[
 |D_0K_Q(g,h)_\alpha|_\iota
   \le|\pi_M/(Md)|_\iota^{J_p}\le|Md|_\iota^{-J_p}.
\]
Rational approximation of $g,h$ to integral points and the covariance of the actual Weyl coordinates give the same estimate at arbitrary points, as in Proposition~\ref{astra:c5:point-kernel}. Thus $D_p=D_0(Md)^{J_p}$ clears every point kernel, uniformly in $Q$. This argument uses the actual scale $\pi_Mj_*$; the same bound at its conjugate follows because both $\pi_M$ and $\bar\pi_M$ are algebraic integers.

For the character expansion, choose the source classes once at the principal chosen level, which has trivial stabilizers. At every auxiliary place sum over its nonzero first entries: translating the identity block by the inverse entry changes the source coefficient by the value of $\vartheta$ at that entry. This is an unaveraged finite sum. Its index set is the product of the source classes and those residue-unit sets, so the coefficient vectors are the integral $D_pK_Q(g,h)$ just bounded. The target representatives and their weights are fixed at the retained modulus $Q$. For a pair of integral coefficient vectors at $\bar\iota$ and $\iota$, their transported coordinates $x_h,y_h$ satisfy
\[
 \iota(K_a(h)^*G_hK_b(h))=x_h^{\mathsf T}G_hy_h.
\]
The matrix $G_h$ is the rational integral Weyl Gram matrix in these coordinates. The paired transport identity of Section~\ref{sec:period-pairings} proves this equality, so the mixed pairing is integral. Reduction of the actual target stabilizer at the two chosen principal levels gives $d_h\mid G_{\rm ch}$. These observations verify the common scale, class weights and paired coordinates used in the following finite measure calculation.
For $z\ge2$, write $J_p=\sum_{\tau\in\Phi}(c_\tau-z)$ and $D_p=M^{4fz}(Md)^{J_p}$. At auxiliary modulus $Q$, choose source class representatives $u_a$, $a\in A_Q$, and write the normalized theta lift in the form
\[
 D_p\varphi_\vartheta(h)=\sum_{a\in A_Q}\vartheta(u_a)K_a(h).
\]
Here $h$ ranges over the fixed target class representatives. The chosen source stabilizers are trivial, so each $K_a(h)$ is one of the integral coefficient vectors just constructed; a repeated index can also be collected by addition. We use the rational Gram matrix $G_h$ of Section~\ref{sec:hermitian-lattices}. With $d_h$ the target stabilizer order, put
\begin{align*}
 F_{p,Q}(\vartheta)&=G_{\rm ch}D_p^2\|\varphi_\vartheta\|^2\operatorname{Nm}(Q)^{-(2z-1)}\\
 &=\sum_{a,b\in A_Q}c_{a,b}\vartheta(u_a^{-1}u_b),\\
 c_{a,b}&=\frac{G_{\rm ch}}{\operatorname{Nm}(Q)^{2z-1}}
 \sum_h\frac{K_a(h)^*G_hK_b(h)}{d_h}.
\end{align*}
The displayed transported pairing and $d_h\mid G_{\rm ch}$ make each $c_{a,b}$ integral away from $Q$. Proposition~\ref{prop:rank-one-norm}, in its convergent range, gives a common positive multiple of $L^{C\cup Q}(z,(\nu\vartheta)^{-1})$ for $F_{p,Q}(\vartheta)$; the power $\operatorname{Nm}(Q)^{2z-1}$ cancels the level factor of the norm. In particular $F_{p,\varnothing}(1)>0$ and, for a character inflated from $Q$ to $Q\cup\{P\}$,
\[
 F_{p,Q\cup\{P\}}(\vartheta)=F_{p,Q}(\vartheta)\prod_{\epsilon\in\{-1,1\}}(1-a_P^\epsilon q_P^{-z}).
\]
The factors at $P$ and $\bar P$ have reciprocal character values. At exact conductor $Q$ the same norm formula gives $F_{p,Q}(\vartheta)/F_{p,\varnothing}(1)=R_p(\vartheta,1)$.

For $z=1$ apply the prescribed rank-two period of Proposition~\ref{hyp:rank-two-exchange} to the two standard rank-two spaces with the actual full characters $\nu\vartheta\upsilon_1$ and determinant polynomial
\[
 P(Z)=\prod_{\tau\in\Phi}\det(Z_\tau)^{c_\tau-1},
 \qquad h=2\sum_{\tau\in\Phi}(c_\tau-1).
\]
The equal-rank exchange formula there is proved for this polynomial and the modulus $\prod_{w\in C}w^2\prod_{w\in Q}w$; thus it applies at every retained $Q$. Its common scale is $N_2=M^{16f}s^4(M^2d j_*)^h$, independent of $Q$ and $\vartheta$. The finite point-kernel calculation and the same paired class coordinates give the finite expansion
\[
 G_{\rm ch}N_2\Lambda_Q(\vartheta)=\sum_{a\in A_Q}b_a\vartheta(u_a),\qquad
 F_{p,Q}(\vartheta):=\sum_{a,b\in A_Q}\bar b_a b_b\vartheta(u_a^{-1}u_b).
\]
Thus $F_{p,Q}(\vartheta)=|G_{\rm ch}N_2\Lambda_Q(\vartheta)|^2$; integrality of all $b_a$ at finite embeddings away from $Q$ implies integrality of $\bar b_a b_b$ there. The conjugation permutes the finite embeddings over each rational prime. The rank-two period formula gives
\begin{align*}
 \frac{F_{p,Q}(\vartheta)}{F_{p,\varnothing}(1)}
 &=\operatorname{Nm}(Q)R_p(\vartheta,1)^2,\\
 F_{p,Q\cup\{P\}}(\vartheta)
 &=F_{p,Q}(\vartheta)|(1-X)(1-q_P X)|^2,
 \qquad X=\frac{a_P^{-1}}{q_P}.
\end{align*}
Since $|a_P|=1$, the Euler multiplier equals
\[
 (1-a_P^{-1}q_P^{-1})(1-a_P q_P^{-1})
 (1-a_P^{-1})(1-a_P).
\]
At trivial auxiliary character nonvanishing follows from the rank-two identity and Lemma~\ref{lem:hecke-one-nonzero}. The two factors $1-X$ and $1-q_PX$ are the finite insertion factors of that rank-two period; they give the required exponents $0,1$ at this boundary pair.
\end{proof}

For the construction in Sections~\ref{sec:regular-twists}--\ref{sec:regular-family-height} fix a finite embedding $\iota$ above $\ell$. Let $\mathcal O$ be the ring of integers of a sufficiently large finite coefficient field in $\overline{\Q}_\ell$. Write $\varpi$ for a uniformizer, $v(\ell)=1$ and
\[
 \operatorname{nlen} U:=v(\varpi)\operatorname{length}_{\mathcal O}U
\]
for every finite $\mathcal O$-module $U$. The coefficient field may increase in the arguments below. Extension of DVRs preserves normalized lengths: a summand $\mathcal O/\varpi^a$ acquires length $a e(\mathcal O'/\mathcal O)$ over $\mathcal O'$, and $e(\mathcal O'/\mathcal O)v(\varpi')=v(\varpi)$.

\paragraph{Group ring of the anticyclotomic classes.}
Let $C_Q$ be the finite quotient of $\mathbb A_{E,f}^{\times}$ obtained from the map $x\mapsto x/\bar x$ to norm-one idele classes at the chosen level and auxiliary modulus $Q$. We use $[x]\in C_Q$ for the class of $x$. Hilbert's Theorem 90 gives $x_a$ with $u_a^{-s}=x_a/\bar x_a$ for each norm-one representative $u_a$, where $s\in\{-1,1\}$. For the character measure of Proposition~\ref{prop:twist-measure}, write $F_{p,Q}(\vartheta)=\sum_{a\in A}c_a\vartheta(u_a)$, where $A$ is a finite index set at modulus $Q$. Define
\[
 \Theta_{Y,Q}:=\sum_{a\in A}\iota(c_a)[x_a]\in\mathcal O[C_Q],
 \qquad Y=(p,s).
\]
For the Galois avatar $\psi$ of $\vartheta^{-1}$, global reciprocity gives $\psi([x])=\iota(\vartheta^{-1}(x/\bar x))$. Consequently

\begin{equation}\label{eq:twist-system-evaluation}
 \psi(\Theta_{Y,Q})=\sum_{a\in A}\iota(c_a\vartheta^{-1}(u_a^{-s}))=\iota(F_{p,Q}(\vartheta^s)).
\end{equation}
We enlarge the coefficient ring to contain the finitely many coefficients whenever we use $\Theta_{Y,Q}$. Let $\theta_Y$ be the normalized finite-place avatar of $\nu^{-s}$. Put $\mathcal E_Y(A,q)=\prod_{e\in I_p}\prod_{\epsilon\in\{-1,1\}}(1-A^\epsilon q^{-e})$. If $\psi$ factors through $C_Q$, then

\begin{equation}\label{eq:twist-euler-relation}
 \psi(\Theta_{Y,Q\cup\{P\}})=\psi(\Theta_{Y,Q})\mathcal E_Y(\theta_Y(\varphi_P)\psi(\varphi_P),q_P),
\end{equation}
where $\varphi_P$ is arithmetic Frobenius, with the reciprocity convention of the avatars. For $s=-1$ the values in the insertion product invert simultaneously; the product over $\epsilon\in\{-1,1\}$ is invariant under that inversion. We require the actual ramified avatar to have unit values on the auxiliary Frobenius elements and nonidentity value on the common generator $g_0$ at $w_0\nmid\ell$, of order dividing $q_{w_0}-1$. The chosen-place ramification condition of the rank-one attachment is precisely this condition.

Define the normalized cost
\[
 b_Y:=v(\mathbf1(\Theta_{Y,\varnothing}))+2|I_p|v(\theta_Y(g_0)-1).
\]
The root-of-unity product $\prod_{\xi^a=1,\,\xi\ne1}(1-\xi)=a$ shows that $v(\theta_Y(g_0)-1)\le v(q_{w_0}-1)$. At exact auxiliary modulus $Q$ prime to $\ell$, equations \eqref{eq:twist-system-evaluation} and the twist formula give
\begin{align*}
 v(\psi(\Theta_{Y,Q}))
 &=v(\mathbf1(\Theta_{Y,\varnothing}))+(u_p+1)v_\iota(R_p(\vartheta,s)),\\
 v(\psi(\Theta_{Y,Q}))\le b_Y+\eta
 &\ \Longrightarrow\quad v_\iota(R_p(\vartheta,s))\le4v(q_{w_0}-1)+\eta.
\end{align*}
Here $|I_p|\le2$ and the integer $\operatorname{Nm}(Q)$ has valuation zero. This provides one group-ring system for each ramified pair and sign, before choosing the twists.

\subsection{Stable row lattices and finite local conditions}
The main Galois rows have ranks $n_s=r$ for the eigensystems of good forms on the final group, and $n_s=1$ for the main-pair lines. The finite set of rows must not depend on the choice of twist. Proposition~\ref{prop:r3-row-attachment} supplies the polarized attachment of the rank-$r$ rows and their type at the chosen places. For rows satisfying its level and type hypotheses, the tame inertial and scalar Frobenius identities follow. Residual absolute irreducibility and the full integral matrix span additionally require the residual separation conditions of the following calculation. Proposition~\ref{prop:actual-row-weights} computes the normalized Hodge--Tate jumps, and the trace calculation below supplies the conjugate-inverse scalar. The following two estimates describe their effect on the Selmer datum.

\begin{proposition}[Attached rows and the chosen-place type]\label{prop:r3-row-attachment}
Let $\pi$ be a cuspidal automorphic representation of the definite unitary group $U(W_m)$ of rank $r=3^u$ over $F$ that contributes to the good space, with the regular weight of the good forms, level the stabilizer of the unimodular lattice at every finite place not above $M$, and at a chosen split place $w$ a $\operatorname{GL}_r(\mathcal O_{E_w})$-type inflated from the cuspidal representation $\sigma_\theta$ of $\operatorname{GL}_r(k_w)$ attached to a character $\theta$ of $k_{w,r}^\times$ of order $q^r-1$, where $k_{w,r}$ is the extension of $k_w$ of degree $r$ and $q=|k_w|$. Let $\ell$ be a prime and $\iota:\overline{\Q}_\ell\simeq\C$. There is a continuous representation $\rho_\pi:G_E\to\operatorname{GL}_r(\overline{\Q}_\ell)$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item $\rho_\pi^c\simeq\rho_\pi^\vee\chi_{\rm cyc}^{1-r}$, and $\rho_\pi$ is attached to the Hecke eigenvalues of $\pi$ at the split places where $\pi$ is unramified.
\item $\rho_\pi$ is unramified at every place not above $M\ell$, and crystalline at every place above $\ell$ when $\ell\nmid M$.
\item If $w\nmid\ell$, then $\rho_\pi|_{G_{E_w}}$ is irreducible and isomorphic to $\operatorname{Ind}_{W_{E_{w,r}}}^{W_{E_w}}\tilde\chi$ for a tamely ramified character $\tilde\chi$ of the Weil group of the unramified extension $E_{w,r}$ of degree $r$, with $\tilde\chi|_{I}=\theta\circ\lambda$, where $\lambda:I_{E_w}\to k_{w,r}^\times$ is the tame character. Consequently a tame generator $I$ acts with eigenvalues $\alpha^{q^j}$, $0\le j<r$, where $\alpha=\theta(\lambda(I))$ has order $q^r-1$, arithmetic Frobenius permutes the eigenlines cyclically, and the $r$-th power of Frobenius acts by a scalar.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Base change.} Since $U(W_m)(\mathbb R)$ is compact and $[F:\Q]\ge2$, Labesse's base change \cite{Labesse} gives an automorphic representation $\Pi=\Pi_1\boxplus\cdots\boxplus\Pi_s$ of $\operatorname{GL}_r(\mathbb A_E)$ with $\Pi_i$ discrete and conjugate self-dual, $\Pi_v\simeq BC(\pi_v)$ where $\pi$ is unramified, and $\Pi_w\simeq\pi_w$ at every split place $w$, where $U(W_m)(F_v)\simeq\operatorname{GL}_r(E_w)$. By \cite{MW} each $\Pi_i$ is the Langlands quotient $\operatorname{Sp}(\mu_i,b_i)$ of a product of twists of a cuspidal $\mu_i$.

\emph{Cuspidality.} The proof of Theorem~\ref{thm:equal-multiplicities} shows that $\pi_w$ contains the cuspidal type $\sigma_\theta$ on its $K(1)$-invariants and is therefore not a subquotient of a representation parabolically induced from a proper Levi subgroup; it is supercuspidal. If $s\ge2$, or $s=1$ and $b_1\ge2$, then $\Pi_w$ is a subquotient of a representation induced from a proper Levi subgroup. Hence $s=1$, $b_1=1$, and $\Pi=\mu_1$ is cuspidal and conjugate self-dual. The weight of the good forms is regular, so $\Pi$ is regular algebraic. The parity condition for C-algebraicity holds with no additional twist: the cuspidal block has $N_0=d=r$ and $b=1$, so $N_0-b-d+1=0$.

\emph{Galois representation.} For a regular algebraic conjugate self-dual cuspidal $\Pi$ of $\operatorname{GL}_r(\mathbb A_E)$ over the CM field $E$, Chenevier and Harris \cite{ChenevierHarris} (in the form of \cite[Thm.~2.1.1]{BLGGT}) give $\rho_\pi:=r_\iota(\Pi)$ with $\rho_\pi^c\simeq\rho_\pi^\vee\chi_{\rm cyc}^{1-r}$, de Rham at $\ell$ with the Hodge--Tate weights of $\Pi_\infty$, and $\operatorname{WD}(\rho_\pi|_{G_{E_v}})^{\rm ss}\simeq\iota^{-1}\operatorname{rec}(\Pi_v|\det|^{(1-r)/2})^{\rm ss}$ at every finite $v$. This gives (i). At $v\nmid M\ell$, $\Pi_v$ is unramified because $\pi_v$ is spherical for a hyperspecial subgroup and $E/F$ is unramified; hence $\rho_\pi$ is unramified there by \cite{Caraiani12}. At $v\mid\ell$ with $\ell\nmid M$, $\Pi_v$ is unramified; \cite[Thm.~1.1]{BLGGTLocal} gives Frobenius-semisimple compatibility since odd rank is Shin-regular, so the Weil--Deligne representation is unramified with zero monodromy and $\rho_\pi|_{G_{E_v}}$ is crystalline. This gives (ii).

\emph{The chosen place.} By the level-zero theory of \cite{MoyPrasad96} for $\operatorname{GL}_r$, the supercuspidal $\pi_w$ containing $\sigma_\theta$ is the depth-zero representation attached to the admissible pair $(E_{w,r}/E_w,\chi)$ with $\chi$ tamely ramified, trivial on $1+\mathfrak p_{E_{w,r}}$, and $\chi|_{\mathcal O_{E_{w,r}}^\times}$ the inflation of a Frobenius conjugate of $\theta$. Bushnell and Henniart \cite{BushnellHenniartI} identify $\operatorname{rec}(\pi_w)$ with $\operatorname{Ind}_{W_{E_{w,r}}}^{W_{E_w}}(\mu\chi)$, where the rectifier $\mu$ is unramified with $\mu(\varpi)=(-1)^{r-1}$ in the unramified case \cite[Thm.~9.5]{AdrianRoe}. Twisting by the unramified character $|\det|^{(1-r)/2}$ gives an irreducible representation $\operatorname{Ind}\tilde\chi$ with $\tilde\chi|_I=\chi|_I=\theta\circ\lambda$ up to Frobenius conjugation. Compatibility at $w\nmid\ell$ gives $\operatorname{WD}(\rho_\pi|_{G_{E_w}})^{\rm ss}\simeq\operatorname{Ind}\tilde\chi$, which is irreducible. If $(r_w,N)$ is the Weil--Deligne representation, $\ker N$ is $W_{E_w}$-stable and nonzero; irreducibility of $r_w^{\rm ss}$ forces $r_w$ irreducible, so $\ker N$ is everything and $N=0$. Thus $\rho_\pi|_{W_{E_w}}\simeq\operatorname{Ind}\tilde\chi$. Restriction to inertia is $\bigoplus_{0\le j<r}\tilde\chi^{\varphi^j}|_I=\bigoplus_j(\theta\circ\lambda)^{q^j}$, so $I$ has eigenvalues $\alpha^{q^j}$. The order of $\alpha$ is the order of $\theta$, since $\lambda$ is surjective onto $k_{w,r}^\times$. Frobenius permutes the $r$ summands cyclically, and $\varphi^r\in W_{E_{w,r}}$ acts on the $j$-th summand by $\tilde\chi(\varphi^{-j}\varphi^r\varphi^j)=\tilde\chi(\varphi^r)$, a scalar.
\end{proof}

\paragraph{Stable models and the chosen-place density.}
Let $G_E$ be the absolute Galois group of $E$, $K_\ell=\operatorname{Frac}\mathcal O$, and $\rho_s:G_E\to\operatorname{GL}_{n_s}(K_\ell)$ a continuous row representation. For a free lattice $T_0\subset K_\ell^{n_s}$, compactness of $\rho_s(G_E)$ gives an integer $a\ge0$ with $\rho_s(g)T_0\subseteq\varpi^{-a}T_0$ for every $g\in G_E$. Put
\[
 T=\sum_{g\in G_E}\rho_s(g)T_0,\qquad
 T_0\subseteq T\subseteq\varpi^{-a}T_0,\qquad
 \rho_s(h)T=\sum_{g\in G_E}\rho_s(hg)T_0=T\quad(h\in G_E).
\]
As a submodule of a finite free module over a DVR, $T$ is free of rank $n_s$. Enlarge $K_\ell$ to contain the inertia eigenvalues at the chosen place and extend $T$ by scalars. The rank-one rows have full matrix span on every stable lattice. The following calculation gives the integral span for the good rank-$r$ rows, at the primitive normalized local label used in the construction.

Let $q$ be the norm of a designated chosen place away from $\ell$, $r=3^u$ with $u\ge1$ and $q\equiv1\pmod3$. Suppose the row at this place has inertia eigenvalues $\alpha^{q^j}$, $0\le j<r$, with $\alpha$ of order $q^r-1$, and arithmetic Frobenius cyclically permutes the corresponding eigenlines. Let $M_q=q^r-1$ and choose a generator $\zeta$ of the roots of unity of order $M_q$. If $\alpha=\zeta^e$ is primitive, $\gcd(e,M_q)=1$. A normalizing twist $\zeta^a$ of order dividing $Q_2$, with $Q_2^2\mid q-1$, satisfies $M_q/Q_2\mid a$. For every prime $p\mid M_q$,
\[
 v_p(M_q/Q_2)=v_p(M_q)-v_p(Q_2)\ge
 \begin{cases}v_p(Q_2)&p\mid Q_2,\\1&p\nmid Q_2.\end{cases}
\]
Hence $e+a\equiv e\not\equiv0\pmod p$ for every such $p$, so $\gcd(e+a,M_q)=1$.

Write $b_3=v_3(q-1)$. We compute the residual orbit length of the normalized label. For $\ell\ne3$, factorization gives
\begin{align*}
 q^{3^{j+1}}-1&=(q^{3^j}-1)(q^{2\cdot3^j}+q^{3^j}+1),\\
 v_3(q^{3^{j+1}}-1)&=v_3(q^{3^j}-1)+1=b_3+j+1,
\end{align*}
since $v_3(A^2+A+1)=1$ for $A\equiv1\pmod3$. Reduction preserves the $3$-primary component, of order $3^{b_3+u}$. The order of $q$ modulo this component is $r$: it divides $3^u$ and the valuation at $3^{u-1}$ is $b_3+u-1$. For $\ell=3$, choose a prime $d'\ne3$ dividing $q^{2r/3}+q^{r/3}+1$; such a prime exists since this integer has $3$-valuation one and exceeds $3$. Then
\[
 q^r\equiv1\pmod{d'},\qquad q^{r/3}\not\equiv1\pmod{d'},
\]
the latter because otherwise $d'\mid3$. Thus $\operatorname{ord}_{d'}(q)=r$. Reduction preserves the $d'$-primary component of $\alpha$, so in both cases the reduced orbit has length $r$.

Let $I$ and $F$ be the matrices of a tame generator and arithmetic Frobenius on the row. The differences of the eigenvalues $\alpha_j=\alpha^{q^j}$ are units. The projectors
\[
 P_j:=\prod_{\substack{0\le h<r\\h\ne j}}
       \frac{I-\alpha_h I_r}{\alpha_j-\alpha_h}\qquad(0\le j<r)
\]
therefore preserve every stable lattice (here $I_r$ denotes the identity matrix). They split it into rank-one summands. Index the summands in the direction of the Frobenius permutation and choose their generators $e_j$. Then $F e_j=u_j e_{j+1}$ with indices modulo $r$ and $u_j\in\mathcal O^\times$. For $0\le j,k<r$, with indices modulo $r$, we have
\[
 P_{j+k}F^kP_j e_i=\begin{cases}
 (\prod_{h=0}^{k-1}u_{j+h})e_{j+k}&i=j,\\0&i\ne j.
 \end{cases}
\]
The empty product at $k=0$ equals one. The $\mathcal O$-span of the group matrices is an algebra, and the displayed product of units is invertible in $\mathcal O$. In particular it contains the elementary matrix
\[
 E_{j+k,j}=\left(\prod_{h=0}^{k-1}u_{j+h}\right)^{-1}P_{j+k}F^kP_j.
\]
As $j,k$ range over $\{0,\ldots,r-1\}$, these matrices give a basis of $\operatorname{End}_{\mathcal O}(T)$. Moreover
\[
 F^r=\left(\prod_{j=0}^{r-1}u_j\right)I_r,
 \qquad \chi(\operatorname{Frob}_{\rm arith,q}^{\,r})=q^r.
\]
This proves the full integral matrix span and scalar Frobenius assertion at the primitive local type. At this primitive local type, $I^{(q^r-1)/(q-1)}$ acts by the scalar $\eta=\alpha^{(q^r-1)/(q-1)}$ of order $q-1$, since $q^j\equiv1\pmod{q-1}$ for $0\le j<r$. The prescribed prime satisfies $q\equiv1\pmod Q$, $Q=q_2^2$. The prime-to-$\ell$ part of $q-1$ is at least $2^{8(s+6)}$ for $\ell\ne2$ and at least $3^{2(s+6)}$ for $\ell=2$. As $2^s=m^{22}$ and $r\le3x^5$, both lower bounds exceed $4r+2$ for sufficiently large $x$. Reduction of $\eta$ has the prime-to-$\ell$ order, unchanged by raising to $\ell^a$. Thus
\[
 |(\eta^{\ell^a})^j-1|_\ell=1\qquad(a\ge0,\ 1\le j\le4r+2).
\]
This supplies the inertial scalar for Proposition~\ref{f2:prop:chebotarev-class} once the actual normalized rank-$r$ row has the stated primitive type. For the main-pair lines the same assertion uses the powers of the tame character, as in Proposition~\ref{f2:prop:inertial-scalar}. At least one of the two designated places avoids $\ell$. Proposition~\ref{prop:r3-row-attachment}(iii) identifies the inertia and Frobenius of the actual good row with this primitive type at every designated place prime to $\ell$.

The conjugate inverse has the required scalar as well. More generally, suppose
\[
 \operatorname{tr}\rho(g^c)=\chi(g)^{1-t'}
                  \operatorname{tr}\rho(g^{-1}),\qquad \rho(g)=yI.
\]
For every $x\in G_E$, apply this trace identity first to $x^cg^{-1}$ and then to $x^c$. It gives
\begin{align*}
 \operatorname{tr}\bigl(\rho(x)\rho((g^c)^{-1})\bigr)
 &=\chi(x)^{1-t'}\chi(g)^{t'-1}
                       y\operatorname{tr}\rho((x^c)^{-1})\\
 &=\chi(g)^{t'-1}y\operatorname{tr}\rho(x).
\end{align*}
The matrices $\rho(x)$ span $M_{n_s}(\mathcal O)$, and its trace pairing is perfect over $\mathcal O$: testing against $E_{ab}$ reads the $(b,a)$ entry. Consequently
\[
 \rho((g^c)^{-1})=\chi(g)^{t'-1}yI.
\]
For the inertial element above $M$ away from $\ell$, $\chi(g)=1$, so both elements act by the same scalar $y$. This is an integral matrix equality on every stable lattice, with no denominator from a chosen polarization isomorphism. It supplies the paired inertial rigidifier used below.

For a stable row lattice $T$, let $Z_w$ consist of the integral cocycles above $\ell$ whose rational classes belong to the Bloch--Kato finite local condition. Use the Hodge--Tate convention in which the cyclotomic character has jump $-1$. Assume the local condition has its usual de Rham dimension formula. At an embedding $\sigma$ let $J_\sigma$ be the row's jumps and $j_-(\sigma)=\#\{u\in J_\sigma:u<0\}$. The rank-$r$ rows have jumps $\lfloor t_0/2\rfloor-\epsilon_\sigma(a_i(v)+w_j(v))$; here $a_i(v)$ is the corresponding target weight coordinate and $w_j(v)$ the stage shift. The main line has jump $z-1-\epsilon_\sigma c_v$. Conjugation reverses $\epsilon_\sigma$ and fixes the remaining parameters.
\begin{lemma}\label{lem:cocycle-rank}
For these rows, $\sum_{w\mid\ell}\operatorname{rank}_{\mathcal O}Z_w\le n_s(\#\{w\mid\ell\}+f)$.
\end{lemma}
\begin{proof}
A finite set of topological generators in the local Galois quotient acting on the row and its cocycles gives a finite coordinate description. Integral cocycles form a torsion-free module and the rational finite condition defines a saturated submodule. The dimension formula for the finite local condition is $h^0+\dim D_{\rm dR}(T\otimes\operatorname{Frac}\mathcal O)/\mathrm{Fil}^0$; coboundaries have dimension $n_s-h^0$. Consequently
\begin{align*}
 \operatorname{rank}_{\mathcal O}Z_w
 &= (n_s-h^0)+\dim H^1_f(E_w,T[1/\ell])\\
 &=n_s+\sum_{\sigma\mid w}j_-(\sigma).
\end{align*}
Each complex embedding, composed with $\iota$, induces one place above $\ell$. For the rank-$r$ rows, writing $u_i(\sigma)$ for the displayed jump, we have
\[
 u_i(\sigma)+u_i(\bar\sigma)=2\lfloor t_0/2\rfloor\ge0,
 \qquad 1\le i\le r.
\]
For the main line the sum equals $2(z-1)\ge0$. Therefore $j_-(\sigma)+j_-(\bar\sigma)\le n_s$ in both cases, and
\[
 \sum_{w\mid\ell}\operatorname{rank}Z_w
 =n_s\#\{w:w\mid\ell\}+\sum_{\sigma:E\hookrightarrow\C}j_-(\sigma)
 \le n_s(\#\{w:w\mid\ell\}+f).
\] Conjugate self-duality without the specified jump sums would not give the inequality.
\end{proof}

Write $W_h=T/\varpi^hT$ and let $W_h^{Dc}$ denote its conjugate Tate dual. The quantity $\beta_T$ in the actual Selmer datum is the sum of three contributions, all measured in DVR lengths: the supremum of the mirror Hom lengths; the noncoefficient-place excess of the local cocycle lengths over $\operatorname{length}W_h$; and the two determinant orders at the common first tame generator $g_0$ and $g_0^{-c}$.

At the places away from $\ell$, assume that the row is unramified outside $M$. At each chosen place its inertial eigenvalues are nonidentity roots of orders dividing $q^j-1$ for some $1\le j\le rt_0$. Impose the same bound at the conjugate place and at $g_0$; we do not require $g_0$ to generate the row's inertial image.

The scalar Frobenius identity requires a common element whose actions on the row and its conjugate Tate dual are the scalar matrices
\[
 \alpha I_{n_s},\qquad q^{n_st'}\alpha I_{n_s},
 \qquad 1\le t'\le t_0,\quad\alpha\in\mathcal O^\times,
\]
where $q$ is a chosen residue cardinality. For the rigidifying inertial element require a scalar $\zeta$ with $\zeta^2-1\in\mathcal O^\times$, acting by the same scalar at the conjugate inverse.
\begin{lemma}\label{lem:trace-mirror}
Let $T,U$ be stable lattices of the same rank $n_s$, whose group actions span $M_{n_s}(\mathcal O)$ over $\mathcal O$. Put
\[
 I(T,U):=(\operatorname{tr}\rho_T(g)-\operatorname{tr}\rho_U(g):g\in G_E)\subseteq\mathcal O.
\]
For $h\ge1$, the length of $\operatorname{Hom}_{G_E}(T/\varpi^hT,U/\varpi^h U)$ equals $\min(h,\operatorname{ord}_\varpi I(T,U))$.
\end{lemma}
\begin{proof}
Let $A_j=\mathcal O/\varpi^j$ with $1\le j\le h$. If the two traces agree in $A_j$, a relation $\sum_{g\in B}a_g\rho_T(g)=0$ in $M_{n_s}(A_j)$, for a finite set $B\subset G_E$, gives
\[
 \operatorname{tr}\!\left(\sum_{g\in B}a_g\rho_U(g)\rho_U(x)\right)
 =\sum_{g\in B}a_g\operatorname{tr}\rho_T(gx)=0
 \qquad(x\in G_E).
\]
The matrices $\rho_U(x)$ span $M_{n_s}(A_j)$, whose trace pairing is perfect, as testing against elementary matrices shows. Thus the relation holds for $U$. Interchanging $T,U$ gives the converse and the map $\rho_T(g)\mapsto\rho_U(g)$ defines an algebra automorphism of $M_{n_s}(A_j)$. It sends the matrix units to a system $F_{ab}$. The modules $F_{aa}A_j^{n_s}$ are projective, mutually isomorphic, and have direct sum $A_j^{n_s}$, hence are free of rank one. If $v_1$ generates $F_{11}A_j^{n_s}$, then $v_a=F_{a1}v_1$ form a basis with $F_{ab}v_d=\delta_{bd}v_a$. The change of basis intertwines $T/\varpi^jT$ and $U/\varpi^jU$. Conversely, any isomorphism of those actions gives trace equality. We have proved
\[
 T/\varpi^jT\simeq U/\varpi^jU\quad\Longleftrightarrow\quad I(T,U)\subseteq\varpi^j\mathcal O.
\]
Full matrix span makes each residual action absolutely irreducible. By Schur's lemma the $\varpi$-socle of the finite Hom module has dimension at most one: multiplication by $\varpi^{h-1}$ identifies it with a subspace of the residual Hom. The elementary divisor theorem makes the Hom cyclic or zero. If it has positive length $j$, divide a generator by $\varpi^{h-j}$; the quotient gives an intertwiner modulo $\varpi^j$ with nonzero residual map, hence an isomorphism. Conversely an isomorphism at depth $j$ multiplied by $\varpi^{h-j}$ gives a Hom element of length $j$. This proves the formula.
\end{proof}

For a row of string length $t'$ the polarization is $T^c[1/\ell]\simeq T^\vee[1/\ell](1-t')$, so with $\chi$ the cyclotomic character,
\[
 \operatorname{tr}\rho_{T^{Dc}}(g)=\chi(g)^{t'}\operatorname{tr}\rho_T(g).
\]
Full integral span passes to $T^{Dc}$ by inversion, transpose, conjugation of the argument and multiplication by units. Lemma~\ref{lem:trace-mirror} therefore identifies the global term of $\beta_T$ with
\[
 \operatorname{ord}_\varpi\bigl((\chi(g)^{t'}-1)\operatorname{tr}\rho_T(g):g\in G_E\bigr).
\]
In particular, if $g_i$ acts by $\alpha_i I$ on $T$ and $\chi(g_i)=q_i^{n_s}$ at each eligible chosen place away from $\ell$, the mirror Hom is annihilated by $\gcd_{i:q_i\ne\ell}(q_i^{n_st'}-1)$. This estimate concerns an integral congruence ideal; equality of rational traces alone would not bound it without the integral matrix span.

\begin{proposition}\label{prop:selmer-cost}
Under these row conditions, $\operatorname{nlen}\beta_T\le(4f+3)n_s v(G_{\rm ch})$.
\end{proposition}
\begin{proof}
The scalar Frobenius annihilates the mirror Hom module by $1-q^{n_s t'}$. Residual absolute irreducibility gives at most one dimension in its $\varpi$-socle by Schur's lemma; the elementary-divisor theorem therefore makes the module cyclic or zero. The order of the annihilator bounds its length. Since $1\le n_st'\le rt_0$, the integer $q^{n_st'}-1$ divides the corresponding factor of $G_{\rm ch}$. This bounds the normalized global term by $n_s v(G_{\rm ch})$ (indeed by $v(G_{\rm ch})$).

At a place not above $\ell$, local duality and the local Euler characteristic formula give $\operatorname{length}Z^1-\operatorname{length}W_h=\operatorname{length}H^0(W_h^D)$. The local restriction module has no greater length. Smith normal form bounds the last term by the order of $\det(\rho(g)-1)$ for the chosen inertial element $g$. For a nonidentity root of unity $\eta$ of order $a$, the identity $\prod_{\xi^a=1,\xi\ne1}(1-\xi)=a$ gives $v(1-\eta)\le v(a)$. Hence each determinant costs at most $n_s v(G_{\rm ch})$. At most $4f$ places lie above the two primes in $M$. The same determinant estimate at $g_0,g_0^{-c}$ costs at most $2n_sv(G_{\rm ch})$. Adding the terms proves the bound. Lemma~\ref{lem:cocycle-rank} verifies the local rank requirement without a bound on crystalline torsion. Choose an $\mathcal O$-basis $z_1,\ldots,z_a$ of $Z_w$. A combination of these cocycles whose values are divisible by $\varpi$ is divisible by $\varpi$ in $Z_w$: division preserves the cocycle rule and the rational finite condition. Therefore the residual evaluation functionals span the dual of $Z_w/\varpi Z_w$. Choose $a$ evaluations (including coordinate projections) whose matrix on the basis has unit determinant. If $A$ is that matrix and $B_g$ the matrix of evaluation at $g\in G_w$, the finite local condition at depth $h$ consists exactly of the functions obeying $z(g)=B_g A^{-1}u\pmod{\varpi^h}$ for one vector $u\in(\mathcal O/\varpi^h)^a$. This also verifies compatibility of the local condition with division by $\varpi$ at successive torsion depths.
\end{proof}

\subsection{Integral local Galois representations}\label{sec:local-galois}
We separate the crystalline denominator estimate from Proposition~\ref{prop:selmer-cost}. Let $h_2=r^8$, and let $B_{\rm wt}$ denote the positive integer weight bound for the actual local row class. Define the integer and the local cost
\[
 A_{\rm wt}=(2B_{\rm wt})!\left(\prod_{\substack{u>0\;\mathrm{integer}\\ B_{\rm wt}-30h_2^3<u\le B_{\rm wt}+30h_2^3}}u\right)^{h_2^3},\qquad
 B_\ell=10^6\frac mk\bigl(B_{\rm wt}v_\ell(M)+v_\ell(A_{\rm wt})\bigr).
\]
\paragraph{Local supports of the common family.}
For a matching row of string length $1\le t'\le t_0$ write $R$ for the main rational representation and $R_0$ for its stable lattice. The twist has avatar $\psi$. The matching trace identity for the ambient representations $U_x$ is

\begin{equation}\label{eq:ambient-trace-match}
 \operatorname{tr}U_{x_0}(g)=\psi(g)\operatorname{tr}R(g)
                 +\sum_{a=0}^{t'-1}\chi(g)^{-a}\qquad(g\in G_E).
\end{equation}
We use the normalized automorphic attachment at each actual eigensystem $x$, including the nonmatching points. For this application the attachment must give semisimple representations with the same labelled Hodge jumps, crystallinity away from the original level $M$ above $\ell$, and potentially crystalline type at the chosen level places, with zero monodromy and the indicated finite tame inertia polynomials. In particular these requirements concern actual eigensystems, not arbitrary polynomial points from Section~\ref{sec:regular-specialization}.

To describe the rational attachment and its normalization, let $n_0$ be the rank of the ambient unitary group. Suppose base change at a constituent $\pi$ gives an isobaric sum $\Pi=\boxplus_{i\in I_0}\operatorname{Speh}(\mu_i,b_i)$ with $\mu_i$ conjugate-self-dual cuspidal of rank $d_i$ and $\sum_{i\in I_0}d_ib_i=n_0$. The discrete-spectrum theorem of M\oe glin--Waldspurger \cite{MW} identifies each block as the Langlands quotient with exponents $(b_i-1)/2-a$, $0\le a<b_i$. Labesse's theorem applies to every constituent of the definite space, including those at the additional finite levels used below. In fact, $[F:\Q]=[E^+:\Q]\ge576$ because $\mu_{5040}\subset E$, so the degree condition $[F:\Q]\ge2$ in \cite[\S5]{Labesse} holds. The real group is compact. Its irreducible representations are discrete series and are cohomological for their contragredient algebraic weights, and Labesse's condition $(*)$ is automatic for a compact real group, as stated immediately before his Corollary~5.3. The global quotient is compact, so the automorphic representations under consideration belong to the discrete spectrum. Corollary~5.3 gives base change locally at every unramified place and at every split place. The latter clause includes ramified split places; in particular it includes the chosen places, the twist places and all extra split levels in the clearing construction. Raising these finite levels changes neither the compact real group nor its cohomological weight. These facts verify the global hypotheses of the base-change theorem on each actual eigensystem. The local level membership is checked below.

Use the character $\upsilon$ of Lemma~\ref{lem:unramified-splitting}, with the same choice as in Section~\ref{sec:coherent-realization}. For the C-algebraic ambient infinitesimal character, the first exponents of $\mu_i$ lie in $(n_0-b_i)/2+\Z$ and are distinct, since they occur in the regular ambient multiset up to one shift. Define
\[
 \epsilon_i\in\{0,1\},\quad\epsilon_i\equiv n_0-b_i-d_i+1\pmod2,
 \qquad k_{ia}=\frac{b_i-1+d_i-n_0}{2}-a.
\]
The first exponents of $\mu_i\upsilon^{\epsilon_i}$ lie in $(d_i-1)/2+\Z$. This character twist preserves cuspidality, regularity and conjugate self-duality. The characters
\[
 \theta_{ia}:=\upsilon^{-\epsilon_i}|\cdot|^{k_{ia}}
\]
are algebraic: their complex exponents $k_{ia}\mp\epsilon_i/2$ are integers by the parity condition. At the opposite embedding the two exponents interchange. We have
\begin{align*}
 \theta_{ia}^c\theta_{i,b_i-1-a}&=|\cdot|^{d_i-n_0},\\
 (\mu_i\upsilon^{\epsilon_i}|\det|^{(1-d_i)/2})\otimes\theta_{ia}
 &=\mu_i|\det|^{(b_i-1)/2-a+(1-n_0)/2}.
\end{align*}
Thus the regular algebraic cuspidal Galois attachment (in the normalization of \cite[Thm.~2.1.1]{BLGGT}), applied to $\mu_i\upsilon^{\epsilon_i}$, and the algebraic Hecke-character avatars give the rational representation
\[
 R_\pi:=\bigoplus_{i\in I_0}\bigoplus_{a=0}^{b_i-1}
 r_\iota(\mu_i\upsilon^{\epsilon_i})\otimes\psi_{\theta_{ia}}.
\]
With geometric Frobenius and $\psi_{|\cdot|}=\chi$, the displayed identity of characters and the polarization of each cuspidal attachment give $R_\pi^c\simeq R_\pi^\vee(1-n_0)$. No fractional Tate twist enters the construction. At a split unramified place with unitary Satake parameters $\alpha_j$, $1\le j\le n_0$, the $j$-th normalized Hecke coefficient is
\[
 q^{j(j-1)/2}\,q^{j(n_0-j)/2}e_j(\alpha_1,\ldots,\alpha_{n_0})
 =q^{j(n_0-1)/2}e_j(\alpha_1,\ldots,\alpha_{n_0}).
\]
It is the coefficient with sign $(-1)^j$ of $X^{n_0-j}$ in the characteristic polynomial of geometric Frobenius. Semisimplicity, Chebotarev and Brauer--Nesbitt identify the attachment with the other semisimple representation having these Hecke polynomials.

At the chosen split places the actual finite type consists of the separable nontrivial labelled part and one completing unramified block. Here is the local calculation needed for zero monodromy. For a parahoric $P$ with Levi $M_P=\operatorname{GL}_{n_s}\times\operatorname{GL}_{t'}$ and pro-unipotent radical $P_1$, let $\rho_c$ be the labelled finite representation of $\operatorname{GL}_{n_s}(k_w)$ and $K(1)$ the principal congruence subgroup. Frobenius reciprocity and the depth-zero parahoric restriction formula give
\begin{align*}
 &\operatorname{Hom}_{\operatorname{GL}_{n_0}(k_w)}
  (\operatorname{Ind}_{P(k_w)}^{\operatorname{GL}_{n_0}(k_w)}(\rho_c\otimes\one),\pi_w^{K(1)})\\
 &\hspace{1em}\simeq\operatorname{Hom}_{M_P(k_w)}(\rho_c\otimes\one,\pi_w^{P_1})\\
 &\hspace{1em}\simeq\operatorname{Hom}_{M_P(k_w)}(\rho_c\otimes\one,(\pi_{w,U})^{M_{P,1}}).
\end{align*}
Here $\pi_{w,U}$ is the unnormalized Jacquet module for the unipotent radical, and $M_{P,1}$ is its Levi congruence subgroup. Nonvanishing of the left space is the required finite type membership.

Distinct irreducible factors of the separable label give depth-zero cuspidal factors in distinct inertial classes, none unramified. The completing block has a hyperspecial fixed vector. The Bernstein--Zelevinsky classification separates these inertial supports: the cuspidal factors cannot belong to a segment of length greater than one, and the completing block is spherical. Hence both have Weil--Deligne monodromy zero.

At an auxiliary twist prime the two blocks have the distinct inertial characters $\psi^{-1}$ and $1$; the same argument after the inverse determinant twist of the first block makes both blocks spherical. It gives
\[
 (R_\pi(g)-\psi(g)^{-1}I)(R_\pi(g)-I)=0
\]
on the corresponding inertia group, with the normalization of the local inverse character. To use these deductions for every eigensystem one must establish its indicated finite type and spherical membership at the other places and the normalized label on the constituent. Away from $\ell$, Theorem~\ref{f2:thm:lgc} identifies the full Frobenius-semisimplified Weil--Deligne representation. At a place above $\ell$ use the monodromy domination of \cite[Theorem~1.1]{BLGGTLocal} on each regular algebraic conjugate self-dual cuspidal constituent. Here is the precise consequence of that comparison. For an irreducible Weil representation $\sigma$, write the special-block lengths in its unramified-twist class in decreasing order as $m_1\ge m_2\ge\cdots$. Domination gives, in particular,
\[
 m_1\bigl(\mathrm{WD}(r_\iota(\mu_i\upsilon^{\epsilon_i})),\sigma\bigr)
 \le m_1\bigl(\operatorname{rec}(\mu_{i,w}\upsilon_w^{\epsilon_i}
                   |\det|^{(1-d_i)/2}),\sigma\bigr).
\]
The right side is one whenever this class occurs: the automorphic parameter just computed has zero monodromy, and its direct-sum decomposition into the twisted cuspidal parameters has zero monodromy on each summand. Thus all Galois special blocks have length one, so their nilpotent operators vanish. Twisting by $\psi_{\theta_{ia}}$ does not change block lengths; the nilpotent operator of $R_\pi$ is therefore zero. Domination also identifies the semisimplified Weil representations, so it gives the stated finite inertia roots. The attachments are de Rham and hence potentially semistable. Vanishing monodromy makes them potentially crystalline; at a spherical coefficient place the Weil parameter is unramified, so they are crystalline. At a chosen coefficient place they have the finite inertia type of the label. The following proposition verifies the required idempotent and spherical membership for the actual spaces used in the clearing argument.

\paragraph{The actual labelled spaces.}
We now verify the type membership in the preceding attachment argument. Fix a stage $1\le j\le m$, a tame auxiliary twist $\vartheta$, and a good tuple $c=(c_w)_{w\in C}$ at the chosen places. Let $n_s$ be the rank of the source of this lift, $t'$ its rank difference and $n_0=n_s+t'$ the rank of its definite target. Thus $(n_s,t')=(r,t_0)$ for a good descent and $(n_s,t')=(1,2z-1)$ for a main-pair lift. Write $\mu$ for the character of the lift, $\omega_w$ for its residue character at $w$, and $e_c=\prod_{w\in C}e_{c_w}$ for the finite central idempotent. On target forms, the finite group at a chosen place acts by
\[
 \Pi_w(g)f=\omega_w(\det g)\,R(\widetilde{\operatorname{diag}(g,1)})f.
\]
The lift of the residue matrix may be chosen in the integral local group; two such lifts differ by the principal congruence subgroup, which fixes the form. Hence this is a well-defined action. If $k$ is in the parahoric preserving the first $n_s$ coordinates, and its reduction on them is $g$, then the level-character relation gives
\begin{equation}
 R(k)f=\omega_w(\det g)^{-1}\Pi_w(g)f.                 \label{legacy:eq:8.A1}
\end{equation}
The completing block carries the trivial character. The scaled label $\widetilde c_w$ is obtained from $c_w$ by this inverse determinant character; its roots are the roots of $c_w$ multiplied by the residue-field name of $\omega_w^{-1}$.

\begin{proposition}[Type membership of the rows and of the ambient eigensystems]\label{prop:actual-labelled-rows}
Every Hecke system in the good space on $W_m$ has a nonzero eigenform with a good tuple of allowed separable chosen-place labels, with at least one primitive label above each of the two rational primes in $M$. For each fixed label tuple and lift, form the ambient space by imposing the lift's level character at the chosen and twist places and the condition $e_cf=f$. Permit extra level only at a finite set $S$ disjoint from the places above $\ell MN$. Every nonzero Hecke eigensystem in this ambient space, including a system that does not match a theta lift, satisfies the following assertions.
\begin{enumerate}[label=(\roman*)]
\item At a chosen place $w$, it has the parahoric type with labelled block $\widetilde c_w$ and a trivial block of size $t'$.
\item Away from $S$, the chosen and twist places, and their conjugates, it is spherical. At a twist place its two blocks have residue characters $\omega_w^{-1}$ and $1$.
\item The normalized attached representation has the common weight of this lift, and at a chosen place its finite period inertia is annihilated by the label $\widetilde c_w(X)(X-1)^{t'}$. At an auxiliary place its inertia satisfies
\[
 (U_x(g)-\psi(g)I)(U_x(g)-I)=0,
 \qquad \psi=\operatorname{av}(\vartheta^{-1}).
\]
At coefficient places away from $M$ it is crystalline, and at coefficient places above $M$ it is potentially crystalline of the displayed finite type. These conclusions use the attachment and local comparison established above.
\end{enumerate}
\end{proposition}
\begin{proof}
Choose a nonzero eigenvector $z$ in the good space for the given system. The good projector is the finite sum
\[
 e_0=\sum_{c\text{ good}}e_c,\qquad e_0z=z.
\]
At least one summand $z_c=e_cz$ is nonzero. The idempotents commute with the spherical Hecke algebra, so $z_c$ has the same Hecke system as $z$. The conversion of the compact real realization to algebraic forms is injective and intertwines every finite adelic translation. Denote it by $L$. Then $Lz_c\ne0$ has the same level and Hecke polynomials, and $e_cLz_c=Lz_c$. For every chosen $w$, $e_{c_w}Lz_c=Lz_c\ne0$, since $e_{c_w}e_c=e_c$. The defining character projection for $e_{c_w}$ is precisely the projection onto the finite representation with label $c_w$. Every label in a good tuple is allowed and separable, and above each of the two rational primes in $M$ at least one label is primitive. Since the two primes are distinct, at least one such primitive place is away from $\ell$. At that place the labelled representation is cuspidal and its character has full order $q^r-1$, so Proposition~\ref{prop:r3-row-attachment} applies to the global row. At the other chosen places we retain the full separable label, allowing several distinct irreducible factors.

For the ambient assertion it is useful to describe the space before choosing an eigensystem. Let $\mathscr F$ be the algebraic forms of the target weight. On it let $\pi_A$ denote right translation through the components at the chosen and twist places and their conjugates. Let $K_A$ and $\eta_A$ be the prescribed level subgroup and character at these places, and set
\[
 \mathscr V=\{f\in\mathscr F:\pi_A(k)f=\eta_A(k)f\ (k\in K_A)\},
 \qquad
 \mathscr Y=\{f\in\mathscr V:e_cf=f\}.
\]
For a finite set $S$ as in the statement, intersect $\mathscr Y$ with the specified extra level at $S$ and with the hyperspecial level elsewhere; call the resulting space $\mathscr Y(S)$. The two local actions commute with translations at the remaining places. More explicitly, if $T$ commutes with all integral translations at $A$, then
\[
 \pi_A(k)Tf=T\pi_A(k)f=\eta_A(k)Tf,
 \qquad e_cTf=Te_cf=Tf.
\]
Thus changing the level at $S$, or applying a Hecke operator supported there, preserves both defining conditions of $\mathscr Y$. The image of the original type projection lies in $\mathscr Y(\varnothing)$ because its forms already have the prescribed level character, the projector is idempotent, and their components off $A$ have hyperspecial level.

Take a nonzero eigenform $f\in\mathscr Y(S)$. The equality $e_cf=f$ implies $e_{c_w}f\ne0$ at each chosen place. Equation~\eqref{legacy:eq:8.A1} now identifies its local parahoric action: on the labelled block it is the finite representation cut out by $e_{c_w}$, twisted by $\omega_w^{-1}\circ\det$, and on the complement it is trivial. The resulting label is $\widetilde c_w$. The lift-setting conditions say that $\widetilde c_w$ is separable and has no root $1$, so its irreducible factors and the completing trivial factor are in distinct inertial classes. This proves (i). At a twist place the opposite block parahoric is part of $K_A$ and its character is $\omega_w^{-1}$ of the determinant of the source block. This is exactly the two-character type in (ii). The spherical assertion follows from the defining hyperspecial condition of $\mathscr Y(S)$; it does not require that $f$ be a lift.

Apply the local calculation preceding the proposition to these actual types. The chosen-place factors give zero monodromy and the roots of $\widetilde c_w(X)(X-1)^{t'}$. At a twist place, $\omega_w$ is the local character of $\vartheta$, since the fixed chosen-place character is unramified there. Local reciprocity identifies the inverse character on inertia with $\psi$. The two-character type therefore gives the displayed quadratic annihilator. Conjugate self-duality transports both assertions to conjugate places, since $\psi((g^c)^{-1})=\psi(g)$ and the cyclotomic character is trivial on this inertia. The weight of every $f\in\mathscr Y(S)$ is the fixed algebraic weight of $\mathscr F$. The Hodge--Tate comparison gives the same labelled jumps for every such $f$, independently of its finite Hecke system. Finally $S$ and the twist places avoid $\ell MN$. At a coefficient place the form is consequently either spherical or of the chosen finite type, so the crystalline or potentially crystalline conclusions follow from the comparisons already used above. This proves (iii).
\end{proof}

There is also a fixed integral cost for selecting this space. Write $H_c=\prod_{w\in C}\operatorname{GL}_{n_s}(k_w)$ and $e_c=\sum_g a_g g$. Finite character orthogonality gives $|H_c|a_g$ algebraic integral. The determinant characters in $\Pi_w$ have finite order and hence are units at every finite embedding. Integral translations preserve the value lattice. Since $|H_c|\mid G_{\rm ch}$, for every integral form $f$,
\[
 G_{\rm ch}e_cf
  =\sum_g \frac{G_{\rm ch}}{|H_c|}\bigl(|H_c|a_g\bigr)
       \prod_w\omega_w(\det g_w)\,
          R(\widetilde{\operatorname{diag}(g,1)})f
\]
again is integral. This is the single type-projection loss used in the clearing argument. Raising the level at $S$ does not change it.

\paragraph{The same main representation for all tame twists.}
Let $b_w(i)$ be the Hecke system of the selected good source, and let $R^{\rm raw}$ be its rank-$r$ attachment. Put $t'=t_0$ and $a=(r-t')/2$. The parity of $r$ and $t'$ makes $a$ an integer. If $\mu_j$ is the untwisted lift character of weight $-w_j$, define the algebraic character and main representation
\[
 \theta_j(x)=\mu_j^{-1}(x/\bar x)|x|^a,
 \qquad R_j=R^{\rm raw}\otimes\operatorname{av}(\theta_j).
\]
The exponent of $\theta_j$ at $\sigma$ is $a+\epsilon_\sigma w_j$. Its conjugate product is $|\cdot|^{2a}$; thus the polarization of $R^{\rm raw}$ becomes
\[
 R_j^c\simeq R_j^\vee(1-r+2a)=R_j^\vee(1-t').
\]
At a chosen place this normalization scales the roots by exactly the inverse determinant character in Proposition~\ref{prop:actual-labelled-rows}. It introduces no extra ramification off the chosen places.

We check the matching with every tame twist, rather than defining a new row after the twist has been selected. At a split place of norm $q$ outside all levels, let $H_w(X)$ be the degree-$n_0$ Hecke polynomial of a nonzero lifted eigenform. For a space character $\xi$ at rank $N$, use the scalar
\[
 F_N(\xi;w)=\xi(\varpi_w/\bar\varpi_w)\,
                \upsilon(\varpi_w)^{-N}q^{N/2},
 \qquad \nu_w=F_r(\mu_W;w),\quad \nu'_w=F_{n_0}(\mu_V;w).
\]
These are the normalized space-character scalars of the theta Hecke identity. Comparing its coefficient of degree $n_0-1$ gives
\begin{equation}
 -[X^{n_0-1}]H_w(X)
  =q^{t'}\frac{\nu_w}{\nu'_w}b_w(1)
      +\nu_w\sum_{e=0}^{t'-1}q^e.                    \label{legacy:eq:8.A2}
\end{equation}
Indeed the reciprocal Hecke polynomial is the product of the source polynomial at $q^{t'}\nu_wX/\nu'_w$ and $\prod_{e=0}^{t'-1}(1-\nu_wq^eX)$; both constant coefficients are one, so its linear coefficient is the sum of their linear coefficients. The ambient normalizing avatar has value $\nu_w^{-1}$ at this geometric Frobenius. The target rank $n_0=r+t'$ is even. Its space character is the rank twist of $\mu_j\vartheta$, so the two splitting-character powers cancel and
\[
 \nu'_w=(\mu_j\vartheta)(\varpi_w/\bar\varpi_w)q^{n_0/2}.
\]
Because $|\varpi_w|=q^{-1}$ and $t'-n_0/2=-a$, this gives the explicit cancellation
\[
 \frac{q^{t'}}{\nu'_w}
  =\vartheta^{-1}(\varpi_w/\bar\varpi_w)
          \mu_j^{-1}(\varpi_w/\bar\varpi_w)q^{-a}
  =\vartheta^{-1}(\varpi_w/\bar\varpi_w)\theta_j(\varpi_w).
\]
After applying $\iota$, local reciprocity identifies the last two factors with $\psi(\operatorname{Frob}_w)$ and $\operatorname{av}(\theta_j)(\operatorname{Frob}_w)$. All powers in this identity are integral because $2a=r-t'$. Since $\chi(\operatorname{Frob}_w)=q^{-1}$ in this convention, \eqref{legacy:eq:8.A2} becomes
\[
 \operatorname{tr}U_x(\operatorname{Frob}_w)
  =\psi(\operatorname{Frob}_w)\operatorname{tr}R_j(\operatorname{Frob}_w)
        +\sum_{e=0}^{t'-1}\chi(\operatorname{Frob}_w)^{-e}.
\]
The two sides are continuous class functions. Chebotarev density therefore gives the equality for every $g\in G_E$, which is \eqref{eq:ambient-trace-match}. Semisimplicity then gives the corresponding direct-sum isomorphism. The construction of $R_j$ precedes and is independent of $\vartheta$.

For a main pair $(\nu,z)$ the same argument starts from the trivial rank-one representation and its system $b_w(i)=1$. The rank difference is $t'=2z-1$, and $a=(1-t')/2=1-z$. If $-c_v$ is the weight of $\nu$, its normalized character has jump
\[
 0-(1-z+\epsilon_\sigma c_v)=z-1-\epsilon_\sigma c_v.
\]
Its source label is $X-1$; the normalizing character scales it by the same fixed chosen-place character as in the actual main-pair lift. Thus the rank-one row, its local type and the trace matching are also chosen once before the auxiliary twist. The rank-one period and the row use the same character $\nu$ and the same inverse avatar $\psi$.

Fix a place $w\mid\ell$ and write $e_w:E\hookrightarrow\overline{\Q}_\ell$ for the chosen chart. With a normal coefficient field containing the conjugates of $e_w(E)$, an embedding of the coefficient field of the form $\gamma=g|_{\operatorname{Frac}\mathcal O}$ determines the complex embedding $\sigma_\gamma=\iota^{-1}g^{-1}e_w$. This depends only on $\gamma$. The decomposition group of $w$ identifies with $G_{E_w}$, of index $d_w^0=[E_w:\Q_\ell]$ in $G_{\Q_\ell}$ in this chart. Let $J_\sigma$ denote the main jump multiset. Set
\[
 U_w(\gamma):=\operatorname{supp}\left(J_{\sigma_\gamma}\sqcup\{0,1,\ldots,t'-1\}\right).
\]
Equation \eqref{eq:ambient-trace-match} and semisimplicity identify $U_{x_0}$ with $\psi R\oplus\bigoplus_{a=0}^{t'-1}\Q_\ell(-a)$. The equality $\chi(g)^{-a}$ fixes the sign of the jump of the slot to be $a$. The auxiliary character is trivial on $G_{E_w}$, by the reciprocity calculation in Lemma~\ref{lem:auxiliary-class-character}; thus the integral row $T=\psi R_0$ has the same local action as $R_0$. Put $L_a=\mathcal O(-a)$, $0\le a<t'$.

Let $\mathcal C_w$ be the class of finite free $\mathcal O$-lattices with the indicated potentially crystalline period conditions and labelled jump support contained in $U_w$. At a coefficient place away from $M$ require crystallinity. At a chosen coefficient place require the inertia-annihilating polynomials of the normalized label, including its completing trivial roots. In particular the period action there is semisimple and annihilated by $X^{e'}-1$, where $e'=\operatorname{lcm}_{1\le j\le r}(\ell^j-1)$. A root of order dividing $\ell^j-1$ lies in the unramified degree-$j$ extension of $\Q_\ell$. Thus its minimal polynomial over $\Q_\ell$ has degree at most $j$ and integral coefficients. If $\alpha_i$ are the period roots, and $m_i(T)$ their monic minimal polynomials, then the annihilator
\[
 P(T):=\prod_{i=1}^{n_s+t'}m_i(T)\in\mathbb Z_\ell[T],\qquad
 \deg P\le(n_s+t')r\le D_0:=(r+t_0)r,
\]
annihilates the semisimple period action. Conjugation gives the inverse roots at the other chosen place. By Proposition~\ref{prop:actual-labelled-rows} and the weight calculation in Proposition~\ref{prop:actual-row-weights}, every ambient lattice in the fixed type space, the main lattice $T$, and every slot $L_a$ belong to $\mathcal C_w$. This includes every additional level used in the clearing construction, since those places avoid $\ell MN$. Membership of a nonmatching point uses its common normalized weight and type; no decomposition into the selected summands at that point is required.

\paragraph{The integral extensions needed for the cup estimate.}
For $Y\in\mathcal C_w$ let $P_Y=Z_f(Y)$ be its finite free module of integral finite-condition cocycles. On $Y\oplus P_Y$ the formula
\[
 g\cdot(y,c)=(gy+c(g),c)
\]
defines the universal extension. Over a crystalline chart, choose for each integral basis element $c_j\in P_Y$ an element $b_j$ of $B_{\rm cris}\otimes Y[1/\ell]$ with $c_j(g)=gb_j-b_j$ on the chart. Extending $b(c_j)=b_j$ linearly, the vectors $(-b(c),c)$ split the extension over the period ring, since
\[
 g(-b(c),c)=(-gb(c)+c(g),c)=(-b(c),c).
\]
This proves crystallinity on the chart and adds only zero to the labelled jump support. The same construction applies to the fixed side $L^D$ for $L=T$ or $L_a$. For an invariant pairing $Y\otimes L^D\to(\mathcal O/\ell^h)(1)$ let $W=(Y\otimes L^D)^D$ and lift the corresponding invariant of $W/\ell^hW$ to $b\in W$. The invariance modulo $\ell^h$ gives $gb-b\in\ell^hW$. Define
\begin{align*}
 c_b:G_w&\longrightarrow W, &c_b(g)&:=\ell^{-h}(gb-b),\\
 c_b(gg')&=\ell^{-h}(gg'b-gb)+\ell^{-h}(gb-b)
           =g c_b(g')+c_b(g) &&(g,g'\in G_w).
\end{align*}
On $W\oplus\mathcal O$ let $g(w,a)=(gw+a c_b(g),a)$. In the rational extension the element $(-\ell^{-h}b,1)$ is invariant, since $-\ell^{-h}gb+c_b(g)=-\ell^{-h}b$. The denominator of this rational section divides $\ell^h$. Thus the rational extension splits and is crystalline on the chart. Its jumps have support in
\[
 \{0\}\cup\{-u-v-1:u\in\operatorname{supp}Y,\ v\in\operatorname{supp}L^D\}
\]
at each coefficient embedding. At a tame chart the inverse products of the two period root sets give the tensor-dual inertia eigenvalues. If the monic endpoint annihilators have degrees at most $D_0$, the polynomial formed from these inverse products has degree at most $D_0^2$ and integral coefficients: its roots are units and their multiset is Galois-invariant. The extension adds only trivial period roots. This constructs the lattices to which the integral lower-frame estimate must apply; it uses rational period splittings of integral lattices, rather than integral splittings of arbitrary torsion extensions.

For a fixed $L^D$, let $C_w(L^D)$ consist of the cocycles whose reductions pair to zero with the finite-condition cocycles of every $Y\in\mathcal C_w$, for every equivariant finite pairing into $(\mathcal O/\ell^h)(1)$ and every $h\ge1$. We retain the following quantitative inputs for the integral frames and cup computations. For the fixed side, write $\rho_L=\operatorname{rank}L$ and $\mu$ for the bound on its low-jump multiplicities at each embedding. In the few-low-jump branch, let $a_0,W_0$ be the prescribed depth and window parameters of the integral frame comparison. The deep-constant submodules on the fixed side must have total colength at most
\[
 11d_w^0\bigl(\mu(a_0+1)+\rho_L(W_0+1)\bigr)
\]
in normalized units and give the required cup vanishing uniformly against the other side and the pairing. For the uniform-exponent branch the input is $\ell^{H_0}Z_f(L^D)\subseteq C_w(L^D)$. Its colength is at most $2d_w^0\rho_L H_0$, because the finite-condition rank formula gives $\operatorname{rank}Z_f(L^D)\le(1+d_w^0)\rho_L$. For the first bound, Theorem~\ref{f2:pr6:th:few} constructs the intersection of the fixed-side conditions over the chart letters and bounds its colength. Lemma~\ref{f2:lem:letter-count}(iii) converts the letter multiplicities to the displayed normalized bound. The intersection is chosen before the test lattice $Y$, its pairing and the finite depth; Theorem~\ref{f2:thm:attachment}(C) places it in $C_w(L^D)$.

Write $\lambda_\ell=v_\ell(A_{\rm wt})$ and $x_L=1$ for the main row, $x_L=t_0$ for a slot. The remaining nonchosen-prime cup estimate at these supports is the bound

\begin{equation}\label{eq:cup-nonchosen-input}
 10^5d_w^0\left(\rho_L m\left\lfloor\frac{2\lambda_\ell}{kt_0}\right\rfloor
          +\left\lfloor\frac{\rho_Lm}{kx_L}\right\rfloor\lambda_\ell\right)
\end{equation}
for the normalized colength of $C_w(L^D)$. The main side uses the actual dual support $\{-u-1:u\in J_\sigma\}$ and the slot uses $\{-a-1\}$; the latter needs the nonpositive-slot zero-defect alternative, not the main-row low-multiplicity count. In the case $\lambda_\ell=0$ the input is the zero-defect assertion. At a chosen coefficient prime the tame chart has ramification $e'$ and residue degree $\operatorname{lcm}(1,\ldots,r)$. The parameter inequality $\ell>r$ makes its index prime to $\ell$. Restriction and corestriction on the cup group multiply by that index, a unit. Hence a cup exponent on the chart descends before multiplying by the rank of the fixed cocycle module. The required integral tame exponent is $3r^2(D_0+1)^2+150(W_0+\eta_0+1)$ with the actual window and height parameters $W_0,\eta_0$ of the frame comparison. The corresponding size comparison must pay at most $d_w^0\rho_L B_\ell/x_L$ at the original coefficient place. We have reduced the comparison to these quantitative integral estimates at the constructed extensions. In particular, rational comparison theorems alone do not imply the integral bounds.

At the nonchosen-prime bound \eqref{eq:cup-nonchosen-input} the numerical deduction is
\[
 10^5d_w^0\left(\frac{2\rho_Lm\lambda_\ell}{kt_0}
                    +\frac{\rho_Lm\lambda_\ell}{kx_L}\right)
 \le3\cdot10^5d_w^0\frac{\rho_Lm\lambda_\ell}{kx_L}
 \le d_w^0\frac{\rho_LB_\ell}{x_L}.
\]
Together with the chosen-place input this gives the per-place comparison

\begin{equation}\label{eq:crystalline-contract}
 \begin{split}
 \operatorname{nlen}(Z_f(T^D)/C_w(T^D))&\le d_w^0 n_s B_\ell,\\
 \operatorname{nlen}(Z_f(L_a^D)/C_w(L_a^D))&\le d_w^0 B_\ell/t_0.
 \end{split}
\end{equation}
The relation comparison below applies to this single fixed-side submodule at all finite depths. The class and extension calculations establish the reduction to the integral period-ring and cup estimates. Corollary~\ref{f2:cor:crystalline-contract} below derives \eqref{eq:crystalline-contract} under its stated weight, class and period-ring hypotheses.

\paragraph{Relation cocycles and the finite local condition.}
Fix a local Galois group $G_w$ and a finite list of integral matrix representations $\rho_i$. Put $\mathscr A=\bigoplus_i\operatorname{End}_{\mathcal O}(T_i)$ with left multiplication action, and $j(g)=(\rho_i(g)-1)_i$. Let $z$ be a cocycle into $L_h=L/\varpi^h L$ satisfying every integral linear relation among the $j(g)$. The following argument transfers the relation-defined cocycles to the crystalline lattice class without asserting crystallinity of arbitrary torsion extensions.
\begin{lemma}\label{lem:augmentation-pushout}
Some full lattice $Y\subset\mathscr A[1/\ell]$ and equivariant map $b:Y\to L_h$ satisfy $b(j(g))=z(g)$, with $j$ an integral rational coboundary in $Y$.
\end{lemma}
\begin{proof}
Let $I=\sum_g\mathcal O j(g)$. The relations define $b_I:I\to L_h$. The identity $s j(g)=j(sg)-j(s)$ and the cocycle identity give stability and equivariance. By Smith normal form choose $N_0$ with $I\cap\varpi^{N_0}\mathscr A\subset\varpi^h I$. On $Y=I+\varpi^{N_0}\mathscr A$ define $b(i+\varpi^{N_0}a)=b_I(i)$. The containment gives well-definedness. The identity tuple belongs to $Y[1/\ell]=\mathscr A[1/\ell]$, and its rational coboundary is $j$. The rational representation has the jump support of the direct sum of the original representations with multiplicities. In particular its Hodge--Tate jumps are not the differences of jumps of the endomorphism representation under conjugation.
\end{proof}

Let $L^D=L^*(1)$ and let $C_w(L^D)$ be the submodule of integral finite-condition cocycles whose cup tests vanish against all lattices of the actual common class. Assume the class contains the full lattices of Lemma~\ref{lem:augmentation-pushout} for the chosen matrix rows. The universal tests concern equivariant finite pairings into $(\mathcal O/\ell^j)(1)$ for every $j\ge1$.

\begin{lemma}[Passage from rational-prime depth to uniformizer depth]\label{lem:cup-uniformizer}
The preceding universal cup tests also apply to every equivariant pairing into $(\mathcal O/\varpi^h)(1)$, for every integer $h\ge1$.
\end{lemma}
\begin{proof}
Choose $j$ such that $e_\mathcal O j\ge h$, where $e_\mathcal O=\operatorname{ord}_\varpi(\ell)$. The coefficient map
\[
 J:\mathcal O/\varpi^h\longrightarrow\mathcal O/\ell^j,
 \qquad a\longmapsto (\ell^j/\varpi^h)a
\]
is a well-defined injection of $\mathcal O$-modules. It induces an injection on $H^2(G_w,\cdot(1))$: the invariant isomorphism of finite local Tate duality identifies this map with $J$ on the coefficient quotients. Given an equivariant pairing $b:Y\otimes L^D\to(\mathcal O/\varpi^h)(1)$, the composite $J(1)b$ factors through the modules at depth $\ell^j$ and is one of the universal pairings there. For integral cocycles $c_Y,c$ the naturality of cup product gives
\[
 H^2(J(1))\bigl(b_*[c_Y\smile c]\bigr)
 =(J(1)b)_*[c_Y\smile c]=0.
\]
Injectivity gives the assertion. Only the coefficient of the pairing is multiplied by $\ell^j/\varpi^h$; multiplying both input cocycles would not give this conclusion.
\end{proof}

Write $N_h$ for the restrictions of the relation cocycles to $G_w$. The finite-condition comparison is

\begin{equation}\label{eq:dual-defect-colength}
 \operatorname{length}\bigl(N_h/(N_h\cap\overline{Z_f(L)})\bigr)
 \le\operatorname{length}\bigl(Z_f(L^D)/C_w(L^D)\bigr).
\end{equation}
To prove it, put $V_L=L[1/\ell]$ and define $F(L)$ as the inverse image of $H_f^1(G_w,V_L)$ in $H^1(G_w,L)$. Let $A_h,B_h$ be the reductions of $F(L),F(L^D)$ in $H^1(G_w,L_h)$ and $H^1(G_w,L_h^D)$, respectively. Finite local Tate duality pairs these two ambient cohomology modules perfectly; one can compose the coefficient pairing with a perfect additive trace character from the inverse different of the coefficient field. All lengths below use uniformizer units and all rational dimensions use the coefficient field.

The long exact sequence for multiplication by $\varpi^h$ on $L$ gives the injection $H^1(G_w,L)/\varpi^h\hookrightarrow H^1(G_w,L_h)$ and the exact sequence from invariants to $H^1(G_w,L)[\varpi^h]$. The module $F(L)$ is saturated and contains torsion, because it is the inverse image of a rational vector subspace. Hence
\begin{align*}
 \operatorname{length} A_h
 &=h\dim H_f^1(G_w,V_L)+t_h(L),\\
 \operatorname{length} H^0(G_w,L_h)
 &=h\dim H^0(G_w,V_L)+t_h(L),\qquad
 t_h(L):=\operatorname{length} H^1(G_w,L)[\varpi^h].
\end{align*}
The two analogous equalities hold for $L^D$. For the actual de Rham rational representations the Bloch--Kato dimension formula gives
\[
 \dim H_f^1(G_w,V_L)=\dim H^0(G_w,V_L)+\dim D_{\rm dR}(V_L)/\operatorname{Fil}^0.
\]
The tangent dimensions of $V_L,V_L^*(1)$ sum to $d_w^0\operatorname{rank}L$ by the dual filtration. The local Euler characteristic and finite duality then imply
\begin{align*}
 \operatorname{length} A_h+\operatorname{length} B_h
 &=\operatorname{length} H^0(G_w,L_h)+\operatorname{length} H^0(G_w,L_h^D)
       +hd_w^0\operatorname{rank}L\\
 &=\operatorname{length} H^1(G_w,L_h).
\end{align*}
The two images cup to zero by rational Bloch--Kato local duality and torsion-freeness of $H^2(G_w,\mathcal O(1))$. Perfectness and the length equality give $A_h=B_h^\perp$.

Let $B'_h$ denote the image of $C_w(L^D)$ in $B_h$. Lemmas~\ref{lem:augmentation-pushout} and \ref{lem:cup-uniformizer} show that the image of $N_h$ in cohomology lies in $(B'_h)^\perp$. Therefore
\[
 \operatorname{length}\bigl((B'_h)^\perp/A_h\bigr)
 =\operatorname{length}(B_h/B'_h)
 \le\operatorname{length}\bigl(Z_f(L^D)/C_w(L^D)\bigr).
\]
All torsion-level coboundaries lift to integral coboundaries. Thus passage to cocycles gives precisely \eqref{eq:dual-defect-colength}. The quotient by the simultaneous finite local conditions injects into the direct sum of these local quotients over $w\mid\ell$. Every continuous cocycle from a profinite group to a discrete divisible module has finite torsion depth by compactness. The uniform bound therefore passes to the increasing union over depths, rather than accumulating a separate charge at each depth.

\begin{lemma}\label{lem:crystalline-sum}
If \eqref{eq:crystalline-contract} holds for a main row and at most $t_0$ slots, their total local contribution is at most $4fn_sB_\ell$. The sum of these allowances per unit of main rank is
\[
 4f\cdot10^6\frac mk\bigl(B_{\rm wt}\log M+\log A_{\rm wt}\bigr).
\]
\end{lemma}
\begin{proof}
Sum $d_w^0$ over $w\mid\ell$ to get $2f$. The total is at most $2f(n_s+t_0/t_0)B_\ell\le4fn_sB_\ell$. Unique factorization gives the sum after multiplication by $\log\ell$. The local product in $A_{\rm wt}$ remains the actual product, even when an endpoint bound suffices in the global logarithmic estimate.
\end{proof}

\section{Auxiliary primes, descent and regular specialization}\label{sec:regular-descent}

\subsection{Auxiliary primes and local linear conditions}\label{sec:tied-primes}
Let $S_0$ contain the places above $\ell$, the original level primes and all primes that the subsequent prime triangle must avoid. Let $g_0$ be the common generator at a chosen place away from $\ell$. We choose the rigidifier $\gamma_*$ for each row at a level place away from $\ell$, as in Proposition~\ref{prop:selmer-cost}. Fix a finite set of rows $(T_i)_{i\in\mathcal I}$, their finite local conditions, and group-ring systems $(Y)_{Y\in\mathcal Y}$ of \eqref{eq:twist-system-evaluation}. Choose an integer $H$ greater than $1+\max_{i\in\mathcal I}\operatorname{nlen}\beta_{T_i}$. Enlarge $\mathcal O$ by an unramified extension so that its residue field has cardinality greater than $2n_i e_H+1$ for every $i\in\mathcal I$, where $n_i=\operatorname{rank}T_i$ and $e_H=\operatorname{ord}_\varpi(\ell^H)$. The stable lattices, finite local conditions and normalized costs remain fixed during specialization.

For a finite set $T'$ of places, write $\mathbb A(T')$ for the subgroup of finite ideles that are units outside $T'$. We take $T'$ invariant under conjugation and containing the places above $\ell$. The characters below factor through norm-one classes by the map $x\mapsto x/\bar x$. We require them to kill $\mathbb A(T')$ at ideles whose component at the new prime is congruent to one. In particular they kill every idele supported above $\ell$; this assertion is stronger than unramifiedness there.

\begin{lemma}\label{lem:auxiliary-class-character}
Suppose $E^\times\mathbb A(T')=\mathbb A_{E,f}^\times$. Let $P\notin T'$ be a prime distinct from $\bar P$ with $q_P\equiv1\pmod{\ell^N}$. Suppose a Frobenius at $P$ fixes the $\ell^N$-th roots of the $T'$-units. Then there is a continuous anticyclotomic character $h_P:G_E\to\Z/\ell^N\Z$ with $h_P(\gamma_P)=1$ on a tame generator, ramified only at $P,\bar P$, and trivial on the decomposition groups of the places in $T'$.
\end{lemma}
\begin{proof}
For a discrete logarithm $\lambda:k_P^\times\to\Z/\ell^N\Z$, define $\theta_0(x)=\lambda(x_P\bmod P)$ on $\mathbb A(T')$. Choose the generator of the cyclic quotient so that the tame generator $\gamma_P$ corresponds by local reciprocity to a unit of logarithm one. If $u\in E^\times\cap\mathbb A(T')$, choose $y$ with $y^{\ell^N}=u$. Our Frobenius condition and reduction at $P$ give
\[
 y^{q_P}\equiv y\pmod P,\qquad
 u^{(q_P-1)/\ell^N}\equiv1\pmod P.
\]
Thus the residue of $u$ belongs to $(k_P^\times)^{\ell^N}$ and $\theta_0(u)=0$. The equality $E^\times\mathbb A(T')=\mathbb A_{E,f}^\times$ extends $\theta_0$ uniquely to a character $\theta$ of the finite idele classes. Its kernel contains an open congruence subgroup. Define $h_P$ through reciprocity by
\[
 h_P(\operatorname{Art}(x))=\theta(x/\bar x).
\]
Then $h_P(g^c)=-h_P(g)$; here $c$ acts on $G_E$ by conjugation by a fixed complex conjugation. At a unit $u_P$ supported at $P$, $(u_P/\bar u_P)_P=u_P$, so $h_P(\gamma_P)=1$. Local units outside $P,\bar P$ map to zero. At $w\in T'$ both an idele supported at $w$ and its conjugate have component one at $P$. Local reciprocity and continuity give $h_P|_{G_{E_w}}=0$ on the entire decomposition group.
\end{proof}

We use the following simultaneous form of the prime choice. Let $B$ be a finite conjugation-invariant set disjoint from $T'$ and the coefficient places. For an element $g$ of the closed normal subgroup generated by the inertia groups at $B$, and an open neighborhood $W$ of $g$ in $G_E$, choose $T'$ to generate the ideal class group while avoiding $B$. The finiteness of the class group and the existence of primes in each ideal class permit this enlargement. Let $K'/E$ be the finite Galois extension obtained by adjoining $\mu_{\ell^N}$ and the $\ell^N$-th roots of a finite generating set of the $T'$-units. It is unramified outside $T'$, by Kummer theory. Hence $g$ fixes $K'$. Take a finite Galois extension $K''/E$ containing $K'$ whose kernel lies in $g^{-1}W$. Chebotarev's theorem gives primes $P$ of norm a rational prime, outside any prescribed finite set, with Frobenius conjugacy class that of $g|_{K''}$. Indeed the prime ideals of residue degree greater than one over $\Q$ have density zero among prime ideals of $E$. Choosing the prolongation above $P$ fixes a representative of the desired Frobenius class. We may exclude all primes over the rational primes of $S_0$ and over the earlier auxiliary rational primes, and all primes ramified in $E/E^+$. For such degree-one primes $P\ne\bar P$. Since Frobenius fixes $\mu_{\ell^N}$, $q_P\equiv1\pmod{\ell^N}$; Lemma~\ref{lem:auxiliary-class-character} applies. If $\varphi$ is a lift of arithmetic Frobenius, replace it by $\varphi\gamma_P^{-h_P(\varphi)}$, which still belongs to $W$ since $P$ is unramified in $K''$. We obtain $h_P(\varphi_P)=0$.

\paragraph{Tied local conditions.}
Take a first prime $P_0$ with Frobenius $\varphi_{P_0}$ in a sufficiently small neighborhood of $g_0$, using the preceding argument with the chosen inertia group at $w_0$ outside $T'$. Let $\mathcal J$ be a finite set of auxiliary split primes containing $P_0$. For each $v\in\mathcal J$ use an arithmetic Frobenius lift $\varphi_v$, tame generator $\gamma_v$, and a character $h_v$ of order $\ell^N$ as above. At each prime $v$ choose a slope $s_{v,i}\in\mathcal O$ for each row $T_i$. The first slopes are zero, $s_{P_0,i}=0$. At $v\ne P_0$ impose the character conditions

\begin{equation}\label{eq:tied-character-values}
 \begin{split}
 h_{P_0}(\varphi_v)&=1,\\
 h_u(\varphi_v)&=0\quad(u\in\mathcal J\setminus\{P_0\}),\\
 h_u(\gamma_v)&=\delta_{uv}\quad(u\in\mathcal J).
 \end{split}
\end{equation}
The inertia identity in \eqref{eq:tied-character-values} holds also at $v=P_0$, since each character is unramified at every other auxiliary prime. We choose a nonzero slope for row $i$ only at primes where $\rho_i(\varphi_v)$ and $\rho_i(\varphi_v^{-c})$ reduce to the identity modulo $\ell^H$; we write $g^{-c}:=(g^c)^{-1}$. All row representations are unramified at the auxiliary primes before twisting. In the descent below we can preserve the conditions on earlier Frobenii when adding a new prime: include every earlier nonfirst prime and its conjugate in $T'$, while excluding the first prime and the original chosen level primes. The new character kills the decomposition groups at the earlier nonfirst primes, by Lemma~\ref{lem:auxiliary-class-character}. At $P_0$ the system requires no value $h_u(\varphi_{P_0})$ for $u\ne P_0$. The new character is unramified at every earlier auxiliary prime. This choice of $T'$ will also occur in the mirror argument.

For a row $i$ and $1\le a\le e_H$, write $W_a=T_i/\varpi^aT_i$. Let $S_i(\mathcal J; a)$ be the module of continuous cocycles $z:G_E\to W_a$ with the following conditions: $z(\gamma_*)=0$, the prescribed finite conditions at $w\mid\ell$, unramifiedness outside the original ramification set and $\mathcal J\cup\overline{\mathcal J}$, and

\begin{equation}\label{eq:tie-cocycle}
 z(\gamma_v)=s_{v,i}z(\varphi_v),\qquad
 z(\gamma_v^{-c})=s_{v,i}z(\varphi_v^{-c})\qquad(v\in\mathcal J).
\end{equation}
We use $S_i(\mathcal J\cup\{P\},\mathcal J;a)$ for the module permitting ramification at $P,\bar P$ but imposing ties only at $\mathcal J$. A zero slope imposes unramifiedness at that prime. Indeed the row is unramified there; every cocycle restricts to a homomorphism on inertia with values in $W_a$, kills wild inertia (of residue characteristic different from $\ell$), and is determined on the $\ell$-primary tame quotient by its value at $\gamma_v$. These modules are finite, by the finite-quotient argument of Proposition~\ref{prop:finite-presentation} (applied to the untwisted row).

\begin{lemma}\label{lem:tame-cocycle}
Let a cocycle $z$ take values in a finite $\ell$-primary module with action $A$. At a prime of norm $q_P\equiv1\pmod{\ell^N}$ suppose that $A(\gamma)$ is a scalar $\alpha$ and $\sum_{j=0}^{\ell^N-1}\alpha^j=0$. If wild inertia acts trivially, then
\[
 (A(\varphi)-I)z(\gamma)=(\alpha-1)z(\varphi).
\]
The same formula holds for the pair $\varphi^{-c},\gamma^{-c}$, with $\alpha$ replaced by its scalar at $\gamma^{-c}$.
\end{lemma}
\begin{proof}
Wild inertia contributes zero to the cocycle because it is a pro-group of order prime to $\ell$. In the tame quotient $\varphi\gamma=\gamma^{q_P}\varphi$. The geometric sum condition implies $\alpha^{\ell^N}=1$ and gives
\begin{align*}
 z(\gamma^{q_P})&=\sum_{j=0}^{q_P-1}\alpha^j z(\gamma)=z(\gamma),\\
 z(\varphi\gamma)&=z(\varphi)+A(\varphi)z(\gamma),\\
 z(\gamma^{q_P}\varphi)&=z(\gamma)+\alpha z(\varphi).
\end{align*}
Equating the last two expressions gives the result. The conjugate arithmetic pair obeys the same relation. For the inverse-conjugate pair, use $q_P^{-1}$ on the $\ell$-primary tame quotient; it is congruent to one modulo $\ell^N$. Both the action and the cocycle on the tame quotient have period dividing $\ell^N$ under the geometric sum hypothesis. Thus the same computation applies.
\end{proof}

\subsection{The bounded descent}\label{sec:bounded-descent}
The slopes in \eqref{eq:tie-cocycle} allow us to reduce the sizes of the Selmer modules simultaneously without making the number of new primes depend on $N$. The following linear algebra argument uses lengths in uniformizer units.
\begin{lemma}\label{lem:tilting}
Let $C$ be a finite $\mathcal O$-module and $a,b:C\to(\mathcal O/\varpi^h)^d$ two linear maps. For all but at most $d$ residues $u\bmod\varpi$,
\[
 \operatorname{length}\ker(ua-b)
 \le\operatorname{length}\{x\in\ker a:b(x)\in a(C)\}.
\]
\end{lemma}
\begin{proof}
Put $C'=\sum_{u\in\mathcal O}\ker(ua-b)$. Then $b(C')\subseteq a(C')$. Let $\Lambda$ be the inverse image of $a(C')$ in $\mathcal O^d$ under reduction, and let $\pi:\Lambda\to a(C')$ be reduction. The free module $\Lambda$ has rank $d$. Choose lifts $\sigma:\Lambda\to C'$ and $V:\Lambda\to\Lambda$ with $a\sigma=\pi$ and $\pi V=b\sigma$. If $u$ avoids the roots of the reduction of $\det(XI_d-V)$, the map $uI_d-V$ is invertible on $\Lambda$ and
\[
 (ua-b)\sigma=\pi(uI_d-V):\Lambda\twoheadrightarrow a(C').
\]
Consequently $(ua-b)(C')=a(C')$ and
\[
 \operatorname{length}\ker(ua-b)|_{C'}
 =\operatorname{length}C'-\operatorname{length}a(C')
 =\operatorname{length}\ker a|_{C'}.
\]
The kernel on the left equals the kernel on $C$, by the definition of $C'$. On the right $b(C')\subseteq a(C)$, which proves the inequality.
\end{proof}

For an untwisted row $T_i$ and a new auxiliary prime $P$ with both Frobenius actions equal to the identity modulo $\ell^H$, put
\[
 a(z)=(z(\gamma_P),z(\gamma_P^{-c})),\qquad
 b(z)=(z(\varphi_P),z(\varphi_P^{-c})).
\]
Apply Lemma~\ref{lem:tilting} to $C=S_i(\mathcal J\cup\{P\},\mathcal J;h)$ at every depth $1\le h\le e_H$, with $d=2n_i$. Its kernel $\ker a$ is $S_i(\mathcal J;h)$. At all depths, the number of bad residues for $u$ is at most $2n_i e_H$; the residue cardinality assumption permits one unit $u$ that avoids them all. Add $P$ with slope $s_{P,i}=u^{-1}$ in row $i$, zero slopes in the other rows. For row $i$ the new length at each depth is at most the old length, and at any depth for which $b(S_i(\mathcal J;h))\not\subseteq a(C)$ it is strictly smaller. For other rows the new tie of slope zero preserves the unramified condition. Thus, if such a failure occurs at any row and depth,

\begin{equation}\label{eq:descent-length}
 \sum_{i\in\mathcal I}\sum_{h=1}^{e_H}\operatorname{length}S_i(\mathcal J\cup\{P\};h)
 <\sum_{i\in\mathcal I}\sum_{h=1}^{e_H}\operatorname{length}S_i(\mathcal J;h).
\end{equation}

\paragraph{Dual Selmer conditions.}
For the chosen row write $W=W_h$ and $W^D=W_h^*(1)$ for the finite Tate dual, with the coefficient pairing into $(\mathcal O/\varpi^h)(1)$. The trace pairing from the inverse different gives the usual finite character dual. The rigidifier $\gamma_*$ acts on $W$ by $\zeta$ with $\zeta-1$ a unit; each cohomology class has a unique cocycle representative satisfying $z(\gamma_*)=0$. Indeed replacing $z$ by $z-(\rho(g)-I)v$ with $v=(\zeta-1)^{-1}z(\gamma_*)$ gives that representative. Let $L_w\subseteq H^1(E_w,W)$ be the local conditions on the row and $L_w^\perp$ their exact annihilators under Tate duality. The ties are conditions on cohomology classes: at nonzero slope the entire local action is trivial, and at slope zero the restriction to inertia vanishes on every coboundary. The finite conditions above $\ell$ contain coboundaries.

The finite Poitou--Tate Euler characteristic formula (the Greenberg--Wiles formula, \cite[Prop.~1.6]{Wiles}) gives

\begin{equation}\label{eq:gw-formula}
 \frac{\#H^1_{\mathcal L}(E,W)}{\#H^1_{\mathcal L^\perp}(E,W^D)}
 =\frac{\#H^0(E,W)}{\#H^0(E,W^D)}
 \prod_{w}\frac{\#L_w}{\#H^0(E_w,W)}.
\end{equation}
Here the local product includes the archimedean factors; outside the finite ramification set the unramified local condition gives ratio one. Both global $H^0$ groups vanish, since $\gamma_*$ acts by $\zeta$ and $\zeta^{-1}$ respectively. At a complex place the factor is $1/\#W$. At $w\mid\ell$ let $a_w=\operatorname{rank}Z_w$. The image of $Z_w$ in local cocycles has cardinality at most $|\mathcal O/\varpi^h|^{a_w}$, and the coboundaries have cardinality $\#W/\#H^0(E_w,W)$. Hence
\[
 \prod_{w\mid\ell}\frac{\#L_w}{\#H^0(E_w,W)}
 \le |\mathcal O/\varpi^h|^{\sum_{w\mid\ell}a_w-n_i\#\{w:w\mid\ell\}}
 \le (\#W)^f.
\]
The complex factors cancel this bound. At a nonzero slope prime the local action is trivial and the tame cocycle is determined by its unrestricted Frobenius value, its inertia value being the given multiple. Since $q_P\equiv1\pmod{\ell^N}$ and $N>H$, the local tame relation imposes no further restriction on these values. Its local ratio is one. At the original ramified primes away from $\ell$ the local excess in Proposition~\ref{prop:selmer-cost} bounds the log-cardinality ratio. If $b_{\rm loc}(T_i)$ denotes the sum of those local excesses in DVR lengths, \eqref{eq:gw-formula} gives

\begin{equation}\label{eq:dual-length-count}
 \operatorname{length}S_i(\mathcal J;h)
 \le\operatorname{length}H^1_{\mathcal L^\perp}(E,W^D)+b_{\rm loc}(T_i).
\end{equation}

\paragraph{Restriction to a common kernel.}
Put $U=\ker(\rho_i\bmod\ell^H,\chi\bmod\ell^N)$, a normal subgroup of $G_E$. The restriction of a dual cocycle to $U$ is an equivariant homomorphism to $W^D$. Inflation--restriction injects $H^1(E,W^D)$ into $\operatorname{Hom}_{G_E}(U,W^D)$: the image of $\gamma_*$ is central in $G_E/U$ (its two components are a scalar and one), and for a cocycle $d$ on the quotient the relation $g\gamma_*=\gamma_*g$ gives
\[
 (\zeta^{-1}-1)d(g)=(\rho_{W^D}(g)-I)d(\gamma_*).
\]
The invertible scalar on the left makes $d$ a coboundary. Write $D_i(\mathcal J;h)$ for the image of the dual Selmer group under restriction. We use $y$ for an element of this image, or its unique rigidified global representative when evaluating outside $U$. At $P_0,\bar P_0$ the original ties are unramified, so the dual condition is also unramified; in particular $y$ vanishes on inertia at those places.

\begin{lemma}\label{lem:mirror-descent}
Suppose some $z\in S_i(\mathcal J;h)$ has a unit coordinate in one of its values. Assume that at every admissible new prime $P$ at which both Frobenius actions are trivial modulo $\ell^H$, there exists $z'\in S_i(\mathcal J\cup\{P\},\mathcal J;h)$ such that
\[
 (z'(\gamma_P),z'(\gamma_P^{-c}))=(z(\varphi_P),z(\varphi_P^{-c})).
\]
Then there is an injection of $\mathcal O$-modules
\[
 D_i(\mathcal J;h)\hookrightarrow\operatorname{Hom}_{G_E}(W,W^{Dc}).
\]
Here the two tame generators at conjugate places use inverse-conjugate transport and the dual pairing uses the common local reciprocity convention.
\end{lemma}
\begin{proof}
Let $H_1$ be the closed normal subgroup generated by the commutators $[g,\gamma_*]$ and $[g,\gamma_*^c]$ for $g\in G_E$, where $[g,t]=gtg^{-1}t^{-1}$. The row and its conjugate send $\gamma_*$ and $\gamma_*^c$ to scalars; hence $H_1\subseteq U\cap U^c$. All characters kill commutators. The cocycle identity and the rigidification give
\[
 z([g,\gamma_*])=(1-\zeta)z(g),\qquad
 \rho_i(g)z(g')=z(gg')-z(g).
\]
The span of $z(G_E)$ is invariant under the full matrix algebra and contains a primitive vector by hypothesis, so it is $W$. As $1-\zeta$ is a unit, $z(H_1)$ spans $W$ as well.

For $y\in D_i(\mathcal J;h)$ define, with the Tate pairing into the common cyclic coefficient module,
\[
 \Psi(u,v)=\langle z(u),y(v)\rangle-\langle z(v^c),y(u^c)\rangle
 \qquad(u,v\in H_1).
\]
This function is biadditive because both actions are trivial on $H_1$ and $H_1^c$. We establish $\Psi(u,u)=0$. Fix $u\in H_1$ and choose a new prime with Frobenius arbitrarily close to $\gamma_{P_0}u$. To apply the prime-choice argument preceding \eqref{eq:tied-character-values}, include the earlier nonfirst primes and coefficient primes in $T'$, but avoid the primes supporting $\gamma_*,\gamma_*^c,\gamma_{P_0}$. The element $\gamma_{P_0}u$ lies in the closed normal subgroup generated by inertia at the excluded primes. Its $h_{P_0}$-value is one, and its other old character values are zero. Thus a sufficiently small neighborhood enforces \eqref{eq:tied-character-values}, the two trivial Frobenius actions, and the equalities of the finitely many cocycle values of $z,y$ at the target and its conjugate. The new character kills decomposition groups at the earlier nonfirst primes, so all earlier character conditions persist.

Let $z'$ be the cocycle in the hypothesis at this new prime. The global cup product of $z'$ with the dual class has local invariants whose sum vanishes. At every old place the invariants vanish by the local annihilator condition; outside the allowed set the two classes are unramified. At $P$ the dual class is unramified and the local row action is trivial. The local cup of a ramified class with an unramified class evaluates, up to the common unit specifying the tame generator, as $\langle z'(\gamma_P),y(\varphi_P)\rangle$. At $\bar P$, take the inverse-conjugate pair. Complex conjugation inverts the chosen roots of unity in the target of the Tate pairing, and the two inversions of generator and Frobenius cancel in the bilinear expression. Thus the two local invariants have opposite coefficients relative to the common pairing. Their sum gives
\[
 \langle z'(\gamma_P),y(\varphi_P)\rangle
 =\langle z'(\gamma_P^{-c}),y(\varphi_P^{-c})\rangle.
\]
This local computation uses the same generators in the ties and the Tate pairing. In particular the assertion would not follow from unrelated choices of scalar normalizations at $P$ and $\bar P$. Substituting the defining property of $z'$ and using $z(\varphi_P^{-c})=-z(\varphi_P^c)$, $y(\varphi_P^{-c})=-y(\varphi_P^c)$ on $U\cap U^c$, we obtain $\Psi(\varphi_P,\varphi_P)=0$ (using the same formula for $\Psi$ on $U\cap U^c$). At the target $\gamma_{P_0}u$ the inertia values of both classes are zero, including their conjugates. The prescribed equality of evaluations then gives $\Psi(u,u)=0$.

Biadditivity now gives $\Psi(u,v)=-\Psi(v,u)$. Conjugation by $\gamma_*$ on $H_1$ scales the $z$-values by $\zeta$ and the $y$-values by $\zeta^{-1}$. At the conjugate arguments the scalars are the inverses, since $\rho_i(\gamma_*^{-c})=\zeta I$. In particular
\begin{align*}
 \Psi(\gamma_*u\gamma_*^{-1},v)&=\zeta\Psi(u,v),\\
 \Psi(u,\gamma_*v\gamma_*^{-1})&=\zeta^{-1}\Psi(u,v).
\end{align*}
Alternation implies $(\zeta-\zeta^{-1})\Psi(u,v)=0$. The rigidifier condition $\zeta^2-1\in\mathcal O^\times$ makes $\Psi$ identically zero.

The rule $\eta_y(z(u))=y(u^c)$ extends to a linear map $W\to W^D$: if $\sum_{j\in A}a_jz(u_j)=0$ for a finite set $A$, then for every $v\in H_1$,
\[
 \left\langle z(v^c),\sum_{j\in A}a_jy(u_j^c)\right\rangle
 =\left\langle\sum_{j\in A}a_jz(u_j),y(v)\right\rangle=0.
\]
The vectors $z(v^c)$ span $W$, so perfectness makes the sum of the $y$-values zero. Equivariance gives $\eta_y(\rho_i(g)z(u))=\rho_{W^D}(g^c)\eta_y(z(u))$. Thus $\eta_y$ takes values in the conjugate Tate dual as a $G_E$-map. If $\eta_y=0$, then $y$ kills $H_1$. For $u\in U$ one has $[u,\gamma_*]\in H_1$ and
\[
 y([u,\gamma_*])=(1-\zeta^{-1})y(u).
\]
Hence $y=0$. The rule $y\mapsto\eta_y$ gives the claimed injection.
\end{proof}

\begin{proposition}\label{prop:bounded-tied-descent}
For every sufficiently large $N>H$ there is a set $\mathcal J$ satisfying \eqref{eq:tied-character-values} and $|\mathcal J|\le1+B_0$, where
\[
 B_0:=\sum_{i\in\mathcal I}\sum_{h=1}^{e_H}\operatorname{length}S_i(\varnothing;h).
\]
The fully tied modules at depth $e_H$ have length at most the sum of the global mirror and noncoefficient local terms of $\beta_{T_i}$ for every row $i$.
\end{proposition}
\begin{proof}
Choose $P_0$ and its zero slopes. Then the fully tied module agrees with the original module. Whenever the hypothesis of Lemma~\ref{lem:mirror-descent} fails for a primitive cocycle in any row and at any depth, apply the length decrease \eqref{eq:descent-length}. This terminates after at most $B_0$ steps, independently of $N$. At a terminal depth with a primitive cocycle, \eqref{eq:dual-length-count} and Lemma~\ref{lem:mirror-descent} give the claimed bound. If every cocycle at some depth has all its coordinates divisible by $\varpi$, multiplication by $\varpi$ identifies that module with the module at the previous depth. For the finite conditions above $\ell$ this follows from the unit evaluation minor in Proposition~\ref{prop:selmer-cost}; the remaining relations are homogeneous, so dividing every value by $\varpi$ gives exactly the same conditions one depth lower. Repeating this argument reaches a depth with a primitive cocycle or the zero module. The global and local terms of $\beta_{T_i}$ bound every depth, so the bound follows also at $e_H$.
\end{proof}

\subsection{Simultaneous regular specialization}\label{sec:regular-specialization}
We first prove a polynomial avoidance lemma. For polynomials over the valuation ring of $\overline\Q_\ell$ write $v_\rho(P)=\min_i(v(c_i)+i\rho)$ if $P(X)=\sum_i c_iX^i$. Let $\rho_h=1/\varphi(\ell^h)$.
\begin{lemma}\label{lem:roots-count}
Given $0<\delta<1$, $\rho>0$ and $B_0\ge0$, choose $h_0$ with
\[
 B_0<\delta\sum_{\substack{1\le h\le h_0\\\rho_h\le\rho}}(h+1)^{-1}.
\]
If $v_\rho(P)\le B_0$, some primitive $\ell^h$-th root $\zeta$ with $h\le h_0$ and $\rho_h\le\rho$ satisfies $v(P(\zeta-1))\le v_{\rho_h}(P)+\delta$.
\end{lemma}
\begin{proof}
Factor $P$ into a constant, monic factors for integral roots $\alpha$, and factors $1-X/\alpha$ for roots of negative valuation. Gauss multiplicativity gives $v_\rho(P)\ge\sum_{v(\alpha)\ge0}\min(v(\alpha),\rho)$, since the remaining constant has nonnegative valuation. For $v(y)=\rho_h$, only roots of valuation $\rho_h$ can increase $v(P(y))$ beyond $v_{\rho_h}(P)$. Denote their multiset by $R_h$. The preceding inequality gives $\sum_{\rho_h\le\rho}|R_h|\rho_h\le B_0$. Choose $h$ with $|R_h|\rho_h(h+1)\le\delta$.

For $\alpha\in R_h$, all roots of $(1+\alpha+Y)^{\ell^h}-1$ are integral. Its linear coefficient has valuation $h$, since $1+\alpha$ is a unit. Gauss multiplicativity at radius one in valuation units yields
\[
 \sum_{\zeta^{\ell^h}=1}\min(v(\zeta-1-\alpha),1)\le h+1.
\]
Sum over $R_h$ and average over primitive roots to obtain one $\zeta$ with total truncated excess at most $\delta$. Since $\delta<1$, every summand equals its untruncated valuation. Thus $v(P(\zeta-1))-v_{\rho_h}(P)\le\delta$.
\end{proof}

\begin{theorem}\label{thm:common-roots}
Fix $s_0,m\ge1$, $\rho,\eta>0$ and bounds $b_i\ge0$. For every finite list of integral polynomials $P_i$ in at most $s_0$ variables, with points $x_i$ satisfying $v(x_{i,u})\ge\rho$ and $v(P_i(x_i))\le b_i$, one can choose primitive $\ell$-power roots $\zeta_u$ of bounded order such that
\[
 v(\zeta_u-1)\le\rho/m,\qquad
 v(P_i((\zeta_u^j-1)_u))\le v(P_i(x_i))+\eta\quad(1\le j\le m).
\]
The order bound depends only on the fixed numerical inputs, not the degrees of $P_i$.
\end{theorem}
\begin{proof}
First take $m=1$. Choose $\delta=\min(1,\eta)/(s_0+2)$. Choose the order bound by Lemma~\ref{lem:roots-count} using $B_0=\sum_i b_i+1$. Replace one coordinate at a time. At a given step let $g_i(Y)$ be the specialization of $P_i$ at its current point except for the coordinate $Y$. All coefficients remain integral. The Gauss valuation of $g=\prod_i g_i$ at $\rho$ is at most the sum of the valuations at the current points, at most $B_0$ by induction. Apply Lemma~\ref{lem:roots-count} to $g$. Each $v(g_i(\zeta-1))-v_{\rho_h}(g_i)$ is nonnegative, and their sum is at most $\delta$. As $v_{\rho_h}(g_i)\le v_\rho(g_i)$, each valuation increases by at most $\delta$, and the sum of valuations increases by at most $\delta$. This maintains the inductive bound and, after at most $s_0$ steps, proves the assertion.

For general $m$, include the polynomials $P_{i,j}(X)=P_i(((1+X_u)^j-1)_u)$ for all $i,j$. For every coordinate choose a root $x'$ of $(1+X)^j=1+x_{i,u}$ with valuation at least $v(x_{i,u})/j$; integrality of the roots and the constant coefficient prove existence, and $x'=0$ works when $x_{i,u}=0$. Apply the first part with $\rho/m$ and bounds $b_i$ for each $j$. All chosen roots work simultaneously.
\end{proof}

The following finite presentation explains why polynomial specialization does not require a family of Galois representations at non-root points. Fix continuous homomorphisms $h_u:G_E\to\Z/\ell^N\Z$ and a stable row representation $\rho_T$. For an integral point $x$, put $\psi_x(g)=\prod_u(1+x_u)^{h_u(g)}$ with exponents in $[0,\ell^N)$. Impose on functions $c:G_E\to(\mathcal O'/\ell^H)^n$ the equations
\[
 c(gg')=c(g)+\psi_x(g)\rho_T(g)c(g')
\]
and the specified inertia and local linear relations. Here $\mathcal O'$ extends $\mathcal O$ and $H$ is a positive integer. Call the resulting finite module $S(x)$.
\begin{proposition}\label{prop:finite-presentation}
There is a finite polynomial matrix $B(X)$ such that $S(x)$ is its kernel modulo $\ell^H$. The normalized length of $S(x)$ is the minimum valuation of the maximal column minors of $\binom{B(x)}{\ell^H I}$.
\end{proposition}
\begin{proof}
Let $G'$ be the open normal subgroup on which all $h_u$ vanish and $\rho_T\equiv1\pmod{\ell^H}$. In $G'$ take the closed subgroup generated by commutators, $\ell^H$-th powers and its intersections with inertia outside the prescribed finite ramification set. Call this subgroup $K'$. Class field theory gives finiteness of $G'/K'$; conjugation preserves $K'$. The equation on $G'$ is additivity, so every solution kills $K'$. The equation with $g'\in K'$ makes the solution constant on cosets of $K'$. The matrices $\psi_x(g)\rho_T(g)$ modulo $\ell^H$ are also constant on those cosets, whether or not they multiply. Hence the equations and the specified local linear relations give a matrix with finitely many columns indexed by the quotient $G_E/K'$. Noetherianity gives a finite set of rows. Conversely a vector satisfying the equations gives a function on the quotient satisfying all the conditions. Let $d_1,\ldots,d_k$ be the Smith factors of $B(x)$, with $d_j=0$ for any missing pivot. For a uniformizer $\varpi'$ of $\mathcal O'$ put $e_H=\operatorname{ord}_{\varpi'}(\ell^H)$. The kernel modulo $\ell^H$ has length
\[
 \sum_{j=1}^k\min(\operatorname{ord}_{\varpi'}d_j,e_H).
\]
The full-column determinantal ideal of the augmented matrix $\binom{B(x)}{\ell^H I_k}$ equals the product of the ideals $(d_j,\ell^H)$: row and column operations reduce $B(x)$ to its diagonal Smith matrix and preserve the minors' ideal. Its valuation is the displayed sum. Multiplying by $v(\varpi')$ proves the normalized formula.
\end{proof}

\paragraph{The radius of multiplicativity.}
For $0<\rho\le1$ and $v(\alpha-1)\ge\rho$, the binomial formula gives

\begin{equation}\label{eq:geometric-sum}
 \begin{aligned}
 \sum_{j=0}^{\ell^N-1}\alpha^j&=\sum_{k=1}^{\ell^N}\binom{\ell^N}{k}(\alpha-1)^{k-1},\\
 v\left(\binom{\ell^N}{k}(\alpha-1)^{k-1}\right)
 &\ge N-v(k)+(k-1)\rho\ge N\rho.
 \end{aligned}
\end{equation}
The last inequality uses $v(k)\le N$ and $k-1\ge v(k)$. For the exponents defining $\psi_x$, write $h_u(g)+h_u(g')=h_u(gg')+\ell^N\epsilon_u$ in the chosen integer representatives, with $\epsilon_u\in\{0,1\}$. Then
\[
 \psi_x(gg')=\psi_x(g)\psi_x(g')\prod_{u\in\mathcal J}(1+x_u)^{-\ell^N\epsilon_u}.
\]
At root points $x_u=\zeta_u-1$ this proves exact multiplicativity. At any point on the disk $v(x_u)\ge\rho$ with $N\rho\ge H$, equation \eqref{eq:geometric-sum} gives $v((1+x_u)^{\ell^N}-1)\ge(N+1)\rho\ge H$. Hence $\psi_x$ is multiplicative modulo $\ell^H$ there. Proposition~\ref{prop:finite-presentation} also applies to the linear system outside this disk, where the multiplicativity assertion need not hold.

\paragraph{The minor on a line through the first prime.}
For each row $T_i$ let $S_i(x)$ denote the finite system of Proposition~\ref{prop:finite-presentation}, with depth $\ell^H$, with rigidification and the original local conditions, permitting ramification at $\mathcal J\cup\overline{\mathcal J}$ but imposing none of the auxiliary ties. Every $h_u$ is trivial on the decomposition groups above $\ell$, so the same unit evaluation matrices define the local conditions at these places for every point $x$. At a level prime $\gamma_*$, all $h_u(\gamma_*)=0$, so rigidification still makes sense. Define
\[
 x_i(y)_{P_0}=y,\qquad x_i(y)_v=s_{v,i}y\quad(v\in\mathcal J\setminus\{P_0\}).
\]
For $v\ne P_0$ the character relations \eqref{eq:tied-character-values} imply at this point
\begin{align*}
 \psi_{x_i(y)}(\varphi_v)\rho_i(\varphi_v)&=(1+y)\rho_i(\varphi_v),\\
 \psi_{x_i(y)}(\gamma_v)\rho_i(\gamma_v)&=(1+s_{v,i}y)I.
\end{align*}
The same identities hold at the inverse-conjugate pair, since $h_u(g^{-c})=h_u(g)$. For $v(y)\ge\rho$ and $N\rho\ge H$, equation \eqref{eq:geometric-sum} and Lemma~\ref{lem:tame-cocycle} imply
\[
 ((1+y)\rho_i(\varphi_v)-I)z(\gamma_v)=s_{v,i}y\,z(\varphi_v)
 \pmod{\ell^H}.
\]
For the difference appearing in the tie we therefore obtain
\begin{align*}
 &((1+y)\rho_i(\varphi_v)-I)
       (z(\gamma_v)-s_{v,i}z(\varphi_v))\\
 &\qquad=s_{v,i}(1+y)(I-\rho_i(\varphi_v))z(\varphi_v)=0
 \pmod{\ell^H}.
\end{align*}
The last equality holds for slope zero and also for a nonzero slope by the condition on $\rho_i(\varphi_v)$. Apply the same calculation at $\bar v$. The joint map of tie differences thus takes values in the product of the kernels of the matrices $(1+y)\rho_i(g)-I$ for $g\in\{\varphi_v,\varphi_v^{-c}\}$ and $v\in\mathcal J\setminus\{P_0\}$. Its kernel is the system tied at all but the first prime. The normalized length of its image is at most $v(P_i^1(y))$, where
\[
 P_i^1(Y):=\prod_{v\in\mathcal J\setminus\{P_0\}}
       \prod_{g\in\{\varphi_v,\varphi_v^{-c}\}}
       \det((1+Y)\rho_i(g)-I).
\]
Each factor has degree $n_i$ with unit leading coefficient. Thus $v_\rho(P_i^1)\le2n_i(|\mathcal J|-1)\rho$.

At $y=0$ the system on the line is untwisted. Adding the two zero ties at $P_0$ costs at most the valuation of
\[
 \det(\rho_i(g_0)-I)\det(\rho_i(g_0^{-c})-I).
\]
Indeed $\varphi_{P_0}$ agrees with $g_0$ on the torsion row, and similarly at the inverse conjugate; the untwisted tame relation puts the inertia values in the respective kernels. The Smith factors bound their normalized lengths by those determinant orders, with the congruence modulus capping every length at $H$. Proposition~\ref{prop:bounded-tied-descent} and the definition of $\beta_{T_i}$ now bound the normalized length of the module tied at all but $P_0$ by $\operatorname{nlen}\beta_{T_i}$ at $y=0$.

Apply Proposition~\ref{prop:finite-presentation} to the latter system on the line, and take a full-column minor $P_i^0(Y)$ that attains the minimum at $0$. It satisfies $v(P_i^0(0))\le\operatorname{nlen}\beta_{T_i}$. For all $y$ on the disk we have proved
\[
 \operatorname{nlen}S_i(x_i(y))\le v(P_i^0(y))+v(P_i^1(y)).
\]
Choose $y_0$ of valuation $\rho$ attaining the Gauss valuation of $P_i^0P_i^1$; such a point exists since the residue field of $\overline\Q_\ell$ is infinite (one avoids the zeros of the reduction of the rescaled polynomial). The two individual valuations then equal their Gauss valuations. Consequently
\begin{align*}
 \operatorname{nlen}S_i(x_i(y_0))
 &\le v_\rho(P_i^0)+v_\rho(P_i^1)\\
 &\le\operatorname{nlen}\beta_{T_i}+2n_i(|\mathcal J|-1)\rho.
\end{align*}
A minor $P_{T_i}(X)$ of the full system attaining the minimum at $x_i(y_0)$ has that upper bound on its valuation there. It bounds the normalized length of $S_i(x)$ from above at every point $x$.

\paragraph{The line for the character measures.}
For a system $Y=(p,s)$ define $P_Y(X)$ by evaluating $\Theta_{Y,\mathcal J}$ with the function $\prod_{u\in\mathcal J}(1+X_u)^{h_u}$. Explicitly, if $\Theta_{Y,\mathcal J}=\sum_{a\in A}c_a[x_a]$, then
\[
 P_Y(X)=\sum_{a\in A}c_a\prod_{u\in\mathcal J}(1+X_u)^{h_u(\operatorname{Art}(x_a))}.
\]
At every root point this polynomial equals the evaluation of the group ring at the associated character. Restrict to the line $X_{P_0}=X$, $X_v=0$ for $v\ne P_0$. With $R_0(X)$ the analogous evaluation at modulus $\{P_0\}$, $j_0=|I_p|(|\mathcal J|-1)$ and
\[
 R_1(X)=\prod_{v\in\mathcal J\setminus\{P_0\}}
 \prod_{e\in I_p}\prod_{\epsilon\in\{-1,1\}}
 (1+X)^{\one_{\{\epsilon=-1\}}}
 \left(1-(\theta_Y(\varphi_v)(1+X))^\epsilon q_v^{-e}\right),
\]
iteration of \eqref{eq:twist-euler-relation} yields

\begin{equation}\label{eq:measure-line}
 (1+X)^{j_0}P_Y(X,0)\equiv R_0(X)R_1(X)
 \pmod{(1+X)^{\ell^N}-1}.
\end{equation}
For clarity, at each root point on this line the character factors through modulus $\{P_0\}$, and its value at every other $\varphi_v$ equals $1+X$ by \eqref{eq:tied-character-values}. Hence both sides agree at all $\ell^N$ distinct roots. Division by the monic polynomial $(1+X)^{\ell^N}-1$ over the coefficient ring proves the congruence. Each cleared Euler factor in $R_1$ is linear with unit coefficient of $X$: the two possibilities are $1-A(1+X)q_v^{-e}$ and $(1+X)-A^{-1}q_v^{-e}$, with $A=\theta_Y(\varphi_v)$ a unit. Therefore $v_\rho(R_1)\le2j_0\rho$.

Choose an integer $H'>1+\max_{Y\in\mathcal Y}b_Y$. In selecting $P_0$ we impose $v(\theta_Y(\varphi_{P_0})-\theta_Y(g_0))\ge H'$ for every $Y$, as well as the earlier finite row conditions. Continuity permits this finite list of conditions. As $q_{P_0}\equiv1\pmod{\ell^N}$ and $N\rho\ge H'$, the factors of $R_0(0)$ satisfy
\begin{align*}
 R_0(0)&=\mathbf1(\Theta_{Y,\varnothing})\mathcal E_Y(\theta_Y(\varphi_{P_0}),q_{P_0}),\\
 1-\theta_Y(\varphi_{P_0})^\epsilon q_{P_0}^{-e}
 &\equiv1-\theta_Y(g_0)^\epsilon\pmod{\ell^{H'}}.
\end{align*}
Both signs give valuation $v(1-\theta_Y(g_0))<H'$, so $v(R_0(0))=b_Y$. Put $s_0=2C(1+B_0)$, where $C\ge1$ bounds all $n_i$ and all $|I_p|$ in the finite lists. For $s_0\rho<1$ choose $y$ of valuation $\rho$ attaining the Gauss valuation of $R_0R_1$. Then
\[
 v(R_0(y)R_1(y))\le b_Y+2j_0\rho\le b_Y+s_0\rho < H'.
\]
The congruence error in \eqref{eq:measure-line} has valuation at least $N\rho\ge H'$ by \eqref{eq:geometric-sum}, and $1+y$ is a unit. Hence
\[
 v(P_Y(y,0))=v(R_0(y)R_1(y))\le b_Y+s_0\rho.
\]
This and the minor estimate use the same $\mathcal J$, but the points on the lines may depend on the row or system.

\paragraph{Finite and divisible coefficients.}
At a root point the functions in $S_i(x)$ satisfy the cocycle rule for an actual twist $\rho_i\otimes\psi_x$. Identifying $T_i'/\ell^HT_i'$ with the $\ell^H$-torsion of $T_i'[1/\ell]/T_i'$ by division by $\ell^H$ identifies the finite module with the $\ell^H$-torsion of the rigidified divisible Selmer module: the ramification and rigidification equations are homogeneous, and the saturated local coordinate relations above $\ell$ commute with this identification. Here $T_i'$ denotes the coefficient extension. If $v(P_{T_i}(x))<H$, every element of the divisible module is killed by $\ell^H$. Otherwise the cyclic module of an element of greater order has $\ell^H$-torsion of normalized length $H$, contradicting the minor bound. Thus the same minor bounds the normalized length of the divisible Selmer module.

\paragraph{One character and all its powers.}
The integer $s_0$ depends only on the finite rows, local data and systems, not on $N$ or $\rho$. For every rational $\rho>0$ with $s_0\rho<1$, we can choose $N$ large enough that $N\rho\ge\max(H,H')$, and construct the polynomials just proved. Their reference points have coordinate valuations at least $\rho$, and their valuation bounds are respectively $\operatorname{nlen}\beta_{T_i}+s_0\rho$ and $b_Y+s_0\rho$. This establishes the polynomial estimates at the specified row and group-ring hypotheses of Sections~\ref{sec:twist-measures} and~\ref{sec:tied-primes}.

Choose $0<\eta<2^{-\ell}$ and $s_0\rho\le\eta/2$ with $\rho<1$. First choose an order bound by Theorem~\ref{thm:common-roots}, using the valuation bounds $\operatorname{nlen}\beta_T+1,b_Y+1$ and error $\eta/2$. Then choose $N$ above that bound and take the tied-prime polynomials. For the roots of the theorem let $\psi=\prod_u\zeta_u^{h_u}$. All powers $\psi^j$, $1\le j\le m$, have the required Selmer and measure bounds. The inequality $\varphi(\ell^{h})\ge m/\rho>m$ ensures that $\zeta_u^j\ne1$; hence the powers remain ramified at every auxiliary prime. At its tame generator $\gamma_u$, $v(\psi^j(\gamma_u)-1)\le j v(\zeta_u-1)\le\rho$. Counting both conjugate places gives total ramification cost at most $s_0\rho$. Thus the construction treats the entire list at once and pays no factor equal to the number of rows or pairs.

Put $e'_\ell=(4f+3)r v_\ell(G_{\rm ch})+2^{-\ell}$. The preceding construction and Proposition~\ref{prop:selmer-cost} give a twist $\xi_\iota$ whose powers have normalized Selmer lengths and total auxiliary ramification cost at most $e'_\ell$. The bounds on the ramified ratios also fit $e'_\ell$ since $q_{w_0}-1$ divides $G_{\rm ch}$ and $4\le(4f+3)r$. In particular the inverse ratios have heights at most $x_1$ if $(4f+3)r\log G_{\rm ch}+2\le x_1$.

For the determinant calculation the common clearing exponent must be
\begin{align*}
 c_{\rm aux}&=8ft_0+2+(4t_0+1)h_2^{22}+h_2,\\
 C_\ell&=4fB_\ell+(1+2t_0)e'_\ell+t_0v_\ell(X_{\rm odd})+(c_{\rm aux}+2)v_\ell(G_{\rm ch}),\\
 \gamma_\ell&=(C_\ell+v_\ell(h_1))\log\ell.
\end{align*}
Here $X_{\rm odd}$ is the integer $X$ of Theorem~\ref{f2:odd:thm:oddclass8} for the conductor $\mathsf N=q_1d$ of $E$ (Lemma~\ref{f2:lem:field}) and $t=t_0$. It satisfies $X_{\rm odd}\le2^{4(q_1d+t_0+3)^{27}}h_E$, where $h_E$ is the class number of $E$.

\paragraph{Relations in the Hecke order.}
We prove the algebraic part of the clearing calculation before imposing its local automorphic conditions. This permits a common multiplier for all separating Hecke polynomials, including systems which do not arise as lifts. Fix a finite set $Y$ of eigensystems and let $\mathscr T\subset\mathcal O^Y$ be the finite $\mathcal O$-algebra generated by their integral Hecke eigenvalues. Enlarge the coefficient field $L_\ell=\operatorname{Frac}(\mathcal O)$ when necessary. Let $G_0$ be a group and $u_x:G_0\to\operatorname{GL}_q(L_\ell)$, $x\in Y$, representations whose characteristic polynomial coefficients belong to $\mathscr T$ as functions of $x$. Here $q$ is the ambient rank of the normalized Galois representations, not a residue-field cardinality. Put $S=\mathscr T[X_j:j\in J]$ for a finite ordered set $J$, and let
\[
 \rho:S[G_0]\longrightarrow M_q(L_\ell^Y[X_j:j\in J])
\]
be evaluation through the family $u_x$. We use the same letter for its entrywise action on matrices over the group ring. The variables $X_j$ occur in relations and need not specialize to characters.

\begin{lemma}[Characteristic coefficients over the Hecke order]\label{lem:ribet-characteristic}
For every square matrix $B$ over $S[G_0]$, the characteristic polynomial of the block matrix $\rho(B)$ has coefficients in $S$.
\end{lemma}
\begin{proof}
For a finite list of matrices $A_1,\ldots,A_v$ over a characteristic-zero algebra, and commuting variables $T_1,\ldots,T_v$, expand the formal logarithm of $\det(1-\sum_i T_iA_i)$ as
\[
 -\sum_{h\ge1}\frac1h\sum_{i_1,\ldots,i_h=1}^v
 T_{i_1}\cdots T_{i_h}\operatorname{tr}(A_{i_1}\cdots A_{i_h}).
\]
Group the words by their primitive cyclic word $w$ and its repetition number $b$. A primitive cyclic word of length $|w|$ has exactly $|w|$ distinct rotations; the trace is invariant under rotation. If $T_w$ and $A_w$ are the products associated to a representative of $w$, the logarithm becomes
\[
 -\sum_{[w]\,\mathrm{primitive}}\sum_{b\ge1}\frac{T_w^b}{b}\operatorname{tr}(A_w^b)
 =\sum_{[w]\,\mathrm{primitive}}\log\det(1-T_w A_w).
\]
Exponentiation yields the product formula as a formal power series, with only finitely many factors affecting any fixed degree. Express $\rho(B)$ as a finite sum of scalar multiples of $E_{ab}\otimes\rho(g)$, $g\in G_0$, where $E_{ab}$ is a matrix unit. A product of these block matrices is zero or $E_{ab}\otimes\rho(g')$. If $a\ne b$ its determinant factor is one; if $a=b$ its determinant factor reduces to the corresponding factor for $\rho(g')$. Each factor has coefficients in $S$ by the hypothesis on $u_x$. The formal product thus has coefficients in $S$, and specializing the finitely many $T_i$ to a common variable times their scalar coefficients proves the assertion. The formal logarithms take place over $L_\ell^Y$; their denominators do not appear in the determinant product over $S$.
\end{proof}

Let $\mathfrak J\subset S$ be an ideal and set
\[
 \mathfrak a=\{b\in S[G_0]:\operatorname{tr}\rho(bg)\in\mathfrak J\text{ for every }g\in G_0\}.
\]
Trace cyclicity gives a two-sided ideal containing $\ker\rho$: for $a,b,g\in G_0$, the trace of a left multiple is the trace of a right multiple after rotating factors, and the condition extends $S$-linearly to all elements of the group ring.

\begin{lemma}[Common trace multiplier]\label{lem:ribet-multiplier}
Let $I$ be the left ideal of $S[G_0]$ generated by the entries of a column $y=(y_i)_{1\le i\le v}$. Suppose $B\in M_v(S[G_0])$ and $\rho_0\in S[G_0]$ satisfy $By\in(\mathfrak a+I\rho_0)^v$. There is a polynomial $P\in S[T]$ such that
\[
 P(0)=\det\rho(B),\qquad IP(\rho_0)\subseteq\mathfrak a.
\]
If $\rho_1\in S[G_0]$ and $F=\operatorname{tr}\rho(\rho_1P(\rho_0))$, then $F\det\rho(w)\in\mathfrak J$ for every $w\in I$. At any $x\in Y$ with $u_x(\rho_1\rho_0)=0$, one has $F(x)=\operatorname{tr}u_x(\rho_1)\det u_x(B)$.
\end{lemma}
\begin{proof}
Choose $B^1$ such that $By-B^1y\rho_0\in\mathfrak a^v$. Give $S[G_0]/\mathfrak a$ the action of $S[G_0][T]$ in which $T$ acts by right multiplication by $\rho_0$. This commutes with the left group ring action. Set $B_T=B-TB^1$. The class of $y$ satisfies $B_T\bar y=0$. By Lemma~\ref{lem:ribet-characteristic}, if the characteristic polynomial of $\rho(B_T)$ is $t^a+c_1t^{a-1}+\cdots+c_a$, all $c_h$ belong to $S[T]$. With $c_0=1$, put
\[
 P=(-1)^ac_a,\qquad B'=(-1)^{a-1}\sum_{h=0}^{a-1}c_h B_T^{a-1-h}.
\]
Cayley--Hamilton gives $\rho(B'B_T)=P I_a$, where $a=vq$. Thus $B'B_T-P I_v$ has entries in the kernel of the block evaluation. Since this kernel acts trivially on $S[G_0]/\mathfrak a$, we obtain $P\bar y=0$, which means $y_iP(\rho_0)\in\mathfrak a$ for every $i$. Evaluation at $T=0$ gives the required determinant.

For $w\in I$ the adjugate polynomial of $\rho(w)$ is itself the image of an element $w'\in S[G_0]$. Hence $w'w\in I$ and $\rho(w'w)=\det\rho(w)I_q$. Taking the trace of $\rho(\rho_1 w'wP(\rho_0))$, whose argument lies in $\mathfrak a$, gives $F\det\rho(w)\in\mathfrak J$. At the indicated point all the positive-degree terms of $\rho_1P(\rho_0)$ vanish on evaluation, giving the last equality.
\end{proof}

We now specify the rows to which this lemma applies. Let $\mathcal X\subseteq Y$ be a matching set for a fixed system $\pi\in\mathcal X$. At $x\in\mathcal X$ suppose the family splits as $u_x=R_x\oplus\bigoplus_{e=0}^{t-1}\zeta_e$, where $R_x$ has rank $r'$, $\zeta_e$ are characters independent of $x$, and $\zeta_0=1$. All of these are actual representations at the eigensystems. Let $I$ be the augmentation ideal. In the integral group ring over $\mathcal O[X_j:j\in J]$ choose a finite list $y_i=g_i-1$ whose evaluations generate all tuples $(u_x(g)-1)_{x\in Y}$ as an $\mathcal O$-module. Such a list exists by the Noetherian property, since the tuples lie in a finite-rank integral matrix module after a fixed choice of stable lattices. We may enlarge the list without changing that span. For the purpose of applying Lemma~\ref{lem:ribet-multiplier}, use the left ideal generated by the list; any $g-1$ differs from an $\mathcal O$-linear combination of the $y_i$ by an element of $\ker\rho$. The conclusion about the determinants therefore extends to every element of the augmentation ideal.

At every $x\in\mathcal X$ suppose an element $\gamma_x$ acts on $R_x$ as $b_x I_{r'}$ with $b_x-1\in\mathcal O^\times$, and acts trivially on each $\zeta_e$. Choose $a\in G_0$ and $C\in\mathcal O\setminus\{0\}$ such that the $\zeta_e(a)$ are distinct and $\prod_{e'\ne e}(\zeta_e(a)-\zeta_{e'}(a))$ divides $C$ for every $e$. Define
\begin{align*}
 k_0&=\prod_{x\in\mathcal X}(b_x-\gamma_x)/(b_x-1),\\
 q_e&=\frac{C}{\prod_{e'\ne e}(\zeta_e(a)-\zeta_{e'}(a))}
       \prod_{e'\ne e}(a-\zeta_{e'}(a)),\\
 n_\pi&=(\gamma_\pi-1)/(b_\pi-1),\qquad
 \rho_0=n_\pi+(1-n_\pi)(a-1),\qquad \rho_1=q_0k_0.
\end{align*}
Use a fixed order in the first product. Every factor acts trivially on the characters and the factor indexed by $x$ acts as zero on $R_x$. Thus $R_x(k_0)=0$, $\zeta_e(k_0)=1$, $\zeta_{e'}(q_e)=C\delta_{ee'}$ and $u_x(\rho_1\rho_0)=0$. In particular $\operatorname{tr}u_x(\rho_1)=C$. No simultaneous matrix-span assertion at distinct eigensystems enters these identities.

Put $p_*=\ell^\nu$. For the tame generators $\tau_j$ and Frobenius elements $\varphi_j$ at the auxiliary places, set
\[
 \theta_j=\tau_j-1-X_j H_j(\varphi_j)(\varphi_j-1).
\]
The ideal $\mathfrak J$ in $S$ is now the ideal generated by $p_*\operatorname{tr}\rho(g)$ and $\operatorname{tr}\rho(\theta_jg)$ for $g\in G_0$, $j\in J$; one may include both conjugate generators at each place. Call a row $B_i$ a relation row if $\sum_l B_{il}y_l$ belongs to the left ideal generated by the common evaluation kernel, $p_*I$, all $\theta_j$, and $I\rho_0$. The first three types of generators lie in $\mathfrak a$: for example $\operatorname{tr}\rho(h\theta_jg)=\operatorname{tr}\rho(\theta_jgh)$. Consequently these rows satisfy the premise of Lemma~\ref{lem:ribet-multiplier}.

\begin{lemma}[Main rows from finite local conditions]\label{lem:ribet-main-rows}
Suppose $R_\pi(\mathcal O[G_0])=M_{r'}(\mathcal O)$. Assume that the module of tuples in $(L_\ell/\mathcal O)^{vr'}$ annihilated by all evaluated relation rows at $X=0$ has normalized length at most $b_0$. Then there is a square matrix $B_0$ of relation rows with $v(\det R_\pi(B_0)(0))\le b_0$.
\end{lemma}
\begin{proof}
Choose finitely many evaluated rows at $X=0$ defining the same constraints: their scalar rows generate a submodule of a finite free module over a DVR. Stack them in the matrix $P$, of size $h\times vr'$. Its kernel over $L_\ell/\mathcal O$ has finite length, so $P$ has full column rank. Write $W$ for the saturation of $P\mathcal O^{vr'}$ in $\mathcal O^h$. The elementary divisors of $P$ are $\varpi^{a_i}$, $1\le i\le vr'$, and the kernel on divisible coefficients is $\bigoplus_i\varpi^{-a_i}\mathcal O/\mathcal O$. Therefore
\[
 v(\det(C_0P))=v(\varpi)\sum_{i=1}^{vr'}a_i\le b_0,
\]
where $C_0$ is an integral retraction mapping $W$ isomorphically onto $\mathcal O^{vr'}$. The matrix-span hypothesis lifts $C_0$ blockwise to a matrix over $\mathcal O[G_0]$. We can take all the relation rows in blocks of $r'$ by including full evaluated group-ring rows in $P$. Their constant terms lift to polynomial relation rows by replacing each occurrence of a generator $\tau_j-1$ with $\theta_j$ and using the chosen coordinates of $\varphi_j-1$ to subtract the extra term in $X_j$. Applying the lifted $C_0$ to those polynomial rows gives $B_0$. Evaluation at $X=0$ is $C_0P$ as required.
\end{proof}
The module in this lemma is identified with a rigidified cocycle module as follows. A cocycle $z:G_0\to (L_\ell/\mathcal O)^{r'}$ is the same as a left-module map $\beta:I\to (L_\ell/\mathcal O)^{r'}$, via $\beta(g-1)=z(g)$. The common evaluation kernel imposes all coordinate relations. The relation $p_*I$ imposes $p_*z=0$. The tame relations at $X=0$ impose $z(\tau_j)=0$, and for $w\in I$ the remaining relation reads
\[
 \beta(w\rho_0)=R_\pi(w)\big((b_\pi-1)^{-1}z(\gamma_\pi)+(1-R_\pi(n_\pi))z(a)\big).
\]
Since $R_\pi(n_\pi)=1$ and $R_\pi(\gamma_\pi-1)$ is an invertible scalar, these equations are equivalent to $z(\gamma_\pi)=0$. The length bound in Lemma~\ref{lem:ribet-main-rows} can therefore use the corresponding finite crystalline and Selmer length estimates, provided the actual local constraints coincide with these equations. This identification is needed also for the character rows.

\paragraph{The top coefficient.}
Let $J_e$, $0\le e<t$, be the partition of the ordered set $J$ by character exponent, with the exponent nondecreasing in the order of $J$. Use generators indexed by $W\sqcup s_0\sqcup s$, where $W$ indexes the tame generators $\delta_w$, $s_0$ is a finite list generating the simultaneous augmentation coordinates, and $s$ is a finite set of character test points. Write $z(g)\in\mathcal O^v$ for augmentation coordinates, so $\rho(g-1)=\sum_i z(g)_i\rho(y_i)$. For each generator $g_i$ the row $z(g_i)-e_i$ is a relation row. Suppose $\zeta_e(\delta_w)=1$ and $o_w(u_x(\delta_w))(u_x(\delta_w)-1)=0$ at every $x\in Y$, with $o_w\in\mathcal O[T]$. At the conjugate auxiliary places use paired generators $(\tau_j,\tau'_j)$ and $(\varphi_j,\varphi'_j)$ and include both tied relations in the row module. Suppose their auxiliary polynomials have value $1$ modulo $p_*$ when evaluated on every character $\zeta_e$.

The character calculation uses finite cocycles with values in $\mathcal O/p_*\mathcal O$, read on the $e$-th character. We will need two properties of such functions. The first is detection by $s$: a function vanishing at all $g\in s$ vanishes everywhere. The second is a bound for the successive loss of relations in the ordered pairs of auxiliary places. We formulate the latter explicitly. For each submodule $Z$ of the relevant character cocycles, there must be a set $A_0\subset G_0$ with $Z_0=\{z\in Z:z|_{A_0}=0\}$ such that:
\begin{enumerate}
\item If $j\in J_e$ and $z\in Z_0$ agrees at $\tau_i,\tau'_i$ for all $i<j$ and at $\varphi_i,\varphi'_i$ for $i<j$ in $J_e$, then $C(z(\tau_j)-z(\tau'_j))=0$.
\item If $Z_1\subset Z_0$ vanishes at all tame generators $\tau_j,\tau'_j$ and agrees at the Frobenius pairs for $j\in J_e$, then
\[
 \operatorname{nlen}(Z/Z_0)+\operatorname{nlen}(Z_1/Z_1[C])\le b_e.
\]
\end{enumerate}
Here $Z_1[C]$ is the kernel of multiplication by $C$. The actual local conditions on the character cocycles also include the linear augmentation relations, vanishing at $\delta_w$, and rigidification by $\rho_0$. These two properties use the auxiliary prime triangle and the odd-class estimate, respectively. We prove how they give the needed minors, including their dependence on $b_e$.

For a submodule $N\subset R_0^a$ over $R_0=\mathcal O[X_j:j\in J]$, let $\mathcal F(N)$ be the ideal generated by determinants of $a$-rowed square matrices with rows in $N$. If $rv\in N$, multilinearity of the determinant gives

\begin{equation}\label{eq:fitting-adjoin}
 r\mathcal F(N+R_0v)\subseteq\mathcal F(N).
\end{equation}
In fact, each term has at most one row from $R_0v$, since a determinant with two multiples of $v$ as rows vanishes. Also, for every ideal $\mathfrak q$ of $R_0$,

\begin{equation}\label{eq:fitting-reduction}
 \mathcal F(N+\mathfrak q R_0^a)\subseteq\mathcal F(N)+\mathfrak q.
\end{equation}
Reducing each row modulo $\mathfrak q$ proves this inclusion.

Let $\Phi_0:\mathcal O^v\to R_0^a$ be an $\mathcal O$-linear map with $\Phi_0(p_*\mathcal O^v)\subseteq N$. Choose the augmentation coordinates $z(g_i)=e_i$ at the indexed generators. More generally, it suffices that the vectors $z(g)$ span $\mathcal O^v$; this ensures that the function determines its defining form. Denote by $Z(N)$ the functions $g\mapsto\Psi(z(g))$, where $\Psi:\mathcal O^v\to\mathcal O/p_*\mathcal O$ runs over the linear forms killing $\Phi_0^{-1}(N)$. The forms separate the quotient: if every such $\Psi$ kills $u$, then $\Phi_0(u)\in N$. Indeed $\mathcal O^v/\Phi_0^{-1}(N)$ is a sum of cyclic modules $\mathcal O/\varpi^{a_i}\mathcal O$ killed by $p_*$, and multiplication by $p_*/\varpi^{a_i}$ embeds each summand in $\mathcal O/p_*\mathcal O$.

\begin{lemma}[Adding relations with a length bound]\label{lem:fitting-length-loss}
For any submodule $V_0$ of the module of functions $G_0\to\mathcal O/p_*\mathcal O$, there exist $K_0\supseteq N$ and $c_1\ne0$ in $\mathcal O$ such that
\[
 c_1\mathcal F(K_0)\subseteq\mathcal F(N),\qquad v(c_1)\le\operatorname{nlen}(Z(N)/(Z(N)\cap V_0)).
\]
Moreover $\Phi_0(u)\in K_0$ whenever every form $\Psi$ defining a function in $Z(N)\cap V_0$ kills $u$.
\end{lemma}
\begin{proof}
If $N$ does not already contain all these vectors, choose $u$ with $\Phi_0(u)\notin N$ which every indicated $\Psi$ kills. Since $p_*\Phi_0(u)\in N$, there is $k\ge0$ with $\varpi^{k}\Phi_0(u)\notin N$ and $\varpi^{k+1}\Phi_0(u)\in N$. Adjoin $\varpi^k\Phi_0(u)$ to $N$, obtaining $N'$. By \eqref{eq:fitting-adjoin}, $\varpi\mathcal F(N')\subseteq\mathcal F(N)$. The image of $Z(N')$ in the quotient of the function module by $V_0$ is strictly smaller than that of $Z(N)$. Otherwise every form defining $Z(N)$ could be matched modulo $V_0$ by one defining $Z(N')$. Their difference defines an element of $Z(N)\cap V_0$, hence kills $u$. Every form defining $Z(N)$ would then kill $\varpi^k u$, contrary to separation of the quotient. In particular each step decreases the normalized relative length by at least $v(\varpi)$. At each subsequent step, $Z(N')\cap V_0\subseteq Z(N)\cap V_0$, since enlarging $N$ enlarges $\Phi_0^{-1}(N)$. Hence any vector which the initial forms annihilate still satisfies the annihilation condition at every subsequent step. Repetition terminates within the stated length bound, and multiplying the factors $\varpi$ proves both conclusions.
\end{proof}

\begin{lemma}[Ordered character relations]\label{lem:character-triangle-minors}
Suppose $a=|s|$, $I_e=J_e$, and $y(g)=\Phi_0(z(g))$ satisfies, modulo $N$,
\[
 y(g)=e_g\ (g\in s),\qquad y(\tau_j)=X_jy(\varphi_j),\quad y(\tau'_j)=X_jy(\varphi'_j)\ (j\in J).
\]
For each $i<j$ with $j\in I_e$ assume either $i\in I_e$ or $X_i R_0^a\subseteq N$. If $Z(N)$ satisfies the two successive relation bounds above for $I_e$, there exists $Q_e\in R_0$ with
\[
 Q_e\prod_{j\in I_e}X_j\in\mathcal F(N),\qquad v(Q_e(0))\le b_e+(|I_e|+|s|)v(C).
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:fitting-length-loss} with $V_0$ the functions vanishing on $A_0$. It gives $K_0$ containing all $y(g)$ for $g\in A_0$ and $c_1$ at cost $\operatorname{nlen}(Z(N)/Z_0)$. Define $v_j=y(\varphi_j)-y(\varphi'_j)$ for $j\in I_e$. Enlarge $K_0$ in the order of $I_e$, adjoining $v_j$ after the earlier $v_i$. At the step $j$, denote the current module by $T$. Since $X_i v_i\in T$ for earlier indices (either the vector was adjoined or $X_iR_0^a\subseteq N$), each form defining $Z(T)$ belongs to $Z_0$ and agrees at the earlier tame pairs and the required Frobenius pairs. Hence it kills $C(z(\tau_j)-z(\tau'_j))$. Separation of the quotient and the two tied relations give
\[
 C(y(\tau_j)-y(\tau'_j))\in T,\qquad
 CX_jv_j\in T.
\]
By \eqref{eq:fitting-adjoin}, adjoining $v_j$ costs a factor $CX_j$. At the end let $T_*$ be the enlarged module, so
\[
 c_1 C^{|I_e|}\left(\prod_{j\in I_e}X_j\right)\mathcal F(T_*)\subseteq\mathcal F(N).
\]
Put $T_0=T_*+(X_j:j\in J)R_0^a$. The functions $Z(T_0)$ vanish at all the tame generators and agree at the specified Frobenius pairs. Apply Lemma~\ref{lem:fitting-length-loss} to $T_0$, now with $V_0$ the functions killed by $C$. We get $K_1\supseteq T_0$ and $c_2$ of cost at most $\operatorname{nlen}(Z(T_0)/Z(T_0)[C])$. In particular $Cy(g)\in K_1$ for every $g\in s$, so $Ce_g\in K_1$. Hence $c_2 C^{|s|}\in\mathcal F(T_0)$. Inclusion \eqref{eq:fitting-reduction} gives $d_0\in\mathcal F(T_*)$ with $d_0(0)=c_2 C^{|s|}$. Take $Q_e=c_1 C^{|I_e|}d_0$. The sum of the two relative lengths is at most $b_e$ by the second successive relation bound, proving the valuation estimate.
\end{proof}

\begin{proposition}[Character matrices]\label{prop:ribet-character-matrices}
Assume detection and the successive relation bounds on the actual character cocycles described above. Then there exist square relation matrices $M_i$, weights $a_i$, and polynomials $d_e,z_e,Q_e$ with
\begin{align*}
 \sum_i a_i\prod_{e=0}^{t-1}\det\zeta_e(M_i)&=c_0^t\prod_{e=0}^{t-1}d_e,\
 d_e+z_e&=Q_e\prod_{j\in J_e}X_j,\
 z_e\prod_{e'<e}\prod_{j\in J_{e'}}X_j&\in\mathfrak N,\\
 v(c_0)&\le\sum_w v(o_w(1))+|s|v(C),\
 v(Q_e(0))&\le b_e+(|J_e|+|s|)v(C),
\end{align*}
where $\mathfrak N=(X_j^2:j\in J)$.
\end{proposition}
\begin{proof}
Denote the module of relation rows by $\mathcal T_0$. Evaluate its rows on $\zeta_e$ and forget their $W$-coordinates. When an $R_0$-linear map on these remaining coordinates defines $\Phi_0$, the functions annihilating the image of $\mathcal T_0$ obey the character cocycle relations. Indeed the row $z(gh)-z(g)-g z(h)$ belongs to $\mathcal T_0$ by the group law, giving the cocycle equation; a linear relation among the simultaneous augmentation tuples similarly yields a row in $\mathcal T_0$. The rows $z(\delta_w)-e_w$ impose vanishing at the tame generators after forgetting their coordinates. The $I\rho_0$ relations impose $\zeta_e(w)((b_\pi-1)^{-1}z(\gamma_\pi)+z(a))=0$ for $w\in I$, by the same computation as for the main block with $\zeta_e(n_\pi)=0$. These are the character relations to which detection and the length bounds apply.

First retain just the $s_0$-coordinates. Every function annihilating the resulting image vanishes at $s$, since the relations $z(g)-e_g$ for $g\in s$ lose their basis vector $e_g$ on restriction. Detection makes the function zero. Separation of the quotient therefore gives $\Phi_0(z(g))$ in the image for every generator $g$. Subtracting the generator relation gives every coordinate vector in the image. Thus for each $e$ we can find rows $m_{e,i}$, $i\in s_0$, whose $s_0$-coordinates on $\zeta_e$ form the identity matrix. Combine them for all $e$ inductively: if $\nu_i$ has the desired coordinates on a set of characters and we add $\zeta_e$, replace it by
\[
 \nu_i+\sum_{k\in s_0}(\delta_{ki}-(\nu_i)_k)m_{e,k}.
\]
The added terms vanish on the previously treated $s_0$-coordinates, while on $\zeta_e$ the new coordinates equal $e_i$. This yields common rows $\nu_i$ for every character.

For each $e$ define $K_e\subset R_0^s$ by reading a row on $\zeta_e$, subtracting its $s_0$-coordinates times the $s$-parts of the $\nu_i$, and retaining the $s$-coordinates. Let $\Phi_0$ be this map on constant coordinate rows. Every row in $K_e$ lifts to a relation row whose $s_0$-coordinates vanish on $\zeta_e$, by performing the subtraction over the group ring. Put
\[
 \mathfrak q_e=(\mathfrak N:\prod_{e'<e}\prod_{j\in J_{e'}} X_j),\qquad N=K_e+\mathfrak q_e R_0^s.
\]
The rows $p_*e_i$ impose $\Phi_0(p_*\mathcal O^v)\subset N$. The generator relations give $\Phi_0(z(g))\equiv e_g$ for $g\in s$. The tied rows give both Frobenius relations of Lemma~\ref{lem:character-triangle-minors} since the character values of the auxiliary polynomials are $1$ modulo $p_*$. If $i<j\in J_e$ and $i\notin J_e$, then $i\in J_{e'}$ with $e'<e$, so $X_i\in\mathfrak q_e$. Thus the lemma applies. By \eqref{eq:fitting-reduction}, split its output as $Q_e\prod_{j\in J_e}X_j=d_e+z_e$ with $d_e\in\mathcal F(K_e)$ and $z_e\in\mathfrak q_e$. Express $d_e=\sum_i a_{e,i}\det B_{e,i}$ with square matrices of rows of $K_e$; choose lifted rows $B'_{e,i,j}$ with the stated vanishing on $s_0$.

For a tuple of indices $(i_e)_{0\le e<t}$, take the $s_0$-rows to be $\nu_i$ and the $j$-th $s$-row to be $\sum_e q_e B'_{e,i_e,j}$, where in this sum $q_e$ is the group-ring interpolation element defined above (not the ideal $\mathfrak q_e$). Finally for each $w\in W$ insert the row with sole nonzero entry $o_w(\delta_w)$ in the $w$-coordinate. The annihilating polynomial makes it a relation row. On the $e$-th character, with coordinates ordered $W,s_0,s$, the resulting matrix is block triangular after removal of the $W$-block and has diagonal blocks
\[
 \operatorname{diag}(o_w(1):w\in W),\qquad I_{|s_0|},\qquad C B_{e,i_e}.
\]
Its determinant is $c_0\det B_{e,i_e}$ with $c_0=C^{|s|}\prod_{w\in W}o_w(1)$. Multiply across characters and sum the tuples with weights $\prod_e a_{e,i_e}$. The distributive law gives $c_0^t\prod_e d_e$. The remaining bounds are those of Lemma~\ref{lem:character-triangle-minors} and the definition of $\mathfrak q_e$.
\end{proof}

\begin{proposition}[Common polynomial from the relation matrices]\label{prop:ribet-common-polynomial}
Under these row conditions there exists $F\in\mathscr T[X_j:j\in J]$ such that $F\det u(w)\in\mathfrak J$ for every $w\in I$. At $x\in\mathcal X$, every squarefree coefficient of $F(x)$ except possibly the full coefficient $F_J(x)$ is zero. Furthermore

\begin{equation}\label{eq:ribet-top-cost}
 v(F_J(\pi))\le b_0+\sum_{e=0}^{t-1}b_e+t\sum_w v(o_w(1))+(2t|s|+|J|+1)v(C).
\end{equation}
\end{proposition}
\begin{proof}
For each $M_i$ form the matrix $\widetilde M_i=(1-k_0)B_0+k_0M_i$, whose rows remain relation rows. At each matching point $R_x(\widetilde M_i)=R_x(B_0)$ and $\zeta_e(\widetilde M_i)=\zeta_e(M_i)$. Lemma~\ref{lem:ribet-multiplier} gives a multiplier $F_i$ for all the determinants. With $F=\sum_i a_i F_i$ its evaluation is
\[
 F(x)=C\det R_x(B_0)\sum_i a_i\prod_{e=0}^{t-1}\det\zeta_e(M_i)
 =C\det R_x(B_0)c_0^t\prod_{e=0}^{t-1}d_e.
\]
Multiply the identities for $d_e+z_e$ successively in increasing exponent. More explicitly,
\[
 \prod_{e=0}^{t-1}(d_e+z_e)-\prod_{e=0}^{t-1}d_e
 =\sum_{e=0}^{t-1}z_e\prod_{e'<e}(d_{e'}+z_{e'})\prod_{e'>e}d_{e'}\in\mathfrak N.
\]
It follows that $F(x)\equiv C\det R_x(B_0)c_0^t(\prod_e Q_e)\prod_{j\in J}X_j\pmod{\mathfrak N}$. The full squarefree coefficient at $\pi$ is $C\det R_\pi(B_0)(0)c_0^t\prod_e Q_e(0)$. Taking its valuation, using the character bounds and $\sum_e|J_e|=|J|$, proves \eqref{eq:ribet-top-cost}. The trace ideal multiplication holds for all $w$ at once by the multiplier lemma.
\end{proof}

\paragraph{Norm operators at the auxiliary levels.}
Let $\mathcal L_Q$ be the lattice of integral forms at principal auxiliary level, with action of $\Gamma=\prod_{j\in J}\Gamma_j$, $\Gamma_j=\operatorname{GL}_q(k_j)$, commuting with the Hecke order. Write $N_j=\sum_{g\in\Gamma_j}g$, $N_Q=\prod_jN_j$. Suppose the common integer $c>0$ is divisible by the stabilizer orders of all the finite class coordinates for this level. If the integral form space consists of functions in class coordinates with the usual equivariance of the coefficient module, the group action moves those coordinates, and multiplication by scalar functions on the class set preserves that equivariance. For a subgroup $\Delta\le\Gamma$, choose in each orbit one representative $x_0$, and let $\Psi_\Delta$ multiply the value there by $c/|\Delta_{x_0}|$ and all other values in the orbit by zero. When stabilizers divide $c$, we have

\begin{equation}\label{eq:higman-norm}
 \sum_{g\in\Delta}g^{-1}\Psi_\Delta g=c I,
 \qquad N_\Delta\Psi_\Delta l=cl\quad(l\text{ fixed by }\Delta).
\end{equation}
Indeed the first sum multiplies each value by $c|\Delta_x|/|\Delta_{x_0}|=c$. Conjugacy of the stabilizers gives the equality even when transport of a coefficient value involves a nontrivial linear operator, because scalar multiplication commutes with that transport. Apply the first identity to a fixed vector to get the second.

For $\delta'\in\mathscr T$ put $\delta=c^2\delta'$. Write $T_j(g)=\operatorname{tr}\rho((\tau_j-1)g)$ and $R_j(g)=\operatorname{tr}\rho(H_j(\varphi_j)(\varphi_j-1)g)$. We require the following first-order local identities at depth $p_* /(2q!)\in\mathcal O$. Each $\partial_j$ is an integral operator at place $j$ commuting with the Hecke order and with the operators at other places. With $\equiv$ denoting equality of endomorphisms modulo $p_* /(2q!)$ times the integral endomorphism ring, the identities are

\begin{align}
 N_j T_j(g)&=0,\
 \partial_j T_j(g)&\equiv N_j R_j(g),\
 c\partial_j(h-1)&\equiv N_j Z_{j,h},\qquad \delta' N_Q Z_{j,h}=0\quad(h\in\Gamma_j).\label{eq:first-order-clearing}
\end{align}
If both conjugate tame generators are included in the trace ideal, the first two identities are required for each generator. The third identity uses the spherical root-chain comparison on the systems selected by $\delta'$. These are local statements about the actual auxiliary-level operators, not trace identities at arbitrary polynomial points.

\begin{lemma}[The first-order local norm calculation]\label{lem:local-norm-derivative}
At a split auxiliary place of residue field $k$ of cardinality $Q_k$, suppose $p_*=\ell^\nu\mid Q_k-1$. Let $P_1\le\operatorname{GL}_q(k)$ be the stabilizer of the first coordinate line and let $a_1:P_1\to\Z/p_*\Z$ be the logarithm of its action on that line, for a surjective logarithm $a_0:k^\times\to\Z/p_*\Z$. Choose a tame unit with logarithm $1$, and denote its diamond operator by $d_0$. Assume the following statements for the actual integral level lattice and normalized Hecke operator $U_1$:
\begin{enumerate}
\item The polynomial action of $U_1$ on $P_1$-character subspaces preserves those subspaces and the integral level. On the subspace with character $\psi\circ a_1$, when $\psi(q!)\ne1$, the parahoric Frobenius identity is
\[
 P(U_1)\operatorname{tr}u((\tau-1)g)=\operatorname{tr}u((\tau-1)gP(\varphi))
 \quad(P\in\mathcal O[T]).
\]
Here a trace is the Hecke element given by its values on the eigensystems.
\item On the subspace with character $\psi\circ a_0\circ\det$, the diamond identity is
\[
 \operatorname{tr}u((\tau-1)gP(\varphi))=(d_0-1)\operatorname{tr}u(gP(\varphi)).
\]
\item For $p_H(T)=(T-Q_k^{t-1})H_j(T)$, the spherical comparison gives
\[
 \delta' N_Q p_H(U_1)\sum_{h\in P_1}h=0.
\]
The local operators commute with those at the other auxiliary places and with the Hecke order.
\end{enumerate}
Then the local operator $\partial_j$ in \eqref{eq:first-order-clearing} exists for this tame generator and its Frobenius. The same construction works for any further tied generator at this place for which the two trace identities hold in these coordinates with the same logarithms, diamond and polynomial $H_j$.
\end{lemma}
\begin{proof}
Write $m_*=p_*$ and $\lambda:\Z/m_*\Z\to\Z$ for a choice of least absolute residues. For an integer weight $f$ put $L_1(f)=\sum_{h\in P_1} f(a_1(h))h$ and $L_0(f)=\sum_{h\in\operatorname{GL}_q(k)} f(a_0(\det h))h$. Write $B(f)=p_H(U_1)L_1(f)$. For representatives $r_l$ indexed by the lines $l\subset k^q$, put $T_1=\sum_l r_l$ and $T_2=\sum_l r_l^{-1}$. Define
\[
 \partial_j=-T_1 B(\lambda)T_2.
\]
This is an integral operator. Use the congruence modulo $m_* /(2q!)$ as in \eqref{eq:first-order-clearing}.

First compute the transfer of $a_1$. If $g r_l=r_{gl}h_l(g)$ with $h_l(g)\in P_1$, the sum $\sum_l a_1(h_l(g))$ is the logarithm of the product of the line multipliers. The product is a character of $\operatorname{GL}_q(k)$, since multiplication of two matrices permutes the factors. Take representatives of each line whose first nonzero coordinate equals one. For $g=\operatorname{diag}(u,1,\ldots,1)$ the multiplier is $u$ at the $Q_k^{q-1}$ lines whose first coordinate is nonzero, and is one at the others. Thus the product is $u^{Q_k^{q-1}}=u$. Every elementary transvection has order equal to the residue characteristic of $k$ and hence has trivial image in $k^\times$. These matrices and the diagonal matrices generate the group, so the product character is $\det$. A direct expansion of the weighted sum now gives
\begin{align*}
 T_1L_1(\lambda)T_2&=\sum_{l,l'}\sum_{h\in P_1}\lambda(a_1(h))r_lhr_{l'}^{-1},\\
 [g](T_1L_1(\lambda)T_2)&=\sum_{l'}\lambda(a_1(r_{gl'}^{-1}gr_{l'}))
 \equiv\lambda(a_0(\det g))\pmod{m_*}.
\end{align*}
In the first line $l,l'$ range over the projective lines independently. Consequently $T_1L_1(\lambda)T_2\equiv L_0(\lambda)$. Also $(d_0-1)L_0(\lambda)\equiv-N_j$, by shifting $a_0(\det h)$ by one.

For fixed $g$ let
\[
 \mathcal E(f)=B(f)\operatorname{tr}u((\tau-1)g)-L_1(f)\operatorname{tr}u((\tau-1)g p_H(\varphi)).
\]
Over a characteristic-zero splitting field, decompose $f$ in the characters of $\Z/m_*\Z$. The image of $L_1(\psi)$ has $P_1$-character $\psi^{-1}\circ a_1$, as follows from left multiplication and the substitution $h\mapsto h_0^{-1}h$. The Fourier coefficients of $f(\cdot-q!)-f$ vanish on the characters with $\psi(q!)=1$. The first trace identity therefore gives $\mathcal E(f(\cdot-q!)-f)=0$ exactly. Take $f(x)=\lambda(x)(\lambda(x)+q!)$. Modulo $m_*$ its shift difference equals $-2q!\lambda(x)$. Because $\mathcal E$ is integral and linear in the weights, $\mathcal E(\lambda)\equiv0$ modulo $m_* /(2q!)$.

The diamond identity on the determinant-character subspaces, together with the transfer calculation, now gives
\begin{align*}
 \partial_j\operatorname{tr}u((\tau-1)g)
 &\equiv-L_0(\lambda)\operatorname{tr}u((\tau-1)g p_H(\varphi))\\
 &=-(d_0-1)L_0(\lambda)\operatorname{tr}u(g p_H(\varphi))\\
 &\equiv N_j\operatorname{tr}u(g p_H(\varphi))\\
 &\equiv N_j\operatorname{tr}u(g H_j(\varphi)(\varphi-1)).
\end{align*}
The last congruence uses $Q_k^{t-1}\equiv1\pmod {m_*}$, and trace cyclicity permits the displayed order. The same diamond identity at the trivial character gives $N_j\operatorname{tr}u((\tau-1)g)=0$.

Finally $B(f)h=B(f(\cdot-a_1(h)))$ for $h\in P_1$ by a change of summation variable. For $g\in\operatorname{GL}_q(k)$ write $r_l^{-1}g=h_l r_{g^{-1}l}^{-1}$ with $h_l\in P_1$. The shift congruence for $\lambda$ gives
\[
 B(\lambda)T_2(g-1)\equiv B(1)Q_g,
 \qquad Q_g=-\sum_l\lambda(a_1(h_l))r_{g^{-1}l}^{-1}.
\]
The first premise at the trivial character makes $B(1)$ left $P_1$-invariant. By \eqref{eq:higman-norm}, $c B(1)=N_{P_1}\Psi_{P_1}B(1)$. Thus
\[
 c\partial_j(g-1)\equiv N_j Z_{j,g},\qquad Z_{j,g}=-\Psi_{P_1}B(1)Q_g.
\]
Put $L_0'=\delta'N_Q$. It is right invariant under $P_1$ and $L_0'B(1)=0$ by the spherical comparison. Hence
\[
 |P_1|L_0'\Psi_{P_1}B(1)=L_0'N_{P_1}\Psi_{P_1}B(1)=cL_0'B(1)=0.
\]
The integral endomorphism ring has characteristic zero, so $L_0'\Psi_{P_1}B(1)=0$, yielding $\delta'N_Q Z_{j,g}=0$. This proves all the first-order identities. When several tied traces use the same coordinate identities, the construction of $\partial_j$ is independent of the trace generator.
\end{proof}
The spherical comparison in this lemma uses orthogonality to $p_H(U_1)$ applied to the line-parahoric invariant vectors, tested at the base-level systems on which $\delta'$ is nonzero. This is the precise local input, together with the parahoric and diamond identities, which the actual attachment and split local representation must supply. At conjugate places the tied traces must use the inverse Frobenius and the transported tame sign; the local proof does not identify those coordinates by equality of characteristic polynomials alone.

\paragraph{The local identities at a split auxiliary place.}\label{f2:sec:aux-local}
We now prove the three assumptions of Lemma~\ref{lem:local-norm-derivative} for the forms on a definite unitary group, starting from the local--global compatibility of the attached Galois representations. Throughout this paragraph $w$ is a place of $E$ of residue degree one over $\Q$, prime to $\ell MN$ and to the level, so that $w\ne\bar w$ by Lemma~\ref{f2:lem:field}. We write $F=E_w$, $\mathcal O_F$ for its ring of integers, $\varpi_w$ for a uniformizer, $k$ for the residue field and $Q_k=|k|$. The ambient rank, denoted $q$ in Lemma~\ref{lem:local-norm-derivative}, is written $n$ in this paragraph, and $G_w=\operatorname{GL}_n(F)$, $K_w=\operatorname{GL}_n(\mathcal O_F)$. Let $I_1\subset K_w$ be the group of matrices that are upper triangular unipotent modulo $\varpi_w$, and let $K_1\subset K_w$ be the stabilizer of the line $k e_0$ modulo $\varpi_w$, which consists of the $g\in K_w$ with $g_{a0}\in\varpi_w\mathcal O_F$ for $1\le a<n$. Its image in $\operatorname{GL}_n(k)$ is the group $P_1$ of Lemma~\ref{lem:local-norm-derivative}. We index the standard basis $e_0,\ldots,e_{n-1}$ from zero and put
\[
 d_0=\operatorname{diag}(\varpi_w,1,\ldots,1).
\]
For a smooth representation $(\pi,V)$ of $G_w$ let $e_1$ denote the averaging projector onto $V^{I_1}$.

A lattice $L\subset F^n$ is \emph{basic of colength $j$} if $\varpi_w\mathcal O_F^n\subseteq L\subseteq\mathcal O_F^n$ and $[\mathcal O_F^n:L]=Q_k^j$. The map $gK_w\mapsto g\mathcal O_F^n$ identifies the cosets in $K_w\operatorname{diag}(\varpi_w I_j,I_{n-j})K_w$ with the basic lattices of colength $j$. For $0\le r\le n$ let $\mathcal P(r,j)$ be the set of basic lattices of colength $j$ that contain $e_0,\ldots,e_{r-1}$. For $x\in V^{K_w}$ define
\[
 T_{r,j}x=\sum_{L\in\mathcal P(r,j)}\pi(g_L)x,\qquad g_L\mathcal O_F^n=L .
\]
The sum is independent of the choices of $g_L$. The operator $T_{0,j}$ is the $j$-th spherical Hecke operator, $T_{r,0}x=x$, and $T_{n,j}x=0$ for $j>0$.

\begin{lemma}\label{f2:lem:stability}
Let $P_r\subseteq K_w$ be the group of matrices whose entries below the diagonal lie in $\varpi_w\mathcal O_F$ except inside the upper left $r\times r$ block. For $x\in V^{K_w}$ the vector $T_{r,j}x$ is fixed by $P_r$. In particular $T_{1,j}x\in V^{I_1}$.
\end{lemma}
\begin{proof}
An element $g\in P_r$ preserves $\mathcal O_F^n$ and $\varpi_w\mathcal O_F^n$, and it maps each $e_b$ with $b<r$ into $\sum_{a<r}\mathcal O_Fe_a+\varpi_w\mathcal O_F^n$. Every $L\in\mathcal P(r,j)$ contains this module. Hence $L\mapsto gL$ permutes $\mathcal P(r,j)$ and $\pi(g)T_{r,j}x=\sum_L\pi(g_{gL})x=T_{r,j}x$. The group $P_1$ in this notation is the Iwahori subgroup and contains $I_1$.
\end{proof}

For $u=(u_1,\ldots,u_{n-1})\in k^{n-1}$ let $m_u\in K_w$ be the identity matrix with row $0$ replaced by $(1,\tilde u_1,\ldots,\tilde u_{n-1})$, where $\tilde u_b\in\mathcal O_F$ lifts $u_b$. Then $(m_u-1)^2=0$ and $m_u^{-1}=2-m_u$ has the same shape.

\begin{lemma}[Hyperplane count]\label{f2:lem:hyperplane}
For $x\in V^{K_w}$ and $j\ge0$,
\[
 \sum_{u\in k^{n-1}}\pi(m_ud_0)\,T_{1,j}x=Q_k^{\,j}\bigl(T_{0,j+1}x-T_{1,j+1}x\bigr).
\]
\end{lemma}
\begin{proof}
Since $u\mapsto-u$ permutes $k^{n-1}$, we may sum $\pi(m_u^{-1}d_0)$ instead. The left side is the sum of $\pi(g_{M})x$ over the pairs $(u,L)$ with $L\in\mathcal P(1,j)$ and $M=m_u^{-1}d_0L$. Let $L\in\mathcal P(1,j)$. Because $e_0\in L$ we have $\varpi_we_0\in d_0L$, and $d_0$ fixes $e_b$ for $b\ge1$, so $\varpi_w\mathcal O_F^n\subseteq d_0L\subseteq d_0\mathcal O_F^n\subseteq\mathcal O_F^n$ with $[\mathcal O_F^n:d_0L]=Q_k^{1+j}$. Thus $M$ is basic of colength $j+1$.

Conversely fix a basic lattice $M$ of colength $j+1$ and $u\in k^{n-1}$, and put $L=d_0^{-1}m_uM$. Then $L\supseteq d_0^{-1}\varpi_w\mathcal O_F^n\supseteq\varpi_w\mathcal O_F^n$, and $L$ contains $e_0=d_0^{-1}\varpi_we_0$ because $\varpi_we_0\in\varpi_w\mathcal O_F^n=m_u\varpi_w\mathcal O_F^n\subseteq m_uM$. The index of $L$ in $d_0^{-1}\mathcal O_F^n$ is $Q_k^{j+1}$. Hence $L\in\mathcal P(1,j)$ if and only if $L\subseteq\mathcal O_F^n$, which means $m_uM\subseteq d_0\mathcal O_F^n$. The coordinate of index $0$ of $m_uv$ is $v_0+\sum_{b\ge1}\tilde u_bv_b$. With $\bar M=M/\varpi_w\mathcal O_F^n\subseteq k^n$, the condition says that the linear form $\lambda_u(v)=v_0+\sum_{b\ge1}u_bv_b$ vanishes on $\bar M$. The annihilator $\bar M^\perp$ in the dual of $k^n$ has dimension $j+1$. If $e_0\in M$, every form in $\bar M^\perp$ vanishes at $e_0$ and no $\lambda_u$ belongs to it. If $e_0\notin M$, evaluation at $e_0$ is a nonzero linear functional on $\bar M^\perp$, and exactly $Q_k^j$ of its elements take the value $1$ at $e_0$. These are the forms $\lambda_u$ in $\bar M^\perp$. Each basic lattice $M$ of colength $j+1$ therefore arises from $Q_k^j$ pairs if $e_0\notin M$ and from none if $e_0\in M$, which is the asserted identity.
\end{proof}

\begin{lemma}[Dual count]\label{f2:lem:dual-count}
Let $x\in V^{K_w}$ and let $z_w=\varpi_w\cdot1_n$ denote the central element. Then $\pi(d_0^{-1})\pi(z_w)x=T_{1,n-1}x$, and for $0\le i\le n-2$,
\[
 Q_k^{\,n-1}e_1\pi(d_0^{-1})\,T_{1,i+1}x
 =Q_k^{\,n-2-i}\Bigl(e_1\pi(d_0^{-1})\,T_{0,i+1}x-T_{1,i}x\Bigr).
\]
\end{lemma}
\begin{proof}
The matrix $d_0^{-1}z_w=\operatorname{diag}(1,\varpi_w,\ldots,\varpi_w)$ has lattice $\mathcal O_Fe_0+\varpi_w\mathcal O_F^n$, the unique element of $\mathcal P(1,n-1)$. This proves the first identity.

Let $\check\pi(g)=\pi({}^tg^{-1})$, a smooth representation on the same space with the same $K_w$-fixed vectors, and write $\check T_{r,j}$ for its partial sums. For a basic lattice $L$ let $L^*=\{\lambda:\lambda(L)\subseteq\mathcal O_F\}$ be the dual lattice for the standard pairing. Then ${}^tg_L^{-1}\mathcal O_F^n=L^*$, the lattice $\varpi_wL^*$ is basic of colength $n-j$ when $L$ has colength $j$, and $e_0\in L$ if and only if $\varpi_wL^*\subseteq d_0\mathcal O_F^n$. The map $L'\mapsto d_0L'$ is a bijection from $\mathcal P(1,c-1)$ onto the basic lattices of colength $c$ contained in $d_0\mathcal O_F^n$, with inverse $M\mapsto d_0^{-1}M$. Consequently
\[
 \check T_{1,j}x=\pi(z_w)^{-1}\pi(d_0)T_{1,n-j-1}x,\qquad
 \check T_{0,j+1}x=\pi(z_w)^{-1}T_{0,n-j-1}x .
\]
Lemma~\ref{f2:lem:hyperplane} is an identity of sums of translates and holds for every smooth representation. Apply it to $\check\pi$ with index $j$, $0\le j\le n-2$, and then apply the linear map $\psi=e_1\circ\pi(d_0)^{-1}$. Since $\check\pi(m_u)=\pi({}^tm_u^{-1})$ and $d_0^{-1}\,{}^tm_u^{-1}\,d_0$ is lower unipotent with entries in $\varpi_w\mathcal O_F$ below the diagonal, this conjugate lies in $I_1$ and $\psi\circ\check\pi(m_u)=\psi$. The sum over $u$ thus contributes the factor $Q_k^{n-1}$, and $\check\pi(d_0)=\pi(d_0^{-1})$. The two sides become
\[
 Q_k^{\,n-1}\pi(z_w)^{-1}e_1\pi(d_0^{-1})T_{1,n-j-1}x
 =Q_k^{\,j}\pi(z_w)^{-1}e_1\pi(d_0^{-1})\bigl(T_{0,n-j-1}x-\pi(d_0)T_{1,n-j-2}x\bigr).
\]
Cancel the central operator $\pi(z_w)^{-1}$, put $i=n-j-2$ and use $e_1T_{1,i}x=T_{1,i}x$ from Lemma~\ref{f2:lem:stability}.
\end{proof}

On $V^{I_1}$ define
\[
 U=Q_k^{\,n-1}e_1\pi(d_0),\qquad U'=Q_k^{\,n-1}e_1\pi(d_0^{-1}).
\]
For a character $\chi$ of $k^\times$ let $V(\chi)$ be the space of $y\in V$ with $\pi(g)y=\chi(g_{00})y$ for all $g\in K_1$. The map $g\mapsto g_{00}\bmod\varpi_w$ is a homomorphism $K_1\to k^\times$, and $V(\chi)\subseteq V^{I_1}$.

\begin{lemma}\label{f2:lem:U-cosets}
For $v\in V^{I_1}$ we have $Uv=\sum_{u\in k^{n-1}}\pi(m_ud_0)v$. The operator $U$ maps $V(\chi)$ into itself for every $\chi$.
\end{lemma}
\begin{proof}
The group $I_1\cap d_0I_1d_0^{-1}$ consists of the $g\in I_1$ with $g_{0b}\in\varpi_w\mathcal O_F$ for $b\ge1$. It has index $Q_k^{n-1}$ in $I_1$ with coset representatives $m_u$, and it fixes $\pi(d_0)v$. This gives the formula. The same matrices represent $K_1/(K_1\cap d_0K_1d_0^{-1})$. For $g\in K_1$ write $gm_u=m_{u'}g''$ with $g''\in K_1\cap d_0K_1d_0^{-1}$, where $u\mapsto u'$ is a bijection. The matrix $d_0^{-1}g''d_0\in K_1$ has the same entry of index $(0,0)$ as $g''$, and $g''_{00}\equiv g_{00}$ modulo $\varpi_w$ because $(m_u)_{00}=(m_{u'})_{00}=1$. For $y\in V(\chi)$ we get $\pi(gm_ud_0)y=\chi(g_{00})\pi(m_{u'}d_0)y$, and summation over $u$ gives $\pi(g)Uy=\chi(g_{00})Uy$.
\end{proof}

\paragraph{Chains of roots in a unitary spherical representation.}
In this paragraph $(\pi,V)$ is a smooth representation of $G_w$ with a positive definite invariant Hermitian form $B$, conjugate linear in the first variable, and $x\in V^{K_w}$ is a nonzero eigenvector of the spherical Hecke operators, $T_{0,j}x=t_jx$. Put $T_j=T_{1,j}x$ for $0\le j\le n$, so that $T_0=x$ and $T_n=0$, and
\[
 P(X)=\sum_{j=0}^n(-1)^jQ_k^{\binom j2}t_jX^{n-j},\qquad
 p_m(X)=\sum_{j=0}^m(-1)^jQ_k^{\binom j2}t_jX^{m-j}\quad(0\le m\le n).
\]
Thus $p_0=1$, $p_n=P$ and $p_{m+1}=Xp_m+(-1)^{m+1}Q_k^{\binom{m+1}2}t_{m+1}$. The central element $z_w$ acts on $x$ by $t_n$, and $t_n\ne0$.

\begin{lemma}\label{f2:lem:recursions}
The following identities hold.
\begin{enumerate}[label=(\alph*)]
\item $UT_j=Q_k^{\,j}(t_{j+1}x-T_{j+1})$ for $0\le j\le n-1$.
\item $U'x=Q_k^{\,n-1}t_n^{-1}T_{n-1}$, and $U'T_{i+1}=Q_k^{\,n-2-i}\bigl(t_{i+1}Q_k^{-(n-1)}U'x-T_i\bigr)$ for $0\le i\le n-2$.
\item $p_m(U)x=(-1)^mQ_k^{\binom m2}T_m$ for $0\le m\le n$. In particular $P(U)x=0$.
\item $B(U'a,b)=B(a,Ub)$ and $B(Ua,b)=B(a,U'b)$ for $a,b\in V^{I_1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Statement (a) is Lemma~\ref{f2:lem:hyperplane} combined with Lemma~\ref{f2:lem:U-cosets}, since $T_j\in V^{I_1}$ by Lemma~\ref{f2:lem:stability}. For (b), the first identity of Lemma~\ref{f2:lem:dual-count} gives $\pi(d_0^{-1})x=t_n^{-1}T_{n-1}$, a vector fixed by $I_1$, and the second identity gives the recursion after substituting $e_1\pi(d_0^{-1})T_{0,i+1}x=t_{i+1}Q_k^{-(n-1)}U'x$. Statement (c) follows by induction from (a) and the recursion for $p_m$, because $\binom m2+m=\binom{m+1}2$. For (d), the projector $e_1$ is self-adjoint and $\pi(d_0)^*=\pi(d_0^{-1})$ for the invariant form. For $a,b\in V^{I_1}$,
\[
 B(U'a,b)=Q_k^{\,n-1}B(\pi(d_0^{-1})a,b)=Q_k^{\,n-1}B(a,\pi(d_0)b)=B(a,Ub).
\]
The second identity follows by Hermitian symmetry.
\end{proof}

Let $W$ be the span of $T_0,\ldots,T_{n-1}$. Parts (a), (b) and (c) show that $W$ is stable under $U$ and $U'$ and that $W=\C[U]x$.

\begin{lemma}\label{f2:lem:K-average}
For $0\le m\le n$,
\[
 B(x,T_m)=\frac{Q_k^{\,n-m}-1}{Q_k^{\,n}-1}\,t_m\,B(x,x).
\]
\end{lemma}
\begin{proof}
The function $g\mapsto B(x,\pi(g)x)$ is invariant under $K_w$ on both sides. It takes a single value $\phi_m$ on the elements $g_L$ with $L$ basic of colength $m$. Hence $B(x,T_m)=|\mathcal P(1,m)|\phi_m$ and $t_mB(x,x)=|\mathcal P(0,m)|\phi_m$. Basic lattices of colength $m$ correspond to subspaces of $k^n$ of codimension $m$, and those containing $e_0$ correspond to subspaces of $k^n/ke_0$ of codimension $m$. The ratio of the two Gaussian binomial coefficients is $(Q_k^{n-m}-1)/(Q_k^n-1)$.
\end{proof}

\begin{lemma}\label{f2:lem:root-symmetry}
We have $\overline{t_j}=t_{n-j}/t_n$ for $0\le j\le n$, and $|t_n|=1$. If $P(c)=0$, then $c\ne0$ and $P(Q_k^{\,n-1}/\bar c)=0$.
\end{lemma}
\begin{proof}
The adjoint of $T_{0,j}$ on $V^{K_w}$ is the operator of the inverse double coset, which equals $z_w^{-1}K_w\operatorname{diag}(\varpi_wI_{n-j},I_j)K_w$ and has the same number of left cosets. Hence $T_{0,j}^*=\pi(z_w)^{-1}T_{0,n-j}$ and $\overline{t_j}B(x,x)=B(T_{0,j}x,x)=t_{n-j}t_n^{-1}B(x,x)$. The case $j=n$ gives $|t_n|^2=1$. Since $P(0)=(-1)^nQ_k^{\binom n2}t_n\ne0$, a root $c$ is nonzero. Put $c'=Q_k^{n-1}/\bar c$. For $j+j'=n$ the identity $\binom{j'}2+(n-1)j-\binom j2=\binom n2$ gives
\[
 (-1)^{j'}Q_k^{\binom{j'}2}t_{j'}\,c'^{\,j}
 =(-1)^nQ_k^{\binom n2}t_n\bar c^{\,-n}\cdot\overline{(-1)^jQ_k^{\binom j2}t_j\,c^{\,n-j}} ,
\]
and summation over $j$ yields $P(c')=(-1)^nQ_k^{\binom n2}t_n\bar c^{-n}\,\overline{P(c)}$.
\end{proof}

For a root $c$ of $P$ put $D_c=P/(X-c)$. The recursion for $p_m$ gives $D_c=\sum_{m=0}^{n-1}c^{\,n-1-m}p_m$. Let $z_c=D_c(U)x\in W$, so that $(U-c)z_c=P(U)x=0$.

\begin{lemma}\label{f2:lem:root-vector}
For a root $c$ of $P$,
\[
 c\,U'z_c=\frac{P(Q_kc)}{Q_k^{\,n}}\,U'x+Q_k^{\,n-2}z_c,\qquad
 c\,(Q_k^{\,n}-1)\,B(x,z_c)=P(Q_kc)\,B(x,x).
\]
\end{lemma}
\begin{proof}
Lemma~\ref{f2:lem:recursions}(c) gives $z_c=\sum_{m<n}c^{\,n-1-m}(-1)^mQ_k^{\binom m2}T_m$. Apply Lemma~\ref{f2:lem:recursions}(b) to each $T_m$ with $m\ge1$. The coefficient of $U'x$ in $U'z_c$ is
\[
 A=\sum_{m=0}^{n-1}(-1)^mQ_k^{\binom m2-m}t_mc^{\,n-1-m},\qquad
 cA=\frac{P(Q_kc)}{Q_k^{\,n}}-(-1)^nQ_k^{\binom n2-n}t_n .
\]
The remaining terms of $U'z_c$ are
\[
 -\sum_{m=1}^{n-1}c^{\,n-1-m}(-1)^mQ_k^{\binom m2+n-1-m}T_{m-1}
 =Q_k^{\,n-2}\sum_{i=0}^{n-2}c^{\,n-2-i}(-1)^iQ_k^{\binom i2}T_i ,
\]
and $c$ times the last sum equals $z_c-(-1)^{n-1}Q_k^{\binom{n-1}2}T_{n-1}$. Substituting $T_{n-1}=Q_k^{1-n}t_nU'x$ and using $\binom n2-n=\binom{n-1}2-1$, the two multiples of $t_nU'x$ cancel. This proves the first identity. For the second, Lemma~\ref{f2:lem:K-average} gives
\[
 (Q_k^{\,n}-1)\,c\,B(x,z_c)=B(x,x)\sum_{m=0}^{n}(-1)^mQ_k^{\binom m2}t_mc^{\,n-m}(Q_k^{\,n-m}-1)
 =B(x,x)\bigl(P(Q_kc)-P(c)\bigr),
\]
where the term $m=n$ vanishes, and $P(c)=0$.
\end{proof}

\begin{proposition}\label{f2:prop:root-bound}
If $P(c)=0$ and $P(Q_kc)\ne0$, then $z_c\ne0$ and
\[
 |c|^2-Q_k^{\,n-2}=\frac{|P(Q_kc)|^2\,B(x,x)}{Q_k^{\,n}(Q_k^{\,n}-1)\,B(z_c,z_c)}>0 .
\]
\end{proposition}
\begin{proof}
The second identity of Lemma~\ref{f2:lem:root-vector} gives $B(x,z_c)\ne0$, so $z_c\ne0$. Pair the first identity with $z_c$ in the second variable. By Lemma~\ref{f2:lem:recursions}(d) the left side is $B(cU'z_c,z_c)=\bar cB(z_c,Uz_c)=|c|^2B(z_c,z_c)$. On the right, $B(U'x,z_c)=B(x,Uz_c)=cB(x,z_c)=P(Q_kc)B(x,x)/(Q_k^n-1)$. Division by $B(z_c,z_c)$ gives the formula.
\end{proof}

\begin{theorem}[Propagation]\label{f2:thm:propagation}
Let $(\pi,V)$ be a smooth representation of $\operatorname{GL}_n(F)$ with a positive definite invariant Hermitian form, and let $x\in V^{K_w}$ be a nonzero eigenvector of the spherical Hecke operators with polynomial $P$ as above. Suppose $P(c)=0$ and $|c|^2Q_k^{\,k_0}=Q_k^{\,n}$ for an integer $k_0\ge1$. Then $cQ_k^{\,i}$ is a root of $P$ for $0\le i<k_0$, and $\prod_{i<k_0}(X-cQ_k^{\,i})$ divides $P$.
\end{theorem}
\begin{proof}
Let $I$ be the set of $i\in\{0,\ldots,k_0-1\}$ with $P(cQ_k^i)=0$. It contains $0$. Since $|c|^2=Q_k^{n-k_0}$, the symmetry of Lemma~\ref{f2:lem:root-symmetry} sends $cQ_k^i$ to $Q_k^{n-1}/(\bar cQ_k^i)=cQ_k^{k_0-1-i}$, so $I$ is stable under $i\mapsto k_0-1-i$. Suppose some index is missing and let $i_1\ge1$ be the least one. Then $cQ_k^{i_1-1}$ is a root and $Q_k\cdot cQ_k^{i_1-1}$ is not. Proposition~\ref{f2:prop:root-bound} gives $Q_k^{n-k_0+2i_1-2}>Q_k^{n-2}$, so $2i_1>k_0$. The index $k_0-1-i_1$ is then smaller than $i_1$ and is also missing, which contradicts the choice of $i_1$. The numbers $cQ_k^i$ are distinct, so the product of the corresponding linear factors divides $P$.
\end{proof}

\begin{lemma}\label{f2:lem:two-roots}
If $c$ and $Q_kc$ are both roots of $P$, then $z_c=0$.
\end{lemma}
\begin{proof}
Lemma~\ref{f2:lem:root-vector} gives $B(x,z_c)=0$ and $U'z_c=(Q_k^{n-2}/c)z_c$. By Lemma~\ref{f2:lem:recursions}(d), $B(U^mx,z_c)=B(x,U'^mz_c)=(Q_k^{n-2}/c)^mB(x,z_c)=0$ for every $m\ge0$. Since $z_c\in\C[U]x$, we get $B(z_c,z_c)=0$.
\end{proof}

\begin{lemma}\label{f2:lem:cofactor}
Let $\alpha\ne0$, $k_0\ge0$, and $P=\prod_{i<k_0}(\alpha X-Q_k^{\,i})\cdot R$ with $P(Q_k^{\,k_0}/\alpha)=0$. Then $R(U)x=0$, and $R(U)$ annihilates $W$.
\end{lemma}
\begin{proof}
We use induction on $k_0$, for all cofactors $R$. For $k_0=0$ we have $R=P$ and $P(U)x=0$. For the step from $k_0$ to $k_0+1$ write $P=Q\cdot(\alpha X-Q_k^{k_0})R$ with $Q=\prod_{i<k_0}(\alpha X-Q_k^i)$ and suppose $P(Q_k^{k_0+1}/\alpha)=0$. The root $Q_k^{k_0}/\alpha$ of $P$ satisfies the hypothesis at level $k_0$ with cofactor $(\alpha X-Q_k^{k_0})R$, so $v=R(U)x$ satisfies $Uv=cv$ with $c=Q_k^{k_0}/\alpha$. Both $c$ and $Q_kc$ are roots of $P$, and $P/(X-c)=\alpha QR$. Lemma~\ref{f2:lem:two-roots} gives $0=z_c=\alpha Q(U)v=\alpha Q(c)v$. The number $Q(c)=\prod_{i<k_0}(Q_k^{k_0}-Q_k^i)$ is nonzero, so $v=0$. The last assertion holds because $W=\C[U]x$.
\end{proof}

\begin{theorem}[Orthogonality]\label{f2:thm:orthogonality}
Let $(\pi,V)$, $x$ and $P$ be as in Theorem~\ref{f2:thm:propagation}. Let $\alpha\ne0$, $k_0\ge0$, and $P=\prod_{i<k_0}(\alpha X-Q_k^{\,i})\cdot R$ with $P(Q_k^{\,k_0}/\alpha)=0$. Then $B(x,R(U)y)=0$ for every $y\in V^{I_1}$.
\end{theorem}
\begin{proof}
Let $\bar R$ be the polynomial with conjugated coefficients. For $v\in W$, Lemma~\ref{f2:lem:recursions}(d) and Lemma~\ref{f2:lem:cofactor} give $B(\bar R(U')x,v)=B(x,R(U)v)=0$. The space $W$ is stable under $U'$ and contains $x$, so $\bar R(U')x\in W$ and therefore $\bar R(U')x=0$. For $y\in V^{I_1}$ we conclude $B(x,R(U)y)=B(\bar R(U')x,y)=0$.
\end{proof}

\begin{corollary}\label{f2:cor:chain-consumer}
Let $(\pi,V)$, $x$ and $P$ be as in Theorem~\ref{f2:thm:propagation}. Let $\alpha\in\C^\times$, $t\ge1$, and let $S,H\in\C[X]$ with $S\mid H$. Suppose $P(X/\alpha)$ is a nonzero constant multiple of $\prod_{i<t}(X-Q_k^{\,i})\cdot S(X)$. Then
\[
 B\bigl(x,\,(\alpha U-Q_k^{\,t-1})H(\alpha U)\,y\bigr)=0\qquad(y\in V^{I_1}).
\]
\end{corollary}
\begin{proof}
Up to a nonzero constant, $P(X)=\prod_{i<t}(\alpha X-Q_k^i)\cdot S(\alpha X)$. Theorem~\ref{f2:thm:orthogonality} applies with $k_0=t-1$ and $R(X)=(\alpha X-Q_k^{t-1})S(\alpha X)$, since $P(Q_k^{t-1}/\alpha)=0$. Write $(\alpha U-Q_k^{t-1})H(\alpha U)y=R(U)y'$ with $y'=(H/S)(\alpha U)y\in V^{I_1}$.
\end{proof}

\paragraph{The attached representations at the auxiliary place.}
Let $G$ be the definite unitary group of rank $n$ over $E^+$ whose forms occur in Section~\ref{sec:local-galois}, and let $\mathscr A$ be its space of automorphic forms of the fixed weight, with level prime to $w$ away from $w$ and arbitrary level at $w$. The identification $G(E^+_v)\simeq\operatorname{GL}_n(F)$ at the place $v$ of $E^+$ below $w$ makes $\mathscr A$ a smooth representation of $G_w$ with the Petersson form as invariant positive definite Hermitian form. For an eigensystem $x$ of the Hecke operators away from the level and from $w$, let $\mathscr A_x$ be the corresponding eigenspace, a $G_w$-stable subspace. We use the following consequence of the attachment recalled in Section~\ref{sec:local-galois}.

\begin{theorem}[Local--global compatibility at split places]\label{f2:thm:lgc}
Let $\pi$ be an automorphic representation of the definite unitary group $G(\mathbb A_{E^+})$ of rank $n$ that occurs in $\mathscr A_x$, and let $R_\pi:G_E\to\operatorname{GL}_n(\overline{\Q}_\ell)$ be the semisimple representation attached to its base change in Section~\ref{sec:local-galois}. Use the cohomological base change and the regular algebraic conjugate-self-dual character twists of its cuspidal constituents constructed in Section~\ref{sec:local-galois}. For every finite place $w\nmid\ell$ of $E$ that is split over $E^+$,
\[
 \iota\,\mathrm{WD}\bigl(R_\pi|_{G_{E_w}}\bigr)^{F\text{-ss}}\simeq\operatorname{rec}\bigl(\pi_w\otimes|\det|^{(1-n)/2}\bigr),
\]
where $\operatorname{rec}$ is the local Langlands correspondence, normalized so that uniformizers correspond to geometric Frobenius elements. The representation $R_\pi$ depends on $x$ alone.
\end{theorem}
\begin{proof}
Base change for the definite group $G$ gives an isobaric sum $\Pi=\boxplus_i\operatorname{Speh}(\mu_i,b_i)$ with $\Pi_w\simeq\pi_w$ at every split place, including those at which $\pi$ ramifies, by \cite[Corollary~5.3]{Labesse}. Its hypotheses were checked in Section~\ref{sec:local-galois}: the base field has degree at least two, compactness at infinity gives Labesse's condition $(*)$, and the fixed algebraic weight is cohomological. Extra finite levels do not change these conditions. The parity and weight calculation there makes every $\mu_i\upsilon^{\epsilon_i}$ regular algebraic and conjugate self-dual. For such a representation $\mu$ the attached $r_\iota(\mu)$ satisfies $\iota\mathrm{WD}(r_\iota(\mu)|_{G_{E_w}})^{F\text{-ss}}\simeq\operatorname{rec}(\mu_w\otimes|\det|^{(1-d_i)/2})$ at every $w\nmid\ell$, and $\mu_w$ is tempered by \cite[Theorems~1.1 and~1.2]{Caraiani12}; these results apply in every rank at least two to cohomological conjugate self-dual cuspidal representations. The rank-one assertions follow from class field theory. The Frobenius convention agrees with the one stated immediately before Theorem~1.1 of \cite{BLGGTLocal}. The local component of $\operatorname{Speh}(\mu_i,b_i)$ at $w$ is the Langlands quotient of the product of the twists $\mu_{i,w}|\det|^{(b_i-1)/2-a}$, $0\le a<b_i$ \cite{MW}. Because $\mu_{i,w}$ is tempered, the Langlands parameter of this quotient is the direct sum of the parameters of the twists, and the parameter of the isobaric sum $\Pi_w$ is the direct sum over $i$ \cite[Chapter~VII]{HT01}. The definition of $R_\pi$ in Section~\ref{sec:local-galois} is the same direct sum on the Galois side, which gives the displayed isomorphism. Two automorphic representations in $\mathscr A_x$ have the same Hecke eigenvalues at almost all places of residue degree one. Their attached semisimple representations have equal traces on a set of Frobenius elements of density one, and are isomorphic by the Chebotarev density theorem and the Brauer--Nesbitt theorem.
\end{proof}

We write $\rho_x$ for the common representation $R_\pi$, $\pi\subset\mathscr A_x$. Fix a unit $\mathbf u\in\mathcal O_F^\times$ whose residue generates $k^\times$. Let $\tau\in I_{E_w}$ and $s\in W_{E_w}$ be elements whose images in $W_{E_w}^{\rm ab}$ are $\operatorname{Art}(\mathbf u)$ and $\operatorname{Art}(\varpi_w)$. Thus $s$ is a lift of geometric Frobenius and $\tau$ is a tame generator. Put
\[
 F_x=\rho_x(s),\qquad T_x=\rho_x(\tau).
\]

\begin{proposition}[The line type]\label{f2:prop:line-type}
Let $\chi$ be a nontrivial character of $k^\times$ and suppose $\mathscr A_x\cap\mathscr A(\chi)\ne0$, where $\mathscr A(\chi)$ is the space $V(\chi)$ for $V=\mathscr A$. Then the following statements hold.
\begin{enumerate}[label=(\roman*)]
\item The group $\rho_x(I_{E_w})$ is finite, $T_x$ is diagonalizable with eigenvalue $\iota\chi(\bar{\mathbf u})$ of multiplicity one and eigenvalue $1$ of multiplicity $n-1$, and $F_x$ commutes with $T_x$.
\item There is $\lambda_x\in\overline{\Q}_\ell^{\,\times}$ with $F_x(T_x-1)=\lambda_x(T_x-1)$, and $Uy=\iota^{-1}(\lambda_x)\,y$ for every $y\in\mathscr A_x\cap\mathscr A(\chi)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $\pi\subset\mathscr A_x$ be an automorphic representation whose local component $\pi_w$ contains a nonzero vector $z$ of $V(\chi)$. The space $\mathscr A_x$ is a direct sum of such representations, so it suffices to treat $y=z\in\pi_w$. The vector $z$ is fixed by $I_1$, and the diagonal units act on it through the character $\tilde\chi=(\chi,1,\ldots,1)$ of the torus $T_n(k)$. By the depth-zero analogue of Borel's theorem due to Moy and Prasad \cite[Section~6]{MoyPrasad96}, the projection of $\pi_w^{I_1}$ to the Jacquet module of $\pi_w$ along the upper triangular Borel subgroup is injective and commutes with the diagonal units. The image of $z$ generates a finite-dimensional space of the Jacquet module on which the diagonal units act by $\tilde\chi$. This space has a quotient character of the diagonal torus, and Frobenius reciprocity embeds $\pi_w$ in a principal series induced from characters $\theta_0,\ldots,\theta_{n-1}$ of $F^\times$, in some order, with $\theta_0|_{\mathcal O_F^\times}=\chi$ and $\theta_b$ unramified for $b\ge1$. The ramified character $\theta_0$ is not linked to an unramified character. By the classification of Bernstein and Zelevinsky \cite[Proposition~8.5 and Theorem~6.1]{Zelevinsky80}, $\pi_w$ is isomorphic to the normalized parabolic induction $\theta_0'\times\pi'$ from the parabolic subgroup $P\supset K_1\cap P$ with Levi factor $\operatorname{GL}_1\times\operatorname{GL}_{n-1}$ that stabilizes the line $Fe_0$. Here $\theta_0'$ is a character with restriction $\chi$ to the units, and $\pi'$ is an irreducible subquotient of an unramified principal series of $\operatorname{GL}_{n-1}(F)$.

We compute $(\theta_0'\times\pi')^{(K_1,\chi)}$, the space of vectors on which $K_1$ acts through $\chi(g_{00})$. Since $G_w=PK_w$, restriction to $K_w$ identifies the induced space with the functions $\phi:K_w\to\pi'$ satisfying $\phi(pg)=(\theta_0'\otimes\pi')(p)\phi(g)$ for $p\in P\cap K_w$. The group $K_w$ is the union of the two double cosets $(P\cap K_w)K_1=K_1$ and $(P\cap K_w)\sigma K_1$, where $\sigma$ is the permutation matrix exchanging $e_0$ and $e_1$. A function in the $(K_1,\chi)$-space supported on $K_1$ is determined by $\phi(1)$, and the two transformation laws at $p\in P\cap K_w$ with Levi component $(a,g')$ give $\chi(a)\pi'(g')\phi(1)=\chi(a)\phi(1)$. Thus $\phi(1)$ lies in the space of $\operatorname{GL}_{n-1}(\mathcal O_F)$-fixed vectors of $\pi'$, and conversely each such vector gives a function. A function supported on the second double coset is determined by $\phi(\sigma)$. Evaluating the two laws at $g=\operatorname{diag}(a,1,\ldots,1)\in K_1$ and at $\sigma g\sigma^{-1}=\operatorname{diag}(1,a,1,\ldots,1)\in P$ shows that $\operatorname{diag}(a,1,\ldots,1)\in\operatorname{GL}_{n-1}(\mathcal O_F)$ acts on $\phi(\sigma)$ by $\chi(a)$, and the unipotent elements of $K_1\cap\sigma^{-1}P\sigma$ show that $\phi(\sigma)$ is fixed by the pro-$p$ Iwahori subgroup of $\operatorname{GL}_{n-1}(F)$. The invariants of $\pi'$ under the principal congruence subgroup form a subquotient of the representation of $\operatorname{GL}_{n-1}(k)$ induced from the trivial character of its Borel subgroup $B'(k)$. By the Bruhat decomposition, the diagonal torus acts trivially on the vectors of this induced representation fixed by the unipotent radical of $B'(k)$, and the same holds in every subquotient. Since $\chi\ne1$, we get $\phi(\sigma)=0$. Therefore
\[
 \dim(\theta_0'\times\pi')^{(K_1,\chi)}=\dim\pi'^{\operatorname{GL}_{n-1}(\mathcal O_F)}=1,
\]
the last equality because the space is nonzero by assumption and an irreducible representation has at most one line of spherical vectors. In particular $\pi'$ is the unramified representation with some Satake parameters $\beta_1,\ldots,\beta_{n-1}$.

By Lemma~\ref{f2:lem:U-cosets} the operator $U$ preserves the line $(\theta_0'\times\pi')^{(K_1,\chi)}$. Let $\phi$ span it. The matrices $m_ud_0$ lie in $P$ with Levi component $(\varpi_w,1_{n-1})$, and the modulus character of $P$ takes the value $Q_k^{-(n-1)}$ there. Hence
\[
 (U\phi)(1)=\sum_{u\in k^{n-1}}\phi(m_ud_0)=Q_k^{\,n-1}Q_k^{-(n-1)/2}\theta_0'(\varpi_w)\phi(1),
\]
and $U\phi=Q_k^{(n-1)/2}\theta_0'(\varpi_w)\phi$. On the Galois side, the local Langlands correspondence is compatible with irreducible parabolic induction and sends the unramified representation $\pi'$ to the sum of the unramified characters with values $\beta_b$ at $\varpi_w$ \cite[Chapter~VII]{HT01}. Under the attachment assumptions of Theorem~\ref{f2:thm:lgc}, that theorem gives
\[
 \iota\,\mathrm{WD}(\rho_x|_{G_{E_w}})^{F\text{-ss}}\simeq\theta_0'|\cdot|^{(1-n)/2}\oplus\bigoplus_{b=1}^{n-1}\beta_b'|\cdot|^{(1-n)/2},
\]
a sum of characters of $F^\times$ transported by $\operatorname{Art}$, with $\beta'_b$ unramified and with zero monodromy operator. Zero monodromy makes $\rho_x(I_{E_w})$ finite and equal to the image of inertia in the Weil--Deligne representation. Thus $T_x$ is diagonalizable with the stated eigenvalues, the eigenvalue $\iota\chi(\bar{\mathbf u})\ne1$ being simple. The relation $s\tau s^{-1}\in\tau^{Q_k^{\pm1}}\cdot(\text{wild inertia})$ and $T_x^{Q_k-1}=1$ give $F_xT_xF_x^{-1}=T_x$. The line $(T_x-1)\overline{\Q}_\ell^{\,n}$ is the $\iota\chi(\bar{\mathbf u})$-eigenspace of $T_x$. It is stable under $F_x$, and Frobenius semisimplification does not alter the action on a one-dimensional isotypic component of inertia. Hence $F_x$ acts on it by $\lambda_x=\iota\bigl(\theta_0'(\varpi_w)Q_k^{(n-1)/2}\bigr)$, which is $\iota$ applied to the eigenvalue of $U$. The value $\lambda_x$ depends on $\rho_x$ alone, so the eigenvalue of $U$ is the same for every $\pi\subset\mathscr A_x$.
\end{proof}

\begin{proposition}[The determinant type]\label{f2:prop:det-type}
Let $\chi$ be a character of $k^\times$ and let $0\ne y\in\mathscr A_x$ be a vector on which $K_w$ acts through $\chi(\det g\bmod\varpi_w)$. Then $\rho_x(I_{E_w})$ is finite and $T_x=\iota\chi(\bar{\mathbf u})\cdot1$.
\end{proposition}
\begin{proof}
Let $\tilde\chi$ be the character of $F^\times$ that is trivial at $\varpi_w$ and restricts to $\chi$ on the units. For an automorphic $\pi\subset\mathscr A_x$ whose component contains a projection of $y$, the twist $\pi_w\otimes\tilde\chi^{-1}\circ\det$ has a nonzero $K_w$-fixed vector and is unramified. Its Langlands parameter is a sum of unramified characters with zero monodromy, and twisting multiplies the parameter by $\tilde\chi\circ\operatorname{Art}^{-1}$. Theorem~\ref{f2:thm:lgc} shows that inertia acts on $\rho_x$ through the finite-order character $\iota\tilde\chi\circ\operatorname{Art}^{-1}$, whose value at $\tau$ is $\iota\chi(\bar{\mathbf u})$.
\end{proof}

Let $a:G_E\to\overline{\Q}_\ell^{\,\times}$ be the normalizing character, so that $u_x=a\otimes\rho_x$ is the family of Section~\ref{sec:local-galois}, and suppose $a$ is unramified at $w$. Put $\varphi=s$, $\alpha=\iota^{-1}a(\varphi)$ and $U_1=\alpha U$. As in Lemma~\ref{lem:local-norm-derivative}, a trace such as $\operatorname{tr}u((\tau-1)gP(\varphi))$ denotes the Hecke element with value $\operatorname{tr}(u_x(\tau-1)u_x(g)P(u_x(\varphi)))$ at $x$.

\begin{theorem}[Hecke and Frobenius on the line type]\label{f2:thm:hecke-frobenius}
Let $\chi$ be a nontrivial character of $k^\times$. For every $y\in\mathscr A_x\cap\mathscr A(\chi)$, every $g\in G_E$ and every polynomial $P\in\overline{\Q}_\ell[X]$,
\[
 \operatorname{tr}\bigl(u_x(\tau-1)\,u_x(g)\bigr)\,P(U_1)y
 =\operatorname{tr}\bigl(u_x(\tau-1)\,u_x(g)\,P(u_x(\varphi))\bigr)\,y,
\]
where scalars act on $y$ through $\iota^{-1}$. For every character $\chi$ of $k^\times$ and every $y\in\mathscr A_x$ on which $K_w$ acts through $\chi\circ\det$,
\[
 \operatorname{tr}\bigl(u_x(\tau-1)\,u_x(g)\,P(u_x(\varphi))\bigr)\,y
 =\bigl(\pi(\operatorname{diag}(\mathbf u,1,\ldots,1))-1\bigr)\operatorname{tr}\bigl(u_x(g)\,P(u_x(\varphi))\bigr)\,y .
\]
\end{theorem}
\begin{proof}
We may assume $y\ne0$. Since $a$ is unramified at $w$, $u_x(\tau)-1=T_x-1$ and $u_x(\varphi)=a(\varphi)F_x$. Proposition~\ref{f2:prop:line-type} gives $P(a(\varphi)F_x)(T_x-1)=P(a(\varphi)\lambda_x)(T_x-1)$ and $P(U_1)y=\iota^{-1}P(a(\varphi)\lambda_x)y$. Cyclicity of the trace and the commutation of $F_x$ with $T_x$ give
\[
 \operatorname{tr}\bigl((T_x-1)u_x(g)P(u_x(\varphi))\bigr)=\operatorname{tr}\bigl(P(a(\varphi)F_x)(T_x-1)u_x(g)\bigr)
 =P(a(\varphi)\lambda_x)\operatorname{tr}\bigl((T_x-1)u_x(g)\bigr).
\]
This proves the first identity. For the second, Proposition~\ref{f2:prop:det-type} gives $T_x-1=(\iota\chi(\bar{\mathbf u})-1)\cdot1$, and $\pi(\operatorname{diag}(\mathbf u,1,\ldots,1))y=\chi(\bar{\mathbf u})y$.
\end{proof}

\paragraph{The root chain.}
We call an eigensystem $x$ a \emph{weak lift} if $\det(1-u_x(g))=0$ for every $g\in G_E$. Let $t=n-r$ be the number of string slots. The lift normalization of Section~\ref{sec:comparison-operators} requires

\begin{equation}\label{f2:eq:normalizing-modulus}
 |\alpha|=|\iota^{-1}a(\varphi)|=Q_k^{-r/2},
\end{equation}
which is the statement $|X_w|=Q_k^{1-t-r/2}$ for $X_w=(Q_k^{t-1}a_w)^{-1}$ and $a_w=\alpha^{-1}$ in the notation preceding Lemma~\ref{lem:comparison-projection}.

\begin{proposition}[Root chain at weak lifts]\label{f2:prop:root-chain}
Assume \eqref{f2:eq:normalizing-modulus}. Let $x$ be a weak lift with a nonzero form $y_0\in\mathscr A_x$ fixed by $K_w$, and let $C_x(X)$ be the characteristic polynomial of $u_x(\varphi)$. Then
\[
 C_x(X)=\prod_{i=0}^{t-1}(X-Q_k^{\,i})\cdot S_x(X)
\]
for a monic polynomial $S_x$ of degree $r$ with coefficients in the integers of $\overline{\Q}_\ell$. Let $x_0$ be a matching point with $u_{x_0}=\mathsf T\oplus\bigoplus_{i<t}\chi_{\rm cyc}^{-i}$, and suppose
\[
 |\det(1-\mathsf T(\varphi))|_\ell=1 .
\]
If $x$ is congruent to $x_0$, in the sense that $C_x$ and $C_{x_0}$ have the same reduction, then $|S_x(1)|_\ell=1$, and $e_x=S_x/S_x(1)$ is integral with $e_x(1)=1$.
\end{proposition}
\begin{proof}
The form $y_0$ is an eigenvector of the spherical Hecke operators at $w$, because the unramified representation $\pi_w$ of an automorphic $\pi\subset\mathscr A_x$ is determined by $\rho_x$ through Theorem~\ref{f2:thm:lgc}. By the Satake isomorphism the spherical eigenvalues are $t_j=Q_k^{j(n-j)/2}e_j(\beta)$ for the Satake parameters $\beta$ of $\pi_w$, so $P$ has roots $Q_k^{(n-1)/2}\beta_b$, and the same theorem identifies $P$ with the characteristic polynomial of $\rho_x(\varphi)$. Hence $C_x(X)=\alpha^{n}P(X/\alpha)$ after applying $\iota$. Since $x$ is a weak lift, $1$ is an eigenvalue of $u_x(\varphi)$ and $c=\alpha^{-1}$ is a root of $P$. Equation~\eqref{f2:eq:normalizing-modulus} gives $|c|^2Q_k^{t}=Q_k^{r+t}=Q_k^{n}$. Theorem~\ref{f2:thm:propagation} with $k_0=t$ shows that $cQ_k^i$ is a root of $P$ for $i<t$, so $Q_k^i$ is a root of $C_x$ for $i<t$. The quotient $S_x$ is monic. The eigenvalues of $\rho_x(\varphi)$ are $\ell$-adic units, because $\rho_x$ is a continuous representation of the compact group $G_E$, and $a(\varphi)$ is a unit. Thus $C_x$ has integral coefficients, and division by the monic integral polynomial $\prod_{i<t}(X-Q_k^i)$ gives integral coefficients for $S_x$.

The arithmetic Frobenius has cyclotomic value $Q_k$, so $\chi_{\rm cyc}^{-i}(\varphi)=Q_k^{i}$ for the geometric element $\varphi$, and $C_{x_0}=\prod_{i<t}(X-Q_k^i)\cdot S_0$ with $S_0$ the characteristic polynomial of $\mathsf T(\varphi)$. The congruence $C_x\equiv C_{x_0}$ and cancellation of the monic factor give $S_x\equiv S_0$ modulo the maximal ideal. Hence $|S_x(1)|_\ell=|S_0(1)|_\ell=|\det(1-\mathsf T(\varphi))|_\ell=1$.
\end{proof}

For a matching point $x_0$ and a place $w$ as in Proposition~\ref{f2:prop:root-chain}, define

\begin{equation}\label{f2:eq:aux-polynomial}
 H_w(X)=\prod_xe_x(X),
\end{equation}
the product over the finitely many weak lifts $x$ of base level that are congruent to $x_0$. This polynomial is integral, $H_w(1)=1$, and $S_x\mid H_w$ for every such $x$. If $Q_k\equiv1\pmod{p_*}$, then $H_w(Q_k^{\,i})\equiv1\pmod{p_*}$ for every $i$, which is the condition on the auxiliary polynomials at the characters $\zeta_e$ required before Proposition~\ref{prop:ribet-character-matrices}.

\begin{theorem}[The assumptions of Lemma~\ref{lem:local-norm-derivative}]\label{f2:thm:first-order-inputs}
Let $w$ be a split auxiliary place of residue degree one with $p_*=\ell^\nu\mid Q_k-1$, let $a_0:k^\times\to\Z/p_*\Z$ be a surjective logarithm with $a_0(\bar{\mathbf u})=1$, and let $\mathcal L_Q$ be the lattice of integral forms of principal level at $w$. Assume the attachment and Theorem~\ref{f2:thm:lgc} at every eigensystem of auxiliary level, that the normalizing character $a$ is unramified at $w$ with $a(\varphi)$ a unit satisfying \eqref{f2:eq:normalizing-modulus}, and that $A$ is the idempotent of the residual class of a matching point $x_0$ with $|\det(1-\mathsf T(\varphi))|_\ell=1$. Let $\delta_0$ be as in Lemma~\ref{f2:lem:separating}, $\delta'=A\delta_0$, and $H_j=H_w$ as in \eqref{f2:eq:aux-polynomial}. Then the three numbered assumptions of Lemma~\ref{lem:local-norm-derivative} hold for the tame generator $\tau$, the Frobenius element $\varphi$, the operator $U_1=\alpha U$ and the diamond operator $d_0=\pi(\operatorname{diag}(\mathbf u,1,\ldots,1))$, with $p_H(T)=(T-Q_k^{\,t-1})H_w(T)$.
\end{theorem}
\begin{proof}
The operator $U=\sum_u\pi(m_ud_0)$ is a sum of translations by elements of $G_w$ and preserves the lattice of integral forms, since $w\nmid\ell$. It preserves each space $\mathscr A(\chi)$ by Lemma~\ref{f2:lem:U-cosets}, it commutes with the operators at other places and with the Hecke order, and $\alpha$ is an $\ell$-adic unit. For a character $\psi$ of $\Z/p_*\Z$ the $P_1$-eigenspace with character $\psi\circ a_1$ is $\mathscr A(\chi)$ with $\chi=\psi\circ a_0$, and $\chi\ne1$ when $\psi\ne1$. The space of forms is the direct sum of the $\mathscr A_x$. The first identity of Theorem~\ref{f2:thm:hecke-frobenius} is therefore the parahoric Frobenius identity of the first assumption, for every nontrivial $\psi$ and in particular when $\psi(n!)\ne1$. The second identity of Theorem~\ref{f2:thm:hecke-frobenius} is the diamond identity of the second assumption.

For the third assumption let $y$ be a form of principal level at $w$ and put
\[
 \Xi=N_Q\,p_H(U_1)\sum_{h\in P_1}h\,y,
\]
a form of base level. Let $y_0\in\mathscr A_x$ be a nonzero form of base level with $\delta'(x)\ne0$. Then $x$ is a weak lift by Lemma~\ref{f2:lem:separating}, and it lies in the residual class of $x_0$ by the definition of $A$. The residual representations of $\rho_x$ and $\rho_{x_0}$ have the same semisimplification by the Brauer--Nesbitt theorem, so $C_x\equiv C_{x_0}$. Proposition~\ref{f2:prop:root-chain} shows that the polynomial of $y_0$ satisfies the hypothesis of Corollary~\ref{f2:cor:chain-consumer} with $S=S_x$ and $H=H_w$. The vector $y'=\sum_{h\in P_1}h\,y$ is fixed by $K_1$ and hence by $I_1$, so the corollary gives $B(y_0,p_H(U_1)y')=0$. The operator $N_Q$ is a sum of unitary operators over a group, hence self-adjoint, and $N_Qy_0=|\Gamma|y_0$, so
\[
 B(y_0,\Xi)=B(N_Qy_0,p_H(U_1)y')=|\Gamma|\,B(y_0,p_H(U_1)y')=0 .
\]
The base-level form $\Xi$ is the sum of its components $\Xi_x\in\mathscr A_x$, which are mutually orthogonal, and the preceding identity with $y_0=\Xi_x$ gives $\Xi_x=0$ whenever $\delta'(x)\ne0$. Hence $\delta'\Xi=\sum_x\delta'(x)\Xi_x=0$, which is the spherical comparison $\delta'N_Qp_H(U_1)\sum_{h\in P_1}h=0$.
\end{proof}

Theorem~\ref{f2:thm:first-order-inputs} uses the geometric Frobenius $\varphi$ attached to the uniformizer that defines $U$. The tied relations $\theta_j$ and the cocycle conditions \eqref{eq:tie-cocycle} must use the same element. For an arithmetic Frobenius lift the corresponding statement holds with $U'$ in place of $U$ and the inverse roots. The existence of auxiliary places with $|\det(1-\mathsf T(\varphi))|_\ell=1$ in every Chebotarev class needed by the prime triangle follows from the inertial scalar condition of the row attachment. That condition requires an inertial element at a place above $M$ acting on $\mathsf T$ by a scalar $\eta$ with $|(\eta^{\ell^{a}})^{j}-1|_\ell=1$ for all $a\ge0$ and $1\le j\le4r+2$.

\begin{lemma}[Products of the local norms]\label{lem:clearing-norm-family}
Assume \eqref{eq:higman-norm} and \eqref{eq:first-order-clearing}. For $S\subseteq J$ let $N_S^\partial=\prod_{j\in S}\partial_j\prod_{j\notin S}N_j$. Write $G_S$ for the coefficient of $\prod_{j\in S}X_j$ in $G$. Then
\[
 \sum_{S\subseteq J}N_{J\setminus S}^\partial G_S\equiv0\quad(G\in\mathfrak J),
 \qquad \delta^{|J|}N_S^\partial\equiv Y_S N_Q
\]
for integral $Y_S$, where $Y_\varnothing=\delta^{|J|}$.
\end{lemma}
\begin{proof}
The first congruence holds for every multiple of $p_*\operatorname{tr}\rho(g)$. For a multiple $B(T_j(g)-X_jR_j(g))$, pair the coefficients indexed by $S$ and $S\cup\{j\}$, $j\notin S$. If $N'$ is the product of the other local factors, the pair contributes
\[
 N'\big(\partial_jT_j(g) B_S+N_j(T_j(g)B_{S\cup\{j\}}-R_j(g)B_S)\big)\equiv0.
\]
This proves the first congruence for the ideal. Terms with a square in some variable contribute no squarefree coefficient.

For the second claim prove $\delta^hN_S^\partial\equiv Y N_Q$ for $h\ge |S|$ by induction on $|S|$. If $S=\varnothing$ take $Y=\delta^h$. Otherwise put $A=c\delta'\delta^{h-1}N_S^\partial$. For $j\notin S$ and $g\in\Gamma_j$, $A(g-1)=0$ by the norm factor. For $j\in S$ let $N'$ denote the remaining local factors. Since these factors and the Hecke coefficients commute, the induction hypothesis and \eqref{eq:first-order-clearing} give
\begin{align*}
 A(g-1)&\equiv\delta^{h-1}N'N_j\delta' Z_{j,g}\\
 &=\delta^{h-1}N_{S\setminus\{j\}}^\partial\delta' Z_{j,g}\equiv YN_Q\delta' Z_{j,g}=0.
\end{align*}
The last equality uses $N_Q\delta'=\delta'N_Q$ and the exact zero in \eqref{eq:first-order-clearing}. Since $A(g-1)\equiv0$ for all $g\in\Gamma$, the first identity of \eqref{eq:higman-norm} gives
\[
 cA\equiv\sum_{g\in\Gamma}A g^{-1}\Psi_\Gamma g\equiv A\Psi_\Gamma N_Q.
\]
Thus take $Y=A\Psi_\Gamma$. This proves the claimed reduction at $h=|J|$.
\end{proof}

\begin{proposition}[Clearing the projection by the top coefficient]\label{prop:top-coefficient-clearing}
Let $A$ be the idempotent of the residual Hecke class of $\pi$. Choose separating functions $\delta_i=\det(1-u(g_i))$ and nonzero $\lambda_i\in\mathcal O$; set $\delta_0=\prod_i(\lambda_i-\delta_i)$, $n_0=\prod_i\lambda_i$. Suppose the base-level projection $y$ of an integral test vector $l$ is supported on $\mathcal X$, and $y=l$ at the eigensystems with $A\delta_0\ne0$. The local norm identities above hold with $\delta'=A\delta_0$, and $2q!(n_0c^2)^{|J|+1}$ divides $\ell^\nu$. Then $c^2 A F_J y$ is integral, where $F$ is the common polynomial in Proposition~\ref{prop:ribet-common-polynomial}.
\end{proposition}
\begin{proof}
The idempotent exists in the finite complete Hecke order. Indeed distinct residual characters of $\mathscr T$ can be separated by polynomials in its elements modulo $\varpi$; the product of such polynomials gives an element with residues one on the selected character and zero on the others. The iteration $a\mapsto3a^2-2a^3$ squares the order of the error in $a^2-a$ in every coordinate. Its limit in the finite closed $\mathcal O$-submodule $\mathscr T\subseteq\mathcal O^Y$ is the required indicator.

Every $\delta_i$ is zero on $\mathcal X$ because the summand $\zeta_0$ is trivial. Thus $\delta_0 y=n_0 y$, $A\delta_0 l=n_0Ay$ and $(\delta_0-n_0)F\in\mathfrak J$. Put $u=\Psi_\Gamma l$, $i_0=|J|$, $n_1=c^2n_0$ and $\delta=c^2 A\delta_0$. Then $N_Q u=cl$. Define the integral operators
\[
 T=\sum_{S\subseteq J}N_{J\setminus S}^\partial F_S,\qquad
 T'=\sum_{S\subseteq J}Y_{J\setminus S}N_Q\delta F_S.
\]
The first part of Lemma~\ref{lem:clearing-norm-family}, applied to $(\delta^{i_0+1}-n_1^{i_0+1}A^{i_0+1})F\in\mathfrak J$, gives $\delta^{i_0+1}T\equiv n_1^{i_0+1}A^{i_0+1}T$. The second part gives $\delta^{i_0+1}T\equiv T'$. Writing $\ell^\nu/(2q!)=n_1^{i_0+1}\mu$ with $\mu\in\mathcal O$, we obtain an integral operator $W$ with
\[
 n_1^{i_0+1}A^{i_0+1}T-T'=n_1^{i_0+1}\mu W.
\]
For $S\ne J$ we have $\delta F_Sl=n_1AF_S y=0$ by the squarefree coefficient property. The full coefficient contributes $Y_\varnothing\delta F_J l=\delta^{i_0+1}F_Jl=n_1^{i_0+1}AF_Jy$. Applying the operator identity to $u$, using $N_Q u=cl$ and commutation of the Hecke coefficients with $N_Q$, gives
\[
 n_1^{i_0+1}cAF_Jy=n_1^{i_0+1}(AT-\mu W)u.
\]
Cancel the nonzero scalar $n_1^{i_0+1}$. The right side after cancellation is integral. This proves even integrality of $cAF_Jy$, hence the asserted integrality. In particular the cost of $n_0$ occurs in the depth restriction and not in the valuation of the clearing multiplier.
\end{proof}

\paragraph{Support of the projected tests.}
Proposition~\ref{prop:top-coefficient-clearing} requires two properties of the base-level projection $y$ of an integral test $l$. The projection must have support in the matching set, and it must agree with $l$ at the eigensystems where $A\delta_0\ne0$. We derive both from orthogonality to the false lifts. The argument is linear algebra on the finite-dimensional space of forms and uses no integrality.

Let $\mathcal S$ be a finite-dimensional complex inner product space and let $\mathscr H$ be a commuting set of normal operators on $\mathcal S$. Write $Y_0$ for the set of joint eigensystems and
\[
 \mathcal S=\bigoplus_{x\in Y_0}\mathcal S_x
\]
for the orthogonal decomposition into joint eigenspaces. For $v\in\mathcal S$ write $v_x$ for its component in $\mathcal S_x$. Let $R\subseteq\mathcal S$ be a subspace stable under $\mathscr H$, with orthogonal projection $\pi_R$, and put $Y_R=\{x\in Y_0:R\cap\mathcal S_x\ne0\}$. For a subset $\mathcal W\subseteq Y_0$ define

\begin{equation}\label{f2:eq:false-lifts}
 \mathrm{FL}(\mathcal W)=\Bigl(\bigoplus_{x\in\mathcal W}\mathcal S_x\Bigr)\cap R^\perp .
\end{equation}

\begin{lemma}\label{f2:lem:eigen-support}
With this notation, $R=\bigoplus_{x\in Y_R}(R\cap\mathcal S_x)$, and $(\pi_Rv)_x=\pi_{R\cap\mathcal S_x}v_x$ for every $v\in\mathcal S$ and $x\in Y_0$. If $l\in\mathcal S$ is orthogonal to $\mathrm{FL}(\mathcal W)$, then
\[
 (\pi_Rl)_x=l_x\qquad(x\in\mathcal W).
\]
\end{lemma}
\begin{proof}
The operators of $\mathscr H$ restrict to commuting diagonalizable operators on the stable subspace $R$, so $R$ is the direct sum of its intersections with their joint eigenspaces. This gives the first decomposition. The orthogonal complement $R^\perp$ is stable under the adjoints of the operators in $\mathscr H$. A normal operator and its adjoint have the same eigenspaces, with conjugate eigenvalues, and the adjoints commute with one another and with $\mathscr H$. Hence $R^\perp=\bigoplus_x(R^\perp\cap\mathcal S_x)$ as well, and
\[
 \mathcal S_x=(R\cap\mathcal S_x)\oplus(R^\perp\cap\mathcal S_x)
\]
orthogonally for each $x$. The formula for $(\pi_Rv)_x$ follows by applying this splitting to each component $v_x$.

Let $x\in\mathcal W$. The subspace $R^\perp\cap\mathcal S_x$ lies in $\mathrm{FL}(\mathcal W)$, and it is orthogonal to $l_{x'}$ for every $x'\ne x$. Orthogonality of $l$ to $\mathrm{FL}(\mathcal W)$ therefore gives $l_x\perp R^\perp\cap\mathcal S_x$. The displayed splitting of $\mathcal S_x$ places $l_x$ in $R\cap\mathcal S_x$, so $\pi_{R\cap\mathcal S_x}l_x=l_x$.
\end{proof}

\begin{proposition}[Support and agreement]\label{f2:prop:support}
Let $\mathcal S$, $\mathscr H$, $R$ and $\mathcal W$ be as above. Let $\mathcal X\subseteq Y_0$ contain $Y_R$, and let $\delta:Y_0\to\C$ be a function that vanishes outside $\mathcal W$. For every $l\in\mathcal S$ orthogonal to $\mathrm{FL}(\mathcal W)$, the vector $y=\pi_Rl$ satisfies
\[
 y_x=0\quad(x\notin\mathcal X),\qquad \delta(x)\,(l_x-y_x)=0\quad(x\in Y_0).
\]
\end{proposition}
\begin{proof}
Lemma~\ref{f2:lem:eigen-support} gives $y_x\in R\cap\mathcal S_x$, which is zero for $x\notin Y_R$, and $Y_R\subseteq\mathcal X$. For $x\in\mathcal W$ the same lemma gives $l_x=y_x$, and $\delta(x)=0$ for $x\notin\mathcal W$.
\end{proof}

We apply Proposition~\ref{f2:prop:support} as follows. The space $\mathcal S$ is the range of the good projector $e_0$ in the base-level forms, with the Petersson product at the identity embedding. The set $\mathscr H$ consists of the spherical Hecke operators away from the level, which are normal by the adjoint formula in the proof of Lemma~\ref{lem:comparison-projection}. The subspace $R$ is the restricted module $R_\vartheta$ of good lifts. The set $\mathcal W$ consists of the weak lifts, the eigensystems $x$ with $\det(1-u_x(g))=0$ for every $g\in G_0$. The next lemma provides $\delta_0$.

\begin{lemma}[Separating element]\label{f2:lem:separating}
Let $Y_0$ be a finite set of eigensystems with representations $u_x:G_0\to\operatorname{GL}_q(L_\ell)$, $x\in Y_0$, whose characteristic polynomials have coefficients in $\mathcal O$. There exist finitely many $g_k\in G_0$ and nonzero $\lambda_k\in\mathcal O$ such that
\[
 \delta_0:=\prod_k\bigl(\lambda_k-\det(1-u(g_k))\bigr)
\]
vanishes at every $x\in Y_0$ that is not a weak lift, and takes the value $n_0=\prod_k\lambda_k\ne0$ at every weak lift.
\end{lemma}
\begin{proof}
For each $x\in Y_0$ that is not a weak lift choose $g_x\in G_0$ with $\lambda_x:=\det(1-u_x(g_x))\ne0$. This determinant is the value at $1$ of an integral characteristic polynomial, so $\lambda_x\in\mathcal O$. The product over these finitely many pairs $(g_x,\lambda_x)$ has the factor $\lambda_x-\det(1-u_x(g_x))=0$ at $x$. At a weak lift every determinant vanishes and the product equals $n_0$.
\end{proof}

At a matching point the summand $\zeta_0=1$ makes every $\det(1-u_x(g))$ vanish, so the matching set $\mathcal X$ consists of weak lifts and $\delta_0=n_0$ on $\mathcal X$, as the proof of Proposition~\ref{prop:top-coefficient-clearing} requires. The row attachment of Section~\ref{sec:local-galois} gives the trace identity \eqref{eq:ambient-trace-match} at every eigensystem of $R_\vartheta$, so these eigensystems are matching and $Y_R\subseteq\mathcal X$. At a test place $w$ of Lemma~\ref{lem:comparison-projection}, require the actual reciprocal Hecke polynomial to be $H_w(X)(x)=\det(1-XR_x(\varphi_w))$, where $\varphi_w$ denotes geometric Frobenius, $u_x=aR_x$ and $a(\varphi_w)=a_w^{-1}$ in the notation of that lemma. The normalizing modulus is \eqref{f2:eq:normalizing-modulus}. Since $X_w=q_w^{1-t}a(\varphi_w)$, we have

\begin{equation}\label{f2:eq:test-place}
 A_w(x)=H_w(X_w)(x)=\det\bigl(1-q_w^{1-t}u_x(\varphi_w)\bigr)\qquad(x\in Y_0).
\end{equation}
The root-propagation calculation of Theorem~\ref{f2:thm:propagation}, applied as in the first part of Proposition~\ref{f2:prop:root-chain}, shows that the characteristic polynomial of $u_x(\varphi_w)$ has the root $q_w^{t-1}$ at every spherical weak lift. Under the actual polynomial identification and modulus, every such weak lift lies in $\ker A_w$, and
\[
 \mathrm{FL}(\mathcal W)\subseteq\operatorname{ran}e_0\cap\ker A_w\cap R_\vartheta^\perp=\mathrm{FL}_w .
\]
A test orthogonal to $\mathrm{FL}_w$ is orthogonal to $\mathrm{FL}(\mathcal W)$. Proposition~\ref{f2:prop:support} with $\delta=A\delta_0$ then gives the support and agreement hypotheses of Proposition~\ref{prop:top-coefficient-clearing} for every test $l\in\operatorname{ran}e_0$ orthogonal to $\mathrm{FL}_w$. The comparison uses the last string root $q_w^{t-1}$, not the initial root $1$. It retains the same $X_w$ and the same spectral test as Lemma~\ref{lem:comparison-projection}. The polynomial identification at the actual test place is verified in Section~\ref{sec:actual-restricted-clearing}.

\paragraph{Tests outside the range of the good projector.}
The preceding application concerns tests in $\operatorname{ran}e_0$. An integral form $v$ orthogonal to $\mathrm{FL}_w$ may have a nonzero component in $\ker e_0$, and the agreement $y=l$ can fail for $l=v$ at a weak lift that occurs in $\ker e_0$. The projector removes this component at the cost of the group order.

\begin{proposition}[Reduction to the good range]\label{f2:prop:type-reduction}
Let $\mathscr F$ be the complex space of base-level forms with its Petersson product, let $\mathscr F_{\mathcal O}$ be the $\mathcal O$-module of forms integral at $\iota$, and let $H_0'$ be the finite residue group at the chosen places, acting on $\mathscr F$ by unitary operators that preserve $\mathscr F_{\mathcal O}$. Let $e_0=\sum_{\chi}e_\chi$ be a sum of central idempotents $e_\chi=\chi(1)|H_0'|^{-1}\sum_{h\in H_0'}\chi(h^{-1})h$ over a set of irreducible characters of $H_0'$, and suppose $\mathcal O$ contains the values of these characters. Let $R\subseteq e_0\mathscr F$ be a subspace and $\mathrm{FL}\subseteq e_0\mathscr F\cap R^\perp$. Let $\Lambda_0$ be a linear operator on $R$ such that $\Lambda_0\pi_Rl\in\mathscr F_{\mathcal O}$ for every $l\in e_0\mathscr F\cap\mathscr F_{\mathcal O}$ orthogonal to $\mathrm{FL}$. Then
\[
 |H_0'|\,\Lambda_0\pi_Rv\in\mathscr F_{\mathcal O}
\]
for every $v\in\mathscr F_{\mathcal O}$ orthogonal to $\mathrm{FL}$.
\end{proposition}
\begin{proof}
The element $|H_0'|e_\chi=\chi(1)\sum_h\chi(h^{-1})h$ has coefficients in $\mathcal O$, so $l:=|H_0'|e_0v$ is integral and lies in $e_0\mathscr F$. Each $e_\chi$ is self-adjoint, because $h^*=h^{-1}$ and $\overline{\chi(h^{-1})}=\chi(h)$. For $z\in\mathrm{FL}$ we have $e_0z=z$ and
\[
 \langle l,z\rangle=|H_0'|\langle v,e_0z\rangle=|H_0'|\langle v,z\rangle=0 .
\]
Thus $l$ is an admissible test for $\Lambda_0$. Since $R\subseteq e_0\mathscr F$ and $e_0$ is self-adjoint, $\pi_Re_0=\pi_R$. Hence $\Lambda_0\pi_Rl=|H_0'|\Lambda_0\pi_Rv$ is integral.
\end{proof}

The order $|H_0'|=\prod_w|\operatorname{GL}_{n_0}(k_w)|$, over the chosen places in the level of the rank-$n_0$ group, divides $G_{\rm ch}$ when $n_0\le rt_0$. Proposition~\ref{f2:prop:type-reduction} therefore shows that the operator $C_Z=G_{\rm ch}C_0$ of Theorem~\ref{thm:restricted-clearing-rows} clears the projection of every integral form orthogonal to $\mathrm{FL}_w$, once $C_0$ clears the projections of the integral tests in $\operatorname{ran}e_0$. In the mixed pairing, use one factor of $G_{\rm ch}$ for the good projector and another for the class weights $1/d_h$. We include both in the definition of $C_\ell$; the determinant computation itself uses only the first factor.

\paragraph{Cost on the restricted space.}
We state the arithmetic conditions used in the following clearing theorem. Section~\ref{sec:actual-restricted-clearing} verifies them for the actual good lifts and main-pair lines. At each chosen finite embedding, for every power of the selected twist and every relevant row, the actual automorphic attachments must give the group-ring family, matching set, residual matrices and tame relations above, with the correct projection on tests orthogonal to false lifts. The local first-order identities must hold on the actual level lattice; Lemma~\ref{lem:local-norm-derivative} gives them from the stated parahoric, diamond and spherical comparisons. The auxiliary places must allow arbitrarily large $\nu$ with $J$ fixed and the stated root chain and separation; a new clearing multiplier for each eigensystem is permitted, but its cost must have the same bound. In normalized valuations the row conditions needed in \eqref{eq:ribet-top-cost} are
\begin{align*}
 b_0+\sum_{e=0}^{t-1}b_e&\le\mathrm{sel}+4fr'B_\ell+t v_\ell(X_{\rm odd}),\\
 \sum_w v(o_w(1))&\le 2\mathrm{ram}+8f v_\ell(G_{\rm ch}),\\
 (2t|s|+|J|+1)v(C)&\le((4t+1)h_2^{22}+h_2)v_\ell(G_{\rm ch}),
\end{align*}
with $c\mid G_{\rm ch}$, $t\le t_0$, $1\le r'\le r$, and $\mathrm{sel},\mathrm{ram}\le e'_\ell$. The first inequality involves the summand-class crystalline bound and the odd-character estimate. The detection and successive relation bounds of Proposition~\ref{prop:ribet-character-matrices} and the last two inequalities use the actual tame and prime-triangle relations. The rank-one main-pair test needs $r'=1$ (or the corresponding bound with coefficient one). We use these as application conditions, rather than infer them solely from individual crystalline Selmer lengths.

\begin{theorem}[Simultaneous restricted clearing from the row and local identities]\label{thm:restricted-clearing-rows}
Assume the preceding application conditions at the chosen regular family, and suppose the restricted space of good lifts of dimension $d_Z$ has a Hecke eigenbasis whose projections of integral tests satisfy the hypotheses of Proposition~\ref{prop:top-coefficient-clearing} for each matching set. There is a single diagonal operator $C_Z$ on this restricted space taking the projections of all integral tests into the integral module, with
\[
 |\det C_Z|_\iota\ge\exp(-d_Z r C_\ell\log\ell).
\]
For a one-dimensional main-pair test with $r'=1$, the exponent is $C_\ell\log\ell$. If the opposite test is integral at $\bar\iota$ in the paired class coordinates, with class stabilizer weights cleared by $G_{\rm ch}$, the same rank-one operator bounds the absolute value of the projected mixed pairing by $\exp(C_\ell\log\ell)$ for the integral class-coordinate tests of the displayed paired integral form.
\end{theorem}
\begin{proof}
From \eqref{eq:ribet-top-cost} and the application conditions, adding the two stabilizer factors gives
\begin{align*}
 v(c^2F_J(\pi))&\le\mathrm{sel}+2t\mathrm{ram}+4fr'B_\ell+t v_\ell(X_{\rm odd})+c_{\rm aux}v_\ell(G_{\rm ch})\\
 &\le r'(C_\ell-2v_\ell(G_{\rm ch})).
\end{align*}
In the second line we use $r'\ge1$, $t\le t_0$ and the definition of $C_\ell$. For each basis eigenvector $z_a$, $1\le a\le d_Z$, the construction gives a diagonal operator $G_a=c^2 A F_J$ which clears the projections of every integral test. Write $G_a z_b=l_{ab}z_b$. In column $b$ choose a coefficient of maximal absolute value and divide the linear form $\sum_a d_a l_{ab}$ by that coefficient. Its reduction is a nonzero linear form. Over the algebraic closure of the residue field finitely many proper hyperplanes cannot cover the space, so choose $d_a\in\mathcal O$ (after a finite coefficient extension) avoiding all these hyperplanes. The integral combination $C_0=\sum_a d_a G_a$ clears every test, and
\[
 |\mu_b(C_0)|_\iota=\max_{1\le a\le d_Z}|l_{ab}|_\iota\ge |l_{bb}|_\iota.
\]
Set $C_Z=G_{\rm ch} C_0$. Proposition~\ref{f2:prop:type-reduction} gives the integral projection of tests in the full space, provided they are orthogonal to $\mathrm{FL}_w$. Its eigenvalues have normalized valuation at most $r'C_\ell\le rC_\ell$ on each basis line, giving the determinant estimate by multiplication. This is a calculation on the restricted image and introduces exactly one factor $d_Z$.

For a main-pair line, $C_0$ acts by a scalar $\mu$. The projection $\Pi$ is Hermitian at the identity embedding. If $l$ is the first integral test and $l'$ the opposite test, then
\[
 G_{\rm ch}^2\mu\langle\Pi l',\Pi l\rangle
 =G_{\rm ch}\langle l',C_Z\Pi l\rangle
 =\sum_h\frac{G_{\rm ch}}{d_h}\,l'(h)^*G_h(C_Z\Pi l)(h).
\]
At $\iota$ the conjugate entries of $l'(h)^*$ are integral because $l'$ is integral at $\bar\iota=\iota\circ c$. The rational integral Gram matrices and the cleared class weights make the last expression integral. Thus the bound on the scalar $G_{\rm ch}^2\mu$ controls the pairing. With the possible class-coordinate denominator $h_1$ the bound becomes $\exp(\gamma_\ell)$, as needed in the signed-height estimate. This calculation does not clear the same scalar a second time at the opposite place.
\end{proof}

\begin{lemma}[Numerical allowance for the regular family]\label{lem:regular-numerics}
For sufficiently large $x$ the first and last inequalities in Lemma~\ref{lem:regular-sum} hold. Also $t_0\log X_{\rm odd}+c_{\rm aux}\log G_{\rm ch}\le x^{4000}$ and $\log h_1\le x^{30}$. If $B_{\rm wt}\le Cb$ for a fixed constant $C\ge1$ with $24C<e^{180}$, then $B_{\rm wt}\log M+\log A_{\rm wt}\le e^{180}bL$.
\end{lemma}
\begin{proof}
There are at most $4f$ chosen places above $M$, with residue fields of cardinality at most $b^{11}$. Since $rt_0=5r^2\le45x^{10}$, the inequality $|\operatorname{GL}_u(\mathbb F_q)|\le q^{u^2}$ gives
\[
 \log G_{\rm ch}\le 44f(45x^{10})^2L.
\]
With $f\le x^{12}$, $L\le x^{1/100}$ and $r\le3x^5$, this proves $(4f+3)r\log G_{\rm ch}+2\le x^{999}\le x_1$.

For the class number of $E$, Minkowski's theorem gives an integral ideal in each class of norm at most $\sqrt{|\operatorname{disc}(E)|}$. Indeed its totally imaginary constant $(4/\pi)^f(2f)!/(2f)^{2f}$ is less than one, by $(2f)!/(2f)^{2f}\le2^{-f}$. The number of integral ideals of norm at most $T$ is at most $T^2\zeta_E(2)\le T^2\zeta(2)^{2f}$, using the Euler factors and the nonnegative coefficients of the Dedekind zeta function. Hence
\[
 \log h_E\le2f\log(q_1d)+2f\log\zeta(2)=O_d(f\log x).
\]
Theorem~\ref{f2:odd:thm:oddclass8} gives $\log X_{\rm odd}\le4(q_1d+t_0+3)^{27}\log2+\log h_E=O_d(x^{324}+f\log x)$, because $q_1d+t_0+3=O_d(x^{12})$. Lemma~\ref{f2:lem:u1-classes} gives $\log h_1\le x^{13}$. Also $h_2=r^8\le x^{41}$ for sufficiently large $x$, so $c_{\rm aux}=O(x^{908})$. These polynomial bounds give the claimed $x^{4000}$ allowance.

For the factorial and interval product, the number of factors in the interval is at most $60h_2^3$. Thus
\begin{align*}
 B_{\rm wt}\log M+\log A_{\rm wt}
 &\le22B_{\rm wt}L+2B_{\rm wt}\log(2B_{\rm wt})\\
 &\qquad+60h_2^6\log(B_{\rm wt}+30h_2^3).
\end{align*}
If $B_{\rm wt}\le Cb$, the right side is at most $(24C+o(1))bL$, since $h_2^6$ grows polynomially in $x$. This proves the asserted sufficient range for the weight bound.

Finally divide the last numerical inequality by $\beta_*=faL^3/(mk)$. Its first summand becomes
\[
 \frac{4\cdot10^6e^{180}m^2}{xL^2}\le\frac{16\cdot10^6e^{180}}{L^2}\longrightarrow0.
\]
Every other numerator is polynomially bounded in $x$, while $\beta_*$ exceeds every fixed power of $x$, by Lemma~\ref{lem:scale-bounds}. The sum of the ratios is at most one for all sufficiently large $x$.
\end{proof}

\paragraph{The field $E$, the norm-one classes and the class stabilizers.}
The numerical bounds below use three facts about the field $E=K(\zeta_{q_1})$ of Section~\ref{sec:scales} and about the definite unitary groups over $E^+$. We prove them here for the parameters of \eqref{eq:scale-choices} and \eqref{eq:moduli-choices}.

\begin{lemma}[The field $E$]\label{f2:lem:field}
Let $K=\Q(\sqrt{-d})$ and $E=K(\zeta_{q_1})$ with $d$ and $q_1$ as in Section~\ref{sec:scales}, and let $E^+$ be the maximal totally real subfield of $E$. Then the following statements hold.
\begin{enumerate}[label=(\roman*)]
\item The extension $E/\Q$ is abelian, $E\subset\Q(\zeta_{q_1d})$, and every integer $N_0\ge1$ with $E\subset\Q(\zeta_{N_0})$ is a multiple of $q_1d$.
\item The field $E$ contains the roots of unity of order $5040$, and $[E^+:\Q]=f=3840\cdot3l_0\,2^s$.
\item The extension $E/E^+$ is unramified at every finite place.
\item If a prime $\mathfrak P$ of $E$ has residue degree one over $\Q$ and lies over a rational prime $p\nmid q_1d$, then $p$ splits completely in $E$. In particular $p$ splits in $K$ and in $\Q(i)$, and $\mathfrak P\ne\overline{\mathfrak P}$.
\item The prime $2$ splits in $K$, every place of $E^+$ above $2$ splits in $E$, and $[E^+:\Q]\ge5$.
\end{enumerate}
\end{lemma}
\begin{proof}
The fields $K$ and $\Q(\zeta_{q_1})$ are abelian over $\Q$, so their compositum is abelian. Lemma~\ref{lem:field-parameters} gives $K\subset\Q(\zeta_d)$ and $E\subset\Q(\zeta_{q_1d})$. If $E\subset\Q(\zeta_{N_0})$, then $N_0$ is divisible by the conductor of each abelian subfield of $E$. The conductor of $\Q(\zeta_{q_1})$ equals $q_1$, because $16\mid q_1$. The field $K$ ramifies at every prime dividing its discriminant $-d$, and $d$ is prime to $q_1$ since $d\equiv9239\pmod{18480}$ and $\gcd(9239,18480)=1$. A quadratic field of odd discriminant $-d$ has conductor $d$. Hence $\operatorname{lcm}(q_1,d)=q_1d$ divides $N_0$.

For (ii), $5040=2^4\cdot3^2\cdot5\cdot7$ and $q_1=q_0\cdot3l_0\cdot2^s$ with $q_0=2^4\cdot3\cdot5\cdot7\cdot11$, so $5040\mid q_1$. The degree is that of Lemma~\ref{lem:field-parameters} with $h=\varphi(q_0)=3840$. Statement (iii) is the second paragraph of the proof of Lemma~\ref{lem:finite-frames}. Indeed a finite place of $E^+$ that ramifies in $E$ has complex conjugation in its inertia group, and conjugation inverts $\zeta_3$ and $\zeta_5$, one of which has order prime to the residue characteristic and reduces injectively. For (iv), the prime $p$ is unramified in $E$, and the decomposition groups of the primes above $p$ in the abelian group $\operatorname{Gal}(E/\Q)$ coincide. A residue degree equal to one makes this common group trivial. Thus $p$ splits completely in $E$ and in each subfield, and the $2f$ primes above $p$ are distinct, so $\mathfrak P\ne\overline{\mathfrak P}$.
The congruence $d\equiv7\pmod 8$ gives $-d\equiv1\pmod8$, so $2$ splits in $K$. Complex conjugation interchanges the two primes of $K$ above $2$; a place of $E$ above either is therefore distinct from its conjugate. Such a place lies over a split place of $E^+$. The degree in (ii) is at least $3840$.
\end{proof}

Let $T$ denote the norm-one torus of $E/E^+$, so that $T(E^+_v)=\{y\in(E\otimes_{E^+}E^+_v)^\times:y\bar y=1\}$ at each finite place $v$ of $E^+$. At a place $v=w\bar w$ split in $E$, projection to the factor $w$ identifies $T(E^+_v)$ with $E_w^\times$ and $T(\mathcal O_v)$ with $\mathcal O_w^\times$. The integer $h_1$ of Section~\ref{sec:twist-measures} counts the classes of $T$ at the chosen level. The next lemma bounds it for every level group that contains the principal congruence subgroup at the places above $M$.

\begin{lemma}[Norm-one classes]\label{f2:lem:u1-classes}
Let $K_T=\prod_vK_{T,v}\subseteq T(\widehat{\mathcal O}_{E^+})$ be an open subgroup with $K_{T,v}=T(\mathcal O_v)$ for $v\nmid M$ and with $K_{T,v}\supseteq\{u\in\mathcal O_w^\times:u\equiv1\pmod{w}\}$ for $v=w\bar w$ dividing $M$. Then
\[
 h_1:=\#\bigl(T(E^+)\backslash T(\mathbb A_{E^+,f})/K_T\bigr)
 \le h_E\prod_{v\mid M}(q_v-1)\le h_E\,M^{f},
\]
where $q_v$ is the residue cardinality at $v$. For all sufficiently large $x$ we have $\log h_1\le x^{13}$. The same bound holds if $K_T$ also has principal level at the places above $N$.
\end{lemma}
\begin{proof}
Consider the homomorphism $j:\mathbb A_{E,f}^\times\to T(\mathbb A_{E^+,f})$, $j(z)=z/\bar z$. At a finite place $v$ of $E^+$ inert in $E$, Hilbert's Theorem 90 for the quadratic extension $E_w/E^+_v$ writes every element of $T(E^+_v)$ as $z/\bar z$ with $z\in E_w^\times$. This extension is unramified by Lemma~\ref{f2:lem:field}(iii), so $H^1(\operatorname{Gal}(E_w/E^+_v),\mathcal O_w^\times)=0$ and every element of $T(\mathcal O_v)$ has the form $z/\bar z$ with $z\in\mathcal O_w^\times$. At a split place $v=w\bar w$ the element $(a,a^{-1})$ equals $z/\bar z$ for $z=(a,1)$, and $z$ is a unit when $a$ is a unit. These local statements show that $j$ is surjective and that $j(\widehat{\mathcal O}_E^\times)=T(\widehat{\mathcal O}_{E^+})$. Since $j(E^\times)\subseteq T(E^+)$, the map $j$ induces a surjection
\[
 E^\times\backslash\mathbb A_{E,f}^\times/\widehat{\mathcal O}_E^\times
 \longrightarrow T(E^+)\backslash T(\mathbb A_{E^+,f})/T(\widehat{\mathcal O}_{E^+}).
\]
The left side is the ideal class group of $E$. The fibers of the projection from the classes modulo $K_T$ to the classes modulo $T(\widehat{\mathcal O}_{E^+})$ have at most $[T(\widehat{\mathcal O}_{E^+}):K_T]$ elements, and
\[
 [T(\widehat{\mathcal O}_{E^+}):K_T]\le\prod_{v\mid M}[\mathcal O_w^\times:1+\varpi_w\mathcal O_w]=\prod_{v\mid M}(q_v-1).
\]
The primes $p_0,p_1$ split completely in $E^+$, so there are $2f$ places $v\mid M$, half of them with $q_v=p_0$ and half with $q_v=p_1$. This gives the product bound $M^f$.

The proof of Lemma~\ref{lem:regular-numerics} gives $\log h_E\le2f\log(q_1d)+2f\log\zeta(2)$. Lemma~\ref{lem:scale-bounds} gives $f\le q_1\le x^{12}$, $\log M\le22L$ and $L\le x^{1/100}$. Therefore
\[
 \log h_1\le2f\bigl(12\log x+\log d+1\bigr)+22fL\le x^{13}
\]
for large $x$. Principal level at the $f$ places above $N$ multiplies the index by at most $N^f$, and $f\log N\le25fmL$ by Proposition~\ref{prop:level-N}. In fact $m\le2\sqrt{x}$, so the combined bound
\[
 \log h_1\le2f(12\log x+\log d+1)+22fL+25fmL=o(x^{13})
\]
also holds at level $N$.
\end{proof}

In particular the parameter bound $\log h_1\le x^{30}$ in Lemma~\ref{lem:regular-sum} holds for the actual field, with room to spare.

\begin{lemma}[Class stabilizers]\label{f2:lem:stabilizers}
Let $G$ be a unitary group over $E^+$ of rank $n_0$ for the extension $E/E^+$ that is compact at every real place. Let $K_f=\prod_vK_v\subset G(\mathbb A_{E^+,f})$ be an open compact subgroup, and let $v_0=w_0\bar w_0$ be a place above $M$ such that $K_{v_0}\subseteq\operatorname{GL}_{n_0}(\mathcal O_{w_0})$ under the identification $G(E^+_{v_0})\simeq\operatorname{GL}_{n_0}(E_{w_0})$. For every $h\in G(\mathbb A_{E^+,f})$ the group $\Gamma_h=G(E^+)\cap hK_fh^{-1}$ is finite, and its order divides $|\operatorname{GL}_{n_0}(k_{w_0})|$. If $n_0\le rt_0$ and $w_0$ is a chosen place, this order divides $G_{\rm ch}$.
\end{lemma}
\begin{proof}
The group $G(E^+)$ is discrete in $G(\mathbb A_{E^+})$ and $G(E^+\otimes\mathbb R)$ is compact, so $\Gamma_h$ is a discrete subgroup of a compact group and is finite. Conjugation by $h_{v_0}^{-1}$ embeds $\Gamma_h$ in $K_{v_0}\subseteq\operatorname{GL}_{n_0}(\mathbb Z_p)$, where $p\in\{p_0,p_1\}$ and $E_{w_0}=\Q_p$. Let $g=1+p^aX$ lie in the kernel of reduction modulo $p$, with $a\ge1$ and $X$ an integral matrix that is nonzero modulo $p$. For a prime $\ell'\ne p$ the binomial expansion gives $g^{\ell'}\equiv1+\ell'p^aX\pmod{p^{a+1}}$. For $\ell'=p\ge3$ it gives
\[
 g^p=1+p^{a+1}X+\sum_{i=2}^{p}\binom pip^{ia}X^i\equiv1+p^{a+1}X\pmod{p^{a+2}},
\]
because $\binom pip^{ia}$ is divisible by $p^{2a+1}$ for $2\le i<p$ and $p^{pa}$ is divisible by $p^{3a}$. In both cases $g^{\ell'}\ne1$. The kernel of reduction therefore has no element of prime order, and its intersection with the finite group $h_{v_0}^{-1}\Gamma_hh_{v_0}$ is trivial. Reduction embeds $\Gamma_h$ in $\operatorname{GL}_{n_0}(k_{w_0})$, and Lagrange's theorem gives the first divisibility. For $n_0\le n_1$ the block embedding makes $\operatorname{GL}_{n_0}(k_{w_0})$ a subgroup of $\operatorname{GL}_{n_1}(k_{w_0})$. With $n_1=rt_0$ the order divides the factor of $G_{\rm ch}$ at $w_0$.
\end{proof}

The ranks that occur in Section~\ref{sec:regular-twists} are $n_0=r+t'$ with $1\le t'\le t_0=5r$, and $r+5r\le5r^2=rt_0$ for $r\ge2$. Lemma~\ref{f2:lem:stabilizers} therefore gives one integer $c$, the least common multiple of the stabilizer orders at the base level and at every auxiliary level, with $c\mid G_{\rm ch}$. This is the integer $c$ of \eqref{eq:higman-norm} and of Theorem~\ref{thm:restricted-clearing-rows}. The class weights $1/d_h$ in the proof of Theorem~\ref{thm:restricted-clearing-rows} satisfy $G_{\rm ch}/d_h\in\Z$ for the same reason.

\begin{lemma}\label{lem:regular-sum}
Assume the parameter bounds
\begin{align*}
 (4f+3)r\log G_{\rm ch}+2&\le x^{999}\le x_1,\\
 B_{\rm wt}\log M+\log A_{\rm wt}&\le e^{180}bL,\\
 t_0\log X_{\rm odd}+c_{\rm aux}\log G_{\rm ch}&\le x^{4000},\qquad \log h_1\le x^{30},\\
 4\cdot10^6 e^{180}f(m/k)bL+(1+2t_0)x^{999}+x^{4000}+2\log G_{\rm ch}+x^{30}&\le\beta_*.
\end{align*}
Then $\sum_\ell e'_\ell\log\ell\le x_1$ and $\sum_\ell\gamma_\ell\le\beta_*$.
\end{lemma}
\begin{proof}
Use $\sum_\ell v_\ell(n)\log\ell=\log n$ for each positive integer $n$, and $\sum_\ell2^{-\ell}\log\ell\le\sum_{j\ge1}j2^{-j}=2$. Lemma~\ref{lem:crystalline-sum} gives the first contribution to the clearing sum. The other three contributions are $(1+2t_0)x^{999}$, at most $x^{4000}+2\log G_{\rm ch}$, and at most $x^{30}$. Add them and apply the last inequality.
\end{proof}
Proposition~\ref{prop:actual-regular-family} below verifies the row, measure and clearing conditions on the actual spaces. It gives the same twists $\xi_\iota$ for every stage, every power, every main pair, every ramified pair and both signs. Put $\beta_{j,\ell}=\gamma_\ell$ for all $j$. We have

\begin{equation}\label{eq:regular-budget}
 \sum_{\ell\in S}\beta_{j,\ell}\le\beta_*\qquad(S\text{ finite}).
\end{equation}

\begingroup
\subsection{The inertial scalar and the weight window}\label{f2:sec:scalar-weights}
This subsection derives two estimates for Sections~\ref{sec:local-galois} and~\ref{sec:bounded-descent} from the parameters of Section~\ref{sec:scales}. The first is the inertial element at $M$ that acts on a main row by a scalar with unit differences. The second is the value of the weight bound $B_{\rm wt}$.

\begin{lemma}\label{f2:lem:parameter-gap}
Let $x\ge2$, let $\ell$ be a prime, and let $s_0\in\{2,5\}$ be different from $\ell$. If $i$ and $j$ are integers with $1\le i\le m$ and $1\le j\le4r+2$, then $s_0^{\,s}$ does not divide $ij\,\ell^b$ for any $b\ge0$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:scale-bounds} gives $m<2\sqrt x$, $r<3x^5$ and $2^s\ge x^{11}$. Hence $0<ij\le2\sqrt x\,(12x^5+2)<x^{11}\le2^s\le s_0^{\,s}$, and $s_0$ is prime to $\ell$.
\end{proof}

\begin{proposition}[The inertial scalar]\label{f2:prop:inertial-scalar}
Let $\ell$ be a prime and let $w$ be a chosen place above $M$ of norm $q\ne\ell$, so that $q_2^2$ divides $q-1$. Let $\tau_w$ be a generator of the tame inertia group at $w$.
\begin{enumerate}[label=(\roman*)]
\item Let $\rho:G_E\to\operatorname{GL}_r(\overline{\Q}_\ell)$ be a continuous representation that is tamely ramified at $w$ and such that $\rho(\tau_w)$ has the eigenvalues $\alpha^{q^j}$, $0\le j<r$, for a root of unity $\alpha$ of order $q^r-1$. Put $\gamma_M=\tau_w^{\,(q^r-1)/(q-1)}$. Then $\rho(\gamma_M)$ is the scalar $\eta=\alpha^{(q^r-1)/(q-1)}$, a root of unity of order $q-1$.
\item Let $\rho:G_E\to\overline{\Q}_\ell^\times$ be a continuous character that is tamely ramified at $w$ and such that the order of $\eta=\rho(\tau_w)$ is a multiple of $q_2/\gcd(q_2,i)$ for an integer $1\le i\le m$. Put $\gamma_M=\tau_w$.
\end{enumerate}
In both cases
\[
 \bigl|(\eta^{\ell^a})^j-1\bigr|_\ell=1\qquad(a\ge0,\ 1\le j\le4r+2).
\]
The element $\gamma_M$ lies in an inertia group at a place prime to $\ell$, and it depends on $w$ and $\tau_w$ alone.
\end{proposition}
\begin{proof}
In (i) the $r$ eigenvalues are distinct, because $\alpha^{q^j}=\alpha^{q^{j'}}$ with $0\le j<j'<r$ would give $q^r-1\mid q^{j'-j}-1$. The matrix $\rho(\tau_w)$ is therefore diagonalizable. Put $e_0=(q^r-1)/(q-1)$. The number $\alpha^{e_0}$ has order $q-1$, so it is fixed by the $q$-th power map, and all eigenvalues of $\rho(\tau_w)^{e_0}$ are equal to $\eta=\alpha^{e_0}$.

A root of unity $\xi\in\overline{\Q}_\ell$ with $|\xi-1|_\ell<1$ has order a power of $\ell$. Suppose $|\eta^{\ell^aj}-1|_\ell<1$. Then $\eta^{\ell^{a+b}j}=1$ for some $b\ge0$. Choose $s_0\in\{2,5\}$ different from $\ell$. Both $2$ and $5$ divide $q_0$, so $s_0^{\,s+6}$ divides $q_2=(q_0d)^{s+6}$. In case (i) the order $q-1$ of $\eta$ is a multiple of $q_2^2$, so $s_0^{\,s}$ divides $\ell^{a+b}j$. In case (ii) the number $q_2$ divides $\gcd(q_2,i)\,\ell^{a+b}j$, so $s_0^{\,s}$ divides $ij\,\ell^{a+b}$. Both contradict Lemma~\ref{f2:lem:parameter-gap}.
\end{proof}

The hypothesis of (i) is the primitive local type of the paragraph on stable models. That paragraph shows that the normalized label $\zeta^{e+a}$ is again a root of unity of order $q^r-1$, so (i) applies to the normalized good row. For a main-pair line the hypothesis of (ii) holds when the inertial character at $w$ is the $i$-th power of a character of order $q_2$ with $1\le i\le m$, which is the form of a normalized main-pair line whose tame part at the chosen places is the $i$-th power of the character of order $q_2$ used in the twist. Proposition~\ref{f2:prop:inertial-scalar} gives the element $\gamma_M$ and the scalar $\eta$ required by Proposition~\ref{f2:prop:chebotarev-class}, and the rigidifier $\gamma_*$ of Section~\ref{sec:bounded-descent}. Propositions~\ref{prop:r3-row-attachment} and~\ref{prop:actual-labelled-rows} identify the inertial action of the actual good row with this primitive type; the calculation for the normalized main-pair character is included in the latter proposition.

\paragraph{The weight window.}
Write $h_2=r^8$ and $\Delta=2h_2$ as in \eqref{eq:rank-parameters}, and put
\[
 \eta_0=h_2^2+1,\qquad W_0=4t_0,\qquad B=b,\qquad G=\frac a{x_1},\qquad Q_c=kt_0 .
\]
The integers $B$ and $G$ are the two values of the weights $\kappa_\tau$ of \eqref{eq:integer-weights}. We use the convention of Section~\ref{sec:local-galois}, in which the cyclotomic character has jump $-1$.

\begin{definition}[Weight window]\label{f2:def:weight-window}
Let $0\le j\le m$. A row of rank $n_s$ with $t'$ slots satisfies the \emph{weight window} at the stage $j$ if the following conditions hold at every embedding $\sigma$ of $E$ in $\C$, with CM sign $\epsilon_\sigma$ and $S_{j,\sigma}=\kappa_\sigma+j\Delta+h_2-2t_0$.
\begin{enumerate}[label=(\roman*)]
\item Every jump $u$ of the main row at $\sigma$ satisfies $\Delta/4\le|u|\le2m\Delta$, or $|\epsilon_\sigma u+S_{j,\sigma}+2t_0|\le t_0$.
\item The number of jumps $u$ of the main row at $\sigma$ with $|u|\le2h_2^2$, counted with multiplicity, is at most $\lfloor n_sm/k\rfloor$.
\item The slots have the jumps $0,1,\ldots,t'-1$, and $t'\le t_0$.
\end{enumerate}
\end{definition}

Under (i) and (iii) the jumps of the row and of its slots at $\sigma$ lie in $[-\eta_0,\eta_0]\cup(-\epsilon_\sigma)[S_{j,\sigma},S_{j,\sigma}+W_0]$, and the jumps $-u-1$ of the Tate dual lie in the union with the opposite sign. The number $S_{j,\sigma}$ equals $B+\Delta_0$ or $G+\Delta_0$ with the shift $\Delta_0=j\Delta+h_2-2t_0$.

\begin{lemma}[The size list]\label{f2:lem:size-list}
For all sufficiently large $x$ and every $0\le j\le m$ the following inequalities hold, with $\Delta_0=j\Delta+h_2-2t_0$.
\begin{align*}
 99\bigl(Q_c^2+(W_0+1)Q_c+Q_c+W_0+m\bigr)&\le h_2, & 99h_2^3&\le G,\\
 99\bigl(Gh_2^3+G\bigr)&\le B, & 99\bigl((\eta_0+W_0)Q_c+\eta_0+h_2\bigr)&\le h_2^3,\\
 0\le\Delta_0&<\eta_0, & 2\log(4B)&<m,\\
 6\bigl(2h_2^3+\eta_0+W_0\bigr)+\Delta_0&<30h_2^3 .
\end{align*}
\end{lemma}
\begin{proof}
Lemma~\ref{lem:scale-bounds} gives $k\le3x^5$, $x^5\le r<3x^5$, $t_0=5r$, $\sqrt x\le m<2\sqrt x$, $x_1\ge x^{10^6}$, $b\ge x_1^{10^6}$ and $L^{100}\le x$. Hence $Q_c\le45x^{10}$, $W_0<60x^5$ and $h_2\ge x^{40}$. The left side of the first inequality is at most $99\cdot5000\,x^{20}$. In the second, $h_2^3<3^{24}x^{120}$ and $G=xb/x_1\ge x_1$. The third is $99(h_2^3+1)\le B/G=x_1/x$. The left side of the fourth is at most $99\cdot46x^{10}\cdot2h_2^2$, which is at most $h_2^3$ because $h_2\ge x^{40}$. For the fifth, $\Delta_0\ge h_2-30x^5\ge0$ and $\Delta_0\le(2m+1)h_2<h_2^2$. For the sixth, $2\log(4B)=2L+2\log4\le2x^{1/100}+3<\sqrt x$. The last left side is at most $12h_2^3+8h_2^2+360x^5$.
\end{proof}

\begin{lemma}[A sufficient identification of the stage weights]\label{r3:lem:stage-window}
Let the main row have rank $r=k+m-1$. Suppose its normalized jumps at an embedding $\sigma$ and stage $j\in\{0,\ldots,m\}$ are
\[
 u_i=\lfloor t_0/2\rfloor-\epsilon_\sigma(a_i+w_j),
 \qquad w_j=\kappa_\sigma+j\Delta+h_2+e_j,
\]
where $\Delta=2h_2$. Suppose the $r$ indices split into $k-1$ indices $X$ and $m$ indices $M_H$, and, for some errors $e_i$,
\[
 \begin{aligned}
 a_i&=k/2-1-i+e_i &&(0\le i\le k-2),\\
 a_a&=-\kappa_\sigma-(a+1)\Delta+e_a &&(0\le a<m),\\
 |e_i+e_j|,&\ |e_a+e_j|\le r.
 \end{aligned}
\]
If the slots have the jumps of Definition~\ref{f2:def:weight-window}(iii), the row satisfies that definition for all sufficiently large $x$.
\end{lemma}
\begin{proof}
On $X$ we have
\[
 \left|\epsilon_\sigma u_i+\kappa_\sigma+j\Delta+h_2\right|
 \le \lfloor t_0/2\rfloor+(k/2-1)+r\le4r<t_0.
\]
In particular the absolute values of these jumps exceed $\kappa_\sigma-t_0\ge G-t_0>2h_2^2$ by Lemma~\ref{f2:lem:size-list}. On $M_H$,
\[
 \epsilon_\sigma u_a=-(j-a-1)\Delta-h_2+\epsilon_\sigma\lfloor t_0/2\rfloor-e_a-e_j .
\]
The magnitude of $(j-a-1)\Delta+h_2$ lies between $\Delta/2$ and $(m-1/2)\Delta$. The remaining summands have magnitude at most $7r/2$, which is at most $\Delta/4$ for large $x$. Thus $\Delta/4\le |u_a|\le2m\Delta$. There are at most $m\le\lfloor rm/k\rfloor$ low jumps. These are the first two assertions of Definition~\ref{f2:def:weight-window}.
\end{proof}

\begin{lemma}[Bounded shifts of the main row]\label{rsix:lem:weight-shift}
Under the assumptions of Lemma~\ref{r3:lem:stage-window}, replace the main-row jumps by $u_i+s_\sigma$ for a common integer $s_\sigma$ with $|s_\sigma|\le r$. If the normalized cyclotomic slots remain as in Definition~\ref{f2:def:weight-window}(iii), the weight window still holds for sufficiently large $x$.
\end{lemma}
\begin{proof}
On the $k-1$ indices of $X$, the defining error is at most
\[
 \lfloor t_0/2\rfloor+k/2-1+2r\le5r-1<t_0,
\]
using $t_0=5r$ and $k\le r$. On the $m$ remaining indices the distance from the half-step grid changes by at most $r$, so the error in the second calculation of Lemma~\ref{r3:lem:stage-window} is at most $9r/2$. For sufficiently large $x$ this is at most $\Delta/4$, whence the jumps remain in $[\Delta/4,2m\Delta]$ in absolute value. The number of low jumps is unchanged and is at most $m\le\lfloor rm/k\rfloor$. The slot condition is imposed separately because a uniform shift of the main row need not preserve the slot jumps.
\end{proof}

\begingroup
\paragraph{Archimedean parameters and jumps.}
Let $\pi$ be a constituent as in Section~\ref{sec:local-galois}, with base change $\Pi=\boxplus_i\operatorname{Speh}(\mu_i,b_i)$ of rank $n_0$ and with the representation $R_\pi$. For an embedding $\tau\colon E\to\C$ the restriction to $\C^\times$ of the Langlands parameter of $\Pi_\tau$ is a sum of characters $z\mapsto z^{p}\bar z^{q}$. The $n_0$ exponents $p$ are the \emph{exponents of $\Pi$ at $\tau$}. For the block $\operatorname{Speh}(\mu_i,b_i)$ they are the numbers $p'+(b_i-1)/2-a$, where $p'$ is an exponent of $\mu_i$ at $\tau$ and $0\le a<b_i$.
\begin{proposition}[Jumps of the attached representation]\label{f2:prop:real-galois}
Assume that the cuspidal constituents used in Section~\ref{sec:local-galois} are regular algebraic and polarized with the stated attachment and weight normalization, so that the Hodge--Tate comparison of \cite[Thm.~2.1.1(3)]{BLGGT} applies. The jumps of $R_\pi$ at the embedding $\iota\circ\tau$ are the numbers $(n_0-1)/2-p$, where $p$ runs over the exponents of $\Pi$ at $\tau$. If $\theta$ is an algebraic Hecke character whose component at $\tau$ is $z\mapsto z^s\bar z^{s'}$, its avatar $\psi_\theta$ has the jump $-s$ at $\iota\circ\tau$.
\end{proposition}
\begin{proof}
The character $|\cdot|$ has the component $z\mapsto z\bar z$ and the avatar $\chi$, of jump $-1$, and the avatar is multiplicative. This gives the second assertion. Let $\mu'$ be a regular algebraic conjugate self-dual cuspidal representation of rank $d$ and weight $a=(a_{\tau,j})$. By \cite[Thm.~2.1.1(3)]{BLGGT} the jumps of $r_\iota(\mu')$ at $\iota\circ\tau$ are $a_{\tau,j}+d-j$, in the convention in which $\chi$ has the jump $-1$. The representation $\mu'_\tau$ has the infinitesimal character of the dual of the algebraic representation of highest weight $a_\tau$, so its exponents at $\tau$ are $-a_{\tau,j}-(d+1)/2+j$. Hence the jumps of $r_\iota(\mu')$ are $(d-1)/2-p'$ for the exponents $p'$ of $\mu'$. Apply this to $\mu'=\mu_i\upsilon^{\epsilon_i}$ and use the second assertion for $\theta_{ia}$. The jumps of $r_\iota(\mu_i\upsilon^{\epsilon_i})\otimes\psi_{\theta_{ia}}$ are the negatives of the exponents at $\tau$ of $(\mu_i\upsilon^{\epsilon_i}|\det|^{(1-d_i)/2})\otimes\theta_{ia}$. By the identity displayed in Section~\ref{sec:local-galois} this representation is $\mu_i|\det|^{(b_i-1)/2-a+(1-n_0)/2}$, whose exponents are $p'+(b_i-1)/2-a+(1-n_0)/2$.
\end{proof}
\begin{proposition}[The normalized row]\label{f2:prop:normalized-row}
Under the comparison hypothesis of Proposition~\ref{f2:prop:real-galois}, suppose that $\Pi=\Pi_R\boxplus\operatorname{Speh}(\mu_0,t')$, where $\mu_0$ is a conjugate self-dual Hecke character and $\Pi_R$ has rank $n_s=n_0-t'$ and satisfies $\Pi_R^c\simeq\Pi_R^\vee$. Let $c_\tau$ be the exponent of $\mu_0$ at $\tau$. Suppose that $\eta$ is a character of $G_E$ with Hodge--Tate jumps $e_\tau$ at the embeddings $\iota\circ\tau$, and that
\[
 R_\pi\otimes\eta\simeq R\oplus\bigoplus_{a=0}^{t'-1}\chi^{-a},
\]
where the summand $\chi^{-a}$ is the twist by $\eta$ of the summand of $R_\pi$ which belongs to the index $a$ of the block $\operatorname{Speh}(\mu_0,t')$.
\begin{enumerate}
\item[(i)] $e_\tau=c_\tau-n_s/2$ for every $\tau$.
\item[(ii)] The jumps of $R$ at $\iota\circ\tau$ are the numbers $(t'-1)/2-(p-c_\tau)$, where $p$ runs over the exponents of $\Pi_R$ at $\tau$.
\item[(iii)] Fix a CM type and let $\epsilon_\sigma=1$ on it and $-1$ on its conjugate. For $\sigma$ in the CM type let $p_1(\sigma),\dots,p_{n_s}(\sigma)$ be the exponents of $\Pi_R$ at $\sigma$. Then the jumps of $R$ at $\iota\circ\sigma$ and at $\iota\circ\bar\sigma$ are
\[
 u_i=\frac{t'-1}2-\epsilon\,(p_i(\sigma)-c_\sigma),\qquad\epsilon=1\text{ and }\epsilon=-1 .
\]
The two jumps with the same index have the sum $t'-1$.
\end{enumerate}
\end{proposition}
\begin{proof}
By Proposition~\ref{f2:prop:real-galois} the summand of $R_\pi$ with the index $a$ of the last block has the jump $(n_0-1)/2-c_\tau-(t'-1)/2+a=n_s/2-c_\tau+a$ at $\iota\circ\tau$. After the twist by $\eta$ it is $\chi^{-a}$, of jump $a$. This gives (i). The jumps of $R$ are then $(n_0-1)/2-p+c_\tau-n_s/2$, which is (ii). For (iii), the exponents at $\bar\sigma$ of a representation $\Pi'$ are the exponents at $\sigma$ of $\Pi'^c$. Conjugate self-duality gives $p_i(\bar\sigma)=-p_i(\sigma)$ and $c_{\bar\sigma}=-c_\sigma$, and (ii) at $\tau=\bar\sigma$ is the formula with $\epsilon=-1$.
\end{proof}
For $t'=t_0$ the sum $t'-1$ is $2\lfloor t_0/2\rfloor$, because $t_0=5r$ is odd. Proposition~\ref{f2:prop:normalized-row}(iii) is then the description of the jumps of the rows of rank $r$ which precedes Lemma~\ref{lem:cocycle-rank}, with $a_i(v)+w_j(v)=p_i(\sigma)-c_\sigma$. For a row with $t'<t_0$ slots the constant $\lfloor t_0/2\rfloor$ of that description is replaced by $(t'-1)/2$. The next lemma shows that the weight window does not depend on this constant.
\begin{lemma}[The weight window with a general constant]\label{f2:lem:window-constant}
Let $0\le j\le m$ and let $\sigma$ be an embedding with sign $\epsilon_\sigma$. Suppose that the main row has rank $r=k+m-1$ and the jumps
\[
 u_i=c_\sigma-\epsilon_\sigma(a_i+w_j),\qquad w_j=\kappa_\sigma+j\Delta+h_2+e_j,\qquad|c_\sigma|\le\lfloor t_0/2\rfloor+r,
\]
where the $r$ indices are divided into $k-1$ indices with $a_i=k/2-1-i+e_i$, $0\le i\le k-2$, and $m$ indices with $a_a=-\kappa_\sigma-(a+1)\Delta+e_a$, $0\le a<m$, and where $|e_i+e_j|\le r$ and $|e_a+e_j|\le r$. Then conditions (i) and (ii) of Definition~\ref{f2:def:weight-window} hold at $\sigma$ for large $x$. This applies to $c_\sigma=(t'-1)/2$ for every $1\le t'\le t_0$.
\end{lemma}
\begin{proof}
On the first $k-1$ indices,
\[
 |\epsilon_\sigma u_i+\kappa_\sigma+j\Delta+h_2|\le|c_\sigma|+\frac k2-1+r\le\frac{5r}2+r+\frac r2-1+r<t_0 ,
\]
because $k\le r$ and $t_0=5r$. These jumps are far, and their absolute values exceed $2h_2^2$ by Lemma~\ref{f2:lem:size-list}. On the remaining indices $\epsilon_\sigma u_a=\epsilon_\sigma c_\sigma-(2(j-a-1)+1)h_2-e_a-e_j$. The integer $2(j-a-1)+1$ is odd and of absolute value at most $2m-1$, so the middle term has absolute value between $\Delta/2$ and $(m-\tfrac12)\Delta$. The other terms have absolute value at most $\lfloor t_0/2\rfloor+2r\le\Delta/4$. Hence $\Delta/4\le|u_a|\le2m\Delta$. At most $m$ jumps are low, and $m\le\lfloor rm/k\rfloor$ because $k\le r$.
\end{proof}
\begin{proposition}[The actual row weights and the common local support]\label{prop:actual-row-weights}
For every actual good descent at stage $1\le j\le m$, the normalized main row of Section~\ref{sec:local-galois} has, at $\sigma$ over $v$, exactly the $r$ jumps
\[
 J_{j,\sigma}=\left\{\frac{t_0-1}{2}-\epsilon_\sigma
                 (\lambda_q(v)+w_j(v)):0\le q<r\right\},
 \qquad w_j(v)=\kappa_v+(j+\tfrac12)\Delta,
\]
where the ordered parameter is
\begin{equation}
 \lambda_q(v)=
 \begin{cases}
 k/2-1-q,&0\le q<k-1,\\
 -\kappa_v-(a+1)\Delta,&q=k-1+a,\quad0\le a<m.
 \end{cases}                                                  \label{legacy:eq:8.A3}
\end{equation}
There are no coordinate errors in these formulas. For a main pair $(\nu,z)$ of stage $j$ the unique jump is $z-1-\epsilon_\sigma c_v$, where
\[
 m<z\le r,\qquad w_j(v)+r-t_0\le c_v\le w_j(v),
 \qquad t'=2z-1.
\]
Both kinds of rows satisfy Definition~\ref{f2:def:weight-window}. Every normalized ambient eigensystem in the type space of Proposition~\ref{prop:actual-labelled-rows}, at every permitted additional level, has the common jump multiset
\[
 J_{j,\sigma}\sqcup\{0,1,\ldots,t_0-1\}
\]
in the rank-$r$ case, and the same assertion with the single main-pair jump and $0,\ldots,2z-2$ in the rank-one case.
\end{proposition}
\begin{proof}
The target parameter and stage weight are those of the theta chain. In the last $m$ entries its parameter is $\Delta/2-w_{a+1}$, which equals $-\kappa_v-(a+1)\Delta$; the first $k-1$ entries are the consecutive integers in \eqref{legacy:eq:8.A3}. This is the same parameter as the one in Lemma~\ref{orb:lem:common-parameter}. The rank $k$ is even, so its half is an integer. The rank $r$ and $t_0=5r$ are odd.

To check the Galois normalization, write the algebraic weight of the good form as a determinant exponent $d_v$ and column multiplicities $b_v(h)$. Its doubled Harish--Chandra parameter satisfies
\[
 2\lambda_q(v)=2\left(d_v+\sum_{h=q+1}^{r-1}b_v(h)\right)+r-1-2q.
\]
At the CM embedding the jump of the raw attachment is $-d_v-\sum_{h=q+1}^{r-1}b_v(h)+q$; at the conjugate embedding it is $d_v+\sum_{h=q+1}^{r-1}b_v(h)+r-1-q$. These are respectively $(r-1)/2-\lambda_q$ and $(r-1)/2+\lambda_q$, by the displayed identity and Proposition~\ref{f2:prop:real-galois}. The character $\theta_j$ constructed above has exponent $(r-t_0)/2+\epsilon_\sigma w_j$. Its avatar lowers the jump by that exponent. Hence the normalized jump is
\[
 \frac{r-1}{2}-\epsilon_\sigma\lambda_q
   -\left(\frac{r-t_0}{2}+\epsilon_\sigma w_j\right)
 =\frac{t_0-1}{2}-\epsilon_\sigma(\lambda_q+w_j),
\]
as asserted. In particular the jumps at $\sigma$ and $\bar\sigma$ with the same index sum to $t_0-1\ge0$.

For $0\le q<k-1$ we have $|\lambda_q|\le k/2-1$, so
\[
 \left|\epsilon_\sigma u_q+w_j\right|
  =\left|\epsilon_\sigma\frac{t_0-1}{2}-\lambda_q\right|
  \le\frac{t_0-1}{2}+\frac k2-1<t_0.
\]
These are the far jumps. Their absolute values exceed $w_j-t_0>2h_2^2$, by Lemma~\ref{f2:lem:size-list}. For the last $m$ entries put $i=q+2-k$, so $1\le i\le m$. Then
\[
 \lambda_q+w_j=(j-i+\tfrac12)\Delta.
\]
Because both $i$ and $j$ lie in $\{1,\ldots,m\}$, the absolute value on the right is between $\Delta/2$ and $(m-\tfrac12)\Delta$. For large $x$, $(t_0-1)/2\le\Delta/4$. Thus
\[
 \frac\Delta4\le |u_q|\le(m-\tfrac12)\Delta+\frac\Delta4<2m\Delta.
\]
Since $2m\Delta\le2h_2^2$ for large $x$, exactly $m$ main jumps are low. The required upper bound follows from $m\le\lfloor rm/k\rfloor$.

For the main-pair character, the normalization from the trivial attachment already gave $u=z-1-\epsilon_\sigma c_v$. Its defining weight interval gives
\[
 0\le w_j-c_v\le t_0-r,
 \qquad
 |\epsilon_\sigma u+w_j|
   =|\epsilon_\sigma(z-1)+w_j-c_v|
   \le (z-1)+(t_0-r)<t_0.
\]
This is a far jump and has absolute value greater than $2h_2^2$. Its low-jump count is zero, as required for rank one because $m<k$. The conjugate jumps sum to $2z-2\ge0$, and the number of slots is $2z-1\le2r-1<t_0$.

It remains to verify the support of an arbitrary ambient system. Its algebraic weight and normalizing character are fixed before the system is chosen. Let $A_p$ be twice the Harish--Chandra parameter of that weight, and let $r_-$ be the negative index of the source signature. Direct substitution of the determinant exponent and column multiplicities, as above, gives its normalized jump at index $p$ as
\[
 \frac{t'-1-\epsilon_\sigma(A_p-2r_-+n_s)}2.
\]
The parameter rule for the theta pair adjoins the doubled block $t'-1,t'-3,\ldots,1-t'$ to the shifted source parameter. Explicitly its multiset is
\[
 \{A_p-2r_-+n_s:0\le p<n_0\}
   =\{2\lambda_q+2w_j:0\le q<n_s\}
       \sqcup\{t'-1-2b:0\le b<t'\}.
\]
For the rank-one pair replace $\lambda_q+w_j$ by $c_v$ and use $t'=2z-1$. Inserting the first block gives the main jumps just calculated. Inserting the second gives $b$ on the CM type and $t'-1-b$ on its conjugate; both are precisely the multiset $0,\ldots,t'-1$. The cardinality is $n_s+t'=n_0$, so no jump is omitted. This proves the common support directly from the fixed weight, even for a nonmatching ambient system. At a matching system it agrees with the direct-sum decomposition supplied by \eqref{eq:ambient-trace-match}. All twists under consideration have infinity weight zero and are unramified at the coefficient places, so they change neither calculation.
\end{proof}

\begin{proposition}[The inertial type at a chosen place]\label{f2:prop:inertial-real-galois}
Let $w$ be a chosen place with residue field $k_w$ of cardinality $q$, and let $\ell$ be a prime different from the residue characteristic of $w$. Let $\pi_w$ be an irreducible smooth representation of $\operatorname{GL}_{n_0}(E_w)$ which contains the type of Section~\ref{sec:local-galois}: the inflation to the parahoric subgroup $P$ of $\rho_c\otimes\one$, where $\rho_c$ is the cuspidal representation of $\operatorname{GL}_{n_s}(k_w)$ attached to a character $\theta$ of $\mathbb F_{q^{n_s}}^\times$ in general position. Assume the indicated supercuspidal-support calculation with zero monodromy and the depth-zero admissible-pair local Langlands comparison used in the proof. Then the Weil--Deligne representation of $\pi_w$ has monodromy zero, and its restriction to the inertia group is
\[
 \bigoplus_{j=0}^{n_s-1}\theta^{q^j}\oplus\one^{\,t'},
\]
where $\theta$ is viewed as a character of the inertia group through the tame quotient $\mathbb F_{q^{n_s}}^\times$. In particular a tame generator has the eigenvalues $\alpha^{q^j}$, $0\le j<n_s$, on the complement of the slots, with $\alpha$ of the order of $\theta$.
\end{proposition}
\begin{proof}
By the computation of Section~\ref{sec:local-galois} the supercuspidal support of $\pi_w$ consists of a depth-zero supercuspidal representation $\pi_1$ of $\operatorname{GL}_{n_s}(E_w)$ which contains the inflation of $\rho_c$, and of $t'$ unramified characters, and the monodromy is zero. The local correspondence is compatible with supercuspidal supports \cite{HT01}, so it suffices to restrict the parameter of $\pi_1$ to inertia. Let $L$ be the unramified extension of $E_w$ of degree $n_s$ and let $\xi$ be a tamely ramified character of $L^\times$ whose restriction to the units is the inflation of $\theta$. The representation $\pi_1$ is the one attached to the admissible pair $(L/E_w,\xi)$ for a suitable such $\xi$ \cite{MoyPrasad96,BushnellHenniartI}, and its parameter is induced from the character $\mu_\xi\xi$ of the Weil group of $L$, where $\mu_\xi$ is unramified because $L/E_w$ is unramified \cite{BushnellHenniartI}. The inertia groups of $L$ and of $E_w$ are equal, and the restriction of the induced representation to inertia is the sum of the conjugates of $\xi$ under $\operatorname{Gal}(L/E_w)$, which are the characters $\theta^{q^j}$.
\end{proof}
Proposition~\ref{f2:prop:inertial-real-galois} is the comparison used before Lemma~\ref{lem:cocycle-rank} and in Proposition~\ref{f2:prop:inertial-scalar}. The eigenvalues are primitive of order $q^{n_s}-1$ exactly when $\theta$ is faithful, and the argument before Lemma~\ref{lem:cocycle-rank} shows that the normalizing twist preserves this. Proposition~\ref{prop:actual-labelled-rows} establishes the type membership for the actual eigensystems and for every raised-level ambient system used in the clearing argument.

\endgroup

Proposition~\ref{prop:actual-row-weights} identifies these parameters and their normalizing shifts for both actual kinds of rows, and gives the same support for every ambient system in the fixed type space. In particular the sufficient conditions of Lemma~\ref{r3:lem:stage-window} hold with all coordinate errors zero at each actual stage $1\le j\le m$. The main-pair character has no low jump, so its rank-one count is verified separately rather than inferred from the rank-$r$ count.

\begin{proposition}[The weight bound]\label{f2:prop:weight-bound}
Suppose that the rows satisfy the weight window of Definition~\ref{f2:def:weight-window} at their stages. Then, for large $x$, the far jumps at the embeddings $\sigma$ with $\kappa_\sigma=b$ have absolute values in the interval $(b-30h_2^3,\,b+30h_2^3]$, the far jumps at the remaining embeddings have absolute values in $[G,\,G+\eta_0+W_0]$ with $99(Gh_2^3+G)\le b$, and all jumps have absolute value at most $2b$. The integer $B_{\rm wt}=b$ is the large weight $B$ of the size list of Lemma~\ref{f2:lem:size-list}. With this value the hypothesis $B_{\rm wt}\le Cb$ of Lemma~\ref{lem:regular-numerics} holds with $C=1$.
\end{proposition}
\begin{proof}
A far jump $u$ at $\sigma$ satisfies $S_{j,\sigma}+t_0\le|u|\le S_{j,\sigma}+3t_0$ by Definition~\ref{f2:def:weight-window}(i). Lemma~\ref{f2:lem:size-list} gives $0\le\Delta_0<\eta_0$, and $\eta_0+W_0<30h_2^3$. The low jumps and the slot jumps have absolute value at most $\eta_0<b$.
\end{proof}

For the actual rows take $B_{\rm wt}=b$. Proposition~\ref{prop:actual-row-weights} verifies the window at every stage and every coefficient embedding, and Proposition~\ref{prop:actual-labelled-rows} verifies the common local type. The interval $(b-30h_2^3,b+30h_2^3]$ in $A_{\rm wt}$ therefore contains the required large far jumps. The local estimates apply to the entire fixed-type ambient family, including its nonmatching eigensystems and all additional levels allowed in the clearing argument.
\endgroup

\begingroup
\subsection{Odd characters and the prime triangle}\label{f2:sec:odd}
The character rows of Proposition~\ref{prop:ribet-character-matrices} need a uniform bound for the odd cocycles of $E$ and a family of auxiliary places with a triangular reciprocity law. This subsection proves the bound and constructs the places. The inputs are classical: Gauss sums, the theorems of Chebotarev and Minkowski, class field theory and Poitou--Tate duality.

\paragraph{Stickelberger bounds.}
Let $B_k(X)=\sum_{i=0}^k\binom kiB_iX^{k-i}$ denote the Bernoulli polynomials, with $B_1=-\tfrac12$. For a Dirichlet character $\psi$ write $\Z[\psi]$ for the ring generated by its values, the ring of integers of a cyclotomic field.

\begin{definition}[Stickelberger bound]\label{f2:def:stickelberger}
Let $\mathsf N\ge1$ and $e\ge1$ be integers. A positive integer $X$ is a \emph{Stickelberger bound} for $(\mathsf N,e)$ if it has the following two properties.
\begin{enumerate}[label=(\roman*)]
\item For every prime $\ell$ there is a positive integer $c\equiv1\pmod{\mathsf N}$, prime to $\ell$, such that $(c^e-1)(c^{e+1}-1)$ divides $X$.
\item For every positive integer $c\equiv1\pmod{\mathsf N}$ and every Dirichlet character $\psi$ modulo $\mathsf N$ with $\psi(-1)=(-1)^{e+1}$ there is $w\in\Z[\psi]$ such that
\[
 (c^{e+1}-1)X\equiv2w\sum_{a=0}^{\mathsf Nm-1}\Bigl\lfloor\frac{ca}{\mathsf Nm}\Bigr\rfloor a^e\psi(a)\pmod{m\Z[\psi]}
\]
for every integer $m\ge1$ prime to $c$.
\end{enumerate}
\end{definition}

For integers $\mathsf N\ge1$, $e\ge0$ and $t$ put $b_{\mathsf N,e}(t)=(e+2)!\,\mathsf N^{e+1}B_{e+1}(t/\mathsf N)$, and for a Dirichlet character $\psi$ modulo $\mathsf N$ put
\[
 \beta_\psi=\sum_{t=0}^{\mathsf N-1}\psi(t)\,b_{\mathsf N,e}(t).
\]
By the theorem of von Staudt and Clausen the denominator of $B_i$ is a product of distinct primes $p$ with $p-1\mid i$, so $(i+1)!B_i\in\Z$. Consequently $(j+1)!\,\mathsf N^jB_j(t/\mathsf N)=(j+1)!\sum_{i\le j}\binom jiB_it^{j-i}\mathsf N^i$ is an integer for every $j\ge0$. In particular $b_{\mathsf N,e}(t)\in\Z$ and $\beta_\psi\in\Z[\psi]$.

\begin{lemma}[Voronoi's congruence]\label{f2:lem:voronoi}
Let $\mathsf N\ge1$, $e\ge0$, let $c\equiv1\pmod{\mathsf N}$ be a positive integer and $m\ge1$ an integer prime to $c$. For every Dirichlet character $\psi$ modulo $\mathsf N$,
\[
 (c^{e+1}-1)\,\beta_\psi\equiv(e+2)!\,(e+1)\,\mathsf N\,c^e\sum_{a=0}^{\mathsf Nm-1}\psi(a)\,a^e\Bigl\lfloor\frac{ca}{\mathsf Nm}\Bigr\rfloor\pmod{m\Z[\psi]}.
\]
\end{lemma}
\begin{proof}
Put $F=\mathsf Nm$, which is prime to $c$. For $0\le a<F$ write $ca=F\lfloor ca/F\rfloor+r_a$ with $0\le r_a<F$. The map $a\mapsto r_a$ is a permutation of $\{0,\ldots,F-1\}$, and $r_a\equiv ca\equiv a\pmod{\mathsf N}$, so $\psi(r_a)=\psi(a)$. The binomial theorem gives
\[
 r_a^{\,e+1}\equiv(ca)^{e+1}-(e+1)F(ca)^e\Bigl\lfloor\frac{ca}F\Bigr\rfloor\pmod{F^2}.
\]
Multiply by $\psi(a)$ and sum over $a$. With $S=\sum_{a=0}^{F-1}\psi(a)a^{e+1}$ and $\Sigma=\sum_{a=0}^{F-1}\psi(a)a^e\lfloor ca/F\rfloor$ we obtain

\begin{equation}\label{f2:eq:voronoi-1}
 (c^{e+1}-1)S\equiv(e+1)Fc^e\,\Sigma\pmod{F^2\Z[\psi]}.
\end{equation}
Next write $a=t+\mathsf Nj$ with $0\le t<\mathsf N$ and $0\le j<m$. The identities $\sum_{j=0}^{m-1}(j+x)^{k}=\bigl(B_{k+1}(x+m)-B_{k+1}(x)\bigr)/(k+1)$ and $B_{k+1}(x+m)=\sum_{i=0}^{k+1}\binom{k+1}iB_{k+1-i}(x)m^i$ give
\[
 (e+2)!\,S=\sum_{t=0}^{\mathsf N-1}\psi(t)\sum_{i=1}^{e+2}(e+1)!\binom{e+2}i\mathsf N^{e+1}B_{e+2-i}(t/\mathsf N)\,m^i .
\]
The term $i=1$ equals $m\,b_{\mathsf N,e}(t)$. For $i\ge2$ put $j=e+2-i\le e$. Then $(e+1)!\,\mathsf N^{e+1}B_j(t/\mathsf N)$ is the product of the integers $(e+1)!/(j+1)!$, $\mathsf N^{e+1-j}$ and $(j+1)!\mathsf N^jB_j(t/\mathsf N)$. Hence $(e+2)!\,S=m\beta_\psi+m^2\gamma$ with $\gamma\in\Z[\psi]$. Multiply \eqref{f2:eq:voronoi-1} by $(e+2)!$ and substitute. Both sides are divisible by $m$ in the torsion-free ring $\Z[\psi]$, and division by $m$ gives
\[
 (c^{e+1}-1)(\beta_\psi+m\gamma)\equiv(e+2)!\,(e+1)\,\mathsf N\,c^e\,\Sigma\pmod{\mathsf N^2m\,\Z[\psi]}.
\]
Reduction modulo $m$ proves the lemma.
\end{proof}

\begin{theorem}[Existence of Stickelberger bounds]\label{f2:thm:stickelberger}
For all integers $\mathsf N\ge1$ and $e\ge1$ there is a Stickelberger bound $X$ for $(\mathsf N,e)$ with $1\le X\le2^{(\mathsf N+e+3)^6}$.
\end{theorem}
\begin{proof}
Let $\Psi$ be the set of Dirichlet characters $\psi$ modulo $\mathsf N$ with $\psi(-1)=(-1)^{e+1}$, and put
\[
 c_1=\bigl((1+\mathsf N)^e-1\bigr)\bigl((1+\mathsf N)^{e+1}-1\bigr)\bigl((1+2\mathsf N)^e-1\bigr)\bigl((1+2\mathsf N)^{e+1}-1\bigr),\qquad
 X=c_1\Bigl|\prod_{\psi\in\Psi}\beta_\psi\Bigr| .
\]
The Galois group of the cyclotomic field generated by all values permutes $\Psi$ and satisfies $\sigma(\beta_\psi)=\beta_{\sigma\psi}$, because the numbers $b_{\mathsf N,e}(t)$ are rational integers. The product over $\Psi$ is therefore a rational number and an algebraic integer, hence an integer.

We show $\beta_\psi\ne0$ for $\psi\in\Psi$. Put $k=e+1\ge2$. The Hurwitz zeta function satisfies $\zeta(1-k,x)=-B_k(x)/k$, so the Dirichlet series $L(s,\psi)=\sum_{n\ge1}\psi(n)n^{-s}=\mathsf N^{-s}\sum_{t=1}^{\mathsf N}\psi(t)\zeta(s,t/\mathsf N)$ has the value
\[
 L(1-k,\psi)=-\frac{\mathsf N^{k-1}}k\sum_{t=1}^{\mathsf N}\psi(t)B_k(t/\mathsf N)=-\frac{\beta_\psi}{k\,(e+2)!\,\mathsf N}
\]
at $s=1-k$ \cite[Theorem~4.2]{Washington}. Here we used $B_k(1)=B_k(0)$ for $k\ge2$ when $\mathsf N=1$. If $\psi$ is induced by the primitive character $\psi_0$, then $L(s,\psi)=L(s,\psi_0)\prod_{p\mid\mathsf N}(1-\psi_0(p)p^{-s})$. The Euler factors at $s=1-k$ are nonzero because $|\psi_0(p)p^{k-1}|\in\{0,p^{k-1}\}$ and $k\ge2$. The functional equation expresses $L(1-k,\psi_0)$ as a nonzero multiple of $L(k,\overline{\psi_0})$ when $\psi_0(-1)=(-1)^k$, and $L(k,\overline{\psi_0})\ne0$ by its Euler product \cite[Chapter~4]{Washington}. Hence $\beta_\psi\ne0$, and $X\ge1$.

For property (i), let $\ell$ be a prime. If $\ell$ divided both $1+\mathsf N$ and $1+2\mathsf N$ it would divide $\mathsf N$ and then $1$. One of the two integers is therefore prime to $\ell$, both are congruent to $1$ modulo $\mathsf N$, and $(c^e-1)(c^{e+1}-1)$ divides $c_1$ for each of them.

For property (ii), let $\psi\in\Psi$ and $c\equiv1\pmod{\mathsf N}$. The quotient $\kappa=X/\beta_\psi$ is, up to sign, $c_1$ times the product of the other $\beta_{\psi'}$. It is an algebraic integer in the field generated by the values of $\psi$, hence $\kappa\in\Z[\psi]$. Since $(e+2)!$ is even, $w=\kappa\,\tfrac{(e+2)!}2(e+1)\mathsf Nc^e$ lies in $\Z[\psi]$, and it does not depend on $m$. Lemma~\ref{f2:lem:voronoi} multiplied by $\kappa$ is the congruence of Definition~\ref{f2:def:stickelberger}(ii).

It remains to bound $X$. The Fourier expansion $B_k(x)=-k!\,(2\pi i)^{-k}\sum_{n\ne0}n^{-k}e^{2\pi inx}$ for $k\ge2$ and $0\le x\le1$ gives $|B_k(x)|\le2\zeta(k)\,k!\,(2\pi)^{-k}\le k!$ \cite{Lehmer40}. Every complex conjugate of $\beta_\psi$ therefore has absolute value at most $\mathsf N\cdot(e+2)!\,\mathsf N^{e+1}(e+1)!\le\mathsf N^{e+2}((e+2)!)^2$. With $y=\mathsf N+e+3$ and $|\Psi|\le\mathsf N$,
\begin{align*}
 \log_2X&\le(4e+2)\log_2(1+2\mathsf N)+\mathsf N\bigl((e+2)\log_2\mathsf N+2\log_2((e+2)!)\bigr)\\
 &\le4y^2+y\,(y^2+2y^2)\le y^6 .
\end{align*}
\end{proof}

\begin{definition}\label{f2:def:sha-odd}
Let $\ell$ be a prime, $\mathcal O$ the ring of integers of a finite extension of $\Q_\ell$, and $e,n\ge0$. We write $\operatorname{Sha}^{\rm odd}(E,\mathcal O/\ell^n(-e))$ for the module of continuous cocycles $z:G_E\to\mathcal O/\ell^n(-e)$ with the following properties. They are unramified outside $\ell$. They vanish on the local set $A_0(e)$ above $\ell$, which for $e\ge1$ consists of the elements of trivial cyclotomic character in the decomposition groups above $\ell$, and for $e=0$ consists of the inertia groups above $\ell$. For $e\ge1$ they satisfy $z(c_\infty gc_\infty)=-z(g)$ for a complex conjugation $c_\infty$. For $e=0$ the module consists of the everywhere unramified homomorphisms $G_E\to\mathcal O/\ell^n$, with no sign condition.
\end{definition}

\paragraph{The odd-character Euler system.}

Throughout this paragraph $\mathsf N$ is a positive integer with $E\subseteq\Q(\mu_{\mathsf N})$. For the field of Section~\ref{sec:scales} we take ${\mathsf N}=q_1d$, the least such integer by Lemma~\ref{f2:lem:field}. The sans-serif letter distinguishes this conductor from the level prime of Section~\ref{sec:level-primes}. Moreover $\overline\Q$ is a fixed algebraic closure, $\Q/\Z$ is written additively, $\langle x\rangle\in[0,1)$ is the representative of $x\in\Q/\Z$, and for $c\in\mathbb N$
\[
\operatorname{fd}_c(x)=\lfloor c\langle x\rangle\rfloor-\lfloor c\langle-x\rangle\rfloor.
\]
For a place $B$ of $\overline\Q$ above a prime $p$, $\operatorname{ord}_B$ is normalized by $\operatorname{ord}_B(p)=1$.

\paragraph{Hermite's identity.}

\begin{lemma}\label{f2:odd:lem:hermite}
Let $r\ge1$ with $\gcd(c,r)=1$ and $v\in(\Z/r)^\times$. For every $x\in\Q/\Z$, $\sum_{b\in\Z/r}\operatorname{fd}_c(x+vb/r)=\operatorname{fd}_c(rx)$.
\end{lemma}

\begin{proof}
As $b$ runs over $\Z/r$ so does $vb$, and $\{\langle x+b/r\rangle\}=\{(b'+f)/r:0\le b'<r\}$ with $f=\langle rx\rangle$. Since $c$ is prime to $r$, $b'\mapsto cb'\bmod r$ permutes $\{0,\dots,r-1\}$, and writing $cb'=r\lfloor cb'/r\rfloor+(cb'\bmod r)$,
\[
\sum_{b'}\Bigl\lfloor\frac{c(b'+f)}r\Bigr\rfloor=\sum_{b'}\Bigl\lfloor\frac{cb'}r\Bigr\rfloor+\sum_{b''}\Bigl\lfloor\frac{b''+cf}r\Bigr\rfloor=\frac{(c-1)(r-1)}2+\lfloor cf\rfloor
\]
by Hermite's identity $\sum_{b''<r}\lfloor z+b''/r\rfloor=\lfloor rz\rfloor$. The same computation for $-x$ gives $\frac{(c-1)(r-1)}2+\lfloor c\langle-rx\rangle\rfloor$, and the difference is $\operatorname{fd}_c(rx)$.
\end{proof}

\paragraph{Gauss sums and the Jacobi family.}

Fix a prime $p$, a primitive additive character $\psi_0$ of $\mathbb F_p$ with values in $\mu_p$, a generator $\chi_0$ of the characters of $\mathbb F_p^\times$, and put $g(t)=\sum_{y\in\mathbb F_p^\times}\chi_0^t(y)\psi_0(y)$ for $t\in\Z/(p-1)$.

\begin{lemma}[Gauss sums]\label{f2:odd:lem:gauss}
\begin{enumerate}[label=(\alph*)]
\item $g(0)=-1$, and for $t\ne0$, $g(t)g(-t)=\chi_0^t(-1)p$ and $\lvert\tau g(t)\rvert^2=p$ for every embedding $\tau$ into $\C$. In particular $g(t)$ divides $p$ and is a unit at every place not above $p$.
\item If $\sigma\in\operatorname{Gal}(\overline\Q/\Q)$ raises $\mu_{p-1}$ to the power $a$ and $\mu_p$ to the power $b$, then $\sigma g(t)=\chi_0^{at}(b)^{-1}g(at)$.
\item (Weak Stickelberger.) For a place $B$ above $p$ there is an injective homomorphism $S\colon\Z/(p-1)\to\Q/\Z$ with $\operatorname{ord}_Bg(t)=\langle S(t)\rangle$ for all $t$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a) and (b) are the classical computations. For (a),
\[
 \sigma g(t)=\sum\chi_0^{at}(y)\psi_0(by)=\chi_0^{at}(b)^{-1}\sum\chi_0^{at}(by)\psi_0(by).
\]

(c) Let $\sigma$ lie in the inertia group of $B$. It fixes $\mu_{p-1}$, so by (b) it multiplies $g(t)$ by a root of unity and fixes the Jacobi-type ratio $g(t+t')/(g(t)g(t'))$. This ratio therefore lies in the fixed field of inertia, where $\operatorname{ord}_B$ takes integer values. Hence $t\mapsto\operatorname{ord}_Bg(t)\bmod\Z$ is a homomorphism $S$. Next, $\operatorname{ord}_Bg(t)\in[0,1)$: it is $\ge0$ by integrality; for $\chi_0^t\ne1$ it is $>0$ because $\psi_0\equiv1$ modulo $B$ makes $g(t)\equiv\sum_y\chi_0^t(y)=0$; and $\operatorname{ord}_Bg(t)+\operatorname{ord}_Bg(-t)=\operatorname{ord}_Bp=1$ with both terms positive. So $\operatorname{ord}_Bg(t)=\langle S(t)\rangle$. If $S(t)=0$ then $\operatorname{ord}_Bg(t)=0$, which forces $\chi_0^t=1$, that is $t=0$.
\end{proof}

Fix $c\in\mathbb N$ and put $j(t)=g(t)^c/g(ct)$ and, for $x=S(t)$ in the $(p-1)$-torsion of $\Q/\Z$ (which $S$ maps onto),
\[
J(x)=j(t)/j(-t).
\]

\begin{theorem}[the Jacobi family]\label{f2:odd:thm:jacobi}
Let $M\mid p-1$ and $Mx=0$. Then:
\begin{enumerate}[label=(J\arabic*)]
\item \emph{Galois action.} If $\sigma$ raises $\mu_M$ to the power $a$, then $\sigma J(x)=J(ax)$. In particular $J(x)\in\Q(\mu_M)$.
\item \emph{Integrality.} $J(x)$ is a unit at every place not above $p$.
\item \emph{Exact valuation.} $\operatorname{ord}_BJ(x)=\operatorname{fd}_c(x)$, and $\operatorname{ord}_{\sigma B}J(x)=\operatorname{fd}_c(a^{-1}x)$ if $\sigma$ raises $\mu_M$ to the power $a$.
\item \emph{Absolute values.} $\lvert\tau J(x)\rvert=1$ for every complex embedding $\tau$.
\item \emph{Distribution.} If $r\mid M$ and $\gcd(c,r)=1$, then $\prod_{b\in\Z/r}J(x+b/r)\big/J(rx)$ is a root of unity.
\item \emph{Congruence.} If $q'$ is a prime dividing $p-1$ and $q'b=0$, then $J(x+b)/J(x)\equiv1$ modulo every place above $q'$.
\end{enumerate}
\end{theorem}

\begin{proof}
(J1) Let $\sigma$ act on $\mu_{p-1}$ by $a'\equiv a\pmod M$ and on $\mu_p$ by $b$. By Lemma~\ref{f2:odd:lem:gauss}(b), $\sigma j(t)=\chi_0^{a't}(b)^{-c}g(a't)^c\big/\bigl(\chi_0^{a'ct}(b)^{-1}g(a'ct)\bigr)=j(a't)$, the root-of-unity factors cancelling. So $\sigma J(S(t))=J(S(a't))=J(a'x)=J(ax)$ since $Mx=0$.

(J2) Lemma~\ref{f2:odd:lem:gauss}(a).

(J3) $\operatorname{ord}_Bj(t)=c\langle S(t)\rangle-\langle cS(t)\rangle=\lfloor c\langle S(t)\rangle\rfloor$, and the difference for $\pm t$ is $\operatorname{fd}_c(x)$. Then $\operatorname{ord}_{\sigma B}J(x)=\operatorname{ord}_B\sigma^{-1}J(x)=\operatorname{ord}_BJ(a^{-1}x)$ by (J1).

(J4) $\lvert\tau g(t)\rvert=\lvert\tau g(-t)\rvert$ by Lemma~\ref{f2:odd:lem:gauss}(a), so $\lvert\tau j(t)\rvert=\lvert\tau j(-t)\rvert$.

(J5) Let $D=\prod_bJ(x+b/r)/J(rx)$; all arguments are killed by $M$ because $r\mid M$. By (J2) $D$ is a unit off $p$. The places above $p$ are the $\sigma B$, and by (J3) and Lemma~\ref{f2:odd:lem:hermite} with $v=a^{-1}$, $\operatorname{ord}_{\sigma B}D=\sum_b\operatorname{fd}_c(a^{-1}x+a^{-1}b/r)-\operatorname{fd}_c(ra^{-1}x)=0$. So $D$ is a unit everywhere with all absolute values $1$ by (J4), and Kronecker's theorem makes it a root of unity.

(J6) Here $b=S(u)$ with $\chi_0^u$ of order $q'$, so its values are $q'$-th roots of unity, which are $\equiv1$ modulo every place above $q'$. Hence $g(t+u)\equiv g(t)$ and $g(c(t+u))\equiv g(ct)$ modulo such places, and these Gauss sums are units there by (a) since $q'\ne p$.
\end{proof}

(J5) replaces the Davenport--Hasse product relation: it is derived from (J1)--(J4) and Lemma~\ref{f2:odd:lem:hermite}, so only Lemma~\ref{f2:odd:lem:gauss} is used about Gauss sums. Stickelberger's full factorization is not used either; Lemma~\ref{f2:odd:lem:gauss}(c) suffices.

\paragraph{Kolyvagin's derivative cocycles.}

Let $\ell$ be a prime, $n\ge1$, $\mathcal O$ a $\Z_\ell$-algebra, $\psi$ a Dirichlet character modulo ${\mathsf N}$ with values in $\mathcal O$, $e\ge0$, $c\ge1$, $\gamma\in G_\Q$, and $\Upsilon=\chi_{\rm cyc}^{e+1}\psi$. Let $P$ be a finite set of primes $q\equiv1\pmod{c{\mathsf N}\ell^n}$, $p\equiv1\pmod{{\mathsf N}\ell^n\prod_{q\in P}q}$ a prime and $B$ a place above $p$. Let $J$ be the Jacobi family for $p$, $B$, $c$, and choose $y(x)\in\overline\Q^\times$ with $y(x)^{\ell^n}=J(x)$ for every $x$ in the $(p-1)$-torsion. For $S\subseteq P$ put $M_S={\mathsf N}\ell^n\prod_{q\in S}q$, which divides $p-1$. Fix a primitive $\ell^n$-th root of unity $\zeta$ and, for $q\in P$, a surjection $L_q\colon(\Z/q)^\times\to\Z/\ell^n$ and a generator $v_q$ of $(\Z/q)^\times$ with $L_q(v_q)=1$. To choose it, start with any generator $v$, and take $v_q=v^j$ where $jL_q(v)=1\pmod{\ell^n}$ and $j$ is prime to $q-1$; the Chinese remainder theorem gives such $j$.

For $w\in\overline\Q^\times$ and $g\in G_\Q$ put $\Lambda_g(w)=\gamma w/(g\gamma g^{-1})w$. Then $\Lambda_g$ is multiplicative in $w$, and $\Lambda_g(\varepsilon)=1$ for every root of unity $\varepsilon$, because conjugate elements act equally on roots of unity.

\begin{lemma}[the commutator logarithm]\label{f2:odd:lem:commlog}
For $M_Sx=0$ and $g\in G_\Q$, $\Lambda_g(y(x))\in\mu_{\ell^n}$, and its exponent $t_x(g)\in\Z/\ell^n$, $\zeta^{t_x(g)}=\Lambda_g(y(x))$, does not depend on the choice of $y(x)$. Moreover:
\begin{enumerate}[label=(\alph*)]
\item $t_x$ is locally constant and $t_x(\gamma)=0$;
\item $t_x(gh)=t_x(g)+\chi_{\rm cyc}(g)\,t_{\alpha_gx}(h)$, where $\alpha_g\in(\Z/M_S)^\times$ is the inverse of the action of $g$ on $\mu_{M_S}$;
\item if $r\mid M_S$ is prime with $r\equiv1\pmod c$, then $\sum_{b\in\Z/r}t_{x'+b/r}(g)=t_{rx'}(g)$ whenever $M_Sx'=0$ and $M_S(x'+1/r)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
With $h=\gamma^{-1}g\gamma g^{-1}$, $(g\gamma g^{-1})w=\gamma(hw)$, so $\Lambda_g(w)=\gamma(w/hw)$. The commutator $h$ acts trivially on $\mu_{M_S}$, so $hJ(x)=J(x)$ by (J1), and $w/hw$ is an $\ell^n$-th root of unity for $w=y(x)$. Changing $y(x)$ by a root of unity does not change $\Lambda_g$. (a) The orbit map is locally constant, and $\Lambda_\gamma=1$. (b) Write $\Lambda_{gh}(w)=\Lambda_g(w)\cdot g\bigl(\Lambda_h(g^{-1}w)\bigr)$, which is direct from the definition. Since $(g^{-1}y(x))^{\ell^n}=g^{-1}J(x)=J(\alpha_gx)$, $g^{-1}y(x)$ is $y(\alpha_gx)$ up to a root of unity, and $g$ acts on $\mu_{\ell^n}$ by $\chi_{\rm cyc}(g)$. (c) By (J5) the quotient $\prod_by(x'+b/r)/y(rx')$ has a power that is a root of unity, so it is a root of unity, and $\Lambda_g$ is multiplicative and kills it.
\end{proof}

For $S\subseteq P$, constants $d=(d_q)_{q\in S}$ and a function $F$ on the $M_S$-torsion with values in $\Z/\ell^n$, let
\[
\Lambda_S^d(F)=\sum_{a\in(\Z/{\mathsf N}\ell^n)^\times}a^e\psi(a)\sum_{u\in\prod_{q\in S}(\Z/q)^\times}\ \prod_{q\in S}\bigl(L_q(u_q)-d_q\bigr)\,F\Bigl(\frac a{{\mathsf N}\ell^n}+\sum_{q\in S}\frac{u_q}q\Bigr)\in\mathcal O/\ell^n
\]. Say $F$ satisfies the \emph{distribution relations} if $\sum_{b\in\Z/r}F(x'+b/r)=F(rx')$ for $r\in S$ and all relevant $x'$.

\begin{lemma}[shift independence]\label{f2:odd:lem:shiftindep}
If $F$ satisfies the distribution relations, $\Lambda_S^d(F)$ does not depend on $d$.
\end{lemma}

\begin{proof}
Induction on $\#S$; the case $S=\emptyset$ is empty. Changing $d_r$ to $d'_r$ for one $r\in S$ changes $\Lambda_S$ by $(d_r-d'_r)\Lambda^{d}_{S\setminus r}(H)$ with $H(x')=\sum_{u\in(\Z/r)^\times}F(x'+u/r)=F(rx')-F(x')$. Multiplication by $r$ fixes $a/({\mathsf N}\ell^n)$, because $r\equiv1\pmod{{\mathsf N}\ell^n}$, and permutes each $(\Z/q)^\times$, $q\in S\setminus r$, so $\Lambda^d_{S\setminus r}(F(r\,\cdot))=\Lambda^{d''}_{S\setminus r}(F)$ with $d''_q=d_q+L_q(r)$. By induction $\Lambda^{d''}_{S\setminus r}(F)=\Lambda^d_{S\setminus r}(F)$, so the change is zero.
\end{proof}

Put $\kappa_S(g)=\Lambda_S^0(t_\cdot(g))$, which is legitimate by Lemma~\ref{f2:odd:lem:commlog}(c).

\begin{theorem}[Kolyvagin's system]\label{f2:odd:thm:kolyvagin}
\begin{enumerate}[label=(K\arabic*)]
\item $\kappa_S$ is a locally constant $\Upsilon$-cocycle $G_\Q\to\mathcal O/\ell^n$, vanishing on the inertia groups over $\Q(\mu_{\mathsf N})$ at primes not in $\{\ell,p\}\cup S$.
\item $\kappa_S(\gamma)=0$.
\item \emph{Frobenius--inertia.} For $q\in P\setminus S$, a place $A$ above $q$ and a Frobenius $\varphi$ at $A$, there is $\iota$ in the inertia group of $A$ with $\kappa_{S\cup q}(\iota)=\kappa_S(\varphi)$.
\item \emph{The value at $p$.} If $\kappa_\emptyset$ vanishes on the inertia group of $B$, then
\[
(\Upsilon(\gamma)-1)\sum_{a\in(\Z/{\mathsf N}\ell^n)^\times}\operatorname{fd}_c\Bigl(\frac a{{\mathsf N}\ell^n}\Bigr)\,a^e\psi(a)=0\quad\text{in }\mathcal O/\ell^n.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(K1) Local constancy is Lemma~\ref{f2:odd:lem:commlog}(a). By Lemma~\ref{f2:odd:lem:commlog}(b),
\[
 \kappa_S(gh)-\kappa_S(g)=\chi_{\rm cyc}(g)\Lambda^0_S(t_{\alpha_g\cdot}(h)).
\] Substitute $a=\alpha_g^{-1}a'$ and $u_q=\alpha_g^{-1}u'_q$: the factor $a^e\psi(a)$ becomes $\chi_{\rm cyc}(g)^e\psi(g)a'^e\psi(a')$ modulo $\ell^n$, and the weights become $L_q(u'_q)-L_q(\alpha_g)$. Lemma~\ref{f2:odd:lem:shiftindep} removes the shift, so $\kappa_S(gh)=\kappa_S(g)+\Upsilon(g)\kappa_S(h)$. For $g$ in the inertia group over $\Q(\mu_{\mathsf N})$ at $r\notin\{\ell,p\}\cup S$: $g$ fixes $\mu_{M_S}$ (the $r$-part of $M_S$ is that of ${\mathsf N}$), each $J(x)$ and $\gamma J(x)=J(a_\gamma x)$ is a unit at $r$, and adjoining $\ell^n$-th roots of $r$-units to $\Q(\mu_{M_S})$ is unramified at $r\ne\ell$. So $g$ fixes $y(x)$ and $\gamma y(x)$, $(g\gamma g^{-1})y(x)=g\gamma y(x)=\gamma y(x)$, and $t_x(g)=0$.

(K2) Lemma~\ref{f2:odd:lem:commlog}(a).

(K3) Let $x$ satisfy $M_Sx=0$ and put $m=\ell^n$. Choose $\iota$ in the inertia group of $A$ that fixes $\mu_{M_S}$ and acts on $\mu_q$ by $v_q^{-1}$; it exists because $q\nmid M_S$ and inertia at $q$ maps onto $(\Z/q)^\times$. We first rechoose the roots, which changes no $t$. The extension of $\Q(\mu_{qM_S})$ generated by an $m$-th root of $J(x+1/q)$, a unit at $q$, is unramified above $q$, so the inertia group of $A$ in it maps isomorphically onto $(\Z/q)^\times$, and $\iota^{q-1}$ fixes $Y_1=y(x+1/q)$. Hence $Y_{v_q^k}=\iota^{-k}Y_1$, $0\le k<q-1$, is a consistent choice of roots of $J(x+v_q^k/q)$, with $\iota Y_{v_qu}=Y_u$ for all $u$. Let $Y_0=y(x)$ and choose $y(qx)=\varphi Y_0$, a root of $\varphi J(x)=J(qx)$. Write $lg\colon(\Z/q)^\times\to\Z$ for a lift of $L_q$.

\emph{Claim:} $\sum_uL_q(u)\,t_{x+u/q}(\iota)=t_{qx}(\varphi)$. The two sides are the exponents of $R_1=\prod_u\Lambda_\iota(Y_u)^{lg\,u}$ and $R_2=\Lambda_\varphi(\varphi Y_0)$, which lie in $\mu_m$. As $q\nmid m$, it suffices to show $R_1\equiv R_2$ modulo $A$. Now $\Lambda_\iota(Y_u)=\gamma Y_u/\iota\gamma(\iota^{-1}Y_u)=\gamma Y_u/\iota(\gamma Y_{v_qu})\equiv\gamma(Y_u/Y_{v_qu})$, because $\iota$ acts trivially on the residue field and $\gamma Y_{v_qu}$ is a unit at $A$; and $\Lambda_\varphi(\varphi Y_0)=\gamma\varphi Y_0/\varphi(\gamma Y_0)\equiv\gamma(\varphi Y_0/Y_0^q)$ because $\varphi$ acts as the $q$-th power. Since $lg(u)-lg(v_q^{-1}u)=1+mk_u$ with $\sum_u(1+mk_u)=0$, and $Y_u^m=J(x+u/q)\equiv J(x)=Y_0^m$ modulo principal units at $\gamma^{-1}A$ by (J6),
\[
\prod_u(Y_u/Y_{v_qu})^{lg\,u}=\prod_uY_u^{1+mk_u}\equiv\Bigl(\prod_uY_u\Bigr)Y_0^{1-q},\qquad\frac{R_1}{R_2}\equiv\gamma(\varepsilon_0),\quad\varepsilon_0=\frac{\prod_{b\in\Z/q}Y_b}{\varphi Y_0}.
\]
By (J5), $\varepsilon_0$ is a root of unity. The same computation at $A$ with $\gamma=1$ (the telescoping congruence) shows $\varepsilon_0\equiv\prod_u(\iota Y_{v_qu}/Y_u)^{lg\,u}=1$ modulo $A$, so $\varepsilon_0$ has $q$-power order, and so does $\gamma(\varepsilon_0)$, a power of $\varepsilon_0$. Hence $R_1/R_2\equiv1$ modulo $A$, which proves the claim.

Apply the claim at every point $x=a/({\mathsf N}\ell^n)+\sum_{q'\in S}u_{q'}/q'$ and sum with the weights of $\Lambda^0_S$. The left side becomes $\kappa_{S\cup q}(\iota)$. On the right, multiplication by $q$ fixes $a/({\mathsf N}\ell^n)$ and permutes the $u_{q'}$, shifting the weights by $L_{q'}(q)$, so Lemma~\ref{f2:odd:lem:shiftindep} gives $\kappa_S(\varphi)$.

(K4) Let $\pi$ be an $m$-th root of $p$. The values $J(x)$ lie in $\Q(\mu_{{\mathsf N}\ell^n})$, unramified at $p$, with $\operatorname{ord}_BJ(x)=\operatorname{fd}_c(x)$ by (J3), so $y(x)/\pi^{\operatorname{fd}_c(x)}$ is an $m$-th root of a $B$-unit and is fixed by the inertia group $I_B$ up to the tame action on $\pi$. Choose $\sigma\in I_B$ with $\sigma\pi/\pi=\zeta$, possible because $p\equiv1\pmod m$. Then $\sigma y(x)=\zeta^{\operatorname{fd}_c(x)}y(x)$. With $\gamma$ acting on $\mu_{{\mathsf N}\ell^n}$ by $a_\gamma$ and $\gamma y(x)$ a root of $J(a_\gamma x)$, a direct computation gives
\[
t_x(\sigma)=\chi_{\rm cyc}(\gamma)\operatorname{fd}_c(x)-\operatorname{fd}_c(a_\gamma x).
\]
Summing against $a^e\psi(a)$ and substituting $a'=a_\gamma a$,
\[
\kappa_\emptyset(\sigma)=\bigl(\chi_{\rm cyc}(\gamma)-\chi_{\rm cyc}(\gamma)^{-e}\psi(\gamma)^{-1}\bigr)\Sigma=\chi_{\rm cyc}(\gamma)^{-e}\psi(\gamma)^{-1}(\Upsilon(\gamma)-1)\Sigma,
\]
with $\Sigma$ the displayed sum. If $\kappa_\emptyset(\sigma)=0$ the claim follows, the prefactor being a unit.
\end{proof}

\paragraph{Annihilation.}

Let $\mathcal O$ be the integers of a finite extension of $\Q_\ell$ containing the values of $\psi$. The component $\mathcal C=\mathcal C(\ell,e,\psi,\nu)$ is the module of locally constant cocycles $z\colon G_\Q\to\mathcal O/\ell^\nu$ for $(\chi_{\rm cyc}^e\psi)^{-1}$ that vanish on the inertia groups over $\Q(\mu_{\mathsf N})$ at primes $\ne\ell$, on the elements of the decomposition groups above $\ell$ with trivial cyclotomic character over $\Q(\mu_{\mathsf N})$, and at a fixed complex conjugation $c_\infty$. Assume $\chi_{\rm cyc}^e\psi$ is odd, $(\chi_{\rm cyc}^e\psi)(c_\infty)=-1$, and $e\ge1$. Let $X$ be a Stickelberger bound for $({\mathsf N},e)$ in the sense of Definition~\ref{f2:def:stickelberger}.

\begin{lemma}\label{f2:odd:lem:stickdiv}
Let $a\equiv1\pmod {\mathsf N}$ be prime to $\ell$ and $\Sigma_m=\sum_{u\in(\Z/{\mathsf N}m)^\times}\operatorname{fd}_a(u/({\mathsf N}m))u^e\psi(u)$ with $m=\ell^\nu$. Then $\Sigma_m$ divides $(a^{e+1}-1)X$ in $\mathcal O/\ell^\nu$.
\end{lemma}

\begin{proof}
Let $T_m=\sum_{0\le t<{\mathsf N}m}\lfloor at/({\mathsf N}m)\rfloor t^e\psi(t)$ and $U_m$ its part over units. Since $t\mapsto-t$ changes the sign of $t^e\psi(t)$ (oddness), $\Sigma_m=2U_m$. Splitting off the multiples of $\ell$, $T_m=U_m+\ell^e\psi(\ell)T_{m/\ell}$. Property (ii) at the levels $m$ and $m/\ell$, with the same $w$, gives $2wT_m\equiv(a^{e+1}-1)X$ modulo $m$ and $2\ell^ewT_{m/\ell}\equiv\ell^e(a^{e+1}-1)X$ modulo $m$, as $e\ge1$. Hence $w\Sigma_m\equiv(1-\ell^e\psi(\ell))(a^{e+1}-1)X$ modulo $m$, and $1-\ell^e\psi(\ell)$ is a unit.
\end{proof}

\begin{theorem}[annihilation]\label{f2:odd:thm:annihilation}
$4X^2$ kills $\mathcal C$.
\end{theorem}

\begin{proof}
Let $z\in\mathcal C$ and suppose $4X^2z\ne0$. Let $a\equiv1\pmod {\mathsf N}$ be prime to $\ell$ with $(a^e-1)(a^{e+1}-1)\mid X$ (property (i)), and $X=(a^e-1)(a^{e+1}-1)b'$.

\emph{Step 1.} Let $G'=G_{\Q(\mu_{{\mathsf N}\ell^\nu})}$. On $G'$ the character of $z$ is trivial modulo $\ell^\nu$, so $z\vert_{G'}$ is a homomorphism. If $z'=2X^2z$ vanished on $G'$, then for every $g$, $z'(c_\infty g)=z'(c_\infty gc_\infty^{-1}c_\infty)=z'(c_\infty gc_\infty^{-1})=z'(g)$, because $c_\infty gc_\infty^{-1}\in gG'$ and $z'(c_\infty)=0$, while also $z'(c_\infty g)=-z'(g)$. So $2z'=0$, a contradiction. Hence $z'\vert_{G'}\ne0$, and Chebotarev gives a Frobenius $\sigma\in G'$ at a place $B$ above a prime $p\nmid {\mathsf N}\ell$ with $z'(\sigma)\ne0$; then $p\equiv1\pmod{{\mathsf N}\ell^\nu}$.

\emph{Step 2.} Let $F=\Q(\mu_{{\mathsf N}\ell^\nu})$, $d=2(a^e-1)$, and for $\lambda\colon\mathcal O/\ell^\nu\to\Q/\Z$ let $\chi_\lambda=\lambda\circ(dz)\vert_{G_F}$, a character of $G_F$. It is unramified away from $\ell$. At a place above $\ell$ it is trivial on the decomposition group: choose $\delta$ in an inertia group above $\ell$ with $\chi_{\rm cyc}(\delta)=a$ and $\delta$ trivial on $\mu_{\mathsf N}$; for $g\in G_F$ in the decomposition group, $z(\delta g\delta^{-1})=(\chi_{\rm cyc}^e\psi)^{-1}(\delta)z(g)=a^{-e}z(g)$, while $z(\delta g\delta^{-1})=z(g)$ since $z$ there depends only on the cyclotomic character; so $(a^e-1)z(g)=0$. By global class field theory, $\sum_v\chi_\lambda(\operatorname{Art}_v(y))=0$ for $y\in F^\times$. Take $y=J(1/({\mathsf N}\ell^\nu))$ for the prime $p$ of Step 1 and $c=a$; it is a unit off $p$, so only the places above $p$ contribute. These are $v_u=s_u^{-1}B\cap F$, $u\in(\Z/{\mathsf N}\ell^\nu)^\times$, with $s_u$ acting on $\mu_{{\mathsf N}\ell^\nu}$ by $u$, Frobenius $s_u^{-1}\sigma s_u$ and $\operatorname{ord}_{v_u}y=\operatorname{fd}_a(u/({\mathsf N}\ell^\nu))$ by (J3). Since $z(s^{-1}\sigma s)=(\chi_{\rm cyc}^e\psi)(s)z(\sigma)$ for $\sigma\in G_F$,
\[
\sum_u\operatorname{fd}_a\Bigl(\frac u{{\mathsf N}\ell^\nu}\Bigr)\lambda\bigl(d\,u^e\psi(u)z(\sigma)\bigr)=0\quad\text{for all }\lambda,\qquad\text{so}\quad 2(a^e-1)\Sigma_{\ell^\nu}\,z(\sigma)=0.
\]

\emph{Step 3.} By Lemma~\ref{f2:odd:lem:stickdiv}, $(a^{e+1}-1)X=k\Sigma_{\ell^\nu}$ in $\mathcal O/\ell^\nu$ for some $k$. Then
\[
2X^2z(\sigma)=2(a^e-1)\,b'\,(a^{e+1}-1)X\,z(\sigma)=b'k\cdot2(a^e-1)\Sigma_{\ell^\nu}z(\sigma)=0,
\]
contradicting Step 1.
\end{proof}

\paragraph{Detection for large primes.}

\begin{lemma}[reciprocity modulo $\ell$]\label{f2:odd:lem:recmodell}
Let $2$, $\varphi({\mathsf N}\ell)$ and $a^e-1$ be units of $\mathcal O$ for some $a\equiv1\pmod {\mathsf N}$ prime to $\ell$. Let $z\in\mathcal C$ be killed by $\ell$, trivial above every prime of a finite set $T$, and not trivial above a prime $r\equiv1\pmod{{\mathsf N}\ell}$, $r\notin T$. Then every $\Upsilon$-cocycle $y$ with values in $\mathcal O/\ell^m$, killed by $\ell$ and unramified over $\Q(\mu_{\mathsf N})$ away from $\{\ell\}\cup T\cup\{r\}$, is unramified at $r$.
\end{lemma}

\begin{proof}
Let $F=\Q(\mu_{{\mathsf N}\ell})$. On $G_F$, $\Upsilon\equiv\chi_{\rm cyc}$ modulo $\ell$, so $y\vert_{G_F}$ is a homomorphism with values in $\mu_\ell\otimes_{\mathbb F_\ell}Y$, where $Y\subseteq(\mathcal O/\ell^m)[\ell]$ is the $\mathbb F_\ell$-span of the values of $y$. Let $k_0$ be the residue field of the unramified subextension of the coefficient field generated by the values of $\psi$. These values have order prime to $\ell$, since $\ell>{\mathsf N}$. The $\ell$-torsion coefficient modules are vector spaces over $k_0$ through this unramified coefficient ring. Enlarge $Y$ to the $k_0$-span of the values of $y$. Fix an $\mathbb F_\ell$-basis $e_1,\dots,e_s$ of $Y$; Kummer theory gives $r_i\in F^\times/F^{\times\ell}$ with $y\vert_{G_F}=\sum_i\kappa_{r_i}\otimes e_i$, and $y$ is unramified at a place $v\nmid\ell$ of $F$ if and only if $\ell\mid\operatorname{ord}_v(r_i)$ for all $i$. The relation $y(shs^{-1})=\Upsilon(s)y(h)$ for $h\in G_F$ and $\kappa_r(shs^{-1})=\chi_{\rm cyc}(s)\kappa_{s^{-1}r}(h)$ give $(s^{-1}\otimes 1)\sum_i r_i\otimes e_i=\chi_{\rm cyc}(s)^e\psi(s)\sum_i r_i\otimes e_i$ in $(F^\times/F^{\times\ell})\otimes_{\mathbb F_\ell}Y$, with the character acting on $Y$. Consequently
\[
 \sum_i\operatorname{ord}_{s^{-1}B}(r_i)e_i
 =\chi_{\rm cyc}(s)^{-e}\psi(s)^{-1}\sum_i\operatorname{ord}_B(r_i)e_i.
\]

Choose a Frobenius $\sigma$ at a place $B$ above $r$ with $z(\sigma)\ne0$, and put $d=2(a^e-1)$. For each $i$ and each character $\lambda$ of $\mathcal O/\ell^\nu$, global reciprocity for the character $\lambda\circ(dz)\vert_{G_F}$ of $G_F$ and the element $r_i$ gives $\sum_v\operatorname{ord}_v(r_i)\,\lambda(dz(\mathrm{Frob}_v))=0$, where the places above $\ell$ drop out by Step 2 of Theorem~\ref{f2:odd:thm:annihilation}, those above $T$ because $z$ is trivial there, and the other places $v\nmid r\ell$ because $y$ is unramified there, so $\ell\mid\operatorname{ord}_v(r_i)$, while $\ell z=0$. Combining over $i$, the element
\[
\sum_{u\in(\Z/{\mathsf N}\ell)^\times}\Bigl(\sum_i\operatorname{ord}_{v_u}(r_i)\,e_i\Bigr)\otimes d\,z(s_u^{-1}\sigma s_u)\ \in\ Y\otimes_{\mathbb F_\ell}(\mathcal O/\ell^\nu)[\ell]
\]
vanishes, where $v_u=s_u^{-1}B\cap F$ runs over the places above $r$, which splits completely in $F$. Pass to the tensor product over $k_0$ (a quotient of the tensor product over $\mathbb F_\ell$). The twists of the two factors then cancel, so every $u$ contributes $\bigl(\sum_i\operatorname{ord}_B(r_i)e_i\bigr)\otimes dz(\sigma)$, and the element is $\varphi({\mathsf N}\ell)\bigl(\sum_i\operatorname{ord}_B(r_i)e_i\bigr)\otimes dz(\sigma)=0$. Since $d\varphi({\mathsf N}\ell)$ is a unit and $z(\sigma)\ne0$, $\sum_i\operatorname{ord}_B(r_i)e_i=0$ in $Y$, that is $\ell\mid\operatorname{ord}_B(r_i)$ for all $i$. So $y$ is unramified at $B$, and by conjugation at every place above $r$.
\end{proof}

A finite set $T$ of primes $\equiv1\pmod{{\mathsf N}\ell}$ is \emph{tight} at level $m$ if every $\Upsilon$-cocycle in $\mathcal O/\ell^m$ killed by $\ell$ and unramified over $\Q(\mu_{\mathsf N})$ off $\{\ell\}\cup T$ is unramified off $\ell$. The empty set is tight. By Lemma~\ref{f2:odd:lem:recmodell}, if $T$ is tight and some $z\in\mathcal C$ killed by $\ell$ is trivial above $T$ but not above $r$, then $T\cup\{r\}$ is tight.

\begin{theorem}[detection]\label{f2:odd:thm:detection}
Let $X\ne0$ have the Stickelberger property, $e\ge1$, $\chi_{\rm cyc}^e\psi$ odd, and $\ell>{\mathsf N}+e+3$. Then some $m=v_\ell(X)+1$ elements of $G_\Q$ detect $\mathcal C$: a cocycle in $\mathcal C$ vanishing at all of them is zero.
\end{theorem}

\begin{proof}
The prime $\ell$ is odd and $\ell\nmid\varphi({\mathsf N})(\ell-1)$ because $\varphi({\mathsf N})\le {\mathsf N}<\ell$. Choose $a\equiv1\pmod {\mathsf N}$ that is a generator modulo $\ell$ (CRT, $\ell\nmid {\mathsf N}$); since $e+1<\ell-1$, $a^e-1$ and $a^{e+1}-1$ are units. Choose $\gamma$ in an inertia group above $\ell$ with $\chi_{\rm cyc}(\gamma)=a$ and trivial on $\mu_{\mathsf N}$, so $\Upsilon(\gamma)-1=a^{e+1}-1$ is a unit.

Suppose that no $m$ elements detect. Then for every set $T$ of at most $m$ primes $\equiv1\pmod{{\mathsf N}\ell}$ there is $z\ne0$ in $\mathcal C$, killed by $\ell$ and trivial above every prime of $T$: choose one Frobenius above each $r$ and a nonzero $x\in\mathcal C$ vanishing on this list of at most $m$ elements. Its last nonzero multiple $z=\ell^kx$ is killed by $\ell$. On $G_{\Q(\mu_{{\mathsf N}\ell})}$ the coefficient action of $z$ is trivial, so its values at conjugate Frobenius elements differ by multiplication by a character; hence $z$ vanishes above every $r\in T$.

The set of $\Upsilon$-cocycles in $\mathcal O/\ell^m$ unramified off $\ell$ over $\Q(\mu_{\mathsf N})$ is finite, and so is $\mathcal C$. For each pair $(y,w)$ with $y$ not vanishing on $G_{\Q(\mu_{a{\mathsf N}\ell^m})}$ and $w\ne0$ in $\mathcal C$, both $y$ and $w$ are nonzero on $G_{\Q(\mu_{a{\mathsf N}\ell^m})}$ (for $w$, by Step 1 of Theorem~\ref{f2:odd:thm:annihilation} with $2$ a unit). The zero set of a cocycle on this group is a subgroup. A group is not the union of two proper subgroups: if neither contains the other, the product of an element exclusive to each lies in neither. Thus the two cocycles are simultaneously nonzero at some element, and Chebotarev gives a prime $r\equiv1\pmod{a{\mathsf N}\ell^m}$ and a Frobenius $\sigma$ at a place above $r$ with $y(\sigma)\ne0\ne w(\sigma)$. Let $Q$ be the finite set of these primes. Choose $z_0\ne0$ in $\mathcal C$ killed by $\ell$, and by Chebotarev a prime $p\equiv1\pmod{{\mathsf N}\ell^m\prod_{r\in Q}r}$ above which $z_0$ is not trivial, and $B\mid p$. Then $\{p\}$ is tight. Let $\kappa$ be the Kolyvagin system of Theorem~\ref{f2:odd:thm:kolyvagin} with $n=m$, $P=Q$, this $p$, $c=a$ and $\gamma$.

We show by descending induction on $i\le m$: for $S\subseteq Q$ with $\#S\le i$ and $\{p\}\cup S$ tight, $\ell^i\kappa_S$ is unramified off $\ell$. For $i=m$, $\ell^m\kappa_S=0$. Let the claim hold at $i+1$ and take $S$ with $\#S\le i$. By tightness and (K1) it suffices to show $y=\ell^{i+1}\kappa_S=0$. By the claim at $i+1$, $y$ is unramified off $\ell$. If $y\ne0$, then since $y(\gamma)=0$ and $\Upsilon(\gamma)-1$ is a unit, $y$ does not vanish on $G_{\Q(\mu_{a{\mathsf N}\ell^m})}$. Blindness with $T=\{p\}\cup S$ gives $w\ne0$ in $\mathcal C$ killed by $\ell$ and trivial above $T$. The choice of $Q$ gives $r\in Q$ and a Frobenius $\sigma$ at $A\mid r$ with $y(\sigma)\ne0\ne w(\sigma)$; then $r\notin S$, and $\{p\}\cup S\cup\{r\}$ is tight. The claim at $i+1$ for $S\cup\{r\}$ makes $\ell^{i+1}\kappa_{S\cup r}$ vanish on inertia at $A$ (which lies over $\Q(\mu_{\mathsf N})$ as $r\equiv1\pmod {\mathsf N}$), and (K3) gives $\iota$ with $y(\sigma)=\ell^{i+1}\kappa_{S\cup r}(\iota)=0$, a contradiction.

At $i=0$, $\kappa_\emptyset$ is unramified off $\ell$, hence vanishes on the inertia group of $B$. By (K4), $(\Upsilon(\gamma)-1)\Sigma_{\ell^m}=0$, so $\Sigma_{\ell^m}=0$ in $\mathcal O/\ell^m$. Lemma~\ref{f2:odd:lem:stickdiv}'s proof gives $w\Sigma_{\ell^m}\equiv(1-\ell^e\psi(\ell))(a^{e+1}-1)X$, so $\ell^m\mid X$ in $\mathcal O$. Writing $X=\ell^{v_\ell(X)}X'$ with $\ell\nmid X'$, this says $\ell\mid X'$ in $\mathcal O$, which is false since $X'$ is a unit of $\mathcal O$.
\end{proof}

\paragraph{Small primes, splitting and the uniform bound.}

\begin{proposition}[small-prime detection]\label{f2:odd:prop:smallprime}
Let $y\ge\mathsf N$, let $\ell\le y^2$ be a prime and $E\subseteq\Q(\mu_{\mathsf N})$. There is a set of at most $y^{20}$ elements of $G_E$ with the following property. For every $\mathcal O$, $n$ and $e$, a continuous cocycle $G_E\to\mathcal O/\ell^n(-e)$ that is unramified outside $\ell$ and vanishes on this set is zero.
\end{proposition}

\begin{proof}
Let $M=\mathsf N\ell^2\ge4$ and $K=\Q(\mu_M)$, a totally complex field of degree $d=\varphi(M)\le M$ that contains $E$. Let $\mathcal G$ be the Galois group over $K$ of the maximal abelian extension of $K$ of exponent dividing $M$ that is unramified outside the places above $\ell$. By class field theory $\mathcal G$ is the quotient of the idele class group of $K$ by the $M$-th powers and the image of $\prod_{v\nmid\ell}\mathcal O_v^\times\times\prod_{v\mid\infty}K_v^\times$. The quotient of $\mathcal G$ by the image of $\prod_{\lambda\mid\ell}K_\lambda^\times$ is a quotient of the class group of $K$. Hence
\[
 |\mathcal G|\le h_K\prod_{\lambda\mid\ell}\bigl[K_\lambda^\times:(K_\lambda^\times)^M\bigr].
\]
For a finite extension $F/\Q_\ell$ of degree $n_F$ the index $[F^\times:(F^\times)^M]$ equals $M\,|\mu_M(F)|\,\ell^{n_Fv_\ell(M)}$ \cite[Chapter~II, Corollary~5.8]{NeukirchANT}, which is at most $M^{2+n_F}$. The local degrees $n_\lambda$ have sum $d$, and there are at most $d$ places $\lambda$, so the product is at most $M^{3d}$. The discriminant of $K$ divides $M^{d}$. Minkowski's theorem and the ideal count in the proof of Lemma~\ref{lem:regular-numerics} give $h_K\le M^{d}\zeta(2)^{d}\le(2M)^d$. Therefore
\[
 \log_2|\mathcal G|\le d(1+\log_2M)+3d\log_2M\le4M^2+M .
\]
A finite abelian group of order $n$ has a generating set with at most $\log_2n$ elements. The set of the proposition consists of representatives $c$ of the cosets in $G_K\backslash G_E$, at most $M$ of them, and of lifts to $G_K$ of at most $4M^2+M$ generators of $\mathcal G$. It has at most $4M^2+2M\le M^4\le(y\cdot y^4)^4=y^{20}$ elements.

Let $z$ be a cocycle as in the statement that vanishes on this set, and suppose $z\ne0$. Let $k\ge1$ be the least integer with $\ell^kz=0$ and put $w=\ell^{k-1}z$. Then $w\ne0$ is a cocycle with values in the $\ell$-torsion of $\mathcal O/\ell^n(-e)$, unramified outside $\ell$, and it vanishes on the set. The group $G_K$ fixes $\mu_\ell$, so it acts trivially on this $\ell$-torsion. The restriction of $w$ to $G_K$ is therefore a homomorphism to a group of exponent $\ell$, unramified outside $\ell$. It factors through $\mathcal G$ and vanishes on generators, so it is zero. For $g=xc$ with $x\in G_K$ and a representative $c$ we get $w(g)=w(x)+x\cdot w(c)=0$. Thus $w=0$, a contradiction.
\end{proof}

\begin{lemma}[Character components]\label{f2:odd:lem:components}
For $e\ge1$, after extending $\mathcal O$ to contain the values of the characters of $A=\operatorname{Gal}(E/\Q)$, there are integral linear maps $z\mapsto z_\psi$ from $\operatorname{Sha}^{\rm odd}(E,\mathcal O/\ell^n(-e))$ to $\mathcal C(\ell,e,\psi,n)$ for the characters $\psi$ of $A$ with $\chi_{\rm cyc}^e\psi$ odd. If every $z_\psi$ vanishes, then $4\varphi(\mathsf N)z=0$. Each evaluation of $z_\psi$ requires at most $2|A|$ evaluations of $z$ at specified elements of $G_E$.
\end{lemma}
\begin{proof}
Write $c=c_\infty$, $\chi=\chi_{\rm cyc}$ and let $\bar g$ be the image of $g\in G_\Q$ in $A$. Choose lifts $b_a$ of $a\in A$, with $b_1=1$ and $b_{\bar c a}=b_ac$; this is possible because $E$ is CM. Define
\[
 h_{a,g}:=b_a^{-1}g b_{\bar g^{-1}a}\in G_E,
 \qquad Z(g)_a:=\chi(b_a)^{-e}z(h_{a,g}).
\]
The identity $h_{a,gg'}=h_{a,g}h_{\bar g^{-1}a,g'}$ and the cocycle relation give
\begin{align*}
 Z(gg')_a&=Z(g)_a+\chi(g)^{-e}Z(g')_{\bar g^{-1}a},\\
 Z(g)_{\bar ca}&=(-1)^{e+1}Z(g)_a.
\end{align*}
For the second equality use $h_{\bar ca,g}=ch_{a,g}c$ and the oddness of $z$. Put
\[
 s_\psi(g):=\sum_{a\in A}\psi(a)^{-1}Z(g)_a,
 \qquad \omega_\psi(g):=\chi(g)^{-e}\psi(\bar g)^{-1}.
\]
Changing the summation variable to $\bar g^{-1}a$ gives $s_\psi(gg')=s_\psi(g)+\omega_\psi(g)s_\psi(g')$. If $\omega_\psi(c)=1$, the parity identity gives $2s_\psi(g)=0$. If $\omega_\psi(c)=-1$, define
\[
 z_\psi(g):=2s_\psi(g)-(1-\omega_\psi(g))s_\psi(c).
\]
This is a cocycle vanishing at $c$. For a local element $g$ in the defining restrictions over $\Q(\mu_{\mathsf N})$, all the $h_{a,g}$ are conjugates $b_a^{-1}gb_a$ in the corresponding local restrictions on $G_E$. They have $z(h_{a,g})=0$, and $\omega_\psi(g)=1$. Thus $z_\psi\in\mathcal C(\ell,e,\psi,n)$.

If all $z_\psi$ vanish, sum over the characters at $g\in G_E$. Character orthogonality gives
\[
 2|A|z(g)=\sum_{\psi}2s_\psi(g)
          =(1-\chi(g)^{-e})\sum_{\omega_\psi(c)=-1}s_\psi(c).
\]
At $cgc$ the right side is unchanged and the left side changes sign. Hence $4|A|z(g)=0$ for every $g$, and $|A|\mid\varphi(\mathsf N)$. The formulas use the evaluations at $h_{a,g}$ and $h_{a,c}$ only. Extension of the coefficient DVR preserves normalized lengths, by flatness and the scaling of the uniformizer valuation.
\end{proof}

\begin{theorem}[the uniform odd-class bound]\label{f2:odd:thm:oddclass8}
Let $t\ge0$, $y={\mathsf N}+t+3$, and for $0<e<t$ let $X_e\le2^{({\mathsf N}+e+3)^6}$ be the Stickelberger bound of Theorem~\ref{f2:thm:stickelberger} and $Y_e=4\varphi({\mathsf N})\cdot4X_e^2$. Then $X=\bigl(\prod_{0<e<t}Y_e\bigr)^{y^{20}}h_E$ satisfies
\[
\operatorname{nlen}\operatorname{Sha}^{\rm odd}(E,\mathcal O/\ell^\nu(-e))\le v(X)\quad\text{for all }\ell,\ \mathcal O,\ \nu\text{ and }0\le e<t,\qquad X\le2^{4({\mathsf N}+t+3)^{27}}h_E.
\]
\end{theorem}

\begin{proof}
If $m$ kills a module and $k$ points detect it, evaluation embeds it into $k$ copies of the $m$-torsion of $\mathcal O/\ell^\nu$, so its normalized length is at most $v(m^k)$. For $e\ge1$, Lemma~\ref{f2:odd:lem:components} and Theorem~\ref{f2:odd:thm:annihilation} show that $Y_e$ kills $\operatorname{Sha}^{\rm odd}$. If $\ell\le y^2$, Proposition~\ref{f2:odd:prop:smallprime} gives $y^{20}$ points, so the length is at most $v(Y_e^{y^{20}})\le v(X)$. If $\ell>y^2$, then $\ell>{\mathsf N}+e+3$ and Theorem~\ref{f2:odd:thm:detection} gives, for each odd $\psi$, $v_\ell(X_e)+1\le y^6+1$ points; the evaluations in Lemma~\ref{f2:odd:lem:components} require at most $y^2(y^6+2)\le y^{20}$ elements of $G_E$. A cocycle vanishing there has $z_\psi=0$ for all $\psi$, so $4\varphi({\mathsf N})z=0$, and $4\varphi({\mathsf N})<\ell$ is a unit, so $z=0$; again the normalized length is at most $v(Y_e^{y^{20}})$. For $e=0$, $\operatorname{Sha}^{\rm odd}$ consists of everywhere unramified homomorphisms, bounded by the class group, so the normalized length is at most $v(h_E)$.

Size: $\log_2Y_e\le4+\log_2{\mathsf N}+2({\mathsf N}+e+3)^6\le y+2y^6$, so $\log_2\prod_{0<e<t}Y_e\le t(y+2y^6)\le3y^7$ and $\log_2(X/h_E)\le3y^{27}\le4y^{27}$.
\end{proof}

Theorem~\ref{f2:odd:thm:oddclass8} enters the budget of Theorem~\ref{thm:restricted-clearing-rows} through the numbers $b_e$ alone, hence through the term $t_0v_\ell(X_{\rm odd})$ of $C_\ell$. It does not enter the main-row cost $\operatorname{nlen}\beta_T$ of Proposition~\ref{prop:selmer-cost}.

\paragraph{The prime triangle.}
In this paragraph $E$ is a CM field that contains the $5040$-th roots of unity, $F=E^+$ has degree $d=[F:\Q]\ge5$, and every place of $F$ above $2$ splits in $E$. The field of Section~\ref{sec:scales} has these properties by Lemma~\ref{f2:lem:field}. Fix a complex conjugation $c\in G_F$ and write $G=G_E$ and $G_\nu=\{g\in G:\chi_{\rm cyc}(g)\equiv1\pmod{\ell^\nu}\}$ for $\nu\ge1$. A place of $E$ is \emph{$\nu$-split} if it is prime to $\ell$, has residue degree one over $\Q$, the prime of $F$ below it splits in $E$, and its Frobenius elements lie in $G_\nu$.

Let $\varepsilon:G_F\to\{\pm1\}$ be the character of $E/F$ and put $\chi^+=\chi_{\rm cyc}\,\varepsilon$, a character of $G_F$ with values in $\Z_\ell^\times$. It agrees with $\chi_{\rm cyc}$ on $G$. The extension $E/F$ is unramified at every finite place, by the argument in the proof of Lemma~\ref{lem:finite-frames}, so $\varepsilon$ is unramified at every finite place. Every complex conjugation $c'\in G_F$ is nontrivial on the CM field $E$, so $\chi^+(c')=1$.

\begin{lemma}\label{f2:lem:chiplus}
The group $\chi^+(G_F)$ is procyclic, and it is torsion-free when $\ell=2$. For every infinite closed subgroup $\Gamma$ of $\chi^+(G_F)$ and every finite $\ell$-primary $\Gamma$-module $A$ on which $\Gamma$ acts through a character, $|H^1(\Gamma,A)|=|H^0(\Gamma,A)|$ and $H^2(\Gamma,A)=0$.
\end{lemma}
\begin{proof}
For odd $\ell$ the group $\Z_\ell^\times$ is procyclic. Let $\ell=2$. The field $F$ contains $\Q(\zeta_{16})^+$ and $E=F(\zeta_{16})$. An element $g\in G_F$ therefore satisfies $\chi_{\rm cyc}(g)\equiv\pm1\pmod{16}$, with the sign $+$ exactly when $g$ fixes $\zeta_{16}$, that is when $\varepsilon(g)=1$. Hence $\chi^+(g)\equiv1\pmod{16}$, and $\chi^+(G_F)$ lies in $1+16\Z_2\cong\Z_2$.

An infinite closed subgroup $\Gamma$ is the product of a finite cyclic group $\Delta$ of order prime to $\ell$ and a group $\Gamma_0$ isomorphic to $\Z_\ell$. The group $\Delta$ has no cohomology in positive degrees with coefficients in $A$, so $H^q(\Gamma,A)=H^q(\Gamma_0,A^\Delta)$ for $q\ge0$. Let $\gamma$ be a topological generator of $\Gamma_0$. Then $H^1(\Gamma_0,A^\Delta)=A^\Delta/(\gamma-1)A^\Delta$ has the order of the kernel of $\gamma-1$ on $A^\Delta$, which is $H^0(\Gamma,A)$, and $H^2(\Gamma_0,\cdot)=0$ on finite $\ell$-primary modules.
\end{proof}

For $n\ge1$ let $M_n=\Z/\ell^n$ with $G_F$ acting through $\kappa=(\chi^+)^{-e}$, and let $M_n^*=\operatorname{Hom}(M_n,\mu_{\ell^n})$, on which $G_F$ acts through $\kappa^*=\chi_{\rm cyc}(\chi^+)^e$. Thus $\kappa=\chi_{\rm cyc}^{-e}$ and $\kappa^*=\chi_{\rm cyc}^{e+1}$ on $G$, and $\kappa(c)=1$, $\kappa^*(c)=-1$. Fix a generator of $\mu_{\ell^\nu}$. It identifies $M_n^*$ with $\Z/\ell^n$ as a group for every $n\le\nu$, compatibly with the inclusions $M_{n-1}^*\cong\ell M_n^*\subseteq M_n^*$.

\begin{definition}[Even classes]\label{f2:def:even}
An \emph{even class} of exponent $e$ is a continuous cocycle $z:G\to(\mathcal O/\ell^\nu)(-e)$ with the following three properties. It satisfies $z(cgc^{-1})=z(g)$ for all $g\in G$. It satisfies $z(h)=0$ for every $h\in G$ such that $hc$ has order two. It vanishes on the elements of trivial cyclotomic character in the decomposition groups above $\ell$.
\end{definition}

\begin{lemma}\label{f2:lem:even}
Let $z:G\to(\mathcal O/\ell^\nu)(-e)$ be a continuous cocycle.
\begin{enumerate}[label=(\roman*)]
\item The cocycle $z^+(g)=z(g)+z(cgc^{-1})$ has the first two properties of Definition~\ref{f2:def:even}.
\item If $\ell$ is odd, the first property of Definition~\ref{f2:def:even} implies the second.
\item If $z$ is an even class, then $\tilde z(g)=\tilde z(gc)=z(g)$ for $g\in G$ defines a cocycle $\tilde z$ on $G_F$ with values in $\mathcal O/\ell^\nu$ and the action $\kappa$. It vanishes at every complex conjugation of $G_F$ and on $\ker\chi^+\cap G_{F_v}$ for every place $v\mid\ell$ of $F$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), $z^+(cgc^{-1})=z(cgc^{-1})+z(g)=z^+(g)$. Let $h\in G$ with $(hc)^2=1$. Then $chc^{-1}=h^{-1}$ and $\chi_{\rm cyc}(h)=\chi_{\rm cyc}(hc)\chi_{\rm cyc}(c)^{-1}=1$, so $z(h^{-1})=-z(h)$ and $z^+(h)=z(h)+z(h^{-1})=0$.

For (iii), the cocycle identity for $\tilde z$ on a product of two elements of $Gc$ reads $z(g\,cg'c^{-1})=z(g)+\kappa(g)z(g')$, which follows from the first property and $\kappa(c)=1$. The other three cases are similar. A complex conjugation of $G_F$ has the form $hc$ with $h\in G$ and $(hc)^2=1$, and $\tilde z(hc)=z(h)=0$ by the second property. Let $v\mid\ell$ and $x\in G_{F_v}$ with $\chi^+(x)=1$. If $x\in G$ then $\chi_{\rm cyc}(x)=1$ and $z(x)=0$ by the third property. If $x\notin G$ then $v$ does not split in $E$, so $\ell$ is odd. The element $x^2$ lies in $G$, in a decomposition group above $\ell$, and has trivial cyclotomic character. Hence $0=\tilde z(x^2)=2\tilde z(x)$ and $\tilde z(x)=0$.

For (ii), let $(hc)^2=1$ with $h\in G$. The first property and the computation in (iii) give a cocycle $\tilde z$ on $G_F$ with $\tilde z(hc)=z(h)$, and $0=\tilde z((hc)^2)=2z(h)$.
\end{proof}

\paragraph{Kummer maps.}
Let $x_i$, $i\in I$, be $\nu$-split places of $E$ above distinct primes $v_i$ of $F$, and let $S_0$ be the set of the primes of $F$ above $\ell$ and the primes $v_i$. For $1\le n\le\nu$ define local conditions $L_{v,n}\subseteq H^1(F_v,M_n)$ at all places $v$ of $F$ as follows.
\begin{itemize}
\item If $v$ is real, or $v=v_i$ for some $i$, then $L_{v,n}=0$.
\item If $v\mid\ell$, then $L_{v,n}$ is the image of the inflation map from $H^1(\Gamma_v,M_n)$, where $\Gamma_v=G_{F_v}/(\ker\chi^+\cap G_{F_v})$. It consists of the classes of the cocycles that vanish on $\ker\chi^+\cap G_{F_v}$.
\item At every other place $L_{v,n}$ is the group of unramified classes.
\end{itemize}
Let $L_{v,n}^\perp\subseteq H^1(F_v,M_n^*)$ be the annihilator of $L_{v,n}$ under local Tate duality, and let $\mathcal S_n\subseteq H^1(F,M_n^*)$ be the Selmer group of the conditions $L_{v,n}^\perp$. A class in $\mathcal S_n$ is unramified outside $S_0$ and unrestricted at the real places and at the primes $v_i$.

\begin{definition}\label{f2:odd:def:kummer}
A \emph{relation} off $S_0$ is a cocycle $G_F\to M_\nu^*$ whose class lies in $\mathcal S_\nu$. A \emph{Kummer map} of exponent $e$ for the places $x_i$ is the restriction to $G$ of a relation off $S_0$, read as a map $G\to\Z/\ell^\nu$ through the fixed generator of $\mu_{\ell^\nu}$. A map $\psi:G\to\Z/\ell^\nu$ has \emph{Kummer type} $e$ if it is locally constant, its restriction to $G_\nu$ is a homomorphism, $\psi(cac^{-1})=-\psi(a)$ for $a\in G_\nu$, and $\psi(gag^{-1})=\chi_{\rm cyc}(g)^{e+1}\psi(a)$ for $a\in G_\nu$ and $g\in G$.
\end{definition}

\begin{lemma}\label{f2:lem:kummer-type}
A Kummer map of exponent $e$ has Kummer type $e$.
\end{lemma}
\begin{proof}
Let $\psi$ be a cocycle on $G_F$ with values in $M_\nu^*$. It is continuous with finite values, hence locally constant. On $G_\nu$ the character $\kappa^*=\chi_{\rm cyc}^{e+1}$ is trivial modulo $\ell^\nu$, so $\psi$ is a homomorphism there. For $g\in G_F$ and $a\in G_\nu$ the cocycle identity gives
\[
 \psi(gag^{-1})=\psi(g)+\kappa^*(g)\psi(a)-\kappa^*(gag^{-1})\psi(g)=\kappa^*(g)\psi(a).
\]
For $g\in G$ this is the last property, and for $g=c$ it is the third because $\kappa^*(c)=-1$.
\end{proof}

\begin{proposition}[Reciprocity]\label{f2:prop:kummer-reciprocity}
Let $p_1,\ldots,p_s$ be distinct primes of $F$ outside $S_0$, each below a $\nu$-split place of $E$ with decomposition group $D_k\subseteq G$ and Frobenius element $\varphi_k\in D_k$. There are generators $\gamma_k$ of the $\ell$-primary quotients of the tame inertia groups of the $D_k$, depending on the places and on the generator of $\mu_{\ell^\nu}$ alone, with the following property. Let $\psi$ be a Kummer map of exponent $e$ for the places $x_i$, and let $z$ be an even class of exponent $e$ that is unramified outside $\ell$, the $x_i$, the places above the $p_k$ and their conjugates, and whose restriction to the decomposition group of each $x_i$ is zero. Then
\[
 \sum_{k=1}^s\psi(\varphi_k)\,z(\gamma_k)=0\quad\text{in }\mathcal O/\ell^\nu .
\]
\end{proposition}
\begin{proof}
A $\Z_\ell$-linear map $\lambda:\mathcal O/\ell^\nu\to\Z/\ell^\nu$ turns $z$ into an even class $\lambda\circ z$ with values in $M_\nu$ restricted to $G$, and the maps $\lambda$ separate the points of $\mathcal O/\ell^\nu$. It suffices to treat $\mathcal O=\Z_\ell$. Let $\tilde z$ be the cocycle of Lemma~\ref{f2:lem:even}(iii) and let $\tilde\psi$ be a relation with restriction $\psi$. The cup product $\tilde z\cup\tilde\psi$ is a class in $H^2(F,\mu_{\ell^\nu})$, and the sum of its local invariants is zero by the reciprocity law of global class field theory \cite[Chapter~VIII, Section~1]{NSW}. We compute the local invariants.

At a real place $\tilde z$ restricts to zero by Lemma~\ref{f2:lem:even}(iii). At $v\mid\ell$ the class of $\tilde z$ lies in $L_{v,\nu}$ by the same lemma, and the class of $\tilde\psi$ lies in $L_{v,\nu}^\perp$. At $v=v_i$ the decomposition group of $v_i$ in $G_F$ is the decomposition group of $x_i$ in $G$, because $v_i$ splits in $E$, and $\tilde z$ restricts to zero there. At a place outside $S_0$ and different from the $p_k$ both classes are unramified, and unramified classes are orthogonal \cite[Theorem~7.2.15]{NSW}. All these invariants vanish.

Let $v=p_k$. The group $D_k$ is a decomposition group of $v$ in $G_F$, its Frobenius elements lie in $G_\nu$, and it acts trivially on $M_\nu$ and on $M_\nu^*$. The classes in $H^1(F_v,M_\nu)$ are the homomorphisms $D_k\to\Z/\ell^\nu$. The unramified ones form a free $\Z/\ell^\nu$-module of rank one, and the quotient by them is free of rank one, through evaluation at a generator $\gamma$ of the $\ell$-primary tame inertia quotient. The same holds for $M_\nu^*$, where an unramified class is determined by its value at $\varphi_k$. Local duality is perfect and the unramified classes are exact annihilators of each other \cite[Theorem~7.2.15]{NSW}. It therefore induces a perfect pairing between the unramified classes of $M_\nu^*$ and the quotient of $H^1(F_v,M_\nu)$ by the unramified classes. A perfect pairing of free modules of rank one has the form $(\psi',z')\mapsto u\,\psi'(\varphi_k)z'(\gamma)$ with a unit $u$ of $\Z/\ell^\nu$. Replace $\gamma$ by $\gamma_k=\gamma^{u}$. Then the invariant at $p_k$ is $\psi(\varphi_k)z(\gamma_k)$, and the sum formula is the assertion.
\end{proof}

A triangle condition of the form $z(\tau)=0$ or $\ell^hz(\tau)=0$ at a tame generator $\tau$ does not depend on the choice of the generator, because $z$ is a homomorphism on the inertia group. The normalization of $\gamma_k$ in Proposition~\ref{f2:prop:kummer-reciprocity} is therefore harmless in the applications below.

\begin{proposition}[Many Kummer maps]\label{f2:odd:prop:manykummer}
Let $\nu\ge1$, $e\ge0$, and let $x_i$, $i\in I$, be $\nu$-split places of $E$ above distinct primes of $F$. The reductions modulo $\ell$ of the restrictions to $G_\nu$ of the Kummer maps of exponent $e$ for the places $x_i$ span an $\mathbb F_\ell$-vector space of dimension at least $|I|+d-4$. In particular this dimension exceeds $|I|$.
\end{proposition}
\begin{proof}
Put $k=|I|$ and $\mathcal S_0=0$. We first compute the order of $\mathcal S_n$ for $1\le n\le\nu$ with the number-field Greenberg--Wiles formula from Poitou--Tate duality (\cite[Chapter~VIII]{NSW}; cf. \cite[Proposition~1.6]{Wiles} for the rational-field formula):
\[
 \frac{|H^1_{L}(F,M_n)|}{|\mathcal S_n|}=\frac{|H^0(F,M_n)|}{|H^0(F,M_n^*)|}\prod_v\frac{|L_{v,n}|}{|H^0(F_v,M_n)|},
\]
where $H^1_L(F,M_n)$ is the Selmer group of the conditions $L_{v,n}$ and the product is over all places of $F$. At a real place $v$ the complex conjugation acts on $M_n$ through $\kappa$, hence trivially, so $|H^0(F_v,M_n)|=\ell^n$ and the factor is $\ell^{-n}$. At $v=v_i$ the decomposition group acts trivially on $M_n$ because $x_i$ is $\nu$-split and $n\le\nu$, and the factor is again $\ell^{-n}$. For $v\mid\ell$ the cyclotomic image $\Gamma_v$ is infinite, since $F_v/\Q_\ell$ is finite. The inflation map is injective and $\ker\chi^+\cap G_{F_v}$ acts trivially on $M_n$, so $|L_{v,n}|=|H^1(\Gamma_v,M_n)|=|H^0(F_v,M_n)|$ by Lemma~\ref{f2:lem:chiplus}, and the factor is $1$. At every other place the unramified classes have the order of $H^0(F_v,M_n)$. Therefore

\begin{equation}\label{f2:eq:gw-count}
 |\mathcal S_n|=\ell^{n(d+k)}\,|H^1_L(F,M_n)|\,\frac{|H^0(F,M_n^*)|}{|H^0(F,M_n)|}\qquad(1\le n\le\nu).
\end{equation}

Next we compare the levels $\nu$ and $\nu-1$. Let $\nu\ge2$. Multiplication by $\ell$ embeds $M_{\nu-1}$ in $M_\nu$ with quotient $M_1$. The induced map $H^1(F,M_{\nu-1})\to H^1(F,M_\nu)$ has a kernel of order at most $|H^0(F,M_1)|\le\ell$, and it maps each condition $L_{v,\nu-1}$ into $L_{v,\nu}$. Hence $|H^1_L(F,M_\nu)|\ge\ell^{-1}|H^1_L(F,M_{\nu-1})|$. The group $H^0(F,M_n)$ is the kernel in $\Z/\ell^n$ of the ideal generated by the numbers $\kappa(g)-1$, so $|H^0(F,M_\nu)|\le\ell\,|H^0(F,M_{\nu-1})|$. In the same way $|H^0(F,M_\nu^*)|\ge|H^0(F,M_{\nu-1}^*)|$. With \eqref{f2:eq:gw-count} we obtain

\begin{equation}\label{f2:eq:gw-ratio}
 |\mathcal S_\nu|\ge\ell^{d+k-2}\,|\mathcal S_{\nu-1}| .
\end{equation}
For $\nu=1$ the inequality \eqref{f2:eq:gw-ratio} follows from \eqref{f2:eq:gw-count} and $|H^0(F,M_1)|\le\ell$.

Let $r:H^1(F,M_\nu^*)\to H^1(F,M_\nu^*/\ell M_\nu^*)$ be the reduction map and $j:H^1(F,\ell M_\nu^*)\to H^1(F,M_\nu^*)$ the map induced by the inclusion. The kernel of $r$ is the image of $j$. We claim that $j^{-1}(\mathcal S_\nu)$ is contained in $\mathcal S_{\nu-1}$, where $\ell M_\nu^*$ is identified with $M_{\nu-1}^*$. The dual of the inclusion $\ell M_\nu^*\subseteq M_\nu^*$ is the projection $\pi:M_\nu\to M_\nu/M_\nu[\ell]\cong M_{\nu-1}$, and local duality satisfies $\langle j_v(y),x\rangle=\langle y,\pi_v(x)\rangle$. A class $y\in H^1(F_v,M_{\nu-1}^*)$ with $j_v(y)\in L_{v,\nu}^\perp$ is therefore orthogonal to $\pi_v(L_{v,\nu})$, and the claim follows if $\pi_v(L_{v,\nu})\supseteq L_{v,\nu-1}$ at every place. This is clear where $L_{v,\nu-1}=0$. At $v\mid\ell$ the map $H^1(\Gamma_v,M_\nu)\to H^1(\Gamma_v,M_{\nu-1})$ is surjective because $H^2(\Gamma_v,M_\nu[\ell])=0$ by Lemma~\ref{f2:lem:chiplus}. At the remaining places an unramified class with values in $M_{\nu-1}$ is given by the image of a Frobenius element, which lifts to $M_\nu$. This proves the claim. With \eqref{f2:eq:gw-ratio},
\[
 |r(\mathcal S_\nu)|\ge\frac{|\mathcal S_\nu|}{|\mathcal S_{\nu-1}|}\ge\ell^{d+k-2}.
\]

The module $M_\nu^*/\ell M_\nu^*$ is $\mathbb F_\ell$ with the action $\kappa^*$, and $G_\nu$ acts trivially on it. Restriction to $G_\nu$ maps $H^1(F,M_\nu^*/\ell M_\nu^*)$ to $\operatorname{Hom}(G_\nu,\mathbb F_\ell)$, and the image of the class of a relation $\tilde\psi$ is the reduction modulo $\ell$ of $\tilde\psi|_{G_\nu}$. The kernel of this restriction is $H^1(\operatorname{Gal}(E(\mu_{\ell^\nu})/F),\mathbb F_\ell(\kappa^*))$. For odd $\ell$ the Sylow $\ell$-subgroup of $\operatorname{Gal}(E(\mu_{\ell^\nu})/F)$ is cyclic and the kernel has dimension at most one. For $\ell=2$ this Galois group embeds in the product of a cyclic group and a group of order two through $(\chi^+,\varepsilon)$, it acts trivially on $\mathbb F_2$, and the kernel has dimension at most two. The space of the proposition is the image of $r(\mathcal S_\nu)$ under restriction, and its dimension is at least $d+k-4$.
\end{proof}

\begin{lemma}[The separating element]\label{f2:odd:lem:separatingel}
Let $\gamma\in G$ and $e<t$. Let $f_1,\ldots,f_n$ be maps of Kummer types $\mathrm{ty}_i<t$ such that the restrictions to $G_\nu$ of those with $\mathrm{ty}_i=e$ are linearly independent modulo $\ell$. Let $\psi_0$ have Kummer type $e$ and suppose its restriction to $G_\nu$ is not, modulo $\ell$, in their span. There is $u\in G_\nu$ with $f_i(u)=0$ for all $i$ and
\[
 \psi_0(u)=\prod_{k<t,\,k\ne e}\bigl(\chi_{\rm cyc}(\gamma)^{e+1}-\chi_{\rm cyc}(\gamma)^{k+1}\bigr)\quad\text{in }\Z/\ell^\nu .
\]
\end{lemma}
\begin{proof}
The maps $f_i$ of type $e$ and $\psi_0$ define a homomorphism from $G_\nu$ to a free $\Z/\ell^\nu$-module of finite rank. Its reduction modulo $\ell$ is surjective by the independence, since a proper subspace is killed by a nonzero linear form. The homomorphism is therefore surjective, and there is $u_0\in G_\nu$ at which the maps $f_i$ of type $e$ vanish and $\psi_0$ takes the value $1$. Let $\Pi(X)=\prod_{k<t,\,k\ne e}(X-\chi_{\rm cyc}(\gamma)^{k+1})=\sum_j\pi_jX^j$ and choose integers $\pi_j'\ge0$ congruent to $\pi_j$ modulo $\ell^\nu$. Put $u=\prod_j(\gamma^ju_0\gamma^{-j})^{\pi_j'}$, an element of the normal subgroup $G_\nu$. A map $f$ of Kummer type $k$ is a homomorphism on $G_\nu$ with $f(\gamma^ju_0\gamma^{-j})=\chi_{\rm cyc}(\gamma)^{j(k+1)}f(u_0)$, so $f(u)=\Pi(\chi_{\rm cyc}(\gamma)^{k+1})f(u_0)$. This is zero for $k\ne e$, zero for the $f_i$ of type $e$, and equal to $\Pi(\chi_{\rm cyc}(\gamma)^{e+1})$ for $\psi_0$.
\end{proof}

\begin{lemma}[The loss]\label{f2:odd:lem:loss}
Suppose $\chi_{\rm cyc}(\gamma)^a-1$ divides $\ell^h$ in $\Z_\ell$ for $0<a<t$, that $4$ divides $\ell^{3h}$, and that $t+2\le y$. Then $4\prod_{k<t,\,k\ne e}(\chi_{\rm cyc}(\gamma)^e-\chi_{\rm cyc}(\gamma)^k)$ divides $\ell^{yh}$, and the same holds with all exponents raised by one.
\end{lemma}
\begin{proof}
Each factor of the product is a unit times $\chi_{\rm cyc}(\gamma)^{|e-k|}-1$, which divides $\ell^h$. There are $t-1$ factors, and $3h+(t-1)h\le yh$.
\end{proof}

\begin{lemma}\label{f2:lem:finite-classes}
For fixed $\nu$ and $e$ there is an open subgroup $N_0$ of $G$ on which every even class of exponent $e$ that is unramified outside $\ell$ is zero, for every coefficient ring $\mathcal O$.
\end{lemma}
\begin{proof}
A $\Z_\ell$-basis of $\mathcal O$ identifies $(\mathcal O/\ell^\nu)(-e)$ with a direct sum of copies of $(\Z/\ell^\nu)(-e)$, and each coordinate of a cocycle unramified outside $\ell$ is such a cocycle. The continuous cocycles $G\to(\Z/\ell^\nu)(-e)$ that are unramified outside $\ell$ form a finite set, because the group $H^1$ of the Galois group of the maximal extension of $E$ unramified outside $\ell$ with values in a finite module is finite \cite[Chapter~VIII, Section~3]{NSW}, and the coboundaries are finitely many. Each of them is locally constant and vanishes at the identity, so it vanishes on an open subgroup of $G$. Let $N_0$ be the intersection of these finitely many subgroups.
\end{proof}

\paragraph{The inductive Chebotarev selection.}
A \emph{triangle entry} of exponent $e$ consists of a $\nu$-split place $w$ of $E$, a Frobenius element $\varphi$ and a tame generator $\tau$ in a decomposition group of $w$, and a map $\psi:G\to\Z/\ell^\nu$. Let entries $f_i=(w_i,\varphi_i,\tau_i,\psi_i)$ of exponents $\mathrm{ty}_i$ be given, let $g\in G$ with $\chi_{\rm cyc}(g)=1$, and let $W$ be a set of pairs of a place of $E$ and a Frobenius element at it. An entry $(w,\varphi,\tau,\psi)$ of exponent $e$ \emph{may follow} the $f_i$ with test element $g$, loss $\ell^{yh}$ and allowed set $W$ if the following conditions hold.
\begin{enumerate}[label=(\alph*)]
\item The map $\psi$ is a Kummer map of exponent $e$ for the places $w_i$ with $\mathrm{ty}_i=e$, and its restriction to $G_\nu$ is not, modulo $\ell$, in the span of the restrictions of the $\psi_i$ with $\mathrm{ty}_i=e$.
\item $2\psi(\varphi)$ divides $\ell^{yh}$ in $\Z/\ell^\nu$, and $\psi_i(\varphi)=0$ for every $i$.
\item Every even class $z$ of exponent $e$ that is unramified outside $\ell$ satisfies $z(\varphi)=2z(g)$.
\item The prime of $F$ below $w$ is different from the primes below the $w_i$ and does not lie above $\ell$, and $(w,\varphi)\in W$.
\end{enumerate}

\begin{theorem}[One entry]\label{f2:odd:thm:mayfollow}
Let $\nu\ge1$, $t+2\le y$, $e<t$, and let $\gamma\in G$ with $\chi_{\rm cyc}(\gamma)^a-1\mid\ell^h$ for $0<a<t$ and $4\mid\ell^{3h}$. Let $g\in G$ with $\chi_{\rm cyc}(g)=1$. Suppose that for every $g'\in G$ there are $\delta\in G$ with $\chi_{\rm cyc}(\delta)=1$ and an open neighborhood $\mathcal U$ of $\delta^{\ell^\nu}g'$ such that $W$ contains all pairs $(w,\varphi)$ with $\varphi\in\mathcal U$, outside a set of places of density zero. Let finitely many entries $f_i$ be given whose places lie above distinct primes of $F$, whose maps have Kummer types $\mathrm{ty}_i<t$, and such that the restrictions to $G_\nu$ of the maps with $\mathrm{ty}_i=e$ are independent modulo $\ell$. Then some entry of exponent $e$ may follow them.
\end{theorem}
\begin{proof}
Proposition~\ref{f2:odd:prop:manykummer}, applied to the places $w_i$ with $\mathrm{ty}_i=e$, gives a Kummer map $\psi_0$ that satisfies (a). It has Kummer type $e$ by Lemma~\ref{f2:lem:kummer-type}. Lemma~\ref{f2:odd:lem:separatingel} gives $u\in G_\nu$ with $\psi_i(u)=0$ for all $i$ and $\psi_0(u)=P_e$, where $P_e=\prod_{k<t,\,k\ne e}(\chi_{\rm cyc}(\gamma)^{e+1}-\chi_{\rm cyc}(\gamma)^{k+1})$. Put $g'=g\,(cgc^{-1})\,u\,(cuc^{-1})^{-1}$, take $\delta$ and $\mathcal U$ for this $g'$, and put $\sigma=\delta^{\ell^\nu}g'$. All factors of $\sigma$ have cyclotomic character congruent to $1$ modulo $\ell^\nu$, so $\sigma\in G_\nu$.

A map $\psi$ of Kummer type is a homomorphism on $G_\nu$ that is negated by conjugation with $c$. Hence $\psi(\delta^{\ell^\nu})=0$, $\psi(g)+\psi(cgc^{-1})=0$ and $\psi(u)-\psi(cuc^{-1})=2\psi(u)$, so $\psi(\sigma)=2\psi(u)$. This is zero for the $\psi_i$, and $2\psi_0(\sigma)=4P_e$ divides $\ell^{yh}$ by Lemma~\ref{f2:odd:lem:loss}. An even class $z$ of exponent $e$ is additive on elements of $G_\nu$ and invariant under conjugation with $c$. Hence $z(\delta^{\ell^\nu})=\ell^\nu z(\delta)=0$, $z(g)+z(cgc^{-1})=2z(g)$ and $z(u)-z(cuc^{-1})=0$, so $z(\sigma)=2z(g)$.

Let $N_1\subseteq G_\nu$ be an open subgroup on which the maps $\psi_i$ and $\psi_0$ vanish and which lies in the group $N_0$ of Lemma~\ref{f2:lem:finite-classes}. Every element $\varphi$ of $\sigma N_1\cap\mathcal U$ satisfies $\psi_i(\varphi)=0$, $\psi_0(\varphi)=\psi_0(\sigma)$ and $z(\varphi)=2z(g)$ for all even classes $z$ of exponent $e$ unramified outside $\ell$. By the Chebotarev density theorem the places of $E$ with a Frobenius element in $\sigma N_1\cap\mathcal U$ have positive density. The places of $E$ of residue degree greater than one over $\Q$ have density zero: their prime-ideal norms are at least the squares of the rational primes below them. The places fixed by $c$ also have density zero, since the nonsplit unramified places have residue degree at least two over $\Q$. We exclude the finitely many places above the conductor and the chosen primes. Choose a degree-one place $w$ with a Frobenius element $\varphi\in\sigma N_1\cap\mathcal U$ such that $(w,\varphi)\in W$, the prime of $F$ below $w$ splits in $E$, and (d) holds. Then $w$ is $\nu$-split, and $(w,\varphi,\tau,\psi_0)$ with any tame generator $\tau$ at $w$ may follow the $f_i$.
\end{proof}

\begin{theorem}[The inductive selection]\label{f2:odd:thm:inductive}
Under the hypotheses of Theorem~\ref{f2:odd:thm:mayfollow} on $\nu$, $y$, $\gamma$ and $W$, let $J$ be a finite ordered set, $\mathrm{ty}:J\to\{e:0<e<t\}$ a monotone map, and $g_j\in G$ with $\chi_{\rm cyc}(g_j)=1$ for $j\in J$. There are entries $f_j$, $j\in J$, such that each $f_j$ has exponent $\mathrm{ty}(j)$ and may follow $(f_i)_{i<j}$ with test element $g_j$. Their places lie above distinct primes of $F$.
\end{theorem}
\begin{proof}
We construct the entries in the order of $J$. At the step $j$ the earlier places lie above distinct primes of $F$ by condition (d). The earlier maps are Kummer maps and have Kummer types by Lemma~\ref{f2:lem:kummer-type}. The restrictions to $G_\nu$ of those of exponent $\mathrm{ty}(j)$ are independent modulo $\ell$, because each was chosen outside the span of its predecessors of the same exponent by condition (a). Theorem~\ref{f2:odd:thm:mayfollow} gives $f_j$.
\end{proof}

\begin{theorem}[Triangle reciprocity]\label{f2:odd:thm:trianglerec}
Let $f_j=(w_j,\varphi_j,\tau_j,\psi_j)$, $j\in J$, be the entries of Theorem~\ref{f2:odd:thm:inductive}. Let $j\in J$ and let $z$ be an even class of exponent $\mathrm{ty}(j)$ that is unramified outside $\ell$ and the places $w_i,\bar w_i$, with $z(\tau_i)=0$ for all $i<j$ and $z(\varphi_i)=0$ for all $i<j$ with $\mathrm{ty}(i)=\mathrm{ty}(j)$. Then $\ell^{yh}z(\tau_j)=0$.
\end{theorem}
\begin{proof}
The map $\psi_j$ is a Kummer map for the places $w_i$ with $i<j$ and $\mathrm{ty}(i)=\mathrm{ty}(j)$. At such a place the decomposition group acts trivially on the coefficients, $z$ is a homomorphism on it, and this homomorphism factors through the quotient generated by $\tau_i$ and $\varphi_i$. Hence $z$ restricts to zero there. At the places $w_i$ with $i<j$ of other exponents $z$ is unramified, because $z(\tau_i)=0$, and it is unramified at their conjugates because $z(c\tau_ic^{-1})=z(\tau_i)$. Apply Proposition~\ref{f2:prop:kummer-reciprocity} to $\psi_j$, to $z$, and to the primes below $w_j$ and the $w_i$ with $i>j$. For $i>j$ the entry $f_i$ may follow the earlier ones, so $\psi_j(\varphi_i)=0$ by condition (b). The reciprocity formula reduces to $\psi_j(\varphi_j)z(\gamma_j)=0$ for a generator $\gamma_j$ of the $\ell$-primary tame inertia quotient at $w_j$, hence $\psi_j(\varphi_j)z(\tau_j)=0$. By condition (b) there is $a\in\Z/\ell^\nu$ with $\ell^{yh}=2a\,\psi_j(\varphi_j)$, and $\ell^{yh}z(\tau_j)=0$.
\end{proof}

\paragraph{The triangle and the fixed index set.}

\begin{proposition}[test points of trivial cyclotomic character]\label{f2:prop:testpoints}
Let $E$ be a CM field with $\mu_4\subseteq E\subseteq\Q(\mu_{\mathsf N})$, let $\ell$ be a prime, $G=G_E$ and $H=G\cap\ker\chi_{\rm cyc}$, where $\chi_{\rm cyc}$ is the $\ell$-adic cyclotomic character. The group $G/H$ is procyclic. Let $\gamma\in G$ be an element whose image generates $G/H$ topologically. There is a finite set $s\subseteq H$ with at most $(\mathsf N\ell)^3$ elements such that, for every $\mathcal O$, $n\ge1$ and $e\ge0$, a continuous cocycle $z:G\to(\mathcal O/\ell^n)(-e)$ that is unramified outside $\ell$ and vanishes on $s\cup\{\gamma\}$ is zero. If $\mathsf N\le y$ and $\ell\le y^2$, then $|s|\le y^{9}$.
\end{proposition}
\begin{proof}
The character $\chi_{\rm cyc}$ identifies $G/H$ with a closed subgroup of $\Z_\ell^\times$. This group is procyclic for odd $\ell$. For $\ell=2$ the image lies in $1+4\Z_2\cong\Z_2$ because $\mu_4\subseteq E$. Put $E_\infty=E(\mu_{\ell^\infty})$, so $H=G_{E_\infty}$, and $E_1=E(\mu_\ell)$ for odd $\ell$, $E_1=E$ for $\ell=2$. Then $\Gamma_1=\operatorname{Gal}(E_\infty/E_1)\cong\Z_\ell$, the degree $d_1=[E_1:E]$ is prime to $\ell$, and $\gamma_1=\gamma^{d_1}$ maps to a topological generator of $\Gamma_1$.

Let $\mathcal M$ be the maximal abelian pro-$\ell$ extension of $E_\infty$ unramified outside the places above $\ell$, and $X=\operatorname{Gal}(\mathcal M/E_\infty)$. Conjugation makes $X$ a compact module over $\Lambda=\Z_\ell[[\Gamma_1]]$, a local ring with maximal ideal $\mathfrak m=(\ell,\gamma_1-1)$. Let $\tilde\gamma_1\in\operatorname{Gal}(\mathcal M/E_1)$ be the restriction of $\gamma_1$. Every element of $\operatorname{Gal}(\mathcal M/E_1)$ is a product $\tilde\gamma_1^{\,\alpha}x$ with $\alpha\in\Z_\ell$ and $x\in X$, and $X$ is abelian, so the closed commutator subgroup of $\operatorname{Gal}(\mathcal M/E_1)$ is $(\gamma_1-1)X$. Hence $X/(\gamma_1-1)X=\operatorname{Gal}(\mathcal M_1/E_\infty)$, where $\mathcal M_1$ is the maximal abelian pro-$\ell$ extension of $E_1$ unramified outside $\ell$. Put $A=\operatorname{Gal}(\mathcal M_1/E_1)$. As in the proof of Proposition~\ref{f2:odd:prop:smallprime}, class field theory gives
\[
 |A/\ell A|\le h_{E_1}\prod_{\lambda\mid\ell}\bigl[E_{1,\lambda}^\times:(E_{1,\lambda}^\times)^\ell\bigr]\le h_{E_1}\,\ell^{3n_1},\qquad n_1=[E_1:\Q].
\]
Put $M_1=\mathsf N\ell$. The field $E_1$ lies in $\Q(\mu_{M_1})$, so $n_1\le M_1$ and $|\operatorname{disc}(E_1)|\le M_1^{n_1}$, because $|\operatorname{disc}(E_1)|^{[\Q(\mu_{M_1}):E_1]}$ divides the discriminant of $\Q(\mu_{M_1})$. The field $E_1$ is totally complex, and the estimate of Lemma~\ref{lem:regular-numerics} gives $h_{E_1}\le(2M_1)^{n_1}$. Therefore $A$ is a finitely generated $\Z_\ell$-module with at most
\[
 g=\log_2h_{E_1}+3n_1\le M_1^2+4M_1\le M_1^3
\]
generators. Its submodule $X/(\gamma_1-1)X$ needs at most $g$ generators, so $\dim_{\mathbb F_\ell}X/\mathfrak mX\le g$. By Nakayama's lemma for compact $\Lambda$-modules \cite[Lemma~13.16]{Washington} there are $x_1,\ldots,x_g\in X$ that generate $X$ over $\Lambda$. Let $s$ consist of one lift of each $x_i$ to $H$. If $\mathsf N\le y$ and $\ell\le y^2$ then $|s|\le M_1^3\le y^9$.

Let $z$ be a cocycle as in the statement. The group $H$ acts trivially on the coefficients, so $z|_H$ is a continuous homomorphism to a finite abelian $\ell$-group. The extension $E_\infty/E$ is unramified outside $\ell$, so the inertia groups of $G$ at the places not above $\ell$ lie in $H$, and $z|_H$ factors through $X$. The cocycle relation and $z(\gamma)=0$ give $z(\gamma^k)=0$ for every integer $k$. For $x\in H$,
\[
 z(\gamma^kx\gamma^{-k})=z(\gamma^k)+\gamma^k\cdot z(x)+\gamma^kx\cdot z(\gamma^{-k})=\chi_{\rm cyc}(\gamma)^{-ek}z(x).
\]
Hence $z$ vanishes on the elements $\gamma_1^{\,k}x_i\in X$ for all $k\in\Z$ and all $i$. The closed subgroup of $X$ generated by these elements is stable under $\gamma_1^{\pm1}$, hence under $\Lambda$, and it contains the generators $x_i$. It equals $X$, and $z|_H=0$. By continuity $z$ vanishes on the closure of the group generated by $\gamma$. This closure is compact and maps onto $G/H$, so every $g\in G$ is a product $g=\gamma'x$ with $\gamma'$ in the closure and $x\in H$, and $z(g)=z(\gamma')+\gamma'\cdot z(x)=0$.
\end{proof}

\begin{theorem}[the prime triangle]\label{f2:odd:thm:triangle}
Let $E\subseteq\Q(\mu_{\mathsf N})$ satisfy the CM field conditions at the beginning of the prime-triangle construction, let $y={\mathsf N}+t+3$, and let $\gamma$ be a topological generator of $G$ modulo $\ker\chi_{\rm cyc}$ with $\chi_{\rm cyc}(\gamma)^a-1\mid\ell^h$ for $0<a<t$, and either $\ell\le y^2$ or $h=0$. Let $s$ be the set of test points of trivial cyclotomic character from Proposition~\ref{f2:prop:testpoints}, which has at most $y^{20}$ elements when $\ell\le y^2$, and $J=\{0<e<t\}\times s$, ordered lexicographically, with $\mathrm{ty}(e,g)=e$. For every allowed set $W$ as in Theorem~\ref{f2:odd:thm:mayfollow} and every $\nu>0$, the places $w_j$ of Theorem~\ref{f2:odd:thm:inductive} with $g_{(e,g)}=g$ form a prime triangle in the sense of Definition~\ref{f2:def:triangle} for $a=\gamma^{-1}$, with $h$ replaced by $yh$ and $c'=y^{22}h$.
\end{theorem}

\begin{proof}
The tame generator family is part of the entries. Test points: $s$ has trivial cyclotomic character and detects with $a$ the cocycles unramified off $\ell$ for all $\mathcal O$, $e$ and $\nu$ by Proposition~\ref{f2:prop:testpoints}, because a cocycle vanishes at $\gamma$ if and only if it vanishes at $a=\gamma^{-1}$. Moreover, for $(e,g)\in J$ the entry at $(e,g)$ has $z(\varphi_{(e,g)})=2z(g)$ for even classes unramified off $\ell$. The count for $\ell\le y^2$: $\#J\le ty^{20}$ and $(\#J+\#s+1)\,yh\le(ty^{20}+y^{20}+1)yh\le y^{22}h$ as $t+2\le y$. For $\ell>y^2$ both sides vanish because $h=0$. The clause $\prod_{k\ne e}(u^e-u^k)\mid\ell^{yh}$ with $u=\chi_{\rm cyc}(a^{-1})=\chi_{\rm cyc}(\gamma)$ is Lemma~\ref{f2:odd:lem:loss}. The clause on $\ell^{yh}z(\tau_j)$ is Theorem~\ref{f2:odd:thm:trianglerec}. The clause $4(u^e-1)^2\mid\ell^{yh}$ holds because $4\mid\ell^{3h}$ (from $4\mid\chi_{\rm cyc}(\gamma)-1$, as $E\supseteq\mu_4$) and $(u^e-1)^2\mid\ell^{2h}$, with $5h\le yh$. When $\ell>y^2$, $h=0$: $\ell$ is odd, $4$ is a unit, and $\gamma$ can be taken with $\chi_{\rm cyc}(\gamma)$ a generator modulo $\ell$, so every clause costs nothing.
\end{proof}

\begin{corollary}[$J$ is fixed before $\nu$]\label{f2:odd:cor:Jfixed}
The index set $J$, the exponent map $\mathrm{ty}$, the loss $yh$ and the constant $c'=y^{22}h$ depend on $E$, $\ell$, $t$ and $\gamma$ and do not depend on $\nu$. The set $J$ has at most $ty^{20}$ elements when $\ell\le y^2$. The depth condition $2q!\,(n_0c^2)^{|J|+1}\mid\ell^\nu$ of Proposition~\ref{prop:top-coefficient-clearing} can be met after $J$ is fixed.
\end{corollary}

\begin{proof}
The set $s$ of Proposition~\ref{f2:prop:testpoints} detects the cocycles with coefficients $\mathcal O/\ell^n$ for every $n$, so it does not depend on $\nu$, and $J=\{0<e<t\}\times s$. In Theorem~\ref{f2:odd:thm:triangle} the set $J$ and the map $\mathrm{ty}$ are chosen first, and the places are chosen afterwards for each $\nu>0$. The places, the Kummer maps and the Frobenius elements are the objects that depend on $\nu$.
\end{proof}

The clearing construction uses geometric Frobenius at the places of the prime triangle, in the normalization of Theorem~\ref{f2:thm:first-order-inputs}. These places and their index set $J$ are distinct from the auxiliary system $\mathcal J$ used above to select the regular character. If a place is used in both systems, a cocycle transforms under inversion by $z(\varphi^{-1})=-\varphi^{-1}\cdot z(\varphi)$; the relations in the clearing argument use the geometric element throughout.

\paragraph{The triangle and the character rows.}
The following definition collects the properties of the auxiliary places used by the character rows.

\begin{definition}[Prime triangle]\label{f2:def:triangle}
Let $J$ be a finite ordered set with a monotone map $\mathrm{ty}:J\to\{e:0<e<t\}$, let $a\in G$, and let $h,c'\ge0$ be integers. Places $w_j$, $j\in J$, with tame generators $\tau_j$ and Frobenius elements $\varphi_j$ form a \emph{prime triangle} at depth $\nu$ if the following conditions hold.
\begin{enumerate}[label=(\roman*)]
\item Each $\varphi_j$ fixes $\mu_{\ell^\nu}$.
\item There is a finite set $s\subset G$ of elements of trivial cyclotomic character with $(|J|+|s|+1)h\le c'$. A cocycle $G\to(\mathcal O/\ell^n)(-e)$ that is unramified outside $\ell$ and vanishes on $s\cup\{a\}$ is zero, for all $\mathcal O$, $n$ and $0\le e<t$. For each exponent $0<e<t$ and each $g\in s$ some $j$ with $\mathrm{ty}(j)=e$ satisfies $z(\varphi_j)=2z(g)$ for every even class $z$ of exponent $e$ unramified outside $\ell$.
\item With $u=\chi_{\rm cyc}(a^{-1})$, the product $\prod_{k<t,\,k\ne e}(u^e-u^k)$ divides $\ell^h$ in $\Z_\ell$ for every $0\le e<t$, and $4(u^e-1)^2$ divides $\ell^h$ for every $0<e<t$.
\item If $z$ is an even class of exponent $\mathrm{ty}(j)$, unramified outside $\ell$ and the places $w_i,\bar w_i$, with $z(\tau_i)=0$ for all $i<j$ and $z(\varphi_i)=0$ for all $i<j$ with $\mathrm{ty}(i)=\mathrm{ty}(j)$, then $\ell^hz(\tau_j)=0$.
\end{enumerate}
\end{definition}

By Proposition~\ref{f2:odd:prop:manykummer}, Theorem~\ref{f2:odd:thm:triangle} constructs prime triangles with $h$ replaced by $yh$ and $c'=y^{22}h$, where $y=\mathsf N+t+3$, inside every set $W$ of Frobenius data that satisfies the hypothesis of Theorem~\ref{f2:odd:thm:mayfollow}. The next theorem converts a prime triangle into the two successive relation bounds stated before Lemma~\ref{lem:fitting-length-loss}.

\begin{theorem}[Relation bounds from a prime triangle]\label{f2:thm:triangle-cost}
Let places $w_j$, $j\in J$, form a prime triangle at depth $\nu$ with data $(\mathrm{ty},a,h,c',s)$, let $0\le e<t$, and let $c$ be a complex conjugation. Let $Z$ be an $\mathcal O$-module of cocycles $G\to(\mathcal O/\ell^\nu)(-e)$ that are unramified outside $\ell$ and the places $w_j,\bar w_j$, and such that $(\chi_{\rm cyc}(a)^{-e}-1)z(a)=0$ for the members of $Z$ that are unramified outside $\ell$. Let $A_0=A_0(e)$ be the local set of Definition~\ref{f2:def:sha-odd}, $Z_0=\{z\in Z:z|_{A_0}=0\}$, and suppose
\[
 \operatorname{nlen}(Z/Z_0)+\operatorname{nlen}\operatorname{Sha}^{\rm odd}(E,\mathcal O/\ell^\nu(-e))\le b .
\]
Then conditions (1) and (2) preceding Lemma~\ref{lem:fitting-length-loss} hold for $Z$ with $J_e=\{j:\mathrm{ty}(j)=e\}$, $C=\ell^h$, $b_e=b$ and the paired generators $\tau'_j=(c\tau_jc)^{-1}$, $\varphi'_j=(c\varphi_jc)^{-1}$.
\end{theorem}
\begin{proof}
For $z\in Z$ put $z^+=z+z\circ\operatorname{conj}_c$, where $(z\circ\operatorname{conj}_c)(g)=z(cgc)$. The elements $\tau_j$ and $\varphi_j$ have trivial cyclotomic character modulo $\ell^\nu$, so they act trivially on the coefficients and $z((c\tau_jc)^{-1})=-z(c\tau_jc)$. Hence
\[
 z(\tau_j)-z(\tau'_j)=z^+(\tau_j),\qquad z(\varphi_j)-z(\varphi'_j)=z^+(\varphi_j).
\]
For $e=0$ the set $J_0$ is empty, because $\mathrm{ty}$ takes its values in $\{e:0<e<t\}$, and condition (1) holds vacuously. Let $e\ge1$. The set $A_0$ is stable under conjugation by $c$. Lemma~\ref{f2:lem:even}(i) gives vanishing on the real involutions. For $z\in Z_0$ the cocycle $z^+$ is therefore an even class of exponent $e$, unramified outside $\ell$ and the places $w_i,\bar w_i$. If $z$ agrees at $\tau_i,\tau'_i$ for all $i<j$ and at $\varphi_i,\varphi'_i$ for $i<j$ in $J_e$, then $z^+$ vanishes at these elements, and condition (iv) of Definition~\ref{f2:def:triangle} gives $\ell^h(z(\tau_j)-z(\tau'_j))=\ell^hz^+(\tau_j)=0$. This is condition (1).

Let $Z_1\subseteq Z_0$ be a submodule whose members vanish at all $\tau_j,\tau'_j$ and agree at the pairs $\varphi_j,\varphi'_j$ for $j\in J_e$. The inertia group at $w_j$ acts trivially on the coefficients, and its image under a continuous cocycle is generated by the image of the tame generator $\tau_j$: the wild inertia group has order prime to $\ell$. The same assertion holds at $\bar w_j$ with $\tau'_j$. Thus every member of $Z_1$ is unramified outside $\ell$. If $e=0$, its vanishing on $A_0$ makes it unramified also above $\ell$, so $Z_1$ is contained in the unramified module denoted by $\operatorname{Sha}^{\rm odd}$ in that case.

Suppose $e>0$. Define the $\mathcal O$-linear map
\[
 \Phi:Z_1\longrightarrow
   \operatorname{Sha}^{\rm odd}(E,\mathcal O/\ell^\nu(-e)),
 \qquad \Phi(z)=z\circ\operatorname{conj}_c-z.
\]
The image is a cocycle, is unramified outside $\ell$, vanishes on $A_0$, and changes sign under conjugation. These assertions follow from the corresponding properties of $z$ and from conjugation invariance of the local set $A_0$; they do not require $Z_1$ or $Z$ to be stable under conjugation. We show that $\ker\Phi\subseteq Z_1[\ell^h]$. For $z\in\ker\Phi$ one has $z\circ\operatorname{conj}_c=z$ and $z^+=2z$. Its equality at the Frobenius pairs gives $z^+(\varphi_j)=0$ for $j\in J_e$. For each $g\in s$, condition (ii) of the triangle supplies such a $j$ with
\[
 4z(g)=2z^+(g)=z^+(\varphi_j)=0.
\]
Put $d=\chi_{\rm cyc}(a)^{-e}-1=u^e-1$. The hypothesis on the members of $Z$ that are unramified outside $\ell$ gives $d z(a)=0$. Therefore the cocycle $4dz$ vanishes on $s\cup\{a\}$ and is zero by detection. The divisibility $4d^2\mid\ell^h$ now gives $\ell^hz=0$. Consequently
\[
 \operatorname{nlen}(Z_1/Z_1[\ell^h])
 \le\operatorname{nlen}(Z_1/\ker\Phi)
 =\operatorname{nlen}(\operatorname{im}\Phi)
 \le\operatorname{nlen}\operatorname{Sha}^{\rm odd}.
\]
Together with the assumed bound for $\operatorname{nlen}(Z/Z_0)$, this proves condition (2). For $e=0$ the same inequality follows from the inclusion of $Z_1$ in the unramified module already established.
\end{proof}

With Theorem~\ref{f2:odd:thm:oddclass8} the hypothesis of Theorem~\ref{f2:thm:triangle-cost} holds with $b=\operatorname{nlen}(Z/Z_0)+v(X_{\rm odd})$. The first term is at most the crystalline colength of the character slot in \eqref{eq:crystalline-contract}, because a cocycle that satisfies the finite condition above $\ell$ vanishes on $A_0$. Indeed, for $e\ge1$ the representation $\Q_\ell(-e)$ has $D_{\rm dR}=\operatorname{Fil}^0D_{\rm dR}$ and no invariants, so $H^1_f$ vanishes and an integral finite-condition cocycle is a rational coboundary $g\mapsto(\chi_{\rm cyc}(g)^{-e}-1)v$, which is zero when $\chi_{\rm cyc}(g)=1$. For $e=0$ the finite condition is the unramified condition.

\begin{lemma}[The loss exponent of the triangle]\label{f2:lem:triangle-loss}
Let $\ell$ be a prime, let $\gamma\in G$ map to a topological generator of $G/(G\cap\ker\chi_{\rm cyc})$ and put $u=\chi_{\rm cyc}(\gamma)$. Let $w$ be a finite place of $E$ not above $\ell$ with residue field of $q_w$ elements. Then $v_\ell(u^a-1)\le v_\ell(q_w^a-1)$ for every integer $a\ge1$. If $w$ is a chosen place and $1\le a\le rt_0$, then $v_\ell(u^a-1)\le v_\ell(G_{\rm ch})$.
\end{lemma}
\begin{proof}
An arithmetic Frobenius element at $w$ has cyclotomic character $q_w$; the geometric element has inverse character. In either convention $q_w$ lies in $\chi_{\rm cyc}(G)$, the closure of the group generated by $u$. Let $c=v_\ell(u^a-1)$ and suppose $c\ge1$. The $a$-th powers of the elements of $\chi_{\rm cyc}(G)$ form the closure of the group generated by $u^a$, which lies in the closed subgroup $1+\ell^c\Z_\ell$. Hence $q_w^a\in1+\ell^c\Z_\ell$. The second assertion follows from $|\operatorname{GL}_n(\mathbb F_q)|=q^{n(n-1)/2}\prod_{i=1}^n(q^i-1)$ with $n=rt_0$.
\end{proof}

We apply Lemma~\ref{f2:lem:triangle-loss} to the field of Section~\ref{sec:scales} with $\mathsf N=q_1d$, $t\le t_0$ and $y=q_1d+t+3$. Lemma~\ref{lem:scale-bounds} gives $y\le x^{13}\le h_2$ for sufficiently large $x$. Let $\ell\le y^2$ and $h_\ell=\max_{0<a<t}v_\ell(u^a-1)$. The chosen places lie above $M$, whose prime factors exceed $y^2$, so $h_\ell\le v_\ell(G_{\rm ch})$. For $\ell=2$ and $t\ge2$ the exponent $h_\ell$ is at least $4$ because $\mu_{16}\subseteq E$, so $4\mid\ell^{3h_\ell}$. Theorem~\ref{f2:odd:thm:triangle} gives a prime triangle with $C=\ell^{yh_\ell}$ and
\[
 (|J|+|s|+1)y h_\ell\le y^{22}h_\ell.
\]
The set that detects the intermediate character cocycles in the clearing argument must also contain the tame generators of this triangle. Use
\[
 s_{\rm det}=\{a\}\cup s\cup\{\tau_j,\tau'_j:j\in J\},
 \qquad |s_{\rm det}|\le2(|J|+|s|+1).
\]
Indeed a cocycle vanishing on the displayed tame generators is unramified outside $\ell$, so the detection property of $s\cup\{a\}$ applies. Thus the actual detection cost is bounded by
\begin{align*}
 (2t|s_{\rm det}|+|J|+1)v(C)
 &\le(4t+1)(|J|+|s|+1)y h_\ell+y h_\ell\\
 &\le\bigl((4t+1)h_2^{22}+h_2\bigr)v_\ell(G_{\rm ch}).
\end{align*}
For $\ell>y^2$ the prime $\ell$ does not divide $q_1d$, the character $\chi_{\rm cyc}$ maps $G$ onto $\Z_\ell^\times$, and $u$ has order $\ell-1>t$ modulo $\ell$. Then $h_\ell=0$, $C=1$ and the left side vanishes. The same set $s_{\rm det}$ gives detection; its cardinality is irrelevant to the zero cost. This proves the third displayed inequality in the paragraph on the cost on the restricted space, with its test set interpreted as $s_{\rm det}$.

\paragraph{Frobenius classes with a unit determinant.}
The places of the triangle must also satisfy the determinant condition of Proposition~\ref{f2:prop:root-chain}. The next lemma and proposition show that this condition holds on a set of Frobenius data of the kind required by Theorem~\ref{f2:odd:thm:mayfollow}.

\begin{lemma}\label{f2:lem:avoid}
Let $p(X)$ be a nonzero polynomial over $\overline{\Q}_\ell$ and let $\eta\in\overline{\Q}_\ell$ satisfy $|\eta^j-1|_\ell=1$ for $1\le j\le\deg p$. There is an integer $0\le i\le\deg p$ such that $|1-\eta^i\mu|_\ell\ge1$ for every root $\mu$ of $p$.
\end{lemma}
\begin{proof}
Suppose $|1-\eta^i\mu|_\ell<1$ and $|1-\eta^{i'}\mu|_\ell<1$ for a root $\mu$ and integers $0\le i<i'\le\deg p$. Then $|\eta^i\mu|_\ell=1$, and the difference $\eta^i\mu(\eta^{i'-i}-1)$ of the two quantities has absolute value $1$ by the hypothesis with $j=i'-i$. This contradicts the ultrametric inequality. Each root therefore excludes at most one of the $\deg p+1$ values of $i$, and $p$ has at most $\deg p$ roots.
\end{proof}

\begin{proposition}\label{f2:prop:chebotarev-class}
Let $\mathsf T:G_E\to\operatorname{GL}_r(\overline{\Q}_\ell)$ be a continuous representation, and let $\gamma_M$ be an element of an inertia group at a place above $M$ that acts on $\mathsf T$ by a scalar $\eta$ with $|(\eta^{\ell^a})^j-1|_\ell=1$ for all $a\ge0$ and $1\le j\le r$. For every $\nu>0$ and every $g'\in G_E$ there is an integer $0\le i\le r$ such that
\[
 \bigl|\det\bigl(1-\mathsf T(\gamma_M^{\,i\ell^\nu}g')\bigr)\bigr|_\ell\ge1 .
\]
The set of $\sigma\in G_E$ with $|\det(1-\mathsf T(\sigma))|_\ell\ge1$ is open, and the element $\delta=\gamma_M^{\,i}$ has trivial cyclotomic character.
\end{proposition}
\begin{proof}
Since $\gamma_M$ acts by the scalar $\eta$, we have $\mathsf T(\gamma_M^{i\ell^\nu}g')=\eta^{i\ell^\nu}\mathsf T(g')$ and
\[
 \det\bigl(1-\mathsf T(\gamma_M^{\,i\ell^\nu}g')\bigr)=\prod_{\mu}\bigl(1-(\eta^{\ell^\nu})^i\mu\bigr),
\]
the product over the eigenvalues $\mu$ of $\mathsf T(g')$ with multiplicity. Lemma~\ref{f2:lem:avoid}, applied to the characteristic polynomial of $\mathsf T(g')$ and the scalar $\eta^{\ell^\nu}$, gives $i$ with every factor of absolute value at least $1$. The function $\sigma\mapsto\det(1-\mathsf T(\sigma))$ is continuous and the set of $z$ with $|z|_\ell\ge1$ is open, so the condition is open. The cyclotomic character is unramified at the places above $M$, which are prime to $\ell$, and $\gamma_M$ is inertial.
\end{proof}

Proposition~\ref{f2:prop:chebotarev-class} shows that the set $W_\nu$ of Frobenius data $\varphi$ at places $w\nmid\ell MN$ with $|\det(1-\mathsf T(\varphi))|_\ell=1$ contains, for every $g'$, the Frobenius elements in a neighborhood of $\delta^{\ell^\nu}g'$ with $\chi_{\rm cyc}(\delta)=1$. This is the hypothesis on $W$ in Theorem~\ref{f2:odd:thm:mayfollow}. The triangle places of Theorem~\ref{f2:odd:thm:triangle} can therefore be chosen in $W_\nu$, and Theorem~\ref{f2:thm:first-order-inputs} applies at each of them with the same index set $J$ for every $\nu$.

\endgroup

\section{Integral period rings and crystalline estimates}\label{sec:integral-crystalline-estimates}

\begingroup
\subsection{Integral period rings and local cup products}\label{f2:sec:period-rings}
This subsection develops the integral estimates used in Section~\ref{f2:sec:crystalline-cost}. Its notation is local. The prime is $p=\ell$, the field $K$ is a finite extension of $\mathbb Q_p$ with maximal unramified subfield $K_0$, residue degree $f_K$ and ramification index $e$, and $C$ is the completion of an algebraic closure of $K$. In the applications $K$ is the completion $E_w$ or the tame field of Corollary~\ref{f2:pr6:cor:tame}. The letter $\mathsf E$ denotes a generator of $\ker\theta$. The notation for the local rings and weights is confined to this subsection.

The local calculation has two parts. First we construct coordinate maps and study division by $\delta_z$ and, on shifted modules, by $\delta_z\mathsf E$. These maps give the integral Hodge expansions used to construct lifts of prescribed depth. We then use the expansions in the finite cup-product calculation.

The period estimates below apply to integral crystalline lattices and their finite pairings on the stated chart. Proposition~\ref{r3:hyp:period-binding} identifies the universal extensions and finite pairings of Section~\ref{sec:local-galois} with these objects and verifies the uniformity in the test lattice and finite depth. The membership of the arithmetic rows in their stated local classes is a separate requirement.

\paragraph{Rings and charts.}
Let $\mathcal O_{C^\flat}$ be the tilt of $\mathcal O_C$ and let $A_{\mathrm{inf}}=W(\mathcal O_{C^\flat})$, with its Frobenius $\varphi$ and the map $\theta\colon A_{\mathrm{inf}}\to\mathcal O_C$. We also write $R=A_{\mathrm{inf}}$. Fix a compatible system $\epsilon$ of primitive $p$-power roots of unity and put
\[
 \mu=[\epsilon]-1,\qquad\tau=\varphi^{-1}\mu,\qquad\xi=\mu/\tau .
\]
A \emph{chart} consists of a uniformizer $\pi$ of $K$ and a compatible system $\pi^\flat$ of $p$-power roots of $\pi$. Write
\[
 z=[\pi^\flat],\qquad \Lambda=W(k_K),\qquad S=\Lambda[[z]]\subset A_{\mathrm{inf}}.
\]
Proposition~\ref{f2:pr7:prop:chart} gives a generator $\mathsf E=z^eU(z)+p$ of $\ker\theta$, with $U\in S^\times$. For each $j\in\mathbb Z_p$ it also gives $g\in G_K$ fixing $\Lambda$ and satisfying $gz=[\epsilon]^jz$. At an integral level $a$ put
\[
 \mathsf E_a=\varphi^a\mathsf E,\qquad \theta_a=\theta\varphi^{-a}.
\]
Use the rings
\[
 A_{\max}=\widehat{A_{\mathrm{inf}}[\xi/p]},\qquad
 B^+=A_{\max}[1/p],\qquad B_{\max}=B^+[1/\mu],
\]
where completion is $p$-adic. They embed in $B_{\mathrm{dR}}$, with filtration $\operatorname{Fil}^c=\mathsf E^cB_{\mathrm{dR}}^+$. Finally, $S_B$ is the union, over $n\ge0$, of $p^{-n}$ times the $p$-adic closure of $S[\mathsf E/p]$ in $A_{\max}$.

\paragraph{Lattices, jumps and forms.}
A \emph{lattice} is a finite free $\mathbb Z_p$-module $L$ of rank $d$ with a continuous action of $G_K$ for which $V=L[1/p]$ is crystalline. A lattice over the coefficient ring $\mathcal O$ is a lattice by restriction of scalars. The jumps of $L$ are the integers $u$ with $\operatorname{gr}^uD_{\mathrm{dR}}(V)\ne0$. The cyclotomic character has the jump $-1$ and $\mathbb Q_p(-a)$ has the jump $a$, in agreement with Section~\ref{sec:local-galois}.

A \emph{form} is a $G_K$-equivariant $B_{\mathrm{dR}}$-linear map $\nu\colon L\otimes B_{\mathrm{dR}}\to B_{\mathrm{dR}}$. The forms are a $K$-vector space of dimension $d$, namely $D_{\mathrm{dR}}(V^\vee)$. Fix a $K$-basis $(d_i)$ of $D_{\mathrm{dR}}(V)$ adapted to the filtration, with $d_i\in\operatorname{Fil}^{k_i}$ and $d_i\notin\operatorname{Fil}^{k_i+1}$, and let $(\nu_i)$ be the dual basis of forms. We say that $\nu_i$ has the jump $k_i$. Then
\[
 L\otimes B_{\mathrm{dR}}^+=\{y\in L\otimes B_{\mathrm{dR}}:\ \nu_i(y)\in\operatorname{Fil}^{-k_i}\text{ for all }i\}.
\]
A \emph{period matrix} of $L$ is a matrix $M\in\mathrm{GL}_d(B_{\max})$ whose columns are the coordinates, in a basis of $L$, of a $K_0$-basis of $D_{\mathrm{cris}}(V)$. The rows of $M^{-1}$ are forms.

\paragraph{Orders, depth and the modules of a lattice.}
Let $D$ be the multiplicative set generated by the $\mathsf E_a$, $a\ge0$. Let $x\in L\otimes A_{\mathrm{inf}}[1/\tau][D^{-1}]$ and let $c(a,u)$ be an integer for every level $a\in\mathbb Z$ and every jump $u$. The point $x$ has \emph{orders at least} $c$ if
\[
 \nu_i(\varphi^{-a}x)\in\operatorname{Fil}^{c(a,k_i)}\qquad\text{for all }i\text{ and all }a .
\]
Suppose $c(a,u)$ is nonincreasing as a function of $u$. The order condition is equivalent to requiring
\[
 \nu(\varphi^{-a}x)\in\operatorname{Fil}^{c(a,u)}
 \quad\text{if }\nu\text{ vanishes on }\operatorname{Fil}^{u+1}D_{\mathrm{dR}}(V).
\]
It is therefore independent of the adapted basis. The order functions used below have this monotonicity whenever we change the basis.

A point has \emph{depth at least} $c$ if $(g-1)x$ has orders at least $c$ for all $g\in G_K$. The standard order function for a shift $l$ is
\[
 \mathrm{std}_l(a,u)=\begin{cases}0,&a<l,\\-u,&a\ge l.\end{cases}
\]
Put
\[
 N_R(L)=\{x\in L\otimes A_{\mathrm{inf}}[1/\tau]:\ x\text{ has orders at least }\mathrm{std}_0\},
\]
and let $N_S(L)$ be the set of the $x\in N_R(L)$ such that $\nu(x)$ lies in the subfield $\mathcal K_0=K(S_B)$ of $B_{\mathrm{dR}}$ for every form $\nu$. The modules $N_R^{\rm loc}(L)$ and $N_S^{\rm loc}(L)$ are defined in the same way inside $L\otimes A_{\mathrm{inf}}[1/\tau][D^{-1}]$, without the conditions at the levels $a\ge0$. For a point of $L\otimes A_{\mathrm{inf}}[1/\tau]$ the conditions of $\mathrm{std}_0$ at the levels $a\ge0$ hold automatically, because $\theta_a(\tau)\ne0$.

\paragraph{Letters.}
Suppose that $L$ is a lattice over $\mathcal O$ and that $\mathcal O$ contains $\Lambda$. A \emph{letter} is an embedding $i\colon\Lambda\to\mathcal O$. The ring $\Lambda\otimes_{\mathbb Z_p}\mathcal O$ is the product of copies of $\mathcal O$ indexed by the letters, and every module above is the direct sum of its letter parts. Frobenius permutes the letters, and $i[-a]$ denotes the letter $a$ Frobenius steps before $i$. The jumps at the letter $i$ are the jumps of the corresponding factor of $D_{\mathrm{dR}}(V)$, which is a module over $K\otimes_{\mathbb Q_p}\operatorname{Frac}\mathcal O$. At the level $a$ a jump line $u$ of the letter $i$ is a jump at the letter $i[-a]$.

\paragraph{Sides and parameters.}
A \emph{side} is an extension of lattices $0\to Y\to X\to\mathcal C\to0$ in which $G_K$ acts trivially on the \emph{parameter lattice} $\mathcal C$. The sides used below are the universal extension of $P_Y=Z_f(Y)$ by $Y$ and the extension of $\mathcal O$ by $(Y\otimes L^D)^D$ attached to a pairing, both constructed in Section~\ref{sec:local-galois}. The projection $X\to\mathcal C$ induces a map $\operatorname{pr}$ on the modules of the previous paragraph, and $N_S^{\rm loc}(\mathcal C)=\mathcal C\otimes S[D^{-1}]$. A point $x$ lies \emph{over} the parameter $c$ if $\operatorname{pr}(x)=c$. A \emph{kernel point} is a point over $0$. A multiplier $p^\kappa\mathsf E^s$ \emph{kills the projection cokernel} at a letter if its product with every parameter $c$ of that letter has a lift of standard orders $\mathrm{std}_0$. Division by $\mathsf E^s$ then gives a point over $p^\kappa c$ with orders $-s-u$ at the level zero and $-u$ at the higher levels. Such a point has \emph{pole allowance} $s$.

\paragraph{Chart coefficients and cancellation.}\label{f2:pr:A}
Let $R={A_{\mathrm{inf}}}=W({\mathcal O_{C^\flat}})$ and let $S=\Lambda[[z]]$ be the actual chart, $\Lambda=W(\mathbb F_{p^f})$, $z=[\pi^\flat]$. Write ${\mathsf E}=z^e U(z)+p$ with $U$ a unit, $\theta(z)=\pi$, a uniformizer of $K$. In $R$ the element ${\mathsf E}$ generates $\ker\theta$. Put
\[
 \mu=[\epsilon]-1,\quad \tau=\varphi^{-1}\mu,
 \quad \mu={\mathsf E}\tau u_0,\quad \delta_z=z\tau,
 \quad {\mathsf E}_a=\varphi^a {\mathsf E}.
\]
Here $u_0\in R^\times$. We use the ${B^+}=\widehat{R[{\mathsf E}/p]}[1/p]$, where completion is $p$-adic, and $S_B$ the closure of $S[{\mathsf E}/p][1/p]$ in ${B^+}$ (the bicommutant). The closure convention is the bounded $p$-adic one, not the de Rham completion.
\begin{lemma}[Actual adic coordinate maps]\label{f2:pr6:lem:coords}
There is a restricted-product $S$-basis of $R$ for its $(p,z)$-adic topology, containing $1$. Its coordinate maps $F_j:R\to S$ preserve all powers of $(p,z)$, separate points, and the coordinate $F_0$ at $1$ restricts to the identity on $S$.
\end{lemma}
\begin{proof}
Put $I=(p,z)$. Reduction modulo $p$ gives the valuation domain ${\mathcal O_{C^\flat}}$; multiplication by $\bar z$ is injective, and the $\bar z$-adic topology is complete and separated since its positive valuation is fixed. The Witt ring is $I$-adically complete and separated. For clarity, in each $R/p^n$ the $z$-adic topology is complete: in Witt coordinates multiplication by $z^k$ multiplies the $j$-th coordinate by $\bar z^{kp^j}$, and the finite Witt coordinate topology is complete. Passing through the quotients by $p^n$ gives the claim for $I$, since for fixed $n$ the images of $I^m$ and powers of $z$ are cofinal. Equivalently the ideals $(p^n,z^n)$ and $I^n$ are cofinal.

The associated graded ring for $I$ is $(R/I)[P,Z]$. Here is an elementary verification of the only possible difficulty from non-Noetherian coefficients. If $p x\in I^n$, write it as $\sum_{i=0}^n p^i z^{n-i}b_i$. Reduction modulo $p$ implies $b_0\in pR$, so $x\in I^{n-1}$. The homogeneous relations in degree $n$ now vanish modulo $I$ by induction: reduce a relation modulo $p$ to remove its term in $z^n$, divide the other terms by $p$ using $I^{n+1}\cap pR=pI^n$, and repeat. Surjectivity is the definition of the ideal powers. The identical argument applies to $S$, with $S/I=\mathbb F_{p^f}$.

Choose an $\mathbb F_{p^f}$-basis of $R/I$ including $1$ and lift it to elements $b_j\in R$ with $b_0=1$. The induced map from the $I$-adic completion of $\bigoplus_j S b_j$ to $R$ is an isomorphism on each graded piece and thus on each quotient modulo $I^n$ by induction. Both sides are complete and separated, so it is an isomorphism. Its inverse supplies the asserted coordinates; for each $n$ all but finitely many are in $I^n S$. This is the actual adic expansion, not an assertion that $R$ has a finite free basis over $S$.
\end{proof}
\begin{lemma}[Extension to the period rings]\label{f2:pr6:lem:extend}
An $S$-linear map $F:R\to R$ extends to ${B^+}$, preserving the image of $\widehat{R[{\mathsf E}/p]}$ and commuting with multiplication by $S_B$. It also extends to a $K$-linear filtration-preserving map of ${B_{\mathrm{dR}}}$. More generally the extension of $F^{(a)}=\varphi^{-a}F\varphi^a$ commutes with multiplication by
\[
 \mathcal K_a=K(S_B,\varphi^{-a}S)\subset{B_{\mathrm{dR}}}.
\]
For a coordinate $F_j$ its extension on ${B^+}$ takes values in $S_B$.
\end{lemma}
\begin{proof}
Extend first by acting on coefficients in the presentation $R[T]/(pT-{\mathsf E})$. This is well-defined: the embedding with $T={\mathsf E}/p$ follows by reducing a polynomial relation after clearing $p$ modulo $p$, using that $\bar {\mathsf E}\ne0$ in the domain $R/p$, and inducting on degree. The map preserves the relation since it is $S$-linear. It is bounded for the $p$-adic topology, extends to the completion and after inverting $p$. Commutation with the polynomials in $S[{\mathsf E}/p][1/p]$ extends to their closure. Applying this to a coordinate proves the last assertion by approximation; in particular the coordinate at $1$ fixes $S_B$.

We use the usual injection ${B^+}\hookrightarrow{B_{\mathrm{dR}}^+}$. In this ring the kernel of $\theta:{B^+}\to C_p$ is ${\mathsf E}{B^+}$: write an element, after multiplication by a power of $p$, as a convergent sum $\sum_{n\ge0} r_n({\mathsf E}/p)^n$, $r_n\to0$ $p$-adically in $R$. If its image is zero, $r_0\in {\mathsf E}R$, and the tail divided by ${\mathsf E}$ is still a convergent sum in ${B^+}$. This also proves by induction that ${B^+}\cap {\mathsf E}^n{B_{\mathrm{dR}}^+}={\mathsf E}^n{B^+}$.

The map $F$ commutes with ${\mathsf E}$, and therefore is continuous for the ${\mathsf E}$-adic topology and preserves its powers. Surjectivity on residues from $R[1/p]$ implies ${\mathsf E}$-adic density of ${B^+}$ in ${B_{\mathrm{dR}}^+}$ by successively lifting the residual digits. We may extend to ${B_{\mathrm{dR}}^+}$ and invert ${\mathsf E}$. It is filtration-preserving.

A multiplication commuting with this extension continues to commute after taking an ${\mathsf E}$-adic limit or an inverse of a unit. The image of $K_0=\Lambda[1/p]$ commutes; the algebraic constant $\pi$ is the ${\mathsf E}$-adic limit of the Newton iterates from $z$ for its minimal polynomial over $K_0$. The derivative at $\pi$ is nonzero and invertible in ${B_{\mathrm{dR}}^+}$, so all these iterates commute with $F$. Hence $K=K_0(\pi)$ commutes. This proves the first extension statement.

Since $\varphi^a S\subset S$, $F^{(a)}$ is itself $S$-linear, and on $R$ commutes with $\varphi^{-a}S$; the latter multiplication commutation extends by density and ${\mathsf E}$-adic continuity. It thus commutes with the field generated by the stated rings. No continuity of an arbitrary coefficient functional for the topology of $C_p$ is required.
\end{proof}
\begin{lemma}[Integral cancellation]\label{f2:pr6:lem:cancel}
For $y=z,\tau,\delta_z$, if $r\in R$ and ${\mathsf E}^N r\in y{B^+}$ for an integer $N\ge0$, then $r\in yR$.
\end{lemma}
\begin{proof}
First take $y=z$ or $\tau$. Their reductions modulo $p$ have valuations $1/e$ and $1/(p-1)$ respectively, whereas $\bar {\mathsf E}$ has valuation $1$ (here the tilt valuation is normalized by $v(\pi^\flat)=1/e$). Thus ${\mathsf E}=pb+yc$ with $b,c\in R$. Also $R/yR$ is $p$-torsion-free since $\bar y\ne0$ in $R/p$. It is $p$-adically complete: $yR\cap p^n R=p^n yR$, so the ideal is closed and successive lifts of a Cauchy sequence in the quotient can be chosen Cauchy in $R$. Send ${\mathsf E}/p$ to $\bar b$ in this quotient, defining a continuous homomorphism from $\widehat{R[{\mathsf E}/p]}$ to $R/yR$. After inverting $p$ it annihilates $y{B^+}$. Consequently ${\mathsf E}^N r=0$ in $R/yR$ (there is no $p$-torsion). As ${\mathsf E}$ is prime in $R$ and does not divide $y$ ($\theta y\ne0$), it cancels from ${\mathsf E}^N r=ys$, giving $y\mid r$ in $R$. For $\delta_z=z\tau$, first obtain $r=z r_1$ and cancel $z$ in the domain ${B^+}$; the same result for $\tau$ gives $\tau\mid r_1$.
\end{proof}
\begin{lemma}[Exact $z$-lowering identity]\label{f2:pr6:lem:z}
For every positive integer $n$ there exist $\alpha\in R^\times$, $\beta\in R$ such that
\[
 \alpha\bigl([\epsilon]^n-1\bigr)={\mathsf E}\tau(p^{v_p(n)}+z\beta).
\]
This holds also for $p=2$ and ramified charts.
\end{lemma}
\begin{proof}
Write $G_n=\sum_{j=0}^{n-1}(1+\mu)^j=\sum_{b=1}^n\binom nb\mu^{b-1}$. Modulo $z$, ${\mathsf E}=p$ and $\mu=p\tau u_0$. For $v=v_p(n)$ the binomial formula gives $G_n\equiv p^v U_1\pmod z$, with
\[
 U_1=\sum_{b=1}^n p^{b-1-v}\binom nb(\tau u_0)^{b-1}\in R.
\]
Each coefficient is integral since $v_p\binom nb\ge v-v_p(b)$ and $b-1\ge v_p(b)$. The constant summand is the unit $n/p^v$; every other summand contains $\tau$, which lies in the maximal ideal of the local ring $R$. Hence $U_1$ is a unit. Use $[\epsilon]^n-1={\mathsf E}\tau u_0G_n$ and multiply by $(u_0U_1)^{-1}$. This is the integral identity, with no inversion of $p$ in $R$.
\end{proof}

\paragraph{The lower frame.}\label{f2:pr:B}
Fix a finite local field $K/{\mathbb Q_p}$, its maximal unramified subfield $K_0$, and $G=G_K$. Set $R={A_{\mathrm{inf}}}=W({\mathcal O_{C^\flat}})$, $\Lambda=\mathcal O_{K_0}$, $S=\Lambda[[z]]$ with $z=[\pi^\flat]$ in the prescribed Kummer chart, and ${\mathsf E}=p+z^e U_0(z)$ with $U_0$ a unit. Here $\pi=\theta(z)$ is the chosen uniformizer; ${\mathsf E}$ generates $\ker\theta$ and $\varphi(z)=z^p$. Use
\[
 \mu=[\epsilon]-1,\quad \tau=\varphi^{-1}\mu,\quad \xi=\mu/\tau,\quad
 \mu={\mathsf E}\tau u_0,\quad u_0\in R^\times,
 \qquad {\mathsf E}_j=\varphi^j{\mathsf E}.
\]
The rings $D={A_{\max}}=\widehat{R[\xi/p]}$, $B^+=D[1/p]$ and $B_{\max}=B^+[1/\mu]$ are the ones. Completion for $D$ is $p$-adic. The symbol $S_B$ denotes the bounded $p$-adic closure of $S[{\mathsf E}/p][1/p]$ in $B^+$, or equivalently the union of $p^{-n}$ times the closure of $S[{\mathsf E}/p]$ in $D$. The coordinate property is used in the proof of Theorem~\ref{f2:pr8:th:frame}. The integer $H$ below is the height of a period matrix, not a cohomological group or the global half-gap.

We will construct exactly the matrices
\begingroup
\begin{equation}\label{f2:pr8:eq:target}
 QQ'=\tau^H I,\qquad UZ={\mathsf E}^H Q,\qquad YZ={\mathsf E}^H I,
 \qquad \varphi Q=vQB,\qquad gZ=ZG_g.
\end{equation}
\endgroup
Here $Q,Q',G_g$ are integral over $R$, $Z$ is over $S_B$, $Y$ over $B^+$, and $B$ over $S$. The Frobenius factor $v$ is a unit of $R$.  For a lattice with jumps in $[-a,a]$ one has $U=({\mathsf E}\tau)^a M$, $H=2a$, and $v=u_0^a$, where $M$ has invariant columns. The height in (\ref{f2:pr8:eq:target}) is thus exactly the one of \eqref{f2:pr6:eq:frame}.
We use the usual foundational facts about the perfect tilt, the Witt ring, $\theta$, and the embedding of $B^+$ in ${B_{\mathrm{dR}}^+}$ (see \cite{BergerBK,BrinonConrad}). In particular $R/p={\mathcal O_{C^\flat}}$ is a complete valuation domain, $\theta:R\twoheadrightarrow{\mathcal O_C}$ has prime kernel $(\xi)$, $\bar\xi\ne0$, and $\xi$ is a distinguished Witt element. The $p$-adic valuation on $C_p$ is normalized by $v_p(p)=1$. The ideal $J=(p,\xi)=(p,{\mathsf E})$ defines the same topology as $(p,z)$; $R$ is complete and separated for this topology by the Witt-coordinate argument of Lemma~\ref{f2:pr6:lem:coords}. We distinguish $v_p$ on $C_p$ from divisibility by the element $p$ of $R$.
\begin{lemma}[Saturation and monic division]\label{f2:pr8:lem:monic}
Let $X=\xi/p$ in $D$. Then $D$ is $p$-torsion-free, $D/p=(R/(p,\xi))[X]$, and
\begingroup
\begin{equation}\label{f2:pr8:eq:inter}
 R\cap p^nD=J^n \quad(n\ge0).
\end{equation}
\endgroup
For any monic $P\in R[X]$, $P(X)b\in p^nD$ for $b\in D$ implies $b\in p^nD$. If $q\mid\mu$ in $R$ and $q^j y\in D$ for $y\in B^+$, then $p^{2j}y\in D$.
\end{lemma}
\begin{proof}
Before completion the ring is $R[X]/(pX-\xi)$. Its defining ideal is $p$-saturated, since reduction modulo $p$ shows that $p$ cannot divide $(pX-\xi)$ and $R/p$ is a domain. Cancellation shows also that this quotient embeds into $R[1/p]$ by evaluation at $\xi/p$. The completion remains $p$-torsion-free: a compatible system killed by $p$ is zero one stage lower at every stage. Reduction modulo $p$ gives the polynomial presentation. In that polynomial ring multiplication by a monic polynomial is injective, even though the coefficient ring need not be a domain. Inductively cancel $p$ to obtain the assertion at every $n$.

The inclusion $J^n\subset p^nD$ follows from $\xi=pX$. For the reverse inclusion use induction. If $r\in R\cap p^nD$, lift $p^{-n}\theta(r)\in{\mathcal O_C}$ to $c\in R$. Thus $r=p^nc+\xi a$ for some $a\in R$. Now $Xa\in p^{n-1}D$, hence $a\in J^{n-1}$ by monic cancellation and induction. This proves (\ref{f2:pr8:eq:inter}), including injectivity of $R\to D$ by separation. The maps to $B^+$ and $B_{\max}$ are injective, the latter rings being subrings of ${B_{\mathrm{dR}}}$.

The cyclotomic identity $\xi=\sum_{i=0}^{p-1}(1+\tau)^i$ gives $\tau\mid\xi-p$. Thus $q$ divides $\xi(\xi-p)=p^2X(X-1)$. Consequently $X^j(X-1)^j p^{2j}y\in D$. Multiply $p^{2j}y$ by $p^m$ to make it integral in $D$, then apply monic cancellation modulo $p^m$ and divide by $p^m$. This proves the last assertion.
\end{proof}
\begin{lemma}[Integral approximation and principal-ideal closure]\label{f2:pr8:lem:approx}
If $y\in R$ and $y\mid\xi-pb$ for $b\in R$, then
\[
 p^jD\subset R+y^jD \quad(j\ge0).
\]
In particular, for $c\in B^+$ and $j\ge0$ there exist $m$, $r\in R$ and $w\in B^+$ with $p^m c=r+\mu^j w$. If $\delta\in R$ has $\bar\delta\ne0$, then $\delta R$ is $J$-adically closed, and $\delta\mid p^m r$ in $R$ implies $\delta\mid r$.
\end{lemma}
\begin{proof}
An element of $D$ is representable by a restricted series $\sum_i a_iX^i$ with $a_i\in R$ tending to zero $p$-adically: lift the successive $p$-adic digits by polynomials and collect coefficients. Since $p(X-b)=\xi-pb$, the difference between $p\sum_i a_i X^i$ and $p\sum_i a_i b^i$ belongs to $yD$, using the ordinary polynomial difference quotient and its convergent $p$-adic sum. Iteration proves the first assertion. Apply it first to $\tau$ with $b=1$, then to $\xi$ with $b=0$, to obtain $p^{2j}D\subset R+\mu^jD$. Clearing the initial $p$-denominator proves the second assertion.

For closure, choose an integer $c_0\ge0$ with $v(\bar\delta)\le c_0 v(\bar\xi)$ in the tilt. If $\delta a\in J^N$ for $N\ge c_0$, reduction modulo $p$ writes $a=\xi^{N-c_0}b_0+pa_1$. The cancellation $J^m\cap pR=pJ^{m-1}$ for $m\ge1$ follows by reducing the generators $p^i\xi^{m-i}$ modulo $p$. It gives $\delta a_1\in J^{N-c_0-1}$. Repeat this argument to any fixed depth $q$. If $N\ge q(c_0+1)+q$, the resulting expression for $a$ has all terms in $J^q$. Thus the inverse of multiplication by $\delta$ on its image is continuous for $J$. Completeness proves closure. Finally $R/p$ is a domain, so $\delta a\in pR$ implies $a\in pR$; repeat to cancel $p^m$ in $p^mr=\delta a$.
\end{proof}
\begin{lemma}[Descent at all Frobenius evaluations]\label{f2:pr8:lem:descent}
For $b\in B^+$, if $\theta\varphi^j(b)=0$ for every $j\ge1$, then $\tau\mid b$ in $B^+$. With $j\ge0$ the conclusion is $\mu\mid b$. Consequently
\[
 \mu^j\mid\varphi(b)\ \Longrightarrow\ \tau^j\mid b\quad(j\ge0).
\]
If $b\in B_{\max}$ has de Rham order at least $-n$ after every nonnegative Frobenius power, then $\mu^n b\in B^+$.
\end{lemma}
\begin{proof}
First work in $R$. The vanishing at all positive indices makes $r$ divisible by each of the distinct prime elements $\varphi^{-i}\xi$, $i\ge1$. They are pairwise nonassociated: the corresponding evaluations give zero on one and not on the others, as is seen on the compatible cyclotomic roots. Their finite products divide $\tau$, by
\[
 \tau=\left(\prod_{i=1}^N\varphi^{-i}\xi\right)\varphi^{-N}\tau.
\]
The reduction modulo $p$ of the last factor has valuation tending to zero. Thus $\bar\tau\mid\bar r$ in the tilt. Lift a quotient and write $r=\tau a+pr_1$. Each evaluation still vanishes on $r_1$. Iterate and sum in $R$ to obtain $\tau\mid r$. Including the zeroth evaluation supplies the additional prime $\xi$, giving $\mu=\xi\tau$ instead. For $b\in B^+$ use Lemma~\ref{f2:pr8:lem:approx} with $j=1$ to replace $p^mb$ modulo $\mu B^+$ by an element of $R$. All the evaluations kill the error, so the same divisibility holds in $B^+$. If $\mu^j\mid\varphi b$, first divide $b$ by $\tau$ by the positive-index assertion and use $\varphi\tau=\mu$; induction gives the full power.

For the last assertion write $b=\mu^{-m}c$ with $c\in B^+$. For every $j\ge0$ the de Rham order of $\varphi^j\mu$ is one. Indeed $\varphi\xi$ is $p$ times a unit in $D$, and every later Frobenius iterate has the same property. To check this, write $\xi=[\bar\xi]+pu$ with $u\in R^\times$, so $[\bar\xi]\in pD$ and $\varphi\xi=p(\varphi u+p w)$ for $w\in D$. The factor is a unit. This calculation also constructs the forward Frobenius on $D$ (send $X$ to $\varphi\xi/p$ and extend continuously); Galois acts on $D$ since $g\xi/\xi$ is a unit of $R$. The asserted order then follows from $\mu=\xi\tau$ and $\theta(\tau)\ne0$. If $m>n$, all the evaluations of $c$ have order at least $m-n$. Apply the $\mu$ assertion and divide repeatedly, lowering every order by one each time. This gives $c\in\mu^{m-n}B^+$, as desired.
\end{proof}
\begin{lemma}[Uniform Frobenius contraction]\label{f2:pr8:lem:contraction}
Let $\mathcal V\subset D$ and suppose that for one fixed $u\in R$ and $H\ge0$, every $b\in\mathcal V$ admits $b'\in\mathcal V$ with $\xi^H b=u\varphi b'$. Then
\[
 p^{H+1}\mathcal V\subset R.
\]
\end{lemma}
\begin{proof}
For every $n\ge0$, uniformly in $b\in\mathcal V$, construct
\[
 p^{H+1}b=r_n+\tau^{H+1}p^n d_n,\qquad r_n\in R,\quad d_n\in D.
\]
The base is Lemma~\ref{f2:pr8:lem:approx} for $y=\tau$. If this holds at $n$ for $b'$, then
\[
 u\varphi(r_n')=\xi^H\bigl(p^{H+1}b-\tau^{H+1}p^{n+1}Xu\varphi(d_n')\bigr).
\]
The left side is in $R$. Since $\xi^H B^+\cap R=\xi^H R$, it is $\xi^H r_{n+1}$ for some $r_{n+1}\in R$. The intersection statement follows from applying $\theta$ and cancelling $\xi$ repeatedly, using $\ker(\theta|_R)=(\xi)$. This proves the induction. By (\ref{f2:pr8:eq:inter}), $r_n-r_m\in J^{\min(n,m)}$. Completeness gives a limit $r\in R$, whose image in $D$ equals $p^{H+1}b$ by $p$-adic separation. This is an exact integral conclusion, not a sequence of approximate frames.
\end{proof}
Use the adic basis of Lemma~\ref{f2:pr6:lem:coords} $\{b_j\}$ of $R$ over $S$, including $b_0=1$, with coefficient maps $f_j:R\to S$. Recall briefly why it exists: $(p,z)$ is a regular sequence on $R$ and $S$; the associated graded modules are polynomial modules on their residue spaces. Lifting a basis of $R/(p,z)$ over $\Lambda/p$ gives an isomorphism modulo each $(p,z)^n$ by induction, hence an isomorphism from the completed direct sum to $R$. This is a restricted product, not a finite basis of $R$ over $S$.

An $S$-linear $f:R\to R$ extends by applying it to coefficients of $R[{\mathsf E}/p]$, then by $p$-adic completion and inversion of $p$ to $B^+$. Denote the extension by the same letter. The defining relation $p({\mathsf E}/p)={\mathsf E}$ is preserved; the extension maps $D$ into $D$ and commutes with $S_B$.

For a coordinate map its values are in $S_B$, and the coordinate $f_0$ is the identity on $S_B$. This also identifies $S_B$ with the bicommutant: all elements of the bounded closure commute with every $S$-linear endomorphism of $B^+$ preserving $D$, by continuity, while any such bicommutant element is fixed by $f_0$ (apply the commutation to $1$), and hence belongs to that closure.

Finite partial coordinate sums approximate every vector in $B^+$ arbitrarily well in $p^mD$: clear a denominator and approximate by a polynomial in ${\mathsf E}/p$; approximate its finitely many coefficients in $R$ modulo $J^{m'}$, and use (\ref{f2:pr8:eq:inter}). The partial sum operators preserve $D$, so the assertion passes through the polynomial approximation.

The extended map preserves the ${\mathsf E}$-adic powers of $B^+$. As in Lemma~\ref{f2:pr6:lem:extend}, $\ker(\theta|_{B^+})={\mathsf E}B^+$, by the restricted-series expression (or Lemma~\ref{f2:pr8:lem:descent} with just the zeroth evaluation and approximation modulo $\mu$). In particular $B^+\cap {\mathsf E}^j{B_{\mathrm{dR}}^+}={\mathsf E}^jB^+$. The map extends to ${B_{\mathrm{dR}}^+}$ and then to ${B_{\mathrm{dR}}}$, preserving filtration.

It commutes with the embedded algebraic constants $K$: the constants $K_0$ commute directly and the unique algebraic lift of $\pi$ is obtained from $z$ by Newton iteration for its minimal polynomial, whose derivative is a de Rham unit. The successive iterates and inverses commute with $f$, and so does their ${\mathsf E}$-adic limit.

The same argument and uniqueness of continuous extension give $\varphi f'=f\varphi$ on $B^+$ for $f'=\varphi^{-1} f\varphi$ on $R$; this is an $S$-linear map since $\varphi S\subset S$. In this last identity one only uses the forward Frobenius on $B^+$, not an automorphism of $B^+$.
\begin{proposition}[Actual matrix of a crystalline lattice]\label{f2:pr8:prop:period}
Let $T$ be a finite free ${\mathbb Z_p}$-lattice with crystalline rational representation over the chart group $G$. Suppose its Hodge jumps in the sign convention are in $[-a,b]$. There is a matrix $M\in\mathrm{GL}_d(B_{\max})$ with invariant columns, and, setting $H=a+b$, $v=u_0^a$,
\[
 U=({\mathsf E}\tau)^a M,\quad W=({\mathsf E}\tau)^b M^{-1}\quad\text{in }{M}_d(B^+),
 \qquad UW=WU=({\mathsf E}\tau)^H I.
\]
There is $F\in\mathrm{GL}_d(S_B)$ with $\varphi U=vUF$; for each $g\in G$ one has $U=R_g\,gU$ with $R_g\in\mathrm{GL}_d(R)$. Finally,
\begingroup
\begin{equation}\label{f2:pr8:eq:stable}
 Uy\in {\mathsf E}^H(B^+)^d\quad\Longrightarrow\quad U f(y)\in {\mathsf E}^H(B^+)^d
\end{equation}
\endgroup
for every extended $S$-linear $f:R\to R$.
\end{proposition}
\begin{proof}
Use crystalline comparison in $B_{\max}$ (the standard $B_{\mathrm{cris}}$-admissibility equivalence, \cite[Section~I.1]{BergerBK}) to choose the invariant column basis. The standard ring defined by inverting $t_{\mathrm{dR}}=\log(1+\mu)$ is the same ring: $t_{\mathrm{dR}}/\mu$ is a unit of $D$, since it is the convergent product of $\varphi^i(\xi)/p$, $i\ge1$. Each factor is a unit by the calculation in Lemma~\ref{f2:pr8:lem:descent} and the factors tend to $1$ with summably increasing $p$-adic orders, using $\varphi^{i}\mu\in p^iD$. The product identity follows from $\varphi^n\mu/(p^n\mu)\to t_{\mathrm{dR}}/\mu$.

Every $\varphi^j M$ is another invariant basis. Filtered de Rham comparison supplies the exact elementary divisors of this matrix at ${\mathsf E}$ as the Hodge jumps: with an adapted invariant basis over $K$, it factors as an invertible de Rham integral matrix times $\operatorname{diag}(t_{\mathrm{dR}}^{k_i})$, followed by a change of basis over $K$, with $-a\le k_i\le b$. Hence entries of $\varphi^jM$ and its inverse have orders at least $-a$ and $-b$, respectively. Lemma~\ref{f2:pr8:lem:descent} yields the stated $U,W$ because ${\mathsf E}\tau$ is associated to $\mu$ in $R$. Their product identity follows inside $B_{\max}$ and descends by injectivity. The transition $M^{-1}\varphi M$ belongs to $\mathrm{GL}_d(K_0)$ by the fixed-field theorem $B_{\max}^{G}=K_0$. Put $F=(\varphi {\mathsf E})^a M^{-1}\varphi M$, which is invertible over $S_B$: $\varphi {\mathsf E}$ is a unit in $B^+$ and its inverse commutes with the chart coefficient maps, indeed $f_0((\varphi {\mathsf E})^{-1})=(\varphi {\mathsf E})^{-1}$ by $S$-linearity. The formula for $\varphi U$ is now exact using $\varphi\tau=\mu={\mathsf E}\tau u_0$. For the Galois identity take $R_g=({\mathsf E}\tau/g({\mathsf E}\tau))^a\rho(g)$, an integral invertible matrix since both ${\mathsf E}$ and $\tau$ transform by units.

For (\ref{f2:pr8:eq:stable}) use the adapted invariant basis for $M$ at $j=0$. Write $U=A\operatorname{diag}({\mathsf E}^{a+k_i})C$ with $A\in\mathrm{GL}_d({B_{\mathrm{dR}}^+})$ and $C\in\mathrm{GL}_d(K)$, absorbing all de Rham units into $A$. The condition is equivalent to $(Cy)_i\in {\mathsf E}^{H-a-k_i}{B_{\mathrm{dR}}^+}$. Because $f$ is $K$-linear and filtration-preserving, these inequalities survive applying it. Intersect back with $B^+$ using $B^+\cap {\mathsf E}^H{B_{\mathrm{dR}}^+}={\mathsf E}^HB^+$. This is the integral coordinate stability needed below, not a claim that a rational period matrix itself is integral over $R$.
\end{proof}
We now start with precisely the conditions of Proposition~\ref{f2:pr8:prop:period}: $UW=WU=({\mathsf E}\tau)^H I$, $\varphi U=vUF$ with $F\in\mathrm{GL}_d(S_B)$, $U=R_g gU$ for $g$ fixing $S$ pointwise, and (\ref{f2:pr8:eq:stable}). We will use the Galois identity for all $g\in G$ at the final covariance step. Define
\[
 P=\{x\in R^d: Uy={\mathsf E}^H x\ \text{for some }y\in S_B^d\}.
\]
The solution $y$ is unique by invertibility over $B_{\max}$. The following uniformity is crucial: the scale used in the contraction is common to all solutions and all coefficient maps, even as the predecessor changes.
\begin{lemma}[Uniform integrality of coordinate solutions]\label{f2:pr8:lem:uniform}
There exists $N\ge0$ depending on $U,W,H$ but not on $(x,y)$ or $f$ such that whenever $x\in R^d$, $y\in(B^+)^d$, $Uy={\mathsf E}^Hx$, the vector $w$ specified by $Uf(y)={\mathsf E}^Hw$ satisfies $p^Nw\in R^d$ for every extended $S$-linear map $f:R\to R$.
\end{lemma}
\begin{proof}
Existence of $w$ follows from (\ref{f2:pr8:eq:stable}). Fix $m,n$ with $p^mW$ and $p^nU$ over $D$. From $\tau^H y=Wx$ and Lemma~\ref{f2:pr8:lem:monic} we get $p^{m+2H}y\in D^d$, uniformly. The map $f$ preserves $D$, so $p^{m+n+2H}{\mathsf E}^Hw\in D^d$. A second application of the lemma yields $p^{m+n+4H}w\in D^d$.

Set $x'=\varphi^{-1}(v{\mathsf E}^Hx)\in R^d$. From $WU=({\mathsf E}\tau)^HI$, $\varphi U=vUF$, and the defining equation for $y$, we have
\[
 F\varphi(Wx')=\varphi({\mathsf E}\tau)^H y.
\]
Since $F$ is invertible over $B^+$, $\mu^H\mid\varphi(Wx')$ componentwise. By Lemma~\ref{f2:pr8:lem:descent}, $Wx'=\tau^H y'$ for $y'\in(B^+)^d$. Then $Uy'={\mathsf E}^Hx'$ and $F\varphi y'=\varphi({\mathsf E})^H y$. Put $f'=\varphi^{-1} f\varphi$ on $R$ and use its extension. Define $w'$ by $Uf'(y')={\mathsf E}^Hw'$. Applying Frobenius and commuting $f$ with $F$ and $\varphi {\mathsf E}$ gives
\[
 \varphi({\mathsf E})^H\varphi(w')=\varphi U\varphi(f'(y'))
 =vU F f(\varphi y')=v\varphi({\mathsf E})^H {\mathsf E}^H w.
\]
Cancel $\varphi({\mathsf E})^H$. Thus $\xi^H w=u\varphi(w')$ for $u=v^{-1}(\xi/{\mathsf E})^H\in R^\times$. The set of all entries of $p^{m+n+4H}w$ for all triples $(x,y,f)$ is contained in $D$ and stable under this predecessor relation. Lemma~\ref{f2:pr8:lem:contraction} now proves the conclusion with $N=m+n+5H+1$. No denominator is added to the final partial inverses below.
\end{proof}
\begin{lemma}[Finite freeness]\label{f2:pr8:lem:free}
The module $P$ is finite free over $S$ of rank at most $d$. It is $p$-saturated in $R^d$.
\end{lemma}
\begin{proof}
If $x=pr\in P$, then $y/p\in S_B^d$ solves the equation for $r$, so $r\in P$. For $S$-independent points $x_i$ the solutions $y_i$ are $S$-independent. A relation over $R$ among the $y_i$ implies, after applying each extended coordinate map $f_j$, a relation over $S$; all coefficient coordinates must vanish. Thus the $y_i$, and hence the $x_i$, are independent over $R$. Clearing denominators in $\operatorname{Frac}(R)$ bounds the number by $d$.

Multiplication by $p$ is injective on $P$, and by $z$ on $P/pP$: if $zx=py$ with $x,y\in P$, reduction in $R/p$ shows $p\mid x$, and saturation divides it in $P$.

The regular-sequence graded argument of Lemma~\ref{f2:pr6:lem:coords} therefore gives $\operatorname{gr}_{(p,z)}P=(P/(p,z)P)[P_1,Z_1]$. Independent residue vectors lift to $S$-independent vectors, so the residue dimension is at most $d$.

Lift its basis; these lifts generate every quotient by $(p,z)^n$ by successive approximation with coefficients compatible modulo $(p,z)^n$. The coefficients converge in the finite product of copies of $S$, and the resulting equality holds in the separated module $R^d$. Thus these lifts already span $P$, and independence proves freeness. No Noetherian hypothesis on $R$ is used.
\end{proof}
\begin{lemma}[Integral row divisibility]\label{f2:pr8:lem:row}
Take the columns of a basis of $P$, padded with zero columns to a square matrix $Q$, and let $Z$ contain their unique solutions. If $Uy={\mathsf E}^Hx$ with $x\in R^d$, $y\in(B^+)^d$, and a row $l$ over $R$ satisfies $lQ\in\delta R^{1\times d}$ for $\bar\delta\ne0$, then $lx\in\delta R$.
\end{lemma}
\begin{proof}
For every coordinate $f_j$ write $Uf_j(y)={\mathsf E}^Hw_j$. Lemma~\ref{f2:pr8:lem:uniform} gives $p^Nw_j\in R^d$, while its solution $p^Nf_j(y)$ lies in $S_B^d$. Thus $p^Nw_j=Qs_j$ with $s_j\in S^d$. Choose finite partial coordinate sums of $y$ with remainder in $p^MD^d$, for arbitrarily large $M$. The error
\[
 t_M=p^Nx-Q\sum_{j\in I_M} b_j s_j
\]
lies in $R^d$ and satisfies ${\mathsf E}^Ht_M\in p^{N+M}U D^d\subset p^{N+M-n}D^d$ with the fixed $n$ clearing $U$ in Lemma~\ref{f2:pr8:lem:uniform}. Using Lemma~\ref{f2:pr8:lem:monic} with $q={\mathsf E}$ gives $t_M\in p^{N+M-n-2H}D^d$ (for large $M$), hence in arbitrary powers of $J$ by (\ref{f2:pr8:eq:inter}). Thus $p^Nlx$ is in the $J$-adic closure of $\delta R$. Lemma~\ref{f2:pr8:lem:approx} proves membership and cancels $p^N$.
\end{proof}
\begin{proposition}[Full rank and Frobenius]\label{f2:pr8:prop:rank}
The matrix $Q$ of Lemma~\ref{f2:pr8:lem:row} is nonsingular, the padded columns are unnecessary, and $\varphi Q=vQB$ for some $B\in{M}_d(S)$ with $p\nmid\det B$.
\end{proposition}
\begin{proof}
If $lQ=0$ for a nonzero row over $R$, apply Lemma~\ref{f2:pr8:lem:row} with $\delta=z^j$ and the solutions $x=\tau^H e_i$, $y=W e_i$. Then $z^j\mid\tau^H l_i$ for all $j$. Since $\cap_j z^jR=0$ by $(p,z)$-adic separation, this contradicts $l\ne0$. Hence $Q$ is nonsingular and its columns form a basis of $P$. By Frobenius on $UZ={\mathsf E}^HQ$, the matrix $F\varphi Z/(\varphi {\mathsf E})^H$ has entries in $S_B$ and satisfies
\[
 U\frac{F\varphi Z}{(\varphi {\mathsf E})^H}=v^{-1}\varphi Q.
\]
Equivalently ${\mathsf E}^H F\varphi Z/(\varphi {\mathsf E})^H$ is the solution for $v^{-1}\varphi Q$, which is integral over $R$. The column basis gives $v^{-1}\varphi Q=QB$ over $S$. Taking determinants, if $p\mid\det B$ then $\varphi(\det Q)=v^d\det Q\det B$ would force $\det Q$ divisible by every power of $p$, since Frobenius on $R$ is an automorphism preserving $p$. This is impossible.
\end{proof}
The fact that $\det Q\ne0$ in characteristic zero is not sufficient to remove the scale $p^N$. We next prove the residual determinant statement, using the actual chart's fixed field.
\begin{lemma}[Coordinate detection and fixed-vector approximation]\label{f2:pr8:lem:fixed}
There is $N_0\in{M}_d(S)$ with $\det N_0\not\equiv0\pmod p$, each of whose rows is a chosen coordinate $f_j$ of a row of $Q$. Put $K_j=K_0(\theta\varphi^{-j}z)$ and $K_\infty=\bigcup_{j\ge0}K_j$. If $a\in{\mathcal O_{C^\flat}}$ is fixed by the pointwise stabilizer of $S$ in $G_{{\mathbb Q_p}}$, then for every $m$ and all sufficiently large $n$ there is $s\in S$ with
\begingroup
\begin{equation}\label{f2:pr8:eq:component}
 \psi_{m+n}(\bar s)=\psi_m(a),
 \qquad \psi_j:{\mathcal O_{C^\flat}}\longrightarrow{\mathcal O_C}/p{\mathcal O_C}
\end{equation}
\endgroup
where $\psi_j$ is the $j$-th perfection component (on $R$, reduction of $\theta\varphi^{-j}$). Also $\ker(\psi_j\circ\mathrm{red}_p)=(p,{\mathsf E}_j)$ in $R$.
\end{lemma}
\begin{proof}
The column map $S^d\to R^d$ of $Q$ is injective modulo $p$: if $Qt\in pR^d$, saturation of $P$ and its basis imply $t\in pS^d$. If all coordinate rows over $S/p$ failed to span rank $d$ over its fraction field, clearing denominators would give a nonzero vector $\bar t$ over $S/p$ annihilated by all those rows. Its lift would give $Qt\in pR^d$ by the adic expansion (the submodule $pR$ is closed), a contradiction. Choose $d$ independent rows.

An automorphism fixes $S$ pointwise exactly when it fixes $K_0$ and all compatible roots $\theta\varphi^{-j}z$ of $\pi$. The forward implication follows by evaluating each inverse Frobenius; the converse follows by the tilt description of $\pi^\flat$ and Teichm\"uller lifting. This stabilizer is the closed subgroup $G_{K_\infty}$.

Since $a$ is fixed, the element $\theta\varphi^{-m}[a]\in{\mathcal O_C}$ is fixed as well. The Ax--Sen--Tate theorem for a closed subgroup gives the equality of its fixed field in $C_p$ with $\widehat{K_\infty}$ (\cite[Section~2.1]{BrinonConrad}). Thus it is approximable modulo $p{\mathcal O_C}$ by an element of $\mathcal O_{K_j}$ for large $j$.

The roots $\theta\varphi^{-j}z$ are uniformizers of $K_j$ (their Eisenstein polynomials over $K_0$ are obtained by substituting $X^{p^j}$ in that of $\pi$). Consequently the evaluation $S\to\mathcal O_{K_j}$ is surjective. As the fields are nested, this proves (\ref{f2:pr8:eq:component}) for every large $n$. Finally $\theta\varphi^{-j}$ is surjective with kernel $({\mathsf E}_j)$; taking its preimage of $p{\mathcal O_C}$ gives $(p,{\mathsf E}_j)$.
\end{proof}
\begin{theorem}[Residual determinant]\label{f2:pr8:th:det}
One has $p\nmid\det Q$.
\end{theorem}
\begin{proof}
Suppose otherwise. Over the fraction field of the tilt choose a nonzero kernel vector of $\bar Q$ of smallest support, scale a coordinate of smallest valuation to $1$, and denote the resulting integral vector by $a$, with $a_\nu=1$. Any integral kernel vector supported on the same indices and normalized at $\nu$ must equal $a$: subtraction would contradict smallest support. For $g$ fixing $S$, also $g$ fixes ${\mathsf E}$ and $Z$ (continuity in the chart closure). The identity $U=R_g gU$ then gives $Q=R_g gQ$. Therefore $g(a)$ is another such normalized kernel vector. It equals $a$. This argument does not require invertibility of the reduction of $R_g$.

For $n\ge0$ put $C_n=B\varphi B\cdots\varphi^{n-1}B$, with $C_0=I$. The Frobenius equation implies
\[
 \bar Q\bar C_n a^{p^n}=0,
\]
by induction (powers of vectors mean componentwise powers). Let $D_0=\overline{\det B}\,\overline{\det N_0}\in{\mathcal O_{C^\flat}}$, nonzero by Proposition~\ref{f2:pr8:prop:rank} and Lemma~\ref{f2:pr8:lem:fixed}. Fix any $m\ge0$. Choose a common large $n$ and $s\in S^d$ with $s_\nu=1$ and $\psi_{m+n}(\bar s)=\psi_m(a)$ by Lemma~\ref{f2:pr8:lem:fixed}. Since $\psi_{m+n}(a^{p^n})=\psi_m(a)$, all entries of $QC_ns$ belong to $(p,{\mathsf E}_{m+n})R$. Each coordinate map to $S$ preserves this ideal, because both generators are in $S$. Applying the chosen rows gives $\psi_{m+n}(\overline{N_0C_ns})=0$. Multiplying by the adjugate and using $s_\nu=1$ shows that $\psi_{m+n}(\overline{\det N_0\det C_n})=0$; this is valid in the possibly nonreduced ring ${\mathcal O_C}/p$.

In the tilt, $\overline{\det C_n}=\overline{\det B}^{1+p+\cdots+p^{n-1}}$. Since $1+(1+p+\cdots+p^{n-1})\le p^n$ for all $p\ge2$, one has the exact divisibility
\[
 D_0\,\overline{\det C_n}\mid D_0^{p^n}.
\]
The preceding vanishing therefore gives $\psi_m(D_0)=\psi_{m+n}(D_0^{p^n})=0$. As $m$ was arbitrary and the perfection components separate points, $D_0=0$, contradiction.
\end{proof}
\begin{theorem}[Existence of the lower frame]\label{f2:pr8:th:frame}
For every integral crystalline lattice of Proposition~\ref{f2:pr8:prop:period}, all the equations (\ref{f2:pr8:eq:target}) hold with the specified rings, and $p\nmid\det Q$. Moreover for every $x\in R^d$ with $Uy={\mathsf E}^H x$ solvable over $B^+$ there exists $c\in R^d$ with $x=Qc$.
\end{theorem}
\begin{proof}
For the last assertion apply Lemma~\ref{f2:pr8:lem:row} to each row of $\operatorname{adj}Q$ and $\delta=\det Q$, now allowed by Theorem~\ref{f2:pr8:th:det}. Each coordinate of $\operatorname{adj}Q\,x$ is divisible by $\det Q$ in $R$, so Cramer's rule gives an integral vector $c$. There is no remaining factor $p^N$.

In particular $x=\tau^He_i$ has solution $We_i$. The corresponding $c$ columns form $Q'$ with $QQ'=\tau^HI$. To obtain the other inverse, apply Lemma~\ref{f2:pr8:lem:approx} entrywise to $U$, with a common $p$-power, to write $p^mU=A+\mu^H D_1$ with $A\in{M}_d(R)$ and $D_1\in{M}_d(B^+)$. By $UW=({\mathsf E}\tau)^HI$ we have $A=U(p^mI-W u_0^HD_1)$, so the columns of $A$ solve the requisite equation with a further scalar ${\mathsf E}^H$ on the right of $U$. They belong to $QR^d$. Also $\mu^HD_1={\mathsf E}^H u_0^H QQ'D_1$. Hence $U=QY$ with $Y\in{M}_d(B^+)$. From $UZ={\mathsf E}^H Q$ cancel $Q$ to get $YZ={\mathsf E}^HI$; multiplication by $Z$ is invertible in the fraction field, so also $ZY={\mathsf E}^HI$.

The Frobenius equation is already proved. For any $g\in G$, not just the smaller pointwise stabilizer of $S$, use $U=R_g gU$ and $UZ={\mathsf E}^HQ$ to compute
\[
 U(gZ)={\mathsf E}^H (g{\mathsf E}/{\mathsf E})^H R_g gQ.
\]
The matrix on the right after removing ${\mathsf E}^H$ is integral over $R$. Apply the column assertion to it to obtain $G_g\in{M}_d(R)$ such that $QG_g=(g{\mathsf E}/{\mathsf E})^H R_g gQ$. Since $UZ={\mathsf E}^HQ$, cancellation of $U$ gives $gZ=ZG_g$. The relation for $g^{-1}$ shows $G_g$ is invertible over $R$. This proves all the equations in the same height convention. The uniform contraction denominator was used only to prove divisibility by $\det Q$, which is prime to $p$; it is absent from the final construction.
\end{proof}

\paragraph{The upper frame, division and depth.}\label{f2:pr:C}
Let $L$ be a lattice whose jumps lie in $[-h,h]$, and let $M$ be a period matrix of $L$. Theorem~\ref{f2:pr8:th:frame}, applied with $a=b=h$ and $U=(\mathsf E\tau)^hM$, gives matrices with
\begingroup
\begin{equation}\label{f2:pr6:eq:frame}
 QQ'=\tau^{2h}I,\qquad UZ=\mathsf E^{2h}Q,\qquad YZ=\mathsf E^{2h}I,\qquad\varphi Q=u_0^hQB,\qquad gZ=ZG_g\quad(g\in G_K).
\end{equation}
\endgroup
Here $Q$, $Q'$ and $G_g$ have entries in $R$, the matrix $Z$ has entries in $S_B$, the matrix $Y$ has entries in $B^+$ and $B$ has entries in $S$. We write $H=G_K$ for the chart subgroup. Every statement in the upper-frame estimates, cochain calculation, Hodge expansions and cut schedules that mentions a frame refers to these matrices for the lattices in question.
\begin{theorem}[The actual upper frame]\label{f2:pr6:th:frame}
Assume (\ref{f2:pr6:eq:frame}). Set $n=\tau^{-h}Q$ (its columns are vectors), and write $D$ for the multiplicative set generated by ${\mathsf E}_a$, $a\ge0$. In the notation,
\[
 \begin{aligned}
 N_R(L)&=n R^d,& N_S(L)&=n S^d,\\
 N_R^{\rm loc}(L)&=n R[D^{-1}]^d,& N_S^{\rm loc}(L)&=n S[D^{-1}]^d.
 \end{aligned}
\]
In particular $\tau^h R^d\subset nR^d$. The coordinate map on $N_R^{\rm loc}(L)$ is $n c\mapsto nF_0(c)$, with the coefficient map extended by localization. It preserves every Hodge-order submodule, and is natural for equivariant lattice maps on these modules.
\end{theorem}
\begin{proof}
The columns of $n$ are independent by $QQ'=\tau^{2h}I$, and $\tau^hR^d\subset nR^d\subset \tau^{-h}R^d$. Their evaluations under an $H$-equivariant form $\nu$ are given by
\[
 \nu n={\mathsf E}^{-h}(\nu M)Z,\qquad \nu M\in K^d.
\]
The analogous formula at positive Frobenius powers uses $\varphi^j M$; the invariant columns imply $\nu\varphi^j M\in K^d$. For $j\ge1$, $\varphi^j {\mathsf E}$ is a unit in ${B_{\mathrm{dR}}^+}$, and $\varphi^j Z$ has inverse there by $YZ={\mathsf E}^{2h}I$. Thus $nR^d$ satisfies the defining positive-Frobenius integrality conditions of $N_R(L)$.

Conversely a vector $x\in R[1/\tau]^d$ satisfying those conditions has $\tau^b x=nc$ for some $b\ge0$, $c\in R^d$. If $b>0$, test the identity at every positive Frobenius power $j$ using a full invariant basis of de Rham forms. Since $\theta(\varphi^j\tau)=0$, the integrality of $x$ and invertibility of $\varphi^j Z$ over ${B_{\mathrm{dR}}^+}$ imply $\theta(\varphi^j c)=0$. Thus each $\varphi^{-j}{\mathsf E}$ divides every coordinate of $c$. These are distinct prime elements, associated to $\varphi^{-j}\xi$, $\xi=\mu/\tau$. Their finite products divide $\tau$, and their reductions have total valuation tending to $v(\bar\tau)$, by the identity $\tau=(\prod_{j=1}^N\varphi^{-j}\xi)\varphi^{-N}\tau$. It follows that $\bar c\in \bar\tau(R/p)^d$. Lift a quotient and subtract $\tau$ times this lift. The same prime divisibility persists after dividing the difference by $p$ since none of these primes divides $p$. Induction in the complete $p$-adic ring gives $c\in\tau R^d$. Cancel $\tau$ and repeat $b$ times. This proves the first identity.

For the second identity the defining condition is that all equivariant forms take values in $\mathcal K_0$. For $nc$ with $c\in R^d$ it is equivalent, by the dual basis to $M$, to $Zc\in\mathcal K_0^d$. Extend each $F_j$ to de Rham values as in Lemma~\ref{f2:pr6:lem:extend}. It commutes with $Z$ and with the entries of $Zc$; hence $Z F_j(c)=F_j(1)Zc$. Invert $Z$ in ${B_{\mathrm{dR}}}$. The coordinates $j\ne0$ vanish, and $c\in S^d$. The converse is direct. The two localizations now follow from their definitions. Moreover
\[
 \varphi n=n {\mathsf E}^{-h} B,
\]
using $\varphi\tau=\mu$ and (\ref{f2:pr6:eq:frame}). Iterating and inverting shows that the values of $\varphi^{-a} n$ are in $\mathcal K_a$ for every $a\ge0$. On a combination $\sum c_i n_i$, apply $F_0^{(a)}$ after evaluation at $a$. This gives the value of the retracted combination, and preserves all Hodge filtration steps by Lemma~\ref{f2:pr6:lem:extend}. This proves order preservation. For naturality, an equivariant map carries Kisin points to Kisin points by their defining period and value conditions. On combinations of such points the retraction applies $F_0$ to the scalars, so commutes with that map.
\end{proof}
\begingroup
\begin{lemma}[Standard orders and division]\label{f2:pr6:lem:division}
For an integral crystalline lattice with the upper frame of Theorem~\ref{f2:pr6:th:frame}, let $N=N_R(L)$ and $N_\mathrm{loc}$ denote the localized $S$-module. The intersection $\varphi^lN\cap N_\mathrm{loc}$ is $S$-spanned by the columns of $\varphi^l n$. Its orders at level $a$ and jump $u$ are cut out by $0$ for $a<l$ and $-u$ for $a\ge l$. For $x\in N_\mathrm{loc}$ and $g\in H$, $(g-1)x/\delta_z$ lies in the localized $R$-module, and it lies in $N$ when $x\in N_S(L)$. At the levels $a\ge0$ the quotient has every system of orders satisfied by $(g-1)x$. At the levels $a<0$ the difference $(g-1)x$ has orders at least $1$ and the quotient has orders at least $0$. The coordinate retraction can then be applied. For $l\ge1$ and $x\in\varphi^lN\cap N_\mathrm{loc}$ the difference divided by $\delta_z{\mathsf E}$ lies in $\varphi^lN$. In particular at $l=1$ division by $\delta_z {\mathsf E}$ preserves level-one standard orders. For a point over a fixed constant, the divided difference lies over zero.
\end{lemma}
\begin{proof}
The Hodge-frame comparison for the crystalline representation identifies the inequalities $-u$ on all jump lines with integrality in the original lattice over ${B_{\mathrm{dR}}^+}$: use an adapted basis of de Rham forms, multiplied by $t^u$, which is an invertible de Rham integral matrix.

The shifted standard orders characterize $\varphi^l N$: applying $\varphi^{-l}$ reduces the positive-level integrality conditions to the stated levels $a<l$ and the original positive-Frobenius conditions. Its possible denominators are powers of $\tau$ and the ${\mathsf E}_{a-l}$; negative indices divide $\tau$, and positive indices (including zero) cancel by the $-u$ inequalities and primality of ${\mathsf E}_{a-l}$. Thus the result lies in $R[1/\tau]^d$ and satisfies the defining conditions.

Conversely these same conditions on $N$ give the shifted orders. The columns $\varphi^l n$ have their values at zero in $\mathcal K_0$, by the Frobenius equation. The coordinate argument of Theorem~\ref{f2:pr6:th:frame}, with those columns, gives the $S$-span assertion and the retraction on this span.

For $g\in H$ one has $gz=[\epsilon]^jz$ for some $j\in{\mathbb Z_p}$ and $g$ fixes $\Lambda$. The difference on $S$ is divisible by $z\mu$, hence by $\delta_z {\mathsf E}$ in $R$. This follows first for polynomials, then for the power series by completeness (or by the formal difference quotient); the binomial series in the topologically nilpotent $\mu$ gives the same statement for $j\in{\mathbb Z_p}$. The action multiplies ${\mathsf E}$ by a unit $\omega$ with $\omega-1\in\delta_z R$. On $S[{\mathsf E}/p]$ the difference is divisible by $\delta_z$ with an integral quotient in $\widehat{R[{\mathsf E}/p]}$, since $(g-1)({\mathsf E}/p)=\delta_z({\mathsf E}/p)r$. The divisibility continues to $S_B$: after a bounded $p$-scaling expand a member in powers of ${\mathsf E}/p$ with coefficients in $R$ tending to zero and apply $F_0$ to use coefficients in $S$. The divided difference on these terms converges $p$-adically with integral bounded coefficients.

Using the matrix equation for $gZ$, the semilinear lattice action on $n$ is $gn=n\omega^{-h}G_g$. Moreover
\[
 Z(\omega^{-h}G_g-I)=\omega^{-h}gZ-Z\in\delta_z M_d({B^+}).
\]
Multiply by $Y$ and apply Lemma~\ref{f2:pr6:lem:cancel}; every entry of $\omega^{-h}G_g-I$ belongs to $\delta_z R$. For any $c\in S^d$ this gives $(g-1)(nc)\in\delta_z N$. In the localization the denominators are products of ${\mathsf E}_a$, each transformed into itself times a unit of $R$ with difference from $1$ divisible by $\delta_z$, because $\delta_z\mid\varphi^a\delta_z$. The quotient rule proves the localized assertion.

For $a\ge0$ the element $\theta_a(\delta_z)$ is the product of a root of $\pi$ of order $p^a$ and of $\zeta-1$ for a root of unity $\zeta$ of order $p^{a+1}$. It is not zero, so division by $\delta_z$ does not decrease the orders at the levels $a\ge0$.

For $a<0$ the element $\varphi^{-a}\delta_z=z^{p^{-a}}\varphi^{-a-1}\mu$ lies in $\operatorname{Fil}^1$ and not in $\operatorname{Fil}^2$. The quotient lies in the localized $R$-module, whose points have orders at least $0$ at these levels, so the difference has orders at least $1$ there.

Now let $l\ge1$ and $x=(\varphi^ln)c$ with $c\in S^d$. Since $\varphi$ commutes with $g$,
\[
 (g-1)x=(\varphi^ln)\bigl(\varphi^l(\omega^{-h}G_g-I)\,gc+(g-1)c\bigr).
\]
The entries of the first matrix lie in $\varphi^l(\delta_z)R$ and the entries of $(g-1)c$ lie in $z\mu R=\delta_z{\mathsf E}R$. Since $\varphi\delta_z=z^{p-1}\delta_z\xi$ with $\xi=\mu/\tau$ associated to ${\mathsf E}$, the element $\delta_z{\mathsf E}$ divides $\varphi^l\delta_z$ in $R$. Hence $(g-1)x\in\delta_z{\mathsf E}\,\varphi^lN$. The quotient by $\varphi^l\delta_z$ is not integral in general. For the lattice $\mathbb Z_p$ one has $n=1$ and the point $x=z$ gives $(g-1)z/\varphi\delta_z=([\epsilon]^j-1)/(z^{p-1}\mu)$. The final assertion follows by equivariance of the constant projection and torsion-freeness.
\end{proof}
\endgroup

\begin{proposition}[The tame polynomial division]\label{f2:pr6:prop:tamediv}
Use the actual tame chart with ${\mathsf E}=z^e-p$ up to sign, $s z=\zeta z$ for a root of unity of exact order $e$ prime to $p$, and $s$ fixing $\Lambda$. Suppose $s$ normalizes $H$ and $q$ annihilates the linearized inertia of the crystalline periods of $L$. For $x\in nS^d$, $q(s)x\in z nR^d$. The division can be retracted without changing the projection formula on the parameter lattice.
\end{proposition}
\begin{proof}
The normalizer preserves $N$ by the defining conditions (conjugate the invariant forms; $s\tau$ is associated to $\tau$). Write $q(s)x=nc$. Choose crystalline forms $\nu$ from the rows of $M^{-1}$. For $\nu_k=s^{-k}\nu s^k$ the linearized inertia identity implies $\sum_k q_k\nu_k=0$ on these period vectors. Indeed it can be checked on the invariant columns over $B_{\max}$: inertia acts trivially on their scalar fixed unramified field, so evaluation of $q$ of the linearized operator is the indicated sum. The $\nu_k M$ lie in the unramified fixed field of $B_{\max}$, hence ${\mathsf E}^h\nu_k(x)\in S_B$. Because $s {\mathsf E}={\mathsf E}$, $s$ fixes the chart constants, and $s z-z\in zR$, we have
\[
 {\mathsf E}^h\nu(q(s)x)=\sum_k q_k(s^k-1)({\mathsf E}^h\nu_k(x))\in z{B^+}.
\]
For the divisibility on $S_B$ use the bounded polynomial approximation as in Lemma~\ref{f2:pr6:lem:division}; the tame action fixes ${\mathsf E}/p$. In matrix form this is $Zc\in z({B^+})^d$. Multiplication by $Y$ and Lemma~\ref{f2:pr6:lem:cancel} give $c\in zR^d$. Naturality and $S$-linearity of the retraction prove the assertion on projections. This uses the period annihilator, not an erroneous finite-order assertion about the original $p$-adic inertia action.
\end{proof}

These results give the operations on the lift ideals of the lift-ideal construction. In particular the $z$-lowering applies to the actual ideal of scalars multiplying the parameter lattice into a standard-order projection: lift a scalar by the retraction, apply the divided difference of Lemma~\ref{f2:pr6:lem:division}, and use Lemma~\ref{f2:pr6:lem:z}.

For level zero the factor ${\mathsf E}$ in the numerator contributes $p$ modulo $z$; for level one it is cancelled by the additional ${\mathsf E}$ in the divisor. Corrections already in the ideal remain in it.

The exchange of a positive ${\mathsf E}$-exponent for a $z$-exponent follows from the congruence in Theorem~\ref{f2:pr6:th:depth} at $a=0$ applied to $g(z^b {\mathsf E}^n)-z^b {\mathsf E}^n$; its residual multiplier is that of ${\mathsf E}^n$ since $gz/z=1\pmod {\mathsf E}$. Multiplication by $z$ gives the exchange used in Proposition~\ref{f2:pr5:th:sparse}.

The common modulus $p^{\kappa+1}$ is harmless in these operations, since they preserve the integral scalar corrections. These recursions use the frame identity \eqref{f2:pr6:eq:frame} and the integral division and order assertion of Lemma~\ref{f2:pr6:lem:division}.
Write $\theta_a=\theta\varphi^{-a}$. Let $K_a=K(\theta_a z)$, a degree $p^a$ extension of $K$ by the root of the Eisenstein polynomial $X^{p^a}-\pi$. The residue field of $\mathcal K_a\cap{B_{\mathrm{dR}}^+}$ is contained in $K_a$. To see this, first $S_B$ has residues in $K$, by bounded approximation and closedness of the finite field $K$ in $C_p$. Its kernel of $\theta$ is ${\mathsf E}S_B$ by Lemma~\ref{f2:pr6:lem:extend} and the coordinate at $1$. Its ${\mathsf E}$-adic completion is $K[[{\mathsf E}]]$: the successive residue coefficients are in $K$ and the coefficient field is supplied by the Newton construction of Lemma~\ref{f2:pr6:lem:extend}. Likewise the completion of $\varphi^{-a}S[1/p]$ at ${\mathsf E}$ is $K_a[[{\mathsf E}]]$, by division by the Eisenstein polynomial of $\theta_a z$ (the image of ${\mathsf E}$ is its generator up to unit). These completions embed in ${B_{\mathrm{dR}}^+}$. Their fraction fields, together with the algebraic constants, lie in $K_a(({\mathsf E}))$. This proves the residue assertion even after taking quotients of their elements. The argument uses the actual Kummer chart with $gz=[\epsilon]^jz$ for every integral $j$, as supplied in its definition; no splitting field is introduced.
\begin{theorem}[Scalar depth-step cost]\label{f2:pr6:th:depth}
Let $d_K=0$ if $e=1$, otherwise $d_K=v_p(e)+1$. At level $a\ge0$ and nonzero integer $n$ there are $g\in H$, $\omega_a\in R^\times$ and $X,v\in R$ with
\[
 \begin{gathered}
 g{\mathsf E}_a=\omega_a {\mathsf E}_a,\quad g|_{S}\equiv1\pmod {{\mathsf E}_a},\quad \delta_z X=\omega_a^n-1,\\
 vX\equiv p^{c_a(n)}\pmod {{\mathsf E}_a},\qquad c_a(n)=v_p(n)+d_K+3a.
 \end{gathered}
\]
At $n=0$ there is an unnormalized average of $p^{d_K+3a}$ Galois elements which sends every element of $\mathcal K_a\cap{B_{\mathrm{dR}}^+}$ into a constant modulo ${\mathsf E}{B_{\mathrm{dR}}^+}$.
\end{theorem}
\begin{proof}
Choose $g$ with $gz=[\epsilon]^{p^a}z$. This acts trivially on $S$ modulo ${\mathsf E}_a$, since $\theta_a([\epsilon]^{p^a})=1$, and fixes $K_a$ pointwise. Write $g{\mathsf E}=\omega {\mathsf E}$. The difference quotient as in Lemma~\ref{f2:pr6:lem:division} gives $\delta_z\mid \omega-1$; hence $\delta_z\mid\varphi^a(\omega^n-1)$ for all integers $n$. Put $\omega_a=\varphi^a\omega$, $X=(\omega_a^n-1)/\delta_z$.

Weierstrass preparation gives ${\mathsf E}(X)$ as a unit times the monic Eisenstein minimal polynomial $F(X)$ of $\pi$ over $K_0$. For the derivative, the distinct terms $j b_j\pi^{j-1}$ of $F'(\pi)$, if nonzero, have valuations with distinct fractional parts modulo $1$; in particular
\[
 0\le v_p(F'(\pi))\le v_p(e)+(e-1)/e\le d_K
\]
(with value $0$ for $e=1$). The derivative of the unit factor does not contribute at the root, and its value there is a unit. Taylor expansion of $g{\mathsf E}$ at $z$, division by ${\mathsf E}$ and evaluation by $\theta$ therefore give
\[
 v_p(\theta(\omega-1))=a+v_p(\pi)+v_p(F'(\pi))+1/(p-1).
\]
Indeed $(gz-z)/{\mathsf E}$ has evaluated value $p^a\pi\theta(\tau u_0)$, and $\theta(gU/U)=1$ for the unit in preparation, because $g$ fixes $K$. The valuation is strictly greater than $1/(p-1)$, so the binomial/logarithm formula gives $v_p(\theta(\omega^n-1))=v_p(n)+v_p(\theta(\omega-1))$, also for negative $n$. On the other hand $v_p(\theta_a\delta_z)=p^{-a}(1/e+1/(p-1))$. Consequently
\[
 \begin{aligned}
 v_p(\theta_a X)&=v_p(n)+a+v_p(F'(\pi))\\
 &\qquad +(1-p^{-a})(1/e+1/(p-1))\le c_a(n).
 \end{aligned}
\]
At $a=0$ this uses precisely the different bound; for $a\ge1$ the last term is at most $2a$. Surjectivity of $\theta_a:R\to{\mathcal O_C}$ now lifts $p^{c_a(n)}/\theta_a X$ to $v\in R$.

For the zero step choose $g_j z=[\epsilon]^jz$ for $0\le j<p^{d_K+3a}$. On the residue field $K_a$, $g_j$ fixes $K$ and multiplies $\theta_a z$ by the $j$-th power of a primitive $p^a$-th root. Expanding in the basis $1,\theta_a z,\ldots,(\theta_a z)^{p^a-1}$, the unnormalized sum kills every nonconstant coefficient and multiplies the constant by $p^{d_K+3a}$. Thus the average has residual value in $K$, as required. At $a=0$ this includes the identity repeated $p^{d_K}$ times. This proves the scalar producer at all levels.
\end{proof}
\begin{proposition}[Depth on the integral module]\label{f2:pr6:prop:depth}
At (\ref{f2:pr6:eq:frame}), the operators of Theorem~\ref{f2:pr6:th:depth}, followed by the actual retraction, raise depth $n$ to $n+1$ at level $a$, on every jump line on which the depth is at least $n$. They preserve all previous order and depth inequalities and multiply the constant projection by $p^{c_a(n)}$ (use $v_p(0)=0$).
\end{proposition}
\begin{proof}
Use $p^{c_a(n)}-v(g-1)/\delta_z$ for $n\ne0$. At a value $y=\nu(\varphi^{-a}x)-c$ with $c\in K$ and $y\in{\operatorname{Fil}}^n$, the action of $g$ on ${\mathsf E}^{-n}y$ modulo ${\mathsf E}$ is trivial: the residue is in $K_a$ and $g$ fixes it. Hence
\[
 gy-y\equiv \varphi^{-a}(\omega_a^n-1)y\pmod{{\operatorname{Fil}}^{n+1}}.
\]
As $\theta_a\delta_z\ne0$, divide by $\delta_z$ at this value, and the congruence of Theorem~\ref{f2:pr6:th:depth} cancels the leading coefficient. The new value differs from $p^{c_a(n)}c$ by ${\operatorname{Fil}}^{n+1}$. If a different line already has depth $b$, the correction term is of order $b$ there. The same reasoning gives preservation of ordinary order inequalities, using stability under $g$ and the fact that $\delta_z$ has order zero at every level.

For $n=0$ use the average of the theorem, expressed as $p^{c_a(0)}+\sum(g_j-1)$; at other levels the corrections again preserve the depth and order. The integral division and retraction are those in Theorem~\ref{f2:pr6:th:frame} and Lemma~\ref{f2:pr6:lem:division}.

The invariant-constant description of depth is equivalent to $gx-x$ having the required orders: apply Tate's fixed-field theorem to the successive graded pieces $C_p(b)$, whose invariants vanish for $b\ne0$ and are $K$ for $b=0$. This also proves that each correction operator minus its scalar multiple of the identity lies in the kernel of the parameter projection with the prior depth orders. The retraction preserves the depth condition because the value of each scalar constant is multiplied by the retraction's value on $1$, which is $1$.

Compose operators level by level in increasing order of integer depth. The cost is the sum over the union of steps needed, not the sum with repeated copies for identical steps. Finally a value of positive order with depth $b$ has zero constant when $b>0$; if its original order is nonpositive it is at least $\min(b,0)$. This gives precisely the improved-order rule used below.
\end{proof}

\paragraph{The cochain lemma and the chart multipliers.}\label{f2:pr:D}
For the cochain calculation, use the additive quotient of truncated Witt vectors. Put ${\mathcal W}=W_j(C^\flat)$, the truncated Witt vectors of the tilt, and let ${\mathfrak I}$ be the additive subgroup $\ker(W_j({\mathcal O}_{C^\flat})\to W_j(\overline{\mathbb F}_p))$, embedded in ${\mathcal W}$. This is the small part in the pairing construction. It is not an ideal of the entire Witt ring of the tilt field. Both $G$ and Witt Frobenius $\varphi$ act, commuting, on the twisted additive target ${\mathcal W}(1)$ and preserve ${\mathfrak I}(1)$. We work in its additive quotient $\bar {\mathcal W}(1)={\mathcal W}(1)/{\mathfrak I}(1)$.

The map $\varphi-1$ is surjective on ${\mathcal W}$, by solving Artin--Schreier equations over the algebraically closed tilt and lifting one Witt digit at a time. It is also surjective on ${\mathfrak I}$: an Artin--Schreier equation with right side in the maximal ideal has a solution in that ideal (use the convergent series of iterated $p$-powers with the appropriate sign), and the same digit-by-digit argument uses only elements in that ideal. Therefore a class fixed by $\varphi$ in ${\mathcal W}/{\mathfrak I}$ has a fixed representative in ${\mathcal W}$, obtained by subtracting a solution in ${\mathfrak I}$ of the difference equation. The fixed representatives of ${\mathcal W}$ are $W_j(\mathbb F_p)$ by uniqueness of Witt coordinates, and ${\mathfrak I}$ meets these constants trivially. Thus the $\varphi$-fixed group of $\bar {\mathcal W}(1)$ is ${\mathbb Z}/p^j(1)$, and $\varphi-1$ is surjective on the additive quotient. Give the quotient the discrete topology: the small part is an open additive subgroup in the finite-length Witt topology induced by the valuation on the tilt. The Galois action on each fixed element of the quotient is locally constant. This argument works for arbitrary Witt field elements, not only those integral before taking the quotient.

Let $a,b$ be integral crystalline cocycles of lattices $Y,Y'$. Let $X=Y\oplus{\mathcal O} c$ and $X'=Y'\oplus{\mathcal O} c'$ be their extensions. For simplicity use a single parameter on each side; restricting a universal side to two chosen parameter values gives this setup. Write $x=(u,p^{e_1}c)$, $x'=(v,p^{e_2}c')$ for ambient period points, and set $A_g=p^{e_1}a(g)$, $B_g=p^{e_2}b(g)$. Let $P$ be the base-changed mod-$p^j$ pairing (including the coefficient functional), and write $\langle\ ,\ \rangle=p^{e_3}P$. In the cochain calculation we work modulo ${\mathfrak I}$; the points in the ambient Witt field need not be integral. Write $\Delta_g x=A_g+gu-u$, $\Delta_gx'=B_g+gv-v$ for their changes, lying in the kernel spaces.

A move by $k$ in the first coordinate at rest point $y'$ is safe if $\langle k,\Delta_g y'\rangle=0$ modulo ${\mathfrak I}$ for all $g$ in the chart subgroup $H$. A move by $l$ in the second coordinate at rest point $y$ is safe if $\langle\Delta_g y,g l\rangle=0$ modulo ${\mathfrak I}$. The pairing takes values in ${\mathcal W}(1)$; we denote its reduction by the same brackets. These are the actual small-part conditions; no Hodge-order condition is silently substituted for them.
\begin{theorem}[Safe-path cup lemma]\label{f2:pr5:th:safe}
Suppose there is a four-move safe path
\[
 (\varphi x,\varphi x')\to(w,\varphi x')\to(w,w')
 \to(x,w')\to(x,x')
\]
with both coordinates over their fixed multiples of the parameters. Suppose also $\langle\Delta_gx,g\Delta_h x'\rangle=0$ modulo ${\mathfrak I}$ for $g,h\in H$. If $[G:H]$ is prime to $p$, then the cup $p^{e_1+e_2+e_3}(a\cup_P b)$ vanishes in finite local cohomology.
\end{theorem}
\begin{proof}
In the additive quotient define
\[
 F_{x,x'}(g)=\langle A_g,gv\rangle-\langle u,\Delta_gx'\rangle.
\]
The inhomogeneous cochain differential and the two cocycle identities give
\begin{align*}
 dF_{x,x'}&=-A\cup dv-du\cup (B+dv)\\
 &=A\cup B-(A+du)\cup(B+dv).
\end{align*}
The last term vanishes by the final safety assumption. It remains to make this cochain constant under Witt Frobenius, since the additive quotient is too large.

For a move of the first coordinate at fixed $x'$, the change is
\[
 F_{x+k,x'}(g)-F_{x,x'}(g)=-\langle k,\Delta_gx'\rangle,
\]
which is zero if the move is safe. For a move of the second coordinate at fixed $x$, the change is
\begin{align*}
 \langle A_g,g l\rangle-\langle u,g l-l\rangle
 &=\langle\Delta_g x,g l\rangle
       -\bigl(g\langle u,l\rangle-\langle u,l\rangle\bigr).
\end{align*}
For a safe second move, the first term vanishes, and the change is $-d\langle u,l\rangle$. Apply the two identities along the four moves. The first and third moves leave $F$ unchanged, and the second and fourth contribute coboundaries. If $D$ is the sum of the pairings of the stationary first components with the corresponding second-coordinate increments, then
\[
 F_{x,x'}-F_{\varphi x,\varphi x'}=-dD.
\]
Witt Frobenius commutes with the Galois action and fixes the constant cocycle inputs, so $F_{\varphi x,\varphi x'}=\varphi F_{x,x'}$. In the additive quotient choose $y$ such that $(\varphi-1)y=-D$. It follows that
\begin{align*}
 (\varphi-1)(F+dy)&=dD-dD=0,\\
 d(F+dy)&=dF=A\cup B.
\end{align*}
The first equality places $F+dy$ in the constant group ${\mathbb Z}/p^j(1)$. All cochains are continuous in the discrete additive quotient: the coefficient action and cocycles are continuous modulo the coefficient power, and each of the finitely many Witt coordinates has locally constant image modulo the open small part. The corrected cochain vanishes near the identity.

Thus the cup class restricted to $H$ is zero. Restriction followed by corestriction acts on the finite local cohomology by $[G:H]$, a unit modulo $p^j$. The original cup class is therefore zero.
\end{proof}
\begin{lemma}[Normalized length from a uniform exponent]\label{f2:pr5:th:length}
If $p^c Z_f(L)\subseteq C$ for a cup-orthogonal submodule $C$, then
\[
 \frac{{\operatorname{length}}_{{\mathcal O}}(Z_f(L)/C)}{e_p}\le
 ([K:{\mathbb Q_p}]+1)\operatorname{rank}_{{\mathcal O}}(L)c
 \le 2[K:{\mathbb Q_p}]\operatorname{rank}_{{\mathcal O}}(L)c.
\]
\end{lemma}
\begin{proof}
Choose a finite Galois extension $K'/K$ over which $L_F$ is crystalline. A potentially crystalline extension of the trivial representation by $L_F$ is crystalline over $K'$: its finite inertia action on the potential period space over $K'$ is unipotent, because it is trivial on both diagonal blocks. A finite-order unipotent operator in characteristic zero is the identity.

Put $\Gamma=\operatorname{Gal}(K'/K)$. The potentially crystalline finite condition is obtained by taking the $\Gamma$-invariants of $H_f^1(K',L_F)$. In the Bloch--Kato exact sequence the two copies of $D_{\mathrm{cris},K'}(L_F)$ contribute cancelling dimensions. The invariants functor is exact in characteristic zero; de Rham descent identifies the remaining tangent term with the descended tangent space. In particular,
\begin{align*}
 \dim_F\bigl(D_{\mathrm{dR},K'}(L_F)/\mathrm{Fil}^0\bigr)^\Gamma
   &\le [K:\mathbb Q_p]\operatorname{rank}L,\\
 \dim_F H^1_{f,\mathrm{pot}}(K,L_F)
   &\le [K:\mathbb Q_p]\operatorname{rank}L+\dim_F H^0(K,L_F).
\end{align*}
The stricter crystalline finite condition satisfies the same bound. The coboundary space has dimension $\operatorname{rank}L-\dim_F H^0(K,L_F)$. Therefore the finite-condition cocycle space has dimension at most $([K:\mathbb Q_p]+1)\operatorname{rank}L$.

Choose finitely many evaluations that separate this finite-dimensional rational cocycle space. Evaluating integral cocycles embeds their module into a finite free module over the DVR. It follows that the integral cocycle lattice is finite free, of rank at most the dimension just computed. Since $p^c$ kills its quotient by $C$,
\[
 \operatorname{length}_{\mathcal O}(Z_f(L)/C)
 \le e_p c([K:\mathbb Q_p]+1)\operatorname{rank}L.
\]
Division by $e_p$ gives the normalized length bound.
\end{proof}
\begin{lemma}[Level-zero derivative in the standard charts]\label{f2:pr5:th:derivative}
In ${A_{\mathrm{inf}}}$ put $\tau=[\epsilon^{1/p}]-1$, $\mu=[\epsilon]-1$, and ${\mathsf E}$ a generator of $\ker\theta$. For the chart ${\mathsf E}=z+p$ (unramified) or ${\mathsf E}=z^e-p$ ($e$ prime to $p$), let $g$ fix the constants and act by $gz=[\epsilon]z$. Set $\delta_z=z\tau$. Then $g{\mathsf E}=\omega {\mathsf E}$ with $\omega\in{A_{\mathrm{inf}}}^\times$, and, for any nonzero integer $n$,
\[
 \omega^n-1=\delta_z q_n,\qquad
 u_nq_n\equiv p^{v_p(n)+d}\pmod {\mathsf E}
\]
for some $q_n,u_n\in{A_{\mathrm{inf}}}$, with $d=0$ in the unramified case and $d=1$ in the tame case.
\end{lemma}
\begin{proof}
Use the standard primitive generator $\mu/\tau$ of $\ker\theta$, so $\mu={\mathsf E}\tau a$ with $a\in{A_{\mathrm{inf}}}^\times$. In the unramified chart $\omega-1=z\tau a$. In the tame chart $\omega-1=z^e\tau a\sum_{b=0}^{e-1}[\epsilon]^b$. Both expressions are divisible by $\delta_z$. Since $\theta(z)$ has valuation $1/e$, $\theta(\tau)$ has valuation $1/(p-1)$, and $e$ is a unit, $v_p(\theta(\omega-1))>1/(p-1)$. The binomial expansion, or the convergent $p$-adic logarithm on this strict disk, shows $v_p(\theta(\omega^n-1))=v_p(n)+v_p(\theta(\omega-1))$; the negative exponents use $\omega\in{A_{\mathrm{inf}}}^\times$. Therefore
\[
 v_p(\theta q_n)=
 \begin{cases}v_p(n)&e=1,\\ v_p(n)+(e-1)/e&e\text{ tame}.\end{cases}
\]
The second number is at most $v_p(n)+1$. Lift $p^{v_p(n)+d}/\theta(q_n)$ along the surjective integral map $\theta:{A_{\mathrm{inf}}}\to{\mathcal O}_C$ to obtain $u_n$. The asserted congruence follows from its kernel. This uses no inverse of $p$ in ${A_{\mathrm{inf}}}$ and proves the exact step cost for the standard charts. It does not by itself prove the lattice-level division by $z\tau {\mathsf E}$ at every Hodge order.
\end{proof}
\medskip
\noindent\emph{The lift ideals.} Let $X$ be a side with kernel $Y$ and parameter lattice $\mathcal C$. For $l\ge0$ and a letter $i$ let $N_l(i)$ be the letter-$i$ part of the $R$-span of $\varphi^lN_R(X)\cap N_S^{\rm loc}(X)$. By Lemma~\ref{f2:pr6:lem:division} its points are the points with orders $\mathrm{std}_l$. For $R_0\in R$ let $J_l(i;R_0)$ be the ideal of the scalars $s\in R$ such that, for every parameter $c$ of the letter $i$, the product $sc$ is congruent modulo $R_0$ to the projection of a point of $N_l(i)$. The following four facts are used.
\begin{enumerate}[label=(\arabic*)]
\item For every letter some power $\tau^b$ lies in $J_0(i;0)$, by the inclusion $\tau^hR^d\subset nR^d$ of Theorem~\ref{f2:pr6:th:frame}. Some power of $z$ lies in the ideal $(p,\tau)$ of $R$. Also $z^e\in(\mathsf E,p)$ and $\varphi z=z^p$, and Frobenius permutes the letters.
\item When the jumps are at most $\omega$, multiplication by $\mathsf E^\omega$ maps $J_0(i;R_0)$ into $J_1(i;R_0)$. Frobenius gives $J_1(\varphi i;R_0)=\varphi J_0(i;R_0)$.
\item The divided differences of Lemma~\ref{f2:pr6:lem:division}, with Lemma~\ref{f2:pr6:lem:z} and Theorem~\ref{f2:pr6:th:depth}, give the following operations on scalars, as the paragraph after Proposition~\ref{f2:pr6:prop:tamediv} explains. At the level one, $p^cz^n\in J_1$ implies $p^{c+v_p(n)}z^{n-1}\in J_1$. At the level zero, $p^cz^n\in J_0$ implies $p^{c+v_p(n)+1}z^{n-1}\in J_0$. At the level one, $p^cz^a\mathsf E^n\in J_1$ with $n>0$ implies $p^{c+d+v_p(n)}z^{a+1}\mathsf E^{n-1}\in J_1$, where $d=d_K$.
\item In the tame chart, with the tame generator $s$ and a polynomial $Q$ which annihilates the linearized inertia operator on the periods of $X$, the operator $Q(s)$ maps $N_S(X)$ into $zN_R(X)$, by Proposition~\ref{f2:pr6:prop:tamediv}.
\end{enumerate}
\begin{lemma}[Minimal chart power]\label{f2:pr5:th:min}
If all jumps are at most $\omega$, then for the common modulus $R_0=p^{\kappa+1}$ some $z^a$ belongs to every $J_0(i;R_0)$ with
\[
 (p-1)a\le e(\omega+\kappa).
\]
\end{lemma}
\begin{proof}
The frame power and the radical condition give a common $a$. Take the least such $a$. At every letter $z^a{\mathsf E}^\omega$ is in the level-one ideal, as is $p^{\kappa+1}$. Write $z^e=u{\mathsf E}+vp$. In the binomial expansion of $z^a(u{\mathsf E}+vp)^{\omega+\kappa}$ every term contains either $z^a{\mathsf E}^\omega$ or $p^{\kappa+1}$, so $z^{a+e(\omega+\kappa)}$ is in every level-one ideal. Lower the exponent to the greatest multiple of $p$ not exceeding it. None of the integers crossed is divisible by $p$, so the level-one lowering costs zero. Frobenius descent and its permutation of letters give $z^{\lfloor(a+e(\omega+\kappa))/p\rfloor}$ in every level-zero ideal. Minimality proves the inequality.
\end{proof}
\begin{theorem}[Unramified chart multiplier]\label{f2:pr5:th:unram}
In the standard unramified chart, at the frame inputs above, if the jumps are at most $(p-3)(s+t_0)$, $p\ge5$, then
\[
 p^s {\mathsf E}^{t_0}\in J_0(i;0)\quad\text{for every letter }i.
\]
Here $t_0$ denotes an exponent, not the global string length.
\end{theorem}
\begin{proof}
Put $k_0=s+t_0$, use Lemma~\ref{f2:pr5:th:min} with modulus $p^{k_0+1}$ and choose $a$ with $(p-1)a\le(p-2)k_0$. Legendre's formula gives $(p-1)v_p(a!)\le a$, so $a+v_p(a!)\le k_0$. Repeated level-zero lowering gives $p^{k_0-b}z^b$ in every ideal of that modulus for $0\le b\le a$: the cost of lowering from $a$ to $b$ is $a-b+v_p(a!)-v_p(b!)\le k_0-b$. For $a\le b\le k_0$ multiply $z^a$ directly by $p^{k_0-b}z^{b-a}$. In particular $p^{k_0}\in J_0(i;0)+(p^{k_0+1})$. Write $p^{k_0}=u+p^{k_0+1}v$; since $1-pv$ is a unit, $p^{k_0}\in J_0(i;0)$ and the modulus can be removed from all the monomials. Expand $p^s(z+p)^{t_0}$. Each summand is an integral multiple of one of these monomials. This proves the inclusion without treating ${A_{\mathrm{inf}}}$ as a Noetherian DVR.
\end{proof}
\begin{proposition}[Sparse-letter descent]\label{f2:pr5:th:sparse}
At the same frame inputs let $z^a\in J_0(i;R_0)$ for every letter. If the next $J$ letters on the Frobenius orbit from $i$ have jumps bounded by $\omega$, then
\[
 p^c z^n\in J_0(i;R_0),\qquad
 c\le J(d\omega+v_p(\omega!)),\quad
 n\le \frac a{p^J}+\frac{\omega}{p-1}.
\]
\end{proposition}
\begin{proof}
One backward step starts from $p^c z^n$ at the successor letter, multiplies by ${\mathsf E}^\omega$, and trades its $\omega$ factors of ${\mathsf E}$ for $z$ at total cost $d\omega+v_p(\omega!)$. The level-one exponent is $n+\omega$. Lower it to the greatest multiple of $p$ at no further cost, and descend by Frobenius. This replaces $n$ by $\lfloor(n+\omega)/p\rfloor$ and increases $c$ by at most that cost. Iterate $J$ times and sum the geometric series. Removing the final $z^n$ at level zero costs at most $n+v_p(n!)$. Whenever the total is at most $\kappa$, $p^\kappa\in J_0(i;R_0)$, and the unit $1-pv$ removes the modulus as in Theorem~\ref{f2:pr5:th:unram}.
\end{proof}
\begin{theorem}[Tame chart multiplier at the frame inputs]\label{f2:pr5:th:tame}
Let $q\in{\mathbb Z_p}[Z]$ be monic, annihilating the linearized inertia operator of a potentially crystalline side $Y$, with all jumps bounded above by $n$. Suppose $e\le p^b$, $b(\deg q+1)\le\kappa$ and $n+\kappa+2<p$. In the tame chart, at the frame and division inputs of the lift-ideal construction, $p^\kappa\in J_0(i;0)$ at every letter.
\end{theorem}
\begin{proof}
On the extension of the trivial parameter lattice by $Y$, $Q=q(Z)(Z-1)$ annihilates the linearized inertia operator: the second factor maps into $Y$, on which $q$ vanishes. Its degree is $\deg q+1$. By Lemma~\ref{f2:pr5:th:min} a power $z^\nu$ belongs to every level-zero ideal of modulus $p^{\kappa+1}$, with $(p-1)\nu\le e(n+\kappa)$, so $\nu<e$.

We show the free descent step. Let $p^c z^j$ be in this ideal, $j>0$. The coordinate retraction gives lifts of the constants with scalar $p^c z^j-p^{\kappa+1}a(z)$, for $a(z)$ in the chart ring. Write $a(z)=a_0+za_1(z)$. Apply $Q(s)$ to the lift and use frame input 4 to divide its result by $z$. On the projected scalar, $s^kz=\zeta^kz$ and $Q(1)=0$ imply cancellation of the constant $a_0$. The resulting scalar is
\[
 p^c z^{j-1}Q(\zeta^j)-p^{\kappa+1}a_2
\]
for an integral $a_2$. Hence if $Q(\zeta^j)$ is a unit the step from $j$ to $j-1$ costs nothing. Otherwise use level-zero lowering, with cost $v_p(j)+1\le b$ since $j<e\le p^b$. The reductions of $\zeta^j$ for $1\le j\le\nu$ are distinct; the monic polynomial $\bar Q$ has at most $\deg q+1$ roots. Thus there are at most that many costly steps. Their cumulative cost is $\le\kappa$. This gives $p^\kappa$ in each ideal modulo $p^{\kappa+1}$, and the unit argument removes the modulus.
\end{proof}
For the actual chosen-prime inputs take $N_*=(r+t)r$, $b=r^2$ and $\kappa=r^2(N_*+1)^2$. The chart degree $e'$ of Section~\ref{sec:local-galois} satisfies $e'\le\prod_{a=1}^r(p^a-1)<p^{r^2}$. The annihilating polynomials of the first and second sides have degree at most $N_*$. Their Tate-dual tensor has an annihilating polynomial over ${\mathbb Z_p}$ of degree at most $N_*^2$: take the distinct inverses of pairwise products of roots, a Frobenius-stable set. The more permissive degree bound $N_*^2+N_*$ is thus sufficient. All three sides have jumps $\le S_\sigma+6(W+\eta)$, since the two far windows have opposite signs and the third jump is $-u-u'-1$. The prescribed inequality $S_\sigma+6(W+\eta)+\kappa+2<p$ supplies the height hypothesis for all three applications of Theorem~\ref{f2:pr5:th:tame}.

\paragraph{Hodge expansions, the few-low-jump walk and the tame exponent.}\label{f2:pr:E}
All modules in this section are those of the actual paired extensions, at the frame input (\ref{f2:pr6:eq:frame}). Denote the localized Kisin points with orders $c(a,u)$ at letter $i$ by $N_i(c)$; a jump line $u$ is taken at the letter $i[-a]$. The local multiplicity $m_i(u)$ is the dimension of the corresponding graded space of invariant forms, with the letter projection understood. The convention counts the residue-degree factor $f_K$ separately. These spaces and their multiplicities are supplied by the labelled crystalline de Rham comparison. The maps below are on integral lattices, not just on the rational graded spaces.
\begingroup
\begin{lemma}[Primitive Hodge expansion]\label{f2:pr6:lem:expansion}
Let the lattice have the upper frame of Theorem~\ref{f2:pr6:th:frame}, and suppose the chart is unramified. Increase a single order $c(a,u)$ by one, calling the result $c'$, and suppose $c(a,v)>c(a,u)$ for all jumps $v<u$ on this letter. Write $c^+$ for increasing all orders at level zero by one. Any $f_Km_i(u)+1$ points of $N_i(c)$ have a ${\mathbb Z_p}$-linear combination, with one coefficient equal to $1$, in
\[
 N_i(c^+)+N_i(c').
\]
At a nonzero jump this applies to the corresponding kernel of a crystalline extension by a trivial parameter lattice with the multiplicity of the kernel, not of the number of extensions.
\end{lemma}
\begin{proof}
The leading values at the specified order are linear in the form of type $u$, modulo forms of lower type. The strict inequality on lower types makes their leading values zero. Thus, after extension to $C_p$, there are at most $m_i(u)$ coordinates for this leading-value map. It is compatible with multiplication by $R$ through $\theta_a$. Its kernel on the $R$-order module is exactly the raised-order module. This is the Hodge expansion: choose a basis of the graded filtered de Rham dual space and evaluate the leading values in that basis. All other orders are unchanged.

For a finite family of points their leading values span a finitely generated ${\mathcal O_C}$-module in $C_p^{m_i(u)}$. A generating subset of size at most $m_i(u)$ can be chosen from these vectors: pivot on a nonzero coordinate of smallest valuation in the given family, subtract its integral multiples, and induct on the dimension. Lift the coefficients of the resulting expressions along the surjection $\theta_a:R\to{\mathcal O_C}$. Hence modulo the raised-order module every original vector is an $R$-linear combination of at most $m_i(u)$ selected ones. Apply the order-preserving coordinate retraction. The coefficients are now in $S$, and the vectors and raised-order remainders are in the localized Kisin module.

Modulo ${\mathsf E}=z+p$, each such coefficient is a member of $\Lambda$ (division by the monic degree-one polynomial). The resulting coefficient vectors belong to $\Lambda^{m_i(u)}$, free of rank $f_Km_i(u)$ over ${\mathbb Z_p}$. More than this many vectors satisfy a nonzero integral relation. Divide its coefficients by the largest common power of $p$ and by one unit coefficient. This gives a relation with one coefficient $1$. The original combination of points is a sum of an ${\mathsf E}$-multiple of points of order $c$ and a point of order $c'$. Since multiplication by ${\mathsf E}$ increases all level-zero orders by one and none of the other orders, this is the assertion.

For kernel points, work with the kernel's frame and then use naturality. This identifies the required kernel points: the underlying integral sequence splits as modules because the trivial parameter lattice is free, so a localized vector over zero belongs to the localized kernel lattice.

Every invariant de Rham form of the kernel extends to the crystalline extension by exactness of de Rham comparison. Thus the defining positive-Frobenius orders and the value-field condition on that vector are exactly the kernel conditions. The multiplicity assertion follows from exactness of the filtered de Rham comparison for the crystalline extension and the fact that the quotient has jump zero only.
\end{proof}
\endgroup

For a paired side define $V(c)$ to be its points over integral constant parameters, of depth $c$ and standard orders (no pole). Let $D(c)$ be their image on the constant parameter lattice. Write $M(c)$ for the kernel points with own orders $c$. If $c(a,u)\ge-u$, then $M(c)\subset V(c)$. Use the same notation with a pole allowance when explicitly indicated. The depth convention is that $gx-x$ has those orders for every $g\in H$; in the value description its distance to a constant has the same orders.
\begin{theorem}[Rank-sensitive depth increment]\label{f2:pr6:th:inc}
On an unramified chart, assume $c\ge-u$ and the strict lower-jump inequality of Lemma~\ref{f2:pr6:lem:expansion}. Assume also that there is no nonzero multiple of $p$ strictly between $c(0,v)$ and $c(0,v)+p^a$ for any jump $v$, and that zero is not strictly between these endpoints. Then
\[
 {\operatorname{length}}_{{\mathbb Z_p}} D(c)/D(c')\le (v_p(c(a,u))+3a)f_Km_i(u),
\]
where the valuation of the integer zero in a step cost is defined to be zero.
\end{theorem}
\begin{proof}
The depth operator of Proposition~\ref{f2:pr6:prop:depth}, for the one step, proves that $V(c)/(V(c')+M(c))$ is killed by $p^b$, $b=v_p(c(a,u))+3a$. This follows from the correction property: the operator minus $p^b$ times the identity has values in $M(c)$. The quotient surjects onto the required constant quotient. We bound its $p$-socle, without assuming that $V(c)$ itself has finite rank.

Take $f_Km_i(u)+1$ representatives $x_j$ of socle elements, and write $px_j=x_j'+m_j$ with $x_j'\in V(c')$, $m_j\in M(c)$. By Lemma~\ref{f2:pr6:lem:expansion} in the kernel lattice there is a primitive linear combination of the $m_j$ of the form $w+z'$ with $w\in M(c^+)$ and $z'\in M(c')$. Let $x$ be the corresponding combination of the $x_j$. Then $px-w\in V(c')$.

Apply the level-zero depth operators from $c(0,v)+1$ to $c(0,v)+p^a$ on the union of the required steps. All have cost zero by hypothesis. Denote the resulting integral operator by $A$. It differs from the identity by a correction in $M(c)$ on $V(c)$, and preserves $V(c')$. On $w$, the resulting depth at level zero is at least $c(0,v)+p^a$; the improved-order rule gives the same bound for its own order. Indeed, if the original order $c(0,v)+1$ is positive this is immediate; otherwise the target is nonpositive since zero is not strictly between the endpoints. At other levels its own orders remain $c$. Thus $Aw={\mathsf E}^{p^a}w_0$ with $w_0\in M(c)$. The division is in the actual localized Kisin module and preserves all orders at the other levels.

Write ${\mathsf E}^{p^a}={\mathsf E}_a+pR_a$ with $R_a\in S$, by reduction modulo $p$ in the unramified chart. With
\[
 m=R_aw_0-(Ax-x)\in M(c)
\]
we have the exact identity
\[
 p(x-m)=A(px-w)+{\mathsf E}_aw_0.
\]
The right side has depth $c'$; the second term has all the level-$a$ orders increased by one. Multiplication by $p$ does not change the filtration order at any ${\mathsf E}_j$, so $x-m$ has depth $c'$. It has standard orders and the same constant projection as $x$. Consequently $x\in V(c')+M(c)$, proving a primitive relation among the socle elements. The socle dimension is at most $f_Km_i(u)$. A module killed by $p^b$ with socle dimension at most $n$ has length at most $bn$: use the successive $p$-torsion filtration and inject each layer into the socle by multiplication by a power of $p$. This proof requires neither a bound on a global cohomological generator number nor an ambient-eigensystem factor.
\end{proof}
\begin{lemma}[Removing a pole]\label{f2:pr6:lem:pole}
Fix a depth $s-u$ at level zero and $-u$ above it, with $s\ge0$. Let $D_t$ denote the constants below such points of orders $t-u$ at zero and $-u$ above. Suppose $t<0$ and $p^b$ times every constant lies in $D_{t+1}$. Then
\[
 {\operatorname{length}}_{{\mathbb Z_p}} D_t/D_{t+1}\le b f_K m_i(t).
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{f2:pr6:lem:expansion} at level zero on the line $t$. Raising all level-zero orders implies raising that single order, so the sum in that lemma is contained in the single raised-order space. The primitive combination has own order at least $1$ on the line $t$, hence depth improves its order to at least $s-t$. On a line $u<t$ the old order is already positive and therefore improves to $s-u$. On $u>t$ the new desired order $t+1-u$ is nonpositive and follows from depth and the improved-order rule. Thus the primitive combination lies over a constant in $D_{t+1}$. The multiplicity of jump $t\ne0$ in the extension equals that in the kernel, so the number of representatives used was at most $f_K m_i(t)+1$. The quotient is killed by $p^b$; the same socle argument (in fact a primitive relation on all representatives) gives the bound.
\end{proof}
\medskip
\noindent\emph{The few-low-jump walk.}
\begin{lemma}[The safe rule]\label{f2:lem:safe-rule}
Let $Y$ and $Y'$ be lattices and let $P\colon Y\otimes Y'\to(\mathbb Z/p^h)(1)$ be an equivariant pairing. Put $W_3=\operatorname{Hom}(Y\otimes Y',\mathbb Z_p(1))$, let $b\in W_3$ be a lift of $P$, and let $X_3=W_3\oplus\mathbb Z_p$ be the extension attached to $b$ in Section~\ref{sec:local-galois}, so that $s=(-p^{-h}b,1)$ is an invariant vector of $X_3[1/p]$. Let $\nu=(\nu_W,p^\kappa)$ be a point of $N_R^{\rm loc}(X_3)$ over $p^\kappa$ and put $\nu'=\nu_W+p^{\kappa-h}b$, the component of $\nu$ in $W_3[1/p]$ for the splitting by $s$. Let $k$ be a kernel point of a side with kernel $Y$, with orders at least $o(a,u)$, and let $y'$ be a point of a side with kernel $Y'$, with depth at least $d(a,v)$. Suppose that the orders $\operatorname{ord}_a(\nu';w)$ of $\nu'$ do not increase with the jump $w$ and that
\begingroup
\begin{equation}\label{f2:eq:safe-sum}
 \operatorname{ord}_a(\nu';-u-v-1)+o(a,u)+d(a,v)\ge1\qquad(a\ge0)
\end{equation}
\endgroup
for all jumps $u$ of $Y$ and $v$ of $Y'$, while $k$, $y'$ and $\nu$ have nonnegative orders at the levels $a<0$. Then for every $g\in G_K$ the element $p^\kappa P(k,(g-1)y')$ of $W_h(C^\flat)(1)$ lies in the image of $W(\mathfrak m^\flat)(1)$. The same holds with the roles of the two sides exchanged, and for $p^\kappa P((g-1)y,g(g'-1)y')$ when the sum of $\operatorname{ord}_a(\nu';-u-v-1)$ and of the two depths is at least $1$.
\end{lemma}
\begin{proof}
The vector $p^h\nu'-p^\kappa b=p^h\nu_W$ lies in $p^hW_3\otimes R[1/\tau][D^{-1}]$. For kernel points $k$ and $k'$ of the two sides this gives
\[
 p^\kappa P(k,k')\equiv(p^h\nu')(k\otimes k')\pmod{p^h}
\]
in $W_h(C^\flat)(1)$, where the right side is the image of an element of $R[1/\tau][D^{-1}](1)$ and the elements $\tau$ and $\mathsf E_a$ are units of $W(C^\flat)$. Take $k'=(g-1)y'$. By Lemma~\ref{f2:pr6:lem:division} the quotient $\Delta'=k'/\delta_z$ is a kernel point with orders at least $d$. Put $y=(p^h\nu')(k\otimes\Delta')\in R[1/\tau][D^{-1}](1)$.

We bound the orders of $y$. The evaluation $W_3\otimes Y\otimes Y'\to\mathbb Z_p(1)$ is equivariant and $D_{\mathrm{dR}}$ is compatible with tensor products and their filtrations. The lattice $\mathbb Z_p(1)$ has one form $\nu_1$, of jump $-1$, and its composite with the evaluation is a form of the tensor product which vanishes on $\operatorname{Fil}^0$. In the adapted bases it is therefore a $K$-linear combination of the products $\nu_i\otimes\nu_j\otimes\nu_l$ of forms whose jumps satisfy $w+u+v\le-1$. For such a triple $w\le-u-v-1$, so $\operatorname{ord}_a(\nu';w)\ge\operatorname{ord}_a(\nu';-u-v-1)$. By \eqref{f2:eq:safe-sum} the element $y$ has order at least $1$ at every level $a\ge0$ and order at least $0$ at every level $a<0$. Order $1$ at the level $a\ge0$ means that the coordinate of $\varphi^{-a}y$ lies in $B_{\mathrm{dR}}^+$. Since $\ker\theta_a=\mathsf E_aR$, the denominators $\mathsf E_a$ cancel and $y\in N_R(\mathbb Z_p(1))$. Theorem~\ref{f2:pr6:th:frame} with $h=1$ gives $\tau y\in R(1)$. Hence
\[
 (p^h\nu')(k\otimes k')=z\,\tau y\in zR(1),
\]
and $z=[\pi^\flat]$ lies in $W(\mathfrak m^\flat)$. The other two assertions have the same proof, because the modules of points with given orders are stable under $G_K$.
\end{proof}
We now recover the large-loss, few-low-jump theorem at the frame input. This is distinct from the sparse-thick small-loss cut theorem. Assume $K$ is unramified, $p\ge5$, $A_0\ge0$, $\eta\ge1$, $W\ge0$. At every letter $i$, let the second side ${\Sigma_2}$ have jump set in
\[
 [-\eta,\eta]\ \cup\ \epsilon_i[\beta_i,\beta_i+W],
\]
with $\epsilon_i\in\{\pm1\}$, and the first side ${\Sigma_1}$ in the opposite far window. Use the hypotheses
\begingroup
\begin{equation}\label{f2:pr6:eq:window}
 \beta_i+W+\eta\le(p-3)A_0,\quad
 6(A_0+\eta+W)<\beta_i,
\end{equation}
\endgroup
and no nonzero multiple of $p$ within $6(A_0+\eta+W)$ of $0,\beta_i,-\beta_i$. Let $n_i$ and $r_i$ bound $f_K$ times the number of low and all jumps of ${\Sigma_2}$, respectively, counted with multiplicity. The three sides (including the Tate dual of the tensor product) use their actual crystalline extensions and the integral pairing into $\mathcal O(1)$ from the class. A depth at all levels not specified below is $-u$; a pole allowance $b$ means own orders $-b-u$ at zero and $-u$ above.
\begingroup
\begin{theorem}[Few-low-jump colength]\label{f2:pr6:th:few}
For the integral crystalline sides, finite pairing and windows just specified, there is a submodule $V$ of the constant parameter lattice of ${\Sigma_2}$ of colength at most
\[
 11\sum_i\bigl(n_i(A_0+1)+r_i(W+1)\bigr)
\]
over ${\mathbb Z_p}$, such that every parameter in $V$ has lifts with no pole and the following depths:
\begin{align*}
 \epsilon_i=1:&\quad 2A_0+\eta-u\quad\text{at zero};\\
 \epsilon_i=-1:&\quad \beta_i+W+A_0+\eta\quad\text{at zero},\\[-2pt]
 &\quad W+1-u+2A_0\mathbf1_{|u|\le\eta}\quad\text{at level one}.
\end{align*}
The submodule $V$ depends only on the fixed side and the specified windows and chart. For every first side in the opposite windows and every equivariant finite pairing, these parameters have zero finite cup product with every parameter of the first side, with no further $p$-scaling.
\end{theorem}
\begin{proof}
First Theorem~\ref{f2:pr5:th:unram}, with the division and depth operations for the upper frame, gives $p^s {\mathsf E}^{A_0-s}$ times every constant in the projected standard module for every $0\le s\le A_0$. Indeed all jumps of both sides, and of the Tate-dual tensor, are at most $(p-3)A_0$. For the latter the jump is $-u-v-1$: two opposite far jumps sum into $[-W,W]$, two low jumps into $[-2\eta,2\eta]$, and one far and one low have absolute value at most $\beta_i+W+\eta$ before the Tate shift. In the upper bound the shift is $-1$, hence the claimed upper bound also holds for the tensor dual. After dividing by ${\mathsf E}^{A_0-s}$, lift by the coordinate retraction. This gives points over $p^s$ times a constant of pole allowance $A_0-s$. Their initial depth equals their own order. All the level-zero steps to depth $2A_0+\eta-u$ lie in the stipulated gap intervals and have cost zero. Apply Proposition~\ref{f2:pr6:prop:depth}. Thus every constant is covered with pole allowance $A_0$, and $p^{A_0}$ times every constant is covered without pole, both with depth $2A_0+\eta-u$.

Apply Lemma~\ref{f2:pr6:lem:pole} successively for $t=-A_0,\ldots,-1$, taking $b=A_0$. Only low jumps occur in that interval by (\ref{f2:pr6:eq:window}). This costs at most $A_0 n_i$ in length. We have obtained the positive-sign condition at every letter. For a negative-sign letter choose $q p$, the least multiple of $p$ at least $\beta_i+W+A_0+\eta$. Raise the depth at zero to $q p$ and then the depth at one to the prescribed value. At each level raise the lines in increasing order of $u$, one unit at a time until they reach their target. The target is antitone in $u$ (the far window is separated from the low window), so the strict inequality on lower lines in Theorem~\ref{f2:pr6:th:inc} holds whenever a step is still to be taken. At level zero the additional interval has length one in the no-multiple hypothesis of that theorem, so it is automatic. If a line is already deeper than the target there is no step to pay.

For the cost at zero on a low line the interval of nonnegative steps is contained in $[0,q p)$, with $q p\le(p-1)(A_0+1)$ by (\ref{f2:pr6:eq:window}) and the definition of $q$. Legendre's formula bounds the sum of the valuations there by $A_0+1$. On a negative far line no nonzero multiple of $p$ can occur before $q p$ in the required interval: any such multiple is at most $q p-p<\beta_i+W+A_0+\eta$ and is within $6(A_0+\eta+W)$ of $\beta_i$. Thus its cost is zero. Relax any already deeper zero-level lines to the common depth $q p$ before proceeding. At level one the zero-level depth is now $q p$ on all lines, so the open interval $(q p,q p+p)$ contains no multiple of $p$. The required level-one steps, starting at $-u$, have cost at most $3$ apiece by the gap at the previous letter. There are $W+1$ steps on every line and $2A_0$ extra on low lines. Theorem~\ref{f2:pr6:th:inc} therefore bounds the additional length by
\[
 (A_0+1)n_i+3(W+1)r_{i[-1]}
 +6A_0 n_{i[-1]}.
\]
A decrease from $q p$ to the requested lower bound is free. Pull back each constant module to the parameter lattice, and intersect them. The quotient injects into the direct sum of the individual quotients. Frobenius permutes the letters, so summing the costs gives at most $11\sum_i(n_i(A_0+1)+r_i(W+1))$. This constructs the actual simultaneous submodule; it is not a separate exceptional-prime bound on every parameter.

We prove the safe-walk assertion explicitly. The following order rule implements the small-part criterion of Theorem~\ref{f2:pr5:th:safe}. If $\nu$ is a point of the Tate-dual side over $p^\kappa$ times the letterwise identity, then a move of kernel order $o(a,u)$ at a rest point of depth $d(a,v)$ is safe when
\begin{equation}\label{f2:pr6:eq:safe}
 \operatorname{ord}_a(\nu;-u-v-1)+o(a,u)+d(a,v)>0
\end{equation}
for every level and jump pair, by Lemma~\ref{f2:lem:safe-rule}. One may use a Frobenius-shifted dual point. The dual points below have orders which do not increase with the jump.

For brevity put
\[
 O(u)=\begin{cases}2A_0+\eta-u&u<-A_0,\\
 \min(2A_0+\eta-u,0)&u\ge-A_0,
 \end{cases}\qquad
 Z(w)=\begin{cases}A_0-w&w<-A_0,\\
 \min(A_0-w,0)&w\ge-A_0.
 \end{cases}
\]
For the first side ${\Sigma_1}$ choose points $x_i$ over every constant with own order $O(u)$ at zero and depth $2A_0+\eta-u$, by the above zero-cost construction. Their pole allowance is at most $\eta$ since no jump occurs in $[-A_0,-\eta)$. For ${\Sigma_2}$ choose points $x'_i$ with no pole and the depths just proved for parameters in $V$. At a positive-sign letter of ${\Sigma_2}$, ${\Sigma_1}$ is down (all $u\le\eta$) and ${\Sigma_2}$ up (all $v\ge-\eta$). At a negative-sign letter the roles are reversed. A down point has nonnegative own order at level zero, by the improved-order rule and the specified depth (which is nonnegative there).

Walk from the two shifted previous-letter points to the two points at the current letter. First move the down side to its current point while the up side is still shifted. At level zero the move has nonnegative order, the shifted rest depth is at least $1$ by Lemma~\ref{f2:pr6:lem:division}, and the shifted dual point has order $0$. At level one use a dual point shifted from the previous letter of pole allowance $A_0$, so its order is $u+v+1-A_0$. The move has order at least $-u-\eta$ and the shifted rest depth at least $A_0+\eta-v$ (including the previous-letter negative-sign branch). Their sum is at least $1$. At levels above one the sum of the three standard orders is $1$. Thus the first move is safe.

If ${\Sigma_1}$ is down, the second move, of the up side ${\Sigma_2}$, has order $\min(0,-v)$ at zero. Use the unshifted dual point of pole allowance $A_0$, and the rest depth $2A_0+\eta-u$. The sum is
\[
 1+A_0+\eta+v+\min(0,-v)\ge1.
\]
Above zero the up move has standard order, and the rest depth and dual orders give sum $1$. If ${\Sigma_2}$ is down, use instead the dual point at the previous letter deepened by zero-cost steps from depth $-A_0-w$ to $A_0-w$. The dual jumps are near $0$ or $\pm\beta$ within $2\eta+W+1$, so these steps are in the stated gaps. Its order is $Z(w)$ at zero before shifting. At level zero of the current letter the shifted dual has order zero and the sum of move order and rest depth is at least
\[
 \min(0,O(u))+\beta_i+W+A_0+\eta>0.
\]
Here the largest positive jump is at most $\beta_i+W$ and $O(u)\ge\min(0,2A_0+\eta-u)$; the strict inequality follows from $\eta\ge1$. At level one use the previous-letter windows, write $w=-u-v-1$, and check
\begin{equation}\label{f2:pr6:eq:levelone}
 Z(w)+\min(-u,O(u))+W+1-v+2A_0\mathbf1_{|v|\le\eta}>0.
\end{equation}
If $v$ is low, the lower bounds $Z(w)\ge-A_0-w$ and $\min(-u,O(u))\ge-A_0-u$ give $W+2$. If $v$ is far and $u$ low, the separation gives $|w|>A_0$ and hence $Z(w)=A_0-w$; the second lower bound again gives $W+2$. If both are far their signs are opposite, $|u+v|\le W$, and $Z(w)\ge-(W+1)-w$, $\min(-u,O(u))\ge-u$ give at least $1$. This proves (\ref{f2:pr6:eq:levelone}). At higher levels use the standard orders, with sum $1$. This gives a safe stop in both sign cases. The final pair of cocycle differences is safe by the unshifted dual: both depths dominate the standard orders, the first has an extra $2A_0+\eta$ at zero, and the dual's only pole is $A_0$ at zero.

Different letters pair independently by the coefficient projectors. Combining these paths into four alternating moves (first side on the letters on which it is down; second side on all letters; first side on the remaining letters; the last move zero) produces the path from the Frobenius pair to the actual pair. Apply Theorem~\ref{f2:pr5:th:safe} at $\kappa=0$. This proves vanishing of every prescribed finite cup product with the single constant parameter submodule constructed above. No second scale is attached to the far-weight direction.
\end{proof}
\endgroup

\medskip
At a chosen coefficient place $p>r$ the completion is $\mathbb Q_p$. Put
\[
 f'=\operatorname{lcm}(1,\ldots,r),\qquad
 e'=\operatorname{lcm}_{1\le a\le r}(p^a-1),\qquad
 K'=K_0'(p^{1/e'}),
\]
where $K_0'/\mathbb Q_p$ is unramified of degree $f'$. For each $a\le r$ we have $a\mid f'$, hence $p^a-1\mid p^{f'}-1$. Thus $e'\mid p^{f'}-1$, so $K_0'$ contains the roots of unity of order $e'$. The extension $K'/\mathbb Q_p$ is Galois of degree $e'f'$, prime to $p$.

Let a potentially crystalline representation have linearized inertia on its potential period space annihilated by $X^{e'}-1$. Its wild inertia image is a finite $p$-group of exponent dividing $e'$, hence is trivial. The tame inertia of $K'$ maps to the $e'$-th powers in the tame quotient, so the representation becomes crystalline over $K'$.

Use the uniformizer $p^{1/e'}$ in the chart. Transitivity of inertia on the roots of $X^{e'p^j}-p$ and compactness give an element $s$ fixing $\Lambda$ and satisfying $sz=\zeta z$, where $\zeta$ is a primitive $e'$-th root of unity. A crystalline cocycle becomes a period-ring coboundary on $G_{K'}$. Accordingly, under the stipulated inertia conditions the sides of Section~\ref{sec:local-galois} are crystalline over $K'$, with the inertia-polynomial degree bounds of that section for their tensor products, duals and extensions.
\begin{theorem}[Ordinary no-pole gap walk]\label{f2:pr6:th:gap}
At the frame and chart inputs, assume the two sides have opposite far windows $\pm\epsilon_i[\beta_i,\beta_i+W]$ and low window $[-\eta,\eta]$. Suppose $p^\kappa {\mathsf E}^{A_0}$ kills the three projection cokernels, and neither side has a jump in $[-A_0,0)$. If the union of the level-zero steps from $-A_0-u$ to $A_0+\eta-u$ has cost at most $C_0$ at each letter, then all prescribed finite cups are killed by
\[
 p^{3\kappa+2C_0}.
\]
\end{theorem}
\begin{proof}
Lift both constants after multiplication by $p^\kappa {\mathsf E}^{A_0}$ and divide by ${\mathsf E}^{A_0}$. Raise the depth to $A_0+\eta-u$ at level zero at cost $C_0$ using Proposition~\ref{f2:pr6:prop:depth}, padding a smaller cost by a power of $p$. The improved-order rule and the absence of jumps in $[-A_0,0)$ give own standard orders (no pole): if $u< -A_0$ the original order was positive and improves to depth, and if $u\ge0$ the required standard order is nonpositive. At a down letter the own order at zero is nonnegative. In the path from the shifted pair to the pair of current points, first move the down side while the up side is shifted. Use a shifted dual point of pole allowance $A_0$ over $p^\kappa$: at zero the sum in (\ref{f2:eq:safe-sum}) is at least $1$, at level one it is at least $\eta+1$, above one it is $1$. Then move the up side, whose order at zero is at least $\min(0,-v)$, while the down point rests. Use an unshifted dual point; at zero the sum is $1+\eta+v+\min(0,-v)\ge1$, above zero it is $1$. The final difference pair is safe by the same dual. Combining the letterwise paths and invoking the cochain lemma, the exponent is $2(\kappa+C_0)+\kappa$, as stated.
\end{proof}
\begin{corollary}[Tame cup exponent at the actual local-class input]\label{f2:pr6:cor:tame}
At a chosen coefficient place, retain the tame class with inertia polynomial degree at most $N_*=(r+t)r$, exponent dividing $e'=\operatorname{lcm}_{1\le j\le r}(p^j-1)$, and $p>S_\sigma+6(W+\eta)+\kappa+2$, $\kappa=r^2(N_*+1)^2$. Assume (\ref{f2:pr6:eq:frame}) for these crystalline restrictions and their extensions. Then the finite cups are annihilated by
\[
 p^{3\kappa+150(W+\eta+1)}.
\]
\end{corollary}
\begin{proof}
The tame polynomial division (Proposition~\ref{f2:pr6:prop:tamediv}) and Theorem~\ref{f2:pr5:th:tame} give $p^\kappa$ killing each projection cokernel. The degree for the Tate-dual tensor polynomial is at most $N_*^2$, and adjoining the trivial quotient costs at most one degree, so it is within $(N_*+1)^2$. The chart index is prime to $p$, with $e' < p^{r^2}$, and $d_K\le1$.

Take $A_0=0$. The level-zero steps to depth $\eta-u$ all lie within $6(W+\eta)$ of $0$ or $\pm S_\sigma$. The prescribed large-prime condition makes every nonzero such step prime to $p$. The union has at most $8\cdot6(W+\eta)+4$ elements, each costing at most $d_K$.

Hence Theorem~\ref{f2:pr6:th:gap} gives exponent at most $3\kappa+96(W+\eta)+8\le3\kappa+150(W+\eta+1)$.

Restriction to the tame chart has prime-to-$p$ index, so the finite cup assertion on the original group follows by restriction and corestriction, as in Theorem~\ref{f2:pr5:th:safe}. This proves the safe-stop part of the tame estimate, including the finite-coefficient conclusion. The actual tame representation-class attachment remains a separate hypothesis of this corollary.
\end{proof}

\paragraph{The radius, the cut walk and the cut schedules.}\label{f2:pr:F}
In this part $\delta_z=z\tau$, and the letter $\delta$ denotes an integer cost parameter. On an unramified chart we take $\pi=-p$ and $\mathsf E=z+p$. Put $d_K=0$ for $e=1$ and $d_K=v_p(e)+1$ otherwise.
\begin{lemma}[Chart analytic functions]\label{f2:pr7:lem:analytic}
On an unramified chart, the subring $S_B$ is the image of $K_0\langle z/p\rangle$, where $K_0=\Lambda[1/p]$. This image injects into $B_{\mathrm{dR}}^+$. In particular it is separated for powers of $z$, and the constant term at $z=0$ lies in $K_0$. For an integral bounded chart series $F\in\Lambda\langle z/p\rangle$ and $A\ge0$, there is $s\in S$ with
\[
 p^A F-s\in {\mathsf E}^A S_B.
\]
\end{lemma}
\begin{proof}
The integral bounded image of $\Lambda\langle z/p\rangle$ is obtained by $p$-adic completion, since $z/p={\mathsf E}/p-1$. Every member of $S$ has a restricted expansion in $z/p$, obtained by multiplying its $j$-th coefficient by $p^j$. Conversely a bounded element of the chart closure, after a fixed power of $p$ if necessary, is a convergent sum $\sum r_j({\mathsf E}/p)^j$ with $r_j\in{A_{\mathrm{inf}}}$ tending to zero. Apply the bounded coefficient retraction of Lemma~\ref{f2:pr6:lem:extend} to replace $r_j$ by members of $S$. Expanding these in $z/p$ gives a restricted series. Translation by $1$ is an automorphism of the restricted power-series algebra, so a series can equally be expanded in ${\mathsf E}/p$. If it has zero image in the de Rham ring, successive division by ${\mathsf E}$ and reduction by $\theta$ show that all its ${\mathsf E}/p$ coefficients are zero. This proves injectivity, and the description of the constant term and $z$-separation follows in the analytic series ring. Finally truncate the restricted series in ${\mathsf E}/p$ at degree $A-1$. After multiplying by $p^A$ the truncated polynomial is integral over $\Lambda$ and the tail is divisible by ${\mathsf E}^A$ in $S_B$.
\end{proof}
\begin{lemma}[One Taylor denominator]\label{f2:pr7:lem:step}
Suppose $Y\in M_d(S_B)$, $gY=YG$, $G\in M_d({A_{\mathrm{inf}}})$, and $gz=[\epsilon]z$ with $g$ fixing $\Lambda$ and $\theta(z)$. Assume $G-I\in\delta_z M_d({A_{\mathrm{inf}}})$. If for a row of $Y$
\[
 p^cY_i-A=z^n W,\qquad A\in{A_{\mathrm{inf}}}^d,\quad W\in S_B^d,\quad n\ge1,
\]
then each component of $p^{v_p(n)+1}W$ belongs to $S+zS_B$.
\end{lemma}
\begin{proof}
Set $q=[\epsilon]$. Cancellation of the $Y$ terms gives
\[
 AG-gA=z^n\{(q^n-1)W+q^n(gW-W)-W(G-I)\}.
\]
The last two terms in braces are divisible by $\delta_z$ over ${{B^+}}$, by the divided difference on $S_B$ of Lemma~\ref{f2:pr6:lem:division} and the hypothesis on $G$. Multiply this equation by the integral unit from Lemma~\ref{f2:pr6:lem:z}, so that the first term becomes ${\mathsf E}\tau(p^{v_p(n)}+z\beta)W$. Since ${\mathsf E}=p+zr$ with $r\in S$, we obtain
\[
 z^n\tau\bigl(p^{v_p(n)+1}W+zD\bigr)\in{A_{\mathrm{inf}}}^d
\]
for some $D\in{{B^+}}^d$. Integral cancellation for $z^n\tau$ (Lemma~\ref{f2:pr6:lem:cancel}) shows that the bracket belongs to ${A_{\mathrm{inf}}}^d$. Applying the coefficient at $1$, which is the identity on $S_B$, proves the claim. Neither $G$ nor the auxiliary unit is required to have coefficients in $S_B$.
\end{proof}
\begin{theorem}[Radius at the lower frame]\label{f2:pr7:th:radius}
Assume the frame identities of Theorem~\ref{f2:pr6:th:frame}. For $N=p^l\ge3$, the standard-order module $M_l$ of the shifted frame has the following property. If $A\le N\delta$, then $p^{4\delta} M_l$ lies in the $S$-span of its elements $b$ whose invariant-form values at level zero are constant modulo ${\operatorname{Fil}}^A$ under the chart subgroup.
\end{theorem}
\begin{proof}
First replace $Z'$ by its coefficient retraction: $Z'Z={\mathsf E}^h I$ is unchanged. Reducing in the analytic chart at $z=0$ gives $Z'(0)Z(0)=p^h I$. Thus $B_0=Z(0)^{-1}\in\mathrm{GL}_d(K_0)$ exists. Set $Y=B_0Z=I+zW$. The covariance of $Z$ gives $gY=YG_g$. Also $Z'(gZ-Z)={\mathsf E}^h(G_g-I)$ is divisible by $\delta_z$ over ${{B^+}}$; the integral cancellation for ${\mathsf E}^h$ and $\delta_z$ (Lemma~\ref{f2:pr6:lem:cancel}) gives $\delta_z\mid G_g-I$ in ${A_{\mathrm{inf}}}$. Apply Lemma~\ref{f2:pr7:lem:step} successively to $Y$. At degree $n$ the denominator exponent increases by $1+v_p(n)$. Reduction modulo $z$ of an integral chart coefficient lies in $\Lambda$. It follows inductively that
\[
 Y=I+\sum_{n\ge1}p^{-c_n}A_n z^n,
 \quad c_n=n+v_p(n!)\le2n,\quad A_n\in M_d(\Lambda).
\]
The equality here is the identity of formal Taylor coefficients in the injective analytic chart; no convergence of the displayed series at the boundary beyond membership of $Y$ in $S_B$ is assumed.

Put $X=z^N/p^2$. Since $z/p$ belongs to the integral bounded chart, $X\in p\Lambda\langle z/p\rangle$ for $N\ge3$. Consequently evaluation at $X$ defines a homomorphism on $S[[X]]$ with values in the integral bounded chart. After applying $\varphi^l$ the preceding series becomes the value of a matrix $I+XF(X)$ over $S[[X]]$: its $n$-th coefficient is $p^{2n-c_n}\varphi^l(A_n)$. This equality follows from the Taylor coefficients and analytic injectivity. The formal matrix is a unit. Moreover ${\mathsf E}_l=p+z^N=p(1+pX)$. Absorb the factor $(1+pX)^{-b}$ into that unit and put $C=(p^b\varphi^l B_0)^{-1}$. We have factored the value matrix as $C\operatorname{ev}(V)$, with $V\in\mathrm{GL}_d(S[[X]])$ and $C$ fixed by the chart subgroup.

For an entry $F\in S[[X]]$, write
\[
 p^{2\delta}F(X)=p^{2\delta}\sum_{0\le n<\delta}F_nX^n
                    +p^{2\delta}X^\delta F_{\ge\delta}(X).
\]
At $X=z^N/p^2$, the polynomial part equals $\sum_{0\le n<\delta}p^{2(\delta-n)}F_nz^{Nn}\in S$. The tail equals $z^{N\delta}\operatorname{ev}(F_{\ge\delta})$. Since $N\delta\ge A$, it belongs to $p^A\Lambda\langle z/p\rangle$. Lemma~\ref{f2:pr7:lem:analytic} identifies its residue modulo ${\mathsf E}^A$ with that of an element of $S$.

Apply this entrywise to $V$ and $V^{-1}$. Choose matrices $M,M'\in M_d(S)$ such that modulo ${\mathsf E}^A$ in ${B^+}$
\[
 M\equiv p^{2\delta}\operatorname{ev}(V^{-1}),\qquad
 M'\equiv p^{2\delta}\operatorname{ev}(V).
\]
The columns of $M$ have values under $\operatorname{ev}(V)$ congruent to $p^{2\delta}$ times the columns of the identity. With $D=p^{4\delta}I-MM'$, we also have
\[
 \operatorname{ev}(V)D\equiv p^{4\delta}\operatorname{ev}(V)
 -p^{2\delta}I\,p^{2\delta}\operatorname{ev}(V)=0
 \pmod{{\mathsf E}^A}.
\]
These residues are fixed, and the chart subgroup preserves ${\mathsf E}^A B^+$. Multiplication by $C$ preserves the difference condition because $C$ is fixed and both $C$ and $C^{-1}$ are de Rham integral. The columns of $M,D$ in the shifted frame are therefore nearly invariant with the required orders. Finally, for every $x\in S^d$,
\[
 p^{4\delta}x=Dx+M(M'x).
\]
Both terms lie in the $S$-span of these columns. This proves the exact span assertion.
\end{proof}
\begin{lemma}[Taylor coefficients with depth]\label{f2:pr7:lem:taylor}
Let $l>0$, $p^l\ge3$, $A\le p^l\delta$. On the unramified chart every point $x$ of standard orders $\mathrm{std}_l$ has, for every $m$, an expansion
\[
 p^{4\delta}x=\sum_{n<m}{\mathsf E}^n\xi_n+{\mathsf E}^m x_m,
\]
where $x_m$ has standard orders $\mathrm{std}_l$, all $\xi_n$ have those orders, and their differences under the chart subgroup have order at least $A$ at zero and standard orders elsewhere.
\end{lemma}
\begin{proof}
Apply Theorem~\ref{f2:pr7:th:radius} and then the integral letter projector, which commutes with the subgroup. Express $p^{4\delta}x$ as a finite $S$-linear combination of the resulting nearly invariant vectors. Repeated Weierstrass division by ${\mathsf E}=z+p$ writes each coefficient as a polynomial in ${\mathsf E}$ with $\Lambda$ coefficients modulo ${\mathsf E}^mS$. The digits lie in the fixed constants, so the depth condition is preserved. The remaining vector is a combination over $S$ and has the shifted standard orders. This gives compatible coefficients for every $m$.
\end{proof}
\begin{lemma}[Coefficient extraction]\label{f2:pr7:lem:extract}
Let the right side of the preceding expansion with $m=N+1$ have order $o(u)$ at zero on jump $u$, where $o(u)\le A$. Then $\xi_N$ has order at least $A$ on every such jump with $o(u)>N$.
\end{lemma}
\begin{proof}
Fix a form on the jump. Its values on each $\xi_n$ and the remainder are integral at level zero, because $l>0$. The value on each $\xi_n$ is invariant modulo ${\operatorname{Fil}}^A$. If it has positive order, its invariant leading term in $C_p(j)$ for $j>0$ vanishes by Tate's fixed-vector theorem. Iterating shows it has order at least $A$. Now reduce the expansion modulo ${\mathsf E}$. If $o(u)>0$, the constant coefficient has positive order, hence order $A$. Remove it and divide by ${\mathsf E}$. The remaining expansion has order at least $o(u)-1$. Iterate $N$ times. This proves the claim for each form, and the other levels retain their standard orders. The same argument applies after projection to the trivial parameter side. It does not assert uniqueness of Taylor coefficients in the extension lattice.
\end{proof}
\begin{theorem}[Long-gap stop producer]\label{f2:pr7:th:gap}
Assume the unramified chart and lower frame input. Let $p^l\ge3$ and $A\le p^l\delta$. Suppose $p^\kappa$ kills the projection cokernel at $i[-l]$, ${\mathsf E}^s$ kills it at $i$, and the jumps at $i[-a]$, $0\le a<l$, are all at most $g$. Set
\[
 N=s+g\sum_{a=0}^{l-1}p^a<A.
\]
For every parameter $c$ there is a point over $p^{\kappa+4\delta}c$ of orders $\mathrm{std}_l$, raised to $A$ at zero on every jump $u<-N$. Its depth is at least $A$ at zero and $\mathrm{std}_l$ elsewhere.
\end{theorem}
\begin{proof}
Lift $c$ with pole allowance $s$. Multiply the resulting vector $y$ by the monic polynomial
\[
 F({\mathsf E})={\mathsf E}^s\prod_{a=0}^{l-1}(({\mathsf E}-p)^{p^a}+p)^g.
\]
It has degree $N$ and equals ${\mathsf E}^s\prod_{a<l}{\mathsf E}_a^g$. The resulting orders are $g-u$ for $a<l$ and $-u$ otherwise, in particular at least $\mathrm{std}_l$. Apply Lemma~\ref{f2:pr7:lem:taylor} through degree $N$. Lemma~\ref{f2:pr7:lem:extract} with $o(u)=\min(A,g-u)$ gives the stated raised orders of $\xi_N$. Project the expansion to the parameter lattice. Subtract the coefficients of $p^{4\delta}F({\mathsf E})c$ from the projected coefficients. These are still constants modulo depth $A$, and their expansion, with its remainder, is zero. The same extraction with order $A$ now gives
\[
 w=\operatorname{pr}(\xi_N)-p^{4\delta}c\in {\mathsf E}^A M_{l,\mathrm{triv}}.
\]
Here division by ${\mathsf E}^A$ stays in the actual shifted standard module: it changes only the zero-level order and the localized coordinates. The previous cut, shifted forward by $\varphi^l$, lifts $p^\kappa {\mathsf E}^{-A}w$ to a vector $v$ of shifted standard orders. Hence
\[
 x=p^\kappa\xi_N-{\mathsf E}^A v
\]
is over $p^{\kappa+4\delta}c$. The correction has order $A$ at zero and standard orders elsewhere. Its differences satisfy the same bounds by Galois stability of the order modules. This proves both orders and depth. In particular the approximation error has been removed, rather than charged as a new loss or left as an error in the parameter.
\end{proof}
Use opposite far windows $\mp\epsilon_i[\beta_i,\beta_i+V]$ and a common low window $[-\eta,\eta]$, where $\eta\ge1$ and $V+4\eta\le W$. The Tate-dual tensor jumps are $-u-u'-1$; they are bounded above by $\beta_i+W$, as are the two sides. This follows by checking two far jumps (opposite sign, their sum within $V$), two low jumps, and one of each. The added trivial parameters have jump zero.

We record the cut parameters, in which $b_*$ denotes a bound, not necessarily the global $B$:
\begingroup
\begin{align}
 n+\lfloor\log_p(2b_*)\rfloor+d_K G_*+(J+1+d_K)W&\le X,\label{legacy:eq:8.28a.8}\\
 12((J+1)X+\delta)&<\kappa,\label{legacy:eq:8.28a.9}\\
 2e b_*\le p^{J+1}\delta,\qquad 8e&\le p^{J+1},\label{legacy:eq:8.28a.10}\\
 \beta_i+s_i+W\le2b_*,\quad G_*&\le(p-1)n,\label{legacy:eq:8.28a.11}\\
 \beta_i+W&\le(p-3)s_0\quad(p\ge5),\quad s_i+W\le pn.\label{f2:pr7:eq:sizes}
\end{align}
\endgroup
A cut is of either of the following kinds: $s_i=0$ and the next $J$ letters have $\beta+W\le G_*$; or the chart is unramified, $p\ge5$, and $s_0-\kappa\le s_i<\beta_i$.
\begin{lemma}[Killing cuts]\label{f2:pr7:lem:kills}
At each such cut $p^\kappa {\mathsf E}^{s_i}$ kills the projection cokernels of both sides and of the Tate-dual side.
\end{lemma}
\begin{proof}
For the first kind use Lemma~\ref{f2:pr5:th:min} and Proposition~\ref{f2:pr5:th:sparse}. Modulo $p^{\kappa+1}$ one starts at all letters with $z^a$, $(p-1)a\le e(2b_*+\kappa)$. After $J$ backward steps the cost is at most $J(d_KG_*+G_* /(p-1))$ and the remaining exponent $j$ is at most $a/p^J+G_* /(p-1)$. Its removal costs $j+v_p(j!)\le2j$. Put $R_*=e/p^{J+1}\le1/8$. In fact the sharper bound $j\le 2R_*(2b_*+\kappa)+G_* /(p-1)$ follows from $p/(p-1)\le2$. The total is at most
\[
 Jd_KG_*+(J+2)G_* /(p-1)+4R_*(2b_*+\kappa).
\]
Thus $\kappa$ pays if $2Jd_KG_*+(2J+4)G_* /(p-1)+8R_*(2b_*)\le\kappa$. This follows from (\ref{f2:pr7:eq:sizes}) since the first two contributions are at most $(4J+4)X$, and the last at most $8\delta$. Pad with $p$ to $\kappa$. Removal of the modulus uses the unit $1-pv$ as in Theorem~\ref{f2:pr5:th:unram}. In the second kind Theorem~\ref{f2:pr5:th:unram} applies with pole $s_i$ and cost $\kappa$, since the upper jump bound is at most $(p-3)s_0\le(p-3)(s_i+\kappa)$.
\end{proof}
\medskip
\noindent\emph{Depth costs and ordinary stops.}
For a current cut $i$ and its nearest preceding cut $i[-l]$, $l\le2J+1$, put
\[
 D_i(a,u)=\begin{cases}s_i+\eta-u&a=0,\\ \eta-u&0<a\le l,\\-u&a>l.\end{cases}
\]
Raise the depth of the pole-$s_i$ point to this function by the depth operators of Proposition~\ref{f2:pr6:prop:depth}. The improved-order rule is that an originally positive order improves to the new depth, whereas a nonpositive one improves to at least the minimum of the new depth and zero. In particular the resulting own orders are bounded below by
\[
 O_i(a,u)=\begin{cases}
 D_i(a,u)& a=0,\ -s_i-u>0,\\
 \min(D_i(a,u),0)&a=0,\ -s_i-u\le0,\\
 \eta-u&0<a\le l,\ u<0,\\
 \min(\eta-u,0)&0<a\le l,\ u\ge0,\\ -u&a>l.
 \end{cases}
\]
The two conditions on each of the first four rows are joined by ``and.'' The actual standard points may have better orders. The cut condition $s_i=0$ or $s_i<\beta_i$ implies no jump in $[-s_i,-\eta)$, so these points have no more than an $\eta$ pole at zero and standard orders above it.

For the cost, all steps lie at levels $a<2J+2$ in the two intervals of radius $W+(s_i\text{ if }a=0)$ about $0$ and the signed far centre. The valuation sum over an interval of length $L$ inside $[-2b_*,2b_*]$, with zero assigned valuation zero, is at most $L/(p-1)+\lfloor\log_p(2b_*)\rfloor$ by counting multiples of successive powers. Thus for the two intervals the valuation part is at most $8n+2\lfloor\log_p(2b_*)\rfloor$; the difference and level part is at most $30(J+1+d_K)W$. In the unramified shifted case the possibly large radius at zero has level cost zero. Otherwise the radius is $W$. The bounds follow from $s_i+W\le pn$, $4W+2\le5W$ (here $W\ge4$) and $a\le2J+1$. The whole level costs at most $30X$, so the total is at most $60(J+1)X$. Including the initial cost $\kappa$ and even the possible extra $4\delta$, this is less than $25\kappa$. Pad the exponent to $25\kappa$ for every letter and either side.

For safety let
\[
 R_{l,t}(a,w)=\begin{cases}1&a<l,\\ t-w&a=l,\\-w&a>l.\end{cases}
\]
A move of order $o$ at a rest point of depth $d$ is safe with the dual multiplier $p^\kappa {\mathsf E}^t$ at $i[-l]$ if $o(a,u)+d(a,v)\ge R_{l,t}(a,u+v)$. Indeed the shifted dual point has orders $0$, $u+v+1-t$, $u+v+1$ in the three ranges. The sum is at least $1$, which is the safe rule \eqref{f2:eq:safe-sum}, obtained by divided difference and the Tate-target small-part criterion. This uses the finite pairing, not just a rational vanishing of cup products.

If the far signs between the two cuts are the same, up to windows contained in the low range, choose the side with nonpositive far sign as the resting side. Its standard point satisfies stop orders $\max(0,-u-\eta)$ below $l$ and $-u$ from $l$ onwards. The other side has $u\ge-\eta$ below $l$. The minimum of its current orders $-\eta-u$ at zero and $-u$ elsewhere with the shifted preceding ones, plus the rest depth $D_i$, dominates $R_{0,s_i}$: at zero use $-\eta-u+s_i+\eta-v=s_i-u-v$ (and the possible truncation to $0$ only requires $u\ge-\eta$); at the levels $0<a<l$ use $\min(-u,0)+\eta-v\ge-u-v$ since $u\ge-\eta$; at $a=l$ the preceding pole $\eta$ is paid by $\eta-v$. Above $l$ both orders are standard. This gives the ordinary safe stop.
\medskip
\noindent\emph{A long gap between cuts.}
\begin{proposition}[Long stop]\label{f2:pr7:prop:longstop}
Suppose the chart is unramified with $p\ge7$ and there is a pivot $i[-t]$, $0\le t<l$, with $l-t=J+1$. Suppose the preceding cut has shift zero and
\[
 \beta_{i[-t]}>s_0+\omega\sum_{a=0}^{J}p^a,
\]
where the $J$ intervening earlier windows are bounded by $\omega$, and $\eta\le\omega$. Suppose at all levels $a<l$ other than $t$ the far sign is opposite to the pivot sign or the window is contained in the low range. Then the side negative at the pivot has a stop over $p^{25\kappa}c$ with orders $\max(0,-u-\eta)$ below $l$ and $-u$ thereafter, and depth
\[
 d(a,u)=\begin{cases}2b_*&a=t,\\1&a<l,\ a\ne t,\\-u&a\ge l.\end{cases}
\]
The move of the other side from its preceding shifted cut point to its current cut point is safe.
\end{proposition}
\begin{proof}
At the pivot ${\mathsf E}^{s_0}$ kills the cokernel by the unramified multiplier, while the preceding cut supplies $p^\kappa$. The negative pivot side has upper jumps at most $\omega$ at the pivot and the preceding $J$ letters. Apply Theorem~\ref{f2:pr7:th:gap} with $A=2b_*$; the degree inequality and (\ref{f2:pr7:eq:sizes}) supply its hypotheses. All negative far jumps at the pivot lie below $-N$ in that theorem. Shift forward $t$ levels. At the pivot the desired stop orders follow from the raised order $2b_*$ on far jumps and the nonnegative standard order on the low jumps. At other levels below $l$ all jumps of the stop side are at least $-\eta$, so order zero suffices. From $l$ onwards the orders are standard. The depth from Frobenius shift is already $1$ below $t$ and $2b_*$ at the pivot. Raise the zero depths for $t<a<l$ to $1$ using the zero depth step of Theorem~\ref{f2:pr6:th:depth}. These steps belong to the window cost set; the total charge is included in $25\kappa$ above. This constructs the required stop.

The moving side has $u\le\eta$ at all nonpivot levels below $l$, and $u<\eta+2b_*$ at the pivot. Use its improved current orders $O_i$ and the shifted improved orders of the previous cut (whose shift is zero), taking the minimum. For $a<l$, $a\ne t$, these are nonnegative when $u\le\eta$: at zero use $s_i+\eta-u\ge0$ and at other levels use $\eta-u\ge0$. Adding depth $1$ proves the safe rule. At the pivot the moving order is at least $\min(0,\eta-u)$ (at zero there is the extra nonnegative $s_i$); adding $2b_*$ gives at least $1$. For $a\ge l$ the improved orders on both sides dominate $-u$ and the stop depth is $-v$. Hence the rule is $R_{l,0}$, available at the previous zero-shift cut. The construction works with either side as the negative pivot side.
\end{proof}
\medskip
\noindent\emph{Closing the walk.}
\begingroup
\begin{theorem}[Cut-window cup bound]\label{f2:pr7:th:cut}
Let the two integral crystalline sides have the stated windows and a finite pairing, and assume the cut-size inequalities \eqref{f2:pr7:eq:sizes}. Suppose every letter has a cut at most $2J+1$ steps before it and every cut gap is ordinary or satisfies Proposition~\ref{f2:pr7:prop:longstop}. Then $p^{51\kappa}$ kills the finite cup pairings of the two sides, at every coefficient depth.
\end{theorem}
\begin{proof}
At each cut take the standard points of both sides over $p^{25\kappa}$ times their parameters. At every other letter use the last cut point shifted by Frobenius. Thus the starting point of a move (the Frobenius of the collection) and the terminal point are identical off the cuts. At a cut let $l$ be the nearest preceding distance and use the stop just constructed. Move the resting side first from its preceding shifted point to the stop, then the opposite side to its current cut point, then the resting side to its current cut point. If the resting side is the second, insert a zero first move; otherwise insert a zero last move. This gives four alternating moves uniformly over all letters.

For the first nonzero move the minimum of the stop orders and shifted preceding ordinary orders is at least zero below $l$, at least $-u-\eta$ at $l$, and $-u$ above $l$. The shifted rest point has depth $1$ below $l$, $s_{i[-l]}+\eta-v$ at $l$, and at least $-v$ above $l$. The sum dominates $R_{l,s_{i[-l]}}$.

The middle move is safe by construction.

For the last move the minimum of the stop orders and of the current orders is $-u-\eta$ at zero, it is at least $\min(-u,\max(0,-u-\eta))\ge-u-\eta$ at the levels $0<a<l$, and it is $-u$ from $l$ onwards. The current rest depth is $D_i$, which equals $\eta-v$ at the levels $0<a\le l$. Their sum dominates $R_{0,s_i}$.

The final two cocycle differences satisfy the same rule: at zero the sum of the two depths is at least $s_i-u-v$ and at higher levels both dominate standard depths. On noncuts use the analogous shifted rule; the shift is the distance to the last cut, and both depths are at least $1$ before that level. These statements use the dual killer at the corresponding cut. Thus the end pair is safe and every move is safe.

The orthogonal letter idempotents let us add the moves: cross-letter pairings are zero. The starting sum is exactly Frobenius of the terminal sum (Frobenius moves the last cut one step forward except at a cut, where the preceding cut is used). Apply the explicit finite safe-path lemma (Theorem~\ref{f2:pr5:th:safe}). Its charge is the sum of the two parameter exponents and one dual killer, namely $25\kappa+25\kappa+\kappa=51\kappa$. The primitive of the cup is continuous and the argument applies at every finite coefficient depth. There is no factor involving the number of letters or the number of ambient eigensystems in the exponent.
\end{proof}
\endgroup

\begin{theorem}[Sparse thick letters]\label{f2:pr7:th:sparse}
Let thick letters have far start $b_1$ and thin letters $G_1$, with $0<G_1\le b_1$ and $G_1+V\le\eta$. Suppose $J\ge1$ and no three thick letters have two successive Frobenius gaps in $[1,J]$. Suppose either the chart is unramified with $p\ge7$ and $10p^J\eta\le b_1$, or all signs are constant and $8e\le p^{J+1}$. If
\[
 2e(b_1+5\eta)\le p^{J+1}\delta,\qquad
 20(J+1+d_K)\eta+\lfloor\log_p(2(b_1+5\eta))\rfloor\le X,
\]
then the finite cup exponent is at most $1000(\delta+(J+1)X)$ at the frame input.
\end{theorem}
\begin{proof}
Take $s_i=0$, $W=5\eta$, $b_*=b_1+W$, $G_*=G_1+W$, $n=6\eta$, $s_0=\lfloor(b_1+10\eta)/(p-3)\rfloor+1$ (only used if $p\ge5$), and $\kappa=12((J+1)X+\delta)+1$. The inequalities (\ref{f2:pr7:eq:sizes}) hold: $G_1\le\eta$, hence $G_*\le6\eta\le(p-1)n$, the cost term is at most $(6+6d_K+5(J+1+d_K))\eta+\log_p(2b_*)\le X$, and the remaining bounds follow from the two hypotheses and $\beta_i+W\le b_1+5\eta$ when $b_1\ge G_1$ (as in the actual data). Choose cuts at letters followed by $J$ thin letters. The first kind of Lemma~\ref{f2:pr7:lem:kills} applies.

For any $i$, if $i[-(J+1)]$ is not a cut, there is a thick letter $i[-a]$, $1\le a\le J$. If it is not itself a cut, it has a thick successor within $J$ steps. The sparse triple exclusion implies that its preceding $J$ letters are thin. Thus $i[-(a+J+1)]$ is a cut. So there is always a cut within $2J+1$ steps. If $l$ is the nearest preceding distance, any thick position $0<a<l$ must satisfy $l=a+J+1$: it is not a cut and hence produces a cut $a+J+1$ steps back as just proved, while $l<a+J+1$ would put this thick letter among the $J$ thin successors of the nearest cut. Therefore there is at most one noncurrent thick letter in the gap.

If there is no conflict of signs on thick letters, the gap is ordinary; in particular this covers all ramified constant-sign charts. Otherwise the only thick letters in the gap are $i$ and the older pivot $i[-t]$, $l-t=J+1$, with opposite signs. All other windows fit in the low window. At the pivot one may take $\omega=\eta$, and
\[
 s_0+\eta\sum_{a=0}^{J}p^a
 \le (b_1+10\eta)/4+1+2p^J\eta<b_1
\]
by $p\ge7$ and $10p^J\eta\le b_1$. Thus Proposition~\ref{f2:pr7:prop:longstop} applies. Finally $51\kappa\le1000(\delta+(J+1)X)$, since the integer in parentheses is positive. Invoke Theorem~\ref{f2:pr7:th:cut}.
\end{proof}
\begin{theorem}[Arbitrary pattern]\label{f2:pr7:th:any}
Let $K$ be unramified, $p\ge7$, $0<G_1\le b_1$, $V+4\eta\le W\le k_0$, $b_1<k_0p^2$ and $2G_1<k_0p$. For every thick/thin pattern and sign pattern the finite cup exponent is at most
\[
 10^4\bigl(k_0+\lfloor\log_p(2(b_1+W))\rfloor\bigr)
\]
at the frame input.
\end{theorem}
\begin{proof}
Choose $J=1$, $s_i=\max(0,\lfloor b_1/p\rfloor-7k_0)$ if the successor of $i$ is thick and zero otherwise. Set $b_*=b_1+W$, $G_*=G_1+W$, $n=k_0$, $\delta=4k_0$, $X=3k_0+\lfloor\log_p(2b_*)\rfloor$, $s_0=\lfloor b_1/p\rfloor+12k_0$ and $\kappa=12(2X+\delta)+1$. Here $d_K=0$. The cost condition is equality or weaker since $W\le k_0$; $G_*\le(p-1)k_0$ follows from $p\ge7$ and $2G_1<pk_0$; the depth condition follows from $2(b_1+W)\le4p^2 k_0$. Also $s_i+W\le pk_0$ and $\beta_i+s_i+W\le2b_*$. For the last height inequality, writing $q=\lfloor b_1/p\rfloor<pk_0$, we have $b_1+W\le pq+p+k_0$ and $(p-3)(q+12k_0)\ge pq-3pk_0+12(p-3)k_0\ge pq+p+k_0$. Thus (\ref{f2:pr7:eq:sizes}) holds.

Choose cuts exactly when $s_i<\beta_i$. A thin successor gives the first kind of cut; a thick successor gives the second because $s_0-s_i\le19k_0<\kappa$. Every thick letter is a cut since $s_i\le b_1/p<b_1$, and every letter with a thin successor is a cut. Consequently the nearest preceding cut is one or two steps back. If a two-step gap has opposite signs, $i$ is thick, $i[-1]$ is thin and not a cut, and $i[-2]$ has shift zero. Noncut means $G_1+7k_0\le q$. The pivot is $i$ and $\omega=G_1+W\le q-6k_0$. Since $q<pk_0$,
\[
 s_0+\omega(1+p)\le(p+2)q-(6p-6)k_0<pq\le b_1.
\]
The strict inequality follows from $2q<2pk_0<(6p-6)k_0$. This is the long gap. Otherwise the gap is ordinary. Theorem~\ref{f2:pr7:th:cut} applies, and $51(12(2X+4k_0)+1)\le10^4(k_0+\lfloor\log_p(2b_*)\rfloor)$. This proves the stated bound without a sparsity hypothesis in this branch.
\end{proof}

\medskip
We describe the charts for the coefficient places and the CM signs of their residue letters. In the next two propositions and Proposition~\ref{f2:pr5:th:letters}, $E$ denotes the CM field of Section~\ref{sec:scales}.
\begin{proposition}[Completion chart]\label{f2:pr7:prop:chart}
For each nonchosen coefficient place, identify the actual completion group with $G_{E_w}\subset G_{{\mathbb Q_p}}$. A chart with $e=e(E_w/{\mathbb Q_p})$ and $f_K=f(E_w/{\mathbb Q_p})$ has $ef_K=[G_{{\mathbb Q_p}}:G_{E_w}]$. The chart subgroup is the whole completion group. In the unramified case take ${\mathsf E}=z+p$; in the ramified case one can take a normalized Eisenstein polynomial for a uniformizer.
\end{proposition}
\begin{proof}
Choose a uniformizer $\pi$ and compatible $p$-power roots, giving $z=[\pi^\flat]$. Take the unramified coefficient ring $\Lambda$. Write the monic Eisenstein polynomial of $\pi$ over $K_0$ as $z^e+pC(z)$ with $C(0)$ a unit. Divide by the unit series $C(z)$, obtaining $\mathsf E=z^eU(z)+p$ with $U=C^{-1}$. Its image generates $\ker\theta$: modulo $p$ it is distinguished of tilt valuation $1$ and the standard primitive-element criterion applies. The subgroup fixes $\Lambda$ and $\theta(z)=\pi$.

For any integer $j$, and any $n$, $X^{p^n}-\pi$ is Eisenstein over $K$; hence there is an element of $G_K$ sending the chosen root to $\zeta_{p^n}^j\pi^{1/p^n}$. These closed conditions are nested as $n$ increases. Compactness gives an element acting on the entire root sequence with the desired compatible exponent. The same proof works for $j\in{\mathbb Z_p}$ by reduction modulo $p^n$. This is the chart Kummer action needed in Lemma~\ref{f2:pr6:lem:division}. No disjointness of the cyclotomic and Kummer towers is needed.

For the unramified case choose $\pi=-p$. The group index and residue Frobenius lift follow from the ordinary local field degree and inertia exact sequence. The chart's subgroup has index one, so restriction does not lose any $p$-power.
\end{proof}
\begin{proposition}[The prescribed ramified CM sign]\label{f2:pr7:prop:sign}
Write $E=\mathbb Q(\sqrt{-d},\zeta_{q_1})$, $16\mid q_0$, $q_0\mid q_1$, $d\equiv q_0/2-1\pmod{q_0}$, with the specified CM type given by the fixed quadratic embedding. The special places have their cyclotomic representatives congruent to $-1\pmod{q_0}$. For any $p\mid q_1d$, all embeddings in one local orbit whose complex places are special have the same CM sign.
\end{proposition}
\begin{proof}
If $p\mid q_1$, then $p\mid q_0$ for the prescribed $q_1=q_0 3^{l_0}2^s$. For odd such $p$, $-d\equiv1\pmod p$; at $2$, $-d\equiv1\pmod8$. Thus the quadratic field splits at $p$, so the local orbit fixes the quadratic sign. If $p=d$, the cyclotomic part is unramified. Its local action modulo $q_0$ belongs to the cyclic group generated by $d$. But $d^2\equiv1\pmod{q_0}$ and $d\not\equiv-1\pmod{q_0}$, so that group does not contain $-1$. If two special embeddings have opposite CM signs, their cyclotomic exponents modulo $q_0$ are $-1$ and $1$, respectively: the change to the conjugate representative reverses the exponent. Their ratio is $-1$, contrary to the local orbit. This proves the assertion. It is specific to the prescribed congruence and does not require the signs of all embeddings in a ramified orbit to agree.
\end{proof}
At a ramified coefficient place the conductor divides the prescribed power of $q_0d$, and $p\le kt$. Choose the sign of all residue letters from one special embedding in the orbit, when such an embedding exists, and choose either sign if none exists. Declare a letter thick if it has a special representative. Proposition~\ref{f2:pr7:prop:sign} makes its sign correct at every special representative. Other representatives of that letter may have different signs or be thin; their far windows fit in $[-2G,2G]$ in the actual small-prime branch. No identification of all those embeddings is needed.

If the conductor is prime to $p$, the completion is unramified, and the primitive Teichm\"uller root of order $p^{f_K}-1$ determines each embedding of the local field. Then the actual sign and thickness are read directly. All primes below $7$ divide the prescribed conductor. Proposition~\ref{f2:pr5:th:letters} gives the sparse thick-letter condition for $p\le kt$. This proves the required chart and sign reduction independently of the ambient attachment.
\begin{proposition}[Transfer of the prescribed sparse set to residue letters]\label{f2:pr5:th:letters}
Use the CM field $E=\mathbb Q(\sqrt{-d},\zeta_{q_1})$, the set $B$ of Section~\ref{sec:sparse-embeddings}, which is sparse up to $kt_0$, and the residue degree $f_w$ of $E_w/{\mathbb Q_p}$. Let $\zeta$ be a primitive $(p^{f_w}-1)$-st root in the coefficient field containing $E_w$. Label a residue letter thick when it is $g\zeta$ for an embedding $g$ whose complex place is in that sparse set. If $p\le kt_0$, no three thick letters can occur as $z,z^{p^a},z^{p^{a+b}}$ with $1\le a,b\le\lfloor\log_p h_2^3\rfloor$. If $p$ is prime to the conductor, the letter determines the full labelled embedding of $E$ in the local orbit, so both thickness and its CM sign are well-defined functions of the letter.
\end{proposition}
\begin{proof}
In a fixed embedding of $E$ in $\overline{{\mathbb Q_p}}$, let $\xi$ be the prime-to-$p$ part of $\zeta_{q_1}$: explicitly raise this primitive root to $p^{v_p(q_1)}$. Its order is $q_1/p^{v_p(q_1)}$. Since it is a prime-to-$p$ root of unity in the completion, it is the Teichm\"uller lift of an element of its residue field, hence is a power of $\zeta$. If there were three thick letters as in the statement, choose witnessing embeddings $g_0,g_1,g_2$. The relations on $\zeta$ imply
\[
 g_1\xi=(g_0\xi)^{p^a},\qquad g_2\xi=(g_0\xi)^{p^{a+b}}.
\]
On passing to the associated complex places these give precisely the two short-arc congruences modulo the prime-to-$p$ part of $q_1$, with the signs allowed in \eqref{eq:sparsity}. The size relation $h_2^3\le(2^s)^{12}$ gives $\lfloor\log_p h_2^3\rfloor\le12s$, and $2\cdot12s<l_0$ since $l_0\ge27s$. Thus $0<a<a+b<l_0$, in the forbidden sparse range. This contradiction is valid even for repeated letters because \eqref{eq:sparsity} excludes repetitions under the same congruences.

Away from the conductor the completion is unramified. Its unramified field is generated by the Teichm\"uller roots of order dividing $p^{f_w}-1$. If two embeddings agree on the primitive root $\zeta$, they agree on that unramified field, hence on $E$. This proves the second assertion.  At those primes the thin jumps, whose far start is $G+\delta$, fit in $[-2G,2G]$ by $\delta+W\le G$, while the thick far windows remain separate.
\end{proof}

\medskip
\noindent\emph{The low-jump alternatives.}
The generic no-multiple branch requires a zero-defect assertion for the string slots, not just a colength bound obtained by counting every slot as one low jump. Here we supply the nonpositive-side walk.
\begin{lemma}[Nonpositive side]\label{f2:pr7:lem:nonpos}
On an unramified chart with $p\ge5$, let one side have jumps in $[-\eta,0]$ and the other in the opposite-window pattern. Suppose ${\mathsf E}^{a_0}$ kills the first (general) side and the Tate-dual side and $p$ divides no nonzero integer within $6(a_0+\eta+W)$ of $0,\pm\beta_i$. Then all their finite cups vanish.
\end{lemma}
\begin{proof}
Set $t=a_0+\eta$. The general side starts with pole $a_0$, and the depth at zero can be raised for free to $a_0+t-u$ since all steps are in the stipulated gap. Its improved orders have pole at most $t$.

The nonpositive side has all upper jumps at most zero, so the unramified multiplier with height zero gives a lift without pole. Its depth can be raised for free to $a_0+t-u$ at zero. At all higher levels both points have standard orders. At every letter the preceding distance is one.

If the general side is down, the nonpositive side is up as well (its jumps are at least $-t$); the general standard point is an ordinary stop and the preceding nonpositive point has zero pole. The safety check is the order inequality of the ordinary stop, with zero preceding pole on that side.

If the general side is up, use the nonpositive side as a stop. Shift its preceding no-pole point by Frobenius. It already has depth at least $a_0+t-u$ at level one and standard depth beyond; at zero it has depth $1$. Raise the zero-level depth for free to $a_0+t-u$ using the low gap, without changing its higher depths. At zero all its jumps are nonpositive and the stop order $\max(0,-u-t)$ is zero. At level one and above its own orders are standard. Thus it supplies the ordinary stop with depth also $t-u$ at level one. The other side has pole at most $t$, and the ordinary safe inequalities apply.

In both cases the first and third moves use the shifted and unshifted dual lift of pole $a_0$, respectively. The no-pole side needs only depth $a_0+t-u$ at zero, so the end pair is safe. All scales are one, hence Theorem~\ref{f2:pr5:th:safe} gives the unscaled finite cup vanishing. This proof uses the integral height-zero projection multiplier, not the assertion that all small torsion extensions are crystalline.
\end{proof}
For the other zero-loss alternative, if both supports avoid $[-a_0,0)$, Theorem~\ref{f2:pr6:th:gap} with $\kappa=d_K=0$ applies and gives zero defect. Otherwise Theorem~\ref{f2:pr6:th:few}, at the same gap and height conditions, bounds the colength of the universal parameter submodule. After restricting scalars to ${\mathbb Z_p}$, the number of labelled embeddings above each letter weights the multiplicity, not the size of any ambient family. Summing multiplicities over letters counts each coefficient embedding once. Division by the coefficient degree (equivalently normalization by ${\operatorname{length}}_{\mathcal O}(\mathcal O/p)$) yields
\[
 \frac{{\operatorname{length}}_{\mathcal O}(Z_f(L)/C_w(L))}{e_p}
 \le [K:{\mathbb Q_p}]11\{\mu(a_0+1)+\rho(W+1)\},
\]
where $\rho=\operatorname{rank}_{\mathcal O}L$ and $\mu$ bounds the actual number of low jumps per coefficient embedding. The single submodule constructed in Theorem~\ref{f2:pr6:th:few} works for all paired classes. This is the required distinction between uniform cup-exponent loss and low-jump colength loss.

\begin{proposition}[Integral frames for the finite cup tests]\label{r3:hyp:period-binding}
Let $Y\in\mathcal C_w$, and let $L^D$ be the fixed dual lattice with the labelled jump support prescribed in Section~\ref{sec:local-galois}. The universal extensions of their finite-condition cocycles and the extension attached to each equivariant finite pairing have the lower and upper frames of Theorems~\ref{f2:pr8:th:frame} and~\ref{f2:pr6:th:frame} on the prescribed chart. Their projections, kernel order modules, coefficient letters and finite pairings agree with those used in the depth and safe-path calculations above. Under the numerical and window conditions of Theorem~\ref{f2:pr6:th:few}, its fixed-side submodule works for every $Y$, every pairing and every finite coefficient depth. Under the cut conditions of Theorem~\ref{f2:pr7:th:cut}, the exponent $51\kappa$ works at every finite coefficient depth. At a chosen coefficient place these conclusions descend from the specified tame chart without a further power of $\ell$.
\end{proposition}
\begin{proof}
Put $p=\ell$ and let $K$ be the chart field.  For $Z=Y$ or $L^D$,
use the universal extension $X_Z=Z\oplus P_Z$ of
Section~\ref{sec:local-galois}, with $P_Z=Z_f(Z)$ at the coefficient
place.  Lemma~\ref{f2:lem:Zf-free} and
Proposition~\ref{f2:prop:universal-side}(i)--(iv), proved below,
give its finite free parameter lattice, crystalline period matrix,
labelled jumps and kernel order conditions.  When $P_Z$ is first
defined over $G_w$, apply that proof to its restricted linear family
of crystalline cocycles on $G_K$: the quotient construction and
basis-wise period lifts work for this family without requiring it
to exhaust $Z_f(Z|_{G_K})$.  The inclusion $Z\to X_Z$ and the
projection $X_Z\to P_Z$ are integral.  The coordinate retraction of
Theorem~\ref{f2:pr6:th:frame} is natural for these maps, so retraction
preserves the parameter of a lift and the kernel condition of a
divided difference.

Fix $h\ge1$ and an equivariant pairing
$P:Y\otimes_{\mathcal O}L^D\to(\mathcal O/p^h)(1)$.
Take the integral pairing side $X_b=W\oplus\mathcal O$ of
Proposition~\ref{f2:prop:pairing-side}(i), with
$W=\operatorname{Hom}_{\mathcal O}(Y\otimes L^D,\mathcal O(1))$
and $b\in W$ lifting $P$.  Its jumps at a coefficient embedding are
$0$ and $-u-v-1$ for jumps $u,v$ at that same embedding; they do not
depend on $h$.  Apply the lower-frame theorem to this integral
lattice.  Its final frame equations contain no power of $p$
depending on the denominators of the rational section
$(-p^{-h}b,1)$.

The integral evaluation map needed by the safe rule is
\[
 \mathcal B:X_b\otimes Y\otimes L^D\longrightarrow\mathcal O(1),
 \qquad \mathcal B((w,a),t)=(p^h w+a b)(t).
\]
For $g\in G_K$ one has
\[
 p^h(gw+a c_b(g))+a b=g(p^h w+a b),
\]
so $\mathcal B$ is equivariant with the Tate action on its target. Reducing at the parameter $a=1$ modulo $p^h$ recovers exactly $P$. If a point $\nu=(\nu_W,p^\kappa)$ of $X_b$ is used in the order calculation, then
\[
 \mathcal B(\nu,t)=p^h\nu_W(t)+p^\kappa b(t)
                 \equiv p^\kappa P(t)\pmod{p^h}.
\]
Consequently the divided-difference small-part calculation is the calculation for the specified finite pairing. Composing with a $\Z_p$-basis of $\operatorname{Hom}_{\Z_p}(\mathcal O,\Z_p)$ detects the full $\mathcal O/p^h$-valued cup class; the coefficient pairing introduces no denominator.

We describe the letter decomposition in these same lattices. Enlarge the coefficient ring, if needed, to contain the unramified constants $\Lambda=W(\mathbb F_{p^f})$ of the chart. The finite etale algebra
\[
 \Lambda\otimes_{\Z_p}\mathcal O\simeq
       \prod_{i:\Lambda\hookrightarrow\mathcal O}\mathcal O
\]
has orthogonal integral idempotents $e_i$, with $\sum_i e_i=1$. These are also the coefficient projectors on the period modules of $Y,L^D,X_Y,X_{L^D},X_b$. All inclusions and projections commute with them. Frobenius permutes them, and the period pairing satisfies
\[
 \mathcal B(e_i\nu,e_jy\otimes e_kz)=0
 \quad\hbox{unless }i=j=k.
\]
One can check integrality directly by choosing a generator of the residue-field extension: its distinct conjugates have unit differences, so the Lagrange interpolation denominators of the projectors are units. Thus the decomposition is available before reduction modulo $p^h$, with the same projectors at every depth.

The construction of the fixed-side submodule in Theorem~\ref{f2:pr6:th:few} can now be made before choosing $Y$, $P$ or $h$. For each letter $i$ let $\delta_i(a,u)$ be the depth function specified there, and let $D_i$ be the image in the constant parameters of the points of $N_S^{\rm loc}(X_{L^D})$ at $i$ which have no pole and depth at least $\delta_i$. With $\operatorname{const}_i(c)=e_i(1\otimes c)$, take
\[
 V=\bigcap_i\operatorname{const}_i^{-1}(D_i)
       \subseteq Z_f(L^D).
\]
For the length calculation it is enough to regard this as a $\Z_p$-submodule. It involves only the fixed side, its chart and its depth functions. If $c\in V$, the definition supplies the fixed-side points at all letters. The unramified projection multiplier supplies the other-side points over any prescribed parameter and the third-side points over $1$. Its hypotheses concern the jump bounds $u$, $v$ and $-u-v-1$ just verified; none concerns the depth $h$ or the chosen lift $b$. The zero-cost depth operations, pole removal and the order inequalities in the proof of Theorem~\ref{f2:pr6:th:few} therefore supply its safe stops for this $Y$ and this $P$. The four moves and the final pair are safe for the exact finite pairing by the preceding evaluation identity. Hence their cup vanishes. Since $Y,P,h$ were arbitrary after $V$ was fixed, $V\subseteq C_w(L^D)$. Taking its $\mathcal O$-span, if necessary, preserves this inclusion and cannot increase the colength.

For completeness, the simultaneous construction at cuts has the same order of choices. Let $l(i)>0$ be the distance from $i$ to the nearest preceding cut and put $d(i)=0$ at a cut and $d(i)=l(i)$ elsewhere. If $x_i$ denotes the chosen point at a cut, extend it to all letters by
\[
 \widetilde x_i=\varphi^{d(i)}x_{i[-d(i)]}.
\]
The relation $l(i)=1+d(i[-1])$ gives
\[
 \varphi\sum_i\widetilde x_i
      =\sum_i\varphi^{l(i)}x_{i[-l(i)]}.
\]
Thus off the cuts the initial and terminal points coincide. At a cut the ordinary stop or the long stop already constructed above gives three nonzero moves; insert a zero first or last move so that the four moves alternate in the same order at every letter. Orthogonality of the $e_i$ permits summation of these paths without cross terms. The two parameters are multiplied by $p^{25\kappa}$ and the third-side projection by $p^\kappa$, giving the exponent $51\kappa$. All these points lie in the integral extensions constructed at this depth. A compatible choice of frames or points as $h$ varies is unnecessary: the conclusion quantifies over all $h$ with the same exponent and the same fixed-side submodule.

At a chosen coefficient place the prescribed extension has degree
\[
 e'f',\qquad e'=\operatorname{lcm}_{1\le a\le r}(p^a-1),
 \quad f'=\operatorname{lcm}(1,\ldots,r).
\]
The inequality $p>r$ makes this degree prime to $p$. The stated period type becomes crystalline on that chart. Restriction followed by corestriction multiplies the finite cup class by $e'f'$, a unit, so vanishing or the indicated cup exponent descends. Extension of the coefficient ring also detects vanishing: a coefficient extension is finite free with a basis containing $1$, and therefore induces a split injection on the finite Tate coefficient modules and on their cohomology. Normalized lengths are unchanged by that extension. This gives the prescribed lattices, pairings and length normalization at the original place.
\end{proof}

\begingroup
\subsubsection{Finite-condition extensions and the period-ring comparison}\label{f2:sec:attachment}
Section~\ref{f2:sec:period-rings} is written for lattices, sides and frames. We compare the lattices of the class $\mathcal C_w$, their universal finite-condition extensions, the fixed sides $L^D$ and the extensions attached to the pairings, all constructed in Section~\ref{sec:local-galois}, with the period-ring objects used in the cup tests defining $C_w(L^D)$. Theorem~\ref{f2:thm:attachment} collects the result.

Fix a prime $\ell$, a place $w\mid\ell$ of $E$ and the chart $e_w$. The coefficient ring is $\mathcal O$, with fraction field $F$ and $e_c=[F:\Q_\ell]$. By Section~\ref{sec:local-galois} the field $F$ is normal over $\Q_\ell$ and contains the conjugates of $e_w(E)$. Put $G_w=G_{E_w}$. The \emph{chart field} $K$ is $E_w$ if $\ell\nmid M$, and it is the tame field $K'$ of the paragraph on the tame chart in Section~\ref{f2:sec:period-rings} if $\ell\mid M$. In this subsection an \emph{$\mathcal O$-lattice} over a finite extension $K$ of $\Q_\ell$ is a finite free $\mathcal O$-module $Y$ with a continuous $\mathcal O$-linear action of $G_K$ for which $Y[1/\ell]$ is crystalline. It is a lattice in the sense of Section~\ref{f2:sec:period-rings} by restriction of scalars. A \emph{coefficient embedding} is an embedding $\gamma\colon F\to\overline{\Q}_\ell$, and the jumps of $Y$ at $\gamma$ are the jumps of the filtered $\overline{\Q}_\ell$-vector space $D_{\mathrm{dR}}(Y[1/\ell])\otimes_{K\otimes F}\overline{\Q}_\ell$, where $K$ maps by the chart and $F$ by $\gamma$. These are the labelled jumps of Section~\ref{sec:local-galois}.

\paragraph{Finite-condition cocycles and the universal extension.}
For an $\mathcal O$-lattice $Y$ over $K$ put $V=Y[1/\ell]$ and
\[
 Z_f(Y)=\{c\in Z^1(G_K,Y):\ \text{the class of }c\text{ in }H^1(G_K,V)\text{ lies in }H^1_f(K,V)\}.
\]
\begin{lemma}[Finite-condition cocycles]\label{f2:lem:Zf-free}
Let $Y$ be an $\mathcal O$-lattice over $K$ of rank $\rho$.
\begin{enumerate}
\item[(i)] The $\mathcal O$-module $Z_f(Y)$ is finite and free, the quotient $Z^1(G_K,Y)/Z_f(Y)$ is torsion free, and
\[
 \operatorname{rank}_{\mathcal O}Z_f(Y)=\rho+\dim_FD_{\mathrm{dR}}(V)/\operatorname{Fil}^0D_{\mathrm{dR}}(V)\le(1+[K:\Q_\ell])\rho .
\]
\item[(ii)] If $\mathcal O'$ is the ring of integers of a finite extension of $F$, then $Z_f(Y\otimes_{\mathcal O}\mathcal O')=Z_f(Y)\otimes_{\mathcal O}\mathcal O'$.
\item[(iii)] If $K_1$ is a finite extension of $K$, restriction maps $Z_f(Y)$ into $Z_f(Y|_{G_{K_1}})$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The group $H^1(G_K,Y)$ is a finitely generated $\mathcal O$-module \cite[Ch.~VII]{NSW}, and the coboundaries are a quotient of $Y$. Hence $Z^1(G_K,Y)$ is finitely generated. It is a submodule of the torsion-free module of maps from $G_K$ to $Y$, so it is free. A continuous cocycle with values in $V$ has compact image, so $Z^1(G_K,Y)\otimes F=Z^1(G_K,V)$, and $Z_f(Y)$ is the intersection of $Z^1(G_K,Y)$ with the preimage $Z^1_f(V)$ of $H^1_f(K,V)$ in $Z^1(G_K,V)$. This preimage is an $F$-subspace. The first two assertions follow. The coboundaries have dimension $\rho-\dim_FV^{G_K}$, and $\dim_FH^1_f(K,V)=\dim_FV^{G_K}+\dim_FD_{\mathrm{dR}}(V)/\operatorname{Fil}^0$ by \cite[Cor.~3.8.4]{BlochKato}. The sum is the rank. The module $D_{\mathrm{dR}}(V)$ is free of rank $\rho$ over $K\otimes_{\Q_\ell}F$, which gives the inequality.

(ii) The ring $\mathcal O'$ is a finite free $\mathcal O$-module, so $Z^1(G_K,Y\otimes\mathcal O')=Z^1(G_K,Y)\otimes\mathcal O'$, and $H^1_f(K,V\otimes_FF')=H^1_f(K,V)\otimes_FF'$ because $B_{\mathrm{cris}}\otimes(V\otimes_FF')=(B_{\mathrm{cris}}\otimes V)\otimes_FF'$. Both sides of the asserted equality are submodules of $Z^1(G_K,Y)\otimes\mathcal O'$ with torsion-free quotient and with the same span over $F'$, so they are equal.

(iii) The space $H^1_f$ is the kernel of $H^1(K,V)\to H^1(K,B_{\mathrm{cris}}\otimes V)$, and this map commutes with restriction.
\end{proof}

\begin{proposition}[The universal extension is a side]\label{f2:prop:universal-side}
Let $Y$ be an $\mathcal O$-lattice over $K$, put $P_Y=Z_f(Y)$, and let $X_Y=Y\oplus P_Y$ with the action $g(y,c)=(gy+c(g),c)$ of Section~\ref{sec:local-galois}.
\begin{enumerate}
\item[(i)] $X_Y$ is an $\mathcal O$-lattice over $K$, and $0\to Y\to X_Y\to P_Y\to0$ is a side in the sense of Section~\ref{f2:sec:period-rings} with parameter lattice $P_Y$.
\item[(ii)] The sequence $0\to D_{\mathrm{dR}}(V)\to D_{\mathrm{dR}}(X_Y[1/\ell])\to P_Y\otimes K\to0$ is exact and strictly compatible with the filtrations. At every coefficient embedding the jumps of $X_Y$ are the jumps of $Y$ and the jump $0$ with the additional multiplicity $\operatorname{rank}_{\mathcal O}P_Y$.
\item[(iii)] Let $M_Y$ be a period matrix of $Y$ and let $c_1,\dots,c_n$ be a $\Z_\ell$-basis of $P_Y$. There are $b_1,\dots,b_n\in Y\otimes B_{\max}$ with $c_j(g)=gb_j-b_j$ for $g\in G_K$, and
\[
 M_X=\begin{pmatrix}M_Y&-b\\0&1\end{pmatrix},\qquad b=(b_1,\dots,b_n),
\]
is a period matrix of $X_Y$ in the basis of $X_Y$ formed by the basis of $Y$ and the $c_j$.
\item[(iv)] Let $x\in Y\otimes A_{\mathrm{inf}}[1/\tau][D^{-1}]$ and let $c(a,u)$ be an order function which does not increase with $u$. Then $x$ has orders at least $c$ as a point of $X_Y$ if and only if it has orders at least $c$ as a point of $Y$. In particular the kernel points of the side are the points of $N_R^{\rm loc}(Y)$, with the same orders.
\item[(v)] Let $x=(u,\ell^\kappa c)$ be a point over $\ell^\kappa c$, with $c\in P_Y$. Then for every $g\in G_K$
\[
 (g-1)x=\ell^\kappa c(g)+(g-1)u\in Y\otimes A_{\mathrm{inf}}[1/\tau][D^{-1}].
\]
This is the element $\Delta_gx$ defined before Theorem~\ref{f2:pr5:th:safe} for the cocycle $a=c$ and $e_1=\kappa$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) For $c\in P_Y$ let $E_c=V\oplus F$ with $g(y,a)=(gy+ac(g),a)$. Its class is the class of $c$, which lies in $H^1_f(K,V)$, and an extension of the trivial representation by a crystalline representation is crystalline exactly when its class lies in $H^1_f$ \cite[Section~3]{BlochKato}. For an $\mathcal O$-basis $c_1,\dots,c_s$ of $P_Y$ the map
\[
 \bigoplus_jE_{c_j}\longrightarrow X_Y[1/\ell],\qquad(y_j,a_j)_j\longmapsto\Bigl(\sum_jy_j,\ \sum_ja_jc_j\Bigr)
\]
is surjective, and it is equivariant because $(\sum_ja_jc_j)(g)=\sum_ja_jc_j(g)$. A quotient of a crystalline representation is crystalline. The group acts trivially on $P_Y$, which is free by Lemma~\ref{f2:lem:Zf-free}.

(ii) The functor $D_{\mathrm{dR}}$ is exact on de Rham representations and strictly compatible with the filtrations, and $D_{\mathrm{dR}}(P_Y[1/\ell])=P_Y\otimes K$ has the jump $0$ only.

(iii) The functor $D_{\mathrm{cris}}$ is exact on crystalline representations, so the invariant vector $c_j\otimes1$ of $P_Y\otimes B_{\max}$ lifts to an invariant vector of $X_Y\otimes B_{\max}$. Write the lift as $(-b_j,c_j)$. Its invariance is the identity $-gb_j+c_j(g)=-b_j$. The columns of $M_Y$, extended by zero, and the vectors $(-b_j,c_j)$ are a $K_0$-basis of $D_{\mathrm{cris}}(X_Y[1/\ell])$.

(iv) By (ii) every form of $Y$ which vanishes on $\operatorname{Fil}^{u+1}D_{\mathrm{dR}}(V)$ is the restriction of a form of $X_Y$ which vanishes on $\operatorname{Fil}^{u+1}D_{\mathrm{dR}}(X_Y[1/\ell])$, and every such restriction has this property. The description of the order conditions in the paragraph on orders of Section~\ref{f2:sec:period-rings} gives the equivalence at every jump $u$ of $Y$. If $0$ is not a jump of $Y$, the forms of $Y$ which vanish on $\operatorname{Fil}^1D_{\mathrm{dR}}(V)$ are those which vanish on $\operatorname{Fil}^{u'+1}D_{\mathrm{dR}}(V)$ for the largest jump $u'<0$ of $Y$, or they are zero if there is no such jump. Since $c(a,u')\ge c(a,0)$, the condition of $X_Y$ at the jump $0$ follows from the conditions of $Y$.

(v) This is the definition of the action.
\end{proof}

\paragraph{The extension attached to a pairing.}
Let $Y$ and $Y'$ be $\mathcal O$-lattices over $K$ and let $P\colon Y\otimes_{\mathcal O}Y'\to(\mathcal O/\ell^h)(1)$ be an equivariant $\mathcal O$-bilinear pairing. As in Section~\ref{sec:local-galois} put $W=\operatorname{Hom}_{\mathcal O}(Y\otimes_{\mathcal O}Y',\mathcal O(1))$, let $b\in W$ be a lift of $P$, let $c_b(g)=\ell^{-h}(gb-b)$ and let $X_b=W\oplus\mathcal O$ with $g(w,a)=(gw+ac_b(g),a)$.
\begin{proposition}[The third side]\label{f2:prop:pairing-side}
\begin{enumerate}
\item[(i)] $X_b$ is an $\mathcal O$-lattice over $K$, the sequence $0\to W\to X_b\to\mathcal O\to0$ is a side with parameter lattice $\mathcal O$, and $s=(-\ell^{-h}b,1)$ is an invariant vector of $X_b[1/\ell]$. At a coefficient embedding $\gamma$ the jumps of $X_b$ are $0$ and the numbers $-u-v-1$, where $u$ is a jump of $Y$ at $\gamma$ and $v$ is a jump of $Y'$ at $\gamma$.
\item[(ii)] Let $\nu=(\nu_W,\ell^\kappa)$ be a point of $N_R^{\rm loc}(X_b)$ over $\ell^\kappa\in\mathcal O$, and put $\nu'=\nu_W+\ell^{\kappa-h}b$. Let $k$ be a kernel point of a side with kernel $Y$, with orders at least $o(a,u)$, and let $y'$ be a point of a side with kernel $Y'$, with depth at least $d(a,v)$. Suppose that the orders of $\nu'$ do not increase with the jump, that
\begin{equation}\label{f2:eq:safe-sum-O}
 \operatorname{ord}_a(\nu';-u-v-1)+o(a,u)+d(a,v)\ge1\qquad(a\ge0)
\end{equation}
for every coefficient embedding $\gamma$ and all jumps $u$ of $Y$ and $v$ of $Y'$ at $\gamma$, and that $k$, $y'$ and $\nu$ have nonnegative orders at the levels $a<0$. Then for every $g\in G_K$ the element $\ell^\kappa P(k,(g-1)y')$ of $(\mathcal O\otimes W_h(C^\flat))(1)$ lies in the image of $(\mathcal O\otimes W(\mathfrak m^\flat))(1)$. The same holds with the two sides exchanged, and for $\ell^\kappa P((g-1)y,g(g'-1)y')$ when \eqref{f2:eq:safe-sum-O} holds with the two depths in place of $o$ and $d$.
\item[(iii)] Let $a$ and $a'$ be cocycles of $G_K$ with values in $Y$ and in $Y'$. The class $a\cup_Pa'$ in $H^2(G_K,(\mathcal O/\ell^h)(1))$ is zero if and only if the class $a\cup_{\lambda P}a'$ in $H^2(G_K,(\Z/\ell^h)(1))$ is zero for every $\Z_\ell$-linear map $\lambda\colon\mathcal O\to\Z_\ell$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The cocycle identity for $c_b$ and the invariance of $s$ are computed in Section~\ref{sec:local-galois}. The lattice $W$ is crystalline because $Y$ and $Y'$ are, and the extension $X_b[1/\ell]$ is split by $s$, so $X_b$ is crystalline. One has $D_{\mathrm{dR}}(W[1/\ell])=\operatorname{Hom}_{K\otimes F}\bigl(D_{\mathrm{dR}}(Y[1/\ell])\otimes_{K\otimes F}D_{\mathrm{dR}}(Y'[1/\ell]),D_{\mathrm{dR}}(F(1))\bigr)$ with its filtration, and $F(1)$ has the jump $-1$ at every coefficient embedding. Tensoring with $\overline{\Q}_\ell$ over $K\otimes F$ along $\gamma$ gives the jumps $-u-v-1$ with $u$ and $v$ at the same $\gamma$. The quotient $\mathcal O$ adds the jump $0$.

(ii) The proof of Lemma~\ref{f2:lem:safe-rule} applies with the following changes. The vector $\ell^h\nu'-\ell^\kappa b=\ell^h\nu_W$ lies in $\ell^hW\otimes R[1/\tau][D^{-1}]$, so $\ell^\kappa P(k,k')\equiv(\ell^h\nu')(k\otimes k')$ modulo $\ell^h$ for kernel points $k$ and $k'$. Put $k'=(g-1)y'$ and $\Delta'=k'/\delta_z$, a kernel point with orders at least $d$ by Lemma~\ref{f2:pr6:lem:division}, and $y=(\ell^h\nu')(k\otimes\Delta')\in(\mathcal O\otimes R[1/\tau][D^{-1}])(1)$. The evaluation $W\otimes_{\mathcal O}Y\otimes_{\mathcal O}Y'\to\mathcal O(1)$ is equivariant and $\mathcal O$-linear. The composite of a form of $\mathcal O(1)$ with it is therefore a form of the tensor product over $\mathcal O$ which vanishes on $\operatorname{Fil}^0$. The de Rham module of a tensor product over $\mathcal O$ is the tensor product over $K\otimes F$ of the de Rham modules, and $K\otimes F$ is a product of fields indexed by the orbits of the coefficient embeddings. The form is therefore a combination of products $\nu_i\otimes\nu_j\otimes\nu_l$ of forms which belong to one coefficient embedding and whose jumps satisfy $w+u+v\le-1$. By \eqref{f2:eq:safe-sum-O} and the monotonicity of the orders of $\nu'$, every form of $\mathcal O(1)$ has order at least $1$ on $y$ at the levels $a\ge0$ and order at least $0$ at the levels $a<0$. As a lattice, $\mathcal O(1)$ is a direct sum of copies of $\Z_\ell(1)$, so $y\in N_R(\mathcal O(1))$ and Theorem~\ref{f2:pr6:th:frame} gives $\tau y\in(\mathcal O\otimes R)(1)$. Hence $(\ell^h\nu')(k\otimes k')=z\,\tau y$ lies in $z(\mathcal O\otimes R)(1)$, and $z\in W(\mathfrak m^\flat)$. The other two assertions have the same proof.

(iii) Choose a $\Z_\ell$-basis of $\operatorname{Hom}_{\Z_\ell}(\mathcal O,\Z_\ell)$. It identifies the Galois module $(\mathcal O/\ell^h)(1)$ with a direct sum of $e_c$ copies of $(\Z/\ell^h)(1)$, and $H^2$ commutes with finite direct sums.
\end{proof}
By (ii) and (iii), a move which satisfies \eqref{f2:eq:safe-sum-O} is safe in the sense of the cochain calculation preceding Theorem~\ref{f2:pr5:th:safe} for each of the pairings $\langle\ ,\ \rangle=\ell^\kappa\lambda P$, because the image of $W(\mathfrak m^\flat)$ in $W_h(C^\flat)$ lies in the subgroup $\mathfrak I$ defined there. Lemma~\ref{f2:lem:safe-rule} is the case $\mathcal O=\Z_\ell$. The condition \eqref{f2:eq:safe-sum-O} involves pairs of jumps at one coefficient embedding only. The order rule \eqref{f2:pr6:eq:safe} is used in this form in the proofs of Section~\ref{f2:sec:period-rings}, where the dual point lies over $\ell^\kappa$ times the identity at every letter.

\paragraph{Change of coefficients and of the chart field.}
\begin{lemma}[Descent of cup tests]\label{f2:lem:cup-descent}
Let $Y$, $Y'$ and $P$ be as above, and let $a\in Z^1(G_K,Y)$, $a'\in Z^1(G_K,Y')$.
\begin{enumerate}
\item[(i)] Let $\mathcal O'$ be the ring of integers of a finite extension of $F$. Then $a\cup_Pa'=0$ if and only if $(a\otimes1)\cup_{P\otimes\mathcal O'}(a'\otimes1)=0$ in $H^2(G_K,(\mathcal O'/\ell^h)(1))$.
\item[(ii)] Let $K_1$ be a finite extension of $K$ of degree prime to $\ell$. Then $a\cup_Pa'=0$ if and only if the restriction of $a\cup_Pa'$ to $G_{K_1}$ vanishes. In particular, if $\ell^H$ annihilates the cup products of $Z_f(Y|_{G_{K_1}})$ with $Z_f(Y'|_{G_{K_1}})$ for the pairing $P$, then $\ell^H$ annihilates the cup products of $Z_f(Y)$ with $Z_f(Y')$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The ring $\mathcal O'$ has an $\mathcal O$-basis which contains $1$, so $(\mathcal O/\ell^h)(1)$ is a direct summand of the Galois module $(\mathcal O'/\ell^h)(1)$ and the map on $H^2$ is injective. (ii) Corestriction after restriction is multiplication by $[K_1:K]$, which is invertible on a group annihilated by $\ell^h$. The last assertion follows from Lemma~\ref{f2:lem:Zf-free}(iii).
\end{proof}
The degree $[K_1:K]$ enters part (ii) as a unit only. An exponent proved on the chart field is therefore the exponent at the coefficient place, and the rank of $Z_f(L^D)$ in the passage from an exponent to a colength is the rank over $G_w$ of Lemma~\ref{f2:lem:Zf-free}(i).

\paragraph{Letters and multiplicities.}
Suppose that $\mathcal O$ contains $\Lambda=W(k_K)$. A coefficient embedding $\gamma$ \emph{lies over} the letter $i\colon\Lambda\to\mathcal O$ if $\gamma\circ i$ is the inclusion of $\Lambda$ in $\overline{\Q}_\ell$ given by the chart.
\begin{lemma}[Letters and coefficient embeddings]\label{f2:lem:letter-count}
Let $L$ be an $\mathcal O$-lattice over $K$ of rank $\rho$.
\begin{enumerate}
\item[(i)] Every letter has $h_i=e_c/f_K$ coefficient embeddings over it, and $\sum_ih_i=e_c$.
\item[(ii)] The multiplicity $m_i(u)$ in the Hodge expansions of Section~\ref{f2:sec:period-rings} is the sum, over the coefficient embeddings $\gamma$ over $i$, of the multiplicity of the jump $u$ of $L$ at $\gamma$.
\item[(iii)] Suppose that at every coefficient embedding at most $\mu$ jumps of $L$, counted with multiplicity, lie in a set $\mathcal S$ of integers. Put $n_i=f_K\sum_{u\in\mathcal S}m_i(u)$ and $r_i=f_K\sum_um_i(u)$. Then $n_i\le f_K\mu h_i$, $r_i=f_K\rho h_i$, and for all $A,B\ge0$
\[
 \frac1{e_c}\sum_i\bigl(n_iA+r_iB\bigr)\le f_K(\mu A+\rho B)\le[K:\Q_\ell](\mu A+\rho B).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The embeddings of $F$ in $\overline{\Q}_\ell$ are a torsor under $\operatorname{Gal}(F/\Q_\ell)$, which acts transitively on the $f_K$ letters. (ii) The letter part of $D_{\mathrm{dR}}(L[1/\ell])$ is the module $D_i=D_{\mathrm{dR}}(L[1/\ell])\otimes_{K_0\otimes F}F$, with $K_0$ mapped by $i$, and $m_i(u)=\dim_K\operatorname{gr}^uD_i$. Tensoring with $\overline{\Q}_\ell$ over $K$ decomposes $D_i$ into the filtered spaces at the coefficient embeddings over $i$, each of dimension $\rho$. (iii) follows from (i) and (ii).
\end{proof}
The normalized length of an $\mathcal O$-module is its length over $\Z_\ell$ divided by $e_c$. Lemma~\ref{f2:lem:letter-count}(iii) is therefore the per-letter computation of Section~\ref{sec:local-galois}: a colength over $\Z_\ell$ of the form $11\sum_i(n_i(A_0+1)+r_i(W+1))$ is a normalized colength of at most $11d_w^0(\mu(A_0+1)+\rho(W+1))$. The multiplicities in Lemma~\ref{f2:pr6:lem:expansion}, Theorem~\ref{f2:pr6:th:inc} and Lemma~\ref{f2:pr6:lem:pole} are those of the kernel of a side, by the last sentence of Lemma~\ref{f2:pr6:lem:expansion} and Proposition~\ref{f2:prop:universal-side}(ii). For the fixed side they are the multiplicities of $L^D$, and the rank of $P_{L^D}$ does not enter.

\paragraph{The attachment theorem.}
\begin{theorem}[The cup tests of Section~\ref{sec:local-galois} in the period rings]\label{f2:thm:attachment}
Let $w\mid\ell$, let $K$ be the chart field, and let $L^D$ be the Tate dual of $T$ or of a slot $L_a$. Use the local class and jump conditions of Section~\ref{sec:local-galois}. Proposition~\ref{r3:hyp:period-binding} supplies the integral frames and the finite-depth constructions. The parameter lattices at the coefficient place are restricted to the chart; they need not exhaust the finite-condition cocycles of the larger local field.
\begin{enumerate}
\item[(A)] \emph{Lattices and frames.} For every $Y\in\mathcal C_w$, every $h\ge1$ and every equivariant pairing $P\colon Y\otimes L^D\to(\mathcal O/\ell^h)(1)$, the restrictions to $G_K$ of $Y$, $L^D$, $X_Y$, $X_{L^D}$, $W$ and $X_b$ are lattices in the sense of Section~\ref{f2:sec:period-rings}. Each has the matrices \eqref{f2:pr6:eq:frame}, and its modules $N_R$, $N_S$, $N_R^{\rm loc}$, $N_S^{\rm loc}$ are those of Theorem~\ref{f2:pr6:th:frame}. The sides $X_Y$, $X_{L^D}$ and $X_b$ have the parameter lattices $Z_f(Y)$, $Z_f(L^D)$ and $\mathcal O$, the period matrices of Proposition~\ref{f2:prop:universal-side}(iii), and the jumps of Propositions~\ref{f2:prop:universal-side}(ii) and~\ref{f2:prop:pairing-side}(i).
\item[(B)] \emph{Cup tests.} Let $a\in Z_f(Y)$ and $a'\in Z_f(L^D)$ be cocycles of $G_w$. Suppose that there are a point $x$ of $X_Y$ over $\ell^{e_1}a$, a point $x'$ of $X_{L^D}$ over $\ell^{e_2}a'$ and a four-move path from $(\varphi x,\varphi x')$ to $(x,x')$ as in Theorem~\ref{f2:pr5:th:safe}, such that every move and the final pair satisfy \eqref{f2:eq:safe-sum-O} for a point of $X_b$ over $\ell^\kappa$ or a Frobenius shift of such a point. Then $\ell^{e_1+e_2+\kappa}(a\cup_Pa')=0$ in $H^2(G_w,(\mathcal O/\ell^h)(1))$.
\item[(C)] \emph{The fixed-side submodule.} For a letter $i$ and the depth function $c_i$ used in Theorem~\ref{f2:pr6:th:few}, let $D_i$ be the image in the constant parameter space of the points of $N_S^{\rm loc}(X_{L^D})$ in that letter with standard orders and depth at least $c_i$. Put
\[
 V=\bigcap_i\{a'\in Z_f(L^D):e_i(1\otimes a')\in D_i\}.
\]
This is the fixed-side $\Z_\ell$-submodule whose colength is estimated in that theorem; it is defined before choosing the test lattice, pairing or finite depth. If the jumps of every $Y\in\mathcal C_w$ lie in the windows of that theorem, then $V\subseteq C_w(L^D)$. Its $\mathcal O$-span has the same inclusion and no larger colength.
\item[(D)] \emph{Tame descent.} Let $\ell\mid M$ and let $\mathcal O'$ be the ring of integers of a finite extension of $F$ which contains $W(k_{K'})$. If $\ell^H$ annihilates the cup products of $Z_f((Y\otimes\mathcal O')|_{G_{K'}})$ with $Z_f((L^D\otimes\mathcal O')|_{G_{K'}})$ for every $Y\in\mathcal C_w$ and every pairing, then $\ell^HZ_f(L^D)\subseteq C_w(L^D)$.
\end{enumerate}
\end{theorem}
\begin{proof}
(A) A lattice of $\mathcal C_w$ is crystalline over $E_w$ if $\ell\nmid M$. If $\ell\mid M$ its inertia acts on the periods through a finite group whose elements have order dividing $e'$. This group is a quotient of the tame inertia group, hence cyclic of order dividing $e'$, and it is trivial on the inertia group of $K'$. The monodromy is zero by the definition of the class, so the lattice is crystalline over $K'$. The same holds for $L^D$. Propositions~\ref{f2:prop:universal-side}(i) and~\ref{f2:prop:pairing-side}(i) give the three sides. Theorem~\ref{f2:pr8:th:frame} applies to every crystalline lattice and gives \eqref{f2:pr6:eq:frame}, and Theorem~\ref{f2:pr6:th:frame} describes the modules.

(B) Let $\lambda\colon\mathcal O\to\Z_\ell$ be $\Z_\ell$-linear. By Proposition~\ref{f2:prop:universal-side}(v) the elements $\Delta_gx$ and $\Delta_gx'$ defined before Theorem~\ref{f2:pr5:th:safe} are $(g-1)x$ and $(g-1)x'$, for the cocycles $a$ and $a'$ restricted to $G_K$. By Proposition~\ref{f2:prop:pairing-side}(ii) the moves and the final pair are safe for $\langle\ ,\ \rangle=\ell^\kappa\lambda P$. Theorem~\ref{f2:pr5:th:safe}, with $H=G=G_K$, gives $\ell^{e_1+e_2+\kappa}(a\cup_{\lambda P}a')=0$ on $G_K$ for every $\lambda$ and every depth $h$. Proposition~\ref{f2:prop:pairing-side}(iii) gives the vanishing for $P$ on $G_K$, and Lemma~\ref{f2:lem:cup-descent}(ii) gives it on $G_w$ when $K=K'$.

(C) Points with specified orders and depth form an additive $\Z_\ell$-module. Projection to the parameter space and intersection with its constants preserve this property, so each $D_i$ and then $V$ is a $\Z_\ell$-submodule. These are the exact $S$-point images used in the proof of Theorem~\ref{f2:pr6:th:few}. Their inclusion in the corresponding $R$-point images is sufficient for applying the safe-move theorem; equality with those larger images is unnecessary. In particular, no depth-preserving retraction from arbitrary $R$-points is asserted. By Proposition~\ref{r3:hyp:period-binding}, the projection multiplier and depth operations supply the first-side and third-side points for every parameter of $Z_f(Y)$ and for the parameter $1$ of $\mathcal O$, with no scaling in this branch. Applying (B) with $e_1=e_2=\kappa=0$ gives $a\cup_Pa'=0$ for every $a\in Z_f(Y)$, $a'\in V$, $P$ and $h$. Hence $V\subseteq C_w(L^D)$. The latter is an $\mathcal O$-submodule: an $\mathcal O$ multiple of a fixed-side cocycle can be moved into the $\mathcal O$-bilinear pairing. Its containment of $\mathcal OV$ follows, and enlarging $V$ to $\mathcal OV$ cannot increase its colength.

(D) Let $a\in Z_f(Y)$ and $a'\in Z_f(L^D)$ be cocycles of $G_w=G_{\Q_\ell}$. By Lemma~\ref{f2:lem:Zf-free}(ii) and (iii) the cocycles $a\otimes1$ and $a'\otimes1$, restricted to $G_{K'}$, are finite-condition cocycles of the lattices in the hypothesis. The hypothesis gives $\ell^H((a\otimes1)\cup(a'\otimes1))=0$ on $G_{K'}$. The degree of $K'$ over $\Q_\ell$ is $e'f'$, which is prime to $\ell$ because $\ell>r$. Lemma~\ref{f2:lem:cup-descent} gives $\ell^H(a\cup_Pa')=0$ on $G_w$.
\end{proof}
\begin{corollary}[Consumers]\label{f2:cor:attachment-consumers}
The applications of Section~\ref{f2:sec:period-rings} in the proofs of Theorems~\ref{f2:thm:cost-nonchosen} and~\ref{f2:thm:cost-chosen} are applications to the lattices, extensions and pairings of Section~\ref{sec:local-galois}, and the submodule of $Z_f(L^D)$ which each of these proofs bounds is contained in $C_w(L^D)$ and does not depend on the test lattice, on the pairing or on the depth $h$. In particular Corollary~\ref{f2:cor:crystalline-contract} holds under its two stated hypotheses, the membership of $T$, of every $L_a$ and of every ambient lattice in $\mathcal C_w$ and the weight window.
\end{corollary}
\begin{proof}
In the branches of Theorem~\ref{f2:thm:cost-nonchosen} with a uniform exponent, and in Theorem~\ref{f2:thm:cost-chosen}, the proofs produce an exponent $H$ for all cup tests of the three sides on the chart field, and Theorem~\ref{f2:thm:attachment}(A), (B) and (D) identify these tests with those of Section~\ref{sec:local-galois}. At a chosen place the letters of Section~\ref{f2:sec:period-rings} need a coefficient ring which contains $W(k_{K'})$, and Theorem~\ref{f2:thm:attachment}(D) allows the extension of $\mathcal O$. In the few-low-jump branch the proof uses the module $V$ of Theorem~\ref{f2:pr6:th:few}, which lies in $C_w(L^D)$ by Theorem~\ref{f2:thm:attachment}(C), and Lemma~\ref{f2:lem:letter-count}(iii) converts its colength into the normalized bound with $\mu$ and $\rho_L$. The zero-defect branches are the case $V=Z_f(L^D)$.
\end{proof}
For the actual rows, Proposition~\ref{prop:actual-labelled-rows} supplies crystallinity at $\ell\nmid M$ and the tame type with zero monodromy at $\ell\mid M$, and Proposition~\ref{prop:actual-row-weights} supplies the labelled jump supports. These verify the class-membership hypotheses of the attachment theorem. Its integral estimates use the frame and safe-path theorems proved in Section~\ref{f2:sec:period-rings}.

\endgroup

\endgroup

\begingroup
\subsection{The crystalline cost inequality}\label{f2:sec:crystalline-cost}
Using the integral period-ring estimates of Section~\ref{f2:sec:period-rings} and their application to the finite cup tests in Proposition~\ref{r3:hyp:period-binding}, this subsection derives the two quantitative inputs of Section~\ref{sec:local-galois}. They are the bound \eqref{eq:cup-nonchosen-input} at the coefficient places away from $M$ and the tame exponent at the chosen coefficient places. The comparison \eqref{eq:crystalline-contract} follows from them. The class $\mathcal C_w$, the modules $Z_f$ and $C_w$, the universal extension and the extension attached to a pairing are those of Section~\ref{sec:local-galois}. The membership of $T$, of every $L_a$ and of every ambient lattice in $\mathcal C_w$ is supplied for the actual spaces by Proposition~\ref{prop:actual-labelled-rows}. Their weight window of Definition~\ref{f2:def:weight-window} is verified in Proposition~\ref{prop:actual-row-weights}. The integral chart and finite-depth constructions are supplied by Proposition~\ref{r3:hyp:period-binding}.

Throughout, the row satisfies the weight window at a stage $0\le j\le m$, and we use the notation of Lemma~\ref{f2:lem:size-list}, namely
\[
 B=b,\qquad G=a/x_1,\qquad\Delta_0=j\Delta+h_2-2t_0,\qquad W_0=4t_0,\qquad\eta_0=h_2^2+1,\qquad Q_c=kt_0 .
\]
\begin{lemma}[Supports of the class]\label{f2:lem:class-supports}
Let $x$ be large. Let $\gamma$ be a coefficient embedding at $w$, with complex embedding $\sigma=\sigma_\gamma$ and CM sign $\epsilon=\epsilon_\sigma$, and put $\beta_\sigma=\kappa_\sigma+\Delta_0$.
\begin{enumerate}[label=(\roman*)]
\item Every $u\in U_w(\gamma)$ satisfies $|u|\le\eta_0$ or $-\epsilon u\in[\beta_\sigma,\beta_\sigma+W_0]$.
\item The main row has at most $\lfloor n_sm/k\rfloor$ jumps $u$ with $|u|\le\eta_0$ at $\sigma$, counted with multiplicity, and each of them satisfies $|u|\ge h_2/2$.
\item The diameter of $U_w(\gamma)\cup\{0\}$ is at most $b+30h_2^3-2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $u$ be a jump of the main row at $\sigma$. By Definition~\ref{f2:def:weight-window} either $\Delta/4\le|u|\le2m\Delta$ or $|\epsilon u+S_{j,\sigma}+2t_0|\le t_0$, where $S_{j,\sigma}=\beta_\sigma$. In the first case $h_2/2\le|u|\le4mh_2\le h_2^2<\eta_0$, because $99m\le h_2$ by Lemma~\ref{f2:lem:size-list}. In the second case $-\epsilon u\in[\beta_\sigma+t_0,\beta_\sigma+3t_0]$, which is contained in $[\beta_\sigma,\beta_\sigma+W_0]$. In this case $|u|\ge G>2h_2^2$, so the count of Definition~\ref{f2:def:weight-window} is the count of the jumps of the first case. The slots have the jumps $0,\ldots,t'-1$, which are at most $t_0\le\eta_0$. This proves (i) and (ii). By (i) the set $U_w(\gamma)\cup\{0\}$ lies in the union of $[-\eta_0,\eta_0]$ and of an interval of length $W_0$ at distance $\beta_\sigma\le b+\Delta_0$ from the origin, on one side of it. Its diameter is at most $b+\Delta_0+W_0+\eta_0\le b+2\eta_0+W_0$, and $2\eta_0+W_0+2\le30h_2^3$ by Lemma~\ref{f2:lem:size-list}.
\end{proof}

\paragraph{Zero cost at the large primes.}
In this paragraph $K$ is an unramified extension of $\mathbb Q_p$, and the coefficient ring $\mathcal O$, which may be ramified, contains the images of the embeddings of $K$. The lemma and the theorem use the theory of Fontaine and Laffaille \cite{FontaineLaffaille} and the local duality of Bloch and Kato \cite{BlochKato}.
\begin{lemma}[Fixed-endpoint lifting in the Fontaine--Laffaille range]\label{f2:pr5:th:FL}
Let $K/{\mathbb Q_p}$ be unramified. Let $A,B$ be free ${\mathcal O}$-lattices in crystalline representations. Suppose their labelled weights lie in one common interval of diameter at most $p-2$ at each embedding of $K$ (the intervals may vary with the embedding). An extension
\[
 0\longrightarrow A/\varpi^h A\longrightarrow V_h
 \longrightarrow B/\varpi^h B\longrightarrow0
\]
in the torsion crystalline category for these intervals lifts, with its two endpoints fixed, to an extension of crystalline lattices $0\to A\to V\to B\to0$.
\end{lemma}
\begin{proof}
A crystalline character with prescribed integral labelled weights exists by taking products of the labelled Lubin--Tate characters. Twist all objects by the same such character to move the interval at each embedding into $[0,p-2]$. This is a simultaneous twist of the entire short exact sequence. Use the covariant Fontaine--Laffaille equivalence in this range (equivalently dualize the contravariant equivalence). The finite module category is abelian, realization is exact and fully faithful, with essential image closed under subquotients; its filtration is strict on exact sequences. The integral realization identifies the stable lattices with the free filtered Dieudonn\'e modules in that range. These are the classical Fontaine--Laffaille theorems, not an appeal to rational crystallinity to lift a torsion class.

By full faithfulness the ${\mathcal O}$-action is transported, and the base ring of the filtered modules is $R=W(k_K)\otimes_{{\mathbb Z_p}}{\mathcal O}$, a product of copies of ${\mathcal O}$ since the coefficient field is large. Work componentwise. The endpoints have free underlying modules and split filtrations, with free graded pieces, and their reductions have the same property over $R_h=R/\varpi^h$. Strictness gives an exact sequence on the graded pieces. Choose bases of the endpoint graded pieces and lift the quotient bases in each filtration step of the middle module. This gives a filtration-preserving isomorphism of its underlying filtered $R_h$-module with the direct sum of the two endpoint reductions, inducing the identity on endpoints. Indeed, the lifts and the submodule basis are a basis in each successive quotient, hence in the full module by induction on the filtration.

Let $e_j$ have jump $i_j$ in an adapted basis. A Fontaine--Laffaille module is determined by the columns $\varphi_{i_j}(e_j)$, since the remaining divided Frobenius maps on $e_j$ follow from $\varphi_i=p\varphi_{i+1}$. In the chosen split bases the column matrix over $R_h$ is block upper triangular:
\[
 \begin{pmatrix}F_A\bmod\varpi^h & Q_h\\0&F_B\bmod\varpi^h\end{pmatrix},
\]
where $F_A,F_B$ are the integral divided Frobenius matrices of the fixed endpoints. Lift the entries of $Q_h$ arbitrarily to a matrix $Q$ over $R$. Define the integral divided Frobenius maps on the split filtration using
\[
 \begin{pmatrix}F_A&Q\\0&F_B\end{pmatrix}
\]
and the same compatibility relation. Both diagonal blocks are invertible after Frobenius linearization, so the block triangular matrix is invertible as well. This is strong divisibility for the free filtered module. The resulting extension realizes a crystalline lattice and reduces to the given extension with its endpoints fixed. Untwisting completes the construction. All these operations take place over $R$ or $R_h$ without division by the coefficient prime.
\end{proof}
\begin{theorem}[Zero cup defect in the labelled range]\label{f2:pr5:th:zero}
Let $K/{\mathbb Q_p}$ be unramified and $\mathcal C$ the crystalline class with jump support $U$ containing the jumps of $T$. Suppose the labelled sets $U(\gamma)\cup\{0\}$ each have diameter at most $p-2$. Then
\[
 d_w(T)={\operatorname{length}}_{{\mathcal O}}\bigl(Z_f(T^D)/C_w(T^D)\bigr)=0.
\]
In particular all actual Ribet cocycle pushouts in this class reduce from $Z_f(T)$, with their endpoints fixed.
\end{theorem}
\begin{proof}
Let $Y\in\mathcal C$ and $a\in Z_f(Y)$; the associated extension $E_a$ of ${\mathcal O}$ by $Y$ is crystalline. If the finite condition is first formulated using potential crystalline periods, this follows because the finite inertial period action on such an extension has trivial diagonal blocks, hence is unipotent of finite order and must be trivial.

For an arbitrary equivariant ${\mathcal O}/\varpi^h$-bilinear pairing $Y_h\otimes T^D_h\to ({\mathcal O}/\varpi^h)(1)$ use evaluation to regard it as a map $Y_h\to T_h$. Here the subscript denotes reduction modulo $\varpi^h$. Push out $(E_a)_h$ by that map. The torsion FL category, after the common labelled twist, contains the pushout since it is formed from a direct sum and a quotient of two objects in the category. Lemma~\ref{f2:pr5:th:FL}, with $A=T$, $B={\mathcal O}$, lifts the pushout to a crystalline extension of the actual lattice $T$ by ${\mathcal O}$.

For a coefficient pairing into ${\mathbb Z}/p^j(1)$ one can use the same argument even for an arbitrary ${\mathcal O}$-balanced pairing, with no choice of an integral trace inverse. Put ${\mathcal O}^\sharp=\operatorname{Hom}_{{\mathbb Z_p}}({\mathcal O},{\mathbb Z_p})$, a free rank-one ${\mathcal O}$-module, with trivial Galois action. The perfect evaluation duality over ${\mathbb Z_p}$ identifies the adjoint of the pairing with an ${\mathcal O}$-linear map $Y/p^jY\to(T\otimes_{\mathcal O}{\mathcal O}^\sharp)/p^j$. This target has exactly the weights of $T$. Apply the same lifting argument with $h=e_pj$, then evaluate the coefficient dual against $1\in{\mathcal O}$. The pairing is of this balanced type (it is induced from its ${\mathcal O}$-linear tensor form).

For any $b\in Z_f(T^D)$, Bloch--Kato local duality says the rational crystalline cohomology classes of the lift and of $b$ cup to zero, also after the trivial coefficient-dual factor and its evaluation in the balanced case. The integral cup also vanishes because $H^2(K,{\mathcal O}(1))\simeq{\mathcal O}$ is torsion-free. Reduce modulo $\varpi^h$; the cup of $a$ and $b$ for the specified pairing is zero. This holds for all $Y$, all pairings and all crystalline cocycles, hence $b\in C_w(T^D)$.
\end{proof}
\begin{corollary}[Zero cost when $\lambda_\ell=0$]\label{f2:cor:zero-cost}
Let $x$ be large, let $\ell>2b$ be a prime which does not divide $M$, and let $w\mid\ell$. Then $C_w(L^D)=Z_f(L^D)$ for $L=T$ and for every $L=L_a$. The primes $\ell>2b$ are the primes with $\lambda_\ell=v_\ell(A_{\rm wt})=0$, for $B_{\rm wt}=b$.
\end{corollary}
\begin{proof}
The discriminant of $E$ divides a power of $q_1d$ and $\ell>2b>q_1d$, so $E_w/\Q_\ell$ is unramified. The lattices of $\mathcal C_w$ are crystalline at $w$ because $\ell\nmid M$. By Lemma~\ref{f2:lem:class-supports} the diameter of $U_w(\gamma)\cup\{0\}$ is at most $b+30h_2^3-2\le2b-2\le\ell-2$ for every $\gamma$, where $30h_2^3\le b$ by Lemma~\ref{f2:lem:size-list}. Theorem~\ref{f2:pr5:th:zero} applies to $L=T$ and to $L=L_a$, which belong to $\mathcal C_w$. For the last assertion, every prime $\ell\le2b$ divides $(2b)!$, and every prime factor of $A_{\rm wt}$ is at most $\max(2b,b+30h_2^3)=2b$.
\end{proof}

\paragraph{The coefficient places away from $M$.}
\begin{theorem}[Cost at the nonchosen primes]\label{f2:thm:cost-nonchosen}
Let $x$ be large. Suppose that the row satisfies the weight window and that $T$, every $L_a$ and every ambient lattice belong to $\mathcal C_w$. Let $\ell\nmid M$ and $w\mid\ell$, and put $\lambda_\ell=v_\ell(A_{\rm wt})$ with $B_{\rm wt}=b$. Then, for $(L,\rho_L,x_L)=(T,n_s,1)$ and for $(L,\rho_L,x_L)=(L_a,1,t_0)$,
\[
 \operatorname{nlen}\bigl(Z_f(L^D)/C_w(L^D)\bigr)\le10^5d_w^0\left(\rho_Lm\left\lfloor\frac{2\lambda_\ell}{kt_0}\right\rfloor+\left\lfloor\frac{\rho_Lm}{kx_L}\right\rfloor\lambda_\ell\right).
\]
This is the bound \eqref{eq:cup-nonchosen-input}.
\end{theorem}
\begin{proof}
For $\lambda_\ell=0$ this is Corollary~\ref{f2:cor:zero-cost}. Let $\lambda_\ell>0$. In this proof we write $p=\ell$, $K=E_w$, $h=h_2$, $Q=Q_c$, $t=t_0$, $A=A_{\rm wt}$ and $e_p=\operatorname{ord}_\varpi(p)$, and $d_w(L)$ denotes the length of $Z_f(L^D)/C_w(L^D)$ over $\mathcal O$, so that $\operatorname{nlen}=d_w(L)/e_p$. A cup test involves three sides in the sense of Section~\ref{f2:sec:period-rings}. The first is the universal extension of a lattice $Y\in\mathcal C_w$, the second is the universal extension of $L^D$, and the third is the extension attached to the pairing. By Lemma~\ref{f2:lem:class-supports} the jumps of $Y$ at a letter lie in the low window $[-\eta_0,\eta_0]$ or in the far window $-\epsilon[\beta,\beta+W_0]$, and the jumps $-u-1$ of $L^D$ lie in the low window or in the opposite far window. A letter is thick if $\kappa_\sigma=b$ at its embeddings and thin if $\kappa_\sigma=a/x_1$. The frames of the three sides exist by Theorem~\ref{f2:pr8:th:frame}.

Set
\[
 v=\lambda_p=v_p(A),\qquad k_0=\left\lfloor\frac{2v}{Q}\right\rfloor,
 \quad A=(2B)!\left(\prod_{B-30h^3<u\le B+30h^3}u\right)^{h^3}.
\]
Use the exact size conditions
\begin{align*}
 99(Q^2+(W_0+1)Q+Q+W_0+m)&\le h,\\
 99h^3\le G,\qquad 99(Gh^3+G)&\le B,\\
 99((\eta_0+W_0)Q+\eta_0+h)&\le h^3,\\
 0\le\Delta_0<\eta_0,\qquad 2\log(4B)&<m.
\end{align*}
These are the inequalities of Lemma~\ref{f2:lem:size-list}, which hold for large $x$. The thick and thin far starts are $B+\Delta_0$ and $G+\Delta_0$. The true jumps and the dual jumps have opposite far signs, including the $-u-1$ dual convention and the low-jump count of Lemma~\ref{f2:lem:class-supports}. We use the two arithmetic bounds $2B<p(v+1)$ and $2v<(k_0+1)Q$. The first follows by counting multiples of $p$ in $(2B)!$, the second by division. If $v<h^3$, no integer in the central interval defining $A$ is divisible by $p$.

Suppose first that $p\le Q$. The chart and CM sign are given by Propositions~\ref{f2:pr7:prop:chart}, \ref{f2:pr7:prop:sign} and \ref{f2:pr5:th:letters}. Enlarge the low half-width to $2G$ to absorb the thin far windows, and set
\[
 J=\lfloor\log_p h^3\rfloor\ge1,\quad b_1=B+\Delta_0,\quad G_1=G+\Delta_0.
\]
We apply Theorem~\ref{f2:pr7:th:sparse} with $\eta=2G$, $V=W_0$, $\delta=2k_0$ and $X=k_0$. Since $v\ge\lfloor2B/p\rfloor\ge2B/Q-1$, the size condition $99Q^2\le h$ gives
\[
 k_0\ge 4B/Q^2-3\ge396B/h-3\ge39204Gh^2-3.
\]
In particular $2(B+\Delta_0)<h^2k_0$ for large $x$. With $e\le h$, $p^{J+1}>h^3$ and $10G+\Delta_0=o(B)$, we obtain $2e(b_1+10G)\le p^{J+1}2k_0$.

The different bound $d_K\le1+\log_2 h$ and $J\le3\log_2 h$ give
\begin{align*}
 40(J+1+d_K)G&\le(160h+80)G,\\
 \log_p(2(B+\Delta_0+10G))&<m\le h/99.
\end{align*}
Their sum is at most $k_0$ by the lower bound just proved. The ramified sign reduction, or the inequality $10p^J(2G)\le B+\Delta_0$ on the unramified chart, supplies the sign alternative in Theorem~\ref{f2:pr7:th:sparse}. Its exponent is therefore bounded by
\[
 10^3(2k_0+(J+1)k_0)\le10^4k_0m.
\]
The inequalities hold uniformly for $p\le Q$ at the prescribed scales.

Next suppose $p>Q$ and $v\ge h^3$. The chart is unramified and $p\ge7$. Use Theorem~\ref{f2:pr7:th:any} with $b_1=B+\Delta_0$, $G_1=G+\Delta_0$ and $W=W_0+4\eta_0$. Its three required inequalities are
\[
 b_1<k_0p^2,\qquad 2G_1<k_0p,\qquad W\le k_0.
\]
Here $k_0\ge2h^3/Q-1$, $2B<p(v+1)$, $2v<(k_0+1)Q$ and $99G(h^3+1)\le B$. They give
\begin{align*}
 b_1&<\tfrac12p((k_0+1)Q/2+1)+\eta_0<k_0p^2,\\
 2G_1&\le 2B/(99(h^3+1))+2\eta_0<k_0p.
\end{align*}
The fourth size bound gives $W\le k_0$. The resulting exponent is at most $10^4k_0m$, since $\log_p(2(b_1+W))<m$ and $k_0,m\ge2$. In both cases treated so far, Lemma~\ref{f2:pr5:th:length} bounds the normalized length by $[K:\mathbb Q_p]2\rho\,10^4k_0m$.

It remains to consider $p>Q$ and $v<h^3$. Put $a_0=2(v+1)$. Since $p>2B/(v+1)\ge198G$, the intervals of radius $6(a_0+\eta_0+W_0)$ about $0$ and the signed thin start contain no nonzero multiple of $p$. For the thick start the size bounds give
\[
 6(2h^3+\eta_0+W_0)+\Delta_0<30h^3.
\]
Thus its interval is contained in the central interval about $\pm B$ whose integers are prime to $p$. The same size bounds give
\[
 6(a_0+\eta_0+W_0)<G+\Delta_0,\qquad
 \beta_i+W_0+\eta_0\le(p-3)a_0.
\]
We can therefore apply the low-jump alternatives of Section~\ref{f2:sec:period-rings}.

For a string slot the dual jumps lie in $[-\eta_0,0]$, so Lemma~\ref{f2:pr7:lem:nonpos} gives zero defect. For the main row, each negative allowed jump, including those of its dual, has magnitude at least $h/2$ by Lemma~\ref{f2:lem:class-supports}. When $v<\lfloor h/5\rfloor$, we have $a_0<h/2$ for large $h$, so the zero-loss alternative applies. In the remaining case $v\ge\lfloor h/5\rfloor$, the size list gives $W_0+1\le k_0$ and $a_0+1\le6v$. The few-low-jump estimate then bounds the normalized length by $11[K:\mathbb Q_p](6\mu v+\rho k_0)$.

Combining the three nonchosen branches proves the estimate
\begingroup
\begin{equation}\label{f2:pr7:eq:main}
 \frac{d_w(L)}{e_p}\le [E_w:{\mathbb Q_p}]10^5\left(\rho m\left\lfloor\frac{2\lambda_p}{kt}\right\rfloor+\mu\lambda_p\right).
\end{equation}
\endgroup

For the main row take $\rho=n_s$ and $\mu=\lfloor n_sm/k\rfloor$, which bounds the number of low jumps by Lemma~\ref{f2:lem:class-supports}. For a slot take $\rho=1$. A slot has no cost in the branch $v<h^3$ and $\lfloor m/(kt_0)\rfloor=0$, so \eqref{f2:pr7:eq:main} holds for it with $\mu=0$. In both cases $\mu=\lfloor\rho_Lm/(kx_L)\rfloor$, and \eqref{f2:pr7:eq:main} is the assertion.
\end{proof}

\paragraph{The chosen coefficient places.}
\begin{theorem}[Tame exponent at the chosen primes]\label{f2:thm:cost-chosen}
Let $x$ be large. Let $\ell\mid M$ and let $w\mid\ell$ be a chosen coefficient place. Suppose that $T$, every $L_a$ and every ambient lattice belong to $\mathcal C_w$, and that the row satisfies the weight window. Put
\[
 H_0=3r^2(D_0+1)^2+150(W_0+\eta_0+1).
\]
Then $\ell^{H_0}Z_f(L^D)\subseteq C_w(L^D)$ for $L=T$ and for every $L=L_a$. Consequently
\[
 \operatorname{nlen}\bigl(Z_f(L^D)/C_w(L^D)\bigr)\le2d_w^0\rho_LH_0\le d_w^0\rho_L\frac{B_\ell}{t_0}.
\]
\end{theorem}
\begin{proof}
The prime $\ell$ is congruent to $1$ modulo $Q=(q_0d)^{2(s+6)}$. The integer $q_1d=3q_0l_02^sd$ divides $Q$, because $l_0$ is a power of $3$ with $l_0\le81s$. Hence $\ell$ splits completely in $\Q(\zeta_{q_1d})$, which contains $E$, and $E_w=\Q_\ell$. Also $\ell\ge b^{10}>r$.

By the definition of $\mathcal C_w$ at a chosen place, the lattices of the class are potentially crystalline, and their linearized inertia on the periods is annihilated by $X^{e'}-1$ and by a monic polynomial over $\mathbb Z_\ell$ of degree at most $D_0=(r+t_0)r$. The paragraph on the tame chart in Section~\ref{f2:sec:period-rings} shows that the three sides of a cup test are crystalline over the tame field $K'$, whose degree $e'f'$ over $\Q_\ell$ is prime to $\ell$.

By Lemma~\ref{f2:lem:class-supports} the jumps are in the windows of

Corollary~\ref{f2:pr6:cor:tame} with $W=W_0$, $\eta=\eta_0$ and $S_\sigma=\beta_\sigma\le b+\eta_0$, and the inequality $\ell>S_\sigma+6(W_0+\eta_0)+r^2(D_0+1)^2+2$ holds because $\ell\ge b^{10}$. Corollary~\ref{f2:pr6:cor:tame} gives the exponent $H_0$ for the cup tests on $G_{K'}$, and restriction followed by corestriction gives it on $G_{\Q_\ell}$. This proves the inclusion.

The rank of $Z_f(L^D)$ is at most $(1+d_w^0)\rho_L\le2d_w^0\rho_L$ by Section~\ref{sec:local-galois}, which gives the first inequality.

For the second, $\lambda_\ell=0$ and $v_\ell(M)=1$, so $B_\ell=10^6mb/k$, and $2H_0t_0k\le10^6mb$ because $H_0t_0k$ is bounded by a power of $x$ and $b\ge x_1^{10^6}$.
\end{proof}
\begin{corollary}[The crystalline contract]\label{f2:cor:crystalline-contract}
Let $x$ be large. Suppose that the row satisfies the weight window of Definition~\ref{f2:def:weight-window} and that $T$, every $L_a$ and every ambient lattice belong to $\mathcal C_w$ for every $w\mid\ell$. Then \eqref{eq:crystalline-contract} holds at every place $w\mid\ell$, for every prime $\ell$, with $B_{\rm wt}=b$. In particular Lemma~\ref{lem:crystalline-sum} applies.
\end{corollary}
\begin{proof}
At $\ell\nmid M$ this follows from Theorem~\ref{f2:thm:cost-nonchosen} and the numerical deduction which precedes \eqref{eq:crystalline-contract}. At $\ell\mid M$ it is Theorem~\ref{f2:thm:cost-chosen}.
\end{proof}

\endgroup

\section{The common regular family and signed heights}\label{sec:regular-family-height}

\subsection*{Clearing on the actual spaces}
\label{sec:actual-restricted-clearing}
We verify the application conditions of
Theorem~\ref{thm:restricted-clearing-rows} for the representations just
constructed.  Fix a coefficient embedding $\iota\mid\ell$, a stage,
and a twist $\vartheta$ supplied by the simultaneous specialization.
Write $\psi=\operatorname{av}(\vartheta^{-1})$, let $Q$ be its exact
auxiliary modulus, and let $(r',t)$ be the main rank and the rank
difference.  Thus $(r',t)=(r,t_0)$ for a good descent and
$(r',t)=(1,2z-1)$ for a main-pair line.  The quantities
$\mathrm{sel}$ and $\mathrm{ram}$ denote, respectively, the normalized
rigidified crystalline Selmer length and the sum of the valuations
of $\psi(\delta)-1$ at the chosen tame generators above $Q$.
Specialization gives
\[
                  \mathrm{sel},\mathrm{ram}\le e'_\ell.
\]
All lengths in the following argument are divided by
$\operatorname{ord}_{\varpi}(\ell)$.

\paragraph{The relation modules and their local losses.}
At every extra finite level take the entire space
$\mathscr Y(S)$ of Proposition~\ref{prop:actual-labelled-rows}, and
let $Y$ index its finitely many Hecke systems.  The representations
$U_x$, $x\in Y$, have integral stable lattices.  At each matching
point $x$ we may take the lattice
\[
          T_x\oplus\bigoplus_{e=0}^{t-1}\mathcal O(-e),
          \qquad T_x=\psi R_x.
\]
Indeed the trace identity \eqref{eq:ambient-trace-match} and
semisimplicity give the corresponding rational direct sum.  Transport
of the displayed direct-sum lattice through that isomorphism gives a
stable integral lattice of $U_x$.  At the point whose Selmer length
is being used, choose for $T_x$ the lattice in that Selmer datum.
There is no simultaneous integral decomposition requirement on a
nonmatching point.  Finiteness permits one coefficient ring for all
these choices.  Integral matrix span, normalized lengths and the
local relation spaces persist after its finite extension.

The Hecke order used in the algebraic clearing argument is the
$\mathcal O$-algebra in $\mathcal O^Y$ generated by the integral
spherical Hecke eigenvalues.  It is a finite $\mathcal O$-module and
hence is closed.  The characteristic coefficients at an arbitrary
$g\in G_E$ belong to this order: approximate $g$ by the geometric
Frobenius conjugacy classes at split places outside the finite level,
apply the actual Hecke-polynomial identity there, and take the limit
of each coefficient.  Chebotarev supplies this approximation
simultaneously for the finitely many representations.  This verifies
the order hypothesis of Lemma~\ref{lem:ribet-characteristic}.

At $v\mid\ell$ the auxiliary character is trivial on the whole
local Galois group.  Propositions~\ref{prop:actual-labelled-rows}
and~\ref{prop:actual-row-weights} therefore place every ambient
lattice, the chosen main lattice and every character slot in the
same class $\mathcal C_v$.  Corollary~\ref{f2:cor:crystalline-contract}
applies, including its finite-depth binding.  Put
\[
 d_T=\sum_{v\mid\ell}
       \operatorname{nlen}\bigl(Z_f(T^D)/C_v(T^D)\bigr),
 \qquad
 d_e=\sum_{v\mid\ell}
       \operatorname{nlen}\bigl(Z_f(\mathcal O(-e)^D) /
                                  C_v(\mathcal O(-e)^D)\bigr).
\]
The main term has rank $r'$, each slot has rank one, and there are
$t\le t_0$ slots.  Thus \eqref{eq:crystalline-contract} gives
\begin{equation}
 d_T+\sum_{e=0}^{t-1}d_e
 \le2f\left(r'+\frac{t}{t_0}\right)B_\ell
 \le4fr'B_\ell.                                      \label{legacy:eq:8.C1}
\end{equation}

Here these losses concern exactly the relation cocycles in the
clearing calculation.  To see this, put
$I=\sum_{g\in G_E}\mathcal O(U_x(g)-1)_{x\in Y}$ in the direct sum
of the integral matrix modules.  A function obeying all the matrix
relations is an $\mathcal O$-linear map on $I$, and the identity
$g(U_x(h)-1)=U_x(gh)-1-(U_x(g)-1)$ is its cocycle identity.
The module $I$ is finite over $\mathcal O$.  A homomorphism from $I$
to a finite coefficient module is continuous, and the map
$g\mapsto(U_x(g)-1)_x$ is continuous into $I$, with its subspace
lattice topology.  Thus all these relation cocycles are continuous.
They vanish on every inertia group on which all $U_x$ are trivial.
The main rigidifying relation is the one calculated after
Lemma~\ref{lem:ribet-main-rows}; it imposes $z(\gamma)=0$ on the
chosen inertial scalar element.  The relations at the prime triangle
impose vanishing at both paired tame generators.  Hence a main
relation cocycle satisfying the finite local conditions is a member
of the selected rigidified crystalline Selmer module.

At every finite coefficient depth, \eqref{eq:dual-defect-colength}
bounds the quotient by those finite-condition members by $d_T$.
The latter members have normalized length at most
$\mathrm{sel}$.  The same inequality holds with divisible
coefficients: a continuous cocycle into a discrete divisible module
has finite image by compactness, and is killed by a finite power of
$\ell$.  Every finite submodule is consequently counted at some
finite depth.  The uniform length bound implies
\[
 b_0\le d_T+\mathrm{sel}.
\]
For the slot $e$, \eqref{eq:dual-defect-colength} gives a local
relation loss at most $d_e$.  Theorem~\ref{f2:odd:thm:oddclass8}
bounds its remaining odd classes by $v_\ell(X_{\rm odd})$.
Consequently the numbers in the top-coefficient calculation may be
chosen with
\begin{equation}
 b_0+\sum_{e=0}^{t-1}b_e
       \le\mathrm{sel}+4fr'B_\ell+t v_\ell(X_{\rm odd}). \label{legacy:eq:8.C2}
\end{equation}
This bounds the sum of the losses before the coefficient of the
clearing determinant is taken.

\paragraph{Tame relations and the triangle.}
Let $\mathcal M_\ell$ be the places above the two rational primes in
$M$ that are not above $\ell$.  At a place in $\mathcal M_\ell$, every
inertial eigenvalue of every $U_x$ has order dividing $q^a-1$ for
some $1\le a\le r$, or equals one.  Each such integer divides
$G_{\rm ch}$.  The local representation has finite inertia and zero
monodromy, so
\[
                 U_x(\delta)^{G_{\rm ch}}=1.
\]
At a place above $Q$, the actual two-character type gives
$(U_x(\delta)-\psi(\delta))(U_x(\delta)-1)=0$.  Take the
annihilating polynomials
\[
 o_\delta(X)=
 \begin{cases}
   \psi(\delta)-X,&\delta\text{ above }Q,\\
   1+X+\cdots+X^{G_{\rm ch}-1},
                           &\delta\text{ above }\mathcal M_\ell.
 \end{cases}
\]
They satisfy $o_\delta(U_x(\delta))(U_x(\delta)-1)=0$ on every
integral lattice.  Include each inverse conjugate generator as well.
Anticyclotomicity gives
$\psi((c\delta c)^{-1})=\psi(\delta)$, and
$|\mathcal M_\ell|\le4f$.  Therefore the exact sum of the valuations
of their values at one is
\begin{align}
 \sum_\delta v_\ell(o_\delta(1))
 &=2\sum_{w\in Q}v_\ell(\psi(\delta_w)-1)
                +2|\mathcal M_\ell|v_\ell(G_{\rm ch})\notag\\
 &\le2\mathrm{ram}+8f v_\ell(G_{\rm ch}).             \label{legacy:eq:8.C3}
\end{align}
The sum is over the paired generators just specified, not over
additional primes of a varying level.

For a character slot, every intermediate module in
Proposition~\ref{prop:ribet-character-matrices} consists of relation
cocycles that vanish on these tame generators.  It is therefore
unramified outside $\ell$ and the prime triangle.  Its rigidifying
row has the form
\[
 (\chi_{\rm cyc}(g)^{-e}-1)
                \bigl(c_1z(\gamma)+z(a)\bigr)=0
                         \qquad(g\in G_E).
\]
If the cocycle is unramified outside $\ell$, then $z(\gamma)=0$
because $\gamma$ is inertial at a place away from $\ell$.  Taking
$g=a$ verifies the rigidifier hypothesis of
Theorem~\ref{f2:thm:triangle-cost}.  The theorem applies to every
intermediate submodule with
$b_e=d_e+v_\ell(X_{\rm odd})$; no closure of that submodule under
conjugation is needed.

Use the detecting set $s_{\rm det}$ constructed after
Lemma~\ref{f2:lem:triangle-loss}.  A relation cocycle vanishing on
this set is unramified outside $\ell$ and vanishes on the original
test points and the cyclotomic generator, hence is zero.  The same
calculation gives
\begin{equation}
 (2t|s_{\rm det}|+|J|+1)v_\ell(C)
 \le\bigl((4t+1)h_2^{22}+h_2\bigr)v_\ell(G_{\rm ch}). \label{legacy:eq:8.C4}
\end{equation}
The index set $J$ is fixed before the depth $\nu$.  The actual
inertial scalar in the main row satisfies the unit-difference
condition of Proposition~\ref{f2:prop:chebotarev-class}.  That
proposition and Theorem~\ref{f2:odd:thm:triangle} choose the triangle
places with $\det(1-T(\varphi_j))$ an $\ell$-adic unit.  We may
increase $\nu$ to meet the depth divisibility of
Corollary~\ref{f2:odd:cor:Jfixed} without changing $J$, the local
class at $\ell$, or any of the four preceding bounds.

\paragraph{The local operators and the projected tests.}
The normalizing character in
Theorem~\ref{f2:thm:first-order-inputs} is the same one as in the
actual trace comparison.  At a split place $w$ outside the levels,
Proposition~\ref{prop:actual-labelled-rows} and the calculation
following it give
\[
 a(\operatorname{Frob}_w)=F_{r'}(\mu_W;w)^{-1},\qquad
 F_{r'}(\mu_W;w)=
 \mu_W(\varpi_w/\bar\varpi_w)\upsilon(\varpi_w)^{-r'}
                        q_w^{r'/2}.
\]
The two characters in this expression are unitary.  Hence
$|a(\operatorname{Frob}_w)|=q_w^{-r'/2}$, which is
\eqref{f2:eq:normalizing-modulus}; the value is an $\ell$-adic unit
since $w\nmid\ell$.  The unnormalized characteristic polynomial is
the actual reciprocal Hecke polynomial, with geometric Frobenius,
by the attachment calculation in Section~\ref{sec:local-galois}.
Consequently its evaluation at
$X_w=q_w^{1-t}a(\operatorname{Frob}_w)$ is exactly
\[
        \det(1-q_w^{1-t}U_x(\operatorname{Frob}_w)).
\]
This verifies the identification in \eqref{f2:eq:test-place} for
all ambient systems.  At the triangle places the actual principal
and parahoric level conditions are those of
Theorem~\ref{f2:thm:first-order-inputs}.  Its norm, diamond and
spherical-operator calculation therefore gives the tied trace
relations on the actual integral level lattice.  In particular,
the normalized auxiliary polynomial has value one modulo
$\ell^\nu$ on each character $\mathcal O(-e)$.

The good lift space is spanned by lifts of simultaneous eigenforms.
The full Hecke comparison of Theorem~\ref{thm:equal-multiplicities}
places each source system in the finite set of systems on the final
good group.  For each such lift,
\eqref{eq:ambient-trace-match} places its system in the matching
set.  The same assertion for a main-pair line uses the trivial
rank-one source.  Proposition~\ref{f2:prop:support}, with the
polynomial identity just verified, now gives both the support and
the agreement conditions for every integral test orthogonal to the
actual false lifts.  The reduction to the good projector has cost
$G_{\rm ch}$, by Proposition~\ref{f2:prop:type-reduction}.  All class
stabilizers at these ranks divide the same $G_{\rm ch}$, by
Lemma~\ref{f2:lem:stabilizers}.

\begin{proposition}[Restricted clearing for the actual lifts]
\label{prop:actual-restricted-clearing}
For every twist supplied by the simultaneous specialization, the
actual good lift space of dimension $d_Z$ has a single diagonal
clearing operator $C_Z$ such that
\[
                  |\det C_Z|_\iota
                      \ge\exp(-d_ZrC_\ell\log\ell).
\]
It clears the projections of all integral tests orthogonal to the
false lifts.  On an actual main-pair line the corresponding scalar
bound is $C_\ell\log\ell$, and the paired class-coordinate bound is
$\gamma_\ell=(C_\ell+v_\ell(h_1))\log\ell$.
\end{proposition}
\begin{proof}
The bounds \eqref{legacy:eq:8.C2}--\eqref{legacy:eq:8.C4}, the stabilizer divisibility and the
operator and support identifications verify every application
condition of Theorem~\ref{thm:restricted-clearing-rows}.  That
theorem gives the common diagonal operator.  For the main-pair line
$r'=1$, so its determinant is its scalar and the coefficient of the
local cost is one.  The opposite-embedding pairing uses the same
scalar and the integral rational Gram matrix; its single remaining
source class factor is $h_1$, as calculated in that theorem.
\end{proof}

\subsection*{Construction of the common family from the row representations}
\label{sec:native-regular-construction}
We give the passage from the actual Galois representations to the common twist, keeping the local conditions at the coefficient prime explicit. The local lattices and their relation spaces are those of Propositions~\ref{prop:actual-labelled-rows} and~\ref{prop:actual-row-weights}; the finite-depth cup comparison and the integral character measures have been proved above. The construction of \cite{sernau-grh} selects one character for the entire finite collection of these data.

\begin{proposition}[One common regular family]\label{prop:actual-regular-family}
For sufficiently large $x$, at every finite embedding $\iota\mid\ell$
there is one permitted base twist $\xi_\iota$ whose powers
$\xi_\iota^j$, $1\le j\le m$, satisfy simultaneously the ramified
ratio bounds, the restricted clearing bounds and the main-pair
projection bounds.  Their budgets are those of
\eqref{eq:regular-budget}.  The same family may be used in the signed
height and the lower determinant comparison.
\end{proposition}
\begin{proof}

\par\medskip\noindent\emph{The Selmer datum.}\quad
Fix a coefficient embedding $\iota$ above $\ell$. Put $\mathcal S=\{v:v\mid\ell M\}$ and $\mathcal S^+=\{v:v\mid\ell MN\}$, both sets of finite places of $E$. Choose a chosen place $w_0$ above $M$ with residue characteristic different from $\ell$, and fix its tame inertia generator $g_0$. For each of the finitely many main-row representations $R$ let $n_s$ denote its rank. All the statements about the coefficient ring below concern sufficiently large finite coefficient rings, with lengths divided by their absolute ramification index.

By Proposition~\ref{prop:actual-labelled-rows} and the stable-model calculation, $R$ has the attachment and integral matrix-span properties of Section~\ref{sec:local-galois}, including the scalar Frobenius and inertial elements used in Proposition~\ref{prop:selmer-cost}. Choose a stable lattice $T$ over a coefficient discrete valuation ring $\mathcal O$. At $v\mid\ell$ let $Z_v$ be the integral cocycles whose rational cohomology classes lie in the finite Bloch--Kato condition. At the other places of $\mathcal S$ use the local cocycles prescribed by the row relations. The action on $T/\varpi^h T$ is locally constant for every $h$: the reduction has finite image and the original action is continuous. The lattice $Z_v$ is a module over $\mathcal O$ containing the coboundaries; the crystalline relation space consists of the linear relations on its evaluations. Its saturation follows directly by division in the rational vector space of finite cocycles. In particular its evaluation matrices have the following property. If $z_1,\ldots,z_a$ is an integral basis, choose evaluations whose residual matrix is invertible. Denote the resulting square evaluation matrix by $A_v$, and the matrix of the evaluation at $g$ by $B_{v,g}$. Then
\[
 z(g)=B_{v,g}A_v^{-1}u\pmod{\varpi^h},\qquad u\in(\mathcal O/\varpi^h)^a,
\]
is the condition imposed by the integral crystalline relations at depth $h$. The same matrices work for every $h$. This is the relation space of the integral lattice; the estimate for reduction of arbitrary cocycles into this space is the separate cup-product estimate.

The datum includes the two scalar actions required by conjugate duality. Write $R(\gamma)=\zeta I$, where $\gamma$ is the inertial element supplied by the main-row condition with the prescribed unit differences. Since the cyclotomic character is trivial on the inertia in question, the polarization implies that $R((c\gamma c^{-1})^{-1})=\zeta I$ as well. Indeed the rational conjugate-dual identification sends the inverse of the dual scalar back to $\zeta$; the equality then holds on every stable lattice. Here $c$ denotes complex conjugation in the Galois group. Full matrix span ensures that the rational polarization has the integral trace congruence interpretation used in the definition of the congruence term.

Write $\beta_T$ for the sum of the global congruence term and the local terms of this datum. Proposition~\ref{prop:selmer-cost}, including the two first-prime terms, gives separately
\[
 \operatorname{nlen}\beta_T^{\rm glob}\le n_s v_\ell(G_{\rm ch}),\qquad
 \operatorname{nlen}\beta_T^{\rm loc}\le(4f+2)n_s v_\ell(G_{\rm ch}).
\]
Consequently the datum, with its set of places exactly $\mathcal S$ and its actual crystalline relations, has
\begin{equation}\label{eq:native-selmer-datum-cost}
 \operatorname{nlen}\beta_T\le(4f+3)n_s v_\ell(G_{\rm ch}).
\end{equation}
The choice of the coefficient ring and of the lattice is made before any auxiliary twist. Finite extension of the coefficient ring does not change the normalized lengths or the evaluation relations. To see the latter assertion, use the matrices $A_v$ and $B_{v,g}$ above: $A_v$ remains invertible and the condition is given by the same matrix $B_{v,g}A_v^{-1}$ after scalar extension. Thus the finitely many data may all be placed over one sufficiently large coefficient ring. The actual class membership in Proposition~\ref{prop:actual-labelled-rows} and the weights in Proposition~\ref{prop:actual-row-weights} verify the local conditions used here. Thus this construction supplies the Selmer datum for every member of the finite row list before specialization.

\par\medskip\noindent\emph{The finite index set for the choice of character.}\quad
Let $\mathcal E$ be the finite set of systems of Hecke eigenvalues that occur in the good space on $W_m$. Its finiteness follows from the finite dimension: distinct systems give linearly independent eigenspaces, since a finite collection of commuting operators separates any finite collection of distinct systems. Use the disjoint union
\[
 \mathcal J_{\rm row}=(\{1,\ldots,m\}\times\mathcal E)
       \ \sqcup\ \{(j,p):1\le j\le m,\ p\text{ a main pair for }j\}.
\]
For the first summand use the main representation of rank $r$ for the indicated lift of the system. For the second use the rank-one main representation of the indicated critical pair. All choices are made at the trivial twist. The calculation following Proposition~\ref{prop:actual-labelled-rows} proves that the theta-chain Hecke polynomials identify the twisted main representations with their twists by the inverse avatar of $\vartheta$; the resulting identity is \eqref{eq:ambient-trace-match}. For the rank-one row, start with the trivial representation and use the avatar and cyclotomic normalization of the actual main critical pair. Its unique labelled jump is the one supplied by that normalization. The same character $\nu$ and the same inverse avatar enter this row and its integral critical-pair measure, as shown at the end of that calculation.

The clearing theorem applies to the whole lift space at a stage. To explain the needed matching, decompose the good source into common eigenspaces of the finite Hecke algebra and the central type idempotents. For a nonzero eigenvector $v$ at stage $j$, its system $q$ occurs in $\mathcal E$ by the spectral comparison of Theorem~\ref{thm:equal-multiplicities}. The theta map intertwines the spherical operators away from the level with the operators of its lift polynomial, and preserves the prescribed type at the chosen places. Thus the lift of $v$ is one of the generators to which the matching condition for $(j,q)$ applies. These generators span the range, by linearity of the lift. The assertion about occurrence in the final good space uses the full Hecke comparison; it does not follow from a dimension equality. On the line of a main critical pair the sole system is the trivial system and the type labels are $X-1$; the same construction uses the rank-one index in $\mathcal J_{\rm row}$. For the main-pair line, the type projection is the scaled $X-1$ projection of the actual critical-pair lift in Proposition~\ref{prop:actual-labelled-rows}.

\par\medskip\noindent\emph{One specialization.}\quad
Put
\[
 c_\ell=(4f+3)r v_\ell(G_{\rm ch}),\qquad e'_\ell=c_\ell+2^{-\ell}.
\]
For all the indices in $\mathcal J_{\rm row}$, \eqref{eq:native-selmer-datum-cost} is bounded by $c_\ell$. In the auxiliary character selection, include as well the systems of integral character measures for every ramified critical pair and both signs. These form a finite set: the weights and ranks have finite bounded ranges, and for a prescribed weight and finite conductor the remaining choices of character factor through a finite idele class quotient. The simultaneous specialization argument of Section~\ref{sec:regular-specialization} is applied once to this union, at the common torsion level $c_\ell+2$ and with tolerance $2^{-\ell}$. It uses the auxiliary prime $w_0$ and the common exclusions $\mathcal S^+$. The Selmer data were constructed above, and Proposition~\ref{prop:twist-measure} gives the integral coefficients and insertion identities with the same retained-modulus normalization. The common divisibility conditions are imposed by taking the auxiliary torsion order large enough, as in Section~\ref{sec:regular-specialization}. Its polynomial specialization proof therefore supplies a single character $\psi$ with auxiliary support $Q$ such that every $\psi^j$, $1\le j\le m$, has the small-Selmer and measure conditions for every index. The union is taken before specialization, so each power uses this same $\psi$.

Given the character supplied by this specialization, the norm-one class character construction of Lemma~\ref{lem:auxiliary-class-character} supplies the base twist $\xi_\iota$ with $\xi_\iota^{-1}$ having avatar $\psi$. For $\vartheta=\xi_\iota^j$, the support $Q$ is disjoint from the places above $\ell$, so $\ell\nmid\operatorname{Nm}\mathfrak q(\vartheta)$. The small-Selmer bounds apply to both summands of $\mathcal J_{\rm row}$, including the rank-one test, with the same $e'_\ell$. The ratio bound from the measure systems gives, in the normalization of the preceding subsections,
\[
 \log|\iota(R_p(\xi_\iota^j,s)^{-1})|_\ell\le e'_\ell\log\ell.
\]
Proposition~\ref{prop:actual-restricted-clearing} now applies to each spanning lift space at its prescribed stage and to each main-pair line, with the local losses computed on the actual ambient spaces. To pass from the cleared line to a paired test, let $P$ be the orthogonal projection on that line and suppose $aP$ takes the appropriate integral tests to the integral lattice. Then for opposite-embedding integral tests $v,v'$ in the orthogonal-test domain,
\[
 \langle Pv,Pv'\rangle=\langle v,Pv'\rangle,
 \qquad a\langle Pv,Pv'\rangle=\langle v,aPv'\rangle.
\]
The latter value is integral after the class-weight denominator is cleared, by the paired Weyl pairing. In the rank-one case the clearing operator on the image is multiplication by a scalar $a$, so its determinant bound is exactly the scalar bound; there is no second factor of the ambient rank. At the free norm-one source level the remaining class-sum factor is the class number $h_1$ used in \eqref{eq:regular-budget}. The operator and support calculation in Section~\ref{sec:actual-restricted-clearing} identifies these domains with the actual false-lift domains, so these are the simultaneous stage and main-pair bounds.

The quantifiers can now be assembled without a uniform choice of coefficient ring over all primes. At each $\iota$ choose the preceding one base twist. The local determinant and ratio exponents are independent of the stage, of the selected sign and of the particular eigenvector. The finite-set sums of Lemma~\ref{lem:regular-sum} imply the required heights with common multiplier one for the local ratio inequalities, and
\[
 \sum_{\ell\in S}e'_\ell\log\ell\le x_1,
 \qquad \sum_{\ell\in S}\beta_{j,\ell}\le\beta_*\quad (S\text{ finite},\ 1\le j\le m).
\]
The parameter inequalities used in Lemma~\ref{lem:regular-sum} hold for sufficiently large $x$ by Lemma~\ref{lem:regular-numerics}, with $B_{\rm wt}=b$ from the actual weight calculation. Thus all three bounds hold for the same family $(\xi_\iota)_\iota$. Choosing a twist separately at each finite embedding requires no coefficient field that works at every rational prime.
\end{proof}

\subsection{The signed Hecke height}\label{sec:signed-hecke}
For a main pair $p=(\nu,z)$ let $\varphi_1,\varphi$ denote the untwisted and twisted lifts, and let $R_q$ denote the ratio for the fixed ramified flat pair $q=q_2$ of rank four constructed below. The orthogonal projection $\Pi$ to $\C\varphi$ acts by
\[
 \Pi v=\frac{\langle\varphi,v\rangle}{\|\varphi\|^2}\varphi,
 \qquad
 \langle\Pi\Xi,\Pi\Xi'\rangle
 =\frac{\langle\Xi,\varphi\rangle\langle\varphi,\Xi'\rangle}{\|\varphi\|^2}.
\]
Here $\Xi$ and $\Xi'$ are the actual tests at $\iota$ and $\bar\iota$ constructed in Proposition~\ref{prop:actual-main-tests}. The norm identity of Proposition~\ref{prop:rank-one-norm} gives $\|\varphi\|^2/\|\varphi_1\|^2=\operatorname{Nm}(Q)^{e'}R_p$. Consequently

\begin{align}
 R_p^{-1}&=\operatorname{Nm}(Q)^{e'}\frac{\|\varphi_1\|^2}{\|\varphi\|^2}\notag\\
 &=\operatorname{Nm}(Q)^{e'}\|\varphi_1\|^2
 \langle\Pi\Xi,\Pi\Xi'\rangle R_q^{-2}
 \frac{R_q^2}{\langle\Xi,\varphi\rangle\langle\varphi,\Xi'\rangle}.
 \label{eq:main-ratio-factorization}
\end{align}
The local unit $\operatorname{Nm}(Q)^{e'}$ has absolute value one at $\iota$.

\begingroup
\paragraph{Flat pairs and a common scalar.}
We use the four-block construction of Proposition~\ref{prop:four-block}
with its integral point forms and class weights.  For a flat pair $q$
of even target rank $b_q=2z_q\ge4$, write $\varphi_q(\vartheta)$ for its
normalized lift and put
\[
 D_q=M^{2fb_q},\qquad
 I_q(\vartheta)=
 \frac{G_{\rm ch}D_q^2}{\operatorname{Nm}(Q_\vartheta)^{b_q-1}}
                    \|\varphi_q(\vartheta)\|^2.
\]
The row of $q$ is empty.  Thus $D_q$ is independent of its finite-order
character and of $\vartheta$, and $I_q(\vartheta)/I_q(1)=R_q(\vartheta,1)$.
The norm formula makes all these numbers nonzero.  The point-kernel
integrality and paired class-coordinate calculation of
Section~\ref{sec:period-pairings} make $I_q(1)$ algebraic integral at every
finite embedding.

We record a size bound with enough room to use the class-count estimate
already proved in Lemma~\ref{lem:completion-class-count}.  Uniformly in
all empty-row pairs of rank $4\le b_q\le t_0$,
\begin{equation}\label{eq:flat-scalar-size}
                 \log|\sigma I_q(1)|\le x^{40}
                 \qquad(\sigma\in\operatorname{Aut}(\C))
\end{equation}
for sufficiently large $x$.  Here and below a negative logarithm causes
no difficulty.  To prove the bound, put $b'=b_q$.  The finite
inclusion-column indicator is a linear combination of at most
$M^{2fb'}$ normalized translates of the vacuum, with coefficients of
absolute value at most one at every conjugate.  The zero-degree case
of the conjugate vacuum estimate in
Section~\ref{sec:native-upper-size} therefore bounds every conjugate
point-kernel value by
\[
 C_{b'}=(M^{2f})^{b'}
       \exp\bigl(C_d(q_1b'+1)^2+fb'\log4\bigr).
\]
This use of that estimate involves only the positive definite Hom
space of a line and a space of rank $b'$, the integral vacuum, and the
finite indicator.  No upper determinant or signed-height estimate is
used.  The actual untwisted target level contains the principal
congruence of $(\pi_M\pi_N)$, and the source chosen level does also.
Lemma~\ref{lem:completion-class-count}, with $b'\le t_0\le x^6$, gives
\[
 h_{b'},h_1\le e^{x^{38}}.
\]
Indeed its full-level logarithm is $O_d(x^{36}\log x)$ and its extra
level logarithm is at most
$fb'^2(\log M+\log N)=O(x^{25}mL)$; both are $o(x^{38})$.
The class weights are reciprocal positive stabilizer orders, hence
at most one.  The triangle inequality for a source class sum gives
\[
 \|\varphi_q\|_\sigma^2
       \le h_{b'}(h_1C_{b'})^2\le e^{3x^{38}}C_{b'}^2.
\]
For an arbitrary $\sigma$ the conjugate of its Hermitian square is a
mixed pairing between the $\sigma$ and $c_0\sigma c_0$ coordinates.
Cauchy--Schwarz and the same two bounds give
$|\sigma(\|\varphi_q\|^2)|\le e^{3x^{38}}C_{b'}^2$.
Moreover
\[
 \log(G_{\rm ch}D_q^2)
 \le2f(rt_0)^2\log M+4fb'\log M=o(x^{34}).
\]
The parameter formulas give $q_1=O_d(x^{11}\log x)$, $f\le q_1$,
$b'\le15x^5$ and $\log M\le22L\le22x^{1/100}$.  In particular
$\log C_{b'}=O_d(x^{32}(\log x)^2)=o(x^{34})$.
Adding these three logarithmic bounds proves
\eqref{eq:flat-scalar-size}.

Let $\mathcal X$ be the finite group of weight-zero tame characters
of the norm-one torus, with tame part supported on the chosen places.
For $\chi\in\mathcal X$ and even $b'=2z'\ge4$, the critical character
$\chi\upsilon_1^{-z'}$ has constant negative weight $z'$.  Its rank
twist has full source character $\chi$.  Consequently it defines an
empty-row pair of rank $b'$ with that full source character, on the
same framed standard spaces and with the same chosen level.

Fix the actual main pair $p=(\nu,z)$ at stage $j$, and put $n=2z$.
Take $q_2$ of rank four with full source character $\chi_M$ and its
prescribed tame part.  This pair is ramified at every chosen place,
since the character $\chi_M$ there is nontrivial.  For each
$\chi\in\mathcal X$ choose $q_{1,\chi}$ of rank $n-20$ and
$q_{3,\chi}$ of rank four, both with full source character $\chi$.
These ranks satisfy $4\le n-20,n\le t_0$, since $m<z\le r$ and
$m\ge10000$.  Put $N_{\mathcal X}=|\mathcal X|$ and choose a nonzero
algebraic number $L_{\rm flat}$ satisfying
\begin{equation}\label{eq:flat-geometric-mean}
 L_{\rm flat}^{N_{\mathcal X}}
   =\prod_{\chi\in\mathcal X}
       I_{q_{3,\chi}}(1)I_{q_{1,\chi}}(1).
\end{equation}
The product is nonzero.  Equation~\eqref{eq:flat-scalar-size} gives
$\log|\sigma L_{\rm flat}|\le2x^{40}$ for every $\sigma$.
For every $\psi\in\mathcal X$ and every finite embedding there is a
factorization $\psi=\psi_3\psi_1$ such that
\begin{equation}\label{eq:flat-factor-selection}
 W:=I_{q_{3,\psi_3}}(1)I_{q_{1,\psi_1}}(1),
                   \qquad |W|_\iota\ge|L_{\rm flat}|_\iota.
\end{equation}
In fact, as $\psi_3$ runs over $\mathcal X$, the character
$\psi_1=\psi\psi_3^{-1}$ runs over it once, and the product of the
$N_{\mathcal X}$ resulting $W$'s is
$L_{\rm flat}^{N_{\mathcal X}}$.  If all their absolute values were
smaller than $|L_{\rm flat}|_\iota$, their product would have smaller
absolute value than its defining value.  Thus one factor has the
asserted size.  The number $L_{\rm flat}$ was chosen before $\iota$,
$\psi$ or the auxiliary twist.

\paragraph{The actual derivative and test.}
Write $l_\tau=c_\tau-z$ for the row of $p$.  Its defining interval and
Proposition~\ref{prop:actual-row-weights} give
\[
 w_j-t_0\le l_\tau\le w_j,\qquad
 \kappa_\tau+t_0\le w_j\le\kappa_\tau+x^{42},
 \qquad \kappa_\tau\le l_\tau\le\kappa_\tau+x^{42}.
\]
For the second inequalities use $w_j=\kappa_\tau+(j+\tfrac12)\Delta$,
$1\le j\le m$, $\Delta=2r^8$, and the scale bounds.  Thus the actual
row is in the interval of Corollary~\ref{cor:common-twelve}.
Let $T_0\ne0$ be its common multiplier, and set
\[
 L_{\rm twist}=I_{q_2}(1),\qquad
 c_*=T_0L_{\rm twist}L_{\rm flat}.
\]
All choices in $c_*$ precede the coefficient prime and the auxiliary
twist.  They satisfy
\begin{equation}\label{eq:main-common-scalar}
 c_*\ne0,\qquad
 \log|\sigma c_*|\le fmb/k+3x^{40}\le\beta_*
              \qquad(\sigma\in\operatorname{Aut}(\C)).
\end{equation}
For the last inequality, the ratio of $fmb/k$ to $\beta_*$ is
$m^2/(xL^3)\le4/L^3$, and $x^{40}/\beta_*\to0$ by
Lemma~\ref{lem:scale-bounds}.

Fix now $\iota\mid\ell$ and a permitted twist $\vartheta$, so that
$\ell\nmid\operatorname{Nm}(Q_\vartheta)$.  Let $\alpha$ and $x_0$ be
the multi-index and residue indicator selected by
Corollary~\ref{cor:common-twelve}.  Put
\[
 A_\alpha=\frac{\prod_{\tau\in\Phi}l_\tau!}
                   {\prod_{\tau\in\Phi}\prod_{a=1}^{12}\alpha_{\tau a}!},
 \qquad J_p=\sum_{\tau\in\Phi}l_\tau=|\alpha|,
 \qquad
 c_\alpha=\frac{s^{12}}{T_0}A_\alpha(\pi_Mj_*)^{J_p}.
\]
The scale is $\pi_Mj_*$, with translation denominator $\bar\pi_M$,
as in Section~\ref{f2:sec:scale-parity}.  If $S_{I_{x_0}}$ is the
unscaled coherent series, the coefficient identity is exactly
\[
 [Z^\alpha]J(\pi_Mj_*,I_{x_0})
       =\frac{(\pi_Mj_*)^{J_p}}{\alpha!}
                         \partial^\alpha S_{I_{x_0}}(0).
\]
In particular the chosen coefficient and the actual lift have the
same scale.  Define $s_0(g)$ to be the unscaled twelve-coordinate
kernel with this indicator, the monomial $X^\alpha$, and full source
character
\[
 \chi_0=b_{p,\vartheta}/b_{q_2,\vartheta}.
\]
The auxiliary characters cancel in this quotient.  At the identity
$s_0(1)=\partial^\alpha S_{I_{x_0}}(0)$, and the coefficient estimate
becomes
\begin{equation}\label{eq:main-coefficient-lower}
                    \ell^{-s_\ell}\le|c_\alpha s_0(1)|_\iota,
 \qquad s_\ell=\sum_{\tau\in\Phi}s_\ell(\kappa_\tau,\tau).
\end{equation}

Let $\mathcal C$ be the norm-one source class group at the chosen
level, $N_c=|\mathcal C|=h_1$, and choose its representatives $g_a$.
The stabilizers are trivial by the two principal conditions at the
distinct rational primes of $M$.  Choose $z_0=g_1^{-1}$, where $g_1$
is the representative of the identity class.  For a character
$\psi$ of $\mathcal C$ put
\[
 A_\psi=\frac1{N_c}\sum_{a\in\mathcal C}
              \psi(\det(g_a z_0))s_0(g_a z_0).
\]
Every such character has a weight-zero tame extension in
$\mathcal X$: its finite part is trivial on the rational points and
on the principal chosen level, and its real part is trivial.  Finite
character orthogonality gives the exact identity
\[
 \sum_{\psi\in\widehat{\mathcal C}}A_\psi=s_0(1).
\]
The division by $N_c$ has already cancelled in this equality.  The
ultrametric inequality therefore gives a $\psi$ with
$|A_\psi|_\iota\ge|s_0(1)|_\iota$, even when $\ell\mid N_c$.
Choose $\psi_3,\psi_1$ by \eqref{eq:flat-factor-selection}, and write
$A=A_\psi$.

Apply Proposition~\ref{prop:four-block} to the blocks
$12,4,4,n-20$, using the first-block character $\chi_0/\psi$, the
pair $q_2$ at $\vartheta$, and $q_{3,\psi_3},q_{1,\psi_1}$ at the
trivial twist.  Their full source characters multiply to
$b_{p,\vartheta}$, because $\psi_3\psi_1=\psi$.
The residue column $(x_0;e_2;e_3;e_1)$ is nonzero at every chosen
place, and the distinguished row at a twist place lies in the
second block.  Thus the integral change of finite frame used there
exists for this selected $x_0$, including when $x_0=0$.
The rank inequality is $45<n$, which follows from $z>m\ge10000$.
The main-pair character is nontrivial at the chosen places, and the
auxiliary character is nontrivial at each place of its exact modulus.
These check all finite and rank hypotheses of the false-lift period
vanishing in that proposition.  Its resulting $\Xi$ is integral at
every embedding over $\ell$ and orthogonal to the actual false lifts.

For clarity we retain all normalization factors in its pairing
identity.  Let $k_g$ be the actual main unscaled kernel and
$T_p=\sum_{a\in\mathcal C}k_{g_a z_0}$ its unscaled trivial-source
lift.  Dividing the first-block character by $\psi$ multiplies its
kernel at $g$ by $\psi(\det g)$.  Hence the four-block identity and
its sum are
\begin{align*}
 N_c^3s^{n-12}\langle\Xi,k_g\rangle
   &=A_\alpha W I_{q_2}(\vartheta)\,
                         \psi(\det g)s_0(g),\\
 N_c^3s^{n-12}\langle\Xi,T_p\rangle
   &=A_\alpha W I_{q_2}(\vartheta)\,N_cA.
\end{align*}
The three powers of $N_c$ come from the three flat contractions.
Their scalar coefficients are integral away from $Q_\vartheta$:
with $d_h$ a flat-target stabilizer order, each coefficient has the
form
\[
 \frac{G_{\rm ch}}{d_h}\,
 \frac{D_q}{\operatorname{Nm}(Q_q)^{b_q-1}}\,
                    (D_q\varphi_q(h)).
\]
Here $d_h\mid G_{\rm ch}$, $D_q\varphi_q(h)$ is integral, and the
level norm is an $\ell$-unit.  This also explains why the
class-number factor $N_c$ is not an additional denominator in the
test lattice.

The normalized main lift is
$\varphi=s^n(\pi_Mj_*)^{J_p}T_p$.  Multiplying the summed identity by
$s^{12}(\pi_Mj_*)^{J_p}/N_c$, and using
$I_{q_2}(\vartheta)=L_{\rm twist}R_{q_2}(\vartheta,1)$, gives
\begin{equation}\label{eq:main-test-exact-scalar}
 T_0L_{\rm twist}W\,(c_\alpha A)
       =N_c^2\frac{\langle\Xi,\varphi\rangle}
                         {R_{q_2}(\vartheta,1)}.
\end{equation}
The single $T_0$ cancels the $T_0^{-1}$ in $c_\alpha$.
The three flat ranks sum to $n-12$, so their powers of $s$ leave
exactly $s^{12}$; the averaged source sum removes exactly one of the
three factors $N_c$.  Thus the equality holds before taking any
absolute values.

Equations~\eqref{eq:flat-factor-selection},
\eqref{eq:main-coefficient-lower} and
\eqref{eq:main-test-exact-scalar}, and $|N_c|_\iota\le1$, yield
\begin{align*}
 |c_*|_\iota\ell^{-s_\ell}
 &\le |T_0L_{\rm twist}W|_\iota\,|c_\alpha A|_\iota\\
 &=\left|N_c^2\frac{\langle\Xi,\varphi\rangle}
                         {R_{q_2}(\vartheta,1)}\right|_\iota
 \le\left|\frac{\langle\Xi,\varphi\rangle}
                         {R_{q_2}(\vartheta,1)}\right|_\iota.
\end{align*}
The construction applies at $\bar\iota=\iota\circ c_0$ with the same
$\vartheta$ and the same $c_*$.  The selected indicator, characters
and test may change.  The test at $\bar\iota$ is again integral at
all embeddings above $\ell$, by the preceding contraction formula.
We have therefore proved the following assertion.

\endgroup

\begin{proposition}[Paired tests for an actual main pair]\label{prop:actual-main-tests}
For the actual main pair $p$ and the fixed ramified flat pair $q_2$ of
rank four, the scalar $c_*$ of \eqref{eq:main-common-scalar} works for
every permitted twist.  At each $\iota\mid\ell$ there are integral
tests $\Xi,\Xi'$, both orthogonal to the false lifts, such that

\begin{equation}\label{eq:paired-main-height}
 \begin{aligned}
 |\langle\Xi,\varphi\rangle|_\iota
      &\ge |c_*R_{q_2}(\vartheta,1)|_\iota\ell^{-s_\ell},\\
 |\langle\Xi',\varphi\rangle|_{\bar\iota}
      &\ge |c_*R_{q_2}(\vartheta,1)|_{\bar\iota}\ell^{-s_\ell},\\
 2\sum_{\ell\ {\rm prime}}s_\ell\log\ell&=F_0.
 \end{aligned}
\end{equation}
\end{proposition}
The last equality is the definition of $F_0$ and the local prime
sums in Section~\ref{sec:arithmetic-sums}.

\paragraph{The untwisted norm on the same framed space.}
Use the empty-row reference $q_0=(\upsilon_1^{-z},z)$ of the same
rank $n=2z$ as $p$, with no auxiliary places.  The pairs $p$ and $q_0$
are both defined on the standard framed line and the standard framed
space of rank $n$; their finite datum at the chosen places is the
same inclusion-column indicator.  Their vacuum scale $s$, jet scale
$\pi_Mj_*$, class representatives and reciprocal stabilizer weights
are therefore identical.  The main row is $l_\tau$ and the reference
row is zero.  Put
\[
 I_{\rm flat}=G_{\rm ch}M^{8fz}\|\varphi_{q_0}(1)\|^2,
 \qquad H=I_{\rm flat}/\|\varphi_p(1)\|^2.
\]
The point-kernel denominator is $M^{4fz}$ for this reference.  The
paired integral Weyl coordinates and the stabilizer divisibility
prove $I_{\rm flat}\in\mathcal O_\iota$ for every finite embedding.
Both norms are nonzero, so $H\ne0$.

We apply the main-to-flat comparison of Corollary~\ref{astra:c4:main-flat-height} to these two actual pairs.  Its cancellation
can be written in the present notation as
\[
 |\sigma H|=\frac{G_{\rm ch}M^{8fz}}
                       {d_X\prod_{\tau\in\Phi}l_\tau!}
 \left(\frac M\Omega\right)^{-J_p}
 \frac{|L^C(z,\xi_{q_0,\sigma})|}
      {|L^C(z,\xi_{p,\sigma})|}.
\]
The vacuum scalar, real and finite group volumes, and chosen-place
factors cancel because the framed spaces and the rank agree; the
transported row degrees are a permutation of the original ones.
The characters $\xi_{q_0,\sigma}$ and $\xi_{p,\sigma}$ are the
transported effective unitary characters.  This formula is unchanged
if one writes the kernel at the conjugate scale:
multiplication of the main lift by
$(\bar\pi_M/\pi_M)^{J_p}$ leaves its squared norm exactly unchanged,
since $\pi_M\bar\pi_M=M$.  Thus no finite rescaling of the test in
\eqref{eq:main-test-exact-scalar} is involved.

Since $z\ge2$, the absolutely convergent Euler products satisfy
$\zeta(2)^{-2f}\le|L^C(z,\xi)|\le\zeta(2)^{2f}$.  Taking logarithms,
with $s_\infty(u)=\log(u!)+u\log(M/\Omega)$, gives
\begin{align*}
 \log|\sigma H|
 &\le\log G_{\rm ch}+8fz\log M+4f\log\zeta(2)
                 -\sum_{\tau\in\Phi}s_\infty(l_\tau)-\log d_X\\
 &\le\beta_*-\sum_{\tau\in\Phi}s_\infty(\kappa_\tau)
   =\beta_*-J.
\end{align*}
Here $M/\Omega>1$, $l_\tau\ge\kappa_\tau$ and $d_X\ge1$.
The positive logarithmic terms are polynomially bounded in $x$ and
are at most $\beta_*$ for sufficiently large $x$.  Hence $H$ is a
single multiplier for the signed height $\beta_*-J$ of the main
untwisted norm, with zero finite error.

\begin{proposition}\label{prop:main-height}
At the common regular family, $(R_p(\xi_\iota^j)^{-1})_\iota$ has height at most $6\beta_*-J_0$.
\end{proposition}
\begin{proof}
Use $H=I_{\rm flat}/\|\varphi_1\|^2$ as the common multiplier for $\|\varphi_1\|^2$. The integrality of $I_{\rm flat}$ and the bound for $\sigma(H)$ give height at most $\beta_*-J$. By Proposition~\ref{prop:actual-restricted-clearing} and Lemma~\ref{lem:regular-sum}, the factor $\langle\Pi\Xi,\Pi\Xi'\rangle$ has height at most $\beta_*$. The ramified ratio bound gives height at most $2x_1$ for $R_q^{-2}$.

For the last factor of \eqref{eq:main-ratio-factorization}, apply the paired estimate \eqref{eq:paired-main-height} at both finite embeddings. Hermitian symmetry gives
\begin{align*}
 |\langle\Xi,\varphi\rangle\langle\varphi,\Xi'\rangle|_\iota
 &=|\langle\Xi,\varphi\rangle|_\iota|\langle\Xi',\varphi\rangle|_{\bar\iota}\\
 &\ge |c_*\bar c_*R_q^2|_\iota\ell^{-2s_\ell},\\
 \left|c_*\bar c_*\frac{R_q^2}{\langle\Xi,\varphi\rangle\langle\varphi,\Xi'\rangle}\right|_\iota
 &\le\ell^{2s_\ell}.
\end{align*}
For every $\sigma$, $|\sigma(c_*\bar c_*)|\le e^{2\beta_*}$. Thus the fourth factor of \eqref{eq:main-ratio-factorization} has height at most $2\beta_*+F_0$. Lemma~\ref{lem:height-calculus} bounds the height of the product by
\begin{align*}
 (\beta_*-J)+\beta_*+2x_1+2\beta_*+F_0
 &=4\beta_*+2x_1-J_0\\
 &\le6\beta_*-J_0,
\end{align*}
since $x_1\le\beta_*$ for large $x$.
\end{proof}
For stage $j$ put $I_{\rm ex}=\{0,+,-\}$ and
\[
 n_j=j+\frac{t_0-11m-1}{2},\qquad
 z_0=\frac{7m+k}{2},\quad z_+=m,\quad z_-=\frac m2.
\]
These are integers: $m,k$ are even and $t_0$ is odd.  The three
exchange characters, with the splitting character fixed throughout
the chain, are
\[
 \nu_0=\mu_j^0\upsilon_1^{n_j},\qquad
 \nu_+=\upsilon_1^{-m}\chi_M^j,\qquad
 \nu_-=\upsilon_1^{-m/2}\chi_M^{-j}.
\]
Here $\mu_j^0$ is the untwisted character of the $j$-th lift.  The
signs of the auxiliary twist are $s_0=s_+=1$ and $s_-=-1$.
The negative weight of $\nu_0$ at $\tau$ is $c_\tau=w_j(\tau)-n_j$,
and those of $\nu_+$ and $\nu_-$ are $m$ and $m/2$ respectively.
These are the characters of the three exchanges in
Section~\ref{sec:comparison-operators}; no character is chosen after the
regular family.

We check the main and ramified factors of their Hecke values.  The
parameter inequalities give $100m\le k$ and $r=k+m-1$.  Hence
\[
 m<\frac{7m}{2}<z_0=\frac{r+6m+1}{2}\le r,
 \qquad 0<n_j\le t_0-r.
\]
In particular
\[
       w_j+r-t_0\le c_\tau\le w_j.
\]
For every integer $7m/2<z\le z_0$, the character $\nu_0$ and point
$z$ therefore satisfy exactly the main-pair rank and weight
intervals used above.  The critical inequality $z\le c_\tau$ follows
from $n_j+z_0\le k+t_0+1\le w_j$.  Its tame part is $\chi_M^j$.
The other two characters have tame parts $\chi_M^{\pm j}$ and
constant negative weights $z_\pm$, so each lowered point
$1\le z\le z_\pm$ is a critical pair.  The order of $\chi_M$ at
every chosen place exceeds $8m$.  Since $1\le j\le m$, all three
tame parts are nontrivial there and are trivial outside the chosen
places.  Every remaining lowered pair is thus one of the ramified
pairs included in the simultaneous measure specialization.

Define
\[
 A=\{(0,z):7m/2<z\le z_0\},\qquad
 B=\{(i,z):i\in I_{\rm ex},\ 1\le z\le z_i\}\setminus A.
\]
The counts, with their exact ranges, are
\[
 |A|=z_0-7m/2=k/2,\qquad
 |B|=7m/2+z_++z_-=5m.
\]
Their signed Hecke product and ratio are
\begin{align*}
 H_j(\vartheta)&=
 \prod_{i\in I_{\rm ex}}\left(
   \prod_{w\in C\cup Q_\vartheta}q_w^{z_i^2}
   \prod_{z=1}^{z_i}
       |L^{C\cup Q_\vartheta}(z,(\nu_i\vartheta^{s_i})^{-1})|^2
                           \right),\\
 \rho_j(\vartheta)&=H_j(\vartheta)/H_j(1).
\end{align*}
Dividing each factor by its untwisted value, and using the same
omitted-place convention in the definition of $R_p$, gives the
exact factorization
\[
 \rho_j(\vartheta)=
 \operatorname{Nm}(Q_\vartheta)^{z_0^2+m^2+(m/2)^2}
 \left(
  \prod_{(i,z)\in A}R_{(\nu_i,z)}(\vartheta,1)
  \prod_{(i,z)\in B}R_{(\nu_i,z)}(\vartheta,s_i)
 \right)^2.
\]
All characters, endpoints and index sets in this identity were fixed
before $\vartheta$.
\begin{theorem}\label{thm:signed-hecke}
At the common regular family,

\begin{equation}\label{eq:target-hecke-height}
 h\bigl((\rho_j(\xi_\iota^j)^{-1})_\iota\bigr)\le10mx_1+k(6\beta_*-J_0).
\end{equation}
\end{theorem}
\begin{proof}
Each auxiliary level ratio is a finite-place unit at the prime of the chosen embedding. Apply Proposition~\ref{prop:main-height} to each main pair and the ramified bound to each remaining pair. Doubling the sum of their heights gives $2((k/2)(6\beta_*-J_0)+5mx_1)$.
\end{proof}

\section{Local divisibility and integral carrying matrices}\label{sec:local-divisibility}

We use the source and integral lattices of Section~\ref{sec:ramified-source}.

\subsection{Collisions in the prime-power sums}\label{sec:composite-divisibility}
For a nonsplit prime $p<x_1$ let $o_0$ denote the order of $-p$ modulo $q_0$ and $r_p=\lceil\log_p m\rceil$. Call $p$ exceptional if it is inert, $p\not\equiv\pm1\pmod m$, $o_0$ is odd and $o_0\le r_p$. Define
\[
 \operatorname{coll}(p)=\sum_{\substack{\tau\in A,\ e\ge1\\\chi_{-d}(p^e)\ne1,\ [-p^e]\tau\in A}}a/p^e,
 \qquad j_p=\lceil2mfa/p\rceil.
\]
\begin{lemma}\label{lem:collision-bound}
At any nonsplit $p<x_1$, $m \operatorname{coll}(p)\le j_p$. Outside the exceptional primes, $m\operatorname{coll}(p)\le\operatorname{loss}(p)$.
\end{lemma}
\begin{proof}
A collision implies $-p^e\equiv1\pmod{q_0}$, hence modulo eight. An even exponent would give $-p^e\equiv-1\pmod8$. Thus $e$ is odd and $o_0\mid e$. Summing the geometric tail from the least collision exponent $e_0$ gives $\operatorname{coll}(p)\le2fa/p^{e_0}$. If $p\equiv\pm1\pmod m$, the factor $m$ in the loss in Section~\ref{sec:parameters} pays $m \operatorname{coll}(p)$. If $o_0$ is even there are no collisions; in particular $-d$ has order two modulo $q_0$. In the remaining nonexceptional case $e_0>r_p$, so $m \operatorname{coll}(p)\le2fa/p$. These bounds prove both assertions.
\end{proof}

\subsection{Divisibility of Schur derivatives}\label{sec:charged-jets}

The integral estimates in Section~\ref{sec:local-derivatives} concern individual derivatives of theta series. At a prime where some of the one-row factors have large degree, we need the determinant of a family of such derivatives. We use the polynomial covariance of the Weyl lattice to work with products of minors. This also permits a choice of directions that eliminates the low-degree terms of the exponential in Proposition~\ref{prop:cm-normal-form}.

Fix a nonsplit prime $p$ and a finite embedding $\iota$ above $p$. Throughout this subsection use $v=v_p$, normalized by $v(p)=1$, on $\C_p$, and put $\mathcal O=\{z\in\C_p:v(z)\ge0\}$. Fix a stage with source rank $n=n_j$ and target rank $u=n_{j+1}$. Use the diagrams of the Schur derivatives, with $\kappa_{\tau h}$ columns of height $h$, $1\le h<u$, at $\tau\in\Phi$. In the nonzero Schur coordinates we use heights $h\le n$; higher minors vanish on the $u\times n$ matrices. Full-height determinant factors in the source Weyl coordinates have their original multiplicities. In the jet calculation they do not change the degree of the derivative. Write
\[
 a_\tau=\kappa_{\tau1},\qquad c_{j,\tau}=\sum_{2\le h<u}\kappa_{\tau h},\qquad
 l_{j,\tau}=\sum_{2\le h<u}h\kappa_{\tau h},\qquad
 B_j=\sum_{\tau\in\Phi}(a_\tau+l_{j,\tau}).
\]
We use the stage weights when $a_\tau=a\one_A(\tau)$ and
\[
 k\kappa_\tau\le l_{j,\tau}\le k\kappa_\tau+x^{60},\qquad
 0\le c_{j,\tau}\le\kappa_\tau+x^{60}.
\]
For $S\subseteq\Phi$ set $a^\circ_\tau=a_\tau\one_{\Phi\setminus S}(\tau)$; we remove only the singleton columns at $S$ in computing the deductions. For each $e\in I^\circ$ of Proposition~\ref{prop:cm-normal-form} write $\tau'=[-p^e]\tau$ and define
\begin{align}
 d_{j,\tau,e}(S)&=\min(a^\circ_\tau/p^e,a^\circ_{\tau'}+c_{j,\tau'})+c_{j,\tau}/p^e
                  +\min(l_{j,\tau}/p^e,l_{j,\tau'}),\notag\\
 \lambda_{p,j}&=fu^3(1+\log_p\max(B_j,1)),\notag\\
 D_{p,j}(S)&=\gamma_p B_j-v(\pi_p)\sum_{e\in I^\circ}\sum_{\tau\in\Phi}d_{j,\tau,e}(S)-\lambda_{p,j}.
 \label{eq:charged-deduction}
\end{align}
The sum converges, since $d_{j,\tau,e}(S)\le (a_\tau+c_{j,\tau}+l_{j,\tau})p^{-e}$. At the ramified prime $I^\circ$ includes zero; the term with $e=0$ enters the deduction but not $\gamma_p$.

Choose nonnegative integers $w_{\tau hb}$ for $\tau\in\Phi$, $1\le h<u$ and $1\le b\le u$. We call them admissible for $S$ if, for every $e\in I^\circ$, every $\tau\in\Phi$ and every row $b$, the inequality
\begin{equation}\label{eq:charge-condition}
 w_{\tau1b}+w_{\tau'h'b}\ge1
\end{equation}
holds whenever both a height-one column at $\tau$ and a height-$h'$ column at $\tau'$ occur and either $\tau\in S$ or $h'=1$ and $\tau'\in S$. If a filling $i'$ specifies the rows of each column $C$, write $h(C)$ for its height and $b_{i'}(C,s)$ for the row in its $s$-th box. Its charge is
\[
 \mathfrak c(i'):=\sum_{\tau\in\Phi}\sum_{C\text{ at }\tau}\sum_{s=1}^{h(C)}w_{\tau,h(C),b_{i'}(C,s)}.
\]

\begin{lemma}\label{lem:charged-directions}
Let $y_{\tau i}\in\mathcal O^n$ for $\tau\in\Phi$ and $1\le i<u$. There exist matrices $g_{\tau h}\in M_h(\mathcal O)$ of nonzero determinant such that, with
\[
 \beta_{\tau hk}=\sum_{i=1}^h(g_{\tau h})_{ki}y_{\tau i},\qquad
 \sum_{\tau\in\Phi}\sum_{1\le h<u}\kappa_{\tau h}v(\det g_{\tau h})
 \le v(\pi_p)\sum_{\substack{e\in I^\circ\\p^e\le B_j}}\sum_{\tau\in\Phi}d_{j,\tau,e}(S),
\]
we have
\begin{equation}\label{eq:charged-congruence}
 \sum_{a=1}^{n}\beta_{\tau hk,a}^{p^e}\beta_{\tau'h'k',a}\in\pi_p\mathcal O
\end{equation}
for all occurring heights and $p^e\le B_j$, except when $h=1$ and $\tau\in S$, or when $h=h'=1$ and $\tau'\in S$.
\end{lemma}
\begin{proof}
First consider integral rows $z_1,\dots,z_h$ and a linear functional $\lambda$ with integral values on them. For $\eta\in\mathcal O\setminus\{0\}$, if some $\lambda(z_i)\notin\eta\mathcal O$, choose $z_{i_0}$ with maximal $|\lambda(z_{i_0})|_p$ and make the substitutions
\[
 z_i\longmapsto z_i-\frac{\lambda(z_i)}{\lambda(z_{i_0})}z_{i_0}\quad(i\ne i_0),\qquad
 z_{i_0}\longmapsto\frac{\eta}{\lambda(z_{i_0})}z_{i_0}.
\]
All coefficients belong to $\mathcal O$; the new values of $\lambda$ are zero except for $\eta$. The determinant valuation equals $v(\eta)-v(\lambda(z_{i_0}))\le v(\eta)$. If all the values belong to $\eta\mathcal O$, take the identity.

Fix $(\tau,e)$, put $P=p^e$ and choose $\eta$ with $\eta^P=\pi_p$. For each $\gamma\in\mathcal O^n$ choose $P$-th roots of its coordinates. Since $p\in\pi_p\mathcal O$,
\[
 \left(\sum_{a=1}^n\gamma_a^{1/P}z_a\right)^P
 \equiv\sum_{a=1}^n\gamma_a z_a^P\pmod{\pi_p\mathcal O}.
\]
Thus a restriction on the source row costs at most $v(\eta)=v(\pi_p)/P$, and a restriction on the target row costs at most $v(\pi_p)$. We impose the congruences in three groups.

For each higher source column, use the first target direction as $\gamma$ and impose the restriction on its entire span. Every singleton at the target lies on its original first direction, up to an integral multiple. The total cost is at most $c_{j,\tau}v(\pi_p)/P$. For the retained source singletons, either multiply each singleton direction by $\eta$ or impose its functional on every retained target column span. Since the source singletons have one common direction, the smaller of the two costs is
\[
 v(\pi_p)\min(a^\circ_\tau/P,a^\circ_{\tau'}+c_{j,\tau'}).
\]
For pairs of higher columns, multiply all source rows by $\eta$ or all target rows by $\pi_p$. The smaller cost is $v(\pi_p)\min(l_{j,\tau}/P,l_{j,\tau'})$.

An integral change of rows preserves a congruence already imposed on a pair of spans: Frobenius is additive modulo $\pi_p$, and the target pairing is linear. The same reasoning applies when the two spans coincide, by imposing the restriction first against the original span. Compose these changes over the finite set of $(\tau,e)$ with $p^e\le B_j$. The determinant valuations add with the column multiplicities, giving the stated inequality.
\end{proof}

For a homogeneous polynomial $H$ in the matrix variables $Z_{\tau ba}$, let $\mathscr J(H,F):=H(\partial_Z)F(0)$, where $F$ denotes the series at the unscaled argument $Z$. Write $F=J(cj_*,F_0)$ in Proposition~\ref{prop:cm-normal-form}; thus $F_0$ has level one at $p$ and $|c|_p\le1$. The variables in the matrix version of that proposition give
\[
 \Gamma_e(Z)=\sum_{\tau\in\Phi}\sum_{b=1}^u\sum_{a=1}^n Z_{\tau ba}^{p^e}Z_{\tau' ba}.
\]

\begin{theorem}\label{thm:charged-schur}
Assume the normal form of Proposition~\ref{prop:cm-normal-form}. For any admissible $w$ and any source and target standard fillings $i,i'$ in the Schur polynomial coordinates, the derivative entry $J_{i'i}$ satisfies
\[
 v(J_{i'i})\ge D_{p,j}(S)-\mathfrak c(i').
\]
\end{theorem}
\begin{proof}
The constant term is integral if $B_j=0$. Suppose $B_j>0$, and take integral matrices $y_\tau$ of source directions. For each target filling $i'$ form $\Pi_{i'}(Z,y)$ by taking the product of the minors of $Z_\tau y_\tau$ with row set from each column of $i'$ and first $h(C)$ columns. Use Lemma~\ref{lem:charged-directions} and introduce $U_{\tau hbk}$ with $1\le k\le h<u$ for the occurring heights. There are at most $fu^3$ such variables. Put
\[
 Z_{\tau ba}(U)=\sum_{\substack{1\le h<u\\\kappa_{\tau h}>0}}\sum_{k=1}^h p^{w_{\tau hb}}\beta_{\tau hk,a}U_{\tau hbk},\qquad
 G(U)=F(\varpi Z(U)).
\]
Modulo $\pi_p$, writing $P=p^e$, we have
\begin{align*}
 \Gamma_e(Z(U))\equiv{}&\sum_{\tau\in\Phi}\sum_{b=1}^u
 \sum_{\substack{h,h'\text{ occurring}\\1\le k\le h,\ 1\le k'\le h'}}
 p^{Pw_{\tau hb}+w_{\tau'h'b}}\\[-2pt]
 &\hspace{8mm}\cdot\left(\sum_{a=1}^n\beta_{\tau hk,a}^{P}\beta_{\tau'h'k',a}\right)U_{\tau hbk}^{P}U_{\tau'h'bk'}.
\end{align*}
If $P\le B_j$, each term belongs to $\pi_p\mathcal O[U]$ by \eqref{eq:charged-congruence} or by \eqref{eq:charge-condition}. If $P>B_j$, the degree exceeds $B_j$. Consequently, through degree $B_j$, the exponential in $G$ has the form $\exp(C_p\pi_p H)$ with $H$ an integral series of positive order. The equality $v(C_p\pi_p)=1/(p-1)$ gives
\[
 v\big((C_p\pi_p)^t/t!\big)=t/(p-1)-v(t!)\ge0\qquad(t\ge0).
\]
The coefficients of $G$ through degree $B_j$ are therefore integral.

Let $D_{i'}(U)$ be the product of the corresponding minors in the $U$ variables. For each monomial $U^\alpha$ of degree $B_j$ in $D_{i'}$, differentiating $G$ gives $\alpha![U^\alpha]G$. Legendre's formula gives, with $r_U\le fu^3$ the number of variables,
\begin{align*}
 v(\alpha!)&=\sum_{\nu=1}^{r_U}\frac{\alpha_\nu-s_p(\alpha_\nu)}{p-1}\\
 &\ge \frac{B_j}{p-1}-r_U(1+\log_p B_j),
\end{align*}
where $s_p$ denotes the sum of base-$p$ digits. The same bound holds for $\mathscr J(D_{i'},G)$. On the other hand, the chain rule for $F(\varpi Z(U))$ replaces each $\partial_{U_{\tau hbk}}$ by
\[
 \varpi p^{w_{\tau hb}}\sum_{a=1}^n\beta_{\tau hk,a}\partial_{Z_{\tau ba}}.
\]
In each column of height $h$, the determinant of the matrix of direction derivatives acquires $\det g_{\tau h}$ and the indicated row factors. Thus
\begin{align*}
 \mathscr J(D_{i'},G)&=\varpi^{B_j}p^{\mathfrak c(i')}
 \prod_{\tau\in\Phi}\prod_{1\le h<u}(\det g_{\tau h})^{\kappa_{\tau h}}
 \mathscr J(\Pi_{i'}(\cdot,y),F),\\
 v(\mathscr J(\Pi_{i'}(\cdot,y),F))&\ge B_j/(p-1)-\rho_p B_j-\mathfrak c(i')\\
 &\quad-v(\pi_p)\sum_{e\in I^\circ}\sum_{\tau\in\Phi}d_{j,\tau,e}(S)-\lambda_{p,j}\\
 &=D_{p,j}(S)-\mathfrak c(i').
\end{align*}
Here the product ranges over occurring heights, or we take $g_{\tau h}=1$ for missing heights.

Finally the Cauchy--Binet identity in each minor and the straightening of the product give
\[
 \Pi_{i'}(Z,y)=\sum_{i\in\mathcal I_{\rm src}}H_{i'i}(Z)b_i(y),\qquad
 \mathscr J(\Pi_{i'}(\cdot,y),F)=\sum_{i\in\mathcal I_{\rm src}}J_{i'i}b_i(y),
\]
where $\mathcal I_{\rm src}$ indexes the standard source fillings, $b_i$ are their standard bitableaux, and $J_{i'i}=\mathscr J(H_{i'i},F)$. A common full-height determinant factor preserves their independence in the polynomial ring over the residue field. The standard bitableaux are independent over that field by the integral basis theorem \cite{DEP}. If some coefficient violated the bound, division by a coefficient of maximal absolute value would give a nonzero polynomial over the residue field of $\mathcal O$. This field is infinite; some integral $y$ would give the maximal absolute value, contrary to the direction estimate. This proves the bound on every entry. The ultrametric inequality gives the same bound for integral linear combinations of the series.
\end{proof}

The use of Theorem~\ref{thm:charged-schur} for a global lift requires the identification of its integral matrix entries with these Schur derivatives, including any determinant twists. We specify the local coordinates in the application below. In particular a bound on derivatives of a series at scale $cj_*$ does not, by itself, bound a lift at a different scale.

\subsection{Numerical bounds for the deductions}\label{sec:deduction-numbers}
For inert $p<x_1$ define the restricted collision sum
\[
 \operatorname{coll}(p,S):=\sum_{\tau\in A\setminus S}\sum_{\substack{e\ge1\text{ odd}\\{}[-p^e]\tau\in A\setminus S}}a/p^e.
\]
In particular $\operatorname{coll}(p,\varnothing)=\operatorname{coll}(p)$. We use the following inequality uniformly in the removed set $S$ and in the stage.
\begin{proposition}\label{prop:charged-numeric}
For inert $p<x_1$ and sufficiently large $x$,
\begin{equation}\label{eq:charged-numeric}
 D_{p,j}(S)\ge \operatorname{gain}(p)/m-\operatorname{coll}(p,S)
       +|A\cap S|a/x_1-faL^2/(pm).
\end{equation}
\end{proposition}
\begin{proof}
Here $v(\pi_p)=1$ and $\gamma_p=\sum_{e\ge1\text{ odd}}p^{-e}$. For brevity put $l_\tau=l_{j,\tau}$ and $c_\tau=c_{j,\tau}$. Expanding $\min$ gives the identity
\begin{align*}
 D_{p,j}(S)+\lambda_{p,j}
 &=|A\cap S|\gamma_p a\\
 &\quad+\sum_{e\ge1\text{ odd}}\sum_{\tau\in\Phi}
 \left[(a^\circ_\tau/p^e-a^\circ_{\tau'}-c_{\tau'})_+
       +(l_\tau/p^e-l_{\tau'})_+-c_\tau/p^e\right].
\end{align*}
For $p^e<x_1$,
\[
 (l_\tau/p^e-l_{\tau'})_+\ge k(\kappa_\tau/p^e-\kappa_{\tau'})_+-x^{60}.
\]
For $\tau\in A\setminus S$ with $\tau'\notin A\setminus S$,
\[
 (a^\circ_\tau/p^e-a^\circ_{\tau'}-c_{\tau'})_+\ge (a/p^e-\kappa_{\tau'})_+-x^{60}.
\]
If $\tau'\in A\setminus S$, the right-hand gain is at most $a/p^e$, and the restricted collision sum pays this amount. For a removed $\tau\in A\cap S$ we use
\begin{align*}
 a\gamma_p-\sum_{e\ge1\text{ odd}}(a/p^e-\kappa_{\tau'})_+
 &=\sum_{e\ge1\text{ odd}}\min(a/p^e,\kappa_{\tau'})\ge a/x_1,
\end{align*}
by the term $e=1$. All the positive gain terms vanish for $p^e\ge x_1$. The total cost of the negative column term and the discarded polynomial errors is at most
\[
 \frac{f(b+x^{60})p}{p^2-1}+2fx^{60}(1+\log_p x_1)+fu^3(1+\log_p\max(B_j,1)).
\]
Divide by $fa/(pm)$. The first term has ratio at most $2m(b+x^{60})/a=o(1)$, and the other ratios tend to zero uniformly, since $p<x_1$, $u\le n_m$, $B_j\le f(a+kb+x^{60})$, and $x_1^C\le b$ eventually for each fixed $C$. In particular the cost is at most $faL^2/(pm)$ for sufficiently large $x$. The positive terms are exactly the two sums defining $\operatorname{gain}(p)/m$ in \eqref{eq:gain-p}. This proves \eqref{eq:charged-numeric}.
\end{proof}

Taking $S=\varnothing$ gives
\begin{equation}\label{eq:unmarked-stage}
 D_{p,j}(\varnothing)\ge\operatorname{gain}(p)/m-\operatorname{coll}(p)-faL^2/(pm).
\end{equation}

\begin{proposition}\label{prop:ramified-deduction}
At $p=d$ the displayed deductions imply $\sum_jD_{d,j}(\varnothing)\ge\operatorname{gain}(d)-o(fa)$ as $x\to\infty$ at fixed $d,\varepsilon$.
\end{proposition}
\begin{proof}
Here $v_d(\pi_d)=1/2$, $\gamma_d=1/(2(d-1))$, and $\gamma_d B_j\ge\operatorname{gain}(d)/m$ by summing the geometric series in the definition of the gain. For $\tau\in A$, the partner never belongs to $A$. At odd exponent its residue is $-d\pmod{q_0}$, neither $1$ nor $-1$, so its weight is $a/x_1$; at even exponent it has weight at most $b$. Therefore the first deduction summed over $e$ for such $\tau$ is $O_d(b\log x+(a/x_1)\log x_1)$. This follows by splitting each sum $\sum_{e\ge0}\min(a/d^e,H)$ at $\log_d(a/H)$, first with $H=b+x^{60}$ and then with $H=a/x_1+x^{60}$. The second deduction is $O_d(b+a/x_1+x^{60})$ per place. No partner pair lies entirely in $B$, since $-d^e\not\equiv1\pmod{q_0}$. Thus one of its two $l$ weights is at most $ka/x_1+x^{60}$. The same geometric-tail bound gives $O_d((ka/x_1+x^{60})\log x_1)$ for the third deduction. Summing over places and stages gives $O_d(mf(b\log x+ka\log x_1/x_1))$ plus polynomial terms. This is $o(fa)$ since $m\log x/x\to0$ and $mk\log x_1/x_1\to0$. Finally $\sum_j\lambda_{d,j}=O(fx^{18}L)=o(fa)$ by Lemma~\ref{lem:scale-bounds}. The claimed estimate follows.
\end{proof}

\begingroup
\newcommand{\cO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}
\newcommand{\F}{\mathbb F}
\newcommand{\NN}{\mathbb N}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\T}{\mathsf T}
\renewcommand{\Ex}{\mathcal E}
\newcommand{\dep}{\operatorname{dep}}
\newcommand{\dfc}{\operatorname{dfc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Add}{\operatorname{Add}}
\newcommand{\Inv}{\operatorname{Inv}}
\newcommand{\Av}{\operatorname{Av}}
\newcommand{\cdiv}{c_{\rm div}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ev}{\operatorname{ev}}
\renewcommand{\R}{\mathbb R}
\subsection{Valuation rings and Frobenius cycles}\label{a:sec:setting}

The exceptional-prime argument will use an elementary-divisor estimate for one prime of the source. In Subsections~\ref{a:sec:setting}--\ref{a:sec:proof} all notation is local: $N$ denotes the length of a Frobenius cycle, $f$ its step exponent, $n$ the degree of a one-row representation, and $r$ the codimension of an edge. In particular $N$ in these subsections does not denote the level prime of Section~\ref{sec:parameters}. At the application we substitute $(N,f,n,r)=(N_c,o_0,a,r_p)$. The letter $m$ in the truncation of the elementary-divisor theorem denotes an arbitrary nonnegative integer.

\subsubsection{Colengths over valuation domains}\label{a:sec:colength}

Throughout, $\cO$ denotes a valuation domain. We use three standard facts. Every finitely generated ideal of $\cO$ is principal, so a finitely generated torsion-free $\cO$-module is free, and every matrix over $\cO$ has a Smith normal form $B=U\operatorname{diag}(t_1,\dots,t_e)V$ with $U$ and $V$ invertible \cite[Section~10]{A-kaplansky49}, \cite[Chapter~I]{A-fuchssalce}. A finitely presented torsion $\cO$-module $T$ therefore has the form $\cO^e/G\cO^e$ for a square matrix $G$ with $\det G\neq0$, and we write $\mathrm{N}(T)$ for the principal ideal $(\det G)$. By the Smith normal form, $T\cong\bigoplus_i\cO/(t_i)$ with $\mathrm{N}(T)=(\prod_i t_i)$, so $\mathrm{N}(T)$ does not depend on the presentation.

\begin{lemma}\label{a:lem:norm}
Let $T$ be a finitely presented torsion $\cO$-module and $A\subseteq T$ a finitely generated submodule. Then $A$ is finitely presented and torsion, and $\mathrm{N}(T)\subseteq\mathrm{N}(A)$.
\end{lemma}

\begin{proof}
Write $T=\cO^e/G\cO^e$ with $G$ square and $\det G\neq0$, and let $L_A\subseteq\cO^e$ be the preimage of $A$. It is finitely generated, since $A$ and $G\cO^e$ are, and torsion-free, so it is free, and it has rank $e$ because it contains $G\cO^e$. Let $H$ be a square matrix whose columns form a basis of $L_A$. Since $G\cO^e\subseteq H\cO^e$, there is a square matrix $K$ with $G=HK$, and $H$ induces an isomorphism $\cO^e/K\cO^e\cong A$. Hence $A$ is finitely presented, $\mathrm{N}(A)=(\det K)$, and $\det G=\det H\det K$ lies in $(\det K)$.
\end{proof}

Let $U$ be an $\cO$-module, let $M,M'\subseteq U$ be submodules and let $z\in\cO$. We say that $M'$ has \emph{colength dividing $z$ in $M$}, and write $[M:M']\mid z$, if for every finite family $\Phi_1,\dots,\Phi_t$ in $M$ there is a $t\times t$ matrix $C$ over $\cO$ with $\det C\mid z$ and $\sum_jC_{ij}\Phi_j\in M'$ for every $i$. No inclusion between $M$ and $M'$ is assumed. For an endomorphism $y$ of $U$, an element $p\in\cO$, an integer $s\ge0$ and a real number $c$, we say that $y$ is \emph{onto $M$ modulo $p^s$ up to colength $c$} if $y(M)\subseteq M$ and $[M:y(M)+p^sM]\mid p^l$ for some integer $0\le l\le c$.

\begin{lemma}\label{a:lem:colength-criterion}
Let $\Phi_1,\dots,\Phi_t\in U$ and $M'\subseteq U$. Let $L_0\subseteq\cO^t$ be a submodule such that $\sum_jc_j\Phi_j\in M'$ for every $c\in L_0$, and suppose that $\cO^t/L_0$ embeds in a finitely presented torsion module $T$ with $(z)\subseteq\mathrm{N}(T)$ (equivalently, $z\in\mathrm{N}(T)$). Then there is a $t\times t$ matrix $C$ with $\det C\mid z$ and $\sum_jC_{ij}\Phi_j\in M'$ for every $i$.
\end{lemma}

\begin{proof}
By Lemma~\ref{a:lem:norm}, $\cO^t/L_0$ is finitely presented and torsion with $\mathrm{N}(T)\subseteq\mathrm{N}(\cO^t/L_0)$. By Schanuel's lemma $L_0$ is finitely generated, so it is free of rank $t$. Let $C$ be the matrix whose rows form a basis of $L_0$. Then $\mathrm{N}(\cO^t/L_0)=(\det C)$, so $\det C\mid z$, and the rows of $C$ lie in $L_0$.
\end{proof}

\begin{lemma}\label{a:lem:colength-calculus}
Let $M,M',M'',N,N'$ be submodules of $U$ and $z,z'\in\cO$.
\begin{enumerate}[label=(\roman*)]
\item If $M\subseteq M'$ then $[M:M']\mid1$. If $[M:M']\mid z$ and $z\mid z'$ then $[M:M']\mid z'$.
\item If $[M:M']\mid z$ and $[M':M'']\mid z'$ then $[M:M'']\mid zz'$.
\item Let $f\colon U\to U'$ be linear and $N\subseteq f(M)+N'$ in $U'$. If $[M:M']\mid z$, then $[N:f(M')+N']\mid z$.
\item For a square matrix $B$ over $\cO$ indexed by a finite set $E$, $[\cO^E:B\cO^E]\mid\det B$. In particular $[\cO^E:a\cO^E]\mid a^{|E|}$.
\item For $N\subseteq U=\cO^E$ and a finite set $s\subseteq U$, $[N+\operatorname{span}(s):N+z\cO^E]\mid z^{|s|}$.
\item Let $y_1,\dots,y_h$ be endomorphisms of $U$, each onto $M$ modulo $p^s$ up to colength $c_i$. Then $y_1\cdots y_h$ is onto $M$ modulo $p^s$ up to colength $c_1+\dots+c_h$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i) is clear, with $C=1$ for the first claim. For~(ii), a family $\Phi$ in $M$ is carried into $M'$ by $C_1$, and the family $C_1\Phi$ is carried into $M''$ by $C_2$, so $C_2C_1$ carries $\Phi$ into $M''$ and $\det(C_2C_1)\mid zz'$. For~(iii), write the members of a family in $N$ as $\Phi_j=f(\mu_j)+\nu_j$ with $\mu_j\in M$ and $\nu_j\in N'$, and choose $C$ with $\det C\mid z$ and $C\mu\in M'$. Then $C\Phi=f(C\mu)+C\nu$ lies in $f(M')+N'$. For~(iv), if $\det B=0$, the zero carrying matrix proves the claim; otherwise, given $\Phi_1,\dots,\Phi_t\in\cO^E$ put $L_0=\{c\in\cO^t:\sum_jc_j\Phi_j\in B\cO^E\}$. The map $c\mapsto\sum_jc_j\Phi_j$ embeds $\cO^t/L_0$ in $\cO^E/B\cO^E$, whose norm is $(\det B)$, and Lemma~\ref{a:lem:colength-criterion} applies. For~(v), if $s=\varnothing$ use the identity carrying matrix; if $s\neq\varnothing$ and $z=0$ use the zero carrying matrix; otherwise write $\Phi_j=n_j+\sum_{v\in s}\lambda_{jv}v$ with $n_j\in N$, and let $L_0$ consist of the $c\in\cO^t$ with $\sum_jc_j\lambda_{jv}\in z\cO$ for every $v\in s$. For $c\in L_0$ the combination $\sum_jc_j\Phi_j$ lies in $N+z\cO^E$, and $c\mapsto(\sum_jc_j\lambda_{jv})_v$ embeds $\cO^t/L_0$ in $(\cO/z)^s$, whose norm is $(z^{|s|})$. For~(vi) it suffices to treat $h=2$. By~(iii) with $f=y_1$, the hypothesis on $y_2$ gives $[y_1(M)+p^sM:y_1(y_2(M)+p^sM)+p^sM]\mid p^{l_2}$. The right-hand module lies in $y_1y_2(M)+p^sM$, since $y_1(p^sM)\subseteq p^sM$. Part~(ii) with the hypothesis on $y_1$ gives $[M:y_1y_2(M)+p^sM]\mid p^{l_1+l_2}$.
\end{proof}

\begin{lemma}[Nakayama]\label{a:lem:nakayama}
Let $E$ be finite, $G\subseteq\cO^E$ a submodule and $a,u,w\in\cO$ with $w$ in the maximal ideal $\mm_\cO$ and $aw\mid u$. If $a\cO^E\subseteq G+u\cO^E$, then $a\cO^E\subseteq G$.
\end{lemma}

\begin{proof}
Since $u\cO^E\subseteq w\cdot a\cO^E\subseteq\mm_\cO\cdot a\cO^E$, the finitely generated module $a\cO^E$ satisfies $a\cO^E\subseteq G+\mm_\cO\cdot a\cO^E$, and Nakayama's lemma \cite[Theorem~2.2]{A-matsumura} applied to $(a\cO^E+G)/G$ gives $a\cO^E\subseteq G$.
\end{proof}

\subsubsection{Frobenius cycles}\label{a:sec:frobenius}

Fix an even integer $N\ge2$, a prime $p$, an integer $f\ge1$ with $P=p^f\ge5$, and put $q=P^N$.

\begin{definition}[Frobenius cycle]\label{a:def:cycle}
Let $W$ be a local ring with maximal ideal $\mm_W$ and residue field of $q$ elements, and let $R$ be a commutative ring. A \emph{Frobenius cycle} from $W$ to $R$ consists of ring maps $\iota_s\colon W\to R$ for $s\in\Z/N\Z$, called the \emph{letters}, a parity that marks each letter even or odd so that $s$ and $s+1$ have opposite parities, and an element $w\in R$ with $w^2=p$, such that $\iota_{s+1}(x)\equiv\iota_s(x)^P$ modulo $pR$ for all $s$ and all $x\in W$.
\end{definition}

 The parities can alternate around $\Z/N\Z$ because $N$ is even. Pushing a cycle forward along a ring map $R\to R'$ gives a cycle from $W$ to $R'$.

\begin{lemma}\label{a:lem:frobenius}
Let $(\iota_s)$ be a Frobenius cycle from $W$ to $R$.
\begin{enumerate}[label=(\roman*)]
\item $\iota_{s+d}(x)\equiv\iota_s(x)^{P^d}$ modulo $pR$ for every $d\ge0$, and $\iota_s(x)^q\equiv\iota_s(x)$ modulo $pR$.
\item If $y\in\mm_W$ then $p\mid\iota_s(y)$ in $R$.
\item If $R$ is a field of characteristic $p$, then $\iota_s(\mm_W)=0$ and each $\iota_s$ factors through $W/\mm_W\cong\F_q$.
\item If $x,y\in W$ have distinct residues, then $\iota_s(x)-\iota_s(y)$ is a unit of $R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i) follows by induction on $d$, since $u\equiv v$ modulo $p$ implies $u^P\equiv v^P$ modulo $p$, and from $\iota_{s+N}=\iota_s$. For~(ii), $1-y^{q-1}$ is a unit of $W$ and $\iota_s(y)\,\iota_s(1-y^{q-1})=\iota_s(y)-\iota_s(y)^q$ is divisible by $p$ by~(i). Part~(iii) is~(ii) with $p=0$, and~(iv) holds because $x-y$ is a unit of $W$.
\end{proof}

\subsubsection{Forms and the twisted action}\label{a:sec:forms}

Fix integers $k\ge2$ and $n\ge1$. Indices $b,c$ run over $\{0,\dots,k-1\}$. We work with polynomials in the variables $x_{b,s}$, $b<k$, $s\in\Z/N\Z$, over a commutative ring $R$, and call $s$ the letter of $x_{b,s}$. A \emph{form} is a polynomial that is homogeneous of degree $n$ in the $k$ variables of each letter. Its monomials are $x^\beta$ for $\beta$ in the set $\Ex=\Ex(N,k,n)$ of families $\beta=(\beta_s)_{s\in\Z/N\Z}$ of exponent vectors $\beta_s\in\NN^k$ with $|\beta_s|=n$. We write $\beta(b,s)$ for the exponent of $x_{b,s}$ and identify a form with its coefficient vector in $R^\Ex$. By symmetry in the variables, the mean of $\beta(b,s)$ over $\beta\in\Ex$ is $n/k$ for every $(b,s)$.

A $k\times k$ matrix $M$ acts on polynomials in $k$ variables by the substitution $x_b\mapsto\sum_tM_{tb}x_t$. We write $\Sym^n(M)$ for the matrix of this substitution on the coefficients of forms of degree $n$, so that $\Sym^n(M)_{\beta\gamma}$ is the coefficient of $x^\beta$ in the image of $x^\gamma$, and $\Sym^n(MM')=\Sym^n(M)\Sym^n(M')$.

Let a Frobenius cycle from $W$ to $R$ be given. For $g\in\GL_k(W)$ and a letter $s$ put
\begin{equation}\label{a:eq:letter-matrix}
g_s=\iota_s(g)\ \text{if $s$ is even},\qquad g_s=\iota_s\bigl((g^{-1})^\T\bigr)\ \text{if $s$ is odd},
\end{equation}
where $\iota_s$ is applied entry by entry. Then $(gg')_s=g_sg'_s$ for both parities. The group $\GL_k(W)$ acts on polynomials by substituting $g_s$ in the letter $s$, that is, $g\cdot x_{b,s}=\sum_c(g_s)_{cb}x_{c,s}$. This action preserves forms, and its matrix on coefficient vectors is
\begin{equation}\label{a:eq:rho}
\rho(g)=\bigotimes_{s\in\Z/N\Z}\Sym^n(g_s),\qquad \rho(g)_{\beta\gamma}=\prod_{s\in\Z/N\Z}\Sym^n(g_s)_{\beta_s\gamma_s}.
\end{equation}
Since $(g^\T)_s=(g_s)^\T$ for both parities, we have $\rho(g^\T)=\bigotimes_{s\in\Z/N\Z}\Sym^n(g_s^\T)$.

For a function $\tau$ on the indices we write $L_\tau$ for the \emph{Levi subgroup} of the $g\in\GL_k(W)$ with $g_{ij}=0$ whenever $\tau(i)\neq\tau(j)$, and $P_\tau$ for the \emph{parahoric subgroup} of the $g$ with $g_{ij}\in\mm_W$ whenever $\tau(i)<\tau(j)$. For $0<r<k$ let $\tau_r(b)=0$ for $b<r$ and $\tau_r(b)=1$ for $b\ge r$, and write $L_r=L_{\tau_r}$ and $P_r=P_{\tau_r}$. Thus $P_r$ is the group of matrices whose upper right $r\times(k-r)$ block lies in $\mm_W$. Its left cosets in $\GL_k(W)$ correspond to the sublattices of index $q^{r}$ between $W^k$ and $\mm_WW^k$, and we call them \emph{edges}. Their number is the Gaussian binomial coefficient $[GL_k(W):P_r]=\binom{k}{r}_q$, because $P_r$ contains the kernel of reduction to $\GL_k(\F_q)$. The \emph{lower Iwahori subgroup} is $P_{\mathrm{id}}$, the group of matrices that are lower triangular modulo $\mm_W$.

\begin{lemma}\label{a:lem:parahoric-entries}
Let $u\in P_\tau$ and let $i,j$ be indices with $\tau(i)<\tau(j)$ if $s$ is even and $\tau(j)<\tau(i)$ if $s$ is odd. Then $p$ divides $(u_s)_{ij}$. If $g\in L_\tau$, then $(g_s)_{ij}=0$ whenever $\tau(i)\neq\tau(j)$.
\end{lemma}

\begin{proof}
For even $s$ the entry is $\iota_s(u_{ij})$ with $u_{ij}\in\mm_W$, and Lemma~\ref{a:lem:frobenius}(ii) applies. For odd $s$ it is $\iota_s$ of the entry $(j,i)$ of $u^{-1}$, and $u^{-1}\in P_\tau$. The second claim holds because $L_\tau$ is a group closed under transposition.
\end{proof}

\subsubsection{Depth, halfway scaling and defect}\label{a:sec:depth}

Fix $0<r<k$. The variable $x_{b,s}$ is \emph{deep} if $s$ is even and $b\ge r$, or $s$ is odd and $b<r$, and \emph{shallow} otherwise. Each index $b$ is deep in exactly $N/2$ letters. The \emph{depth} $\dep(\beta)=\dep_r(\beta)$ of $\beta\in\Ex$ is its degree in the deep variables. Let $R$ contain an element $w$ with $w^2=p$, and let $\Delta=\Delta_r$ be the diagonal matrix on $R^\Ex$ with entries $w^{\dep(\beta)}$. In a basis of a lattice adapted to an edge of type $r$, the forms that are integral for the lattice halfway along the edge, multiplied by $w^{-nN/2}$, have the normalized monomials $w^{-\dep(\beta)}x^\beta$ as a basis.

\begin{lemma}\label{a:lem:depth-commute}
If $g\in L_r$, then $\Delta\rho(g)=\rho(g)\Delta$. If $u\in P_r$, then $\Delta\rho(u)=A\Delta$ for a matrix $A$ over $R$.
\end{lemma}

\begin{proof}
In each letter the deep indices form one of the two blocks of $\tau_r$. A matrix $g_s$ with $g\in L_r$ is block diagonal by Lemma~\ref{a:lem:parahoric-entries}, so its substitution preserves the degree in the deep variables of each letter, and $\Delta$ commutes with $\rho(g)$. For $u\in P_r$, Lemma~\ref{a:lem:parahoric-entries} shows that $w^{\delta(j)}$ divides $w^{\delta(i)}(u_s)_{ij}$, where $\delta(b)\in\{0,1\}$ indicates that $x_{b,s}$ is deep. Hence $D_s u_s=A_sD_s$ with $D_s$ the diagonal matrix of the $w^{\delta(b)}$ and $A_s$ integral, and $\Delta\rho(u)=\bigl(\bigotimes_{s\in\Z/N\Z}\Sym^n(A_s)\bigr)\Delta$ since $\Delta=\bigotimes_{s\in\Z/N\Z}\Sym^n(D_s)$.
\end{proof}

Fix distinct indices $a,a'$, the \emph{root}, and a letter $i$. In the letter $s$ put $Y_s=x_{a',s}$ and $X_s=x_{a,s}$ if $s$ is even, and $Y_s=x_{a,s}$, $X_s=x_{a',s}$ if $s$ is odd. Let $P^{(i)}_s=P^{e}$ where $e\in\{0,\dots,N-1\}$ represents $s-i$. The \emph{defect weight} at the letter $i$ along $(a,a')$ is the function on variables
\begin{equation}\label{a:eq:defect-weight}
\omega_i(Y_i)=\frac{q}{q-1},\qquad\omega_i(Y_s)=\frac{P^{(i)}_s}{q-1}\ (s\neq i),\qquad\omega_i(X_s)=-\frac{P^{(i)}_s}{q-1},
\end{equation}
and $\omega_i=0$ at all other variables. The \emph{defect} of an exponent $\beta$ is
\[
 \dfc_i^{a,a'}(\beta)=\sum_{b=0}^{k-1}\sum_{s\in\Z/N\Z}\omega_i(x_{b,s})\beta(b,s).
\]  Writing
\begin{equation}\label{a:eq:nu}
\nu(\beta)=q\,\beta(Y_i)+\sum_{s\neq i}P^{(i)}_s\beta(Y_s),\qquad \nu'(\beta)=\sum_{s\in\Z/N\Z}P^{(i)}_s\beta(X_s),
\end{equation}
we have $\dfc_i^{a,a'}(\beta)=(\nu(\beta)-\nu'(\beta))/(q-1)$. Since $\sum_{s\in\Z/N\Z}P_s^{(i)}=(q-1)/(P-1)$, we have $|\dfc^{a,a'}_i(\beta)|\le 2n$ for $\beta\in\Ex$.

For an ideal $I$ of $R$, a real number $h$ and indices $a<r=a'$, the module of \emph{defect conditions} $\mathcal{D}_R(I,h)\subseteq R^\Ex$ consists of the vectors $F$ such that $(\rho(g)F)_\beta\in I$ for every $g\in L_r$ and every $\beta$ with $\dfc_i^{a,r}(\beta)>h$ at some letter $i$. For $\delta\ge0$ the module of \emph{deep forms} $\mathcal{D}^{\mathrm{deep}}_R(\delta)$ consists of the $F$ with $(\rho(g)F)_\beta=0$ for every $g\in\GL_k(W)$ and every $\beta$ with $\dep(\beta)<\delta$.

\subsubsection{Constants and the size hypotheses}\label{a:sec:constants}

Put
\begin{equation}\label{a:eq:constants}
c_0=k^2fN,\qquad c=5Nc_0,\qquad c_*=3kc,\qquad \cdiv=Nn\Bigl(\frac1{P^{2r}}+\frac{r^2}{kP}\Bigr).
\end{equation}
 Note that $c_0=k^2\log_pq$.

\begin{hypothesis}[Large degree]\label{a:hyp:large}
The integers $k,n,r$ and the real number $\theta$ satisfy $0<r$, $2r\le k$, $0<\theta\le1$, $n^4\le q$ and $(Nk\log q/\theta)^5P^{3r}\le n$.
\end{hypothesis}

\begin{lemma}\label{a:lem:numerics}
Under Hypothesis~\ref{a:hyp:large}, with $\ell=N/2$, the following hold.
\begin{enumerate}[label=(\roman*)]
\item $k\ge2$, $Nk\ge4$, $(Nk)^5\le n$, $\log q\ge27$, $n<q$ and $2n\le q$.
\item $c_0\le\frac32k^2\log q$ and $c_0P^{2r}\le n$, hence $Nc_0\le\cdiv$.
\item $8Nkc_*P^{2r}\le\theta n$.
\item $Nk(\ell+2)n+n+k<P^\ell$. In particular $Nnk(\ell+2)\le P^\ell$, and $D=Nnk(\ell+2)P^\ell$ satisfies $D+k<q$.
\item $Nc_0\ge2$, and $4Nc_0+1\le c-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
From $2r\le k$ and $r\ge1$ we get $k\ge2$, so $Nk\ge4$. Since $P\ge5$ and $N\ge2$, $q\ge25$ and $\log q\ge1$, so $(Nk)^5\le(Nk\log q/\theta)^5\le n$, and then $q\ge n^4\ge4^{20}$ gives $\log q\ge20\log4\ge27$. Also $n^4\le q$ with $n\ge2$ gives $n<q$ and $2n\le q$. This proves~(i). Since $\log p\ge\log2\ge2/3$, $c_0=k^2\log q/\log p\le\frac32k^2\log q\le(Nk\log q)^5$, so $c_0P^{2r}\le n$, which is~(ii) after multiplying $c_0\le n/P^{2r}$ by $N$. For~(iii), $c_*=15Nkc_0\le\frac{45}2Nk^3\log q$, so $8Nkc_*P^{2r}\le180N^2k^4\log q\,P^{2r}\le(Nk\log q)^5P^{3r}\le\theta^5n\le\theta n$, using $N^3k(\log q)^4\ge180$ and $\theta\le1$. For~(iv), $P^\ell=q^{1/2}\ge n^2$, and $n\ge(Nk)^5\ge Nk(\ell+2)+2$ since $\ell+2\le2N$ and $(Nk)^5\ge2N^2k+2$ for $N,k\ge2$, so $n^2\ge Nk(\ell+2)n+2n>Nk(\ell+2)n+n+k$. Then $D+k<(P^\ell-1)P^\ell+P^\ell\le q$. For~(v), $c_0\ge k^2\ge4$ and $c-1=5Nc_0-1\ge4Nc_0+1$.
\end{proof}

\subsection{The elementary divisor theorem}\label{a:sec:statement}

Throughout Subsections~\ref{a:sec:statement}--\ref{a:sec:proof}, $\cO$ is a valuation domain of characteristic $0$ with maximal ideal $\mm_\cO$ and residue field $\kappa$, and $(\iota_s)_{s\in\Z/N\Z}$ is a Frobenius cycle from $W$ to $\cO$ in which $p$ is not a unit. Then $w\in\mm_\cO$, the field $\kappa$ has characteristic $p$, and pushing the cycle forward along $\cO\to\kappa$ gives a Frobenius cycle from $W$ to $\kappa$. We write $\bar F\in\kappa^\Ex$ for the reduction of $F\in\cO^\Ex$, and we write $\rho$ also for the action over $\kappa$.

\begin{definition}[Edge coordinates]\label{a:def:edge-coordinates}
Fix $0<r<k$, finite sets $X$ and $H$, and write $\mathcal{C}=\GL_k(W)/P_r$ for the set of edges. Edge coordinates consist of maps
\[
\operatorname{org}\colon X\times\mathcal{C}\to X,\qquad g_{\mathrm o}\colon X\times\mathcal{C}\to\GL_k(W),\qquad g_{\mathrm t}\colon\mathcal{C}\to\GL_k(W),\qquad u\colon X\times\mathcal{C}\to\GL_H(\cO)
\]
such that $g_{\mathrm t}(\xi)^{-1}P_r=\xi$ for every $\xi\in\mathcal{C}$, and such that $e=e'$ whenever $\operatorname{org}(e)=\operatorname{org}(e')$ and $g_{\mathrm o}(e)^\T(g_{\mathrm o}(e')^\T)^{-1}\in P_r$.
\end{definition}

 The situation in mind is a group $\Gamma$ that acts freely and with finitely many orbits on pairs of a $W$-lattice of rank $k$ and a free $\cO$-module with basis $H$. The set $X$ represents the orbits, each representative with bases of its lattice and its module, the pair $e=(x,\xi)$ is the edge of type $\xi$ into $x$, its origin is $\delta\cdot\operatorname{org}(e)$ for one $\delta\in\Gamma$, and $\delta^{-1}=g_{\mathrm o}(e)\operatorname{diag}(p^{-1},\dots,p^{-1},1,\dots,1)g_{\mathrm t}(\xi)$ in the chosen bases, with $r$ entries $p^{-1}$, while $u(e)$ is the matrix of $\delta$ between the two modules.

Let $I$ be a finite set with a bijection $I\cong\Ex\times H$, so that $\cO^I=\cO^\Ex\otimes\cO^H$. Write $\Delta^2$ for the diagonal matrix with entries $p^{\dep(\beta)}$. The \emph{edge Hecke operator} on functions $F\colon X\to\cO^I$ is
\begin{equation}\label{a:eq:edge-hecke}
(\mathcal{A}F)(x)=\sum_{\xi\in\mathcal{C}}\Bigl(\bigl(\rho(g_{\mathrm o}(x,\xi))\,\Delta^2\,\rho(g_{\mathrm t}(\xi))\bigr)^\T\otimes u(x,\xi)\Bigr)F\bigl(\operatorname{org}(x,\xi)\bigr).
\end{equation}
 In terms of forms written in the divided power basis $(n!^N/\beta!)\,x^\beta$, in which the substitution $h\mapsto h\circ g$ has the matrix $\rho(g)^\T$, the operator is $p^{Nn/2}$ times the sum over the edges into $x$ of the values at their origins, each carried to $x$ by the element $\delta$ of its edge.

\begin{theorem}[Elementary divisors]\label{a:thm:ED}
Let $\cO$ be a valuation domain of characteristic $0$ and $(\iota_s)$ a Frobenius cycle from $W$ to $\cO$ in which $p$ is not a unit. Assume the size inequalities in Hypothesis~\ref{a:hyp:large}. Let edge coordinates on finite sets $X$ and $H$ be given, let $I\cong\Ex\times H$, and let $\mathcal{A}$ be the edge Hecke operator~\eqref{a:eq:edge-hecke}. Let $f\colon\cO^{X\times I}\to M$ be a linear map to an $\cO$-module $M$ and $y$ an endomorphism of $M$ with $y\circ f=f\circ\mathcal{A}$. Then for every integer $m\ge0$ the endomorphism $y$ is onto $L=f(\cO^{X\times I})$ modulo $p^m$ up to colength
\[
(3\cdiv+\theta m)\,|X|\,|I|,\qquad \cdiv=Nn\Bigl(\frac1{P^{2r}}+\frac{r^2}{kP}\Bigr).
\]
\end{theorem}

The two terms $3\cdiv$ and $\theta m$ separate the bounded determinant loss from the possible loss on a subspace of small dimension. The proof factors the operator through the edge values. The polynomial estimates in Sections~\ref{a:sec:root}--\ref{a:sec:average} control the two restriction matrices and the dimension of the quotient on which the pairing map fails to have a near inverse.

\subsection{Pairings and functions on edges}\label{a:sec:edges}

\subsubsection{Adjoint weights}\label{a:sec:adjoint}

For a finite set $\sigma$ and an exponent vector $\gamma\in\NN^\sigma$ of degree $d$ write $\binom{d}{\gamma}=d!/\prod_t\gamma_t!$ for the multinomial coefficient.

\begin{lemma}\label{a:lem:adjoint-weights}
Let $\sigma$ be a finite set, $F\ge1$ an integer and $R$ a valuation domain of characteristic $0$ in which $p$ is not a unit. For $\gamma\in\NN^\sigma$ of degree $d<p^F$ the coefficient $\binom d\gamma$ divides $p^{|\sigma|F}$, and $\eta(\gamma)=p^{|\sigma|F}/\binom d\gamma$ satisfies
\[
\eta(\beta)\,\Sym^d(A^\T)_{\beta\alpha}=\eta(\alpha)\,\Sym^d(A)_{\alpha\beta}
\]
for every $\sigma\times\sigma$ matrix $A$ over $R$ and all $\alpha,\beta$ of degree $d$.
\end{lemma}

\begin{proof}
By Kummer's theorem \cite{A-kummer1852}, the $p$-adic valuation of $\binom d\gamma$ is the number of carries in the base-$p$ addition of the entries of $\gamma$, which is at most $(|\sigma|-1)F$ because $d$ has at most $F$ digits. Every integer prime to $p$ is a unit in $R$: a B'ezout identity with $p$ shows that the integer lies outside the maximal ideal. Thus the valuation bound implies the asserted divisibility in $R$. For the identity, expand $\Sym^d(A)_{\alpha\beta}$ as the coefficient of $x^\alpha$ in $\prod_b(\sum_tA_{tb}x_t)^{\beta_b}$. It is the sum over the matrices $Z\in\NN^{\sigma\times\sigma}$ with row sums $\alpha$ and column sums $\beta$ of $\prod_b\beta_b!/\prod_{t,b}Z_{tb}!$ times $\prod A_{tb}^{Z_{tb}}$. Multiplying by $\binom d\beta$ gives the sum of $d!\prod A_{tb}^{Z_{tb}}/\prod Z_{tb}!$, which is symmetric under $(A,Z,\alpha,\beta)\mapsto(A^\T,Z^\T,\beta,\alpha)$. Hence $\binom d\beta\Sym^d(A)_{\alpha\beta}=\binom d\alpha\Sym^d(A^\T)_{\beta\alpha}$, and dividing $p^{|\sigma|F}$ times this identity by $\binom d\alpha\binom d\beta\neq0$ gives the claim.
\end{proof}

 The averaging map in Subsection~\ref{a:sec:average} uses the same weights.

\begin{lemma}[Edge pairing]\label{a:lem:edge-pairing}
Assume $n<q$. There are $b,b'\in\cO^\Ex$ with $b_\beta b'_\beta=p^{Nc_0}$ for every $\beta$ and
\begin{equation}\label{a:eq:pairing-adjoint}
\operatorname{diag}(b)\,\rho(g^\T)=\rho(g)^\T\operatorname{diag}(b)\qquad\text{for every }g\in\GL_k(W).
\end{equation}
For the pairing $\langle h,h'\rangle=\sum_{\beta\in\Ex}h'_\beta b_\beta h_\beta$ this says $\langle\rho(g)h,h'\rangle=\langle h,\rho(g^\T)h'\rangle$, and $\langle b'\eta,h'\rangle=p^{Nc_0}\sum_{\beta\in\Ex}h'_\beta\eta_\beta$ for every $\eta\in\cO^\Ex$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{a:lem:adjoint-weights} with $\sigma=\{0,\dots,k-1\}$ and $F=fN$, so that $d=n<q=p^F$. Put $b'_\beta=\prod_{s\in\Z/N\Z}\binom n{\beta_s}$ and $b_\beta=\prod_{s\in\Z/N\Z}p^{(k-1)kfN}\eta(\beta_s)$. Then $b_\beta b'_\beta=\prod_{s\in\Z/N\Z}p^{(k-1)kfN+kfN}=p^{Nc_0}$. Since $(g^\T)_s=(g_s)^\T$, the entry $(\beta,\alpha)$ of $\operatorname{diag}(b)\rho(g^\T)$ equals
\begin{align*}
 &\prod_{s\in\Z/N\Z}p^{(k-1)kfN}\eta(\beta_s)\Sym^n(g_s^\T)_{\beta_s\alpha_s}\\
 &\qquad=\prod_{s\in\Z/N\Z}p^{(k-1)kfN}\eta(\alpha_s)\Sym^n(g_s)_{\alpha_s\beta_s}\\
 &\qquad=\big[\rho(g)^\T\operatorname{diag}(b)\big]_{\beta\alpha},
\end{align*}
by Lemma~\ref{a:lem:adjoint-weights} applied in each letter.
\end{proof}

 Fix $b,b'$ as in the proof.

\subsubsection{Halfway modules and functions on edges}\label{a:sec:halfway}

Let $\mathcal{M}=\mathcal{M}_r\subseteq\cO^\Ex$ be the set of vectors $v$ for which there are an integer $m\ge0$ and $h\in\cO^\Ex$ with $w^mv=\Delta h$ and $w^m\mid(\Delta\rho(\gamma)h)_\beta$ for every $\gamma\in\GL_k(W)$ and every $\beta$. For a sum, use the exponent $m+m'$ and the vector $w^{m'}h+w^mh'$. Thus $\mathcal M$ is a submodule. It contains $\Delta h$ for every $h\in\cO^\Ex$, with $m=0$. In the interpretation of Section~\ref{a:sec:depth}, $\mathcal{M}$ is the module of forms that lie in the halfway lattices of all edges from one lattice.

Let $V$ and $\tilde E$ be finite sets with maps $\operatorname{src}\colon\tilde E\to V$ and $g\colon\tilde E\to\GL_k(W)$ such that
\begin{equation}\label{a:eq:every-edge}
\tilde E\to V\times\mathcal{C},\qquad e\mapsto\bigl(\operatorname{src}(e),\,g(e)^{-1}P_r\bigr)\ \text{is surjective.}
\end{equation}
The \emph{restriction} $\Res=\Res_{\operatorname{src},g}\colon\cO^{V\times\Ex}\to\cO^{\tilde E\times\Ex}$ is $(\Res\varphi)(e)=\Delta\rho(g(e))\varphi(\operatorname{src}(e))$, where we write $\varphi(y)\in\cO^\Ex$ for the restriction of $\varphi$ to $\{y\}\times\Ex$. The module of \emph{origin functions} $\mathcal{O}_{\operatorname{src},g}$ consists of the $\psi$ with $w^m\psi\in\Res(\cO^{V\times\Ex})$ for some $m\ge0$.

\begin{lemma}\label{a:lem:edge-dvd}
Assume~\eqref{a:eq:every-edge}. If $z\in\cO$ divides every entry of $\Res\varphi$, then $z$ divides every entry of $\Delta\rho(\gamma)\varphi(y)$, for every $y\in V$ and $\gamma\in\GL_k(W)$. Consequently, every value $\psi(e)$ of an origin function lies in $\mathcal{M}$.
\end{lemma}

\begin{proof}
By~\eqref{a:eq:every-edge} there is $e$ with $\operatorname{src}(e)=y$ and $g(e)^{-1}P_r=\gamma^{-1}P_r$, so $\gamma=u\,g(e)$ with $u\in P_r$. By Lemma~\ref{a:lem:depth-commute}, $\Delta\rho(\gamma)\varphi(y)=A\,\Delta\rho(g(e))\varphi(y)=A\,(\Res\varphi)(e)$ for an integral matrix $A$. For the second claim let $w^m\psi=\Res\varphi$ and put $h=\rho(g(e))\varphi(\operatorname{src}(e))$. Then $w^m\psi(e)=\Delta h$, and $\Delta\rho(\gamma)h=\Delta\rho(\gamma g(e))\varphi(\operatorname{src}(e))$ has all entries divisible by $w^m$ by the first claim.
\end{proof}

\begin{lemma}\label{a:lem:smith-rect}
Let $J$ be a matrix over $\cO$ with rows indexed by $A'$ and columns by $A$, and suppose that $A$ embeds in $A'$. There are matrices $Q$ and $R$ with $RQ=1$, an invertible matrix $P$ and a vector $t\in\cO^A$ with $JP^{-1}=Q\operatorname{diag}(t)$.
\end{lemma}

\begin{proof}
Row reduction over the valuation domain $\cO$ gives an invertible $U$ with $J=U\begin{psmallmatrix}D\\0\end{psmallmatrix}$ and $D$ square, and the Smith normal form gives $D=K\operatorname{diag}(t)P$ with $K,P$ invertible. Put $Q=U\begin{psmallmatrix}K\\0\end{psmallmatrix}$ and $R=\begin{pmatrix}K^{-1}&0\end{pmatrix}U^{-1}$.
\end{proof}

\begin{lemma}\label{a:lem:origin-projection}
Let $Q$ have a left inverse $R$ and let $Qd=\Res$ for a square matrix $d$. Then $QR\psi=\psi$ for every origin function $\psi$, and $Q(\cO^{V\times\Ex})=\mathcal{O}_{\operatorname{src},g}$ as soon as every $Q\varphi$ is an origin function.
\end{lemma}

\begin{proof}
If $w^m\psi=\Res\varphi=Qd\varphi$, then $w^mQR\psi=QRQd\varphi=Qd\varphi=w^m\psi$, and $w^m\neq0$ in the domain $\cO$. The second claim follows from the first.
\end{proof}

\subsubsection{The factorization of the edge Hecke operator}\label{a:sec:factorization}

Let edge coordinates on $X$ and $H$ be given, and put $\mathrm{Ed}=X\times\mathcal{C}$, $V=H\times X$ and $\tilde E=H\times\mathrm{Ed}$. A function $F\colon X\to\cO^I$ is a vector in $\cO^{V\times\Ex}$. Define two pairs of maps on $\tilde E$ by
\begin{align*}
\operatorname{src}(h,x,\xi)&=\bigl(h,\operatorname{org}(x,\xi)\bigr),& g(h,x,\xi)&=g_{\mathrm o}(x,\xi)^\T,\\
\operatorname{src}'(h,x,\xi)&=(h,x),& g'(h,x,\xi)&=g_{\mathrm t}(\xi).
\end{align*}
Both pairs satisfy~\eqref{a:eq:every-edge}. For the second this is the condition $g_{\mathrm t}(\xi)^{-1}P_r=\xi$. For the first, the map $e\mapsto(\operatorname{org}(e),(g_{\mathrm o}(e)^\T)^{-1}P_r)$ from $X\times\mathcal{C}$ to itself is injective by the last condition of Definition~\ref{a:def:edge-coordinates}, hence surjective. Moreover $|\tilde E|=|V|\,[\GL_k(W):P_r]$.

For a matrix $Q'$ with rows indexed by $\tilde E\times\Ex$ and columns by a set $\Xi$, define the \emph{pairing map}
\begin{equation}\label{a:eq:add}
\Add_{Q'}=Q'^\T\,\bigl(\operatorname{blockdiag}_{e\in\mathrm{Ed}}u(e)\otimes\operatorname{diag}(b)\bigr),
\end{equation}
which sends a function on $\tilde E$ to its pairings with the columns of $Q'$, by $u(e)$ on the factor $\cO^H$ at the edge $e$ and by $\langle\ ,\ \rangle$ on forms. For a matrix $R'$ with columns indexed by $\tilde E\times\Ex$ and a matrix $\Av$ on $\cO^\Ex$, define the \emph{near inverse}
\begin{equation}\label{a:eq:inv}
\Inv_{R',\Av}=\bigl(\operatorname{blockdiag}_{e\in\mathrm{Ed}}u(e)^{-1}\otimes\Av\operatorname{diag}(b')\bigr)R'^\T.
\end{equation}

\begin{lemma}\label{a:lem:factorization}
For every $F\in\cO^{V\times\Ex}$,
\[
\mathcal{A}\bigl((1_H\otimes\operatorname{diag}(b))F\bigr)=\Add_{\Res'}\Res F,
\]
where $\Res=\Res_{\operatorname{src},g}$, $\Res'=\Res_{\operatorname{src}',g'}$, and functions on $V\times\Ex$ are read as functions $X\to\cO^I$.
\end{lemma}

\begin{proof}
The square of $\Delta$ is $\Delta^2$, and $\Delta$ commutes with $\operatorname{diag}(b)$. With~\eqref{a:eq:pairing-adjoint} this gives, for $\gamma,g\in\GL_k(W)$,
\begin{align*}
(\Delta\rho(\gamma))^\T\operatorname{diag}(b)\,\Delta\rho(g^\T)&=\rho(\gamma)^\T\Delta^2\operatorname{diag}(b)\rho(g^\T)\\
&=\rho(\gamma)^\T\Delta^2\rho(g)^\T\operatorname{diag}(b)=\bigl(\rho(g)\Delta^2\rho(\gamma)\bigr)^\T\operatorname{diag}(b).
\end{align*}
At the edge $e=(h,x,\xi)$ the value of $\Res F$ is $\Delta\rho(g_{\mathrm o}(x,\xi)^\T)F(h,\operatorname{org}(x,\xi))$, and the transpose of $\Res'$ sums over the edges with $\operatorname{src}'(e)=(h,x)$, which are the $(h,x,\xi)$ with $\xi\in\mathcal{C}$, applying $(\Delta\rho(g_{\mathrm t}(\xi)))^\T$. With $\gamma=g_{\mathrm t}(\xi)$ and $g=g_{\mathrm o}(x,\xi)$, the display shows that the term of $\Add_{\Res'}\Res F$ at $(x,\xi)$ equals the term of~\eqref{a:eq:edge-hecke} at $(x,\xi)$ applied to $(1_H\otimes\operatorname{diag}(b))F$.
\end{proof}

\begin{lemma}\label{a:lem:near-inverse-one}
Let $Q'$ have a left inverse $R'$. Then $\Add_{Q'}\Inv_{R',1}=p^{Nc_0}\cdot1$.
\end{lemma}

\begin{proof}
The blocks $u(e)$ and $u(e)^{-1}$ cancel, so the entry $(i,j)$ of the product is
\[\sum_{x\in\tilde E}\langle b'R'_{j}(x),Q'_{i}(x)\rangle,\]
where $Q'_i(x)\in\cO^\Ex$ is the part at $x$ of column $i$ of $Q'$ and $R'_j(x)$ the part at $x$ of row $j$ of $R'$. By Lemma~\ref{a:lem:edge-pairing} this is $p^{Nc_0}\sum_x\sum_\beta R'_{j}(x)_\beta Q'_{i}(x)_\beta=p^{Nc_0}(R'Q')_{ji}$.
\end{proof}

\subsection{The root lemma}\label{a:sec:root}

\subsubsection{Filtrations}\label{a:sec:filtrations}

A \emph{real filtration} of a commutative ring $A$ is a family $(G(t))_{t\in\R}$ of additive subgroups, decreasing in $t$, with $1\in G(0)$ and $G(s)G(t)\subseteq G(s+t)$. For $w\in A$ the \emph{$w$-adic filtration} is $G_w(t)=\{x:w^{\lceil t\rceil_+}\mid x\}$, where $\lceil t\rceil_+=\max(\lceil t\rceil,0)$. Given a real filtration $G$ of $A$ and real weights $c=(c_z)$ of variables $z$, the \emph{Gauss filtration} of $A[z]$ is
\[
G^c(t)=\Bigl\{\textstyle\sum_\alpha f_\alpha z^\alpha:\ f_\alpha\in G(t-c\cdot\alpha)\text{ for every }\alpha\Bigr\},\qquad c\cdot\alpha=\sum_zc_z\alpha_z.
\]
Both are real filtrations, and Gauss filtrations can be iterated. We say that an element of $G(t)$ has \emph{level} $t$. For the $w$-adic Gauss filtration, $f\in G_w^c(t)$ means that $w^{\lceil t-c\cdot\alpha\rceil_+}$ divides $f_\alpha$ for every $\alpha$, and over a field of characteristic $p$ with $w=0$ it means that $f_\alpha=0$ whenever $c\cdot\alpha<t$.

\begin{lemma}\label{a:lem:subst-filtration}
Let $G$ be a real filtration of an $R$-algebra $A$ such that the structure map sends $G_w(t)$ into $G(t)$. Let $\chi,\psi\colon R[z]\to A$ be $R$-algebra maps with $\chi(z)\in G(c_z)$ and $\psi(z)-\chi(z)\in G(c_z+\frac1{20})$ for every variable $z$. If $f\in G_w^c(t)$, then $\psi(f)\in G(t)$ and $\psi(f)-\chi(f)\in G(t+\frac1{20})$.
\end{lemma}

\begin{proof}
It suffices to treat $f=f_\alpha z^\alpha$ with $f_\alpha\in G_w(t-c\cdot\alpha)$. Write $\psi(z)=\chi(z)+\delta_z$. Expanding $\prod_z(\chi(z)+\delta_z)^{\alpha_z}$, the term $\chi(z)^\alpha$ has level $c\cdot\alpha$, and every other term contains a factor $\delta_z$ and has level $c\cdot\alpha+\frac1{20}$. Multiplying by $f_\alpha$ gives the claims.
\end{proof}

\subsubsection{Stepanov's count}\label{a:sec:stepanov}

\begin{lemma}[Stepanov's count]\label{a:lem:stepanov}
Let $S$ be a commutative ring, $W$ a local ring with $q$ residue classes and $\iota\colon W\to S$ a ring map. Let $\Phi\in S[t]$ be nonzero, and suppose that $t^E$ divides $\Phi(t+\iota(x))$ for every $x\in W$. Then $Eq\le\deg\Phi$.
\end{lemma}

\begin{proof}
Let $x_1,\dots,x_q$ represent the residue classes and put $a_j=\iota(x_j)$. Each $(t-a_j)^E$ divides $\Phi$, and for $j\neq j'$ the difference $a_j-a_{j'}$ is a unit, so these powers are pairwise comaximal and their product divides $\Phi$. The product is monic of degree $Eq$, and a nonzero polynomial divisible by a monic polynomial has at least its degree.
\end{proof}

This is the count of zeros against degree in Stepanov's method \cite{A-stepanov69,A-bombieri73}.

\subsubsection{The root lemma}\label{a:sec:root-lemma}

Let $(\iota_s)$ be a Frobenius cycle from $W$ to a commutative ring $R$ with $w^2=p$. Fix distinct indices $a,a'$ and a letter $i$, and use the variables $X_s,Y_s$ and the numbers $P_s=P_s^{(i)}$ of Section~\ref{a:sec:depth}. Let $\SL_2^{a,a'}(W)$ be the group of matrices of determinant $1$ that agree with the identity outside the rows and columns $a,a'$. We say that weights $c$ of the variables have \emph{bounded increments} if $c(Y_s)-c(X_s)\in[\frac12,1]$ for every $s$. Since $P\ge5$ and $P_s\le P^{N-1}$, we have $5P_s\le q$ for every $s$ and $P_s\ge5$ for $s\neq i$.

\begin{theorem}[Root lemma]\label{a:thm:root}
Let $c$ have bounded increments along $(a,a')$, let $f\in R[x]$, let $\alpha$ be an exponent and $l\ge0$ an integer. Suppose that $g\cdot f\in G_w^c(l+c\cdot\alpha)$ for every $g\in\SL_2^{a,a'}(W)$, and that $w^{l+1}$ does not divide the coefficient $f_\alpha$. Then $\dfc_i^{a,a'}(\alpha)\le0$.
\end{theorem}

\begin{proof}
Let $\hat\rho=(c(Y_i)-c(X_i))/q$. Then $q\hat\rho\in[\frac12,1]$, so $P_s\hat\rho\le\frac15$ for all $s$, and $qP_s\hat\rho\ge2$ for $s\neq i$. Let $\varepsilon_s=-1$ if $s$ has the parity of $i$ and $\varepsilon_s=1$ otherwise. Put $\mathrm{pole}(X_s)=qP_s$, $\mathrm{zero}(Y_i)=q$, $\mathrm{zero}(Y_s)=P_s$ for $s\neq i$, and let $\mathrm{pole}$ and $\mathrm{zero}$ vanish at all other variables. In the notation~\eqref{a:eq:nu}, $\mathrm{zero}\cdot\alpha=\nu(\alpha)$ and $\mathrm{pole}\cdot\alpha=q\nu'(\alpha)$.

\emph{The auxiliary substitution.} Let $t$ be a new variable and define the assignments $\mu,\kappa$ on the variables by
\begin{align*}
\mu(Y_i)&=X_i, &\mu(X_s)&=t^{qP_s}X_s, &\mu(Y_s)&=Y_s\ (s\neq i),\\
\kappa(X_s)&=\varepsilon_st^{P_s}Y_s\ (s\neq i), &\kappa(Y_s)&=\varepsilon_sX_s\ (s\neq i), &&
\end{align*}
with $\kappa=0$ on $X_i,Y_i$, and with $\mu(z)=z$ and $\kappa(z)=0$ for the variables $z$ outside the root. Extend $\mu$ and the assignment $\sigma(z):=\mu(z)-\kappa(z)$ multiplicatively to $R$-algebra maps. Thus $\sigma(Y_i)=X_i$, $\sigma(X_i)=t^qX_i$, $\sigma(X_s)=t^{qP_s}X_s-\varepsilon_st^{P_s}Y_s$ and $\sigma(Y_s)=Y_s-\varepsilon_sX_s$ for $s\neq i$. For an exponent $\beta$ let $\beta'$ be the exponent obtained by moving the degree in $Y_i$ onto $X_i$. Let $\Phi\in(R/w^{l+1}R)[t]$ be the reduction of the coefficient of $x^{\alpha'}$ in $\sigma(f)$.

\emph{The expansion at infinity.} Filter $R[t][x]$ by the $w$-adic Gauss filtration $G^\infty$ in which $t$ weighs $-\hat\rho$ and a variable $z$ weighs $c(z)+\mathrm{pole}(z)\hat\rho$. Then $\mu(z)$ has level $c(z)$ for every variable $z$, since $c(X_i)+q\hat\rho=c(Y_i)$ and $-qP_s\hat\rho+c(X_s)+qP_s\hat\rho=c(X_s)$. The cross terms have level $c(z)+\frac1{20}$, since $-P_s\hat\rho+c(Y_s)\ge c(X_s)+\frac12-\frac15$ and $c(X_s)+qP_s\hat\rho\ge c(Y_s)-1+2$ for $s\neq i$. The hypothesis with $g=1$ and Lemma~\ref{a:lem:subst-filtration} with $\chi=\mu$ and $\psi=\sigma$ give $\sigma(f)\in G^\infty(l+c\cdot\alpha)$ and $\sigma(f)-\mu(f)\in G^\infty(l+c\cdot\alpha+\frac1{20})$. The monomial $t^jx^{\alpha'}$ has weight $-j\hat\rho+c\cdot\alpha+\hat\rho\,\mathrm{pole}\cdot\alpha$, because the weight of $X_i$ equals $c(Y_i)$. Hence the coefficient of $t^jx^{\alpha'}$ in $\sigma(f)$ is divisible by $w^{\lceil l+\hat\rho(j-\mathrm{pole}\cdot\alpha)\rceil_+}$, which vanishes modulo $w^{l+1}$ for $j>\mathrm{pole}\cdot\alpha$. So $\deg\Phi\le q\nu'(\alpha)$. In $\mu(f)$ the coefficient of $t^{\mathrm{pole}\cdot\alpha}x^{\alpha'}$ is $f_\alpha$, since $\mu(x^\beta)=t^{\mathrm{pole}\cdot\beta}x^{\beta'}$ and the pair $(\beta',\mathrm{pole}\cdot\beta)$ determines $\beta$, because $\mathrm{pole}(X_i)=q$ and $\mathrm{pole}(Y_i)=0$. The coefficients of $\sigma(f)-\mu(f)$ at this monomial are divisible by $w^{\lceil l+\frac1{20}\rceil}=w^{l+1}$. Hence the coefficient of $t^{q\nu'(\alpha)}$ in $\Phi$ is the class of $f_\alpha$, and $\Phi\neq0$.

\emph{The expansion at the finite points.} Fix $r_0\in W$ and let $g\in\SL_2^{a,a'}(W)$ be the matrix that is $\begin{psmallmatrix}0&1\\-1&\xi\end{psmallmatrix}$ in the rows and columns $a,a'$, with $\xi=-r_0$ if $i$ is even and $\xi=r_0$ if $i$ is odd. A direct computation from~\eqref{a:eq:letter-matrix}, separately for even and odd $s$, gives signs $m(z)\in\{\pm1\}$ with
\[
g\cdot X_s=m(X_s)\,Y_s,\qquad g\cdot Y_s=m(Y_s)\bigl(X_s+\varepsilon_s\iota_s(r_0)Y_s\bigr),
\]
and $g$ fixes the variables outside the root. Let $\mathrm{sh}$ be the substitution $t\mapsto t+\iota_i(r_0)$ in the coefficients, and for $e\ge0$ put $\mathcal{E}_e=(t+\iota_i(r_0))^{P^e}-t^{P^e}-\iota_{i+e}(r_0)$. By the binomial theorem and Lemma~\ref{a:lem:frobenius}(i), $\mathcal{E}_e\in pR[t]$. Let $z^\vee$ denote the variable obtained from $z$ by exchanging $X_s$ and $Y_s$ in every letter. Computing case by case, with $d\in\{0,\dots,N-1\}$ representing $s-i$, we find
\[
\mathrm{sh}\,\sigma(g\cdot z)-m(z)\,\sigma(z^\vee)=
\begin{cases}
m(Y_i)\,\mathcal{E}_NX_i,&z=Y_i,\\
m(Y_s)\,\bigl(\mathcal{E}_{N+d}X_s-\varepsilon_s\mathcal{E}_dY_s\bigr),&z=Y_s,\ s\neq i,\\
0,&\text{otherwise.}
\end{cases}
\]
For instance $\sigma(g\cdot Y_s)=m(Y_s)\bigl((t^{qP_s}-\iota_s(r_0))X_s-\varepsilon_s(t^{P_s}-\iota_s(r_0))Y_s\bigr)$ for $s\neq i$, and $\iota_{i+d}=\iota_{i+N+d}=\iota_s$.

Filter $R[t][x]$ by the $w$-adic Gauss filtration $G^{\mathrm{fin}}$ in which $t$ weighs $\hat\rho$ and a variable $z$ weighs $c(z)-\mathrm{zero}(z)\hat\rho$. Then $\sigma(z^\vee)$ has level $c(z)$ for every $z$. Indeed $\sigma(Y_i)=X_i$ has weight $c(X_i)$, $\sigma(X_i)=t^qX_i$ has weight $c(Y_i)$, the terms of $\sigma(Y_s)$ have weights $c(Y_s)-P_s\hat\rho\ge c(X_s)$ and $c(X_s)$, and the terms of $\sigma(X_s)$ have weights $qP_s\hat\rho+c(X_s)\ge c(Y_s)$ and $c(Y_s)$. Each error term is a multiple of $p=w^2$ times $t^j$ times a variable $y\in\{z,z^\vee\}$, so it has level $c(y)-\mathrm{zero}(y)\hat\rho+2$, and this is at least $c(z)+\frac1{20}$ in each case. Apply Lemma~\ref{a:lem:subst-filtration} to $f_0=g^{-1}\cdot f$, which has level $l+c\cdot\alpha$ by hypothesis, with $\chi(z)=m(z)\sigma(z^\vee)$ and $\psi(z)=\mathrm{sh}\,\sigma(g\cdot z)$. It gives $\mathrm{sh}\,\sigma(f)=\psi(f_0)\in G^{\mathrm{fin}}(l+c\cdot\alpha)$. The variables $X_i$ and $Y_i$ have the same weight $c(X_i)$ in $G^{\mathrm{fin}}$, so $t^jx^{\alpha'}$ has weight $j\hat\rho+c\cdot\alpha-\hat\rho\,\mathrm{zero}\cdot\alpha$, and its coefficient in $\mathrm{sh}\,\sigma(f)$ vanishes modulo $w^{l+1}$ for $j<\nu(\alpha)$. This coefficient is $\Phi(t+\iota_i(r_0))$, so $t^{\nu(\alpha)}$ divides $\Phi(t+\iota_i(r_0))$ for every $r_0\in W$.

\emph{Conclusion.} Lemma~\ref{a:lem:stepanov} over $S=R/w^{l+1}R$, with the map $W\to S$ induced by $\iota_i$, gives $\nu(\alpha)q\le\deg\Phi\le q\nu'(\alpha)$. Hence $\dfc_i^{a,a'}(\alpha)=(\nu(\alpha)-\nu'(\alpha))/(q-1)\le0$.
\end{proof}

\subsubsection{Consequences}\label{a:sec:root-consequences}

\begin{corollary}\label{a:cor:defect-third}
Let $\mathrm{d}$ be weights with $\mathrm{d}(Y_s)-\mathrm{d}(X_s)=1$ for every $s$, and let $v_0\in\R$. If $g\cdot f\in G_w^{\mathrm d}(v_0)$ for every $g\in\SL_2^{a,a'}(W)$, then $f\in G_w^{\mathrm{d}-\omega_i/3}(v_0)$. In other words, $w^{\lceil v_0-\mathrm{d}\cdot\beta+\dfc_i^{a,a'}(\beta)/3\rceil_+}$ divides $f_\beta$ for every $\beta$.
\end{corollary}

\begin{proof}
Put $\omega'=\mathrm{d}-\omega_i/3$. From~\eqref{a:eq:defect-weight}, $\omega_i(Y_s)-\omega_i(X_s)$ equals $2P_s/(q-1)\le\frac25\cdot\frac q{q-1}\le\frac12$ for $s\neq i$ and $(q+1)/(q-1)\le\frac32$ for $s=i$, so $\omega'$ has bounded increments. Suppose that the conclusion fails for some translate. Then the set of triples $(g,\beta,l)$ with $g\in\SL_2^{a,a'}(W)$, $w^{l+1}\nmid(g\cdot f)_\beta$ and $l+\omega'\cdot\beta<v_0$ is nonempty. The values $l+\omega'\cdot\beta$ form a finite set, since translation does not raise the total degree and $l<v_0-\omega'\cdot\beta$. Choose a triple $(g_0,\alpha,l)$ at which $t_0=l+\omega'\cdot\alpha$ is least. By minimality every translate of $g_0\cdot f$ lies in $G_w^{\omega'}(t_0)$, and Theorem~\ref{a:thm:root} with the weights $\omega'$ gives $\dfc_i^{a,a'}(\alpha)\le0$. Then $l+\mathrm{d}\cdot\alpha\le t_0<v_0$, so the hypothesis $g_0\cdot f\in G_w^{\mathrm d}(v_0)$ makes $w^{l+1}$ divide $(g_0\cdot f)_\alpha$, a contradiction.
\end{proof}

 For the root $(a,r)$ with $a<r$, the depth $\dep_r$ rises by $1$ from $X_s$ to $Y_s$ in every letter, because $Y_s$ is deep and $X_s$ is shallow.

\begin{corollary}\label{a:cor:halfway-defect}
Let $R=\cO$, $a<r$ and $v\in\mathcal{M}_r$. For $g\in L_r$, a letter $i$, an integer $j\ge0$ and $\beta$ with $\dfc_i^{a,r}(\beta)\ge3j$, the power $w^j$ divides $(\rho(g)v)_\beta$. Consequently $\mathcal{M}_r\subseteq\mathcal{D}_\cO\bigl(w^c\cO,3c_*\bigr)$, and $w^c$ divides $\langle\rho(g)e_\beta,v\rangle$ whenever $g\in L_r$ and $\dfc_i^{a,r}(\beta)>c_*$ at some letter $i$.
\end{corollary}

\begin{proof}
Let $w^mv=\Delta h$ with $w^m\mid(\Delta\rho(\gamma)h)_\beta$ for every $\gamma$. Then the form with coefficients $\rho(g)h$ has all its translates in $G_w^{\dep}(m)$, since $w^{m-\dep(\beta)}$ divides $(\rho(\gamma g)h)_\beta$ in the domain $\cO$. Corollary~\ref{a:cor:defect-third} shows that $w^{m+j-\dep(\beta)}$ divides $(\rho(g)h)_\beta$, so $w^{m+j}$ divides $(\Delta\rho(g)h)_\beta=(\rho(g)\Delta h)_\beta=w^m(\rho(g)v)_\beta$ by Lemma~\ref{a:lem:depth-commute}. For the second claim take $j=c$ and note $3c\le3c_*$. For the third, $\langle\rho(g)e_\beta,v\rangle=b_\beta(\rho(g^\T)v)_\beta$ by Lemma~\ref{a:lem:edge-pairing}, $g^\T\in L_r$, and $3c\le c_*$.
\end{proof}

\begin{corollary}[Field case]\label{a:cor:least-height}
Let $K$ be a field of characteristic $p$ and $(\iota_s)$ a Frobenius cycle from $W$ to $K$, so that $w=0$. Let $\mathrm{h}$ be weights with $\mathrm{h}(Y_s)-\mathrm{h}(X_s)=1$ for every $s$, let $f\in K[x]$ and $f_\alpha\neq0$. If every nonzero term of every translate $g\cdot f$ with $g\in\SL_2^{a,a'}(W)$ has weight at least $\mathrm{h}\cdot\alpha$, then $\dfc_i^{a,a'}(\alpha)\le0$.
\end{corollary}

\begin{proof}
This is Theorem~\ref{a:thm:root} with $c=\mathrm{h}$ and $l=0$, since $w=0$ makes $G_w^{\mathrm h}(t)$ the space of polynomials whose terms all have weight at least $t$.
\end{proof}

\subsection{Few forms have only deep translates}\label{a:sec:deep}

\subsubsection{A Nullstellensatz with multiplicity}\label{a:sec:cn}

Let $K$ be a field and $\Upsilon$ a finite set of variables, and give the variable $u$ a positive integer $\kappa(u)$. The \emph{cost} of an exponent $\alpha\in\NN^\Upsilon$ is $\sum_u\alpha_u/\kappa(u)$.

\begin{lemma}\label{a:lem:cn}
Let $(z_\tau)_{\tau\in S}$ be distinct points of $K^\Upsilon$ with $|S|\ge\prod_u\kappa(u)$, and let $g_u\in K[\Upsilon]$ be polynomials whose monomials all cost less than $1$ with $g_u(z_\tau)=z_\tau(u)^{\kappa(u)}$ for every $u$ and $\tau$. Let $f\in K[\Upsilon]$ be nonzero and vanish to order at least $d$ at every $z_\tau$. Then $f$ has a monomial of cost at least $d$.
\end{lemma}

\begin{proof}
Put $\psi_u=u^{\kappa(u)}-g_u$, which vanishes at every $z_\tau$. Let $\Gamma$ be the set of exponents of degree less than $d$, and let $J\colon K[\Upsilon]\to K^{S\times\Gamma}$ send a polynomial to its Taylor coefficients of order less than $d$ at the points. By the Chinese remainder theorem for the pairwise comaximal ideals $\mm_{z_\tau}^d$, the map $J$ is surjective, and its kernel contains the polynomials that vanish to order $d$ at every point. For exponents $\alpha$ and $\gamma$ write $b(\alpha,\gamma)=x^\alpha\prod_u\psi_u^{\gamma_u}$, and call $\alpha$ \emph{reduced} if $\alpha_u<\kappa(u)$ for every $u$.

We claim that every $b(\alpha,\gamma)$ is a combination of products $b(\beta,\gamma')$ with $\beta$ reduced and $\mathrm{cost}(\beta)+|\gamma'|\le\mathrm{cost}(\alpha)+|\gamma|$. We argue by induction on $\mathrm{cost}(\alpha)$, whose values lie in a discrete set. If $\alpha$ is not reduced, write $\alpha=\kappa(u)e_u+\alpha'$. Then $b(\alpha,\gamma)=b(\alpha',\gamma+e_u)+g_u\,b(\alpha',\gamma)$, the first term has $\mathrm{cost}(\alpha')+|\gamma|+1=\mathrm{cost}(\alpha)+|\gamma|$, and every monomial $x^\delta$ of $g_u$ gives a product $b(\delta+\alpha',\gamma)$ with $\mathrm{cost}(\delta+\alpha')<\mathrm{cost}(\alpha)$. The induction hypothesis applies to all of them.

The products $b(\beta,\gamma)$ with $\beta$ reduced and $|\gamma|<d$ are at most $\prod_u\kappa(u)\,|\Gamma|\le|S\times\Gamma|$ in number. By the claim with $\gamma=0$, every polynomial is congruent modulo the kernel of $J$ to a combination of them, because the products with $|\gamma|\ge d$ lie in the kernel. Since $J$ is surjective, the images of these products span $K^{S\times\Gamma}$, so they form a basis of it and their number equals $|S\times\Gamma|$. If every monomial of $f$ cost less than $d$, the claim would write $f$ as a combination of these products, and $J(f)=0$ would force all coefficients and hence $f$ to vanish.
\end{proof}

This is a form of the combinatorial Nullstellensatz with multiplicity \cite{A-alon99,A-ballserra09}.

\subsubsection{Deep forms have a monomial of large weight}\label{a:sec:weight}

Let $K$ be a field of characteristic $p$ and $(\iota_s)$ a Frobenius cycle from $W$ to $K$. By Lemma~\ref{a:lem:frobenius}(iii) each $\iota_s$ factors through an embedding of $\F_q$ in $K$, and $\iota_{s+e}(x)=\iota_s(x)^{P^e}$ for all $e\ge0$. Assume $2r\le k$ and write $k=2r+m$. For a deep variable $x_{b,s}$ put $\kappa(b,s)=P^{2r}$ if $b\ge2r$ and $\kappa(b,s)=P$ if $b<2r$. The \emph{weight} of $\beta\in\Ex$ is $\mathrm{wt}(\beta)=\sum\beta(b,s)/\kappa(b,s)$, summed over the deep variables.

\begin{proposition}\label{a:prop:deep-weight}
If $F\in\mathcal{D}^{\mathrm{deep}}_K(\tau)$ is nonzero, then $F_\beta\neq0$ for some $\beta$ with $\mathrm{wt}(\beta)\ge\tau$.
\end{proposition}

\begin{proof}
Let $T=\{0,\dots,r-1\}\times\{0,\dots,m\}$. For $t=(a,l)\in T$ let $\mathrm{col}(t)=a+r$ if $l=0$ and $\mathrm{col}(t)=k-l$ if $l\ge1$, so that the positions $(a,\mathrm{col}(t))$ lie in the rows below $r$ and the columns from $r$ on, with columns in $[r,2r)$ for $l=0$ and in $[2r,k)$ otherwise. For $y\in\F_q^T$ choose lifts $\tilde y_t\in W$ and let $A_y\in M_k(W)$ have the entry $\tilde y_t$ at $(a,\mathrm{col}(t))$ for each $t$ and zeros elsewhere. Then $A_y^2=0$.

Let $L$ be the field of fractions of $K[x]$, and let $\mathrm{Sp}\colon K[x]\to L[x_{\mathrm{deep}}]$ keep the deep variables and send each shallow variable to itself as an element of $L$. It is injective. For a deep variable $v=(b,s)$ and $t=(a,l)\in T$ put
\[
\theta_v(t)=x_{a,s}\ \text{if $s$ is even and $b=\mathrm{col}(t)$},\qquad \theta_v(t)=-x_{\mathrm{col}(t),s}\ \text{if $s$ is odd and $b=a$},
\]
and $\theta_v(t)=0$ otherwise, and let $z_v(y)=\sum_t\theta_v(t)\iota_s(\tilde y_t)\in L$. Note that $\theta_v(t)$ is a shallow variable, read as an element of $L$.

\emph{The translates.} Let $\gamma=(1+A_y)^{-1}=1-A_y$. For even $s$ we have $\gamma_s=1-\iota_s(A_y)$, so $\gamma\cdot x_{b,s}=x_{b,s}-\sum_{t:\mathrm{col}(t)=b}\iota_s(\tilde y_t)x_{a(t),s}$, which is $x_{b,s}-z_{(b,s)}(y)$ after $\mathrm{Sp}$ when $b\ge r$ and $x_{b,s}$ when $b<r$. For odd $s$ we have $\gamma_s=1+\iota_s(A_y)^\T$, so $\gamma\cdot x_{b,s}=x_{b,s}+\sum_l\iota_s(\tilde y_{(b,l)})x_{\mathrm{col}(b,l),s}$ for $b<r$ and $\gamma\cdot x_{b,s}=x_{b,s}$ for $b\ge r$. In both parities, $\mathrm{Sp}(\gamma\cdot v)=v-z_v(y)$ for deep $v$ and $\mathrm{Sp}(\gamma\cdot v)=\mathrm{Sp}(v)$ for shallow $v$.

\emph{Vanishing.} Let $f=\mathrm{Sp}(F)$, where we identify $F$ with its form. The translate $G=(1+A_y)\cdot F$ has only monomials of depth at least $\tau$, and $F=\gamma\cdot G$. Hence $f=\mathrm{Sp}(\gamma\cdot G)$ is obtained from $G$ by substituting $v-z_v(y)$ for each deep variable $v$ and $\mathrm{Sp}(v)$ for each shallow one, and every monomial of $G$ contributes a product of at least $\tau$ factors $v-z_v(y)$. So $f$ vanishes to order $\tau$ at the point $z(y)=(z_v(y))_v$, and $f\neq0$ because $\mathrm{Sp}$ is injective.

\emph{The points are distinct.} For each $t$ and each even letter $s$, the deep variable $v=(\mathrm{col}(t),s)$ has $z_v(y)=\sum_{t'}x_{a(t'),s}\,\iota_s(\tilde y_{t'})$, summed over the $t'$ with $\mathrm{col}(t')=\mathrm{col}(t)$. The shallow variables $x_{a,s}$ are linearly independent over $K$ and the values $\iota_s(\tilde y_{t'})$ lie in $K$, so $z(y)$ determines $\iota_s(\tilde y_t)$, hence the residue $y_t$.

\emph{The equations.} Let $v=(b,s)$ be deep and $\kappa(v)=P^e$. In characteristic $p$,
\[
z_v(y)^{P^e}=\sum_t\theta_v(t)^{P^e}\iota_{s+e}(\tilde y_t).
\]
We claim that the vectors $\theta_{v'}^{P^{e'}}\in L^T$, for the deep $v'=(b',s')$ and $e'\ge0$ with $s'+e'=i$ and $P^{e'}<\kappa(v')$, span $L^T$ for every letter $i$. Granting this, write $\theta_v^{P^e}=\sum_j\lambda_j\theta_{v_j}^{P^{e_j}}$ with $s+e=s_j+e_j$, and the same Frobenius identity gives $z_v(y)^{\kappa(v)}=\sum_j\lambda_jz_{v_j}(y)^{P^{e_j}}$. So $g_v=\sum_j\lambda_jv_j^{P^{e_j}}$ does not depend on $y$, and each of its monomials costs $P^{e_j}/\kappa(v_j)<1$. For the claim fix $t=(a,l)$. If $l\ge1$, the column $c=\mathrm{col}(t)$ is at least $2r$, and for each of the $r$ values $e'<2r$ with $i-e'$ even the variable $v'=(c,i-e')$ is deep with $\kappa(v')=P^{2r}$. The vectors $\theta_{v'}^{P^{e'}}$ are supported on the positions $(a',l)$, $a'<r$, with entries $x_{a',i-e'}^{P^{e'}}$, and the $r\times r$ matrix of these entries has nonzero determinant, because its expansion is a sum of distinct monomials in distinct variables. So these vectors span the coordinates of the column $c$. If $l=0$ and $i$ is even, the deep variable $(a+r,i)$ with $e'=0$ gives the vector $x_{a,i}\,e_t$. If $l=0$ and $i$ is odd, the deep variable $(a,i)$ with $e'=0$ gives $-\sum_{l'}x_{\mathrm{col}(a,l'),i}e_{(a,l')}$, and subtracting the coordinates with $l'\ge1$ leaves a nonzero multiple of $e_t$.

\emph{The count.} In an even letter the deep variables are the $r$ variables with $r\le b<2r$ and the $m$ variables with $b\ge2r$, and in an odd letter they are the $r$ variables with $b<r$. Hence $\prod_v\kappa(v)=P^{(N/2)(r+2rm+r)}=q^{r(m+1)}=|\F_q^T|$.

Lemma~\ref{a:lem:cn} over $L$ gives a monomial of $f$ in the deep variables, with exponent $\alpha$, of cost at least $\tau$. Its coefficient is $\sum_\beta F_\beta\,\mathrm{Sp}(x^{\beta_{\mathrm{sh}}})$, summed over the $\beta$ whose deep part is $\alpha$, where $\beta_{\mathrm{sh}}$ is the shallow part. The shallow monomials are linearly independent over $K$, so some $F_\beta$ in this sum is nonzero, and $\mathrm{wt}(\beta)=\mathrm{cost}(\alpha)\ge\tau$.
\end{proof}

For the two restriction matrices the following smaller constant will suffice:
\[
 \widehat c_{\mathrm{div}}=\frac{Nn}{2k}\left(\frac{2r}{P}+\frac{k-2r}{P^{2r}}\right)\le\cdiv.
\]
\begin{proposition}\label{a:prop:deep-sum}
Let $K$ be a field of characteristic $p$, $0<r$ and $2r\le k$. For every $M\ge0$,
\[
\sum_{\delta=1}^{M}\dim_K\mathcal{D}^{\mathrm{deep}}_K(\delta)\le\widehat c_{\mathrm{div}}\,|\Ex|\le\cdiv\,|\Ex|.
\]
\end{proposition}

\begin{proof}
By Proposition~\ref{a:prop:deep-weight}, a nonzero vector of $\mathcal{D}^{\mathrm{deep}}_K(\delta)$ has a nonzero coordinate at some $\beta$ with $\mathrm{wt}(\beta)\ge\delta$, so $\dim\mathcal{D}^{\mathrm{deep}}_K(\delta)$ is at most the number of such $\beta$. Summing over $\delta\ge1$ gives at most $\sum_\beta\mathrm{wt}(\beta)$. Since the mean of $\beta(b,s)$ over $\Ex$ is $n/k$,
\[
\sum_\beta\mathrm{wt}(\beta)=\frac nk|\Ex|\sum_{v\text{ deep}}\frac1{\kappa(v)}=\widehat c_{\mathrm{div}}|\Ex|.\qedhere
\]
\end{proof}

\subsubsection{The integral functions on origins}\label{a:sec:origin-colength}

\begin{lemma}[Dual rows]\label{a:lem:dual-rows}
Let $Q$ be a matrix over $\cO$ with rows indexed by $Y\times\Ex$, and let $R$ be a matrix with $(RQ)_{ij}=\delta_{ij}$ for all $i$ and all $j$ in a set $s$ of columns. Let $S\subseteq\kappa^\Ex$ be a subspace that contains the reduction of every block $(Q_{(y,\beta),j})_\beta$ with $y\in Y$ and $j\in s$. Then $|s|\le|Y|\dim S$.
\end{lemma}

\begin{proof}
The reductions of the columns $j\in s$, read as elements of $S^Y$, are linearly independent, since a relation $\sum_j\lambda_j\bar Q_j=0$ paired with the reduction of row $i$ of $R$ gives $\lambda_i=0$.
\end{proof}

\begin{proposition}\label{a:prop:origin-colength}
Assume Hypothesis~\ref{a:hyp:large} and~\eqref{a:eq:every-edge}. There are matrices $Q$, $R$ and $d$ with $RQ=1$, $Q(\cO^{V\times\Ex})=\mathcal{O}_{\operatorname{src},g}$, $Qd=\Res_{\operatorname{src},g}$ and
\[
\det d\mid w^{|V|\,D},\qquad D=\lfloor\widehat c_{\mathrm{div}}\,|\Ex|\rfloor.
\]
\end{proposition}

\begin{proof}
Let $x$ bound $\dep(\beta)$ for all $\beta$. The columns $V\times\Ex$ of $\Res$ embed in its rows by~\eqref{a:eq:every-edge}, so Lemma~\ref{a:lem:smith-rect} gives $Q$, $R$, an invertible $P$ and $t$ with $RQ=1$ and $\Res P^{-1}=Q\operatorname{diag}(t)$. Let $\varphi_i$ be column $i$ of $P^{-1}$. Since $\Res\varphi_i=t_iQ_i$, Lemma~\ref{a:lem:edge-dvd} shows that $t_i$ divides every entry of $\Delta\rho(\gamma)\varphi_i(y)$, for all $y\in V$ and $\gamma\in\GL_k(W)$. With $\gamma=1$, $t_i$ divides $w^x$ times every entry of $\varphi_i$, and some combination of these entries is $1$, so $t_i\mid w^x$. Put $d=\operatorname{diag}(t)P$, so that $Qd=\Res$. Writing $w^x=t_it'_i$, we get $w^xQ\varphi=\Res P^{-1}\operatorname{diag}(t')\varphi$, so every $Q\varphi$ is an origin function, and Lemma~\ref{a:lem:origin-projection} gives $Q(\cO^{V\times\Ex})=\mathcal{O}_{\operatorname{src},g}$.

Up to a unit, $\det d=\prod_it_i$. Since $t_i\mid w^x$, the least $l$ with $t_i\mid w^l$ is the number of $\delta<x$ with $t_i\nmid w^\delta$, so $\prod_it_i$ divides $w^{\sum_{\delta<x}n_\delta}$, where $n_\delta$ counts the indices $i$ with $t_i\nmid w^\delta$. Fix $\delta<x$ and such an index $i$. For $\beta$ with $\dep(\beta)\le\delta$, the element $t_i$ divides $w^{\dep(\beta)}(\rho(\gamma)\varphi_i(y))_\beta$ but not $w^{\dep(\beta)}$, so $(\rho(\gamma)\varphi_i(y))_\beta\in\mm_\cO$. Hence the reduction of $\varphi_i(y)$ lies in $\mathcal{D}^{\mathrm{deep}}_\kappa(\delta+1)$ for every $y$, and the columns $\varphi_i$ of $P^{-1}$ have the dual rows of $P$. Lemma~\ref{a:lem:dual-rows} gives $n_\delta\le|V|\dim\mathcal{D}^{\mathrm{deep}}_\kappa(\delta+1)$, and Proposition~\ref{a:prop:deep-sum} for the cycle pushed to $\kappa$ gives $\sum_{\delta<x}n_\delta\le|V|\,D$.
\end{proof}

\subsection{Forms of bounded defect}\label{a:sec:defect}

Throughout this subsection $K$ is a field of characteristic $p$ and $(\iota_s)$ is a Frobenius cycle from $W$ to $K$. By Lemma~\ref{a:lem:frobenius}(iii), each $\iota_s$ kills $\mm_W$ and satisfies $\iota_s(x)^{q^j}=\iota_s(x)$ for all $j\ge0$. We fix $a<r=a+1\le k-1$ and write $\dfc_i=\dfc_i^{a,r}$ and $\mathcal{D}_K(h)=\mathcal{D}_K(0,h)$.

\subsubsection{Cones, slabs and the shift vector}\label{a:sec:cones}

For real vectors $\beta\in\R^{k\times\Z/N\Z}$ the defect $\dfc_i^{b,b+1}(\beta)$ is the same linear form as for exponents. The \emph{defect cone} $\mathcal{K}(h)$ consists of the $\beta$ with $\dfc_i^{a,a+1}(\beta)\le h$ and $\dfc_i^{b,b+1}(\beta)\le0$ for all $b\neq a$ and all letters $i$. For real numbers $D_s$ the \emph{slab} $\mathcal{S}(D)$ consists of the $\beta\ge0$ whose degree $\deg_s\beta=\sum_b\beta(b,s)$ lies in $[D_s-1,D_s]$ for every $s$.  Both are convex, and the slab is bounded.

\begin{lemma}\label{a:lem:shift-vector}
There is an integral vector $\sigma\ge0$ in $\mathcal{K}(-1)$ with $\deg_s\sigma\le P^{2r}-1$ for every $s$.
\end{lemma}

\begin{proof}
Let $\mu_b=P^{2(a-b)}$ for $b\le a$ and $\mu_b=0$ for $b>a$, and let $\sigma(b,s)=(P^2-1)\mu_b$ for even $s$ and $\sigma(b,s)=0$ for odd $s$. Then $\deg_s\sigma\le(P^2-1)\sum_{j\le a}P^{2j}=P^{2r}-1$. For the root $(b,b+1)$ at an even letter $i$, the formula~\eqref{a:eq:pieri-defect} below with $\nu(\cdot,s)=\mu$ for even and $P\mu$ for odd $s$, for which $\sigma$ is the step vector, gives $\dfc_i^{b,b+1}(\sigma)=P^2\mu_{b+1}-\mu_b$, which is $-1$ for $b=a$ and $0$ otherwise. At an odd letter it gives $-P(\mu_b-\mu_{b+1})\le0$, which is $-P\le-1$ for $b=a$.
\end{proof}

 For a vector $\nu\in\R^{k\times\Z/N\Z}$ and a family $\pi=(\pi_j)$ of permutations of $\{0,\dots,k-1\}$, one for each letter, define the \emph{step map}
\[
S_\pi(\nu)(b,j)=\epsilon_j\bigl(P\,\nu(b,j+1)-\nu(\pi_j(b),j)\bigr),\qquad\epsilon_j=+1\text{ for even }j,\ \epsilon_j=-1\text{ for odd }j,
\]
and write $S=S_1$. For the root $(b,b+1)$ and a letter $i$, let $Y_i$ be $(b+1,i)$ if $i$ is even and $(b,i)$ if $i$ is odd. Then
\begin{equation}\label{a:eq:pieri-defect}
\dfc_i^{b,b+1}\bigl(S\nu\bigr)=S\nu(Y_i)-\bigl(\nu(b,i)-\nu(b+1,i)\bigr).
\end{equation}
Indeed, writing $\delta(s)=\nu(b+1,s)-\nu(b,s)$, one checks for both parities that $S\nu(Y_s)-S\nu(X_s)=P\delta(s+1)-\delta(s)$. Since $P\cdot P_s=P_{s+1}$ unless $s+1=i$, where $P\cdot P_{i-1}=q$ and $P_i=1$, we get $\sum_{s\in\Z/N\Z}P_s(P\delta(s+1)-\delta(s))=(q-1)\delta(i)$. With $\omega_i(Y_i)=1+P_i/(q-1)$ this gives~\eqref{a:eq:pieri-defect}. The \emph{Pieri cone} $\Pi$ is the set of $\nu$ with $S\nu(Y_j)\le\nu(b,j)-\nu(b+1,j)$ for all $b<k-1$ and all letters $j$. By~\eqref{a:eq:pieri-defect}, $S$ maps $\Pi$ onto $\mathcal{K}(0)$, and $S$ is invertible because $P>1$, as the computation of its determinant below shows.

\subsubsection{The volume of the Pieri cone in a slab}\label{a:sec:pieri-volume}

\begin{lemma}[Interlacing]\label{a:lem:interlacing}
Let $x,y\in\R^k$ be weakly decreasing. The matrix $M_{bc}=1$ if $y_c<x_b$ and $0$ otherwise has determinant $1$ if $y_b<x_b$ for every $b$ and $x_{b+1}\le y_b$ for every $b<k-1$, and determinant $0$ otherwise.
\end{lemma}

\begin{proof}
Since $y$ decreases, row $b$ is the indicator of an interval $\{c\ge c_b\}$, and since $x$ decreases, $c_b$ is nondecreasing in $b$. If $c_b=c_{b+1}$ for some $b$, or if $c_{k-1}=k$, two rows agree or a row vanishes and the determinant is $0$. Otherwise $c_0<\dots<c_{k-1}\le k-1$ forces $c_b=b$, the matrix is upper unitriangular, and its determinant is $1$. Finally $c_b=b$ for every $b$ means exactly $y_b<x_b$ and $y_{b-1}\ge x_b$.
\end{proof}

\begin{lemma}\label{a:lem:step-det}
For every family $\pi$, $|\det S_\pi|=q^k|\det(1-\bar\pi/q)|$, where $\bar\pi=\pi_0\pi_1\cdots\pi_{N-1}$ acts on $\R^k$ by permuting coordinates.
\end{lemma}

\begin{proof}
Write $\Pi_j$ for the permutation matrix of $\nu\mapsto\nu\circ\pi_j$ on $\R^k$. Up to the signs $\epsilon_j$ and the factor $-\operatorname{blockdiag}(\Pi_j)$, whose determinants have absolute value $1$, the map $S_\pi$ is $1-PB$, where $B$ maps block $j+1$ to block $j$ by $\Pi_j^{-1}$ and vanishes on the other pairs of blocks. The $N$-th power of $B$ preserves each block, and on block $0$ it is a permutation matrix $C=\Pi_0^{-1}\Pi_1^{-1}\cdots\Pi_{N-1}^{-1}$. Over $\mathbb{C}$, if $\lambda$ runs over the eigenvalues of $C$ with multiplicity, the eigenvalues of $B$ are the $N$-th roots of the $\lambda$, so $\det(1-PB)=\prod_\lambda\prod_{\zeta^N=1}(1-P\zeta\lambda^{1/N})=\prod_\lambda(1-q\lambda)=\det(1-qC)$. Finally $|\det(1-qC)|=q^k|\det(1-C^{-1}/q)|$, and $C^{-1}=\Pi_{N-1}\cdots\Pi_0$ is the permutation matrix of $\nu\mapsto\nu\circ\bar\pi$.
\end{proof}

\begin{theorem}[Volume of the Pieri cone]\label{a:thm:pieri-volume}
For every $D\in\R^{\Z/N\Z}$,
\[
\prod_{l=0}^{k-1}\frac{q^{l+1}-1}{q-1}\cdot\vol\bigl(\mathcal{K}(0)\cap\mathcal{S}(D)\bigr)=\vol\bigl(\mathcal{S}(D)\bigr).
\]
\end{theorem}

\begin{proof}
Let $\Omega=\mathcal{K}(0)=S(\Pi)$. For a family $\tau$ of permutations write $\nu^\tau(b,j)=\nu(\tau_j(b),j)$. The degrees $\deg_jS_\pi(\nu^\tau)=\epsilon_j(P\deg_{j+1}\nu-\deg_j\nu)$ do not depend on $\pi$ or $\tau$. For families $\pi,\tau$ and a set $Y$ let $\Sigma(\pi,\tau,Y)$ be the set of $\nu$ with $S_\pi(\nu^\tau)\in Y\cap\mathcal{S}(D)$ and $S_\pi(\nu^\tau)>0$ entrywise.

\emph{A pointwise identity.} We claim that for almost every $\nu$
\begin{equation}\label{a:eq:signed}
\sum_\tau\mathbf{1}_{\Sigma(1,\tau,\Omega)}(\nu)=\sum_\pi\operatorname{sign}(\bar\pi)\mathbf{1}_{\Sigma(\pi,1,\R^{k\times\Z/N\Z})}(\nu).
\end{equation}
Take $\nu$ whose entries in each block are distinct, and let $\tau^0$ sort each block decreasingly. Expanding the product of determinants,
\[
\sum_\pi\operatorname{sign}(\bar\pi)\prod_{b,j}\mathbf{1}\bigl[S_\pi\nu(b,j)>0\bigr]=\prod_j\det\Bigl(\mathbf{1}\bigl[\epsilon_j(P\nu(b,j+1)-\nu(c,j))>0\bigr]\Bigr)_{b,c}.
\]
Reordering the rows of the factor $j$ by $\tau^0_{j+1}$ and its columns by $\tau^0_j$ changes the product by $\prod_j\operatorname{sign}(\tau^0_j)^2=1$, so we may assume that every block of $\nu$ decreases. For even $j$ put $x=\nu(\cdot,j)$ and $y=P\nu(\cdot,j+1)$, so the factor is the determinant of $\mathbf{1}[x_c<y_b]$. By Lemma~\ref{a:lem:interlacing} with the roles of $x$ and $y$ exchanged, it is $1$ if $x_b<y_b$ and $y_{b+1}\le x_b$, which say that $S\nu(b,j)>0$ and that the Pieri inequality holds at $j$, and $0$ otherwise. For odd $j$ the factor is the determinant of the transpose of $\mathbf{1}[y_c<x_b]$, and the same lemma gives $1$ exactly when $y_b<x_b$ and $x_{b+1}\le y_b$, which again say $S\nu(b,j)>0$ and the Pieri inequality at $j$. Hence the right side of~\eqref{a:eq:signed} is the indicator that $S(\nu^{\tau^0})$ lies in $\mathcal{S}(D)$, is positive and $\nu^{\tau^0}\in\Pi$. On the left side, $\nu^\tau\in\Pi$ with positive steps forces every block of $\nu^\tau$ to decrease strictly, by the interlacing inequalities, so only $\tau=\tau^0$ can contribute, and it contributes the same indicator.

\emph{Integration.} The map $\nu\mapsto S_\pi(\nu^\tau)$ is a linear bijection with $|\det|=|\det S_\pi|$, and the strict positivity differs from $\beta\ge0$ by a null set, so $\vol\Sigma(\pi,\tau,Y)=\vol(Y\cap\mathcal{S}(D))/|\det S_\pi|$. Integrating~\eqref{a:eq:signed} and using Lemma~\ref{a:lem:step-det},
\[
\frac{(k!)^N\vol(\Omega\cap\mathcal{S}(D))}{q^k|\det(1-1/q)|}=\sum_\pi\frac{\operatorname{sign}(\bar\pi)\vol(\mathcal{S}(D))}{q^k|\det(1-\bar\pi/q)|}=(k!)^{N-1}\sum_{\varpi\in S_k}\frac{\operatorname{sign}(\varpi)\vol(\mathcal{S}(D))}{q^k|\det(1-\varpi/q)|},
\]
since each $\varpi$ is the product $\bar\pi$ for exactly $(k!)^{N-1}$ families. Hence $\vol(\Omega\cap\mathcal{S}(D))=C_k(q)\vol(\mathcal{S}(D))$ with
\[
C_k(q)=\frac{|\det(1-1/q)|}{k!}\sum_{\varpi\in S_k}\frac{\operatorname{sign}(\varpi)}{|\det(1-\varpi/q)|},
\]
which depends on $k$ and $q$ and on nothing else.

\emph{Evaluation.} The same argument with one letter, with $P$ replaced by $q$ and the letter even, applies verbatim and gives $\vol(\Omega_1\cap\mathcal{S}_1)=C_k(q)\vol(\mathcal{S}_1)$, where $\Omega_1=\{\beta:q\beta_{b+1}\le\beta_b\}$ and $\mathcal{S}_1=\{\beta\ge0:\sum_b\beta_b\le1\}$. The substitution $\beta_{k-1}=t_{k-1}$, $\beta_b=q\beta_{b+1}+t_b$ is unimodular and maps $\{t\ge0\}$ onto $\Omega_1\cap\{\beta\ge0\}$, with $\sum_b\beta_b=\sum_jt_j(q^{j+1}-1)/(q-1)$. Hence $\vol(\Omega_1\cap\mathcal{S}_1)=\bigl(k!\prod_j(q^{j+1}-1)/(q-1)\bigr)^{-1}$, while $\vol(\mathcal{S}_1)=1/k!$, so $C_k(q)=\prod_j(q-1)/(q^{j+1}-1)$.
\end{proof}

 The share of the cone in a slab is the inverse of the number of complete flags in $\F_q^k$. The interlacing determinant is the elementary case of the Karlin--McGregor and Lindstr\"om--Gessel--Viennot determinants \cite{A-karlinmcgregor59},.

\subsubsection{Frobenius amplification}\label{a:sec:packing}

\begin{lemma}[Least height]\label{a:lem:least-height}
Let $\tau$ label the indices, let $\mathcal{R}\subseteq L_\tau$ be a set of representatives with $L_\tau=(P_{\mathrm{id}}\cap L_\tau)\mathcal{R}$, and let $f\in K[x]$ be nonzero. There are $\chi\in\mathcal{R}$ and an exponent $\alpha$ with $(\chi\cdot f)_\alpha\neq0$ and $\dfc_i^{b,b+1}(\alpha)\le0$ for every letter $i$ and every $b$ with $\tau(b)=\tau(b+1)$.
\end{lemma}

\begin{proof}
Give $x_{b,s}$ the height $\mathrm{h}(b,s)=b$ for even $s$ and $-b$ for odd $s$. Let $u$ lie in the lower Iwahori subgroup. Over $K$ the entries of $u$ in $\mm_W$ vanish under every $\iota_s$, so $u_s$ is lower triangular for even $s$ and upper triangular for odd $s$, with unit diagonal entries. Hence $u\cdot x_{b,s}$ is a unit multiple of $x_{b,s}$ plus a combination of variables of height at least $\mathrm{h}(b,s)+1$, and if all terms of $f'$ have height at least $\mathrm{h}\cdot\alpha$, then $(u\cdot f')_\alpha$ is a unit multiple of $f'_\alpha$ and all terms of $u\cdot f'$ have height at least $\mathrm{h}\cdot\alpha$. Choose $\chi\in\mathcal{R}$ and $\alpha$ with $(\chi\cdot f)_\alpha\neq0$ and $\mathrm{h}\cdot\alpha$ least among all such pairs. Every $g\in L_\tau$ is $u\chi'$ with $u\in P_{\mathrm{id}}\cap L_\tau$ and $\chi'\in\mathcal{R}$, so all terms of $g\cdot f=u\cdot(\chi'\cdot f)$ have height at least $\mathrm{h}\cdot\alpha$. For $\tau(b)=\tau(b+1)$ the group $\SL_2^{b,b+1}(W)$ lies in $L_\tau$, so all translates of $\chi\cdot f$ by this group have only terms of height at least $\mathrm{h}\cdot\alpha$. The height rises by $1$ from $X_s$ to $Y_s$ along $(b,b+1)$, and Corollary~\ref{a:cor:least-height} applies.
\end{proof}

Let $m=q^j$. Let $\mathcal{U}$ be the set of functions $u$ from the variables to $\{0,\dots,m-1\}$. For $u\in\mathcal{U}$ let $\gamma_u$ be the exponent equal to $u$ except at the variables $x_{a,s}$, where $m(k-\lfloor\deg_su/m\rfloor)$ is added. Then $\gamma_u\equiv u$ modulo $m$ and $\deg_s\gamma_u\in[mk,mk+m)$. For a family $F=(F_u)_{u\in\mathcal{U}}$ of forms put
\[
\Phi(F)=\sum_{u\in\mathcal{U}}F_u(x^m)\,x^{\gamma_u},
\]
where $F_u(x^m)$ substitutes $x_{b,s}^m$ for each variable. The coefficient of $\Phi(F)$ at $m\beta+\gamma_u$ is $(F_u)_\beta$, because the residues modulo $m$ of the exponent determine $u$. So $\Phi$ is injective. Since $\iota_s(x)^m=\iota_s(x)$ and $m$ is a power of $p$, translation commutes with the substitution $x\mapsto x^m$, and
\[
g\cdot\Phi(F)=\sum_u(g\cdot F_u)(x^m)\,\bigl(g\cdot x^{\gamma_u}\bigr).
\]

\begin{lemma}\label{a:lem:packed-defect}
Let $t\ge2(k+1)$, let every $F_u$ lie in $\mathcal{D}_K(3t)$, let $g\in L_r$, and let $\alpha$ be an exponent of $g\cdot\Phi(F)$ with $\dfc_i^{b,b+1}(\alpha)\le0$ for all $b\neq a$ and all $i$. Then $\alpha/m\in\mathcal{K}(4t)\cap\mathcal{S}(n+k+1)$.
\end{lemma}

\begin{proof}
By the display, $\alpha=m\delta+\varepsilon$ where $\delta$ is an exponent of $g\cdot F_u$ and $\varepsilon$ an exponent of $g\cdot x^{\gamma_u}$ for some $u$. Since $F_u\in\mathcal{D}_K(3t)$ and $g\in L_r$, $\dfc_i(\delta)\le3t$ for every $i$. The translate preserves degrees in each letter, so $\deg_s\varepsilon\in[mk,mk+m]$, and from~\eqref{a:eq:defect-weight}, $\dfc_i(\varepsilon)\le(mk+m)\bigl(\frac q{q-1}+\frac1{P-1}\bigr)\le2m(k+1)$. Hence $\dfc_i(\alpha)\le m(3t+2(k+1))\le4tm$, and $\deg_s\alpha\in[m(n+k),m(n+k+1)]$. The root $(a,a+1)=(a,r)$ is the only simple root between the blocks of $\tau_r$.
\end{proof}

\begin{proposition}\label{a:prop:defect-volume}
Let $t\ge2(k+1)$ be an integer and let $\mathcal{R}$ be as in Lemma~\ref{a:lem:least-height} for $\tau=\tau_r$. There are $D_s\in[1,n+4tP^{2r}]$ with
\[
\dim_K\mathcal{D}_K(3t)\le|\mathcal{R}|\cdot\vol\bigl(\mathcal{K}(0)\cap\mathcal{S}(D)\bigr).
\]
\end{proposition}

\begin{proof}
Let $\sigma$ be the vector of Lemma~\ref{a:lem:shift-vector} and $D_s=n+k+1+4t\deg_s\sigma$, so that $1\le D_s\le n+4tP^{2r}$. Let $Z_m=\mathcal{K}(0)\cap\mathcal{S}(D)\cap m^{-1}\Z^{k\times\Z/N\Z}$. For a nonzero family $F\in\mathcal{D}_K(3t)^{\mathcal{U}}$, Lemma~\ref{a:lem:least-height} applied to $\Phi(F)\neq0$ gives $\chi\in\mathcal{R}$ and $\alpha$ with $(\chi\cdot\Phi(F))_\alpha\neq0$ and $\dfc_i^{b,b+1}(\alpha)\le0$ for $b\neq a$. By Lemma~\ref{a:lem:packed-defect}, $\alpha/m\in\mathcal{K}(4t)\cap\mathcal{S}(n+k+1)$, and adding $4t\sigma\in\mathcal{K}(-4t)$ gives $\alpha/m+4t\sigma\in Z_m$. So the linear forms $F\mapsto(\chi\cdot\Phi(F))_\alpha$, indexed by $\chi\in\mathcal{R}$ and by the $\alpha$ with $\alpha/m+4t\sigma\in Z_m$, have no common zero besides $0$, and
\[
m^{kN}\dim\mathcal{D}_K(3t)=\dim\mathcal{D}_K(3t)^{\mathcal{U}}\le|\mathcal{R}|\,|Z_m|.
\]
The set $\mathcal{K}(0)\cap\mathcal{S}(D)$ is bounded and convex, so $|Z_m|/m^{kN}$ tends to its volume as $m=q^j\to\infty$ \cite{A-davenport51}.
\end{proof}

\begin{theorem}[Few forms of bounded defect]\label{a:thm:defect-dim}
Let $t\ge2(k+1)$ be an integer, $0<\theta\le1$ and $8Nkt\,P^{2r}\le\theta n$. Then
\[
[\GL_k(W):P_r]\cdot\dim_K\mathcal{D}_K(3t)\le(1+\theta)\,|\Ex|.
\]
\end{theorem}

\begin{proof}
Reduction modulo $\mm_W$ maps $\GL_k(W)$ onto $\GL_k(\F_q)$, and $P_r$ and $P_{\mathrm{id}}$ contain its kernel. Hence $[\GL_k(W):P_r]\,|\mathcal{R}|$ is the number of parabolic subgroups of type $(r,k-r)$ times the number of complete flags of its Levi quotient, which is the number $\prod_{l<k}(q^{l+1}-1)/(q-1)$ of complete flags in $\F_q^k$. Proposition~\ref{a:prop:defect-volume} and Theorem~\ref{a:thm:pieri-volume} give $[\GL_k(W):P_r]\dim\mathcal{D}_K(3t)\le\vol(\mathcal{S}(D))$. For one letter, the slab $\{y\in\R^k_{\ge0}:\sum y\in[D-1,D]\}$ has volume $(D^k-(D-1)^k)/k!\le D^{k-1}/(k-1)!$ for $D\ge1$, so $\vol(\mathcal{S}(D))\le\bigl((n+4tP^{2r})^{k-1}/(k-1)!\bigr)^N$. On the other hand $|\Ex|=\binom{n+k-1}{k-1}^N\ge\bigl(n^{k-1}/(k-1)!\bigr)^N$. The ratio is at most $(1+4tP^{2r}/n)^{(k-1)N}\le\exp(4tP^{2r}kN/n)\le e^{\theta/2}\le1+\theta$.
\end{proof}

\subsection{The averaging map}\label{a:sec:average}

Throughout this subsection $a<r=a+1$, $\varrho=e_r-e_a\in\Z^k$, and $\ell=N/2$. We write $\langle h,h'\rangle$ for the pairing of Lemma~\ref{a:lem:edge-pairing}.

\subsubsection{Invariant averages}\label{a:sec:invariant-average}

Let $\iota\colon W\to\cO$ be a ring map, let $\tau$ label the indices, and consider the polynomial ring $\cO[Z]$ in the entries $Z_{bc}$ of one $k\times k$ matrix. For $a\in L_\tau$ let $\operatorname{conj}_a$ be the substitution $Z\mapsto\iota(a^{-1})Z\iota(a)$. The \emph{row weight} of an exponent $\alpha\in\NN^{k\times k}$ is $\sum_{b,c}\alpha_{bc}\varrho_b$ and its \emph{column weight} is $\sum_{b,c}\alpha_{bc}\varrho_c$. Given a threshold $t_0$, a monomial is \emph{bad} if its row weight exceeds $t_0$.

\begin{proposition}\label{a:prop:average}
Let $\cO$ be a valuation domain of characteristic $0$ in which $p$ is not a unit, and let $D$ and $F$ be integers with $D<p^F$ and $D+k\le q$. There is an $\cO$-linear form $I$ on $\cO[Z]$ such that
\begin{enumerate}[label=(\roman*)]
\item $I\circ\operatorname{conj}_a=I$ for every $a\in L_\tau$;
\item $I(Z^\alpha)=0$ for every bad $\alpha$;
\item for every ideal $J$ and every $\psi$ of degree at most $D$ such that the bad coefficients of $\operatorname{conj}_a\psi$ lie in $J$ for every $a\in L_\tau$, we have $I(\psi)\equiv p^{k^2F}\psi(1)$ modulo $J$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $d\le D$ let $U_d=(\cO^k)^{\otimes d}$, with basis $e_{\mathbf i}$ for $\mathbf i\colon\{1,\dots,d\}\to\{0,\dots,k-1\}$. For $\mathbf i,\mathbf j$ let $\alpha(\mathbf i,\mathbf j)$ be the exponent of $\prod_lZ_{\mathbf j(l)\mathbf i(l)}$, and call the pair compatible if $\tau(\mathbf i(l))=\tau(\mathbf j(l))$ for every $l$. For a function $\mathsf c$ on the exponents of degree $d$ let $[\mathsf c]\in\operatorname{End}(U_d)$ have the entry $\mathsf c(\alpha(\mathbf i,\mathbf j))$ at compatible $(\mathbf i,\mathbf j)$ and $0$ elsewhere, and let $\mathsf S_d$ be the $\cO$-module of all $[\mathsf c]$. For $a\in L_\tau$ we have $\iota(a)^{\otimes d}=[\mathsf c_a]$ with $\mathsf c_a(\alpha)=\iota(a)^\alpha$, the value of $Z^\alpha$ at $Z=\iota(a)^\T$.

\emph{Density.} Call an exponent a block exponent if it involves only entries $Z_{bc}$ with $\tau(b)=\tau(c)$. Since $[\mathsf c]$ depends on the values of $\mathsf c$ at block exponents, we claim that the restrictions of the $\mathsf c_a$, $a\in L_\tau$, to the block exponents span all functions on them, so that $\mathsf S_d$ is spanned by the $\iota(a)^{\otimes d}$ and is an algebra. Let $V$ be their span. By Nakayama's lemma it suffices that every linear map $\lambda$ from the functions on block exponents to $\kappa$ that vanishes on $V$ is zero. Such a $\lambda$ is a form $\Lambda=\sum\lambda_\alpha Z^\alpha$ of degree $d$ over $\kappa$ in the entries of the blocks of $\tau$. It vanishes at $\bar\iota(b)$ for every block matrix $b$ over $W$ with unit determinant, where $\bar\iota\colon\F_q\to\kappa$ is induced by $\iota$. So $\Lambda\cdot\det$ vanishes at every point of $\F_q$ in the block entries, since a block matrix over $\F_q$ with nonzero determinant lifts to $L_\tau$. A form of degree at most $q$ that vanishes on all points with coordinates in $\F_q$ is zero, because its reduction modulo the $Z_{bc}^q-Z_{bc}$ vanishes, so it is a combination of the $Z_{bc}^q-Z_{bc}$ with constant coefficients, and homogeneity forces the combination to vanish. Since $d+k\le q$, we get $\Lambda\det=0$ and $\Lambda=0$.

\emph{The duals of polynomials.} Let $\eta$ be the weights of Lemma~\ref{a:lem:adjoint-weights} for the $k^2$ entries and $F$ digits. For $\psi$ homogeneous of degree $d$ put $\psi^\sharp=[\eta\cdot\psi]$, where $(\eta\cdot\psi)(\alpha)=\eta(\alpha)\psi_\alpha$. For a block matrix $Y$, the trace of $\psi^\sharp Y^{\otimes d}$ is $\sum_{\mathbf i,\mathbf j}\eta(\alpha(\mathbf i,\mathbf j))\psi_{\alpha(\mathbf i,\mathbf j)}\prod_lY_{\mathbf j(l)\mathbf i(l)}$, and since $\binom d\alpha$ pairs $(\mathbf i,\mathbf j)$ give the exponent $\alpha$, the trace of $\psi^\sharp$ equals $\sum_\alpha\eta(\alpha)\binom d\alpha\psi_\alpha$ over the diagonal $\alpha$, which is $p^{k^2F}\psi(1)$. For every block matrix $Y$ over $\cO$ this gives $\tr(\psi^\sharp Y^{\otimes d})=p^{k^2F}\psi(Y^\T)$, by the same count. Two elements $[\mathsf c],[\mathsf c']\in\mathsf S_d$ with $\tr([\mathsf c]Y^{\otimes d})=\tr([\mathsf c']Y^{\otimes d})$ for all block matrices $Y$ over $\cO$ are equal, since $\tr([\mathsf c]Y^{\otimes d})=\sum_\alpha\binom d\alpha\mathsf c(\alpha)(Y^\T)^\alpha$ is a polynomial function of $Y$ on the infinite domain $\cO$ and $\binom d\alpha\neq0$. Let $a\in L_\tau$, $A=\iota(a^{-1})$ and $B=\iota(a)$. Then $(\operatorname{conj}_a\psi)(Y^\T)=\psi(AY^\T B)=\psi\bigl((B^\T YA^\T)^\T\bigr)$, so
\[
\tr\bigl((\operatorname{conj}_a\psi)^\sharp Y^{\otimes d}\bigr)=\tr\bigl(\psi^\sharp(B^\T YA^\T)^{\otimes d}\bigr)=\tr\bigl((A^\T)^{\otimes d}\psi^\sharp(B^\T)^{\otimes d}Y^{\otimes d}\bigr).
\]
The matrices $A^\T=\iota((a^{-1})^\T)$ and $B^\T$ are images of elements of $L_\tau$, so the right side is the trace against $Y^{\otimes d}$ of an element of the algebra $\mathsf S_d$, and
\begin{equation}\label{a:eq:sharp-conj}
(\operatorname{conj}_a\psi)^\sharp=\iota\bigl((a^{-1})^\T\bigr)^{\otimes d}\,\psi^\sharp\,\iota\bigl(a^\T\bigr)^{\otimes d}.
\end{equation}

\emph{The large weight module.} Let $U_+\subseteq U_d$ be the $\mathsf S_d$-submodule generated by the $e_{\mathbf j}$ with $\sum_l\varrho_{\mathbf j(l)}>t_0$. By density it is the span of the vectors $\iota(a)^{\otimes d}e_{\mathbf j}$ with $a\in L_\tau$ and such $\mathbf j$, and it is finitely generated and torsion-free, hence free. Define
\[
I(\psi)=\sum_{d\le D}\Bigl(\tr\bigl(\psi_d^\sharp\mid U_d\bigr)-\tr\bigl(\psi_d^\sharp\mid U_+\bigr)\Bigr),
\]
where $\psi_d$ is the part of degree $d$. Since $\psi_d^\sharp\in\mathsf S_d$, it preserves $U_+$.

Part~(i) follows from~\eqref{a:eq:sharp-conj}, since the two outer factors are mutually inverse elements of $\mathsf S_d$, which keep $U_+$, so conjugating by them changes neither trace. For~(ii), the matrix $(Z^\alpha)^\sharp$ sends $e_{\mathbf j}$ to a multiple of $\sum_{\mathbf i}[\alpha(\mathbf i,\mathbf j)=\alpha]e_{\mathbf i}$, which vanishes unless the row weight of $\alpha$ is the weight $\sum_l\varrho_{\mathbf j(l)}$ of $e_{\mathbf j}$. For bad $\alpha$, the column $(Z^\alpha)^\sharp e_{\mathbf j}$ is therefore zero or lies in $\mathsf S_de_{\mathbf j}\subseteq U_+$, so the image of $(Z^\alpha)^\sharp$ lies in $U_+$. For an endomorphism $\phi=\iota_+\circ\phi'$ that factors through the inclusion $\iota_+$ of the free module $U_+$, $\tr(\iota_+\phi')=\tr(\phi'\iota_+)$, so the two traces agree and $I(Z^\alpha)=0$. For~(iii), let $\mathbf j$ have weight above $t_0$ and $a\in L_\tau$. Put $a'=(a^\T)^{-1}\in L_\tau$. By~\eqref{a:eq:sharp-conj} for $a'$, $\psi_d^\sharp\iota(a)^{\otimes d}e_{\mathbf j}=\iota(a)^{\otimes d}(\operatorname{conj}_{a'}\psi_d)^\sharp e_{\mathbf j}$. The column $(\operatorname{conj}_{a'}\psi_d)^\sharp e_{\mathbf j}$ involves the coefficients at the exponents $\alpha(\mathbf i,\mathbf j)$, which are bad, so it equals $[\mathsf c]e_{\mathbf j}$ for a function $\mathsf c$ with values in $J$, and lies in $JU_+$. Hence $\psi_d^\sharp(U_+)\subseteq JU_+$ and $\tr(\psi_d^\sharp\mid U_+)\in J$, so $I(\psi)\equiv\sum_d\tr(\psi_d^\sharp)=p^{k^2F}\psi(1)$ modulo $J$.
\end{proof}

 The Schur algebra and its spanning by group elements in low degree go back to Green \cite[Section~2]{A-green}, Donkin \cite{A-donkin86}, and Benson and Doty \cite{A-bensondoty09}. The density argument above proves the spanning for Levi subgroups over local rings in degrees with $d+k\le q$.

\begin{lemma}\label{a:lem:balanced}
An $\cO$-linear form $l$ on $\cO[Z]$ with $l\circ\operatorname{conj}_a=l$ for every diagonal $a\in\GL_k(W)$ vanishes on every monomial whose row weight differs from its column weight.
\end{lemma}

\begin{proof}
Conjugation by $a=\operatorname{diag}((1+p)^{\varrho_b})$ multiplies $Z^\alpha$ by $(1+p)^{e}$, where $e$ is the column weight minus the row weight. Invariance gives $(1-(1+p)^e)l(Z^\alpha)=0$, and $(1+p)^e\neq1$ in $\cO\supseteq\Z$ for $e\neq0$.
\end{proof}

\subsubsection{Frobenius factors}\label{a:sec:frobenius-factors}

Take one generic matrix $Y_j=(Y_{j,b,c})$ for each letter $j$, called the copies, and work in $\cO[Y]=\cO[Y_j:j\in\Z/N\Z]$. Deep and shallow refer to the cut at $r$. For matrices $\psi_s(d)$ over a ring, $s\in\Z/N\Z$ and $d\ge0$, let $\Lambda_s(\psi)$ be the matrix whose row $b$ is row $b$ of $\mathrm{par}_s\bigl(\psi_s(m_b-1)\cdots\psi_s(0)\bigr)$, where $m_b=\ell+1$ if $x_{b,s}$ is deep and $m_b=\ell$ otherwise, and $\mathrm{par}_s(M)=M$ for even $s$ and $\mathrm{par}_s(M)=\operatorname{adj}(M)^\T$ for odd $s$. Put
\[
\mathbb{S}(\psi)=\bigotimes_{s\in\Z/N\Z}\Sym^n\bigl(\Lambda_s(\psi)\bigr).
\]
For $g\in\GL_k(W)$ the \emph{Frobenius factors in the frame $g$} are
\[
\psi^g_s(d)=\iota_s(g)\Bigl(\iota_{s-d}(g^{-1})\,Y_{s-d}\,\iota_{s-d}(g)\Bigr)^{(P^d)}\iota_s(g^{-1}),
\]
where $M^{(P^d)}$ raises each entry to the power $P^d$. For $g=1$ they are the entrywise powers $Y_{s-d}^{(P^d)}$.

\begin{lemma}\label{a:lem:frame-factor}
$\psi^g_s(d)\equiv Y_{s-d}^{(P^d)}$ modulo $p\,\cO[Y]$, entry by entry.
\end{lemma}

\begin{proof}
Modulo $p$, raising to the power $P^d$ is a ring endomorphism $\phi$ of $\cO[Y]/p$, and by Lemma~\ref{a:lem:frobenius}(i) it carries $\iota_{s-d}$ to $\iota_s$. Hence modulo $p$ the middle factor is $\iota_s(g^{-1})\phi(Y_{s-d})\iota_s(g)$, and the outer conjugation cancels it.
\end{proof}

For linear forms $l=(l_j)_j$, one on $\cO[Y_j]$ for each copy, let $l^{\otimes}$ be the linear form on $\cO[Y]$ with $l^\otimes(\prod_jY_j^{\nu_j})=\prod_jl_j(Y_j^{\nu_j})$, and put $\mathbb{C}(l)=l^\otimes\bigl(\mathbb{S}(\psi^1)\bigr)$, applied entry by entry. At $Y_j=1$ every factor $\psi^1_s(d)$ is the identity, so $\mathbb{C}(z\ev_1,\dots,z\ev_1)=z^N\cdot1$, where $\ev_1$ evaluates at the identity matrix.

\begin{lemma}[Frame change]\label{a:lem:frame-change}
Let $g\in L_r$, and let $l^g_j=l_j\circ\operatorname{conj}_g$ with $\operatorname{conj}_g$ taken through $\iota_j$. Then $\rho(g)\,\mathbb{C}(l^g)=l^\otimes\bigl(\mathbb{S}(\psi^g)\bigr)\rho(g)$.
\end{lemma}

\begin{proof}
Applying $\operatorname{conj}_g$ in every copy turns $\psi^1_s(d)$ into $\iota_s(g^{-1})\psi^g_s(d)\iota_s(g)$, so the products telescope. Since $g\in L_r$, $\iota_s(g^{\pm1})$ is block diagonal for the cut at $r$, and the deep rows of a letter form one block. Hence the rows of length $\ell$ and $\ell+1$ are conjugated separately, and $\Lambda_s$ of the conjugated factors is $g_s^{-1}\Lambda_s(\psi^g)g_s$, for odd $s$ because $\operatorname{adj}(AMB)^\T=A^{-\T}\operatorname{adj}(M)^\T B^{-\T}$ when $\det A\det B=1$. Taking $\bigotimes_{s\in\Z/N\Z}\Sym^n$ gives $\rho(g)^{-1}\mathbb{S}(\psi^g)\rho(g)$, and constant matrices commute with $l^\otimes$.
\end{proof}

 For $l$, a copy $j$, $g\in\GL_k(W)$ and $h\in\cO^\Ex$, let $\mathbb{F}_{l,j,g}(h)\in\cO[Y_j]^\Ex$ be obtained from $\mathbb{S}(\psi^g)\rho(g)h$ by applying $l_i$ in every copy $i\neq j$. If every $l_i$ is $L_r$-invariant, Lemma~\ref{a:lem:frame-change} gives
\begin{equation}\label{a:eq:contract}
\bigl(\rho(g)\mathbb{C}(l)h\bigr)_\beta=l_j\bigl(\mathbb{F}_{l,j,g}(h)_\beta\bigr),\qquad \operatorname{conj}_g\bigl(\mathbb{F}_{l,j,1}(h)_\gamma\bigr)=\sum_\beta\rho(g^{-1})_{\gamma\beta}\,\mathbb{F}_{l,j,g}(h)_\beta
\end{equation}
for $g\in L_r$. In the first identity every $l_i$, including $l_j$, must be invariant. For the second identity one leaves the $j$th copy unapplied in the frame-change identity, and applies the coefficient forms there after conjugation; invariance is required only in the other copies.  Every monomial of every entry of $\mathbb{S}(\psi^1)$ has degree at most $Nnk(\ell+1)P^\ell$ in each copy, since each factor has degree at most $P^\ell$ in one copy, each product has at most $\ell+1$ factors, a cofactor multiplies $k-1$ rows and a symmetric power multiplies $n$ of them.

\subsubsection{Weight and defect}\label{a:sec:weight-defect}

For a copy $i$ give the entry $Y_{j,b,c}$ the weight $\mathrm{ew}_i(j,b,c)=\varrho_b/P^\ell$ if $j=i$, and $\mathrm{ew}_i(j,b,c)=P^{e}(\varrho_b-\varrho_c)/(qP^\ell)$ otherwise, where $e\in\{0,\dots,N-1\}$ represents $j-i$. The \emph{copy weight} $\mathrm{cw}_i(\nu)$ of a monomial $Y^\nu$ is the sum of these weights over its variables.

\begin{proposition}\label{a:prop:weight-defect}
Assume $Nnk(\ell+2)\le P^\ell$ and $\ell\le N$. Let $g\in\GL_k(W)$, $\beta,\gamma\in\Ex$, and let $Y^\nu$ have a coefficient in $\mathbb{S}(\psi^g)_{\beta\gamma}$ that $w^c$ does not divide. Then $|\dfc^{a,r}_{i+\ell}(\beta)-\mathrm{cw}_i(\nu)|\le c_*$.
\end{proposition}

\begin{proof}
Fix $\varepsilon\in\{\pm\frac12\}$ and let $G$ be the $w$-adic Gauss filtration on $\cO[Y]$ with the weights $\varepsilon\,\mathrm{ew}_i$, so that $|\varepsilon\,\mathrm{ew}_i|\le1/P^\ell$. Put $u=1/(2P^\ell)$ and define potentials $\pi_s(d)(b)=\varepsilon\varrho_bP^{d+e}/(qP^\ell)$, where $e\in\{0,\dots,N-1\}$ represents $s-d-i$. They satisfy $\sum_b\pi_s(d)(b)=0$ and $|\pi_s(0)(b)|\le u$.

Write $G_t$ for the polynomials of Gauss level at least $t$. Thus $F\in G_t$ means
\[
 v_w([Y^\nu]F)+\varepsilon\,\mathrm{cw}_i(\nu)\ge t
 \qquad\text{for every monomial }Y^\nu,
\]
with $v_w(w)=1$. In particular $G_tG_{t'}\subseteq G_{t+t'}$. For $0\le d\le\ell$ put $j=s-d$ and $t_{bc}=P^d\varepsilon\,\mathrm{ew}_i(j,b,c)$. Lemma~\ref{a:lem:frame-factor} gives
\[
 (\psi_s^g(d))_{bc}=Y_{j,b,c}^{P^d}+pF_{bc},
 \qquad \deg F_{bc}\le P^d.
\]
The first term has level $t_{bc}$. All variables have Gauss weight at least $-1/P^d$, so $pF_{bc}\in G_1\subseteq G_{t_{bc}}$. Write $e$ for the representative of $s-d-i$. For $e>0$, the potential at $d+1$ uses $e-1$; for $e=0$ it uses $N-1$. Consequently
\begin{align*}
 \pi_s(d+1)(b)-\pi_s(d)(c)
 &=\frac{\varepsilon P^{d+e}}{qP^\ell}(\varrho_b-\varrho_c)
 &&(e>0),\\
 &=\frac{\varepsilon P^d\varrho_b}{P^\ell}-\pi_s(d)(c)
 &&(e=0).
\end{align*}
In the second case $|\pi_s(d)(c)|\le u$ since $d\le N$. In either case
\[
 (\psi_s^g(d))_{bc}\in G_{\pi_s(d+1)(b)-\pi_s(d)(c)-u}.
\]
For $M_m:=\psi_s^g(m-1)\cdots\psi_s^g(0)$ the induction starts with $M_0=I_k$ and $|(\pi_s(0))(b)|\le u$. If $(M_m)_{ac}\in G_{\pi_s(m)(a)-(m+1)u}$ for every $a,c\in\{0,\ldots,k-1\}$, then each summand in
\[
 (M_{m+1})_{bc}=\sum_{a=0}^{k-1}(\psi_s^g(m))_{ba}(M_m)_{ac}
\]
belongs to $G_{\pi_s(m+1)(b)-(m+2)u}$. This proves the row bound up to $m=\ell+1$.

For odd $s$, put $J_b=\{0,\ldots,k-1\}\setminus\{b\}$. Every cofactor term of row $b$ is a product $\prod_{a\in J_b}(M_m)_{a,\theta(a)}$, with $\theta$ a bijection to the columns other than the deleted column. Its level is at least
\[
 \sum_{a\in J_b}\pi_s(m)(a)-(k-1)(m+1)u
 =-\pi_s(m)(b)-(k-1)(m+1)u.
\]
For even $s$ use the row bound directly. With $\delta(b,s)$ the deep indicator and $m_b=\ell+\delta(b,s)$, the row of $\Lambda_s(\psi^g)$ has level at least
\[
 x(b,s)-k(\ell+2)u,\qquad x(b,s)=(-1)^s\pi_s(m_b)(b).
\]
To compare with the defect weights, let $e'$ represent $s-(i+\ell)$ modulo $N$. If $x_{b,s}=X_s$, then $\delta(b,s)=0$ and $(-1)^s\varrho_b=-1$. If $x_{b,s}=Y_s$, then $\delta(b,s)=1$ and $(-1)^s\varrho_b=1$. For the remaining variables $\varrho_b=0$. The representative of $e'-1$ is $e'-1$ for $e'>0$ and $N-1$ for $e'=0$. Therefore
\[
 x(b,s)=\begin{cases}
 -\varepsilon P^{e'}/q&x_{b,s}=X_s,\\
 \varepsilon P^{e'}/q&x_{b,s}=Y_s,\ e'>0,\\
 \varepsilon&x_{b,s}=Y_s,\ e'=0,\\
 0&\text{otherwise},
 \end{cases}
 \qquad =\varepsilon(1-1/q)\omega_{i+\ell}(x_{b,s}).
\]
In the symmetric power of degree $n$, each summand of the coefficient at a row exponent $\beta(\cdot,s)$ is a product with $\beta(b,s)$ factors from row $b$. Thus the Gauss level of the entry of the tensor product in row $\beta$ is at least
\begin{align*}
 \sum_{s\in\Z/N\Z}\sum_{b=0}^{k-1}\beta(b,s)
      \bigl(x(b,s)-k(\ell+2)u\bigr)
 &=\varepsilon E-L,\\
 E&:=(1-1/q)\dfc_{i+\ell}^{a,r}(\beta),\qquad
 L:=Nnk(\ell+2)u\le\tfrac12.
\end{align*}
Here the coefficients in the symmetric-power expansion are integers, hence have nonnegative $w$-valuation. For the monomial in the statement we obtain
\begin{align*}
 v_w([Y^\nu]\mathbb S(\psi^g)_{\beta\gamma})
 &\ge \left\lceil\varepsilon(E-\mathrm{cw}_i(\nu))-L\right\rceil_+,\\
 \varepsilon(E-\mathrm{cw}_i(\nu))&\le c+\tfrac12
 \qquad(\varepsilon\in\{-\tfrac12,\tfrac12\}),\\
 |E-\mathrm{cw}_i(\nu)|&\le2c+1,\\
 |\dfc_{i+\ell}^{a,r}(\beta)-\mathrm{cw}_i(\nu)|
 &\le |\dfc_{i+\ell}^{a,r}(\beta)|/q+2c+1\\
 &\le2c+2\le3kc=c_*.
\end{align*}
The last two inequalities use $|\dfc_{i+\ell}^{a,r}(\beta)|\le2n\le q$ and the size hypotheses.
\end{proof}

\begin{corollary}\label{a:cor:bad-defect}
Under the hypotheses of Proposition~\ref{a:prop:weight-defect}, let every $l_i$ with $i\neq j$ be $L_r$-invariant, let $g\in L_r$ and let the coefficient of $Y_j^\alpha$ in $\mathbb{F}_{l,j,g}(h)_\beta$ not be divisible by $w^c$. Call $\alpha$ bad if its row weight exceeds $2c_*P^\ell$. If $\dfc_{j+\ell}^{a,r}(\beta)>3c_*$ then $\alpha$ is bad, and if $\alpha$ is bad then $\dfc_{j+\ell}^{a,r}(\beta)>c_*$.
\end{corollary}

\begin{proof}
Some monomial $Y^\nu$ with $\nu_j=\alpha$ has a coefficient in some $\mathbb{S}(\psi^g)_{\beta\gamma}$ that $w^c$ does not divide, with $l_i(Y_i^{\nu_i})\neq0$ for every $i\neq j$. By Lemma~\ref{a:lem:balanced}, row and column weights agree in every copy $i\neq j$, so $\mathrm{cw}_j(\nu)$ is the row weight of $\alpha$ divided by $P^\ell$, and Proposition~\ref{a:prop:weight-defect} gives both claims.
\end{proof}

\subsubsection{The averaging map}\label{a:sec:av}

\begin{theorem}[Averaging map]\label{a:thm:average}
Assume Hypothesis~\ref{a:hyp:large}. There is a matrix $\Av$ on $\cO^\Ex$ such that $\Av h\in\mathcal{D}_\cO(w^c\cO,3c_*)$ for every $h$, and such that
\[
\langle\Av h,h'\rangle\equiv p^{Nc_0}\langle h,h'\rangle\pmod{w^c}
\]
for every $h\in\cO^\Ex$ and every $h'\in\mathcal{M}_r$.
\end{theorem}

\begin{proof}
By Lemma~\ref{a:lem:numerics}(iv), $Nnk(\ell+2)\le P^\ell$, and $D=Nnk(\ell+2)P^\ell$ satisfies $D+k<q=p^{fN}$. For each copy $j$ let $I_j$ be the form of Proposition~\ref{a:prop:average} for $\iota=\iota_j$, $\tau=\tau_r$, the threshold $t_0=2c_*P^\ell$, the degree $D$ and $F=fN$, so that $p^{k^2F}=p^{c_0}$. For a set $\mathcal J$ of copies let $l^{\mathcal J}_j=I_j$ for $j\in\mathcal J$ and $l^{\mathcal J}_j=p^{c_0}\ev_1$ otherwise, and put $\Av_{\mathcal J}=\mathbb{C}(l^{\mathcal J})$. All these forms are $L_r$-invariant. Then $\Av_\emptyset=p^{Nc_0}\cdot1$, and we put $\Av=\Av_{\Z/N\Z}$.

Let $g\in L_r$ and suppose $\dfc^{a,r}_i(\beta)>3c_*$ for a letter $i\in\Z/N\Z$. Put $j=i-\ell$ and $l=l^{\Z/N\Z}$. Expand the polynomial in \eqref{a:eq:contract} as
\[
 \mathbb F_{l,j,g}(h)_\beta=\sum_\alpha a_\alpha Y_j^\alpha,
\]
where $\alpha$ ranges over the exponents of degree at most $D$ in the entries of $Y_j$. Let $\mathcal B$ be the subset of bad exponents. Corollary~\ref{a:cor:bad-defect} gives $a_\alpha\in w^c\cO$ for $\alpha\notin\mathcal B$, while $I_j(Y_j^\alpha)=0$ for $\alpha\in\mathcal B$. Hence
\begin{align*}
 (\rho(g)\Av h)_\beta
 &=\sum_{\alpha\in\mathcal B}a_\alpha I_j(Y_j^\alpha)
   +\sum_{\alpha\notin\mathcal B}a_\alpha I_j(Y_j^\alpha)\\
 &\in w^c\cO.
\end{align*}
This gives the required defect conditions at every letter.

For the pairing, fix $\mathcal J\subseteq\Z/N\Z$, $j\notin\mathcal J$, and $h'\in\mathcal M_r$. Put $l=l^{\mathcal J}$ and
\[
 \psi:=\sum_{\beta\in\Ex}b_\beta h'_\beta\,\mathbb F_{l,j,1}(h)_\beta\in\cO[Y_j].
\]
Its degree is at most $D$. Using \eqref{a:eq:contract} at the identity gives
\begin{align*}
 \langle\Av_{\mathcal J\cup\{j\}}h,h'\rangle
   -\langle\Av_{\mathcal J}h,h'\rangle
 &=\sum_{\beta\in\Ex}b_\beta h'_\beta
 (I_j-p^{c_0}\ev_1)(\mathbb F_{l,j,1}(h)_\beta)\\
 &=I_j(\psi)-p^{c_0}\psi(1).
\end{align*}
For $a\in L_r$ and $\alpha\in\mathcal B$, the conjugation formula in \eqref{a:eq:contract} yields
\begin{align*}
 [Y_j^\alpha]\operatorname{conj}_a\psi
 &=\sum_{\beta'\in\Ex}\sum_{\beta\in\Ex}b_\beta h'_\beta
     \rho(a^{-1})_{\beta\beta'}[Y_j^\alpha]\mathbb F_{l,j,a}(h)_{\beta'}\\
 &=\sum_{\beta'\in\Ex}\langle\rho(a^{-1})e_{\beta'},h'\rangle
      [Y_j^\alpha]\mathbb F_{l,j,a}(h)_{\beta'}.
\end{align*}
If the last coefficient is not in $w^c\cO$, Corollary~\ref{a:cor:bad-defect} gives $\dfc_{j+\ell}^{a,r}(\beta')>c_*$; Corollary~\ref{a:cor:halfway-defect} then puts the pairing factor in $w^c\cO$. In both cases the product belongs to $w^c\cO$. Proposition~\ref{a:prop:average}(iii) now gives $I_j(\psi)-p^{c_0}\psi(1)\in w^c\cO$. Enumerate the copies by $j_1,\ldots,j_N$ and let $\mathcal J_t=\{j_1,\ldots,j_t\}$, including $\mathcal J_0=\emptyset$. Summing the one-step congruences gives
\[
 \langle\Av h,h'\rangle-p^{Nc_0}\langle h,h'\rangle
 =\sum_{t=1}^{N}\langle(\Av_{\mathcal J_t}-\Av_{\mathcal J_{t-1}})h,h'\rangle
 \in w^c\cO.
\]
\end{proof}

\subsection{Proof of the elementary divisor theorem}\label{a:sec:proof}

Throughout this subsection Hypothesis~\ref{a:hyp:large} holds, $a=r-1$, and the defect conditions refer to the root $(a,r)$. Put
\[
C=\mathcal{D}_\cO\bigl(w^c\cO,3c_*\bigr)\subseteq\cO^\Ex,\qquad S=\mathcal{D}_\kappa(0,3c_*)\subseteq\kappa^\Ex,
\]
and let $\Av$ be the matrix of Theorem~\ref{a:thm:average}.

\begin{lemma}[Edge conditions]\label{a:lem:edge-conditions}
\begin{enumerate}[label=(\roman*)]
\item $\mathcal{M}_r\subseteq C$, $w^c\cO^\Ex\subseteq C$ and $\Av\cO^\Ex\subseteq C$.
\item $\langle\Av h,h'\rangle\equiv p^{Nc_0}\langle h,h'\rangle$ modulo $w^c$ for $h\in\cO^\Ex$ and $h'\in\mathcal{M}_r$.
\item If $w^{c-1}h\in C$, then $\bar h\in S$.
\item $[\GL_k(W):P_r]\cdot\dim_\kappa S\le(1+\theta)|\Ex|$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first inclusion of~(i) is Corollary~\ref{a:cor:halfway-defect}, the second is clear, and the third and~(ii) are Theorem~\ref{a:thm:average}. For~(iii), if $w^c$ divides $w^{c-1}(\rho(g)h)_\beta$ then $(\rho(g)h)_\beta\in w\cO\subseteq\mm_\cO$. For~(iv), apply Theorem~\ref{a:thm:defect-dim} to the cycle pushed to $\kappa$ with $t=c_*$, which satisfies $t\ge2(k+1)$ since $c\ge10$, and with $8Nkc_*P^{2r}\le\theta n$ from Lemma~\ref{a:lem:numerics}(iii).
\end{proof}

\begin{lemma}[Elementary divisors modulo a summand]\label{a:lem:mod-summand}
Let $Q$ have a left inverse $R$ and let $B$ have the same shape as $Q$. There are an invertible matrix $U$ and a vector $t$ such that $RU_j=0$ for every column $U_j$ with $t_j\neq0$, and $Q\cO+B\cO=Q\cO+\operatorname{span}\{t_jU_j\}$, where $Q\cO$ denotes the image.
\end{lemma}

\begin{proof}
Take a Smith form $(B-QRB)R=U\operatorname{diag}(t)V$. Then $B=Q(RB)+U\operatorname{diag}(t)VQ$, which gives one inclusion, and $t_jU_j=(B-QRB)RV^{-1}e_j$ lies in $B\cO+Q\cO$. Moreover $RU\operatorname{diag}(t)=R(B-QRB)RV^{-1}=0$.
\end{proof}

\begin{lemma}[Nakayama with a near inverse]\label{a:lem:near-nakayama}
Let $Y$ and $E$ be finite sets. Let $Q$ be a matrix with rows indexed by $Y\times\Ex$ and columns by $E$, with a left inverse $R$. Let $A$ and $B$ be matrices with $AB\equiv a\cdot1$ modulo $u$ entry by entry, where $w\in\mm_\cO$ and $aw\mid u$. Suppose that every column of $Q$ and of $B$ has all its blocks $(\cdot)_{(y,\beta)}$, $y\in Y$, in a submodule $C\subseteq\cO^\Ex$, and that $uh\in C$ implies $\bar h\in S$ for a subspace $S\subseteq\kappa^\Ex$. Then there is a finite set $s\subseteq\cO^E$ with $|E|+|s|\le|Y|\dim S$ and $a\cO^E\subseteq AQ\cO^E+\operatorname{span}(s)$.
\end{lemma}

\begin{proof}
Take $U$ and $t$ from Lemma~\ref{a:lem:mod-summand} and let $\mathcal{J}$ be the set of $j$ with $t_j\neq0$ and $t_j\mid u$. For $j\notin\mathcal{J}$, either $t_j=0$ or $u\mid t_j$. For $j\in\mathcal{J}$ the vector $t_jU_j$ lies in $Q\cO+B\cO$, so $uU_j$ has its blocks in $C$, and the blocks of $\bar U_j$ lie in $S$. The same holds for the columns of $Q$. The columns of $Q$ and the $U_j$ with $j\in\mathcal{J}$ have the dual rows of $R$ and of $U^{-1}-U^{-1}QR$, since $RU_j=0$ for $j\in\mathcal{J}$. Lemma~\ref{a:lem:dual-rows} gives $|E|+|\mathcal{J}|\le|Y|\dim S$. Let $s=\{AU_j:j\in\mathcal{J}\}$ and $G=AQ\cO^E+\operatorname{span}(s)$. Then $A(Q\cO+B\cO)\subseteq G+u\cO^E$. For $\eta\in\cO^E$, $a\eta=AB\eta-(AB-a)\eta\in G+u\cO^E$, and Lemma~\ref{a:lem:nakayama} gives $a\cO^E\subseteq G$.
\end{proof}

\begin{lemma}\label{a:lem:colength-product}
Let $d',M,d$ be square matrices over $\cO$ indexed by a finite set $E$,
let $s\subseteq\cO^E$ be finite, and let $a,z\in\cO$. If
$a\cO^E\subseteq M\cO^E+\operatorname{span}(s)$, then
\[
 [\cO^E:d'^\T Md\,\cO^E+z\cO^E]
       \mid\det d'\,a^{|E|}\det d\,z^{|s|}.
\]
\end{lemma}
\begin{proof}
Put $U=\cO^E$ and $L_0=MU$. The determinant, inclusion and
composition rules of Lemma~\ref{a:lem:colength-calculus}(i), (ii), (iv)
give $[U:L_0+\operatorname{span}(s)]\mid a^{|E|}$.
Part~(v), followed by composition, gives
$[U:L_0+zU]\mid a^{|E|}z^{|s|}$.
Applying parts~(iii) and~(iv) to $M$ and $d$ gives
$[L_0+zU:MdU+zU]\mid\det d$, and hence
$[U:MdU+zU]\mid a^{|E|}\det d\,z^{|s|}$.

Finally $[U:d'^\T U+zU]\mid\det d'$.
Apply part~(iii) to $d'^\T$ and the preceding bound, and compose.
Since $d'^\T zU\subseteq zU$, the resulting target is
$d'^\T MdU+zU$, as required. The cited rules also cover
$a=0$, $z=0$ and $E=\varnothing$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{a:thm:ED}]
Let $V=H\times X$, $\tilde E=H\times\mathrm{Ed}$ and $E=V\times\Ex$, with the maps $\operatorname{src},g$ and $\operatorname{src}',g'$ of Section~\ref{a:sec:factorization}, which satisfy~\eqref{a:eq:every-edge}, and let $\Res$ and $\Res'$ be the restrictions. Fix the weights $b,b'$ of Lemma~\ref{a:lem:edge-pairing}, which exist since $n<q$. Proposition~\ref{a:prop:origin-colength} gives $Q,R,d$ for $\Res$ and $Q',R',d'$ for $\Res'$, with $\det d$ and $\det d'$ dividing $w^{|V|D}$, $D=\lfloor\widehat c_{\mathrm{div}}|\Ex|\rfloor$. By Lemma~\ref{a:lem:edge-dvd}, the columns of $Q$ and $Q'$ have all their values in $\mathcal{M}_r\subseteq C$.

Let $A=\Add_{Q'}$ and $B=\Inv_{R',\Av}$. By the computation of Lemma~\ref{a:lem:near-inverse-one}, the entry $(i,j)$ of $AB$ is $\sum_x\langle\Av\,b'R'_j(x),Q'_i(x)\rangle$, and by Lemma~\ref{a:lem:edge-conditions}(ii) it is congruent modulo $w^c$ to $p^{Nc_0}$ times the entry $(i,j)$ of $\Add_{Q'}\Inv_{R',1}=p^{Nc_0}\cdot1$. So $AB\equiv p^{2Nc_0}\cdot1$ modulo $w^c$, hence modulo $u=w^{c-1}$, and $a=p^{2Nc_0}=w^{4Nc_0}$ satisfies $aw\mid u$ by Lemma~\ref{a:lem:numerics}(v). The blocks of the columns of $B$ lie in $\Av\cO^\Ex\subseteq C$. Lemma~\ref{a:lem:near-nakayama} with $Y=\tilde E$, together with Lemma~\ref{a:lem:edge-conditions}(iii) and~(iv) and $|\tilde E|=|V|[\GL_k(W):P_r]$, gives $s$ with
\[
|s|\le|V|[\GL_k(W):P_r]\dim S-|E|\le\theta|V||\Ex|,\qquad p^{2Nc_0}\cO^E\subseteq\Add_{Q'}Q\,\cO^E+\operatorname{span}(s).
\]
Since $\Add_{Q'd'}=d'^\T\Add_{Q'}$, we have $\Add_{\Res'}\Res=d'^\T(\Add_{Q'}Q)d$. The relation $w^2=p$ gives $\det d'\det d\mid p^{|V|D}$. Lemma~\ref{a:lem:colength-product} with
$a=p^{2Nc_0}$ and $z=p^m$ therefore gives
\[
 \bigl[\cO^E:\Add_{\Res'}\Res\,\cO^E+p^m\cO^E\bigr]\mid p^l,
 \qquad l=|V|D+2Nc_0|E|+m|s|.
\]
This is a nonnegative integer. The bounds
$D\le\cdiv|\Ex|$ from Proposition~\ref{a:prop:deep-sum},
$Nc_0\le\cdiv$ from Lemma~\ref{a:lem:numerics}(ii), and
$|s|\le\theta|E|$ yield
\[
 l\le(3\cdiv+\theta m)|V||\Ex|
        =(3\cdiv+\theta m)|X||I|.
\]

Finally identify $\cO^E$ with $\cO^{X\times I}$ and put $\pi=f$. Since $y\circ f=f\circ\mathcal{A}$, the endomorphism $y$ keeps $L=f(\cO^{X\times I})$, and by Lemma~\ref{a:lem:factorization}, $y(L)\supseteq f(\mathcal{A}(1_H\otimes\operatorname{diag}(b))\cO^E)=\pi(\Add_{\Res'}\Res\,\cO^E)$. Lemma~\ref{a:lem:colength-calculus}(iii) with $f=\pi$ gives $[L:\pi(\Add_{\Res'}\Res\,\cO^E)+p^mL]\mid p^l$, and~(i) and~(ii) give $[L:y(L)+p^mL]\mid p^l$.
\end{proof}

\endgroup

\subsection{The exceptional primes}
At an exceptional prime put $o=\operatorname{ord}_{q_1}(-p)$ and $N_c=o/o_0$. The following computation identifies the residue cycle. The Frobenius of $E/\Q$ at $p$ is $c g_{-p}$, where $c$ is complex conjugation. The lifting-the-exponent identity at two, using $p\not\equiv\pm1\pmod m$ and $2^s=m^{22}$, gives $m\mid o$. Indeed if $o$ is even, $v_2((-p)^o-1)=v_2(p-1)+v_2(p+1)+v_2(o)-1$; the two valuations of $p\pm1$ are each less than $\log_2 m$, so $v_2(o)\ge s+4-2\log_2 m+1\ge\log_2 m$. An odd order cannot give the required $2^{s+4}$ divisibility. In particular $N_c$ is even, the residue degree is $o$, and the decomposition group does not contain $c$. If a top induces a prime $\mathfrak l$, the sequence $g_{-p}^{o_0j}\tau$ for $0\le j<N_c$ consists of precisely the tops above $\mathfrak l$ and its conjugate. Even $j$ induce $\mathfrak l$, odd $j$ its conjugate. Composing the odd embeddings with $c$ gives successive residue maps related by the $p^{o_0}$-power Frobenius. This proves the cycle description and gives $A_{\mathfrak l}=aN_c/2$ for the sum of top weights inducing $\mathfrak l$.

Choose one prime from each conjugate pair of primes induced by the tops, and call the set $\Lambda$. For each $\mathfrak l\in\Lambda$ let $T^{(k)}_{r_p}$ be the unnormalized edge Hecke operator of the coset $\operatorname{diag}(p I_{r_p}, I_{k-r_p})$ and put
\[
 Y=\prod_{\mathfrak l\in\Lambda}p^{A_{\mathfrak l}}T^{(k)}_{r_p}.
\]

\subsubsection{The source Hecke operator in edge coordinates}\label{sec:source-edge-identification}

Fix $\mathfrak l\in\Lambda$. Write $W_{\mathfrak l}=\mathcal O_{E,\mathfrak l}$, $K_{\mathfrak l}=\operatorname{GL}_k(\mathcal O_{E_{\mathfrak l}})$ and $d_r=\operatorname{diag}(pI_{r_p},I_{k-r_p})$. The valuation ring $W_{\mathfrak l}$ has residue field of order $p^o$. Use the standard definite Hermitian form on $E^k$ and the source level $K_X$, with its two principal congruence conditions at distinct residue characteristics. By Lemma~\ref{lem:free-level}, every class has trivial stabilizer. At $p$, the level is maximal. Choose representatives $g_x$ of the classes in
\[
 \mathcal X:=U_k(E^+)\backslash U_k(\mathbb A_{E^+,f})/K_X
\]
that are integral above $p$. Such representatives exist by weak approximation: the map $A\mapsto(1-A)(1+A)^{-1}$, for skew-Hermitian matrices $A$, gives an open dense rational chart of the unitary group. Approximate the inverse of each prescribed local component in this chart and use openness of the maximal compact subgroup. Right multiplication by $K_X$ then permits the choice $g_{x,w}=1$ at every place above $p$.

For the one-row weights at the tops in $A$ the representation at $\tau$ has matrix $\operatorname{Sym}^a(A_\tau(\gamma)^{\mathsf T})^{\mathsf T}$ in the divided-power basis, where $A_\tau(\gamma)=(\iota\circ\tau)(\bar\gamma)$. This is the one-row instance of the polynomial covariance in Section~\ref{sec:hermitian-lattices}. Evaluation at $g_x$ identifies $M_\iota$ with $\mathcal O_\iota^{\mathcal X\times I_X}$, where $I_X$ indexes the full tensor product of the source Weyl bases. Indeed, for a prescribed family $F_x$ of values the formula
\[
 \varphi(\gamma g_x u)=R((\tau(\bar\gamma))_{\tau\in\Phi})\varphi(g_x)\chi_X(u),\qquad
 \iota(\varphi(g_x))=F_x
\]
defines a form: trivial stabilizers ensure independence of the decomposition, and the inverse transport in \eqref{eq:transported-value} cancels the rational factor. The character $\chi_X$ takes unit values at the integral points. In particular $|\mathcal X||I_X|=d_X$. We use the actual one-row weights with zero determinant exponent on this source.

\begin{lemma}\label{lem:source-edges}
In these coordinates, $p^{A_{\mathfrak l}}T_{r_p}^{(k)}$ is the edge operator of \eqref{a:eq:edge-hecke} for $(N,f,n,r)=(N_c,o_0,a,r_p)$.
\end{lemma}
\begin{proof}
Let $P_{r_p}$ be the subgroup of $\operatorname{GL}_k(W_{\mathfrak l})$ whose upper-right $r_p\times(k-r_p)$ block vanishes modulo $p$. For $B\in K_{\mathfrak l}$ the entries of $d_r^{-1}Bd_r$ are $B_{ij}(d_r)_{jj}/(d_r)_{ii}$. Therefore
\[
 K_{\mathfrak l}d_rK_{\mathfrak l}/K_{\mathfrak l}
 \;\longleftrightarrow\;\operatorname{GL}_k(W_{\mathfrak l})/P_{r_p},
 \qquad \beta d_rK_{\mathfrak l}\longleftrightarrow\beta P_{r_p}.
\]
Use representatives $\beta\in\operatorname{GL}_k(W_{\mathfrak l})$, lifting the finite quotient. Let $s_\beta$ denote the unitary point with component $\beta d_r$ at $\mathfrak l$, inverse conjugate transpose at $\bar{\mathfrak l}$, and identity elsewhere. If $y$ is the class of $g_xs_\beta$, write
\[
 g_xs_\beta=\gamma g_y u,\qquad \gamma\in U_k(E^+),\quad u\in K_X.
\]
At $\mathfrak l$ set $g_{\rm o}:=\gamma^{-1}\beta d_r\in\operatorname{GL}_k(W_{\mathfrak l})$ and $g_{\rm t}:=\beta^{-1}$. Integrality follows from $g_{\rm o}=g_{y,\mathfrak l}u_{\mathfrak l}$; the entries are rational over $E$. Thus $\gamma^{-1}=g_{\rm o}d_r^{-1}g_{\rm t}$. At places above $p$ outside the conjugate pair both $\gamma$ and $\gamma^{-1}$ are integral.

Suppose two edges have common origin class $y$ and that $g_{\rm o}^{\mathsf T}(g'_{\rm o}{}^{\mathsf T})^{-1}\in P_{r_p}$. Set $h=g_{\rm o}^{-1}g'_{\rm o}$. Since $h^{-\mathsf T}\in P_{r_p}$, the lower-left block of $h$ is divisible by $p$; hence $d_r h d_r^{-1}$ and its inverse are integral. Consequently
\[
 \eta:=\gamma\gamma'^{-1}=\beta d_r h d_r^{-1}\beta'^{-1}\in K_{\mathfrak l},\qquad
 g_x^{-1}\eta g_{x'}=s_\beta u^{-1}u's_{\beta'}^{-1}\in K_X.
\]
The latter inclusion follows at the conjugate pair by unitarity and at the other places from $u^{-1}u'\in K_X$. We obtain $x=x'$ and then $\eta=1$ by triviality of the stabilizer. Thus $d_r^{-1}\beta^{-1}\beta'd_r=h\in\operatorname{GL}_k(W_{\mathfrak l})$, so $\beta P_{r_p}=\beta'P_{r_p}$. These are the required injective edge coordinates.

Index the tops in this pair by $\tau_s=g_{-p}^{o_0s}\tau_0$, $s\in\Z/N_c\Z$. The embeddings $\iota_s=\iota\circ\tau_s$ for even $s$ and $\iota_s=\iota\circ\tau_s\circ c_E$ for odd $s$ restrict to $W_{\mathfrak l}$. Reduction gives
\[
 \iota_{s+1}(z)\equiv\iota_s(z)^{p^{o_0}}\pmod{p\mathcal O_\iota}
 \qquad(z\in W_{\mathfrak l}),
\]
because $E_{\mathfrak l}/\Q_p$ is unramified and its Frobenius lifts the $p$-power map modulo $p$. The image of each letter belongs to the same unramified extension in $\C_p$, so the congruence holds modulo $p$, not only modulo the maximal ideal of $\mathcal O_\iota$. For even $s$, $\bar\gamma=\gamma^{-\mathsf T}$ gives
\[
 p A_{\tau_s}(\gamma)^{\mathsf T}=\iota_s(g_{\rm o})(p d_r^{-1})\iota_s(\beta^{-1});
\]
for odd $s$, it gives
\[
 A_{\tau_s}(\gamma)^{\mathsf T}=\iota_s(g_{\rm o}^{-\mathsf T})d_r\iota_s(\beta^{\mathsf T}).
\]
The middle diagonal matrices act by $p$ on the deep variables of the respective letters. Taking the degree-$a$ symmetric powers and transposing the tensor product, we obtain
\[
 p^{aN_c/2}\bigotimes_{s\in\Z/N_c\Z}\operatorname{Sym}^a(A_{\tau_s}(\gamma)^{\mathsf T})^{\mathsf T}
 =\big(\rho_{\rm cyc}(g_{\rm o})\Delta_{\rm cyc}^2\rho_{\rm cyc}(\beta^{-1})\big)^{\mathsf T},
\]
where $\rho_{\rm cyc}$ and $\Delta_{\rm cyc}$ denote the representation and depth diagonal of the elementary-divisor theorem. The remaining tensor factors act by invertible integral matrices, as does the level character. Finally
\[
 (T_{r_p}^{(k)}\varphi)(g_x)=\sum_{\beta P_{r_p}\in\operatorname{GL}_k(W_{\mathfrak l})/P_{r_p}}\varphi(g_xs_\beta)
 =\sum_{\beta P_{r_p}\in\operatorname{GL}_k(W_{\mathfrak l})/P_{r_p}}R((\tau(\bar\gamma))_{\tau\in\Phi})\varphi(g_y)\chi_X(u).
\]
Substituting the cycle matrices and using $A_{\mathfrak l}=aN_c/2$ gives exactly \eqref{a:eq:edge-hecke} on the evaluated family.
\end{proof}

Apply Theorem~\ref{a:thm:ED} with $P=p^{o_0}$, $q=P^{N_c}$ and $\theta=1/(m^2f)$. We verify Hypothesis~\ref{a:hyp:large} on this cycle. We have $N_c\ge2$ even, $P\ge13$, $0<r_p\le l_0$, $2r_p\le k$ and $0<\theta\le1$. Moreover $\log q=o\log p\ge m\log3$, whereas $4\log a=4(L+\log x)=o(m)$ by Lemma~\ref{lem:scale-bounds}. Hence $a^4\le q$. For the remaining bound use $p<x_1$, $o_0\le r_p\le l_0$, $N_c\le f$, $\log q\le f\log x_1$:
\begin{align*}
 \log(P^{3r_p})&\le3l_0^2 W=o(W^6),\\
 N_ck\log q/\theta&\le m^2 f^3 k W\le12x^{42}W.
\end{align*}
The last bound uses $m<2\sqrt{x}$, $f\le x^{12}$ and $k\le3x^5$. Since $\log(12x^{42}W)=O(\log x)$ and $L\ge W^6$, both $P^{3r_p}$ and $(N_ck\log q/\theta)^5$ are at most $\sqrt b$ for sufficiently large $x$. Their product is at most $b\le a$. All inequalities are uniform in the exceptional prime. The abstract large-degree hypothesis now holds at the specified parameters. Thus the colength exponent for each factor of $Y$ modulo $p^{j_p}$ is at most
\begin{equation}\label{eq:edge-application-bound}
 d_X\bigl(3N_ca(P^{-2r_p}+r_p^2/(kP))+\theta j_p\bigr).
\end{equation}

\subsection{Hecke transfer and the estimate on the marked image}\label{sec:marked-transfer}

\subsubsection*{The chosen upper datum}
We use the common integral seesaw of Theorem~\ref{hyp:seesaw},
with its prescribed finite cuts, CM period and integral vacuum.  This fixes
the upper maps before any local or archimedean estimate is made.  In
particular, on the arrow of ranks $n_j<n_{j+1}$ the derivative scale is
$\pi_Mj_*$, and its admissible translation denominator is
$\bar\pi_M$.  Let $\mathcal L_j$ denote the finite vacuum lattice
on the $j$th Hom space.  Put $q=\operatorname{Nm}Q_\vartheta$ and
$B=M^{fn_m^2}$.  The output of that construction is a finite coefficient
family $\Psi_\vartheta(t)$ and one scalar $c_{\rm ss}\ne0$, with
\[
 \Theta_\vartheta\mathcal P(c_{\rm ss}^{-1}\phi)
   =\operatorname{Res}_{Y_m}
      \operatorname{Upper}_{\vartheta,\mathcal G(\Psi_\vartheta)}\phi
       \quad(\phi\in X^{\rm ram}),
 \qquad
 \mathcal G(\Psi_\vartheta)=\sum_t\Psi_\vartheta(t)\mathcal G(t).
\]
Every supported tuple $t=(t_j)_{0\le j<m}$ vanishes away from $Mq$,
$\bar\pi_Mt_j$ is integral away from $q$, and
$\Psi_\vartheta(t)$ is integral away from $q$.  For the trivial twist,
$\sum_t|\sigma\Psi_1(t)|\le B^{3m}$ at every complex conjugate.
The tensor $\mathcal G(\Psi_\vartheta)$ is jointly invariant under the
original upper levels.  The terminal restriction is the original
integral branching map divided by
$c_N=\prod_{\tau\in\Phi}\tau(\bar\pi_N)^{b_\tau}$.

Here is its expansion into the individual stages needed below.  For
$0\le i<m/2$ and $w\mid\pi_N$, choose
$y_{i,w}\in(\mathcal O_E/w)^{n_{2i+1}}$.  Let $z_{2i}(y_i)$ have
last column $-y_{i,w}/N$ at $w$, and let $z_{2i+1}(y_i)$ have the
conjugate last row at $\bar w$; put the other entries and components
equal to zero.  Their representatives are the ones in the original
finite gluing.  Since $t_j$ vanishes above $N$, its support is disjoint
from that of $z_j$.  The two supports are unions of conjugate pairs, so
the cross term in the Heisenberg multiplication law vanishes.  Therefore
\[
 H(z_j)H(t_j)V_j=H(t_j+z_j)V_j,
 \qquad V_j=s^{n_jn_{j+1}}V_0,
\]
and multilinearity gives the identity of tensors
\[
 \mathcal G(\Psi_\vartheta)
  =\sum_t\sum_{y\in\mathcal Y_N}\Psi_\vartheta(t)
       \bigotimes_{j=0}^{m-1}H(t_j+z_j(y))V_j,
 \qquad
 \mathcal Y_N=\prod_{i=0}^{m/2-1}
       \prod_{w\mid\pi_N}(\mathcal O_E/w)^{n_{2i+1}}.
\]
Thus
$|\mathcal Y_N|=N^{f\sum_{i=0}^{m/2-1}n_{2i+1}}$.
Collecting equal translation tuples gives coefficients
$\Psi'_\vartheta(v)=\sum_{t+z(y)=v}\Psi_\vartheta(t)$.
They remain integral away from $q$, their translations satisfy
$\bar\pi_Mv_j\in\mathcal L_j$ away from $qN$, and
\[
 \sum_v|\sigma\Psi'_1(v)|
  \le B^{3m}N^{f\sum_{i=0}^{m/2-1}n_{2i+1}}.
\]
Joint invariance is preserved because the tensors on the two sides
are equal; individual pure tensors need not be invariant.  The weak
chain of these single-arrow data consequently gives exactly the same
restricted upper map, with exactly the same $c_{\rm ss}$.

\begin{proposition}[The actual local jet matrices]\label{hyp:local-jet-identification}
For the common datum just fixed and each allowed twist, the matrix of
every upper arrow in the integral Weyl coordinates is its Schur
differential matrix at scale $\pi_Mj_*$.  Its finite data are integral
combinations of the specified vacuum translates.  At $p\nmid MNq$
they have level one, integral source and target translations preserve
the standard data, and the charged or general derivative estimates
apply to the actual matrix.  At $p\mid M$ the translation level is
$\bar\pi_M$ and every stage has gauge at most one.  The final
restriction is integral away from $N$.  In particular, the data have
level one at two whenever two is an allowed coefficient prime.
\end{proposition}
\begin{proof}
Write $\kappa_\tau(h)$ for the column multiplicities.  From
$n_{j+1}=n_j+t_0+1$ and their definition,
\[
 \kappa_\tau(h)=0\quad(n_j<h<n_{j+1}),\qquad
 e_{j,\tau}=\frac{n_{j+1}}2-w_{j+1,\tau}
                  +\kappa_\tau(n_j),\qquad
 e_{j+1,\tau}=\frac{n_j}2-w_{j+1,\tau}.
\]
Both ranks are even.  These identities include the determinant
columns at the source rank.  If the rectangular Schur matrix in the
integral coordinates is
\[
 S_\kappa(Z)_{I',I}=\sum_\alpha s^\alpha_{I',I}Z^\alpha,
       \qquad s^\alpha_{I',I}\in\mathbb Z,
\]
the polynomial theta functional on the monomial $Z^\alpha$ is the
Taylor coefficient multiplied by $\alpha!$.  Consequently the actual
kernel at finite points $g,h$ and translation $v_j$ is
\[
 K_{j,\vartheta}(g,h;v_j)_{I',I}
  =\sum_\alpha s^\alpha_{I',I}\alpha!
       [Z^\alpha]J\bigl(\pi_Mj_*,
          \omega_{j,\vartheta,f}(g,h)H(v_j)V_j\bigr).
\]
This is also the literal jet-coordinate identity in the common
seesaw construction of Theorem~\ref{hyp:seesaw}.  It uses its marked CM period and
chosen root in $j_*$ and its normalized vacuum $V_j$; there is no
new proportionality factor.  The rational Gram matrix is inserted
when taking an inner product, not when a differential matrix acts
on the value coordinates.

For completeness, the covariance includes the full determinant
factors.  For a source matrix $A$, the Cauchy--Binet identity in these
coordinates is
\[
 S_\kappa(ZA)=
  \left(\prod_{\tau\in\Phi}\det(A_\tau)^{\kappa_\tau(n_j)}\right)
       S_\kappa(Z)S_\kappa(A),
\]
and the corresponding left identity is
$S_\kappa(BZ)=S_\kappa(B)S_\kappa(Z)$.
The full pair action is
$a_j(\det h)b_j(\det g)^{-1}\omega_0(g,h)$, with
$a_j=(\nu_{j+1}\vartheta^{j+1})\upsilon_1^{n_j/2}$ and
$b_j=(\nu_{j+1}\vartheta^{j+1})\upsilon_1^{n_{j+1}/2}$.
Combining the two Schur identities with the three weight identities
above gives, for rational $\gamma,\eta$,
\[
 J_j(\omega_{j,\vartheta,f}(\gamma,\eta)F)\rho_j(\gamma)
      =\rho_{j+1}(\eta)J_j(F).
\]
Indeed the source determinant exponent is
$n_{j+1}/2-w_{j+1,\tau}+\kappa_\tau(n_j)=e_{j,\tau}$,
and the target exponent is $n_j/2-w_{j+1,\tau}=e_{j+1,\tau}$.
The rational invariance of the common theta functional gives this
identity before the finite class integral is taken.  Thus its
covariance is on the actual Weyl modules, including their determinant
powers.

At an embedding above $p\nmid Nq$ every opened translation belongs
to the standard module of level $\bar\pi_M$.  If also $p\nmid M$,
$\bar\pi_M$ is a local unit, so it belongs to the level-one module.
Lemma~\ref{nat:lem:standard-stability} shows that integral invertible
source and target actions preserve that module; its finite signed
vacuum expansion has coefficients integral at the given embedding.
The displayed literal kernel is therefore an integral linear
combination of the derivatives to which
Theorem~\ref{thm:charged-schur} and
\eqref{eq:cm-general-derivative} apply.
Lemma~\ref{nat:lem:diagonal-transport} transfers the entrywise bounds
to the transported point gauges, also after a marked diagonal action.

At $p\mid M$ use $c=\pi_M$ and $\delta=\bar\pi_M$ in
\eqref{eq:cm-general-derivative}.  Since $p\ne d$, every integral
homogeneous differential polynomial of degree $h$ satisfies
\[
 \left|P_0(\partial)J(\pi_Mj_*,F)(0)\right|_\iota
   \le\left|\frac{\pi_M}{\overline{\bar\pi_M}d}\right|_\iota^h
   =1.
\]
This applies to the vacuum-translate coefficients $\Psi'_\vartheta$,
already integral at $M$, rather than to uncleared indicator
coefficients.  The equality holds at both conjugate embeddings.
All upper levels retain their principal congruences, so the class
stabilizers are trivial.  The jointly invariant sum of stages is
therefore the sum over their class representatives without reciprocal
stabilizer denominators.  Applying the pointwise kernel bounds to each class tuple and then
the ultrametric inequality proves the resulting bound for the
jointly invariant chain sum.

Finally, the integral branching matrix is divided only by $c_N$;
this number is a unit at every finite embedding away from $N$.
The expansion introduced no translation support outside $MNq$ and
no denominator supported on $m$.  This proves the final restriction
and the assertion at two.
\end{proof}

At a split place $\mathfrak l$ write $q=|\mathcal O_{E_{\mathfrak l}}/\mathfrak l|$ for the residue cardinality. In the signed local Schr\"odinger model of Section~\ref{sec:coherent-realization}, use matrices in $M_{n'\times n}(E_{\mathfrak l})$, where $n=n_j$ and $n'=n_{j+1}$. The spherical datum has indicator $f_0(X)=\one_{M_{n'\times n}(\mathcal O_{E_{\mathfrak l}})}(X)$ in this model. Put
\[
 \mathcal P_v(U)=\sum_{i=0}^{v}(-U)^i q^{i(i-1)/2}T_i^{(v)},\qquad T_0^{(v)}=1,
\]
where the double cosets $T_i^{(v)}$ use $\operatorname{diag}(\varpi_{\mathfrak l}I_i,I_{v-i})$ and have counting measure on their right cosets. We first establish the transfer on the indicator itself.

\begin{lemma}\label{lem:vacuum-hecke}
Let the split model have the two unramified characters $\chi_a,\chi_b$, and set $f_a=\chi_a(\varpi_{\mathfrak l})q^{n/2}$, $f_b=\chi_b(\varpi_{\mathfrak l})q^{n'/2}$. With the target operator at $\mathfrak l$ and the source operator at $\bar{\mathfrak l}$, its spherical indicator satisfies
\[
 \mathcal P_{n'}(U/f_a)f_0
 =\prod_{h=0}^{n'-n-1}(1-q^h U)\,\mathcal P_n(q^{n'-n}U/f_b)f_0.
\]
\end{lemma}
\begin{proof}
The cosets of $T_i^{(n')}$ correspond to $i$-dimensional subspaces $W$ of the residue space of dimension $n'$. Choose $\gamma_W$ in the coset with determinant valuation $i$. The signed action gives the scalar $\chi_a(\det\gamma_W)|\det\gamma_W|^{-n/2}=f_a^i$ and the indicator of the condition $X^{\mathsf T}\gamma_W^{-1}$ integral. The latter holds precisely if $X$ is integral and $W\subseteq\ker\bar X^{\mathsf T}$, where $\bar X$ is the reduction of $X$. Therefore
\begin{align*}
 (\mathcal P_{n'}(U/f_a)f_0)(X)
 &=f_0(X)\sum_{i=0}^{n'-\operatorname{rank}\bar X}(-U)^i q^{i(i-1)/2}
             \genfrac{[}{]}{0pt}{}{n'-\operatorname{rank}\bar X}{i}_q\\
 &=f_0(X)\prod_{h=0}^{n'-\operatorname{rank}\bar X-1}(1-q^h U).
\end{align*}
Here $\genfrac{[}{]}{0pt}{}{s}{i}_q$ counts $i$-dimensional subspaces in dimension $s$. Its recursion $\genfrac{[}{]}{0pt}{}{s}{i}_q=\genfrac{[}{]}{0pt}{}{s-1}{i-1}_q+q^i\genfrac{[}{]}{0pt}{}{s-1}{i}_q$ proves the product identity by induction. The action on the source at the conjugate place has the same expression with $n$ replacing $n'$ and $q^{n'-n}U$ replacing $U$. Split the product at $h=n'-n$ to obtain the identity.
\end{proof}

For a full mark $\Lambda$, let $S$ be the set of $\tau\in\Phi$ inducing a prime in $\Lambda$ and let $\bar S$ denote the set inducing the conjugates. At an exceptional prime the two fibers of every marked pair admit the following weight comparison.

\begin{lemma}[Balance at a marked pair]\label{lem:marked-weight-balance}
Suppose $w_{j+1,\tau}=\kappa_\tau+u_{j+1}$, where the integer offset $u_{j+1}$ does not depend on $\tau$, and put $b_{j+1,\tau}=n_j/2-w_{j+1,\tau}$. Let $\nu_{j+1}$ be a character of the norm-one idele class group with infinite weights $w_{j+1,\tau}$ in the convention $z_\tau\mapsto z_\tau^{w_{j+1,\tau}}$, multiplied by any finite-order twist. For its base change $\chi(t)=\nu_{j+1}(t/\bar t)$ and each $\mathfrak l\in\Lambda$,
\[
 v_p(\iota\chi(\varpi_{\mathfrak l}))=0,\qquad
 \sum_{\tau\to\mathfrak l}b_{j+1,\tau}=\sum_{\tau\to\bar{\mathfrak l}}b_{j+1,\tau}.
\]
The conclusions also hold with the inverse convention for the infinite weights.
\end{lemma}
\begin{proof}
Choose a top $\tau_0\in A$ in the pair. The fiber of either induced prime consists of the even or the odd iterates of $g_{-p}$ starting from $\tau_0$; this follows from the decomposition group $\langle c g_{-p}\rangle$ in the unramified extension. In particular the residues of all the letters in the pair modulo $q_0$ lie in $\langle-p\rangle$. The latter group has odd order $o_0$, so it does not contain $-1$. Since $B$ consists of letters of residue $-1$, none of these letters belongs to $B$. Thus $\kappa_\tau=a/x_1$ on both fibers. The permutation $g_{-p}^{o_0}$ interchanges the fibers, and consequently the two sums of $w_{j+1,\tau}$ agree, as do the sums of $b_{j+1,\tau}$.

Take the idele $t$ with component a uniformizer at $\mathfrak l$ and one elsewhere, including infinity. The finite unit character of $\chi$ has finite image: its image is a compact quotient of the profinite integral unit group, hence profinite, whereas the unit circle is connected. Every proper closed subgroup of the unit circle is finite. Choose a positive integer $h$ such that the ideal of $t^h$ is generated by $a_0\in E^\times$. The finite unit $t^h/a_0$ has character value a root of unity. Triviality of the global character on principal ideles gives, up to a root of unity,
\[
 \chi(t)^h=\prod_{\tau\in\Phi}
      \left(\frac{\overline{\tau(a_0)}}{\tau(a_0)}\right)^{w_{j+1,\tau}}.
\]
Since $p$ is unramified in $E$, the valuations of the components of $a_0$ are $h$ at $\mathfrak l$ and zero at the other places above $p$. Applying $\iota$ and dividing by $h$ yields
\[
 v_p(\iota\chi(t))=\sum_{\tau\to\bar{\mathfrak l}}w_{j+1,\tau}
                      -\sum_{\tau\to\mathfrak l}w_{j+1,\tau}=0.
\]
An inverse convention changes both terms by a sign, and a finite-order twist changes neither valuation. This proves the character comparison.
\end{proof}

\begin{proposition}[The signed spherical stage]\label{hyp:mark-balance}
At each marked place $\mathfrak l\in\Lambda$ and each allowed twist,
the local component of every stage datum is the spherical vacuum.
The two space characters in its split action both equal
$\chi=(\nu_{j+1}\vartheta^{j+1})_{\rm BC}$ and are unramified
there.  Its determinant exponents are those in
Lemma~\ref{lem:marked-weight-balance}, and its translated matrices
have the full source and target Weyl covariance.
\end{proposition}
\begin{proof}
A marked prime lies above $p\nmid MNq$.  The original translation
is supported over $Mq$ and the gluing translations over $N$; hence
the opened translation is zero at both $\mathfrak l$ and
$\bar{\mathfrak l}$.  The local datum is the chosen vacuum itself.
In split Schr\"odinger coordinates it is
$\one_{M_{n_{j+1}\times n_j}(\mathcal O_{E_{\mathfrak l}})}$.
The fixed global scalar in the integral vacuum occurs on both sides
of its Hecke identity and does not change that identity.

Put $\mu=\nu_{j+1}\vartheta^{j+1}$.  By the definition of the
splitting character, $\operatorname{BC}(\upsilon_1)=\upsilon^2$.
For each even rank $n$ the space character of the rank-twisted
character is consequently
\[
 \operatorname{BC}(\mu\upsilon_1^{n/2})\upsilon^{-n}
    =\mu_{\rm BC}\upsilon^{2(n/2)-n}
    =\mu_{\rm BC}.
\]
The finite tame part of $\nu_{j+1}$ is supported at the chosen
places over $M$, and that of $\vartheta$ at $Q_\vartheta$.
Both are trivial at $\mathfrak l$ and its conjugate.  Thus the two
space characters are unramified and coincide with $\chi$.  This
calculation retains the splitting character; it makes no extra
unramifiedness assumption on $\upsilon$.

The untwisted character has infinite weight
$-w_{j+1,\tau}$, where
$w_{j+1,\tau}=\kappa_\tau+(j+3/2)\Delta$ in the fixed stage
indexing, and the tame twist has weight zero.  In particular its
offset from $\kappa_\tau$ is independent of $\tau$.
The source-rank twist changes this weight to
$n_j/2-w_{j+1,\tau}=e_{j+1,\tau}$.
Lemma~\ref{lem:marked-weight-balance}, with its inverse weight
convention when needed, gives the character unit and the equality
of the determinant exponents summed over the two marked fibers.
The rational covariance, full determinant powers and preservation
of the local integral standard module were proved in
Proposition~\ref{hyp:local-jet-identification}; these are exactly
the actions used when the integral factors surrounding the marked
diagonal are removed.  The spherical Hecke polynomial of
Lemma~\ref{lem:vacuum-hecke} therefore applies to the actual stages.
\end{proof}

\begin{proposition}\label{prop:hecke-transfer-integral}
Under Proposition~\ref{hyp:mark-balance}, for $i\le r_p$ the operator $p^{T_p}\Theta_j\cdots\Theta_0T_i^{(k)}$, where $T_p=r_pf(n_m+r_p)$, is an integral linear combination of $T_{i'}^{(n_{j+1})}\Theta_j\cdots\Theta_0$ with $0\le i'\le i$.
\end{proposition}
\begin{proof}
Write $q=z^2$ with $z=p^{o/2}$ and $2(o/2)\le f$. The equivariance of the theta pairing and the adjoint of the Hecke operator at the conjugate place pass Lemma~\ref{lem:vacuum-hecke} to the lift. More explicitly, counting cosets and using the inverse cosets in the source variable transfers the source operator at $\bar{\mathfrak l}$ to $T_i^{(n)}$ at $\mathfrak l$. Since $n'-n=t_0+1$ and $f_a=z^n\chi(\varpi_{\mathfrak l})$, $f_b=z^{n'}\chi(\varpi_{\mathfrak l})$, the argument ratio is $q^{t_0+1}f_a/f_b=z^{t_0+1}$. We obtain
\begin{align*}
 \mathcal P_{n'}(U)\Theta_j
 &=R_j(U)\Theta_j\mathcal P_n(z^{t_0+1}U),\\
 R_j(U)&=\prod_{h=0}^{t_0}(1-q^hz^n\chi(\varpi_{\mathfrak l})U).
\end{align*}
The coefficients of $R_j$ and of $R_j(U)^{-1}=\sum_{a'\ge0}s_{a'}U^{a'}$ are integral at $\iota$. Comparison of the coefficient of $U^i$ gives
\[
 z^{(t_0+1)i}q^{i(i-1)/2}\Theta_jT_i^{(n)}
 =\sum_{i'=0}^i(-1)^{i+i'}s_{i-i'}q^{i'(i'-1)/2}T_{i'}^{(n')}\Theta_j.
\]
The exponent on the left is $(o/2)(t_0 i+i^2)\le fr_pt_0$ because $i\le r_p\le t_0$. Iterating the identity through $j+1$ lifts and multiplying by the unused power of $p$ gives the result, since $(j+1)fr_pt_0\le T_p$.
\end{proof}

\begin{lemma}\label{lem:marked-gauge}
Under Propositions~\ref{hyp:local-jet-identification} and \ref{hyp:mark-balance}, the gauge of the restricted composite lift on $Y^mM_\iota$ is at most $p^{2\operatorname{loss}(p)-\operatorname{gain}(p)}$.
\end{lemma}
\begin{proof}
At each $\mathfrak l\in\Lambda$ a coset of $T_i$, $i\le r_p$, has a representative $uD_Jv$ with integral $u,v$ and with $D_J$ diagonal, equal to $p$ on the indices $J_{\mathfrak l}$ at $\mathfrak l$, $|J_{\mathfrak l}|=i$, and to $p^{-1}$ on the same indices at $\bar{\mathfrak l}$. In the weight convention of \eqref{eq:form-equivariance}, the diagonal entries are $p^{-e_\tau(b)}$, where $e_\tau(b)$ equals $1$ on marked indices in $S$, $-1$ on marked indices in $\bar S$, and zero otherwise. The determinant weight has valuation
\[
 -\sum_{\mathfrak l\in\Lambda}|J_{\mathfrak l}|
     \left(\sum_{\tau\to\mathfrak l}b_{j+1,\tau}-\sum_{\tau\to\bar{\mathfrak l}}b_{j+1,\tau}\right)=0.
\]
The remaining row factor on a target filling $i'$ is $\prod_{\tau,C,s}p^{-e_\tau(b_{i'}(C,s))}$, with the box indices as in Section~\ref{sec:charged-jets}. Define $w_{\tau hb}=1$ in either of the following cases and zero otherwise: $\tau\in S$, $h=1$, $b\notin J_{\mathfrak l_\tau}$; or $\tau\in\bar S$, $b\in J_{\bar{\mathfrak l_\tau}}$. For odd $e$, the partner $[-p^e]\tau$ induces the conjugate prime, with the same marked indices. Hence the two charges in \eqref{eq:charge-condition} cannot both vanish when a singleton at a removed place occurs. For a singleton at $S$, each box contributes $1$ to $e+w$. For every higher column at $S$, at most $r_p$ boxes contribute; at $\bar S$ the two contributions cancel on marked rows. Consequently
\[
 \sum_{\tau\in\Phi}\sum_{C\text{ at }\tau}\sum_{s=1}^{h(C)}
 (e_\tau(b_{i'}(C,s))+w_{\tau,h(C),b_{i'}(C,s)})
 \le \sum_{\mathfrak l\in\Lambda}A_{\mathfrak l}+r_p\sum_{\tau\in S}c_{j,\tau}.
\]
Theorem~\ref{thm:charged-schur} now bounds the norm of each translated stage entry by $p$ to the power $\sum_{\mathfrak l\in\Lambda}A_{\mathfrak l}+r_p\sum_{\tau\in S}c_{j,\tau}-D_{p,j}(S)$.

To estimate the whole chain, apply Proposition~\ref{prop:hecke-transfer-integral} first to the longest prefix $\Theta_{m-1}\cdots\Theta_0$ and one copy of $Y$. Move the remaining $m-1$ copies into the prefix ending at $\Theta_{m-2}$, and repeat. At each stage $j$ this replaces $\Theta_j$ by a finite sum of translated stages with integral coefficients multiplied by $p^{\sum_{\mathfrak l\in\Lambda}(A_{\mathfrak l}-T_p)}$. The preceding norm estimate thus gives the stage exponent
\[
 |\Lambda|T_p+r_p\sum_{\tau\in S}c_{j,\tau}-D_{p,j}(S).
\]
The full mark ensures $\operatorname{coll}(p,S)=0$, since every collision interchanges the two conjugate fibers. The order $o_0$ is odd, so the orbit of a top in the reduction modulo $q_0$ cannot meet $-1$. In particular no place in $S$ lies in $B$ and $c_{j,\tau}\le a/x_1+x^{60}$ there. If $p\le m$, then
\[
 \frac{r_p\sum_{\tau\in S}c_{j,\tau}}{fa/(pm)}
 \le pmr_p(1/x_1+x^{60}/a)=o(1).
\]
If $p>m$, exceptionality forces $o_0=r_p=1$, and every place in $S$ lies in $A$. In this case $r_p\sum_{\tau\in S}c_{j,\tau}\le |A\cap S|a/x_1+fx^{60}$. Also $|\Lambda|T_p\le f^2r_p(n_m+r_p)=o(fa/(pm))$ uniformly for $p<x_1$. Combining the two cases with \eqref{eq:charged-numeric} gives
\begin{align*}
 |\Lambda|T_p+r_p\sum_{\tau\in S}c_{j,\tau}-D_{p,j}(S)
 &\le \frac{2\operatorname{loss}(p)-\operatorname{gain}(p)}{m}.
\end{align*}
The ultrametric inequality applies to each finite sum of translated stages. Multiply the $m$ bounds and apply the integral final restriction from Proposition~\ref{hyp:local-jet-identification} to prove the claimed exponent.
\end{proof}

\begin{proposition}\label{prop:marked-colength}
For the source coordinates of Lemma~\ref{lem:source-edges}, $[M_\iota:Y^mM_\iota+p^{j_p}M_\iota]\mid p^{\operatorname{loss}(p)d_X}$.
\end{proposition}
\begin{proof}
We have $P^{2r_p}\ge pm$ and $r_p^2m\le k$, so the first term in braces is at most $6N_ca/(mp)=12A_{\mathfrak l}/(mp)$. Theorem~\ref{a:thm:ED} and Lemma~\ref{lem:source-edges} show that all factors preserve $M_\iota$. Compose the row matrices modulo $p^{j_p}$, using linearity and the preservation of the module to keep the error terms in $p^{j_p}M_\iota$. The sum of the exponents for $m$ copies of each factor is at most
\[
 d_Xm\left(\frac{12af}{mp}+\frac{f j_p}{m^2 f}\right)
 \le d_X(14fa/p+1/m)\le d_X\operatorname{loss}(p).
\]
The last inequality holds since the exceptional case has $p<x_1\le a$ and $L^2\ge15$.
\end{proof}

\subsection{The gauges at the level prime}\label{sec:level-gauges}

At $p=N$, the diagonal changes of basis for the marked last coordinate differ from the changes of basis at the exceptional primes. Since $N$ splits completely in $E$, fix a finite embedding $\iota$ and let $\Sigma$ be the set of non-induced places, i.e. the places read by the maps $\lambda_{\tau,\iota}$ in \eqref{eq:transported-value}. Put $P=\Sigma\cap\mathcal W_N$, at which the source level imposes the last-row congruence, and use the inverse-transpose last-column congruence on $\Sigma\setminus P$. For rank $n_j$ let $\delta_j$ equal $\operatorname{diag}(1,\ldots,1,N)$ on $P$, and identity on $\Sigma\setminus P$. Let $E_j$ equal this diagonal on all of $\Sigma$, and put $\delta_j^\vee=\delta_j E_j^{-1}$. Extend each point to the induced places by the unitary equation. Write $D_j=E_j^{-1}$ and use $\mathcal O=\mathcal O_\iota$. All matrices over the product of the completions at $\Sigma$ are extended to the finite unitary group by inverse transpose on the opposite places and by the identity away from $N$. If $R_j$ denotes right translation on forms, the action in the bases of the lattices $L_j$ is
\[
 \rho_j(A)=R_j(\delta_j A\delta_j^{-1}).
\]
The diagonal point $D_j$ in this action divides the last coordinate at \emph{every} place of $\Sigma$. In particular, $\delta_jD_j=\delta_j^\vee$. The distinction between $D_j$ and $\delta_j^{-1}$ is necessary when $\Sigma\setminus P$ is nonempty.

For a source form $v$, define $L^{\rm std},L^\vee,L^L$ by requiring the coordinate vectors
\[
 R(A_\iota(g^{-1}))\iota v(g),\quad
 R(A_\iota((g\delta_0^\vee)^{-1}))\iota v(g),\quad
 R(A_\iota((g\delta_0)^{-1}))\iota v(g),
\]
respectively, to lie in the integral Weyl lattice for every $g$. The local congruences imply that these tests can be made at class representatives: for $k'\in K_X$ the two matrices $\delta_0^{-1}k'\delta_0$ and $(\delta_0^\vee)^{-1}k'\delta_0^\vee$ are integral with integral inverses. For example, on $P$ conjugation by $\delta_0$ divides the last-row entries off the diagonal by $N$; these entries belong to $N\mathcal O_{E_w}$ before division. On $\Sigma\setminus P$ the last-column congruence treats the analogous division by $N$ for $\delta_0^\vee$. The conjugate components follow by inverse transpose. We use the same gauges in each later rank with the stated level. Weak approximation in the Cayley chart allows representatives $g_x$ with $g_x\delta_0^\vee$ integral at $N$, as in Section~\ref{sec:source-edge-identification}.

Since $R(A_\iota((\delta_0^\vee)^{-1}))$ is integral on the source Weyl lattice, $L^{\rm std}\subseteq L^\vee$. In the one-row representation at each $\tau\in A$, the relative action from the dual to the last-coordinate gauge is diagonal. For each basis index $I\in I_X$ let $e_I$ count the occurrences of the last row over $\tau\in A$. With $V^\vee(g_x)=R(A_\iota((g_x\delta_0^\vee)^{-1}))\iota v(g_x)$, the $I$-th coordinate at the last-coordinate gauge is
\begin{align*}
 \big[R(A_\iota((g_x\delta_0)^{-1}))\iota v(g_x)\big]_I
 &=\big[R(A_\iota(E_0^{-1}))V^\vee(g_x)\big]_I\\
 &=N^{-e_I}V^\vee(g_x)_I.
\end{align*}
Thus the diagonal sublattice of $L^\vee$ with coordinates in $N^{e_I}\mathcal O$ belongs to $L^L$. The Weyl basis at each top is indexed by the $k$-tuples of nonnegative integers of sum $a$. Permutation of the $k$ coordinates preserves their count and sum, so the average last-row degree is $a/k$. Consequently the diagonal sublattice has determinant valuation
\begin{equation}\label{eq:level-source-cost}
 s_N=\sum_{x\in\mathcal X}\sum_{I\in I_X}e_I=|A|a d_X/k\le fa d_X/k.
\end{equation}
This calculation uses zero determinant exponent in the source; the last-entry contribution of a determinant twist would change the estimate.

Let $U_0$ be the level sum defined in Subsection~\ref{sec:level-double}. In the gauge at the original representatives its right multipliers are $g'_y=\delta_0^\vee k_y\delta_0^{-1}$, with $k_y$ integral invertible and the sum weighted by roots of unity. Its level preservation is proved below. Then
\[
 gg'_y\delta_0=g\delta_0^\vee k_y,
\]
and the integral action of $k_y$ in the Weyl lattice implies $U_0(L^L)\subseteq L^\vee$. The operators in higher ranks use the analogous level and marked-coordinate conventions.

\begin{proposition}\label{prop:level-pullback}
The module
\[
 M'_\iota:=\{v\in L^{\rm std}:U_0^{m/2}v\in L^L\}
\]
has colength exponent at most $mfb d_X$ in $L^{\rm std}$.
\end{proposition}
\begin{proof}
Take any finite family in $L^{\rm std}$. Since it lies in $L^\vee$, impose the diagonal coordinate conditions of \eqref{eq:level-source-cost}. The valuation-ring colength calculus in Subsection~\ref{a:sec:colength} gives one integral carrying matrix at cost $s_N$. Apply $U_0$ to the new family; its image lies in $L^\vee$. Impose the diagonal conditions on this image by a second carrying matrix, keeping every previous condition by linearity. Repeat $m/2$ times. The product of all matrices has determinant valuation at most
\[
 (m/2+1)s_N\le mfb d_X,
\]
since $(m/2+1)a\le mbk$ for sufficiently large $x$. Its row combinations belong to $M'_\iota$.
\end{proof}

\subsection{The level covariance and the direct lift}\label{sec:level-covariance}

Write $\mathcal L_j(F)$ for the lift with the indicated function $F$ on the matrix space at $\Sigma$, before changing bases. The finite part away from $N$ is that of the same term of the upper tensor throughout. In particular no local function at $N$ changes the normalization of the jet map. The lift in the marked bases is
\[
 L_j(F)=R_{j+1}(\delta_{j+1})\mathcal L_j(F)R_j(\delta_j^{-1}).
\]
This follows by applying simultaneous Weil covariance to the datum of $\mathcal L_j$ and changing the source variable in the defining lift. The source and target gauges of $L_j$ are those at $g\delta_j$ and $g'\delta_{j+1}$: if $V(g)$ is a value of a form, the gauge of $R_j(\delta_j^{-1})V$ at $g$ is that of $V$ at $(g\delta_j^{-1})\delta_j=g$. Equivalently a form of gauge at most one at $g\delta_j$ becomes standard-integral after applying $R_j(\delta_j^{-1})$. For invertible matrices $a',b'$ of ranks $n_j,n_{j+1}$ respectively, the action $T\mapsto b'T(a')^{-1}$ on the matrix space has determinant $(\det b')^{n_j}(\det a')^{-n_{j+1}}$. In the signed model of Section~\ref{sec:coherent-realization}, the inverse-square-root determinant and the splitting character therefore give
\begin{equation}\label{eq:level-pair-action}
 \omega(a',b')F(T)=\frac{\chi(\det b')}{\chi(\det a')}
 \frac{|\det a'|^{n_{j+1}/2}}{|\det b'|^{n_j/2}}F((b')^{-1}Ta').
\end{equation}
Here the two base-changed characters after rank twisting must equal $\chi=(\nu_{j+1})_{\rm BC}$. The ranks in \eqref{eq:rank-parameters} are even. Proposition~\ref{f1:prop:linear-model} gives the character of the linear model by $\widetilde\lambda(z/\bar z)=\upsilon(z)^{-2}$; its base change is $\upsilon^{-2}$. The compensating twist of the automorphic input is $\widetilde\lambda^{-1}$, whose base change is $\upsilon^2$. Under this rank-twist convention the character of rank $v$ becomes
\[
 (\nu_{j+1})_{\rm BC}(\upsilon^2)^{v/2}\upsilon^{-v}=(\nu_{j+1})_{\rm BC}.
\]
For the actual chain this computation uses the same splitting at both ranks, and the allowed characters must be unramified above $N$. Denote $\chi_r(g):=\chi(\det g)|\det g|^{-r/2}$. Equivariance of the lift for the signed model gives
\begin{equation}\label{eq:level-covariance}
 L_j(F((b')^{-1}\cdot a'))=\frac{\chi_{n_{j+1}}(a')}{\chi_{n_j}(b')}\rho_{j+1}(b')L_j(F)\rho_j(a')^{-1},
\end{equation}
where $\rho_j$ here denotes the finite action on forms of rank $n_j$. For integral invertible $a',b'$ the quotient equals one.

In the modified bases, write $e_j$ for the last standard vector of rank $n_j$. Let $F_{\rm row}$, respectively $F_{\rm dir}$, be the indicator of integral matrices whose last row is $e_j^{\mathsf T}$, respectively whose last column is $e_{j+1}$, modulo $N$ at every place of $\Sigma$. For $T=\begin{pmatrix}T_0&u'\\v'&t'\end{pmatrix}$ we have
\[
 E_{j+1}TE_j^{-1}=\begin{pmatrix}T_0&u'/N\\Nv'&t'\end{pmatrix}.
\]
Thus $F_{\rm row}(E_{j+1}TE_j^{-1})=F_{\rm dir}(T)$: its last-row congruence is $Nv'\equiv0$, $t'\equiv1\pmod N$, while integrality requires $u'/N$ integral. Apply \eqref{eq:level-covariance} with $(a',b')=(D_j,D_{j+1})$. We find
\begin{align}
 \rho_{j+1}(D_{j+1})L_j(F_{\rm row})&=\gamma_jL_j(F_{\rm dir})\rho_j(D_j),\notag\\
 \gamma_j&=\frac{\chi_{n_j}(D_{j+1})}{\chi_{n_{j+1}}(D_j)}
 =\frac{\chi_{n_{j+1}}(E_j)}{\chi_{n_j}(E_{j+1})}
 =N^{f(n_{j+1}-n_j)/2}.\label{eq:level-gamma}
\end{align}
Here the determinants at the two ranks agree at each place and the character values cancel. The absolute value at $\iota$ is at most one.

We next compute the finite cost of a direct lift $A_j:=L_j(F_{\rm dir})$. Write $R_N=\prod_{w\in\Sigma}\mathbb F_N$ and $\mathscr X_j=M_{n_{j+1}\times n_j}(R_N)$. With $\psi_N$ the product of the prescribed nontrivial residue characters, Fourier inversion gives the indicator of the column condition on integral matrices as
\begin{align*}
 F_{\rm dir}(T)&=\one_{T\text{ integral}}\sum_{B\in\mathscr X_j}\widehat F_{\rm dir}(B)\psi_N(\operatorname{tr}(B^{\mathsf T}T_{\rm red})),\\
 \widehat F_{\rm dir}(B)&=\frac{1}{|\mathscr X_j|}\sum_{C\in\mathscr X_j}\one_{Ce_j=e_{j+1}}\psi_N(-\operatorname{tr}(B^{\mathsf T}C)).
\end{align*}
The denominator divides $N^{2fn_jn_{j+1}}$. Here $T_{\rm red}$ is the residue of an integral matrix, and the trace notation means the entrywise pairing of $B$ and $T_{\rm red}$. At a place of $\Sigma$, the split Schr\"odinger formula of Theorem~\ref{hyp:cm-model} takes a Heisenberg displacement supported on the opposite half to multiplication by its additive character. The half-pairing correction is one since the displacement has zero position component. Self-duality of the integral lattice for the chosen character identifies the characters of the residue matrix space with opposite-half displacements of denominator $N$. Thus the displayed Fourier expansion is an expansion in the very same normalized finite vacuum translates, not an expansion in new theta functions.

The induced primes all lie over the same prime of $K$, since every $\tau\in\Phi$ restricts to the fixed embedding of $K$. Take $\beta_K=(1+\sqrt{-d})/2$ and choose $c_0\in\Z$ with $c_0\equiv\beta_K$ modulo that prime. Then $\xi=\beta_K-c_0$ vanishes at every induced prime and $\bar\xi$ reduces there to $1-2c_0$. The relation $(1-2c_0)^2\equiv-d\pmod N$ shows $\bar\xi d$ is an $N$-unit at $\iota$. Multiplying the Fourier expansion by $N^{2fn_jn_{j+1}}$ gives an integral combination of standard data of level $\xi$ by this identification. The derivative estimate \eqref{eq:cm-general-derivative}, with $c=\bar\pi_M$ and $\delta=\xi$, then bounds every Schur derivative of the multiplied datum by one. In the Weyl gauge of Proposition~\ref{hyp:local-jet-identification}, applied in the modified bases, the direct lift costs at most
\begin{equation}\label{eq:level-direct-cost}
 N^{2fn_jn_{j+1}}\le N^{fb},\qquad 2n_m^2\le b.
\end{equation}
The original last-row level at the places of $\mathcal W_N$ becomes a last-column level in the bases of the lattices $L_j$. Indeed at $w\in P$ conjugation by $\delta_j$ sends
\[
 \begin{pmatrix}A&b'\\Nv'&1+Nt\end{pmatrix}
 \quad\hbox{to}\quad
 \begin{pmatrix}A&Nb'\\v'&1+Nt\end{pmatrix},
\]
whereas at $w\in\Sigma\setminus P$ the inverse-transpose equation already makes the level the last-column subgroup. In the modified bases the integral pair action therefore preserves the column datum: if $ae_j=e_j$ and $be_{j+1}=e_{j+1}$ modulo $N$, then $(b^{-1}Ta)e_j=e_{j+1}$ if and only if $Te_j=e_{j+1}$. The half-density and the unramified character are one on these integral actions. This proves that inserting the column datum commutes with the level actions on the normalized upper tensor, including the actions on the adjacent factors. In particular its insertion preserves joint invariance.

\subsection{Primitive cancellation and the double lift}\label{sec:level-double}

Let the scalar residue group at a level component act on the source through $g_w$, where $g_w$ has order $h\mid N-1$ on the level quotient. The ramified subspace is the intersection of the kernels of the averaging operators $\sum_{r'=0}^{h-1}g_w^{r'}$. Reading the action at the opposite half of a split pair replaces the scalar by its inverse, hence gives the same averaging operator. Thus these ramification conditions can equally be indexed by all $w\in\Sigma$. For each such action the polynomial identity
\begin{align*}
 (1-g_w)\sum_{r'=0}^{h-1}(h-1-r')g_w^{r'}
 &= h-\sum_{r'=0}^{h-1}g_w^{r'}
\end{align*}
shows that every ramified integral vector $v$ equals $(1-g_w)u_w$ with $u_w=h^{-1}\sum_{r'=0}^{h-1}(h-1-r')g_w^{r'}v$ integral at $N$. We use this identity on the actual scalar action, with the principal congruence subgroup acting trivially.

For $y\in R_N^{n_{j+1}}$ let $I_y(T)=\one_{Te_j=y}$ on integral matrices (the equality in the indicator is modulo $N$) and let $J_y(S)=\psi_N(e_{j+2}^{\mathsf T}S_{\rm red}y)$ on integral matrices, extending both by zero off the integral set. If $y$ vanishes at a component $w$, the scalar action at $w$ leaves $I_y$ invariant. By \eqref{eq:level-covariance}, $L_j(I_y)(1-g_w)=0$, so $L_j(I_y)v=0$ for ramified $v$. For every remaining $y$ choose an integral invertible $k_y$ with last column $y$ modulo $N$. The same covariance gives
\[
 L_j(I_y)=\rho_{j+1}(k_y)L_j(I_{e_{j+1}}),\qquad
 L_{j+1}(J_y)\rho_{j+1}(k_y)=L_{j+1}(J_{e_{j+1}}).
\]
Summing the equal terms, we obtain the identity
\begin{equation}\label{eq:level-primitive}
 \sum_{y\in R_N^{n_{j+1}}}L_{j+1}(J_y)L_j(I_y)v
 =C_j L_{j+1}(J_{e_{j+1}})A_jv,\quad C_j=\prod_{w\in\Sigma}(N^{n_{j+1}}-1).
\end{equation}
The integer $C_j$ is a unit at $N$.

Use $B_j^N$ for the mirror lift $L_j(J_{e_j})$, i.e. the datum given by the additive character of the last corner of an integral matrix in $M_{n_{j+1}\times n_j}$. For $y=(u',c')\in R_N^{n_j}$ with $c'$ a unit in each component, choose the integral lift $k_y$ of the symmetric matrix
\[
 \begin{pmatrix}I+u'(u')^{\mathsf T}/c'&u'\\(u')^{\mathsf T}&c'\end{pmatrix}.
\]
Its determinant is $c'$ by the Schur complement, and both its last row and last column reduce to $y$. In the marked coordinates define
\[
 U_j=\rho_j(D_j)\sum_{\substack{y\in R_N^{n_j}\\y_{\rm last}\in R_N^\times}}\psi_N(y_{\rm last})\rho_j(k_y).
\]
The choice of lift does not change the operator on the specified mirabolic-fixed space. Transporting this expression to the original bases gives the multipliers
\[
 \delta_jD_j k_y\delta_j^{-1}=\delta_j^\vee k_y\delta_j^{-1}.
\]
For $j=0$ these are exactly the multipliers in the proof of Proposition~\ref{prop:level-pullback}.

\begin{lemma}\label{lem:level-commutation}
Under \eqref{eq:level-covariance} and the marked-coordinate identification, on the ramified mirabolic-fixed subspace one has
\begin{equation}\label{eq:level-commutation}
 \rho_{j+1}(D_{j+1})B_j^N=U_{j+1}A_j=\gamma_j A_j U_j.
\end{equation}
\end{lemma}
\begin{proof}
Partition the support of the mirror function by the last column and its last coordinate. The sum over the region with zero last coordinate at some component is invariant under multiplication of the source scalar at such a component, including its character. Partition that region further according to the set of zero components, and apply $(1-g_w)u_w$ at one component of each set. This kills the whole sum over the region. On the complementary region the last coordinate is a unit, and \eqref{eq:level-covariance} converts the summand with last column $y$ into $\psi_N(y_{\rm last})\rho_{j+1}(k_y)A_j$. Multiplication by $\rho_{j+1}(D_{j+1})$ gives $U_{j+1}A_j$.

Partition the same function instead by the last row. The terms with nonunit corner vanish by the scalar argument. For the other terms, the row $y$ gives $\psi_N(y_{\rm last})L_j(F_{\rm row})\rho_j(k_y)$. Multiplying by $\rho_{j+1}(D_{j+1})$ and applying \eqref{eq:level-gamma} termwise gives
\[
 \rho_{j+1}(D_{j+1})B_j^N
 =\gamma_j A_j\rho_j(D_j)\sum_{y:\,y_{\rm last}\in R_N^\times}\psi_N(y_{\rm last})\rho_j(k_y)
 =\gamma_j A_j U_j.
\]
The direct lift intertwines the scalar actions by simultaneous covariance, and $U_j$ commutes with them. For level preservation, let $h$ be an integral matrix fixing $e_j$ modulo $N$ in the modified bases. Then $E_jhE_j^{-1}$ is integral with last row $e_j^{\mathsf T}$ modulo $N$, as is seen by multiplying its four blocks. In $\rho_j(h)U_j$ move $h$ past $D_j$; the matrices remaining in the sum have last columns $(E_jhE_j^{-1})y$. This permutes the vectors with unit last coordinate and leaves the last coordinate unchanged modulo $N$, so it preserves the character. The level actions away from $N$ commute with the sum. The difference between two lifts of the same last column fixes the last marked vector modulo $N$, so acts trivially on the mirabolic-fixed source. Thus the identities can be iterated on the same ramified spaces.
\end{proof}

We use the prescribed gluing of the common seesaw datum, rather than an arbitrary function supported at the enlarged level. Its gluing tensor is the one in Lemma~\ref{ss:finite-evaluation}, with the common finite assembly of Lemma~\ref{ss:finite-assembly}. Write $q=\operatorname{Nm}\mathfrak q(\vartheta)$. Before gluing, the normalized datum is a sum of tensors of translates of the integral vacuum, supported away from $N$ (the tuples of translations are supported at $Mq$). Its coefficients are integral away from $q$. In a pair of arrows $j=2i,j+1$, gluing is the sum over one middle column at each $w\mid\pi_N$, of the simultaneous displacements $-ye_j^{\mathsf T}/N$ in the first factor at $w$ and $-e_{j+2}\bar y^{\mathsf T}/N$ in the second factor at $\bar w$. These two displacements are in opposite split halves. The larger support at $MNq$ is the support \emph{after} this gluing. The common global identity of Theorem~\ref{hyp:seesaw} must identify its composite with this prescribed datum; an existence assertion for unrelated tensors with the same enlarged support would not suffice. No proof of that global identity is used in the following finite calculation.

\begin{proposition}[Level-$N$ gluing in the marked bases]\label{hyp:level-gluing}
For the prescribed strong datum of Theorem~\ref{hyp:seesaw}, in the common signed model and the jet gauges of Proposition~\ref{hyp:local-jet-identification}, each glued pair is
\begin{equation}\label{eq:level-raw-gluing}
 G_i=g_i\rho_{2i+2}(D_{2i+2})\sum_{y\in R_N^{n_{2i+1}}}L_{2i+1}(J_y)L_{2i}(I_y),\qquad 0\le i<m/2,
\end{equation}
where $|g_i|_\iota\le N^{2fb}$. The coefficient family multiplying the pair tensors remains that of the original datum. The direct operators satisfy the gauge bound and level conditions in \eqref{eq:level-direct-cost}.
\end{proposition}
\begin{proof}
Since $N$ splits completely in $E$ and is prime to $Mq$, each pre-gluing factor is the prescribed integral vacuum above $N$. The same is true if an admissible integral translation at $N$ is retained, since it fixes that vacuum. Write $j=2i$ and put $E'_l=E_l\delta_l^{-1}$, the last-coordinate scaling by $N$ on $\Sigma\setminus P$. The signed split model of Theorem~\ref{hyp:cm-model} acts on a vacuum in a position variable by translation in that half and by the character of the dual displacement in the opposite half. Both gluing displacements are supported in a single half, so their quadratic correction is one. Use the residue character $\psi_N$ induced by pairing with the displacement of denominator $-N^{-1}$ in the dual half, transporting the opposite residue coordinates by complex conjugation.

At a place of $P$ the first displacement is a position translation and the second a modulation. On matrices $T,R$ of the two consecutive Hom spaces, the sum at this place is
\[
 \sum_{z\in\mathbb F_N^{n_{j+1}}}
 \one_{\rm int}(T-ze_j^{\mathsf T}/N)\one_{\rm int}(R)
 \psi_N(e_{j+2}^{\mathsf T}R_{\rm red}z).
\]
The first indicator is equivalent to integrality of $T\delta_j$ and to $(T\delta_j)e_j\equiv z$. It is independent of the integral lift of $z$. Thus this sum equals $\sum_y I_y(T\delta_j)J_y(R)$. At a place of $\Sigma\setminus P$ the roles of position and momentum are reversed. The two indicators require $T$ and $E'_{j+2}R$ to be integral, with the last row of $E'_{j+2}R$ equal to the residue row of the translation. On that support the phase is
\[
 \psi_N\bigl(e_{j+2}^{\mathsf T}(E'_{j+2}R)_{\rm red}T_{\rm red}e_j\bigr).
\]
Partition the integral first matrix by its last column $y$ modulo $N$. This gives $\sum_y I_y(T)J_y(E'_{j+2}R)$. Multiplication over the split pairs proves that the actual glued function on the two matrix spaces is
\[
 \sum_{y\in R_N^{n_{j+1}}}I_y(T\delta_j)J_y(E'_{j+2}R).
\]
This computation uses neither a Fourier normalization factor nor a new choice of local vector: it partitions the original gluing sum. The signed trace character supplies the same $\psi_N$ in both expressions at each place. In particular there is one residue vector for every place of $\Sigma$, not just for those in $P$.

For an arrow $l$, let $\chi^{(l)}_r$ denote the character in \eqref{eq:level-pair-action} with the splitting character of that arrow. The rank-twist computation preceding \eqref{eq:level-covariance} applies to both ranks and the characters are unramified at $N$. Apply covariance in the original bases, and then the definition of $L_l$:
\begin{align*}
 \mathcal L_j\bigl(I_y(\,\cdot\,\delta_j)\bigr)
 &=\chi^{(j)}_{n_{j+1}}(\delta_j)
 R_{j+1}(\delta_{j+1})^{-1}L_j(I_y),\\
 \mathcal L_{j+1}\bigl(J_y(E'_{j+2}\,\cdot\,)\bigr)
 &=\chi^{(j+1)}_{n_{j+1}}(E'_{j+2})
 \rho_{j+2}(D_{j+2})L_{j+1}(J_y)R_{j+1}(\delta_{j+1}).
\end{align*}
In the second equality the output multiplier is $(E'_{j+2})^{-1}\delta_{j+2}^{-1}=E_{j+2}^{-1}$. Compose the two identities and cancel the middle translations. This proves \eqref{eq:level-raw-gluing}, with
\[
 g_i=\chi^{(j)}_{n_{j+1}}(\delta_j)\chi^{(j+1)}_{n_{j+1}}(E'_{j+2}).
\]
The determinants at the induced places are the inverses of the corresponding determinants at $\Sigma$. For the first character the contributing places are those opposite $P$; for the second they are those opposite $\Sigma\setminus P$. The two sets partition the induced places. The prescribed lift weights $\kappa_\tau+(l+\tfrac12)\Delta$, at the relevant indices $0\le l\le 2m$, have absolute value at most $2b$ for large $x$, since $\kappa_\tau\le b$ and $m\Delta=o(b)$; the norm-one automorphic character at a finite idele has the absolute value prescribed by its infinity weights. To see the latter, raise the idele to an exponent that makes it principal modulo the integral norm-one subgroup. The finite character on that subgroup has finite order, and the rational character identity gives the inverse of the infinity monomial on the principal generator. The local modulus in $\chi_r^{(l)}$ contributes a nonnegative power of $N$ and hence has $N$-adic absolute value at most one. Consequently each induced place contributes at most $N^{2b}$ and $|g_i|_\iota\le N^{2fb}$.

Finally, the projection onto the vacuum at the split pairs above $N$ commutes with the actions of the original integral levels, which fix the vacuum line. On each glued tensor it kills every nonzero residue tuple: at a place where $y\ne0$ the corresponding shifted coset or nontrivial character is orthogonal to the vacuum. The surviving term $y=0$ is exactly the unglued tensor. Thus the unglued tensor is jointly invariant whenever the prescribed glued tensor is. Inserting the direct column datum in the marked bases preserves that joint invariance by the last-column calculation preceding \eqref{eq:level-primitive}. In particular the direct composition is a sum over the original free classes, with the same integral outer coefficients. Applying \eqref{eq:level-direct-cost} to the products of its kernels is justified by the ultrametric inequality in these class coordinates.
\end{proof}

\begin{proposition}\label{prop:level-chain-gauge}
Under the hypotheses of Proposition~\ref{hyp:level-gluing}, at $\iota\mid N$, the restricted composite upper lift on $M'_\iota\cap X^{\rm ram}$ has gauge at most $N^{2mfb}$ for every allowed twist.
\end{proposition}
\begin{proof}
Equations~\eqref{eq:level-primitive} and \eqref{eq:level-commutation} give for each pair
\begin{align*}
 G_i&=g_i C_{2i}U_{2i+2} A_{2i+1} A_{2i}\\
 &=g_i C_{2i}\gamma_{2i+1}\gamma_{2i} A_{2i+1}A_{2i}U_{2i}.
\end{align*}
In the composition, commute $U_{2i+2}$ through all $2i+2$ preceding direct edges, using \eqref{eq:level-commutation}. The ramified and level conditions persist, so induction gives
\begin{equation}\label{eq:level-chain-scalar}
 G_{m/2-1}\cdots G_0 v=\left(\prod_{i=0}^{m/2-1}\left(g_iC_{2i}\prod_{j=0}^{2i+1}\gamma_j\right)\right)A_{m-1}\cdots A_0U_0^{m/2}v.
\end{equation}
For the first factor of $g_i$, every contributing place $\tau$ has a character value on the conjugate determinant of $N$ of absolute value at most $N^{2b}$ at $\iota$. The half-density has absolute value at most one. The second factor uses the complementary places, so the product satisfies $|g_i|_\iota\le\prod_{\tau\in\Phi}N^{2b}=N^{2fb}$. Each $C_{2i}$ is a unit and $|\gamma_j|_\iota\le1$ by \eqref{eq:level-gamma}. Hence the absolute value of the scalar in \eqref{eq:level-chain-scalar} is at most $N^{mfb}$. Since $U_0^{m/2}v\in L^L$ by definition of $M'_\iota$, the $m$ estimates \eqref{eq:level-direct-cost} give the other factor $N^{mfb}$.

Finally, let $\mathcal B$ be the tensor product of the integral branching maps, and let $v_\tau=v_N(\iota\tau(\bar\pi_N))$. The branching identity at the last coordinate gives, at the modified gauge, a factor $N^{-\sum_{\tau\in\Phi}v_\tau b_\tau}$ multiplying the target gauge. The scalar $c$ has exactly this valuation, i.e. $cN^{\sum_{\tau\in\Phi}v_\tau b_\tau}$ is an $N$-unit. More explicitly, if $V$ is the input value at $(g,1)$ then
\[
 \mathcal B R_X(A_\iota(((g,1)\delta_m)^{-1}))\iota V
 =N^{-\sum_{\tau\in\Phi}v_\tau b_\tau}R_Y(A_\iota(g^{-1}))\mathcal B\iota V.
\]
Multiplication by the indicated unit and integrality of $\mathcal B$ bound the gauge of $c\mathcal B V$ by the modified gauge of $V$. This proves the estimate after restriction. The final branching scalar and its character are those of Theorem~\ref{thm:integral-branching} and the terminal restriction used in Proposition~\ref{prop:restricted-sum}. Since the unglued tensor with direct insertions is jointly invariant, the class-sum argument of the preceding proposition applies to the entire composition; the outer coefficients are integral at $N$. Thus this estimate holds on the original glued tensor. No bound on the number of its summands is charged at this prime.
\end{proof}

\subsection{The simultaneous carrying submodule}
\begin{theorem}\label{thm:local-carry}
Assume Theorem~\ref{hyp:seesaw} and Propositions~\ref{hyp:local-jet-identification} and \ref{hyp:mark-balance}, the specified source and stage weights, and the normal form of Proposition~\ref{prop:cm-normal-form}. Use the prescribed strong datum of Theorem~\ref{hyp:seesaw}, as in Proposition~\ref{hyp:level-gluing}. For each $\iota\mid p$ there is $P_\iota\subseteq M_\iota^S$ with colength exponent at most $d_X E_p$ on which the composite upper lift has gauge at most $p^{E_p-\operatorname{gain}(p)}$ at every allowed twist. The module is independent of the twist and the translate.
\end{theorem}
\begin{proof}
For an inert nonexceptional prime use $P_\iota=M_\iota^S$. Multiply the stage gauge bounds and use \eqref{eq:unmarked-stage}; the exponent is at most $m\operatorname{coll}(p)+faL^2/p-\operatorname{gain}(p)\le E_p-\operatorname{gain}(p)$ by Lemma~\ref{lem:collision-bound}. Integral sums do not increase the maximum gauge. At $p=d$, Proposition~\ref{prop:ramified-deduction} gives the same bound for sufficiently large $x$, since $d$ is fixed.

For an exceptional prime take $P_\iota=X^{\rm ram}\cap(Y^mM_\iota+p^{j_p}M_\iota)$. Proposition~\ref{prop:marked-colength} gives the required row matrix on the integral ramified lists by intersection. Lemma~\ref{lem:marked-gauge} gives the gauge bound on the first summand. On the second summand, \eqref{eq:unmarked-stage} gives exponent $-j_p+m\operatorname{coll}(p)+faL^2/p-\operatorname{gain}(p)\le E_p-\operatorname{gain}(p)$ by Lemma~\ref{lem:collision-bound}. The ultrametric inequality treats their sum. At $N$ intersect $M'_\iota$ with $X^{\rm ram}$, apply Propositions~\ref{prop:level-pullback} and \ref{prop:level-chain-gauge}, and use $\operatorname{gain}(N)=0$. At all remaining primes use $M_\iota^S$: Proposition~\ref{hyp:local-jet-identification} and \eqref{eq:cm-general-derivative} give gauge at most one, and both error and gain vanish. None of these choices depends on the twist.
\end{proof}

\subsection{Good translates and the integral projection}\label{sec:good-projection}
Use the finite group $H$, the principal level at the chosen places above $M$, and the good isotypic projection $e_0$ of Section~\ref{sec:seesaw}. Let $K_H$ denote the integral group mapping onto $H$, and take lifts $k_h\in K_H$ for $h\in H$. The lower chain embeddings extend a point $k$ by the identity on the successive added subspaces; write $\jmath(k)$ for the terminal point.

At a place of $M$ the point datum on each lower arrow is the indicator of $x_0+\mathfrak m_\vartheta\Lambda_0$, with $x_0$ the integral inclusion of the source and $\Lambda_0$ the integral matrix lattice. The twisting modulus is prime to $M$, so this indicator is that of $\Lambda_0$ at that place. The substitution for the integral pair $(k,k\oplus1)$ is
\[
 X\longmapsto(k\oplus1)^{-1}Xk,
 \qquad (k\oplus1)^{-1}x_0k=x_0,
 \qquad (k\oplus1)^{-1}\Lambda_0 k=\Lambda_0.
\]
The signed local action fixes the vacuum up to the unit splitting character on integral points. In the coherent model we use the vacuum line and the integral actions at the actual chosen places, as in Theorem~\ref{hyp:seesaw}. Changing the source integration variable by right multiplication by $k$ gives for one arrow $\Theta_j(R(k)z)=\xi_j(k)R(k\oplus1)\Theta_j(z)$ with $|\xi_j(k)|_\iota=1$. Iterating yields
\[
 \Theta_\vartheta(R(k)z)=\xi_\vartheta(k)R(\jmath(k))\Theta_\vartheta z,
 \qquad |\xi_\vartheta(k)|_\iota=1.
\]
Here the unit factor permits any of the compatible integral splittings; equality of the splitting characters with one is unnecessary for the integrality assertion.

\begin{lemma}\label{lem:good-projection-integral}
Assume the lower-arrow vacuum conditions of Theorem~\ref{hyp:seesaw}. If $c\Theta_\vartheta z$ is integral at $\iota$ then $c\Theta_\vartheta(|H|e_0R(k_s)z)$ is integral at $\iota$, for every $s\in H$ and every allowed twist prime to $M$.
\end{lemma}
\begin{proof}
Let $\mathcal C_{\rm good}$ denote the irreducible characters defining the good isotypic summands. The central idempotent satisfies
\[
 |H|e_0=\sum_{h\in H}a_hh,\qquad
 a_h=\sum_{\chi\in\mathcal C_{\rm good}}\chi(1)\chi(h^{-1}).
\]
Every $a_h$ is an algebraic integer because the eigenvalues of a finite-order matrix are roots of unity. Thus
\[
 c\Theta_\vartheta(|H|e_0R(k_s)z)
 =\sum_{h\in H}a_h\xi_\vartheta(k_h k_s)R(\jmath(k_hk_s))(c\Theta_\vartheta z).
\]
For an integral point $k'$, the gauge of $R(k')F$ at $g$ uses the vector
\[
 R(A_\iota(g^{-1}))\iota F(gk')
 =R(A_\iota(k'))R(A_\iota((gk')^{-1}))\iota F(gk').
\]
The matrix $R(A_\iota(k'))$ preserves the integral Weyl lattice. All summands in the preceding projection identity are integral, and the ultrametric inequality proves the claim.
\end{proof}

\subsection{Common normalization and integral matrices}\label{sec:normalized-source}
Use the fixed maps of Section~\ref{sec:seesaw} and put
\begin{equation}\label{eq:common-source-maps}
 A_s=c_B((E_p)_p)c_{\rm ss}^{-1}P_s,
\end{equation}
with $c_B$ as in \eqref{eq:prime-normalization}. At $\iota\mid p$, the absolute value of $c_B((E_p)_p)$ equals $p^{\lfloor\operatorname{gain}(p)-E_p\rfloor}$. The seesaw identity and Theorem~\ref{thm:local-carry} therefore give an integral value after multiplication by $c_B$, since the sum of the two exponents is at most zero. Lemma~\ref{lem:good-projection-integral} then gives $A_s(P_\iota)\subseteq V_\iota^{\rm int}$ for every $s$, with the intersection over all allowed twists in \eqref{eq:common-integral-module}.
\begin{corollary}\label{cor:common-carry}
A finite list of images of integral ramified source forms under $A_s$, $s\in\mathcal S$, has denominator bound
\begin{equation}\label{eq:target-denominator}
 \delta\le|\mathcal S|d_XfaL^3
\end{equation}
under these hypotheses.
\end{corollary}
\begin{proof}
For each image fix one source and translate. Partition the indices by this translate. At $\iota\mid p$, Theorem~\ref{thm:local-carry} gives one row matrix on each block, with valuation at most $d_X E_p$. Linearity of $A_s$ and the previous integrality argument put its images in $V_\iota^{\rm int}$. Form the block diagonal matrix in the original order. Its determinant valuation is at most $|\mathcal S|d_X E_p$. Lemma~\ref{lem:arithmetic-error-budget} gives the sum bound. No step chooses a different matrix for a different twist or deletes a row from an existing matrix.
\end{proof}

\begingroup
\begingroup
\subsection{The scale at \texorpdfstring{$M$}{M} and the parity of the ranks}\label{f2:sec:scale-parity}
Proposition~\ref{hyp:local-jet-identification} fixes the scale $\pi_Mj_*$ with translation denominator $\bar\pi_M$. We compare its individual derivatives with those at $\bar\pi_Mj_*$ and record the local integrality conditions for each scale.
\begin{proposition}[The scale at $M$]\label{f2:prop:M-scale}
Use Theorem~\ref{hyp:cm-model}. Let $p\in\{p_0,p_1\}$, let $\iota$ be a finite embedding over $p$, and let $F$ be a combination, integral at $\iota$, of translates of $s^nV_0$ by points $y$.
\begin{enumerate}[label=(\roman*)]
\item If $\pi_My\in\mathfrak a_0^n$ above $p$ for every such $y$, then $|P_0(\partial)J(\bar\pi_Mj_*,F)(0)|_\iota\le1$ for every integral homogeneous polynomial $P_0$.
\item Let $\mathfrak p$ be the prime of $K$ above $p$ which contains $\pi_M$. If $\iota$ induces $\mathfrak p$ on $K$ and $\delta\in\mathcal O_K$ lies in $\bar{\mathfrak p}$, then $|\bar\pi_M/(\bar\delta d)|_\iota\ge p$.
\end{enumerate}
\end{proposition}
\begin{proof}
For (i) apply Theorem~\ref{hyp:cm-product} with $\delta=\pi_M$ and $c=\bar\pi_M$. The bound \eqref{eq:cm-general-derivative} is $|\bar\pi_M/(\bar\pi_Md)|_\iota^h=|d|_\iota^{-h}$, and $d$ is a unit at $p$. For (ii), the norm $\pi_M\bar\pi_M=p_0p_1$ and the distinctness of $p_0$ and $p_1$ show that $\pi_M$ has valuation one at $\mathfrak p$ and valuation zero at $\bar{\mathfrak p}$. Hence $\bar\pi_M$ is a unit at $\mathfrak p$ and $|\bar\pi_M|_\iota=1$. The element $\bar\delta$ lies in $\mathfrak p$, so $|\bar\delta|_\iota\le p^{-1}$.
\end{proof}
Part (ii) shows that Theorem~\ref{hyp:cm-product} gives a constant larger than one at the embeddings over $\mathfrak p$ when the translation points have a pole at a prime of $E$ above $\bar{\mathfrak p}$, for every choice of the level $\delta$. The hatted matrix therefore has gauge at most one directly through \eqref{eq:cm-general-derivative} when its translation points become integral after multiplication by $\pi_M$. The chosen actual matrix instead uses the conjugate pair $c=\pi_M$, $\delta=\bar\pi_M$.

\begin{lemma}[Parity of the ranks]\label{f2:lem:even-ranks}
The ranks $n_j=k+j(t_0+1)$, $0\le j\le m$, are even.
\end{lemma}
\begin{proof}
By \eqref{eq:scale-choices}, $k=r+1-m$ and $t_0+1=5r+1$, where $r$ is a power of three and $m$ is a power of two with $m\ge2$. Both integers are even.
\end{proof}
Lemma~\ref{f2:lem:even-ranks} is the parity used after \eqref{eq:level-pair-action} and in Proposition~\ref{hyp:mark-balance}. Since the restriction $\upsilon_1$ of the splitting character has base change $\upsilon^2$, the space characters of the rank twists at $n_j$ and $n_{j+1}$ are both $(\nu_{j+1}\vartheta^{j+1})_{\rm BC}$, and the splitting character does not have to be unramified at the places of $\Lambda$ or above $N$.

\subsubsection{The two scales at \texorpdfstring{$M$}{M} and the prime two}\label{f2:sec:M-exchange}
Sections~\ref{sec:cm-kernels} and~\ref{sec:marked-transfer} both use the scale $\pi_Mj_*$ for standard data of level $\bar\pi_M$. The alternative hatted matrices use $\bar\pi_Mj_*$. The two scales differ by the element
\[
 u_M=\bar\pi_M/\pi_M\in K .
\]
\begin{proposition}[Exchange of the two scales at $M$]\label{f2:prop:M-exchange}
\begin{enumerate}[label=(\roman*)]
\item One has $u_M\overline{u_M}=1$ and $|\sigma(u_M)|=1$ for every $\sigma\in\operatorname{Aut}(\C)$. The element $u_M$ is a unit at every finite embedding which does not lie over $p_0p_1$. For $p\in\{p_0,p_1\}$ let $\mathfrak p$ be the prime of $K$ above $p$ which contains $\pi_M$. Then $|u_M|_\iota=p$ if $\iota$ induces $\mathfrak p$ on $K$ and $|u_M|_\iota=p^{-1}$ if $\iota$ induces $\bar{\mathfrak p}$.
\item For every $F$ in the span of the finite vacuum translates and every homogeneous polynomial $P_0$ of degree $h$,
\[
 P_0(\partial)J(\bar\pi_Mj_*,F)(0)=u_M^{\,h}\,P_0(\partial)J(\pi_Mj_*,F)(0).
\]
\item Use Theorem~\ref{hyp:cm-model}. Let $p\in\{p_0,p_1\}$, let $\iota$ be a finite embedding over $p$, and let $F$ be a combination, integral at $\iota$, of translates of $s^nV_0$ by points $y$ with $\bar\pi_My\in\mathfrak a_0^n$ above $p$. Then for every integral homogeneous polynomial $P_0$ of degree $h$
\[
 |P_0(\partial)J(\pi_Mj_*,F)(0)|_\iota\le1,\qquad |u_M^{-h}P_0(\partial)J(\bar\pi_Mj_*,F)(0)|_\iota\le1 .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The first identity is clear, and $\sigma(u_M)$ is $u_M$ or $\overline{u_M}$ because $K$ is an imaginary quadratic field, so $|\sigma(u_M)|^2=u_M\overline{u_M}=1$. The norm $\pi_M\bar\pi_M=p_0p_1$ shows that $\pi_M$ and $\bar\pi_M$ are units away from $p_0p_1$. The valuations at $\mathfrak p$ and $\bar{\mathfrak p}$ were computed in the proof of Proposition~\ref{f2:prop:M-scale}: $\pi_M$ has valuation one at $\mathfrak p$ and zero at $\bar{\mathfrak p}$, and $\bar\pi_M$ has valuation zero at $\mathfrak p$ and one at $\bar{\mathfrak p}$.

(ii) By definition $J(c,F)(Z)=S_F(cZ)$. Hence $P_0(\partial)J(c,F)(0)=c^hP_0(\partial)S_F(0)$ for a homogeneous $P_0$ of degree $h$, and the quotient of the two values of $c$ is $u_M$.

(iii) Apply Theorem~\ref{hyp:cm-product} with $\delta=\bar\pi_M$ and $c=\pi_M$. The bound \eqref{eq:cm-general-derivative} is $|\pi_M/(\pi_Md)|_\iota^h=|d|_\iota^{-h}=1$, since $d$ is a unit at $p$. The second inequality follows from (ii).
\end{proof}
By \eqref{eq:cm-indicators} the indicators of the residue classes modulo $(\pi_M)$ lie in the span of the vacuum translates with denominator $\bar\pi_M$. The Fourier coefficients in this expansion need not be integral; their denominators are treated in Lemma~\ref{f2:lem:indicator-translate} below. In the split Schr\"odinger model these data are the functions supported on $L_w$ and constant modulo $\pi_ML_w$. The translates of the vacuum by points with denominator $\pi_M$ are the indicators of the cosets $x+L_w$ with $x\in\pi_M^{-1}L_w$. The two spaces meet in the line of the vacuum. A change of the representatives of the translation points modulo the lattice therefore does not change the level, and the modulus of the cuts decides which of Proposition~\ref{f2:prop:M-scale}(i) and Proposition~\ref{f2:prop:M-exchange}(iii) applies. The cut expansion after Theorem~\ref{hyp:seesaw} uses the integer $M^{fn_m^2}$. For a lattice $\Lambda$ of rank $n_m^2$ over $\mathcal O_E$ this is the index of $\pi_M\Lambda$ and of $\bar\pi_M\Lambda$, and the index of $M\Lambda$ is its square.

The prime two does not lie in $\mathscr P$, since $-d\equiv1\pmod8$, and
\eqref{eq:allowable-errors} gives $E_2=0$.
Proposition~\ref{hyp:local-jet-identification} gives level one there.
With $\delta=1$, \eqref{eq:cm-general-derivative} bounds the gauge by one,
since $\pi_M$, $\bar\pi_M$ and $d$ are units at two.

\endgroup

\begingroup
We compare coset indicators with finite vacuum translates, retaining their Fourier denominators. Throughout, $p\in\{p_0,p_1\}$, $\mathfrak p$ is the prime of $K$ above $p$ containing $\pi_M$, and $\iota$ is a finite embedding over $p$. The element $d$ in \eqref{eq:cm-general-derivative} is a unit at $p$.

\paragraph{Indicators and translates.}
Theorem~\ref{hyp:cm-product} concerns combinations of translates of the vacuum whose coefficients are integral at $\iota$. The cuts use indicators of cosets. The two bases differ by a finite Fourier transform.
\begin{lemma}[Indicators and translates]\label{f2:lem:indicator-translate}
Let $A$ be a finite abelian group of order $D_{\rm cut}$, let $(I_T)_{T\in A}$ be the indicators of its points, and let $(\chi_y)_{y\in\widehat A}$ be its characters. Let $\mathcal O_\iota$ be a subring of a field of characteristic zero which contains the values of the characters.
\begin{enumerate}
\item[(i)] $\chi_y=\sum_T\chi_y(T)I_T$ and $I_T=D_{\rm cut}^{-1}\sum_y\overline{\chi_y(T)}\chi_y$.
\item[(ii)] A function $F=\sum_Tc_TI_T$ is a combination of the characters with coefficients in $\mathcal O_\iota$ if and only if $D_{\rm cut}^{-1}\sum_Tc_T\overline{\chi_y(T)}\in\mathcal O_\iota$ for every $y$. This implies $c_T\in\mathcal O_\iota$ for every $T$.
\item[(iii)] If $c_T\in\mathcal O_\iota$ for every $T$, then $D_{\rm cut}F$ is a combination of the characters with coefficients in $\mathcal O_\iota$. The factor $D_{\rm cut}$ cannot be improved in general: the coefficients of $I_0$ are all equal to $D_{\rm cut}^{-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) is the orthogonality of the characters. The coefficient of $\chi_y$ in $F$ is $D_{\rm cut}^{-1}\sum_Tc_T\overline{\chi_y(T)}$ by (i), which gives the first assertion of (ii), and $c_T=\sum_y\hat c_y\chi_y(T)$ gives the second. (iii) follows from (ii).
\end{proof}
By \eqref{eq:cm-indicators} the translates of the vacuum by the points of denominator $\bar\pi_M$ are, in the split Schr\"odinger model above $p$, the characters of the residue group modulo $(\pi_M)$ up to roots of unity, and the functions supported on $L_w$ and constant modulo $\pi_ML_w$ are the functions on this group. Lemma~\ref{f2:lem:indicator-translate} therefore applies with $A$ the residue group and $D_{\rm cut}$ its order, a power of $p$. A datum whose coefficients in the basis of the coset indicators are integral at $\iota$ is $D_{\rm cut}^{-1}$ times a combination of translates with integral coefficients, and \eqref{eq:cm-general-derivative} then gives
\begin{equation}\label{f2:eq:indicator-loss}
 |P_0(\partial)J(cj_*,F)(0)|_\iota\le|D_{\rm cut}|_\iota^{-1}\,|c/(\bar\delta d)|_\iota^h .
\end{equation}
The bound without the factor $|D_{\rm cut}|_\iota^{-1}$ needs the stronger integrality of Lemma~\ref{f2:lem:indicator-translate}(ii). The expansion of a coset indicator displayed after Theorem~\ref{hyp:seesaw} is Lemma~\ref{f2:lem:indicator-translate}(i), with $D_{\rm cut}=[\Lambda:\mathfrak m\Lambda]$.

\paragraph{Level one.}
\begin{proposition}[Level one at $M$]\label{f2:prop:level-one-M}
Use Theorem~\ref{hyp:cm-product}. Let $F$ be a combination, integral at $\iota$, of translates of $s^nV_0$ by points $y$ with $y\in\mathfrak a_0^n$ above $p$. Then for every $c\in K^\times$ and every integral homogeneous polynomial $P_0$ of degree $h$
\[
 |P_0(\partial)J(cj_*,F)(0)|_\iota\le|c|_\iota^h .
\]
For $c=\bar\pi_M$ the right side is $1$ if $\iota$ induces $\mathfrak p$ and $p^{-h}$ if $\iota$ induces $\bar{\mathfrak p}$. For $c=\pi_M$ the two values are exchanged.
\end{proposition}
\begin{proof}
Apply \eqref{eq:cm-general-derivative} with $\delta=1$. The valuations of $\pi_M$ and $\bar\pi_M$ are those of Proposition~\ref{f2:prop:M-exchange}(i).
\end{proof}
The point datum of Section~\ref{sec:good-projection} at a place of $M$ is the indicator of the integral matrix lattice, which is the vacuum. It has level one, and Proposition~\ref{f2:prop:level-one-M} applies to it. For data of level one, both scales therefore give gauge at most one with $\delta=1$.

\endgroup

\endgroup

\subsubsection*{Transport of the standard jet estimate}
\label{sec:native-standard-gauge}
We prove the local transport for the kernels fixed in Proposition~\ref{hyp:local-jet-identification}. The kernel on $X_j\to X_{j+1}$ uses the column multiplicities of that arrow, the determinant exponents of its two endpoints, the source level, and the two rank twists of $\nu_{j+1}\vartheta^{j+1}$. Its derivative scale is $\pi_Mj_*$, and the admissible translation denominator is $\bar\pi_M$. Throughout we use these choices and the scalar $c_{\rm ss}$ fixed by the common seesaw of Theorem~\ref{hyp:seesaw}.

Fix an embedding $\iota$ above $p$, and a Hom space of source rank $n$ and target rank $n'$. Let $\mathcal L$ be its finite vacuum lattice. For a nonzero $\delta\in\mathcal O_K$, define $S_\delta$ to be the $\mathcal O_\iota$-span of the translates $H(t)V_{\rm int}$ with $\delta t\in\mathcal L$ above $p$. Here $H$ is the signed finite Heisenberg operator, and $V_{\rm int}$ includes the common algebraic vacuum normalization. The coefficient field of this span is viewed in the chosen embedding. Let $\rho_X$ and $\rho_Y$ denote the two full weight representations, including determinant twists, and let $J_c(F)$ denote the Schur derivative matrix at scale $cj_*$ of a finite datum $F$. For a finite pair of unitary points $(g,h)$, the kernel is
\[
 K_F(g,h)=J_c(\omega_{a,b}(g,h)F),
\]
where $\omega_{a,b}$ is the pair action with the two rank-twisted characters. The literal differential formula and the full rational covariance of this kernel were proved in Proposition~\ref{hyp:local-jet-identification}. The following two arguments concern its integral standard module and transported point gauges and do not use the gauge conclusion of that proposition.

\begin{lemma}[Stability of the standard data]\label{nat:lem:standard-stability}
For the signed model of Theorem~\ref{hyp:cm-model} with the prescribed algebraic pair characters, the action $\omega_{a,b}(g,h)$ preserves $S_\delta$ whenever both $g,h$ and their inverses are integral above $p$.
\end{lemma}
\begin{proof}
Let $A$ be the action of the pair on the Hom space, and put $I=[\mathcal L:\mathcal L\cap A^{-1}\mathcal L]$. For the unit vacuum $V_0$, the finite signed formula gives
\[
 \omega(A)V_0=\frac{\Delta_f(A)}{I}
  \sum_{z\in\mathcal L/(\mathcal L\cap A^{-1}\mathcal L)}H(Az)V_0.
\]
The same formula holds for $V_{\rm int}$ by linearity. Since $A$ preserves $\mathcal L$ above $p$, the local factors of $I$ above $p$ equal one, and $p\nmid I$. The multiplier $\Delta_f(A)$ is a $p$-adic unit. Indeed it is a product of the half-density factors of the lattice indices and algebraic splitting-character values on determinant ideles. The indices at places not above $p$ are powers of residue characteristics different from $p$. For the determinant character, choose an ideal-class exponent $h_0$ and write the $h_0$-th power of its determinant idele as a principal idele times an integral idele. The principal generator and its conjugates are units above $p$, because the original idele is integral invertible there. Its infinite weight monomial is therefore a unit at $\iota$. The character of the remaining integral idele has finite order. This proves the unit assertion after taking the $h_0$-th root. The additional pair characters satisfy the same argument, including when their tame part is nontrivial.

For a generator $H(t)V_{\rm int}$ of $S_\delta$, use covariance to move $H(t)$ through the action. The resulting finite sum has terms $H(A(t+z))V_{\rm int}$ and unit phase coefficients, together with the unit multiplier just calculated. At every place above $p$,
\[
 \delta A(t+z)=A(\delta t+\delta z)\in\mathcal L.
\]
All its terms therefore lie in $S_\delta$. Since the coefficients are integral, so does the sum. Apply the same argument to the inverse pair to obtain preservation in both directions.
\end{proof}

For a point $g$, let $\|v\|_{\iota,g}$ denote its transported gauge. It is invariant under simultaneous rational action on $g,v$, and right multiplication of $g$ by an integral invertible matrix above $p$ does not change it. These two properties follow from the inverse transport in \eqref{eq:transported-value} and the integral matrices for the full weight representation. We give the exact reduction to a matrix estimate, also in the case of the marked diagonal matrix.

\begin{lemma}[Diagonal transport of Schur derivatives]\label{nat:lem:diagonal-transport}
Let $x_0,y_0$ be integral invertible target points above $p$. Let $D_0$ be a target point whose weight embeddings are diagonal, with entries $u_{\tau,b}$. In the full Weyl coordinates put
\[
 w_{i'}(u)=\prod_{\tau\in\Phi}\Big|\prod_b u_{\tau,b}\Big|_\iota^{e'_{\tau}}
  \prod_{\tau\in\Phi}\prod_{C\text{ in the diagram at }\tau}\prod_{b\in i'(C)}|u_{\tau,b}|_\iota,
\]
where $e'_\tau$ is the target determinant exponent and $i'$ is a target filling. Suppose that, for every $F\in S_\delta$ and every pair of source and target indices $i,i'$,
\[
 w_{i'}(u)|\iota(J_c(F)_{i'i})|_p\le B_0.
\]
Then the datum $\omega_{a,b}(1,x_0D_0y_0)F$ raises the original source and target gauges by at most $B_0$, for every $F\in S_\delta$.
\end{lemma}
\begin{proof}
Use the weak approximation of the two rational unitary groups. Given finite points $g,h$, choose rational $\gamma,\epsilon$ so that $g_1=\gamma g$ and $h_1=\epsilon hx_0D_0$ are integral invertible above $p$, and $D_0h_1D_0^{-1}$ is also integral invertible there. For the second choice, the allowed local set is the intersection of an integral compact subgroup and its conjugate by $D_0$, translated by the inverse of $hx_0D_0$. This is nonempty and open, so the rational approximation in the Cayley chart used above applies. Put
\[
 F'=\omega_{a,b}(g_1,h_1y_0)F,\qquad v'=\rho_X(\gamma)v.
\]
Lemma~\ref{nat:lem:standard-stability} gives $F'\in S_\delta$. The rational covariance of the definite Schur kernel, including the determinant character, gives the equality of gauges
\[
 \|K_{\omega_{a,b}(1,x_0D_0y_0)F}(g,h)v\|_{\iota,h}
 =\|J_c(F')v'\|_{\iota,\epsilon h}.
\]
Since $\epsilon h=h_1D_0^{-1}x_0^{-1}=D_0^{-1}(D_0h_1D_0^{-1})x_0^{-1}$, the gauge on the right is the gauge at $D_0^{-1}$. The matrix of the operator from the unit source gauge to this moved gauge is
\[
 \rho_Y(D_0)\,\iota(J_c(F')).
\]
The diagonal action on the Weyl fillings multiplies its $i'$-th row by the monomial whose absolute value is $w_{i'}(u)$. This follows by applying the diagonal matrix to each column minor and then including the determinant twist. The entry bound therefore gives
\[
 \|J_c(F')v'\|_{\iota,D_0^{-1}}\le B_0\|v'\|_{\iota,1}
   =B_0\|v\|_{\iota,g}
\]
by the ultrametric inequality. This proves the claim at all finite points. The argument uses the same two rational covariance identities for all $F$ and all source vectors.
\end{proof}

Taking $D_0=1$ gives the ordinary standard-data estimate. If the common derivative degree is $B_j$, Theorem~\ref{hyp:cm-product} gives the entry bound
\[
 |\iota(J_c(F)_{i'i})|_p\le |c/(\bar\delta d)|_\iota^{B_j}.
\]
The integral Schur coordinates are used here: the entries are the homogeneous differential operators on the actual normalized jet, including the full source and target weight spaces. At an exceptional prime, Theorem~\ref{thm:charged-schur} gives the stronger entry bound after the diagonal row charge. Lemma~\ref{nat:lem:diagonal-transport} transfers that bound without a dimension factor. This is the local passage from the charged calculation to the actual finite kernel. For the global stage, its class sum is linear in the source values; joint invariance permits a common set of representatives, and the free-level condition removes every reciprocal stabilizer factor. Thus the same gauge bound holds for the stage acting on forms.

For a strong datum in the native convention the translations vanish outside $M\operatorname{Nm}\mathfrak q(\vartheta)$, and $\bar\pi_M$ times each translation is integral away from $\operatorname{Nm}\mathfrak q(\vartheta)$. Opening the $N$-gluing only adds translations at $N$, with the same integral coefficients, by the finite expansion of Section~\ref{sec:marked-transfer}. At an allowed prime $p\nmid MN$, each opened translation is integral above $p$, so $\delta=1$ is available. This includes the prime two: the factor $m$ is not a translation denominator there. At $p\mid M$ use $\delta=\bar\pi_M$ and $c=\pi_M$ in the preceding derivative bound. Its right side is one. The final restriction matrix has integral entries, and its scalar involving $\pi_N$ is a unit away from $N$. This proves the ordinary finite transport for the native common upper chain.

The finite cut tensor, terminal restriction and lower chain are those matched in the common seesaw. Thus the carrying estimate applies to its original $c_{\rm ss}$ and its original list, at the scale $\pi_Mj_*$ used throughout Section~\ref{sec:marked-transfer}.

\section{Integral source frames and the upper kernel}\label{sec:upper-determinant}

\subsection{Short integral source forms}\label{sec:short-source}
Put $h=N-1$ and let $\mathcal W_N$ be the set of the $f$ chosen places over $N$. For each $w\in\mathcal W_N$, choose the norm-one finite idele $z_w$ whose component at $w$ is a unit generating $\mathbb F_N^\times$ modulo $w$, whose conjugate component is its conjugate inverse, and whose remaining components equal one. These scalar ideles commute with $K_X$. Define
\[
 K_X^+:=K_X\langle z_w:w\in\mathcal W_N\rangle,
 \qquad C_N:=K_X^+/K_X\cong\prod_{w\in\mathcal W_N}\Z/h\Z.
\]
Both principal congruence conditions remain in force at the enlarged level. Choose representatives $g_c$ for the classes at level $K_X^+$, with $c\in\mathcal C^+$. If two points of the fiber over $c$ coincide at level $K_X$, then
\[
 g_c\prod_{w\in\mathcal W_N}z_w^{j_w}
 =\gamma g_c\prod_{w\in\mathcal W_N}z_w^{j'_w}u,
 \qquad u\in K_X,\quad \gamma\in U_k(F).
\]
Thus $g_c^{-1}\gamma g_c\in K_X^+$, so Lemma~\ref{lem:free-level} gives $\gamma=1$. Reduction at each chosen place gives $j_w=j'_w\pmod h$. Evaluating the forms at the representatives in these fibers identifies the source with
\[
 X\cong\bigoplus_{c\in\mathcal C^+} W\otimes_\C
                     \bigotimes_{w\in\mathcal W_N}\C[\Z/h\Z],
\]
where $W$ is the tensor product of the prescribed one-row Weyl value spaces.

For a valuation ring $\mathcal O_\iota$ as in Section~\ref{sec:integral-petersson}, the same identification holds with the transported value lattices: if $z=\prod_{w\in\mathcal W_N}z_w^{j_w}$, then
\[
 R(A_\iota((g_cz)^{-1}))=R(A_\iota(z^{-1}))R(A_\iota(g_c^{-1})).
\]
The first factor and its inverse preserve the integral Weyl lattice. At infinity, the source norm in class coordinates has stabilizer weight one. Choosing all representatives in the fiber with the same infinite coordinate makes the translations permute the value coordinates. This choice also preserves the conjugate metrics in the transported model whenever the conjugate source metrics use those class coordinates.

\begin{lemma}[Integral ramification projection]\label{lem:ramified-augmentation}
In each of the above transported coordinate lattices, the intersection of the augmentation kernels equals the image of $\prod_{w\in\mathcal W_N}(1-R(z_w))$. In particular,
\[
 d_S=d_X(1-h^{-1})^f\ge d_X(1-f/h).
\]
\end{lemma}
\begin{proof}
For any coefficient module $W_0$ over a valuation ring, define $\epsilon:W_0[\Z/h\Z]\to W_0$ by $\epsilon(\sum_{j=0}^{h-1}a_j z^j)=\sum_{j=0}^{h-1}a_j$. If $\epsilon(a)=0$, set $b_i=\sum_{j=0}^i a_j$ for $0\le i<h$. Since $b_{h-1}=0$, the cyclic convention $b_{-1}=b_{h-1}$ gives
\[
 (1-z)\sum_{i=0}^{h-1}b_i z^i
 =\sum_{i=0}^{h-1}(b_i-b_{i-1})z^i=\sum_{i=0}^{h-1}a_i z^i.
\]
Conversely $\epsilon(1-z)=0$. The section $a\mapsto a z^0$ splits the augmentation sequence. Distributing the tensor product over the resulting direct sums, the kernel in each factor consists of the summands containing that factor's augmentation kernel. Their intersection consists of the tensor product of all the augmentation kernels. Over $\C$ its dimension is $(h-1)^f$ in each tensor factor $\C[C_N]$, whereas the dimension of $\C[C_N]$ is $h^f$. Bernoulli's inequality gives the asserted lower bound.
\end{proof}

\begin{lemma}[Short vectors in a definite class lattice]\label{lem:completion-short-bases}
Let $g\in U_u(\mathbb A_{F,f})$ for the standard definite Hermitian space of rank $u$. Put $N_0=q_1d$. There exists $Y\in\operatorname{GL}_u(E)$ with $g^{-1}Y\in M_u(\widehat{\mathcal O}_E)$ and
\[
 |\tau(Y_{ij})|\le fuN_0
 \qquad(\tau:E\hookrightarrow\C,\ 1\le i,j\le u).
\]
\end{lemma}
\begin{proof}
Take $L_g=E^u\cap g\widehat{\mathcal O}_E^u$ and let $\Lambda$ be its image in $\prod_{\tau\in\Phi}\C^u$, with real Euclidean product $\tfrac12\operatorname{Tr}_{E/\Q}(\bar v^{\mathsf T}w)$. The completions of $L_g$ are the self-dual Hermitian lattices $g_w\mathcal O_{E_w}^u$. Hence $\bar v^{\mathsf T}v\in\mathcal O_F$ for $v\in L_g$, and for $v\ne0$,
\[
 \|v\|^2=\sum_{\tau\in\Phi}\tau(\bar v^{\mathsf T}v)
 \ge f\operatorname{Nm}_{F/\Q}(\bar v^{\mathsf T}v)^{1/f}\ge f.
\]
The rationality and nondegeneracy of the trace pairing identify the Euclidean dual $\Lambda^*$ with the image of a lattice in $E^u$. If $w$ represents a vector of $\Lambda^*$, test the trace pairing against $\alpha v$ for $v\in L_g$, $\alpha\in\mathcal O_E$. This gives
\[
 \bar w^{\mathsf T}L_g\subseteq 2\mathfrak d_E^{-1}\subseteq (2/N_0)\mathcal O_E.
\]
Here $N_0\mathfrak d_E^{-1}\subseteq\mathcal O_E$: in $\Q(\zeta_{N_0})$ the different divides $(N_0)$, by the cyclotomic derivative formula, and the tower formula for the different and contraction of ideals give the same divisibility in $E$. Hermitian self-duality of $L_g$ now implies $N_0w/2\in L_g$. In particular $\lambda_1(\Lambda^*)\ge2/N_0$. Apply Banaszczyk's transference theorem \cite[Theorem~2.1]{Ban93} to the Euclidean lattice of real dimension $2fu$:
\[
 \lambda_{2fu}(\Lambda)\lambda_1(\Lambda^*)\le2fu,
 \qquad \lambda_{2fu}(\Lambda)\le fuN_0.
\]
Thus the vectors of $L_g$ of length at most $fuN_0$ span $E^u$ over $E$: a proper $E$-subspace has real dimension less than $2fu$ after extending scalars to $\mathbb R$. Choose $u$ independent vectors as the columns of $Y$. The defining inclusion for $L_g$ gives the finite integrality; the Euclidean length bounds each complex coordinate.
\end{proof}

Put $a_\tau=a$ for $\tau\in A$ and $a_\tau=0$ otherwise. Write $q_X=\sum_{\tau\in\Phi}a_\tau\le fa$. At each $\tau\in\Phi$ choose the one-row dual monomial basis of degree $a_\tau$ from \eqref{eq:one-row-weyl}, with index set
\[
 \mathcal J_\tau=\{\alpha\in\Z_{\ge0}^{k}:\ \sum_{j=1}^k\alpha_j=a_\tau\}.
\]
For a basis vector $v_{\tau,\alpha}$ the metric satisfies
\[
 \|v_{\tau,\alpha}\|^2=\frac{a_\tau!}{\prod_{j=1}^k\alpha_j!}
 \le \sum_{\beta\in\mathcal J_\tau}\frac{a_\tau!}{\prod_{j=1}^k\beta_j!}=k^{a_\tau}.
\]
In the standard tensor power of $\C^k$ of degree $a_\tau$, identify $v_{\tau,\alpha}$ with the sum of all elementary tensors whose word has content $\alpha$. The summands are orthonormal, so this identification is isometric. The action of a matrix $T$ on the word sums has entries $C_{a_\tau}(T^{\mathsf T})^{\mathsf T}$, by counting the words contributing to any fixed output word. Consequently the one-row representation satisfies
\[
 \|S_{\lambda_\tau}(T)\|_{\lambda_\tau}\le\|T\|_{\mathrm{op}}^{a_\tau}.
\]

For each $c\in\mathcal C^+$ choose $Y_c$ from Lemma~\ref{lem:completion-short-bases} at $g_c$, with $u=k$. Define $w_{c,\alpha}$ for $\alpha\in\prod_{\tau\in\Phi}\mathcal J_\tau$ by
\[
 w_{c,\alpha}:=\bigotimes_{\tau\in\Phi}
       S_{\lambda_\tau}(\tau(\overline{Y_c}))v_{\tau,\alpha_\tau}.
\]
These vectors constitute a basis of the value space because all $Y_c$ are invertible. For $\mathbf j\in\{0,\ldots,h-1\}^{\mathcal W_N}$ let $v_{c,\mathbf j,\alpha}$ be the form with value $w_{c,\alpha}$ at $g_cz$, where $z=\prod_{w\in\mathcal W_N}z_w^{j_w}$, and zero on the other classes. Extend this function by \eqref{eq:form-equivariance}. The source has zero determinant exponent, and its level character is trivial. At any finite embedding $\iota$, the inverse gauge at the nonzero class gives
\begin{align*}
 R(A_\iota((g_cz)^{-1}))\iota(w_{c,\alpha})
 &=R(A_\iota(z^{-1}))
     \bigotimes_{\tau\in\Phi}S_{\lambda_\tau}
       (\lambda_{\tau,\iota}(g_c^{-1}Y_c))v_{\tau,\alpha_\tau}.
\end{align*}
The matrices $g_c^{-1}Y_c$ are integral at every finite place. The integral scalar unit $z^{-1}$ also acts integrally, as do the polynomial substitution matrices. Thus $v_{c,\mathbf j,\alpha}\in M_\iota$ for every $\iota$, by equivariance. A right translation by any $z_w$ preserves this property: the inverse gauge at $g$ differs from the inverse gauge at $gz_w$ by the integral unitary matrix $z_w$. Define
\[
 \mathcal Q:=\left\{\prod_{w\in\mathcal W_N}(1-R(z_w))v_{c,\mathbf j,\alpha}:
        c\in\mathcal C^+,\ \mathbf j\in\{0,\ldots,h-1\}^{\mathcal W_N},\
        \alpha\in\prod_{\tau\in\Phi}\mathcal J_\tau\right\}.
\]
This is one algebraic family independent of the finite embedding and the twist.

\begin{proposition}[Simultaneously integral short source family]\label{prop:common-short-source}
For sufficiently large $x$, the family $\mathcal Q$ spans $X^{\rm ram}$ and is contained in $M_\iota^S$ for every $\iota$. For each $\phi\in\mathcal Q$, each $\sigma\in\operatorname{Aut}(\C)$ and each finite adelic point $g$ of the source,
\[
 \|\phi\|_\sigma^2\le \exp(\tfrac12faL^3),\qquad
 \|\sigma(\phi(g))\|^2\le\exp(\tfrac12faL^3).
\]
\end{proposition}
\begin{proof}
The preceding construction gives integrality and Lemma~\ref{lem:ramified-augmentation} gives spanning. Every conjugate of $Y_c$ has entries of modulus at most $fkN_0$, so $\|\sigma\tau(\overline{Y_c})\|_{\mathrm{op}}\le fk^2N_0$. The class metric has stabilizer weight one. The source scalar translations permute the class coordinates at every conjugate, since the chosen representatives in each fiber differ by those same scalar translations and the level character is trivial. Therefore
\begin{align*}
 \|v_{c,\mathbf j,\alpha}\|_\sigma^2&\le (fk^2N_0)^{2q_X}k^{q_X},\\
 \|\phi\|_\sigma^2&\le 4^f(fk^2N_0)^{2q_X}k^{q_X}.
\end{align*}
Here $f\le x^{12}$, $k\le3x^5$ and $N_0=dq_1\le dx^{12}$. With $d,\varepsilon$ fixed, the logarithm of the last bound is at most
\[
 f\log 4+fa\{2\log(9dx^{34})+\log(3x^5)\}=o(faL^3).
\]
The class norm bounds every individual class value. At an arbitrary point $g=\gamma g_czk_0$ use \eqref{eq:form-equivariance}. The field $E$ is CM and Galois over $\Q$, with central conjugation. Hence $\sigma\tau(\bar\gamma)$ is unitary for each $\tau$, and its one-row representation preserves the rational Gram matrix. The right-level action has unit norm. This proves the pointwise estimate at $g$ as well.
\end{proof}

The common datum fixed in Section~\ref{sec:marked-transfer} is used for both the local carrying and the archimedean estimate. We record its exact normalization before applying the kernel bound.
\begin{proposition}[Identification of the normalized upper datum]\label{hyp:short-upper}
The finite coefficients and the scalar $c_{\rm ss}$ are those of the common integral seesaw of Theorem~\ref{hyp:seesaw}. On each individual vacuum translate, the upper kernel is the Schur differential matrix of Proposition~\ref{hyp:local-jet-identification}, with the original marked CM period, derivative scale $\pi_Mj_*$, integral vacuum, rational Weyl metrics and terminal restriction. For the trivial twist its coefficient sum before the $N$-gluing is at most $B^{3m}$ at every complex conjugate, where $B=M^{fn_m^2}$.
\end{proposition}
\begin{proof}
Use the scalar $c_{\rm ss}$ and the coefficients $\Psi_\vartheta$
constructed in Theorem~\ref{hyp:seesaw}.
Lemmas~\ref{ss:finite-assembly}
and~\ref{ss:global-descent} construct this datum with the
original integral vacua and the same level-$N$ glued tensors.
Their admissible translations have denominator $\bar\pi_M$;
\eqref{ss:eq:coefficient-bound} gives the bound $B^{3m}$
before opening the gluing. The support truncation and the zero branch
are part of that same construction.

Proposition~\ref{hyp:local-jet-identification} identifies each
individual translated kernel with its literal Schur differential
matrix at derivative scale $\pi_Mj_*$, including the factorials,
determinant powers and integral-vacuum scalar. Both calculations
use the original marked CM period, the integral Weyl value
coordinates and their rational Gram metrics. The terminal map is
the original branching map divided by $c_N$.
Thus the finite and archimedean calculations apply to the same datum.
The direct estimate in Section~\ref{sec:native-upper-size} applies
to this matrix.
\end{proof}
Opening the $N$-gluing of this datum adds $N^{f\sum_{i=0}^{m/2-1}n_{2i+1}}$ terms with unit phases. Proposition~\ref{hyp:short-upper} therefore bounds the expanded coefficient sum by
\[
 B^{3m}N^{f\sum_{i=0}^{m/2-1}n_{2i+1}}\le e^{x^{60}}
\]
for large $x$, by $n_j\le x^6$, $f\le x^{12}$, $m<2\sqrt x$ and $\log N\le25mL$. The zero branch obeys the same bound.

\subsubsection*{The conjugate norm of the upper kernel}
\label{sec:native-upper-size}
We estimate the differential matrix of the common datum in Proposition~\ref{hyp:short-upper}, at its fixed CM period, integral vacuum and rational Weyl metrics.

\paragraph{The conjugated vacuum.}
We next prove the one-stage estimate from the normalized CM conjugation and the vacuum bound, using the same kernel as in Section~\ref{sec:native-standard-gauge}. Let $R=n_jn_{j+1}$ and $d_0=fR$. For $\sigma$ fixing $K$, the semilinear map of Lemma~\ref{lem:cm-jet-conj} transports the Taylor coefficients to those of the conjugate coherent section, at scale $t_\sigma$ with $|t_\sigma|^2=\Omega_E^{-1}$. Its finite coordinate multiplier is a unit times a norm-one idele. Factor it into an integral unit and a norm-one idele and remove the latter by a unitary scalar action on the finite space. The integral unit permutes the normalized integral Heisenberg translations; hence the transported vacuum belongs to their one-dimensional fixed space. It follows that the original integral vacuum is sent to a scalar multiple of a unitary translate of the unit vacuum. In undoing the coordinate adjustment we retain that unitary translate. The scalar is not replaced by one.

Indeed, the finite values of the original integral vacuum have conjugate absolute value at most $\exp(C_d Rq_1^2)$ by Proposition~\ref{prop:cm-integral-vacuum}. The exact CM transport at the finite points of Theorem~\ref{hyp:cm-reciprocity} identifies the transported finite evaluations with these conjugate values. The finite multiplier is invertible, so these values bound the absolute value of the transported function at every finite point. The normalized square-mean identity for the theta realization then bounds its norm by the same number. Here the finite point bound also gives the bound on the additive adelic quotient: on the subset with rational archimedean coordinate, translation by the rational vector makes the archimedean coordinate zero, multiplying the value by a unit complex phase. Density and continuity give the bound at every point. This uses the actual rationally invariant theta functional of the common model. Its probability quotient square-mean is the representation norm; the normalization is the one of the unit vacuum. It follows that the scalar multiplying the unitary translate is at most $\exp(C_dRq_1^2)$ in modulus.

The semilinear transport commutes with the finite pair action up to a scalar of modulus one. To verify the modulus assertion, the identities $\Delta_f(g)\overline{\Delta_f(g)}=I_g$ and $\Delta_f(g)/\overline{\Delta_f(g)}=\upsilon(\det g)$ in the signed model give
\[
 \left(\frac{\sigma(\Delta_f(g))}{\Delta_f(g)}\right)^2
   =\frac{\sigma(\upsilon(\det g))}{\upsilon(\det g)}.
\]
The absolute value of the right side is one: the norm-one determinant character, after a principal ideal-class power, is a product of quotients of conjugate CM numbers and of roots of unity. All its conjugates have modulus one. This reasoning applies also to the rank-twisted pair characters. We have used the algebraic multiplier identities rather than commuting an arbitrary automorphism with the complex norm.

We give the uniform bound for a unitary moved vacuum used in the Gaussian integral. Let $v=H(t)\omega(g)V_0$ in a positive definite Hom space, and let $F_v(z)$ be its normalized theta evaluation after translation by $z$ on the additive adelic quotient. The function $|F_v|^2$ descends to that quotient. In the normalized trace character, its Fourier coefficient at the character $z\mapsto\psi(2B(z,\gamma))$, for a rational vector $\gamma$, is the matrix coefficient of $v$ with its translate by $\gamma$ (with the opposite character if the inverse convention for $H$ is used). This follows by polarization of the square-mean identity: move the rational translate through $H(z)$, use invariance of the theta functional under rational translation, and apply the signed multiplication law. More explicitly, the polarized integrand $\overline{F_v(z)}F_{H(\gamma)v}(z)$ equals $|F_v(z)|^2$ times the commutator character, so integration gives the desired Fourier coefficient. Every Fourier character occurs this way, by adelic additive duality and nondegeneracy of the alternating pairing. Its absolute value is that of the unit vacuum matrix coefficient at $g^{-1}\gamma$.

The finite part of this coefficient is zero off the finite vacuum lattice; its real part is the Gaussian $\exp(-c_d\|g^{-1}\gamma\|_\infty^2)$ for the fixed positive constant $c_d$ determined by the real Fock coordinates. In the unscaled embedding coordinates, the points in this support are separated by a fixed positive distance (in the arithmetic normalization the distance is at least one). For the difference of two distinct points, its Hermitian square lies locally in the relative codifferent by the defining finite vacuum lattice, so its trace to $K$ is a positive rational integer. This trace is exactly the squared Euclidean norm of the vector of embeddings. The argument uses the lattice for the same $g$ in both support conditions. Thus packing balls of radius $1/2$ gives at most $(1+2u)^{2d_0}$ support points in a real ball of radius $u$ in these coordinates. If $c_d>0$, then
\[
 e^{-c_du^2}\le \exp\bigl((2d_0+1)^2/(4c_d)\bigr)e^{-(2d_0+1)u}.
\]
Since $(1+2u)^{2d_0}\le 3^{2d_0}e^{2d_0u}$ for $u\ge0$, summation of the exponential bound by integrating the counting function gives an absolutely convergent Fourier series, of absolute sum at most
\[
 \exp\bigl((2d_0+1)^2/(4c_d)\bigr)(2d_0+1)3^{2d_0}.
\]
Fourier uniqueness on the compact quotient identifies it with the continuous squared evaluation function. Taking square roots, and then multiplying by the already bounded scalar of the transported integral vacuum, bounds the absolute value of the conjugate moved theta function by
\[
 \exp\bigl(C'_d(q_1 R+1)^2\bigr),
\]
uniformly in the translation, the finite pair of points, and the real argument. We used $f\le q_1$ and enlarged the constant depending only on the fixed $d$. This proves the estimate with all scalar factors in the fixed normalized model. Proposition~\ref{hyp:short-upper} identifies this realization with the actual upper kernel, so the estimate applies to the common witness.

\paragraph{The Schur derivative matrix.}
For $F$ the transported finite vector, the Gaussian moment identity at its real jet scale $t$ is
\[
 Q(\partial)J(t,F)(0)=\int_{\C^{d_0}} Q(t\bar Z)e^{-\|Z\|^2/2}F(\operatorname{realVec}Z)\,\frac{dZ}{\pi^{d_0}}.
\]
The identity follows by expansion of the entire Fock function and the orthogonality integral $\int z^\alpha\bar z^\beta e^{-\|z\|^2}\,dz/\pi^{d_0}=\alpha!\,\one_{\alpha=\beta}$. Equivalently it is obtained by first applying the identity on bounded-radius balls and using the Gaussian majorant below to pass to the limit. We apply it after conjugating the Taylor coefficients; a field automorphism is not applied inside a real integral.

Write $l_{\tau i}$ for the actual row lengths of the arrow, so that the squared norm of its Schur matrix at $Y$ is bounded by $\prod_{\tau,i}r_{\tau i}^{l_{\tau i}}$, where $r_{\tau i}$ are the squared singular values of $Y_\tau$, in decreasing order. This bound follows from the exterior-column construction: the norm of a height-$h$ exterior power is the product of the first $h$ singular values, and the product over columns counts the row lengths. The Weyl spaces have the induced rational Gram metrics. The determinant factors of full-height columns are included. Let $A_0=a+1$, $T_0=M/\Omega_E$, and put $V_Z=\|Z\|^2/(2A_0+2)$. In the Gaussian integral the argument of the Schur matrix is the one at the permuted conjugate embeddings with squared length $T_0\|Z\|^2$. The exponential-series inequality gives, for every nonnegative $r$ and integer $l$,
\[
 r^l\le l!\exp\bigl(l(\log T_0+A_0^{-1})+rT_0^{-1}e^{-1/A_0}\bigr).
\]
Since $(2A_0+2)e^{-1/A_0}\le2A_0$, multiplication and taking square roots give the operator bound for the Schur matrix
\[
 \exp\left(\frac12\sum_{\tau,i}\bigl(\log(l_{\tau i}!)+l_{\tau i}\log T_0+l_{\tau i}/A_0\bigr)+A_0V_Z\right).
\]
Multiply by the Gaussian $e^{-\|Z\|^2/2}$. The remaining Gaussian is $e^{-V_Z}$, with integral $(2A_0+2)^{d_0}$ in the displayed measure. Test the matrix against a unit input and a unit dual output vector before integrating; taking the supremum afterwards introduces no dimension factor. Consequently its conjugate operator norm is at most
\[
 \exp\left(C'_d(q_1R+1)^2+d_0\log(2A_0+2)+\frac12\sum_{\tau,i}l_{\tau i}/A_0+\frac12 R_j^{\rm wt}\right),
\]
where $R_j^{\rm wt}=\sum_{\tau,i}(\log(l_{\tau i}!)+l_{\tau i}\log(M/\Omega_E))$ is the row-size sum. Both $\pi_M$ and $\bar\pi_M$ give $|\sigma(c)|^2=M$, so the argument applies in either of the consistently chosen normalizations of Section~\ref{f2:sec:scale-parity}. Every row is at most $2a$. The parameter estimates $q_1,f\le x^{12}$, $n_j,n_{j+1}\le x^6$, and $L\le x^{1/100}$ bound the first three contributions by $O_d(x^{48})+O(x^{25})+O(x^{18})$. This is less than $x^{50}$ for sufficiently large $x$, for fixed $d,\varepsilon$. Thus the required one-stage estimate is
\[
 \|\sigma J_j(F)\|_{\mathrm{op}}\le\exp(x^{50}+R_j^{\rm wt}/2).
\]
If $\sigma$ does not fix $K$, compose with ordinary complex conjugation to fix $K$; the integer Gram matrices and absolute values of the matrix norm are unaffected. The estimate is uniform in the actual finite translations and the two finite points.

The literal kernel and the normalized finite assembly are those of Proposition~\ref{hyp:short-upper}. Inserting the coefficient and operator bounds just derived into the projected upper composite therefore preserves the same $c_{\rm ss}$, the same source family and the same integral carrying normalization.

\begin{lemma}[Size of the projected upper composite]\label{f3:lem:translate-expansion}
For the common datum of Proposition~\ref{hyp:short-upper}, the conjugate squared norm on the terminal definite classes of $\Theta_1(c_{\rm ss}^{-1}P_s\phi)$, for $\phi\in\mathcal Q$, is at most
\[
 \exp(c_s-|A|a\log N+faL^3)
\]
for all sufficiently large $x$, uniformly in $s\in H$ and $\sigma\in\operatorname{Aut}(\C)$.
\end{lemma}
\begin{proof}
We first bound the row-size sum using just the column inequalities of Section~\ref{sec:charged-jets}. In this proof put $u=faL^3$, $J_\infty(t)=s_\infty(t)$ and $X_*=x^{60}$. Write $r_{j,\tau,i}$ for the length of the $i$-th row, indexed from zero, of the diagram with its height-one columns removed. The nonzero Schur kernels have column heights at most $n_j$. Their row lengths including the height-one columns are $r_{j,\tau,i}+a_\tau\one_{\{0\}}(i)$. The stated column bounds give
\[
 0\le r_{j,\tau,i}\le C_\tau:=\kappa_\tau+X_*,\qquad
 \sum_{i=0}^{n_j-1}r_{j,\tau,i}\le k\kappa_\tau+X_*.
\]
For integers $1\le t\le C_\tau$, $J_\infty(t)/t$ is nondecreasing, by averaging the increasing sequence $\log h+\log(M/\Omega)$ for $1\le h\le t$. Also $J_\infty(0)=0$ and $M/\Omega>1$ eventually. The increments of $J_\infty$ up to $2a$ are bounded by $25L$. This applies since $C_\tau+a_\tau\le2a$ eventually. It follows that
\begin{align*}
 \sum_{i=0}^{n_j-1}J_\infty(r_{j,\tau,i})
 &\le \frac{k\kappa_\tau+X_*}{C_\tau}J_\infty(C_\tau)\\
 &\le kJ_\infty(\kappa_\tau)+25(k+1)X_*L.
\end{align*}
Here $(k\kappa_\tau+X_*)/C_\tau\le k$. Adding the height-one columns increases the estimate by at most $J_\infty(a_\tau)+25 C_\tau L$: indeed $J_\infty(a_\tau+r_{j,\tau,0})\le J_\infty(a_\tau)+25r_{j,\tau,0}L$. Thus, with $R_j^{\rm wt}=\sum_{\tau\in\Phi}\sum_{i=0}^{n_j-1}J_\infty(r_{j,\tau,i}+a_\tau\one_{\{0\}}(i))$,
\begin{align*}
 \sum_{j=0}^{m-1}R_j^{\rm wt}
 &\le c_s+25mfL\{b+(k+2)X_*\}\\
 &=c_s+o(u).
\end{align*}
The last limit uses $m/x\to0$ and the exponential growth of $b$ compared with every fixed power of $x$. No separate bound on the distribution of the large rows is needed.

The calculation in Section~\ref{sec:native-upper-size}, applied to the literal kernel of Proposition~\ref{hyp:short-upper}, bounds the operator norm of the $j$-th coefficientwise conjugated kernel by $\exp(x^{50}+R_j^{\rm wt}/2)$. The derivative scale is $c=\pi_M$, so $|\sigma c|^2=M$. The estimate holds at arbitrary finite class points and on each translate of the same integral vacuum.

For the free upper levels, use the class-count estimate of Lemma~\ref{lem:completion-class-count}. It applies at each rank $n_j\le x^6$ since the principal congruence of ideal $(\pi_M\pi_N)$ lies in the upper level. In its general bound the logarithm of the level index is at most $fn_j^2(\log M+\log N)$, and the remaining logarithm is $O_d(x^{36}\log x)$. Thus each class count is at most $e^{x^{38}}$ for sufficiently large $x$. The same bound applies to the terminal level, whose level index above the maximal compact is bounded by the principal congruence at $M$. We use this weaker, already proved polynomial-exponent bound rather than impose a sharper independent class-count hypothesis.

The jointly invariant tensor is expanded after choosing representatives of the intermediate classes, as in Proposition~\ref{prop:restricted-sum}. The stabilizers are trivial by the two principal conditions. Hence there are at most $e^{mx^{38}}$ outer tuples and the bound $e^{x^{60}}$ on the inner coefficient sum applies to each tuple. This expansion does not require individual summands to be level invariant. Proposition~\ref{prop:common-short-source} gives initial squared norm at most $e^{u/2}$ at every conjugate. Taking the sum of the operator norms gives the following bound on the squared norm at a single terminal class point, before the final restriction:
\[
 \exp\left(\tfrac12 u+2mx^{38}+2x^{60}+2mx^{50}
       +\sum_{j=0}^{m-1}R_j^{\rm wt}\right).
\]
The branching estimate of Theorem~\ref{thm:integral-branching} and its terminal application give a squared-norm factor at most $e^{x^{70}}N^{-|A|a+fm\Delta/2}$. Combining this with the preceding row bound gives
\[
 \exp\bigl(c_s-|A|a\log N+\tfrac12 u+o(u)\bigr)
\]
at each terminal point. Indeed all the displayed polynomial terms and $fm\Delta\log N/2$ are $o(u)$. These estimates also hold after right translation of the terminal point by any lift of $H$.

For the good projection use the lower-arrow covariance established in Section~\ref{sec:good-projection}. With $|H|e_0=\sum_{h\in H}a_h h$, the character formula gives $|\sigma(a_h)|\le |H|$ for every $h$. The accompanying character of the lower translate has finite order on the integral level and absolute value one at each conjugate. The sum of absolute coefficients is at most $|H|^2$, so squaring the pointwise bound costs $4\log|H|\le88r^2fL=o(u)$. Finally sum the resulting squared norms over the terminal classes with their reciprocal stabilizer weights, which are at most one. This costs at most $x^{38}=o(u)$. The terminal class norm is the pulled-back norm used in the determinant comparison, not the initial Petersson norm on $Y_0$. The result is bounded by the claimed exponent since $u/2+o(u)\le u$ eventually.
\end{proof}
\begin{proposition}\label{prop:short-normalized}
For sufficiently large $x$,

\begin{equation}\label{eq:target-short-image}
 \|A_s\phi\|_\sigma^2\le \exp(\Main-m\R+faL^4)
 \quad(\phi\in\mathcal Q,\ s\in H).
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{f3:lem:translate-expansion} and the numerical level compensation of Proposition~\ref{prop:level-compensation},
\[
 \log\|c_{\rm ss}^{-1}P_s\phi\|_\sigma^2
 \le \Main-m\R+2\sum_{p}\operatorname{gain}(p)\log p+32faL+faL^3.
\]
Equation~\eqref{eq:prime-normalization} gives
\[
 \log|c_B|^2\le -2\sum_p\operatorname{gain}(p)\log p+2\sum_p E_p\log p+2\sum_{p\in S_B}\log p,
\]
where $S_B$ consists of the primes with nonzero gain or error. Lemma~\ref{lem:arithmetic-error-budget} bounds the second sum by $2faL^3$; $S_B\subseteq\{p\le x_1\}\cup\{N\}$ and $\log N\le25mL$. Hence the last sum contributes at most $2x_1\log x_1+50mL=o(faL^3)$. Therefore
\[
 \log\|A_s\phi\|_\sigma^2\le\Main-m\R+3faL^3+32faL+o(faL^3)
 \le\Main-m\R+faL^4
\]
for all sufficiently large $x$, which proves \eqref{eq:target-short-image}.
\end{proof}

\section{Rational orbits and moment estimates}\label{sec:rational-orbit-estimates}

\subsection{The discarded residue representations}
Use the group and projector of Section~\ref{sec:near-spanning}.

\begin{lemma}\label{lem:bad-residue}
For sufficiently large $x$, $(1-e^{(i)})(1)\le b^{-8}/2$ for $i=0,1$.
\end{lemma}
\begin{proof}
Write $q=p_i$ and $\Gamma_q=\operatorname{GL}_r(\mathbb F_q)$. For $c=\prod_{\alpha\in\mathcal I_c}c_\alpha$, with distinct irreducible factors of degrees $d_\alpha$, let $\chi_c$ denote the corresponding Green character. Green's degree formula \cite{Green} gives
\begin{align*}
 \chi_c(1)&=\frac{\prod_{j=1}^{r}(q^j-1)}{\prod_{\alpha\in\mathcal I_c}(q^{d_\alpha}-1)},\\
 e_c(s)&=\frac{\chi_c(1)}{|\Gamma_q|}\chi_c(s^{-1}),\\
 e_c(1)&=\frac{\prod_{j=1}^r(q^j-1)}{q^{r(r-1)/2}\prod_{\alpha\in\mathcal I_c}(q^{d_\alpha}-1)^2}
 \ge q^{-r}\prod_{j=1}^r(1-q^{-j})\ge (1-r/q)q^{-r}=:w_0.
\end{align*}
In the last line we used $\sum_{\alpha\in\mathcal I_c}d_\alpha=r$ and Bernoulli's inequality. Among the $q^r$ monic degree-$r$ polynomials, those divisible by any irreducible divisor of $T(T^{q_2}-1)$ number at most $(1+q_2)q^{r-1}$. The number divisible by a square of an irreducible polynomial is at most
\[
 \sum_{j=1}^{\lfloor r/2\rfloor}q^j q^{r-2j}\le r q^{r-1}.
\]
The primitive polynomials number $\varphi(q^r-1)/r$. Their roots have order $q^r-1>q_2$, so they are allowed. If $d$ has $t$ distinct prime factors $\ell_1<\cdots<\ell_t$, then $\ell_j\ge j+1$, and
\[
 \frac{d}{\varphi(d)}=\prod_{j=1}^t\frac{\ell_j}{\ell_j-1}
 \le\prod_{j=1}^t\frac{j+1}{j}=t+1\le1+2\log d.
\]
Consequently the number of primitive polynomials is at least $q^r u_q$, where $u_q=1/[2r(1+2r\log q)]$.

Assign each monic polynomial weight $w_0$. The allowed polynomials have combined weight at least $1-\eta_q$, where $\eta_q=(1+q_2+2r)/q$. The weight of all nonprimitive polynomials is at most $1-u_q$. Since the actual coefficient $e_c(1)$ dominates $w_0$ on the allowed labels, the tensor projector satisfies
\begin{align*}
 e^{(i)}(1)&=\sum_{\substack{(c_w)_{w\mid p_i}\text{good labels}}}\prod_{w\mid p_i} e_{c_w}(1)\\
 &\ge (1-\eta_q)^f-(1-u_q)^f\ge1-f\eta_q-e^{-fu_q}.
\end{align*}
Here the indices $w\mid p_i$ range over the chosen places. Lemma~\ref{lem:scale-bounds} and the prime bounds of Section~\ref{sec:parameters} give $f\eta_q\le b^{-8}/4$ and $fu_q\ge9L$ for sufficiently large $x$. Hence $(1-e^{(i)})(1)\le b^{-8}/4+b^{-9}\le b^{-8}/2$.
\end{proof}

\subsection{Bessel translations and residue averages}
\begin{proposition}[Bessel translation]\label{prop:bessel-covariance}
With the data of Theorem~\ref{hyp:bessel-period-coordinates}, the Bessel part of the amplitude defines a unitary representation $r_\psi$ of $R_B$, extended by zero to $H$. It satisfies
\[
 hB=Br_\psi(h)\quad(h\in R_B),\qquad
 \operatorname{tr}r_\psi(s)=d_X\psi_U(s)\quad(s\in H_i,\ i\in\{0,1\}),
\]
where $\psi_U$ is the finite Bessel character on the reduced unipotent subgroup, extended by zero.
\end{proposition}
\begin{proof}
Fix $s\in R_B$. Choose an integral Bessel lift $\widetilde s$ and project $h_c\widetilde s$ to its definite Levi. The double coset of that projection determines a class $c_s$. In the unipotent radical, the flag filtration has vector and skew-Hermitian coordinate quotients, and triangular multiplication gives polynomial coordinates. Weak approximation in these coordinates matches the remaining finite component modulo the open principal level: for each coordinate, clearing denominators and the Chinese remainder theorem prescribe its values at the finitely many nonintegral places and make it integral elsewhere. The trace-zero coordinate lies in the corresponding $F$-vector space, so the same argument applies to that coordinate. Hence a rational $\gamma\in R(F)$ lies over $(c,s,c_s)$. The projection to the definite quotient shows that any other column class must equal $c_s$. In a fixed block the ratio of two Bessel lifts has its Levi part in the rational stabilizer at level $K_X$, which is trivial by Lemma~\ref{lem:free-level}. Thus
\[
 \mathcal G(c,s,c_s)\cap R(F)=U_c\gamma,
 \qquad \gamma^{-1}U_c\gamma=U_{c_s}.
\]
The last equality follows because $h_c^{-1}\gamma_f h_{c_s}$ normalizes the principal congruence kernel. Applying the same argument to $s^{-1}$ proves that $c\mapsto c_s$ is a permutation.

For $\gamma=u\delta$ with $u\in U(F)$, $\delta\in U(X_0)(F)$, the Bessel law gives
\[
 W(\gamma_\infty y)=M_\gamma W(y),\qquad
 M_\gamma=\chi_f(u_f)^{-1}\bigotimes_{\tau\in\Phi}\tau_{X,\tau}(\tau(\delta)),
\]
where $\tau_{X,\tau}$ is the prescribed unitary value representation. For $u\in U_c$ the finite character equals one, since the simple-root coordinates lie in $M\mathcal O_E$ and $\Delta_E^{-1}\mathcal O_E$ is the codifferent. Rational invariance of the adelic character then gives $W(u_\infty y)=W(y)$. In particular $M_\gamma$ is independent of the representative in $U_c\gamma$. The Bessel amplitude block $F_R$ is
\begin{align*}
 F_R(c,s,c_s)_{ij}
 &=\sum_{u\in U_c}\int\beta_c(y)\beta_{c_s}(\gamma_\infty^{-1}u_\infty^{-1}y)
 W_i(y)\overline{(M_\gamma^{-1}W(y))_j}\,dy\\
 &=\int\beta_c(y)W_i(y)\overline{(M_\gamma^{-1}W(y))_j}\,dy\\
 &=\nu\sum_{a\in I_X}\overline{(M_\gamma^{-1})_{ja}}
       \int_{U\backslash G_Y}W_i(y)\overline{W_a(y)}\,dy\\
 &=\nu\,\overline{(M_\gamma^{-1})_{ji}}=\nu(M_\gamma)_{ij}.
\end{align*}
The second line uses the cutoff partition for $U_{c_s}$, the third uses the fiber integral, and the fourth uses orthonormality and unitarity. Set $r_\psi(s)_{c,c_s}=\overline{M_\gamma}$ with all other blocks zero. Products of representatives over $(c,s,c_s)$ and $(c_s,t,c_{st})$ lie over $(c,st,c_{st})$. Multiplying their Bessel matrices gives $r_\psi(st)=r_\psi(s)r_\psi(t)$ and $r_\psi(1)=1$.

For $q\in H$ and $s\in R_B$, right multiplication by a representative over $(c',s,c'_s)$ identifies the rational terms of the $(c,q,c')$ block with those of the $(c,qs,c'_s)$ block. In the integral replace the right coefficient $W(\gamma^{-1}y)$ by $M_{\gamma_s}^{-1}W(\gamma^{-1}y)$ and change the right cutoff by the same representative. Summing the integrals and using Lemma~\ref{lem:bessel-unfold-blocks} gives
\[
 B_{qs}=B_q r_\psi(s).
\]
For $v\in X$, put $z=sBv-Br_\psi(s)v$. Then $B^*q^{-1}z=0$ for every $q\in H$. Since $z\in\sum_{q\in H}qB(X)$, the vanishing inner products imply $\langle z,z\rangle=0$, which proves covariance.

Finally, if $s\in H_i$, then its other prime component is the identity. In a diagonal class block the rational definite Levi is integral and congruent to one at that prime. The single-prime torsion argument at a split prime $p>2$ uses $K_1=1+pM_k(\Z_p)$: for a nonzero matrix $A$ with some unit entry, $v_p((1+p^aA)^p-1)=a+1$ for $a\ge1$, and raising to an exponent prime to $p$ preserves $a$. Hence $K_1$ contains no nonidentity element of finite order. The rational Levi in a diagonal class block is therefore one. Only unipotent residues contribute to the trace. Their diagonal matrix is $\overline{\psi_U(s)^{-1}}I_{|I_X|}=\psi_U(s)I_{|I_X|}$, proving the trace formula.
\end{proof}

\subsection{Semilocal integration and finite mass}\label{sec:finite-mass-proof}
Let $T$ be a nonempty conjugation-stable finite set of places of $E$. Since $E/F$ is unramified at the finite places, each conjugation orbit is a split or unramified quadratic algebra over the corresponding completion of $F$. We use the integral frame of Section~\ref{sec:chain-spaces}, including its marked middle plane at $N$. The lower compact-mass bound for the selected split places will only be used on those places. In this subsection we use
\[
 A_T:=\prod_{w\in T}E_w,\qquad R_T:=\prod_{w\in T}\mathcal O_{E_w},\qquad
 |a|_T:=\prod_{w\in T}|a_w|_w.
\]
The absolute values are the residue-cardinality absolute values. Give $R_T$ additive volume one. On $A_T$ let $\psi_T(x)=\psi_{E,f}(-\Delta_E^{-1}\widetilde x)$, where $\widetilde x$ has coordinates $x$ at $T$ and zero elsewhere. The equality $(\Delta_E)=\mathfrak D_{E/\Q}$ gives
\[
 \{y\in A_T:\psi_T(\bar x y)=1\text{ for all }x\in R_T\}=R_T.
\]
Consequently the Fourier transform for $(x,y)\mapsto\psi_T(\bar x y)$ is unitary for this measure. Since $\bar\Delta_E=-\Delta_E$, the character is trivial on the self-conjugate subspace. Put $A_T^\pm=\{x\in A_T:\bar x=\pm x\}$ and normalize their Haar measures by $\operatorname{vol}(A_T^\pm\cap R_T)=1$. Choose $\tau_0=-\zeta_3$ and $\delta_0=-i$ in $E$. Then
\[
 \tau_0+\bar\tau_0=1,\qquad
 (a,b)\longmapsto \tau_0\delta_0^{-1}a+b
 \quad (a,b\in A_T^-)
\]
is an additive isomorphism onto $A_T$. Its inverse sends $z$ to $(\delta_0(z+\bar z),z-\tau_0(z+\bar z))$. It identifies the product integral lattice with $R_T$, and hence preserves the normalized measures. Multiplication by a self-conjugate $t\in A_T^\times$ has modulus $|t|_T^{1/2}$ on each of $A_T^\pm$.

Write $G=U(Y_0)(A_T^+)$, $K=G\cap\operatorname{GL}_r(R_T)$ in the unimodular integral model of Section~\ref{sec:chain-spaces}, and $K_M=K\cap(1+MM_r(R_T))$. In the Bessel frame there are $\rho$ isotropic pairs $(e_a,f_a)$, $0\le a<\rho$, with $h(e_a,f_a)=1$, and $z$ has norm $-N$. Put
\[
 L_a=\operatorname{span}_{A_T}\{e_b:0\le b<a\},\qquad
 V_a=\operatorname{span}_{A_T}\{e_b,f_b:0\le b<a\}^{\perp}.
\]
Let $G^{(a)}=U(V_a)$, embedded by fixing the removed pairs, and put $H_{\mathrm{loc}}=\operatorname{Stab}_{G^{(\rho)}}(z)$. We use the quotient measures on the null cones of $V_a$ for $a<\rho$ and on the quadric of norm $-N$ in $V_\rho$ for $a=\rho$. The integral model of the middle space has the block $\left(\begin{smallmatrix}0&-1\\-1&-N\end{smallmatrix}\right)$ on $(v,z)$. The vectors $-v,z-N\tau_0v$ have Gram matrix $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$, since
\[
 h(z-N\tau_0v,z-N\tau_0v)=-N+N(\tau_0+\bar\tau_0)=0.
\]
At the split places choose a unit $c$ with $\bar c c=-1$ by taking $(1,-1)$. At an unramified nonsplit place the residue norm is surjective, and multiplication by $1+\pi^j t$ changes the next norm digit by $\operatorname{Tr}(t)$; thus an integral unit with norm $-1$ exists there as well. From two orthonormal vectors $x,y$ form the pair
\[
 e'=x+cy,\qquad f'=\tau_0x-\bar\tau_0cy,\qquad
 h(e',e')=h(f',f')=0,\quad h(e',f')=1.
\]
The determinant of this change of basis is $-c$. Repeating it on $2(3\rho+6)$ of the $k-1$ orthonormal coordinates leaves $d_0=k-6\rho-13$ orthonormal coordinates. In what follows put
\begin{align*}
 m_f&=3\rho+5, & B_f&=2m_f+4, & D_f&=d_0-2B_f,\\
 C_f&=r-D_f=20\rho+42, & s_f&=D_f-3\rho-m_f-5=k-24\rho-51,\\
 \zeta_T&=\prod_{w\in T}(1-(\operatorname{Nm}w)^{-m_f})^{-1}.
\end{align*}
We use two disjoint blocks of $B_f$ orthonormal coordinates and the remaining $D_f$ orthonormal coordinates. The scales in Section~\ref{sec:parameters} imply $D_f>3\rho+m_f+5$, $2fn_B\le 2^{2\rho}$ and $n_B\ge 53$ for sufficiently large $x$. For the sets $T$ above the selected primes, $|T|\le4f$ and every residue cardinality is at least $b^{10}$. Also
\[
 n_B\log\zeta_T\le 2fn_B\sum_{j\ge2}j^{-m_f}
 \le 2fn_B\,2^{1-m_f}\le 2^{-n_B-3},\qquad
 \zeta_T^{n_B}\le1+2^{-n_B}.
\]
Here the Euler product over $E$ is bounded by the $2f$-th power of the rational zeta function, and the last sum bound follows by integral comparison for $m_f\ge3$.

\subsubsection{Measures on successive isotropic vectors}
For $0\le a<\rho$, let $N_a$ be the subgroup fixing $e_a$ and acting trivially on $V_{a+1}\simeq e_a^\perp/A_Te_a$ inside $G^{(a)}$. With $\omega\in V_{a+1}$ and $\beta\in A_T^-$ put
\begin{align*}
 n_a(\omega,\beta)x&=x-h(\omega,x)e_a+h(e_a,x)\omega
                +\gamma h(e_a,x)e_a,\\
 \gamma&=\beta-\tau_0 h(\omega,\omega).
\end{align*}
The identity $\gamma+\bar\gamma+h(\omega,\omega)=0$ proves unitarity by expanding the Gram products of $e_a,f_a,V_{a+1}$. In these coordinates multiplication and inversion on $f_a$ satisfy
\begin{align*}
 n_a(\omega,\beta)n_a(\omega',\beta') f_a
 &=f_a+(\omega+\omega')+(\gamma+\gamma'-h(\omega,\omega'))e_a,\\
 (n_a(\omega,\beta)^{-1}-1)f_a
 &=-\omega-(\beta+\bar\tau_0 h(\omega,\omega))e_a.
\end{align*}
Thus left and right translations have Jacobian one in $(\omega,\beta)$, and $d\omega\,d\beta$ gives the integral subgroup mass one. For $\sigma\in G^{(a+1)}$,
\[
 \sigma n_a(\omega,\beta)\sigma^{-1}=n_a(\sigma\omega,\beta),\qquad
 \sigma_0(n_a(\omega,\beta))=-h(\omega,e_{a+1}),
\]
where $e_\rho=z$ and $\sigma_0$ is the simple-root sum. Unitarity preserves the vector Haar measure in the conjugation formula. Let $U_{<a}=N_0\cdots N_{a-1}$, $U=U_{<\rho}$, and let $R^{(a)}=U_{<a}G^{(a)}$ for $a\le\rho$, with $R^{(n_B)}=UH_{\mathrm{loc}}$.

\begin{lemma}[Successive quotient measures]\label{lem:mass-floor-haar}
Let $Q_a$ denote the Leray measure on $h(x,x)=h(e_a,e_a)$ in $V_a$, with ambient integral volume and integral index volume one. Give $H_{\mathrm{loc}}\cap K$ mass one. Then Haar measure $\mu$ on $G$ has the decomposition
\[
 \int_G F(g)d\mu(g)=\int F(u h\sigma_\rho\cdots\sigma_0)\,du\,dh\prod_{a=0}^{\rho}d\theta_a(\sigma_a),
\]
where $\theta_a$ is the quotient measure transported from $Q_a$ by $\sigma_a\mapsto\sigma_a^{-1}e_a$.
\end{lemma}
\begin{proof}
The stabilizer of $e_a$ in $G^{(a)}$ is $N_a\rtimes G^{(a+1)}$: an element of the stabilizer induces a unitary map on $e_a^\perp/A_Te_a$, and after removing this map its action on $f_a$ determines the vector and skew coordinates above. At $a=\rho$ the stabilizer is $H_{\mathrm{loc}}$. Witt's theorem at each local factor identifies the quotient by this stabilizer with the indicated quadric, excluding the zero vectors at the null-cone factors. Each excluded set has Leray measure zero. The formula in the following chart also verifies this assertion. In a hyperbolic plane plus an orthogonal space with Gram form $h_J$, the quadric of index $q$ admits coordinates
\[
 (t,w,s)\longmapsto
 \bigl(\bar t^{-1}\tau_0(q-h_J(w,w))+ts,\ t,\ w\bigr),\qquad t\in A_T^\times,\ s\in A_T^-.
\]
For fixed $t,w$, the substitution in the first coordinate contributes $|t|_T^{-1}$ from multiplication by $\bar t^{-1}$, and $|t|_T$ from multiplication of the skew coordinate by $t\bar t$. Hence
\[
 dx=dq\,dt\,dw\,ds,
\]
with the stated normalized measures. The vanishing of a component of $t$ has measure zero on the regular quadric: in a chart with another nonzero coordinate the condition is a proper algebraic equation in the free coordinates. The point of the null cone with all coordinates zero has zero fiber mass by scaling a ball by $\pi^j$ and letting $j\to\infty$ (the local dimension is greater than two).

The unitary action preserves both $h(x,x)$ and $dx$, so the Leray measure is invariant. The stabilizer is unimodular by the Jacobian computation for $N_a$ and conjugation by $G^{(a+1)}$. Weil's integration formula with the specified quotient and stabilizer measures therefore defines Haar measure at each step. Inserting the decomposition for $G^{(a+1)}$ into the integral for $G^{(a)}$ and moving the successive $N_b$ through the lower factors preserves their product Haar measure. This gives the displayed order of the factors.
\end{proof}

\begin{lemma}[Integral quadric densities]\label{lem:mass-density}
Let $Q_v$ be the residue cardinality of a place of $F$ in $T$, and $d\ge6$. For the split or unramified local form $q_d(x)=\sum_{j=1}^{d}\bar x_jx_j$, the norm-fiber density on the integral box satisfies
\[
 l_c(\mathcal O^d)\le\frac{1+(Q_v-1)Q_v^{-d}}{1-Q_v^{2-2d}}\le(1-Q_v^{4-d})^{-1}.
\]
In particular, for a semilocal block of dimension $B_f$ and $a\in A_T^\times$,
\[
 l_c(a^{-1}R_T^{B_f})\le\zeta_T |a|_T^{-(B_f-1)}.
\]
\end{lemma}
\begin{proof}
Write $Q=Q_v$. At a split place the additive character computation on $\mathbb F_Q^{2d}$ gives
\[
 \sum_{x,y\in\mathbb F_Q^d}\chi(t x^{\mathsf T}y)=
 \begin{cases}Q^{2d}&t=0,\\Q^d&t\ne0.\end{cases}
\]
For an unramified quadratic place, the analogous sum in one norm coordinate is $1+(Q+1)\sum_{u\in\mathbb F_Q^\times}\chi(tu)=-Q$ if $t\ne0$, since every nonzero norm has $Q+1$ preimages. Taking products over $d$ coordinates, the total residue count at index $c$ is
\[
 Q^{2d-1}+\epsilon_d Q^{d-1}\sum_{t\in\mathbb F_Q^\times}\chi(-tc),
 \qquad \epsilon_d=1\text{ (split)},\quad \epsilon_d=(-1)^d\text{ (nonsplit)}.
\]
It is at most $Q^{2d-1}+(Q-1)Q^{d-1}$. A primitive solution has a nonzero differential: the trace pairing is perfect, so some coordinate derivative is a unit. Lifting from depth $j$ to $j+1$ then leaves $Q^{2d-1}$ choices. Its density is bounded by $1+(Q-1)Q^{-d}$. On the imprimitive box put $x=\pi y$. The vector measure changes by $Q^{-2d}$ and the norm index changes by $\pi^2$, of modulus $Q^{-2}$. The fiber density thus obeys
\[
 \delta(c)\le1+(Q-1)Q^{-d}+Q^{2-2d}\delta(c/\pi^2).
\]
Finite-level counts satisfy the same recursion, with a bounded terminal contribution tending to zero under iteration. The geometric sum proves the first bound, and multiplication by $1-Q^{4-d}$ proves the second. At the singular index zero the same finite-level limit defines the continuous norm-fiber density; the imprimitive contribution has a convergent geometric bound. For $d=B_f$, the local bounds multiply to at most $\zeta_T$ because an inert place has norm $Q^2$ and a split pair has norms $Q,Q$. In the dilation $x=a^{-1}y$, the vector and index moduli are $|a|_T^{-B_f}$ and $|a|_T^{-1}$ respectively. Their quotient gives the last inequality.
\end{proof}

Call $g$ near at $a$ if $R^{(a)}g\cap K\ne\varnothing$. A point near at $a+1$ is near at $a$. If $g$ is near at $a$, choose $g_0=\mu_0\gamma_0 g\in K$ with $\mu_0\in U_{<a}$, $\gamma_0\in G^{(a)}$. Conjugation of $U_{<a}$ by $G^{(a)}$ and right invariance of $\theta_a$ reduce the measure of $\{\sigma:\sigma g\text{ near at }a+1\}$ to $g_0\in K$. If $\eta\sigma g_0\in K$ with $\eta\in R^{(a+1)}$, then $\eta^{-1}e_a-e_a\in L_a$ (with $e_\rho=z$). Indeed, $G^{(a+1)}$ fixes $e_a$ and $U_{<a+1}$ changes $e_a$ only by earlier isotropic vectors; at the last floor $H_{\mathrm{loc}}$ fixes $z$. Since $\sigma$ fixes $L_a$,
\[
 g_0(\eta\sigma g_0)^{-1}e_a=\sigma^{-1}\eta^{-1}e_a\in R_T^r,
 \qquad \operatorname{pr}_{V_a}\bigl(\sigma^{-1}\eta^{-1}e_a\bigr)=\sigma^{-1}e_a.
\]
The integral hyperbolic pairs split off from the lattice, so the projection is integral. The support of the next quotient variable therefore lies in the integral box of $V_a$.

\begin{proposition}[Mass of the integral group]\label{prop:mass-compact}
In the integral model above,
\[
 \operatorname{vol}(R_T^\times)^{n_B}\le \mu(K)\le\zeta_T^{n_B}.
\]
\end{proposition}
\begin{proof}
For the upper bound the measure of the integral points in each $Q_a$ is at most $\zeta_T$: integrate over the other integral coordinates after solving the norm equation in one block of size $B_f$, and apply Lemma~\ref{lem:mass-density}. Put
\[
 F_a(g)=\int 1_{UK}(h\sigma_\rho\cdots\sigma_a g)\,dh\prod_{j=a}^\rho d\theta_j(\sigma_j),
 \qquad F_{\rho+1}(g)=\int_{H_{\mathrm{loc}}}1_{UK}(hg)\,dh.
\]
If $h_0g\in UK$, then $hg\in UK$ precisely when $hh_0^{-1}\in H_{\mathrm{loc}}\cap UK$. The integral projection on $L_\rho^\perp/L_\rho$ gives $H_{\mathrm{loc}}\cap UK=H_{\mathrm{loc}}\cap K$. Thus $F_{\rho+1}(g)\le1$. At each lower step the integrand is zero outside the near condition. Integrating from the top down gives
\[
 F_a(g)\le\zeta_T^{\rho-a+1},\qquad
 \mu(K)=\int_{U\backslash G}\operatorname{vol}\{u:uy\in K\}\,dy\le\zeta_T^{n_B}.
\]
For the lower bound use the chart of Lemma~\ref{lem:mass-floor-haar} with $t\in R_T^\times$, $w,s$ integral. At a null-cone floor, the vector $x$ in this chart can be taken to $e_a$ by first eliminating $w,s$ with $N_a$ and then interchanging and scaling the hyperbolic pair. All operations and their inverses are integral. At the last floor let $u=-v$, $h(u,z)=1$, $v_x=x-z$, $s_x=h(v_x,x)$, $t=h(u,x)$. Define
\[
 T_x=1+A C A^*J,
 \quad A=(u\ v_x),\quad C=\begin{pmatrix}-s_x/t&1\\-1/t&0\end{pmatrix}.
\]
Since $h(x,x)=h(z,z)$, the matrix $A^*JA$ has entries $0,t-1,\bar t-1,s_x+\bar s_x$ in row order. Multiplication gives
\[
 C^*A^*JAC=\begin{pmatrix}s_x/t+\bar s_x/\bar t&1/\bar t-1\\1/t-1&0\end{pmatrix}=-(C+C^*).
\]
Hence $T_x^*JT_x=J$, while $T_xx=x+us_x-v_x-s_xu=z$. If $x$ is integral and $t$ a unit, both $T_x$ and $J^{-1}T_x^*J$ are integral. Restrict each quotient integral to these chart points of mass $\operatorname{vol}(R_T^\times)$, and restrict the unipotent and definite integrals to their mass-one integral subgroups. The integrand $1_K$ equals one on the product. This proves the lower bound.
\end{proof}

If $T$ consists of places above the two selected level primes, then $\operatorname{vol}(R_T^\times)=\prod_{w\in T}(1-(\operatorname{Nm}w)^{-1})\ge1-4fb^{-10}\ge1/2$, and therefore

\begin{equation}\label{eq:finite-compact-mass}
 2^{-n_B}\le \mu(K)\le1+2^{-n_B}.
\end{equation}

\subsubsection{The finite Bessel vector and its pairings}
For $K_M\le Z\le K$, put $z_Z=\mu(Z)$, $v_M=\mu(K_M)$, $d_a=\dim_{A_T}V_{a+1}$ for $a<\rho$, and
\[
 \ell_U:=\prod_{a=0}^{\rho-1}|M|_T^{d_a+1/2}=\operatorname{vol}(U\cap K_M).
\]
Indeed, the level conditions in the coordinates of $N_a$ are $\omega\in M R_T^{d_a}$ and $\beta\in M(A_T^-\cap R_T)$, and the skew coordinate has modulus $|M|_T^{1/2}$. For representatives $c\in\mathcal C_Z$ of $K_M\backslash Z$, set
\[
 \chi_M(uk)=\psi_T(M^{-1}\sigma_0(u)),\quad u\in U,\ k\in K_M,
 \qquad W_Z(y)_c=\chi_M(yc^{-1}),
\]
with $\chi_M=0$ off $UK_M$. The simple-root sum of $U\cap K_M$ belongs to $MR_T$, so the character is well defined. It has modulus one on $UK_M$, is right $K_M$-invariant, and transforms under left $U$ by the Bessel character. With the conjugate-linear-first pairing, define
\[
 k_Z(g,y)=\sum_{c\in\mathcal C_Z}\overline{W_Z(g)_c}W_Z(y)_c.
\]
A nonzero summand gives $u,v\in U$ such that $ug,vy\in K_Mc$, hence $(ug)^{-1}vy\in K_M$. The set of $u$ with $ug\in K_Mc$ is either empty or a translate of $U\cap K_M$, of mass $\ell_U$. For $y=gx$ and $ug\in K_Mc$ the character covariance gives
\[
 \chi_M(ugx(ug)^{-1})=\chi_M(gxc^{-1})\overline{\chi_M(gc^{-1})}.
\]
Summing the integrals over the disjoint pieces proves

\begin{equation}\label{eq:finite-pair-unfold}
 \ell_U k_Z(g,gx)=\int_U1_Z(ug)\chi_M(ugx(ug)^{-1})\,du.
\end{equation}
Write $d\vartheta$ for the measure on $U\backslash G$ in Lemma~\ref{lem:mass-floor-haar}. At $x=1$ the integral is at most one, and integration in $g$ gives
\[
 \ell_U\|W_Z(g)\|^2\le1,\qquad
 \ell_U\int\|W_Z(g)\|^2d\vartheta(g)=z_Z.
\]
For fixed $g$ with $k_Z(g,y)\ne0$ choose $u$ with $ug\in K$. The support of $y$ in $U\backslash G$ lies in the image of $K_Mug$; its quotient mass is $v_M/\ell_U$. Cauchy--Schwarz and the pointwise norm bound give
\begin{align*}
 \int |k_Z(g,y)|^2d\vartheta(y)&\le v_M\ell_U^{-2}\|W_Z(g)\|^2,\\
 \mathcal N_Z:=\iint |k_Z(g,y)|^2d\vartheta(g)d\vartheta(y)&\le z_Zv_M\ell_U^{-3}.
\end{align*}
Integrating \eqref{eq:finite-pair-unfold} over the quotient yields

\begin{equation}\label{eq:finite-conjugacy-pair}
 C_Z(x):=\int_Z\chi_M(yxy^{-1})d\mu(y)=\ell_U\int k_Z(g,gx)d\vartheta(g).
\end{equation}
The integral is absolutely convergent because the support of $W_Z$ projects into the compact image of $K$ and $W_Z$ is bounded. The same compact-support estimate applies to each quotient integral over the higher factors.

\subsubsection{Common vectors and depth}
An integral self-conjugate $\alpha\in A_T^\times$ defines the boxes $\mathcal B_j(V)=\alpha^{-j}(V\cap R_T^r)$ and a loss $\Lambda_\alpha=2/|\alpha|_T$. Say that a vector or matrix has size $j$ if multiplication by $\alpha^j$ makes it integral. Products add sizes and sums take their maximum; conjugation and the unitary inverse $g^{-1}=J^{-1}g^*J$ preserve size. A position is an element of the form $x=y^{-1}u y k_0$ with $u\in U$, $k_0\in K_M$. Put
\[
 \mathcal P_\alpha=\{x\text{ a position}:\alpha M^{-1}(x-1)\in M_r(R_T)\}.
\]
A stable vector at $(g,y)$ and index $a<\rho$ is a vector $\omega\in L_a^\perp$ admitting $\omega'\equiv\omega\pmod{L_a}$ with $g^{-1}\omega$ and $M^{-1}(g^{-1}\omega-y^{-1}\omega')$ integral. The stable vectors form an $R_T$-module, and the set of their pairings with $e_a$ is an ideal $\mathfrak d_a(g,y)$ of $A_T$; for near $g$ it is integral. To see integrality, choose a lift $f\equiv e_a\pmod{L_a}$ with $g^{-1}f$ integral by the near condition, and use $h(e_a,\omega)=h(g^{-1}f,g^{-1}\omega)$. Put $\Delta_a(g,y)=|\mathfrak d_a(g,y)|^{-1}$, with value $+\infty$ if a local component of the ideal is zero. Here the absolute value of an ideal is its additive volume. Translation of a stable vector by an earlier unipotent factor acts trivially on the relevant quotient; the defining congruences show that $\Delta_a(g,\mu y)=\Delta_a(g,y)$ for $\mu\in U_{<a}$. Simultaneous multiplication of $g,y$ by $\sigma\in G^{(b)}$ with $b>a$ preserves $\Delta_a$, since $\sigma$ fixes $e_a$ and $L_a$.

\begin{lemma}[Descent of a congruence]\label{lem:mass-depth-descent}
Suppose $g,y\in G$. For $a\le\rho$ let $P_a(t)$ assert that every $\omega\in L_a^\perp$ with $g^{-1}\omega$ of size $j$ admits $\omega'\equiv\omega\pmod{L_a}$ for which $M^{-1}(g^{-1}\omega-y^{-1}\omega')$ has size $j+t$. Suppose $P_{a+1}(t)$ holds, and there are lifts $f,f'\equiv e_a\pmod{L_a}$ with $g^{-1}f,y^{-1}f'$ of size $c$. If there are lifts $\zeta,\zeta'\in L_a^\perp$ with $h(e_a,\zeta)=1$, $\zeta'\equiv\zeta\pmod{L_a}$, and $g^{-1}\zeta,M^{-1}(g^{-1}\zeta-y^{-1}\zeta')$ of size $c$, then $P_a(t+4c)$ holds.
\end{lemma}
\begin{proof}
For $\omega\in L_a^\perp$ put $\beta=h(e_a,\omega)=h(g^{-1}f,g^{-1}\omega)$ and $\omega_0=\omega-\beta\zeta$. Then $\omega_0\in L_{a+1}^\perp$, and $\beta,g^{-1}\omega_0$ have sizes $c+j,j+2c$ respectively. By $P_{a+1}(t)$ choose $\omega_0'$ with $\omega_0'-\omega_0=\mu e_a+v$, $v\in L_a$, and difference after division by $M$ of size $j+2c+t$. Put
\[
 A=g^{-1}\zeta,\ A'=y^{-1}\zeta',\quad B=g^{-1}\omega_0,\ B'=y^{-1}\omega_0'.
\]
The identities $h(\zeta',e_a)=1$, $h(\zeta',L_a)=0$ and $h(\zeta'-\zeta,\omega_0)=0$ give
\begin{align*}
 \mu&=h(\zeta',\omega_0')-h(\zeta,\omega_0)=A'^*JB'-A^*JB,\\
 \frac{\mu}{M}&=-\left(\frac{A-A'}M\right)^*JB-A'^*J\frac{B-B'}M.
\end{align*}
The right side has size at most $j+3c+t$. The vector $\widetilde\omega=\beta\zeta'+\omega_0'-\mu f'$ agrees with $\omega$ modulo $L_a$. Moreover
\[
 M^{-1}(g^{-1}\omega-y^{-1}\widetilde\omega)=\frac{B-B'}M+\beta\frac{A-A'}M+\frac{\mu}{M}y^{-1}f'.
\]
The three terms have sizes $j+2c+t$, $j+2c$, and $j+4c+t$. This proves the assertion.
\end{proof}

\begin{proposition}[Depth of a nonintegral position]\label{prop:mass-deep}
Suppose $k_Z(g,gx)\ne0$. If every nonunit of $R_T$ of nonzero modulus has modulus at most $Q_*^{-1}$, with $Q_*\ge2$, then $x\notin K_M$ implies $\Delta_a(g,gx)\ge Q_*$ for some $a<\rho$. Also, for $J_x=\{c\in R_T:c M^{-1}(x-1)\text{ integral}\}$ and $N_x=|J_x|^{-1}$, the inequality $N_x\ge\epsilon^{-16\rho^2}$, $0<\epsilon<1$, implies $\Delta_a(g,gx)\ge\epsilon^{-2}$ for some $a<\rho$.
\end{proposition}
\begin{proof}
Equation~\eqref{eq:finite-pair-unfold} and the support of a nonzero coordinate give $u,v\in U$ with $ug,vgx\in K$ and $M^{-1}(vgx-ug)$ integral. At the top index $\rho$, choose $\omega'=v^{-1}u\omega$; the group $U$ acts trivially on $L_\rho^\perp/L_\rho$. Then
\[
 \frac{g^{-1}\omega-(gx)^{-1}\omega'}M=(vgx)^{-1}\frac{vgx-ug}M g^{-1}\omega.
\]
Thus $P_\rho(0)$ holds. At each index $a$, lifts of $e_a$ are $u^{-1}e_a,v^{-1}e_a$; they are integral after applying $g^{-1},(gx)^{-1}$. Suppose a stable-product generator $c_a\in A_T^\times$ has inverse of size $c$. Divide a stable vector giving $c_a$ and its lift by $c_a$ to obtain the vectors $\zeta,\zeta'$ in Lemma~\ref{lem:mass-depth-descent}. Iteration gives $P_0(4c\rho)$. Since $L_0=0$, it implies $M^{-1}(1-x^{-1})$ has size $4c\rho$, as does $M^{-1}(x-1)=J^{-1}M^{-1}(x^{-1}-1)^*J$. If all stable-product generators are units, take $c=0$ and obtain $x\in K_M$. Otherwise one of their moduli is at most $Q_*^{-1}$, including the zero ideal case.

For the second assertion, assume all depths are less than $\epsilon^{-2}$. Choose generators $c_a$ with $|c_a|_T>\epsilon^2$, and put $\alpha=\prod_{a=0}^{\rho-1}c_a\bar c_a$. The scalar is self-conjugate integral, $\alpha/c_a$ is integral for every $a$, and $|\alpha|_T>\epsilon^{4\rho}$. Taking size $c=1$ in the descent gives $\alpha^{4\rho}\in J_x$, whence $N_x^{-1}\ge|\alpha|_T^{4\rho}>\epsilon^{16\rho^2}$, a contradiction.
\end{proof}

Let $E_f:A_T^{D_f}\to V_\rho$ be the inclusion of the free orthonormal coordinates. For $g\in K$ and $g^{-1}y$ a position, write $g^{-1}y=y'^{-1}u y'k_0$ and, for $v\in M_{a',D_f}(A_T)$ with $0\le a'\le\rho$, set
\[
 \mathcal W=\{w\in A_T^{D_f}:vw=0,\quad g^{-1}E_fw\in R_T^r,\quad
              M^{-1}(g^{-1}-y^{-1})E_fw\in R_T^r\}.
\]
Over each DVR, elementary row and column operations on a scaled integral matrix put its first nonzero pivot in the first position and clear its row and column; choosing a pivot of minimal valuation makes all the coefficients integral. By induction, a matrix of $q$ rows in $D_f$ columns has $D_f-q$ kernel columns of a basis of $R_T^{D_f}$ (choose the columns at each local factor). Apply this to the rows of $v$, the $\rho$ dual isotropic rows of $N'=y'g^{-1}E_f$, and the $\rho$ isotropic rows of $(u^{-1}-1)N'$. Obtain a matrix $Y$ of $d'=D_f-2\rho-a'$ independent columns of an integral basis. The triangular matrix of $u^{-1}-1$ off the isotropic rows uses only dual isotropic columns, so $(u^{-1}-1)N'Y=0$. It follows that
\[
 y^{-1}E_fY=k_0^{-1}y'^{-1}u^{-1}N'Y=k_0^{-1}g^{-1}E_fY,
 \qquad M^{-1}(g^{-1}-y^{-1})E_fY\in M_{r,d'}(R_T).
\]
Thus $YR_T^{d'}\subseteq\mathcal W$.

\begin{lemma}[Common-vector integral]\label{lem:mass-common}
Let $\phi(w)=|\mathfrak c(Y^*w)|^{-1}$, where $\mathfrak c(a)$ is the ideal generated by the coordinates of $a$. Then $\{w^*u:u\in\mathcal W\}\supseteq\overline{\mathfrak c(Y^*w)}$, and the scalars $c$ with $\bar c w^*u\in R_T$ for every $u\in\mathcal W$ have measure at most $\phi(w)$. Moreover
\[
 \int_{\alpha^{-j}R_T^{D_f}}\phi(w)^{s_f}\,dw\le\zeta_T |\alpha|_T^{-j(6\rho+10)}\quad(j\ge0).
\]
\end{lemma}
\begin{proof}
Substitution $u=Yt$, $t\in R_T^{d'}$, gives $w^*u=(Y^*w)^*t$, proving the ideal assertion. Testing the individual columns gives the inverse-ideal bound. Complete $Y$ to an integral invertible matrix and change variables by its adjoint; this identifies $Y^*w$ with the projection onto $d'$ coordinates. At a factor with residue cardinality $Q$, the minimum valuation of $d'$ integral coordinates is $h\ge0$ on a set of measure $(1-Q^{-d'})Q^{-hd'}$. Therefore
\[
 \int_{\mathcal O^{d'}}|\mathfrak c(t)|^{-s_f}dt
 =(1-Q^{-d'})\sum_{h=0}^{\infty}Q^{-(d'-s_f)h}\le(1-Q^{-m_f})^{-1},
\]
because $d'-s_f\ge m_f+5$. Multiply over $T$. In the dilated box $w=\alpha^{-j}w'$, the measure changes by $|\alpha|_T^{-jD_f}$ and $\phi^{s_f}$ by $|\alpha|_T^{js_f}$. Use $D_f-s_f=6\rho+10$.
\end{proof}

\subsubsection{Two solved blocks and a square estimate}
Write $Q_a$ for the norm-fiber measure on $V_a$. Split its coordinates into the free block, the two solved blocks, and the remaining hyperbolic coordinates. For a nonnegative measurable function $\Psi$ of the free coordinates, Lemma~\ref{lem:mass-density} gives

\begin{align}
 \int_{\mathcal B_j(V_a)}\Psi(E_f^*Jv)dQ_a(v)&\le\zeta_T |\alpha|_T^{-j(C_f-1)}\int_{\alpha^{-j}R_T^{D_f}}\Psi,\nonumber\\
 \int_{\mathcal B_j(V_a)}\Psi(E_f^*Jv)dv&\le |\alpha|_T^{-jC_f}\int_{\alpha^{-j}R_T^{D_f}}\Psi.\label{eq:mass-projection}
\end{align}
The first bound solves the norm in one of the two blocks, of dimension $B_f$, contributing $\zeta_T|\alpha|_T^{-j(B_f-1)}$; the other $C_f-B_f$ coordinates contribute their box measure. The second is the direct coordinate product.

\begin{lemma}[Fourier transform of a cut quadric]\label{lem:mass-plancherel}
For $F\in L^2(Q_a)$ supported in $\mathcal B_i(V_a)$ and $\xi\in A_T^\times$,
\[
 \int_{\mathcal B_j(V_a)}\left|\int\psi_T(\xi h(v,y))F(y)dQ_a(y)\right|^2dv
 \le\zeta_T |\alpha|_T^{-i(C_f-1)-jC_f}|\xi|_T^{-D_f}\int |F|^2dQ_a.
\]
\end{lemma}
\begin{proof}
Use $y=(y_E,y_B,y_{B'},y_R)$ for the four groups of coordinates. At fixed $(y_E,y_{B'},y_R)$ the norm condition determines the index of the first solved block. Write $dl(y_B)$ for its fiber measure and
\begin{align*}
 H(y_E;v_B,y_{B'},y_R)&=\int \psi_T(\xi\bar v_B^{\mathsf T}y_B)F(y)dl(y_B),\\
 G(v_E,v_B;y_{B'},y_R)&=\int\psi_T(\xi\bar v_E^{\mathsf T}y_E)H\,dy_E,\\
 \widehat F(v)&=\int\psi_T(\xi(\bar v_{B'}^{\mathsf T}y_{B'}+h(v_R,y_R)))G\,dy_{B'}dy_R.
\end{align*}
Cauchy--Schwarz in the last integral, over a box of volume $|\alpha|_T^{-i(C_f-B_f)}$, and Plancherel in $v_E$ give
\begin{align*}
 |\widehat F(v)|^2&\le|\alpha|_T^{-i(C_f-B_f)}\int|G|^2dy_{B'}dy_R,\\
 \int_{A_T^{D_f}}|G|^2dv_E&=|\xi|_T^{-D_f}\int_{A_T^{D_f}}|H|^2dy_E,\\
 |H|^2&\le\zeta_T |\alpha|_T^{-i(B_f-1)}\int|F|^2dl(y_B).
\end{align*}
The bounds are independent of $v_B,v_{B'},v_R$, so their box measure is at most $|\alpha|_T^{-jC_f}$. Multiplication gives the estimate. The finite support and the density bound justify the first integrals for $L^2$ functions, or one can approximate by simple functions in the finite-measure box.
\end{proof}

For $a<\rho$ put $\mathfrak m_a=|M|_T^{d_a+1/2}$. The inverse formula for $n=n_a(\omega,\beta)$ shows that if $(n^{-1}-1)f_a/M$ has size $j$, then $M^{-1}\omega\in\mathcal B_j(V_{a+1})$ and $M^{-1}(\beta+\bar\tau_0 h(\omega,\omega))\in\alpha^{-j}R_T$. For fixed $\omega$, the admissible skew coordinates lie in a translate of $M\alpha^{-j}(A_T^-\cap R_T)$, of mass $|M|_T^{1/2}|\alpha|_T^{-j/2}$. Consequently, if $F(n)$ is supported on that condition and $0\le F(n)\le\Psi(M^{-1}\omega)$,

\begin{equation}\label{eq:mass-skew-box}
 \int_{N_a}F(n)dn\le \mathfrak m_a |\alpha|_T^{-j/2}\int_{\mathcal B_j(V_{a+1})}\Psi(v)dv.
\end{equation}

\begin{proposition}[Depth integrals]\label{prop:mass-depth-integral}
For $g^{-1}y$ a position, put $P_a(g,y)=\prod_{0\le b<a}\Delta_b(g,y)^{-s_f}$. Under the integral quotient support condition, for $0\le a<\rho$,

\begin{align}
 \int 1_{\{\sigma g\text{ near at }a+1\}}\Delta_a(\sigma g,\sigma y)^{s_f}d\theta_a(\sigma)&\le\zeta_T^2\le4,\label{eq:mass-depth-direct}\\
 \int_{U_{<j}}1_{\mathcal P_\alpha}(g^{-1}\nu y)P_j(g,\nu y)d\nu&\le\prod_{a=0}^{j-1}c_a\quad (g\text{ near at }j),\label{eq:mass-depth-inverse}\\
 c_a&:=\mathfrak m_a\zeta_T |\alpha|_T^{-(1+2C_f+12\rho+20)}.\label{legacy:eq:10.11}
\end{align}
\end{proposition}
\begin{proof}
For \eqref{eq:mass-depth-direct}, reduce near $g$ to $g_0\in K$ by writing $g_0=\mu_0\gamma_0g$. Indeed $\sigma g=\mu'\sigma\gamma_0^{-1}g_0$ for $\mu'\in U_{<a}$; the corresponding simultaneous change of stable vectors preserves the pairings modulo $L_a$, and right translation by $\gamma_0^{-1}$ preserves $\theta_a$. For $g\in K$ use the common vectors with $a'=0$. For $u\in\mathcal W$, the vector $\sigma E_fu$ is stable at $(\sigma g,\sigma y)$ with itself as lift, since the two normalized coordinate tests become $g^{-1}E_fu$ and $M^{-1}(g^{-1}-y^{-1})E_fu$. Therefore
\[
 \mathfrak d_a(\sigma g,\sigma y)\supseteq \{(E_f^*J\sigma^{-1}e_a)^*u:u\in\mathcal W\},\qquad
 \Delta_a(\sigma g,\sigma y)\le\phi(E_f^*J\sigma^{-1}e_a).
\]
On the near set the orbit vector is integral. Equation~\eqref{eq:mass-projection} at $j=0$ and Lemma~\ref{lem:mass-common} then bound the integral by $\zeta_T^2$.

For the inverse estimate first take $g\in K$, $g^{-1}y\in\mathcal P_\alpha$. For $n=n_a(\omega,\beta)$ choose a stable pair $\zeta,\zeta'$ at $(g,ny)$, and set $c=h(e_a,\zeta)$. For $o=E_fu$ with $u\in\mathcal W$, the identities $no=o-h(\omega,o)e_a$ and $\zeta'-\zeta\in L_a$ give
\begin{align*}
 \bar c h(\omega,o)&=h(\zeta,o)-h(n^{-1}\zeta',o)\\
 &=h(g^{-1}\zeta,g^{-1}o)-h((ny)^{-1}\zeta',y^{-1}o)\in MR_T.
\end{align*}
The last containment follows by subtracting the two integral pairs, whose respective differences belong to $MR_T^r$. The inverse-ideal bound in Lemma~\ref{lem:mass-common} gives $\Delta_a(g,ny)^{-1}\le\phi(E_f^*JM^{-1}\omega)$. Suppose some $\nu\in U_{<a}$ has $h_1=g^{-1}\nu ny\in\mathcal P_\alpha$, and put $h_0=g^{-1}y$. Then
\[
 M^{-1}(n^{-1}\nu^{-1}-1)=g\bigl(M^{-1}(h_0-1)-M^{-1}(h_1-1)\bigr)h_1^{-1}g^{-1}
\]
has size two. The $f_a$ column modulo $L_a$ agrees with $(n^{-1}-1)f_a$, since $\nu$ acts trivially on $L_a^\perp/L_a$. Apply \eqref{eq:mass-skew-box} with $j=2$, \eqref{eq:mass-projection} for vector Haar measure, and Lemma~\ref{lem:mass-common}. Their product bounds the integral in $n$ on this support by
\[
 \mathfrak m_a|\alpha|_T^{-1}\,|\alpha|_T^{-2C_f}\,\zeta_T|\alpha|_T^{-2(6\rho+10)}=c_a.
\]
For the induction in \eqref{eq:mass-depth-inverse}, decompose $\nu=\mu n$ with $\mu\in U_{<j-1}$, $n\in N_{j-1}$. If the integral is nonzero, first translate $y$ by a support point in $U_{<j}$, so that $g^{-1}y\in\mathcal P_\alpha$. The factor $\Delta_{j-1}(g,\mu ny)$ equals $\Delta_{j-1}(g,ny)$, by the quotient action of $\mu$. The induction bound on the inner integral in $\mu$ is $\prod_{a<j-1}c_a$ and vanishes unless $ny$ has a translate in the position ball. The preceding one-step bound on the outer integral gives \eqref{eq:mass-depth-inverse}. For general near $g$, write $g_0=\mu_0\gamma_0g\in K$ as above with index $j$, replace $y$ by $\mu_0\gamma_0 y$, and conjugate the unipotent integration variable. The vector-plus-skew Jacobians are one and the position $g^{-1}\nu y$ is unchanged. This proves the estimate at the original pair.
\end{proof}

\subsubsection{Weighted squares and the nonidentity contribution}
Let $\Theta_a$ denote the product quotient integration with representatives $h\sigma_\rho\cdots\sigma_a$ ($h\in H_{\mathrm{loc}}$), with the convention $\Theta_{n_B}$ for the terminal $H_{\mathrm{loc}}$ integration and $\Theta_{n_B+1}$ for the identity. Define
\[
 k_a(g,y)=\int k_Z(\zeta g,\zeta y)d\Theta_a(\zeta),\qquad
 k_a(g,y)=\int k_{a+1}(\sigma g,\sigma y)d\theta_a(\sigma)\quad(0\le a\le\rho).
\]
In particular $k_0$ is the quotient integral of $k_Z$. The simultaneous $U$ character factors cancel, and in the second variable the character changes only the phase. For $a<\rho$, the conjugation formula for $N_a$ therefore gives

\begin{equation}\label{eq:mass-kernel-fourier}
 k_{a+1}(g,n_a(\omega,\beta)y)=\int\psi_T(-M^{-1}h(\omega,\sigma^{-1}e_{a+1}))k_{a+2}(\sigma g,\sigma y)d\theta_{a+1}(\sigma).
\end{equation}
Indeed, replacing $\sigma n_a$ by $n_a(\sigma\omega,\beta)\sigma$ in the quotient integral inserts the simple-root character $\psi_T(-M^{-1}h(\sigma\omega,e_{a+1}))$. Higher factors fix $e_{a+1}$ and preserve this character. The same computation implies invariance of $|k_{a+1}|$ under $U_{<a}$ in its second variable. Set
\[
 m_a(g,y)=\int_{U_{<a}}1_{\mathcal P_\alpha}(g^{-1}\nu y)d\nu,\qquad
 Q_a^k(g,y)=1_{\{m_a(g,y)>0\}}|k_{a+1}(g,y)|^2.
\]
At the terminal step $m_{n_B}=m_\rho$. The cuts avoid choices of representatives on null sections.

\begin{lemma}[Cut square]\label{lem:mass-cut-square}
For $0\le a<\rho$,
\[
 \int_{N_a}Q_a^k(g,ny)dn\le C_a\int Q_{a+1}^k(\sigma g,\sigma y)d\theta_{a+1}(\sigma),\qquad
 C_a=\mathfrak m_a\zeta_T|\alpha|_T^{-1-2C_f}.
\]
The terminal step replaces the integral on the left by $Q_\rho^k$ and uses the $H_{\mathrm{loc}}$ integration on the right, with constant one.
\end{lemma}
\begin{proof}
If $m_{a+1}(g,y)=0$, then $\int_{N_a}m_a(g,ny)dn=0$ and the left side vanishes. Otherwise the cut on the right equals one, since simultaneous action by $G^{(a+1)}$ normalizes $U_{<a+1}$ and preserves Haar measure there. If the left side is nonzero, $g$ is near at $a+1$ by the support of $W_Z$. Write $\eta g\in K$ with $\eta\in U_{<a+1}G^{(a+1)}$. Under simultaneous translation by $\eta$, the conjugated integration element lies in $U_{<a}N_a$; its $N_a$ coordinate has unchanged Haar measure and the $U_{<a}$ coordinate leaves the modulus and cut invariant. The quotient integration on the right is likewise invariant after translating the representative in $G^{(a+1)}$. Thus take $g\in K$.

If $n_0$ lies in the support of $Q_a^k(g,ny)$, write $n=n_1 n_0$. For $n$ in that support there exist $\nu_0,\nu\in U_{<a}$ with $x_1=g^{-1}\nu_0 n_0y$ and $x_2=g^{-1}\nu n y$ in $\mathcal P_\alpha$. Their relative position satisfies
\begin{align*}
 M^{-1}(x_1x_2^{-1}-1)&=\bigl(M^{-1}(x_1-1)-M^{-1}(x_2-1)\bigr)x_2^{-1},\\
 M^{-1}(\nu_0n_1^{-1}\nu^{-1}-1)&=g M^{-1}(x_1x_2^{-1}-1)g^{-1}.
\end{align*}
These matrices have size two. On $L_a^\perp/L_a$ the second equality bounds the $f_a$ column of $(n_1^{-1}-1)/M$. Write $y'=n_0y$. By \eqref{eq:mass-kernel-fourier}, the square to integrate is bounded by the Fourier square of
\[
 f(o)=k_{a+2}(\sigma g,\sigma y'),\qquad o=\sigma^{-1}e_{a+1}.
\]
The function is constant on the stabilizer cosets: the unipotent part of the stabilizer acts on both arguments with cancelling characters and the remaining part is absorbed by $\Theta_{a+2}$. Where it is nonzero, $\sigma g$ is near at $a+2$, hence $o$ is integral. The Fourier frequency after the substitution $v=M^{-1}\omega$ is $-h(v,o)$. Apply \eqref{eq:mass-skew-box} with $j=2$, then Lemma~\ref{lem:mass-plancherel} with the support index zero and $\xi=-1$:
\[
 \int_{N_a}Q_a^k(g,ny)dn\le\mathfrak m_a |\alpha|_T^{-1}\zeta_T|\alpha|_T^{-2C_f}\int |k_{a+2}(\sigma g,\sigma y')|^2d\theta_{a+1}(\sigma).
\]
Conjugation of $n_0$ by $\sigma\in G^{(a+1)}$ lies in $N_a$, so its character has modulus one and $y'$ can be replaced by $y$ in the last integral. At the terminal step apply Cauchy--Schwarz on $H_{\mathrm{loc}}$; for fixed $g$ the support in $h$ has mass at most one modulo the preceding unipotent quotient. This proves the claimed estimates at the specified support and measure conventions.
\end{proof}

Let $d\rho_a$ be the quotient measure on $U_{<a}\backslash G$ obtained from Lemma~\ref{lem:mass-floor-haar}, and $d\vartheta_{\le a}$ the product of the measures $\theta_a,\ldots,\theta_0$ in that order. In particular $d\rho_a=d\eta_a*d\rho_{a+1}$, with $d\eta_a$ Haar on $N_a$ for $a<\rho$ and the point mass at the terminal step. For functions on the quotient, the action of $G^{(a)}$ preserves $d\rho_a$: insert a compactly supported function of integral one on $U_{<a}$ into the Haar decomposition, then change variables in $G$ and conjugate the unipotent factor. These measures allow us to apply the preceding inequalities before integrating the next quotient variable.

\begin{proposition}[Integrated weighted square]\label{prop:mass-weighted-square}
Put
\[
 a_j(x,g)=P_j(g,gx)|k_{j+1}(g,gx)|^2,\qquad
 N_0(x)=\sum_{j=0}^{\rho}\int a_j(x,g)d\vartheta_{\le j}(g).
\]
Then
\[
 \int_{\mathcal P_\alpha}N_0(x)d\mu(x)\le n_B\ell_U\Lambda_\alpha^{53n_B\rho}\mathcal N_Z.
\]
\end{proposition}
\begin{proof}
Set $\mathcal A_j=\iint Q_j^k(g,y)d\rho_j(y)d\vartheta_{\le j}(g)$. The quotient shift and Lemma~\ref{lem:mass-cut-square} give
\begin{align*}
 \mathcal A_j&=\iiint Q_j^k(g,ny)dn\,d\rho_{j+1}(y)d\vartheta_{\le j}(g)\\
 &\le C_j\iiint Q_{j+1}^k(\sigma g,\sigma y)d\theta_{j+1}(\sigma)d\rho_{j+1}(y)d\vartheta_{\le j}(g)\\
 &=C_j\mathcal A_{j+1}\qquad (0\le j<\rho).
\end{align*}
The terminal quotient step gives $\mathcal A_\rho\le\mathcal N_Z$. Changing variables $x=g^{-1}\nu y$ with $\nu\in U_{<j}$, using the phase invariance of $k_{j+1}$ and \eqref{eq:mass-depth-inverse}, gives
\begin{align*}
 \int_{\mathcal P_\alpha}\int a_j(x,g)d\vartheta_{\le j}(g)d\mu(x)
 &=\iint |k_{j+1}(g,y)|^2\int_{U_{<j}}1_{\mathcal P_\alpha}(g^{-1}\nu y)P_j(g,\nu y)d\nu\,d\rho_j(y)d\vartheta_{\le j}(g)\\
 &\le\left(\prod_{a<j}c_a\right)\mathcal A_j\le\left(\prod_{a=0}^{\rho-1}\max(c_a,C_a)\right)\mathcal N_Z.
\end{align*}
Here $1+2C_f+12\rho+20=52\rho+105\le53n_B$ for $n_B\ge53$. Since $\zeta_T\le2$ and $|\alpha|_T^{-1}=\Lambda_\alpha/2$, each factor is at most $\mathfrak m_a\Lambda_\alpha^{53n_B}$. Sum over the $n_B$ indices.
\end{proof}

\begin{lemma}[First large depth]\label{lem:mass-first-deep}
Let $0<\epsilon\le1$. If each pair with $k_Z(g,gx)\ne0$ has a depth at least $\epsilon^{-1}$ at some index $a<\rho$, then
\[
 \mathcal M_0(x):=\left(\int|k_1(\sigma,\sigma x)|d\theta_0(\sigma)\right)^2
 \le\epsilon^{s_f}\rho 4^\rho N_0(x).
\]
\end{lemma}
\begin{proof}
Expand the partial quotient integrations successively until encountering the first index with depth at least $\epsilon^{-1}$. Higher quotient factors preserve the previous depths. If none of the first $\rho$ depths is large, the final kernel is zero by the assumption. Thus the square root of $\mathcal M_0$ is bounded by the sum over $0\le a<\rho$ of
\[
 I_a=\int 1_{\{\Delta_a(g,gx)\ge\epsilon^{-1}\}}|k_{a+1}(g,gx)|d\vartheta_{\le a}(g).
\]
The integral is supported at near $g$ at index $a+1$. Iteration of \eqref{eq:mass-depth-direct}, using invariance of lower depths in the next quotient variable, gives
\[
 \int 1_{\{g\text{ near at }a+1\}}P_{a+1}(g,gx)^{-1}d\vartheta_{\le a}(g)\le4^{a+1}.
\]
In particular infinite depths have measure zero on the integrable support. On the large-depth set, $P_{a+1}\le\epsilon^{s_f}P_a$. Weighted Cauchy--Schwarz now gives
\[
 I_a^2\le4^{a+1}\epsilon^{s_f}\int a_a(x,g)d\vartheta_{\le a}(g),\qquad
 \left(\sum_{a=0}^{\rho-1}I_a\right)^2\le\rho\sum_{a=0}^{\rho-1}I_a^2\le\rho4^\rho\epsilon^{s_f}N_0(x).
\]
\end{proof}

\begin{theorem}[Finite mass]\label{thm:finite-mass}
Under the preceding integral quotient and measure identifications, suppose every nonunit of $R_T\cap A_T^\times$ has modulus at most $Q_*^{-1}$, $Q_*\ge2$, and $k\ge t+1900n_B^4$ with $t\ge0$. For $K_M\le Z\le K$,

\begin{equation}\label{eq:finite-mass-input}
 \kappa(Z):=\int_G |C_Z(x)|^2d\mu(x)\le z_Zv_M(z_Z+Q_*^{-t}).
\end{equation}
The contribution of $K_M$ to the integral equals $z_Z^2v_M$.
\end{theorem}
\begin{proof}
The contribution on $K_M$ follows from its normality in $K$ and $\chi_M|_{K_M}=1$. For the complement, \eqref{eq:finite-conjugacy-pair} gives $|C_Z|^2\le\ell_U^2\mathcal M_0$. The support of $\mathcal M_0$ consists of positions. For $H=2^i$, $i\ge1$, put $S_H=\{x:H/2<N_x\le H\}$, where $N_x$ is the index in Proposition~\ref{prop:mass-deep}. If $J_x=cR_T$, then $x\in\mathcal P_{c\bar c}$ with loss $2N_x^2\le2H^2$. At most
\[
 H^{m_f}\sum_{J\subset R_T}[R_T:J]^{-m_f}=H^{m_f}\zeta_T\le2H^{m_f}
\]
nonzero ideals of index at most $H$ occur (the sum ranges over ideals nonzero at every factor). These position balls cover $S_H$. Proposition~\ref{prop:mass-deep} and Lemma~\ref{lem:mass-first-deep} give $\mathcal M_0\le e_H\rho4^\rho N_0$ on $S_H\setminus K_M$, where
\[
 e_2=Q_*^{-s_f},\qquad e_H=\min(Q_*^{-1},(H/2)^{-1/(16\rho^2)})^{s_f}\quad(H\ge4).
\]
Integrating over the balls with Proposition~\ref{prop:mass-weighted-square}, using $\rho4^\rho\le2^{3n_B}$, gives
\[
 \int_{S_H\setminus K_M}\mathcal M_0\le2^{54n_B^2}H^{107n_B^2}e_H\ell_U\mathcal N_Z.
\]
Indeed $2H^{m_f}2^{3n_B}n_B(2H^2)^{53n_B\rho}\le2^{54n_B^2}H^{107n_B^2}$ for $n_B\ge53$. Put $r_0=t+161n_B^2$. The rank condition implies $s_f-r_0\ge1750n_B^4\ge16\rho^2(107n_B^2+2)$. For $H=2$,
\[
 H^{107n_B^2}e_H\le2^{107n_B^2}Q_*^{-r_0}2^{-(s_f-r_0)};
\]
for $H\ge4$ the corresponding bound is $2^{107n_B^2}Q_*^{-r_0}(H/2)^{-2}$. Since $\sum_{i\ge2}(2^{i-1})^{-2}=1/3$,
\begin{align*}
 \int_{G\setminus K_M}\mathcal M_0
 &\le Q_*^{-r_0}2^{161n_B^2}\left(2^{-(s_f-r_0)}+\tfrac13\right)\ell_U\mathcal N_Z\\
 &\le Q_*^{-t}\ell_U\mathcal N_Z,\\
 \int_{G\setminus K_M}|C_Z|^2&\le Q_*^{-t}\ell_U^3\mathcal N_Z\le Q_*^{-t} z_Z v_M.
\end{align*}
Adding the identity contribution proves \eqref{eq:finite-mass-input}.
\end{proof}

The proof of Theorem~\ref{thm:finite-mass} uses the upper bound $\zeta_T^{n_B}\le1+2^{-n_B}$, the block norm-fibre estimate and the trace splitting, all valid for the conjugation-stable set $T$ above. The lower bound in \eqref{eq:finite-compact-mass} is needed only for the selected split factors. In particular, if $T$ contains the places over $M,N$ and the additional places used for the open heads, write $Z$ for the product of the vector or covector fixers at $F_0$ and the full compact groups on its other factors. The product decomposition of the group, character and Haar gives
\begin{equation}\label{a8:eq:full-finite-bottom}
 \frac{\kappa(Z)}{z_Zv_M}\le (1+b^{-6})b^{-6k|F_0|}.
\end{equation}
Indeed, on the full compact group $K$ take $Q_*=2$, $t=n_B$ in Theorem~\ref{thm:finite-mass}. This gives $\kappa(K)/(\mu(K)v_M)\le1+2^{1-n_B}\le1+b^{-6}$, including when $T$ contains primes of small residue characteristic. On a selected split factor take $Q_*=b^9$, $t_0=k-10^{10}n_B^4$, and $t=t_0+1+n_B$. The factor $Z_w$ has index $p_0^r-1$ in $K_w$, by transitivity on nonzero vectors and covectors. Thus
\[
 \mu(Z_w)+Q_*^{-t}\le2\mu(K_w)Q_*^{-t_0-1}\le b^{-6k}\mu(K_w),
\]
using $\mu(K_w)\ge2^{-n_B}$, $p_0\ge b^{10}$, and $9t_0\ge6k$. Here $k\ge t+1900n_B^4$ for large $x$. Since $\kappa(K_w)\ge\mu(K_w)^2v_{M,w}$, the ratio $\kappa(Z_w)/\mu(Z_w)$ is at most $b^{-6k}\kappa(K_w)/\mu(K_w)$. Multiplying these inequalities and using the full-compact-group estimate on the entire $T$ gives \eqref{a8:eq:full-finite-bottom}. In particular, the factor $1+b^{-6}$ is counted once, not once for each of the auxiliary local factors.

\subsection{Conjugacy averages and fixed vectors}
\begin{lemma}[The finite model at a level prime]\label{f3:lem:finite-model}
Let $i\in\{0,1\}$ and let $T$ be the set of places of $E$ above $p_i$. In the notation of Section~\ref{sec:finite-mass-proof} take the isotropic pairs $(u_{\rm gr}e_a,u_{\rm gr}e_a^*)$, $0\le a<\rho$, the vector $v=y'$ and the vector $u_{\rm gr}z$ of norm $-N$, with the lattice $\Lambda_{\rm gr}\otimes R_T$ of \eqref{f3:eq:graded-lattice}. Then this lattice is the unimodular integral model of that section, the group $K$ is the component at $T$ of the group $K$ of \eqref{f3:eq:levels}, and $K_M$ is the component at $T$ of $K_f$. Reduction in the frame $x_f$ gives an isomorphism $K/K_M\cong H_i$. The character $\chi_M$ is the component at $T$ of the finite Bessel character $\chi_f$, and its restriction to $K$ is the inflation of the function $\psi_U$ on $H_i$.
\end{lemma}
\begin{proof}
Theorem~\ref{f3:thm:graded-frame} gives the Gram matrix of the stated basis, with hyperbolic planes on the pairs, the identity on $X'$ and the block $\left(\begin{smallmatrix}0&-1\\-1&-N\end{smallmatrix}\right)$ on $(y',u_{\rm gr}z)$. This is the integral model of Section~\ref{sec:finite-mass-proof}. The prime $p_{1-i}$ is a unit at $T$, so the congruence modulo $M$ at $T$ is the congruence modulo $p_i$. For a unitary element the congruence at the chosen places implies the congruence at their conjugates, by the perfect pairing between the two components of the unimodular lattice, as in Section~\ref{f3:sec:covolume}. Hence $K_M$ is the component of $K_f$, and the reduction of Section~\ref{f3:sec:bessel-level} gives $K/K_M\cong H_i$. The coefficient of $u_{\rm gr}e_a$ in $g(u_{\rm gr}e_{a+1})$ equals the coefficient of $e_a$ in $ge_{a+1}$, so the simple-root sum of the scaled frame is $\sigma_0$. By the definition of $\psi_T$,
\[
 \chi_M(u)=\psi_T(M^{-1}\sigma_0(u))=\psi_{E,f}\bigl(-\sigma_0(u)/(M\Delta_E)\bigr)=\chi_f(u)
\]
for $u\in U$ supported at $T$. The character $\chi_M$ is right $K_M$-invariant, and $\psi_U$ is by definition the function that it induces on $K/K_M\cong H_i$, extended by zero outside the reduction of $U\cap K$.
\end{proof}

\begin{proposition}[Conjugacy average]\label{prop:bessel-character-mean}
Use the finite Bessel coordinates of Lemma~\ref{f3:lem:finite-model} and the measure of Theorem~\ref{thm:finite-mass}. For $i\in\{0,1\}$ define $\psi_U^\#(s)=|H_i|^{-1}\sum_{h\in H_i}\psi_U(hsh^{-1})$ for $s\in H_i$. Then $\sum_{s\in H_i}|\psi_U^\#(s)|^2\le2$.
\end{proposition}
\begin{proof}
Use $K$ over the places above $p_i$ (or its direct factor in the full semilocal group). Reduction is surjective since elementary, permutation and diagonal matrices lift. The integral unipotent factor has surjective reduction by its triangular coordinates; the trace-one element lifts the skew-Hermitian coordinates. For a lift $g_s$ of $s\in H_i$ the coset decomposition yields
\[
 C_K(g_s)=v_M\sum_{h\in H_i}\psi_U(hsh^{-1})=z_K\psi_U^\#(s).
\]
The function is constant on principal-level cosets. Thus
\begin{align*}
 v_M z_K^2\sum_{s\in H_i}|\psi_U^\#(s)|^2
 &=\int_K|C_K(x)|^2d\mu(x)\\
 &\le \kappa(K)\le z_Kv_M(z_K+2^{-t}).
\end{align*}
Choose $t=2n_B$, which satisfies the rank condition by the scales of Section~\ref{sec:scales}. Division gives $\sum_{s\in H_i}|\psi_U^\#(s)|^2\le1+2^{n_B-t}\le2$.
\end{proof}

We apply Theorem~\ref{thm:finite-mass} on a split block. It gives the gain from prescribing a nonzero vector at a split place. Indeed, its stabilizer in $\operatorname{GL}_r(\mathbb F_{p_0})$, for either the standard or contragredient action, has index $p_0^r-1$. If $Z$ is the inverse image of the stabilizer in one integral split block, then
\[
 \mu(Z)=\frac{\mu(K)}{p_0^r-1}.
\]
Put $q_*=b^9$, $t=k-10^{10}n_B^4$. For sufficiently large $x$, $t>0$, $t+1<r$, $k\ge t+1+n_B+1900n_B^4$ and $9t\ge6k$. Use \eqref{eq:finite-mass-input} in its sharper rank range $k\ge e+1900n_B^4$ at $e=t+1+n_B$. Since $p_0\ge b^{10}$,
\begin{align*}
 \mu(Z)+q_*^{-e}&\le q_*^{-t-1}\mu(K)+q_*^{-t-1-n_B}\\
 &\le 2q_*^{-t-1}\mu(K)\le q_*^{-t}\mu(K),\\
 \kappa(Z)\mu(K)b^{6k}&\le\mu(Z)v_M\mu(K)^2q_*^{-t}b^{6k}
 \le \kappa(K)\mu(Z).
\end{align*}
For $T=\coprod_{v\in F}T_v$, where $T_v$ is a split pair, the product coordinates give $G=\prod_{v\in F}G_v$, $\mu=\bigotimes_{v\in F}\mu_v$ and $\chi_M((x_v)_{v\in F})=\prod_{v\in F}\chi_{M,v}(x_v)$. If $Z=\prod_{v\in F}Z_v$, then
\[
 C_Z((x_v)_{v\in F})=\prod_{v\in F}C_{Z_v}(x_v),\qquad
 \kappa(Z)=\prod_{v\in F}\kappa(Z_v),\qquad \mu(Z)=\prod_{v\in F}\mu_v(Z_v).
\]
Multiplying the individual inequalities gives the product estimate. In particular the gain is $b^{-6k|F|}$ for a fixer at a set $F$ of places, provided the finite character and Haar normalizations factor over those blocks. This local calculation concerns $\kappa$; passage to the global orbital energy will use a separate estimate below.

Put $E_s:=B_s-r_\psi(s)$ for every $s\in H$.

\subsection{Fixers and leading minors}\label{sec:fixer-minors}
Use the ordered frame $E_w$ consisting of $e_0,\ldots,e_{\rho-1},z$ in the graded lattice coordinates at each chosen place $w$ above $p_0$, and the symmetric rational Gram matrix $J_w$ in the paired split coordinates. For $v\in\mathbb F_{p_0}^{n_B}\setminus\{0\}$ the vectors $E_wv$ and $J_wE_wv$ are nonzero. Let $\mathcal W_0$ be the set of the $f$ chosen places above $p_0$. For $F_0\subseteq\mathcal W_0$, choose at each $w\in F_0$ one of the following conditions on $s\in H$:
\[
 s_w E_wv_w=E_wv_w\qquad\text{or}\qquad
 s_w^{-\mathsf T}J_wE_wv_w=J_wE_wv_w,
 \qquad v_w\in\mathbb F_{p_0}^{n_B}\setminus\{0\}.
\]
Denote the intersection of the corresponding stabilizers by $H(F_0,\mathbf d)$. Let $E_{w,l}$ consist of the first $l$ columns of $E_w$ and put
\[
 \mathcal O=\bigcup_{w\in\mathcal W_0}\bigcap_{l=1}^{\rho}
 \{s\in H:\det(E_{w,l}^{\mathsf T}J_ws_wE_{w,l})\ne0\}.
\]
We will estimate the mass $\mu(\Omega)=\sum_{s\in\Omega}\theta(s)$, where $\theta(s)=\|B_s\|_{\rm HS}^2$. Here $\mu$ denotes counting with the weight $\theta$; the Haar measures used in the preceding subsection have their own domains.

The group-theoretic open condition admits a rational normal form. Write $G^{(j)}$ for the subgroup of $G_Y$ fixing $e_a,e_a^*$ for $a<j$. If $e_j^*$ has coefficient $p$ in $g e_j$ for $g\in G^{(j)}$, then $p\ne0$ permits elimination of the $j$-th hyperbolic pair.
\begin{lemma}[Elimination of an isotropic pair]\label{lem:open-floor}
For $g\in G^{(j)}(F)$ with $p\ne0$, there exist $a,b\in U(F)\cap G^{(j)}(F)$ and $g'\in G^{(j+1)}(F)$ with $g=a w_j(p)g'b^{-1}$, where $w_j(p)e_j=pe_j^*$ and $w_j(p)e_j^*=\bar p^{-1}e_j$. If $g$ preserves the graded lattice over a conjugation-stable local ring at which the basis and Gram matrix are unimodular, and $p$ is a unit, then all factors preserve that lattice.
\end{lemma}
\begin{proof}
Put $Z_j=(Ee_j+Ee_j^*)^\perp\cap(\bigoplus_{a<j}(Ee_a+Ee_a^*))^\perp$. Write $p^{-1}ge_j=e_j^*+v+ce_j$, $v\in Z_j$. With the Hermitian form conjugate-linear in its first variable, isotropy gives
\[
 0=h(p^{-1}ge_j,p^{-1}ge_j)=c+\bar c+h(v,v).
\]
Define $a e_j=e_j$, $a e_j^*=e_j^*+v+ce_j$, and $a w=w-h(v,w)e_j$ for $w\in Z_j$, with $a$ fixing the earlier pairs. The only changed Gram products are
\begin{align*}
 h(ae_j^*,ae_j^*)&=c+\bar c+h(v,v)=0,\\
 h(ae_j^*,aw)&=h(v,w)-h(v,w)=0,\\
 h(aw,aw')&=h(w,w')\quad(w,w'\in Z_j),\\
 h(ae_j,ae_j^*)&=1.
\end{align*}
Thus $a\in U(F)\cap G^{(j)}(F)$ and $aw_j(p)e_j=ge_j$. Set $h_0=(aw_j(p))^{-1}g$. It fixes $e_j$, so $h_0^{-1}e_j^*$ is isotropic with $e_j^*$-coefficient one. Apply the same construction to obtain $b e_j^*=h_0^{-1}e_j^*$. Then $g'=h_0b$ fixes both vectors of the pair. If $p$ is a unit, the coordinates $v,c$ and the linear functional $h(v,\cdot)$ are integral. The inverse of an integral isometry $A$ of a unimodular lattice is $J^{-1}A^*J$ and is integral. The same argument applies to $b$ and $w_j(p)$.
\end{proof}

For a rational element $\gamma$ let $\delta_j(\gamma)$ be the determinant of the leading $j$-by-$j$ matrix $(h(e_a,\gamma e_b))_{0\le a,b<j}$, and $\delta_0=1$. The actions of $U$ on this block on either side are unitriangular. In particular the minors are invariant under the two unipotent actions.
\begin{lemma}[Open normal form and the middle factor]\label{lem:open-normal-form}
Suppose $\delta_j(\gamma)\ne0$ for $1\le j\le\rho$. Then
\[
 \gamma=u^{-1}w_{\mathbf p}\sigma u',\quad
 w_{\mathbf p}=\prod_{a=0}^{\rho-1}w_a(p_a),\quad
 p_a=\delta_{a+1}(\gamma)/\delta_a(\gamma),\quad
 \sigma\in G^{(\rho)}(F),\ u,u'\in U(F).
\]
The middle factor $\sigma$ is determined by the relation induced on the quotient $A^\perp/A$, $A=\operatorname{span}_E\{e_a:0\le a<\rho\}$. If $t=h(z,\sigma z)$ and $d_{\mathbf p}=\prod_{a=0}^{\rho-1}p_a$, the full frame discriminant is
\[
 g_\gamma=d_{\mathbf p}\bar d_{\mathbf p}(t\bar t-N^2).
\]
If $g_\gamma\ne0$, then $|\tau(t)|>N$ for every $\tau\in\Phi$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:open-floor} at the first pair. After removing the first $j$ pairs, the next leading frame determinant is the product of the preceding $j$ pivots and the $e_j^*$-coordinate of the next column. Inductively this gives
\[
 \delta_j=\prod_{a=0}^{j-1}p_a,\qquad
 \delta_{j+1}=\left(\prod_{a=0}^{j-1}p_a\right)p_j.
\]
The correction at the $j$-th step fixes every earlier pair and therefore commutes with the earlier $w_a(p_a)$. This proves existence with the indicated pivots. Off the primes dividing the minors or the fixed lattice denominators, each pivot is a unit, so the local integral assertion follows by induction.

For the normal form with $u=u'=1$, the two isotropic spaces $A$ and $\gamma A$ are opposite, and the vectors orthogonal to both belong to $X_0\perp Ez$. The relation between the images of $v$ and $\gamma^{-1}v$ on $A^\perp/A$ is the graph of $\sigma^{-1}|_{X_0\perp Ez}$ in that ordering of the two images. Elements of $U$ act trivially on the quotient. Thus equality of relations forces equality of middle factors. The full frame pairing matrix of $w_{\mathbf p}\sigma$ is $\operatorname{diag}(p_0,\ldots,p_{\rho-1},t)$. The discriminant after subtracting the contribution of the line of norm $-N$ is therefore the displayed $g_\gamma$. Finally write $\sigma z=\omega+az$, $\omega\in X_0$. The norm equation gives
\[
 -N=h(\omega,\omega)-N\bar a a,
 \quad t=-Na,
 \quad t\bar t-N^2=N h(\omega,\omega).
\]
The form on $X_0$ is positive definite at every embedding. If the last expression is nonzero, $\omega\ne0$ and all its conjugate norms are positive.
\end{proof}

\subsection{Rational orbit sums}\label{sec:orbit-moment}
Put $I=|R_B|d_X$ and

\begin{equation}\label{eq:moment-dimension-scale}
 D_{\rm mom}:=\frac{d_X^2}{\mathfrak d\mu_r},
\end{equation}
where $\mathfrak d$ and $\mu_r$ are the definite Weyl dimension and the mass of Section~\ref{sec:equal-multiplicities}. We use the moment normalization only when the real formal-degree calculation identifies it with \eqref{eq:moment-dimension-scale}. The mass comparison needed for the orbital estimates is

\begin{equation}\label{eq:moment-window}
 b^{11kf}I\le D_{\rm mom}\le(M/b^6)^{kf}I.
\end{equation}
We derive the window from the mass and formal-degree formulas, keeping their precise application to the real coefficient as an input. Write $\mu_j$ for the mass of the standard unimodular genus of rank $j$ and $\chi_{E/F}$ for the quadratic character. Lemma~\ref{lem:finite-frames} verifies that $E/F$ is unramified at every finite place. For an integer lattice $\Lambda$ of this genus, the trace pairing on the local quadratic integer algebra is perfect. If $x$ lies in an overlattice with integral norms, then
\[
 h(x+by,x+by)-h(x,x)-h(by,by)=\operatorname{Tr}_{E/F}(b h(x,y))
\]
is integral for all integral scalars $b$ and $y\in\Lambda$. Hence $h(x,y)$ is integral, so $x\in\Lambda^\#=\Lambda$. The genus is maximal for integral norms. At nonsplit places the signed unit determinant is a norm, and at split places dual bases identify the stabilizer with the integral general linear group. The mass formula of Gan--Hanke--Yu \cite[Propositions 4.4--4.5 and (4.2)--(4.3)]{GHY} at these lattices gives
\[
 \mu_j=2^{1-fj}\prod_{l=1}^j|L_F(1-l,\chi_{E/F}^l)|.
\]
The root discriminant of $F$ equals that of $E$, since $E/F$ is unramified. Applying the functional equation in consecutive ranks, with the real gamma factor $\Gamma_\mathbb R(s+\epsilon)$ for $\epsilon\equiv l\pmod2$, gives

\begin{equation}\label{eq:mass-rank-ratio}
 \frac{\mu_l}{\mu_{l-1}}=\operatorname{rd}(E)^{f(l-1/2)}
 \left(\frac{(l-1)!}{(2\pi)^l}\right)^fL_F(l,\chi_{E/F}^l).
\end{equation}
For $l\ge2$, the Euler product bounds the error by
\begin{align*}
 |\log L_F(l,\chi_{E/F}^l)|&\le f\sum_{p\text{ prime}}\sum_{h\ge1}\frac{p^{-hl}}h\\
 &\le \frac{f}{1-2^{-l}}\left(2^{-l}+\int_2^\infty t^{-l}\,dt\right)
 \le4f2^{-l}.
\end{align*}
In particular the total error $e_m$ in taking logarithms of the product of \eqref{eq:mass-rank-ratio} for $k<l\le r$ is at most $4fm2^{-k}$.

Set $a_\tau=a$ on $A$ and $a_\tau=0$ elsewhere, $d_\infty=\prod_{\tau\in\Phi}\binom{k+a_\tau-1}{a_\tau}$, and let $H_X$ be the finite principal residue group of the source at $M$. In the standard flag coordinates there are $\rho(\rho+k)$ complex and $\rho$ skew coordinates in the unipotent radical. Reduction at the split places therefore gives
\[
 |R_B|=|H_X|M^{f\rho(2k+2\rho+1)},\qquad
 d_X=|H_X|(N^k-1)^f\mu_k d_\infty.
\]
Indeed, at $N$ each selected place contributes the orbit of one nonzero row, of cardinality $N^k-1$; the principal-level stabilizer is trivial by Lemma~\ref{lem:free-level}. The class count follows by summing the indices divided by the maximal-level stabilizer orders. Consequently

\begin{equation}\label{eq:moment-ratio-exact}
 \frac{D_{\rm mom}}I=\frac{d_\infty(N^k-1)^f\mu_k}{\mathfrak d\mu_rM^{f\rho(2k+2\rho+1)}}.
\end{equation}
The equality with the actual Bessel moment uses the prescribed flag-coordinate reduction of $R_B$, and the real comparison requires its formal degree in the Haar measure defining $B$. For clarity, the remaining formal-degree input is

\begin{equation}\label{eq:moment-degree-input}
 \log\mathfrak d=mk f\bar w-f\sum_{l=k-1}^{r-1}\log(l!)+e_d,
 \qquad |e_d|\le m^2 f\bar w+2mfr/x.
\end{equation}
For a regular Harish--Chandra parameter $\lambda_{i,\tau}$ indexed by $0\le i<r$, the compact-dual formal-degree formula is the product of $(\lambda_{i,\tau}-\lambda_{l,\tau})/(l-i)$ over $i<l$ and $\tau\in\Phi$. In the prescribed parameter, the factors with $l<k-1$ cancel. For each $k-1\le l<r$, the first $k-1$ differences are at least $\kappa_\tau$, and all the differences are bounded above by $\kappa_\tau(1+2/x)$. Thus the log of the numerator sum lies between $m(k-1)f\bar w$ and $mr(f\bar w+2f/x)$, yielding \eqref{eq:moment-degree-input}. This specifies the parameter inequalities and the real normalization needed for the input; their identification with the prescribed Bessel coefficient remains part of the real comparison.

Let $\delta_0=m-1=2\rho+1$ and $e_N=\log N-U\in[0,\sqrt L]$, with $U$ from \eqref{eq:level-window}. Substitute \eqref{eq:mass-rank-ratio}, \eqref{eq:level-window}, and \eqref{eq:moment-degree-input} into \eqref{eq:moment-ratio-exact}. The factorial products cancel except for $(k-1)!$ and the logarithm becomes
\begin{align*}
 \log(D_{\rm mom}/I)&=fk(\log M-15L/2)
       +\log\bigl(d_\infty((k-1)!)^f\bigr)+e,\\
 e&=-f\delta_0\rho\log M-\tfrac12f\delta_0^2\log\operatorname{rd}(E)
    +\tfrac12 f\delta_0m\log(2\pi)\\
 &\qquad+fk e_N+f\log(1-N^{-k})-e_d-e_m.
\end{align*}
The bounds of Section~\ref{sec:scales} give
\[
 \frac{|e|}{fkL}\le\frac{14m^2}{k}+\frac{2mr}{xkL}+\frac1{\sqrt L}
                 +\frac{2}{NkL}+\frac{4m2^{-k}}{kL}<\frac14
\]
for sufficiently large $x$. Also $(k+a)k\le b^{5/4}$ eventually, so
\[
 1\le d_\infty((k-1)!)^f\le((k+a)k)^{kf}\le b^{5kf/4}.
\]
Since $20L\le\log M\le22L$, these inequalities prove \eqref{eq:moment-window} at the stated mass and degree normalization.

Write $F_{\rm rem}$ for the amplitude block family after removing agreeing zero-cell terms of zero discriminant, and $F_{\rm rem}^\flat$ for its cut counterpart, defined by replacing the real coefficient by its cut function. For a block family $F'$ and a set $\Omega\subset H$, put
\[
 \mathscr M(F';\Omega)=\nu^{-2}\sum_{c,c'\in\mathcal C_X}\sum_{s\in\Omega}\|F'(c,s,c')\|_{\rm HS}^2.
\]
The normalized same-link moment $\mathscr L(\Omega)$ sums the squared cut amplitudes with nonzero discriminant, grouping terms with the same link in each block. We describe the link without restricting to the open normal form. Put $F_B=A\oplus Ez$ and $I_\gamma=A\cap\gamma A$. For $y\perp A+\gamma A$, its two images in the residual spaces are $v+\lambda'z$ and $v'+\lambda z$, with $v,v'\in X_0$. Let $P=X_0\perp Ez^+$ with $h(z^+,z^+)=N$. The equality of norms
\[
 h(v,v)-N|\lambda'|^2=h(v',v')-N|\lambda|^2
\]
gives equal positive norms of $v+\lambda z^+$ and $v'+\lambda'z^+$. The linear map $y\mapsto(v+\lambda z^+,v'+\lambda'z^+)$ has kernel $I_\gamma$ because each residual coordinate projection has kernel the corresponding isotropic space. Its image $\mathcal L_\gamma$ has dimension
\[
 r-\dim(A+\gamma A)-\dim I_\gamma=r-2\rho=k+1.
\]
Positivity makes both projections of $\mathcal L_\gamma$ to $P$ injective, hence bijective. Polarization shows that $\mathcal L_\gamma$ is the graph of a unitary map of $P$. Undoing the swap of the two $z$-coordinates recovers the residual relation used in Lemma~\ref{lem:open-normal-form}.

For two terms in a block, define $I_{12}=\mathcal L_\gamma\cap\mathcal L_{\gamma'}$, $q=k+1-\dim I_{12}$, and $X_{12}$ as the first $X_0$ projection of the subspace of $I_{12}$ on which both $z^+$ coefficients vanish. For the arithmetic count use the rational structure obtained from $Y_0$ by multiplication by $u_{\rm gr}$ in its finite adelic realization. Thus the rational lattice associated with a full adelic lattice $L_f$ in a rational subspace $T$ is $L_f\cap u_{\rm gr}T(E)$, with rational coordinates obtained by division by $u_{\rm gr}$. Intersections with subspaces in this convention mean intersections with their scaled rational points, and the completed lattices are used in local calculations. The scalar is an adelic isometry because $\bar u_{\rm gr}u_{\rm gr}=1$. Its action on every rational linear map commutes with that map, and the Hermitian products of scaled rational vectors are the original rational products. No archimedean embedding of $u_{\rm gr}$ is taken.
With the integral rational frame $A_R=\Lambda_c\cap A$ in this convention put
\[
 L_\gamma:=\{v\in\Lambda_c\cap X_0:v+Ma\perp\gamma F_B\text{ for some }a\in A_R\},
 \qquad L_{12}:=L_\gamma\cap L_{\gamma'}\cap X_{12}.
\]
For a positive Hermitian lattice $L=ve\widehat{\mathcal O}_E^{\,a}$, with rational basis columns $v$, adelic coordinate matrix $e$, and Hermitian form matrix $J$, use
\[
 d(L)^2:=|\operatorname{Nm}_{E/\Q}\det(v^*Jv)|\operatorname{ind}(\det e)^2,
\]
where $\operatorname{ind}(\det e)$ is the reciprocal of the product of the finite absolute values. It follows that $d(L')=[L:L']d(L)$ for a finite-index sublattice $L'$. In the pair estimate $d_{12}=d(L_{12})$ and $l=k-\operatorname{rank}_E L_{12}$. A residue $s$ meets at a chosen place above $M$ if its frame span intersects the original one nontrivially. The meet norm $\operatorname{meetNorm}(s)$ multiplies the norms of the meeting residue places, with the conjugate components in the paired frame convention.

We next separate the bounds on individual orbit terms from the summation argument. This isolates which estimates require the absolute real cutoff, the integral frame arithmetic, and the global open-cell energy.
\subsubsection{Absolute convergence and the cutoff error}
Use the normalized length \eqref{f3:eq:normalized-length}, the cut vector $W^\flat$ of \eqref{f3:eq:cut} and the reduced cutoffs of Lemma~\ref{f3:lem:reduced-cutoff}.

\begin{lemma}[Summation of the cutoff error]\label{lem:cutoff-assembly}
Suppose a nonnegative majorant $w$ and a constant $A_0$ satisfy
\begin{align*}
 \ell(y)^{3a_*}\|W(y)\|&\le w(y)\le A_0,\\
 A_0\int\beta_c(y)w(y)\,dy&\le\nu b^{400r^2f}|I_X|,\\
 \sum_{c'\in\mathcal C_X}\sum_{\gamma\in\mathcal G(c,s,c')}
 \beta_{c'}(\gamma^{-1}y)\ell(\gamma^{-1}y)^{-a_*}
 &\le 2b^{12n_B^3rf}.
\end{align*}
Assume $|I_X|\le b^{2kf}$. At the scales of Section~\ref{sec:parameters}, the series of amplitudes in \eqref{eq:bessel-amplitude} is absolutely summable in every row, and the sum of the cutoff errors in that row is at most $\nu b^{-k^3f}/2$.
\end{lemma}
\begin{proof}
Write $z=\gamma^{-1}y$ and $K_\gamma=W(y)\otimes W(z)^*$. For each $(y,z)$,
\[
 \|K_\gamma\|_{\mathrm{HS}}\le w(y)A_0\ell(y)^{-3a_*}\ell(z)^{-3a_*}
 \le w(y)A_0\ell(z)^{-a_*}.
\]
The norm of the difference with $W^\flat(y)\otimes W^\flat(z)^*$ equals $(1-\zeta(y)\zeta(z))\|K_\gamma\|_{\mathrm{HS}}$. If this factor is nonzero, then $\ell(y)\ell(z)\ge b$, so
\[
 \|K_\gamma-\zeta(y)\zeta(z)K_\gamma\|_{\mathrm{HS}}
 \le b^{-2a_*}w(y)A_0\ell(z)^{-a_*}.
\]
Summing the first bound and integrating against $\beta_c(y)\,dy$ gives, by Tonelli's theorem,
\begin{align*}
 &\sum_{c'\in\mathcal C_X}\sum_{\gamma\in\mathcal G(c,s,c')}
 \int\beta_c(y)\beta_{c'}(\gamma^{-1}y)\|K_\gamma\|_{\mathrm{HS}}\,dy\\
 &\qquad\le 2b^{12n_B^3rf}A_0\int\beta_c(y)w(y)\,dy
 \le2\nu b^{12n_B^3rf+400r^2f+2kf}.
\end{align*}
The second bound gives an additional factor $b^{-2r^3f}$ for the error. For sufficiently large $x$, the scale inequalities give $12n_B^3\le r$, $2k\le r^2$, and $403r^2\le r^3$, with $r^3\ge k^3$. Hence
\[
 -2r^3+12n_B^3r+400r^2+2k\le -2r^3+402r^2\le-k^3-1.
\]
Since $2b^{-f}\le1/2$, the claimed row error follows by the triangle inequality.
\end{proof}
Theorem~\ref{hyp:bessel-period-coordinates} supplies the three premises of Lemma~\ref{lem:cutoff-assembly}. Thus the sum of cutoff errors in each row is at most $\nu b^{-k^3f}/2$. We retain the estimates on the stable cut pieces and the rational orbit terms below.

\begingroup
\subsection{Rational terms, cells and stable pieces}\label{f3:sec:cells}
We fix the objects that the orbital estimates use. Put $n_B=\rho+1$ and let $f_0,\ldots,f_\rho$ be the Bessel frame, $f_a=e_a$ for $a<\rho$ and $f_\rho=z$. Write $A=\operatorname{span}\{e_a:a<\rho\}$ and $F_B=A\oplus Ez$, so that $F_B^\perp=A\oplus X_0$. For $\gamma\in G_Y(F)$ put
\[
 Z_\gamma=\bigl(h(f_a,\gamma f_b)\bigr)_{0\le a,b\le\rho}\in M_{n_B}(E),\qquad
 \delta_l(\gamma)=\det\bigl(h(f_a,\gamma f_b)\bigr)_{0\le a,b<l}\quad(0\le l\le n_B),
\]
with $\delta_0=1$, and define the \emph{frame discriminant}
\begingroup
\begin{equation}\label{f3:eq:frame-discriminant}
 g_\gamma=\delta_{n_B}(\gamma)\overline{\delta_{n_B}(\gamma)}-N^2\,\delta_\rho(\gamma)\overline{\delta_\rho(\gamma)}\in F .
\end{equation}
\endgroup
For $u\in U(F)$ let $\chi(u)=\chi_f(u_f)=\psi_{E,f}(-\sigma_0(u)/(M\Delta_E))$. The coordinate $\sigma_0$ is additive on $U$. Indeed the factorization \eqref{f3:eq:unipotent-product} and \eqref{f3:eq:eichler} show that $-h(\omega_a,e_{a+1})$ is the coefficient of $e_a$ in $uf_{a+1}$, so
\begingroup
\begin{equation}\label{f3:eq:sigma-coefficients}
 \sigma_0(u)=\sum_{a<\rho}\bigl(\text{coefficient of }e_a\text{ in }uf_{a+1}\bigr),
\end{equation}
\endgroup
and $uf_{a+1}\in f_{a+1}+\operatorname{span}\{e_b:b\le a\}$. Hence $\chi$ is a character of $U(F)$. Let $\psi_U$ be the character of $U_\infty$ with $W(uy)=\psi_U(u)W(y)$ in Corollary~\ref{f3:cor:normalized-bessel}. The identity after that corollary gives $\psi_U(u_\infty)=\chi(u)^{-1}$ for $u\in U(F)$. We say that $\gamma$ \emph{agrees} if $\chi(u)=\chi(u')$ for all $u,u'\in U(F)$ with $u\gamma=\gamma u'$. A pair $(\mu,\mu')\in E^2$ \emph{occurs at} the index $j\le\rho$ if there are $x,y\in E^{j+1}$ with
\[
 \sum_{a\le j}x_af_a=\gamma\sum_{a\le j}y_af_a,\qquad x_j=\mu,\quad y_j=\mu' .
\]
Put $I_\gamma=A\cap\gamma A$, as in Section~\ref{sec:orbit-moment}.

Fix $c,c'\in\mathcal C_X$ and $s\in H$. Let $U_c^0$ be the group of all $u\in U_c$ with $uf_a=f_a$ for $0\le a\le\rho$. A \emph{term} of the block $(c,s,c')$ is a double coset $U_c^0\gamma U_{c'}^0\subset\mathcal G(c,s,c')$. We denote a term by any of its elements, and a term over $(c,s)$ is a pair $(c',\gamma)$. The residue of a term is $s$, the reduction of $h_c^{-1}\gamma_fh_{c'}$, so a term determines its residue. Fix representatives of the cosets $sR_B$ in $H$. Every $s\in H$ is then $s_0t$ with $s_0$ a representative and $t\in R_B$, and we call $t$ the \emph{label} of $s$ and of the terms with residue $s$. The label set is $\bar R_0=R_B$. The amplitude of a term is the sum of $F_{\gamma'}(c,c')$ over its elements $\gamma'$.

A subset $T\subset\mathcal G(c,s,c')$ is \emph{stable} if $U_cTU_{c'}=T$. The set $\mathcal G(c,s,c')$ is stable, because the elements of $U_c$ and $U_{c'}$ have trivial reduction, and a stable set is a union of terms. The \emph{stable piece} and the \emph{stable cut piece} of a stable set $T$ are
\[
 F_T(c,c')=\sum_{\gamma\in T}F_\gamma(c,c'),\qquad
 F_T^\flat(c,c')=\sum_{\gamma\in T}\int_{G_\infty}\beta_c(y)\beta_{c'}(\gamma_\infty^{-1}y)W^\flat(y)\otimes W^\flat(\gamma_\infty^{-1}y)^*\,dy ,
\]
with the cutoffs of Theorem~\ref{hyp:bessel-period-coordinates} and $W^\flat=\zeta W$ from \eqref{f3:eq:cut}. Both series converge absolutely by Lemma~\ref{f3:lem:absolute}. A term is \emph{near} if it has an element $\gamma$ and there is $y\in G_\infty$ with
\[
 \beta_c(y)\zeta(y)\ne0\quad\text{and}\quad\beta_{c'}(\gamma_\infty^{-1}y)\zeta(\gamma_\infty^{-1}y)\ne0 .
\]
A term that is not near has zero cut integrands, so the stable cut piece of $T$ is the sum of the cut amplitudes of the near terms in $T$.

\begin{lemma}[Invariance]\label{f3:lem:orbit-invariants}
Let $\gamma\in G_Y(F)$ and $u,u'\in U(F)$.
\begin{enumerate}[label=(\roman*)]
\item $\delta_l(u\gamma u')=\delta_l(\gamma)$ for $0\le l\le n_B$, $g_{u\gamma u'}=g_\gamma$, $I_{u\gamma u'}=uI_\gamma$, and $u\gamma u'$ agrees exactly when $\gamma$ agrees. The link $\mathcal L_{u\gamma u'}$ of Section~\ref{sec:orbit-moment} equals $\mathcal L_\gamma$.
\item If $\gamma\in\mathcal G(c,s,c')$, $u\in U_c^0$ and $u'\in U_{c'}^0$, then $Z_{u\gamma u'}=Z_\gamma$ and $L_{u\gamma u'}=L_\gamma$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) We have $h(f_a,u\gamma u'f_b)=h(u^{-1}f_a,\gamma u'f_b)$, and $u^{-1}f_a$ and $u'f_b$ differ from $f_a$ and $f_b$ by combinations of earlier frame vectors. Thus $Z_{u\gamma u'}=T_1^*Z_\gamma T_2$ with upper unitriangular $T_1,T_2$, and the leading minors are unchanged. The groups $U(F)$ preserve $A$, which gives $I_{u\gamma u'}=A\cap u\gamma A=uI_\gamma$. If $v(u\gamma u')=(u\gamma u')v'$ then $(u^{-1}vu)\gamma=\gamma(u'v'u'^{-1})$, and $\chi$ is invariant under conjugation. A vector $y$ is orthogonal to $A+\gamma A$ exactly when $uy$ is orthogonal to $A+u\gamma u'A$. The elements of $U(F)$ act trivially on $A^\perp/A$, so $uy\equiv y$ and $(u\gamma u')^{-1}uy=u'^{-1}\gamma^{-1}y\equiv\gamma^{-1}y$ modulo $A$, and the two vectors have the same image in the link.

(ii) The first equality holds because $u^{-1}$ and $u'$ fix the frame. The frame $u\gamma u'f_b=u\gamma f_b$ is orthogonal to $v+Ma$ exactly when $\gamma f_b$ is orthogonal to $u^{-1}(v+Ma)$. By the description of $U_c$ before Lemma~\ref{f3:lem:unipotent-lattice}, the element $u^{-1}$ preserves $\Lambda_c$ and $A_R=\Lambda_c\cap A$, and $(u^{-1}-1)v\in M\Lambda_c$. It acts trivially on $A^\perp/A$, so $(u^{-1}-1)v\in M\Lambda_c\cap A=MA_R$ for $v\in\Lambda_c\cap X_0$. Hence $L_{u\gamma}=L_\gamma$, and $L_{\gamma u'}=L_\gamma$ because $u'F_B=F_B$.
\end{proof}
By Lemma~\ref{f3:lem:orbit-invariants} the matrix $Z_\gamma$, the minors $\delta_l(\gamma)$, the discriminant $g_\gamma$, agreement, the link and the term lattice $L_\gamma$ are functions of the term.

\begin{lemma}[The frame discriminant]\label{f3:lem:discriminant}
Let $\gamma\in G_Y(F)$.
\begin{enumerate}[label=(\roman*)]
\item The Gram matrix of the $2n_B$ vectors $f_0,\ldots,f_\rho,\gamma f_0,\ldots,\gamma f_\rho$ has determinant $(-1)^{n_B}g_\gamma$.
\item The radical of $F_B+\gamma F_B$ is $I_\gamma$, and $g_\gamma=0$ exactly when $F_B\cap\gamma F_B\ne0$.
\item $\tau(g_\gamma)\ge0$ for every $\tau\in\Phi$.
\item If $\gamma\in\mathcal G(c,s,c')$, then $Z_\gamma$ has entries in $\mathcal O_E$ and $g_\gamma\in\mathcal O_F$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The Gram matrix is $\left(\begin{smallmatrix}J_F&Z_\gamma\\Z_\gamma^*&J_F\end{smallmatrix}\right)$ with $J_F=-N\,e_\rho e_\rho^{\mathsf T}$. For invertible $Z=Z_\gamma$ the block formula gives the determinant $(-1)^{n_B}\det Z^*\det(Z-J_FZ^{-*}J_F)=(-1)^{n_B}|\det Z|^2\bigl(1-N^2|(Z^{-1})_{\rho\rho}|^2\bigr)$, because $Z^{-1}J_FZ^{-*}J_F$ has rank one. Cramer's rule gives $(Z^{-1})_{\rho\rho}=\delta_\rho/\delta_{n_B}$, which proves (i) for invertible $Z$, and both sides are polynomials in the entries of $Z$ and $\bar Z$.

(ii) At a real place the form on $F_B^\perp=A\oplus X_0$ is positive semidefinite with null space $A$. A vector of the radical of $F_B+\gamma F_B$ is isotropic and lies in $F_B^\perp\cap(\gamma F_B)^\perp$, hence in $A\cap\gamma A$. Conversely $I_\gamma$ is orthogonal to $F_B$ and to $\gamma F_B$. If $F_B\cap\gamma F_B\ne0$ the $2n_B$ vectors are dependent and $g_\gamma=0$ by (i). If $F_B\cap\gamma F_B=0$ they are independent and $I_\gamma=0$, so the form on their span is nondegenerate and $g_\gamma\ne0$.

(iii) Let $g_\gamma\ne0$ and fix a real place. The space $F_B+\gamma F_B$ has dimension $2n_B$ and a nondegenerate form. A negative semidefinite subspace meets a maximal positive definite subspace trivially, so its dimension is at most the negative index. The subspace $F_B$ is negative semidefinite of dimension $n_B$, and the negative index of $Y_0$ is $n_B$. Hence the form on $F_B+\gamma F_B$ has signature $(n_B,n_B)$ and its Gram determinant has the sign $(-1)^{n_B}$.

(iv) The vectors $u_{\rm gr}f_a$ lie in $\Lambda_{c'}$ and in $\Lambda_c$, and $\gamma_f\Lambda_{c'}=\Lambda_c$. Since $u_{\rm gr}\bar u_{\rm gr}=1$ and $\Lambda_c$ is integral, $h(f_a,\gamma f_b)=h(u_{\rm gr}f_a,u_{\rm gr}\gamma f_b)\in\widehat{\mathcal O}_E\cap E=\mathcal O_E$.
\end{proof}

\begin{lemma}[Eichler maps along an isotropic vector]\label{f3:lem:general-eichler}
Let $a,v\in Y_0$ with $h(a,a)=h(a,v)=0$ and $\tau_0=-\zeta_3$. The map
\[
 \mathsf E(a,v)w=w+h(v,w)a-h(a,w)v-\tau_0h(v,v)h(a,w)a
\]
is an isometry of $Y_0$, and $\gamma\mathsf E(a,v)\gamma^{-1}=\mathsf E(\gamma a,\gamma v)$ for $\gamma\in G_Y(F)$. If $j<\rho$, $a\in\operatorname{span}\{e_b:b\le j\}$ and $h(v,e_b)=0$ for all $b\le j$, then $\mathsf E(a,v)\in U(F)$ and
\[
 \sigma_0(\mathsf E(a,v))=a_j\,h(v,f_{j+1}),
\]
where $a_j$ is the coefficient of $e_j$ in $a$.
\end{lemma}
\begin{proof}
Write $\alpha=h(v,w)$, $\beta=h(a,w)$ and $\alpha',\beta'$ for the same numbers with $w'$. Expanding $h(\mathsf Ew,\mathsf Ew')$ with $h(a,a)=h(a,v)=0$ gives
\[
 h(w,w')+\alpha'\bar\beta-\beta'\bar\alpha+\bar\alpha\beta'-\bar\beta\alpha'+h(v,v)\bar\beta\beta'(1-\tau_0-\bar\tau_0)=h(w,w'),
\]
since $\tau_0+\bar\tau_0=1$. The conjugation rule is immediate. Assume the stated conditions. The space $A$ is totally isotropic and orthogonal to $z$, so $h(a,w)=0$ and $\mathsf E(a,v)w=w+h(v,w)a$ for $w\in A\oplus X_0\oplus Ez=A^\perp$. For $w=e_b$ with $b\le j$ this is $e_b$, and for $j<b<\rho$ it lies in $e_b+\operatorname{span}\{e_l:l\le j\}$. The isometry $\mathsf E(a,v)$ therefore preserves the flag of the $e_b$, acts trivially on its graded pieces and acts trivially on $A^\perp/A$. These are the elements of $U(F)$. The coefficient of $e_l$ in $\mathsf E(a,v)f_{l+1}=f_{l+1}+h(v,f_{l+1})a$ is $h(v,f_{l+1})a_l$. It vanishes for $l<j$ because $h(v,e_{l+1})=0$, and for $l>j$ because $a_l=0$. The formula for $\sigma_0$ follows from \eqref{f3:eq:sigma-coefficients}.
\end{proof}

\begin{proposition}[Rational climbing]\label{f3:prop:climbing}
Let $\gamma\in G_Y(F)$ agree. If a pair $(\mu,\mu')$ occurs at an index $j<\rho$, then it occurs at $j+1$. Consequently it occurs at $\rho$, and $\mu\bar\mu=\mu'\bar\mu'$.
\end{proposition}
\begin{proof}
Let $\sum_{a\le j}x_af_a=\gamma\sum_{a\le j}y_af_a$ with $x_j=\mu$ and $y_j=\mu'$. Let $v\in Y_0$ be orthogonal to $f_b$ and to $\gamma f_b$ for all $b\le j$, and put $v'=\gamma^{-1}v$. For $t_0\in E$ put $a=t_0\sum_{a\le j}x_af_a$ and $a'=t_0\sum_{a\le j}y_af_a$, so that $a=\gamma a'$. Lemma~\ref{f3:lem:general-eichler} applies to $(a,v)$ and to $(a',v')$, and $\mathsf E(a,v)\gamma=\gamma\mathsf E(a',v')$. Agreement gives $\chi(\mathsf E(a,v))=\chi(\mathsf E(a',v'))$, that is,
\[
 \psi_{E,f}\Bigl(-\frac{t_0c_0}{M\Delta_E}\Bigr)=1\quad(t_0\in E),\qquad c_0=\mu\,h(v,f_{j+1})-\mu'\,h(v,\gamma f_{j+1}) .
\]
The character $\psi_{E,f}$ is not trivial on $E$, so $c_0=0$. Thus $h(v,\mu f_{j+1}-\mu'\gamma f_{j+1})=0$ for every $v$ orthogonal to the $f_b$ and $\gamma f_b$ with $b\le j$. The form is nondegenerate, so $\mu f_{j+1}-\mu'\gamma f_{j+1}$ lies in the span of these vectors, which is an occurrence of $(\mu,\mu')$ at $j+1$. At the index $\rho$ the two sides have the norms $-N\mu\bar\mu$ and $-N\mu'\bar\mu'$.
\end{proof}

\begin{theorem}[Cell rank]\label{f3:thm:cell-rank}
Let $\gamma\in G_Y(F)$.
\begin{enumerate}[label=(\roman*)]
\item If $g_\gamma\ne0$, then $\delta_{n_B}(\gamma)\ne0$ and $I_\gamma=0$. We say that $\gamma$ has cell rank $n_B$ and belongs to the top cell.
\item If $\gamma$ agrees and $g_\gamma=0$, there are a unique index $0\le j\le\rho$ and a unique $\zeta\in E$ with $\zeta\bar\zeta=1$ such that $(\zeta,1)$ occurs at every index $a\ge j$ and $\delta_j(\gamma)\ne0$. Moreover $\dim I_\gamma=\rho-j$, and
\[
 A=\operatorname{span}\{f_a:a<j\}\oplus I_\gamma,\qquad\gamma A=\operatorname{span}\{\gamma f_a:a<j\}\oplus I_\gamma .
\]
We call $j$ the cell rank of $\gamma$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Let $Z_\gamma y=0$. Then $\gamma\sum y_af_a$ is orthogonal to $F_B$, so its norm is nonnegative at a real place. The norm is $-Ny_\rho\bar y_\rho$, hence $y_\rho=0$ and the vector is an isotropic element of $A\oplus X_0$, that is, an element of $A$. It lies in $F_B\cap\gamma F_B$, which is zero by Lemma~\ref{f3:lem:discriminant}(ii). Hence $y=0$, and $I_\gamma\subset F_B\cap\gamma F_B=0$.

(ii) We call a nonzero vector $w=\sum x_af_a=\gamma\sum y_af_a$ a common vector and the largest index with $(x_a,y_a)\ne0$ its top index. By Proposition~\ref{f3:prop:climbing}, and by the comparison of norms when the top index is $\rho$, both top coefficients have the same norm to $F$, so both are nonzero. Lemma~\ref{f3:lem:discriminant}(ii) gives a common vector. Let $j$ be the least top index of a common vector. Dividing by the top coefficient $y_j$ gives a pair $(\zeta,1)$ with $\zeta\bar\zeta=1$ that occurs at $j$, hence at every $a\ge j$. Let $w_a$ be a common vector with top index $a$ and top coefficients $(\zeta,1)$, for $j\le a\le\rho$. If a pair $(\zeta',1)$ occurs at some $a\ge j$, the difference of the two common vectors has top coefficients $(\zeta-\zeta',0)$ at $a$, which forces $\zeta'=\zeta$. The vectors $w_j,\ldots,w_\rho$ are independent. Subtracting multiples of them from a common vector lowers its top index, and a common vector has top index at least $j$, so they span $F_B\cap\gamma F_B$. The vectors $w_a$ with $a<\rho$ lie in $A\cap\gamma A$ and span it. This gives $\dim I_\gamma=\rho-j$ and the two decompositions.

Suppose $\delta_j(\gamma)=0$. Then there is $y\ne0$ supported on the indices below $j$ such that $u=\gamma\sum_{b<j}y_bf_b$ is orthogonal to $f_a$ for $a<j$. For $a\ge j$ we have $h(w_a,u)=0$, since $w_a\in\gamma F_B$ and $u\in\gamma A$. Induction on $a$ and $w_a\in\zeta f_a+\operatorname{span}\{f_b:b<a\}$ give $h(f_a,u)=0$ for all $a\le\rho$. Thus $u\in A\oplus X_0$ is isotropic, so $u\in A$, and $u$ is a common vector with top index below $j$. This contradicts the choice of $j$. Finally let $j'$ satisfy the two conditions of (ii). Then $j'\ge j$ by the choice of $j$. If $j'>j$, the vector $w_j\in A$ is orthogonal to $F_B$, and its second coefficient vector is a nonzero kernel vector of the leading block of size $j'$, so $\delta_{j'}(\gamma)=0$.
\end{proof}

\begin{proposition}[Zero cell]\label{f3:prop:zero-cell}
Let $\gamma\in G_Y(F)$. The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $\gamma$ agrees, $g_\gamma=0$ and the cell rank of $\gamma$ is zero.
\item $\gamma=\zeta\gamma_0$ with $\zeta\in E$, $\zeta\bar\zeta=1$, and $\gamma_0\in R(F)=U(F)\rtimes U(X_0)(F)$.
\end{enumerate}
If such a $\gamma$ lies in $\mathcal G(c,s,c')$, then $\zeta$ is a root of unity in $\mathcal O_E$. If moreover $s$ fixes the reduction of $u_{\rm gr}e_0$ at all chosen places above one of the primes $p_0,p_1$, as the elements of $R_B$ do, then $\zeta=1$.
\end{proposition}
\begin{proof}
Assume (i). By Theorem~\ref{f3:thm:cell-rank} the pair $(\zeta,1)$ occurs at every index, so $\gamma_0=\zeta^{-1}\gamma$ maps $f_a$ into $f_a+\operatorname{span}\{f_b:b<a\}$ for all $a\le\rho$. It preserves $A$ and its flag, and it induces on $A^\perp/A\cong X_0\oplus Ez$ a unitary map that fixes $z$, of the form $\delta\oplus1$ with $\delta\in U(X_0)(F)$. Then $\gamma_0j_X(\delta)^{-1}$ acts trivially on the graded pieces of the flag, so it lies in $U(F)$. Conversely let $\gamma=\zeta nj_X(\delta)$. The frames $F_B$ and $\gamma F_B$ coincide, so $g_\gamma=0$ and $I_\gamma=A$. If $u\gamma=\gamma u'$ with $u,u'\in U(F)$, then $u'$ is the conjugate of $u$ by $nj_X(\delta)$, and $\sigma_0$ is invariant under conjugation by $U$ and by $U(X_0)$, so $\gamma$ agrees. The cell rank is zero because $\dim I_\gamma=\rho$.

For $\gamma\in\mathcal G(c,s,c')$ the vector $\gamma(u_{\rm gr}e_0)=\zeta u_{\rm gr}e_0$ lies in $\Lambda_c$, so $\zeta\in\widehat{\mathcal O}_E\cap E=\mathcal O_E$, and an algebraic integer all of whose conjugates have absolute value one is a root of unity. The class representatives $h_c,h_{c'}$ fix $e_0$, so $s$ multiplies the reduction of $u_{\rm gr}e_0$ by $\zeta$. The elements $n\,j_X(a)$ of the integral Bessel group fix $e_0$. Under the last assumption $\zeta\equiv1$ at the $f$ chosen places above $p_i$, and $\zeta\ne1$ would give $p_i^f\le|\operatorname{Nm}_{E/\Q}(\zeta-1)|\le2^{2f}$, contrary to $p_i\ge b^{10}$.
\end{proof}

\begin{proposition}[Nonagreeing orbits]\label{f3:prop:nonagreeing}
Let $\gamma\in\mathcal G(c,s,c')$ and $T=U_c\gamma U_{c'}$. If $\gamma$ does not agree, then $F_T(c,c')=0$ and $F^\flat_T(c,c')=0$.
\end{proposition}
\begin{proof}
Let $\Gamma_\gamma=U_c\cap\gamma U_{c'}\gamma^{-1}$. The map $(u,u')\mapsto u\gamma u'^{-1}$ identifies $(U_c/\Gamma_\gamma)\times U_{c'}$ with $T$ after a choice of coset representatives. The character $\chi$ is trivial on $U_{c'}$, so $W(u'_\infty y)=W(y)$ and $\sum_{u'\in U_{c'}}\beta_{c'}(u'_\infty y)=1$. By Lemma~\ref{f3:lem:absolute} the series converges absolutely, and summing first over $u'$ and substituting $y\mapsto u_\infty y$ gives
\[
 F_T(c,c')=\int_{G_\infty}\beta^\gamma(y)\,\Psi(y)\,dy,\qquad\beta^\gamma(y)=\sum_{u\in U_c/\Gamma_\gamma}\beta_c(u_\infty y),\quad\Psi(y)=W(y)\otimes W(\gamma_\infty^{-1}y)^* .
\]
Let $U_\gamma=U\cap\gamma U\gamma^{-1}$, a unipotent group over $F$, and let $U_{\gamma,\infty}$ be its group of real points. The law of Corollary~\ref{f3:cor:normalized-bessel} gives $\Psi(vy)=\xi(v)\Psi(y)$ for $v\in U_{\gamma,\infty}$, with the continuous character $\xi(v)=\psi_U(v)\,\overline{\psi_U(\gamma_\infty^{-1}v\gamma_\infty)}$. On rational points $\xi(v_\infty)=\chi(v)^{-1}\chi(\gamma^{-1}v\gamma)$. The rational points of the unipotent group $U_\gamma$ are dense in $U_{\gamma,\infty}$, so $\xi$ is trivial exactly when $\gamma$ agrees. The level $K_f$ is normal in $K$ and $h_c^{-1}\gamma_fh_{c'}\in K$, so $\gamma U_{c'}\gamma^{-1}=\gamma U(F)\gamma^{-1}\cap h_cK_fh_c^{-1}$ and $\Gamma_\gamma=U_\gamma(F)\cap h_cK_fh_c^{-1}$. This is an arithmetic subgroup of $U_\gamma$, hence discrete and cocompact in $U_{\gamma,\infty}$. The character $\xi$ is trivial on it, because $\chi$ is trivial on $U_c$ and on $U_{c'}$. The function $\beta^\gamma$ is nonnegative and satisfies $\sum_{v\in\Gamma_\gamma}\beta^\gamma(v_\infty y)=1$, and $\Psi$ is $\Gamma_\gamma$-invariant. Hence $\int_{\Gamma_\gamma\backslash G_\infty}\|\Psi\|=\int_{G_\infty}\beta^\gamma\|\Psi\|<\infty$, and unfolding gives
\[
 F_T(c,c')=\int_{U_{\gamma,\infty}\backslash G_\infty}\Psi(y)\Bigl(\int_{\Gamma_\gamma\backslash U_{\gamma,\infty}}\xi(v)\,dv\Bigr)d\dot y .
\]
The inner integral of a nontrivial character over the compact quotient vanishes. The length $\ell_1$ is an infimum over the group $R_1\supset U_1$, so the function $\zeta$ is invariant under left translation by $U_\infty$, and the same argument applies to $W^\flat$.
\end{proof}

\begin{proposition}[Near terms]\label{f3:prop:near-bounds}
Let $x$ be so large that Theorem~\ref{hyp:bessel-period-coordinates} holds, and let $\gamma$ be a near term of a block $(c,s,c')$. For every $\tau\in\Phi$,
\[
 |\tau(h(f_a,\gamma f_b))|\le b^{62n_B+8},\qquad|\tau(\delta_l(\gamma))|^2\le b^{270n_B^2}\quad(l\le n_B),\qquad0\le\tau(g_\gamma)\le b^{270n_B^2}.
\]
Consequently $|\operatorname{Nm}_{E/\Q}\delta_l(\gamma)|\le b^{270n_B^2f}$ and $|\operatorname{Nm}_{F/\Q}g_\gamma|\le b^{270n_B^2f}$.
\end{proposition}
\begin{proof}
By Lemma~\ref{f3:lem:orbit-invariants} we may take for $\gamma$ the element in the definition of a near term. Choose $y$ as in that definition and put $y'=\gamma_\infty^{-1}y$. Then $y\in\mathfrak F_c$, $y'\in\mathfrak F_{c'}$, and $\ell_1(y_\tau),\ell_1(y'_\tau)<b^{6n_B+2}$ because $\zeta(y)\zeta(y')\ne0$. Lemma~\ref{f3:lem:reduced-cutoff} gives $\|y_\tau^{-1}e_a\|\le b^{6n_B+4}$ and $\|y_\tau'^{-1}e_b\|\le b^{6n_B+4}$. The relations $d_\tau^*Jd_\tau=J_1$, $d_\tau f_a=c_{\tau a}f_a$ with $c_{\tau a}=N^{-1/2}t_\tau^{\rho-a}$, and $y_\tau\in U(J_1)$ give, as in the proof of Theorem~\ref{f3:thm:packing},
\[
 \tau(h(f_a,\gamma f_b))=(c_{\tau a}c_{\tau b})^{-1}\,(y_\tau^{-1}e_a)^*J_1\,(y_\tau'^{-1}e_b),\qquad|c_{\tau a}|^{-1}\le N^{1/2},
\]
and $N\le b^{50n_B}$ gives the first bound. A minor of order $l\le n_B$ is a sum of at most $n_B^{n_B}$ products of $l$ entries, so $|\tau(\delta_l)|\le b^{(62n_B+9)n_B}$ by $n_B\le b$, and $2(62n_B+9)n_B\le270n_B^2$. Lemma~\ref{f3:lem:discriminant}(iii) and \eqref{f3:eq:frame-discriminant} give $0\le\tau(g_\gamma)\le|\tau(\delta_{n_B})|^2$. The norms are the products over $\tau\in\Phi$.
\end{proof}

A term has a cell rank if it agrees or has nonzero discriminant. For a term of cell rank $j$ put $\epsilon_j=1$ if $j=n_B$ and $\epsilon_j=0$ otherwise, $j_0=\min(\rho,j)$, and
\begingroup
\begin{equation}\label{f3:eq:gauge}
 \mu_\gamma=\frac{|\operatorname{Nm}_{E/\Q}\delta_j(\gamma)|}{N^{2f\epsilon_j}},\qquad D_\gamma=|\operatorname{Nm}_{F/\Q}g_\gamma|,\qquad
 G_\gamma=\max\Bigl\{\frac{N^f\mu_\gamma}{i_\gamma i_{\gamma^{-1}}},D_\gamma\Bigr\} .
\end{equation}
\endgroup
The two indices $i_\gamma$ and $i_{\gamma^{-1}}$ compare the pairings of the isotropic lattices with the two frames. Let $A_R^{\rm ad}=\Lambda_c\cap(A\otimes\mathbb A_{E,f})=\bigoplus_{a<\rho}\widehat{\mathcal O}_Eu_{\rm gr}e_a$ and let $A'_R$ be the same lattice regarded in $\Lambda_{c'}$. With the maps
\[
 \varphi_\gamma(v)=\bigl(h(u_{\rm gr}\gamma f_b,v)\bigr)_{b\le\rho},\qquad\varphi'_\gamma(v)=\bigl(h(u_{\rm gr} f_b,\gamma v)\bigr)_{b\le\rho}\qquad(v\in A\otimes\mathbb A_{E,f}),
\]
which take integral values on $A_R^{\rm ad}$ and $A'_R$, respectively, since both arguments belong to the corresponding class lattice, we put
\[
 i_\gamma=\Bigl[\varphi_\gamma(A_R^{\rm ad}):\varphi_\gamma\Bigl(\bigoplus_{a<j_0}\widehat{\mathcal O}_Eu_{\rm gr}e_a\Bigr)\Bigr],\qquad
 i_{\gamma^{-1}}=\Bigl[\varphi'_\gamma(A'_R):\varphi'_\gamma\Bigl(\bigoplus_{a<j_0}\widehat{\mathcal O}_Eu_{\rm gr}e_a\Bigr)\Bigr].
\]
For $j\ge\rho$ both indices are one. For $j<\rho$ Theorem~\ref{f3:thm:cell-rank} gives $A=\operatorname{span}\{f_a:a<j\}\oplus I_\gamma$, the space $I_\gamma\subset\gamma A$ is orthogonal to $\gamma F_B$, and $\varphi_\gamma$ is injective on $\operatorname{span}\{f_a:a<j\}$ because $\delta_j(\gamma)\ne0$. The two modules in the definition of $i_\gamma$ are therefore lattices in the same space of rank $j$, and the index is finite. The same holds for $i_{\gamma^{-1}}$. For $u\in U_c$ and $u'\in U_{c'}$ the maps $u^{-1}$ and $u'$ preserve $A_R^{\rm ad}$, $A'_R$ and the sublattices spanned by the first $j_0$ basis vectors, and they change the frames $\gamma f$ and $f$ by unitriangular matrices with entries in $\mathcal O_E$. The two indices are therefore functions of the term. Thus $i_\gamma,i_{\gamma^{-1}}\ge1$, $\mu_\gamma>0$ and $G_\gamma>0$. Proposition~\ref{f3:prop:near-bounds} and $N\le b^{50n_B}$ give, for every near term with a cell rank,
\begingroup
\begin{equation}\label{f3:eq:gauge-bound}
 G_\gamma\le b^{(270n_B^2+50n_B)f}\le b^{(270n_B^2+60n_B)f}.
\end{equation}
\endgroup
Two elements $\alpha\ne\beta$ of $\mathcal O_E$ have $|\tau(\alpha-\beta)|\ge1$ for some $\tau\in\Phi$, so at most $(1+2R)^{2f}$ elements of $\mathcal O_E$ have all conjugates of absolute value at most $R$. By Lemma~\ref{f3:lem:discriminant}(iv) and Proposition~\ref{f3:prop:near-bounds} the near terms of all blocks therefore have at most
\[
 \bigl(1+2b^{62n_B+8}\bigr)^{2fn_B^2}\le b^{270n_B^3f}
\]
distinct matrices $Z_\gamma$. The corrected cutoff of Section~\ref{f3:sec:majorants} enters these bounds through the frame lengths $b^{6n_B+4}$ on the support of the cut vector. The exponents $270n_B^2$ and $60n_B$ are those that Lemma~\ref{lem:orbit-pair-sum} uses, so the correction does not change its budget.

\begin{proposition}[Links and cells]\label{f3:prop:link-cells}
Let $\gamma\in G_Y(F)$ have a cell rank. For $y$ orthogonal to $A+\gamma A$ write $y\equiv v+\lambda'z$ and $\gamma^{-1}y\equiv v'+\lambda z$ modulo $A$, with $v,v'\in X_0$, so that the link vector of $y$ is $(v+\lambda z^+,v'+\lambda'z^+)$, and let $U_\gamma$ be the unitary map of $P$ with graph $\mathcal L_\gamma$.
\begin{enumerate}[label=(\roman*)]
\item If $g_\gamma=0$, then $U_\gamma z^+=\zeta z^+$ with the scalar $\zeta$ of Theorem~\ref{f3:thm:cell-rank}, $U_\gamma X_0=X_0$, and $\lambda'=\zeta\lambda$ on $\mathcal L_\gamma$. If $g_\gamma\ne0$, then $U_\gamma z^+\notin Ez^+$ and the coefficients $\lambda,\lambda'$ are linearly independent forms on $\mathcal L_\gamma$.
\item Let $\gamma'$ be a second element with a cell rank, both in one set $\mathcal G(c,s,c')$, and let $I_{12}$, $q$, $X_{12}$, $L_{12}$ and $l$ be as in Section~\ref{sec:orbit-moment}. Then $L_{12}$ is a lattice of full rank in $X_{12}$, $d_{12}\ge1$, and
\[
 l=k-\dim X_{12}\le q+1 .
\]
\item If $q=0$, then $g_\gamma$ and $g_{\gamma'}$ are both zero or both nonzero. In the first case $l=0$ and in the second case $l=1$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Let $g_\gamma=0$. By Theorem~\ref{f3:thm:cell-rank} there is a common vector $w_\rho\in(\zeta z+A)\cap\gamma(z+A)$. It lies in $F_B\cap\gamma F_B$, so it is orthogonal to $A$ and to $\gamma A$, and its link vector is $(z^+,\zeta z^+)$. Hence $U_\gamma z^+=\zeta z^+$, the unitary map $U_\gamma$ preserves $X_0=(z^+)^\perp$, and $U_\gamma(v+\lambda z^+)=U_\gamma v+\zeta\lambda z^+$. Let $g_\gamma\ne0$ and suppose $U_\gamma z^+=c_1z^+$. A vector $y$ with link vector $(z^+,c_1z^+)$ satisfies $y\in c_1z+A$ and $\gamma^{-1}y\in z+A$. It is a nonzero element of $F_B\cap\gamma F_B$, which contradicts Lemma~\ref{f3:lem:discriminant}(ii). On the graph we have $N\lambda(p)=h(z^+,p)$ and $N\lambda'(p)=h(U_\gamma^{-1}z^+,p)$, and the vectors $z^+$ and $U_\gamma^{-1}z^+$ are independent.

(ii) Let $Z_{12}\subset I_{12}$ be the subspace on which $\lambda$ and $\lambda'$ vanish. The first projection is injective on a graph, so $\dim X_{12}=\dim Z_{12}\ge\dim I_{12}-2=k-1-q$. Let $v\in X_{12}$. There is $y$ orthogonal to $A+\gamma A$ with $y\equiv v$ and $\gamma^{-1}y\equiv v'$ modulo $A$. Thus $y=v+a_0$ with $a_0\in A$, and $h(\gamma z,y)=h(z,\gamma^{-1}y)=0$, so $v+a_0$ is orthogonal to $\gamma F_B$. For a positive integer $D$ with $Du_{\rm gr}v\in\Lambda_c$ and $Du_{\rm gr}a_0\in MA_R$ we get $Du_{\rm gr}v\in L_\gamma$ in the scaled rational structure of Section~\ref{sec:orbit-moment}. The same holds for $\gamma'$, because $Z_{12}\subset\mathcal L_{\gamma'}$. Hence $L_\gamma\cap L_{\gamma'}\cap X_{12}$ contains a lattice of full rank in $X_{12}$, and $l=k-\dim X_{12}\le q+1$. The lattice $L_{12}\subset\Lambda_c\cap X_0$ is integral and positive definite, so $d_{12}^2=[L_{12}^\vee:L_{12}]\ge1$.

(iii) If $q=0$ the two links coincide and $U_\gamma=U_{\gamma'}$. By (i) the discriminant vanishes exactly when $z^+$ is an eigenvector of this map. If it does, $Z_{12}$ is the graph of $U_\gamma$ on $X_0$ and $X_{12}=X_0$. Otherwise $Z_{12}$ is the common kernel of two independent forms on a space of dimension $k+1$, and $\dim X_{12}=k-1$.
\end{proof}
The pairs of terms in one block with $q=0$ are the pairs in a common link. By Proposition~\ref{f3:prop:link-cells} a common link contains terms of the top cell only or of lower cells only, and we call it a positive link in the first case.

\subsubsection{The weighted count of sublattices}\label{f3:sec:lattice-count}
Let $\Lambda_c^0=\Lambda_c\cap u_{\rm gr}X_0(E)$ be the rational source lattice at the class $c$ in the convention of Section~\ref{sec:orbit-moment}, and use its discriminant $d(L)$. All real embeddings and Euclidean norms of its rational coordinates below use division by $u_{\rm gr}$. For an integral lattice $d(L)^2=[L^\vee:L]$, where $L^\vee$ is the dual lattice in $EL$, and $d(L')=[L:L']d(L)$ for a sublattice of finite index. We give $X_0\otimes_\Q\mathbb R$ the Euclidean norm $\|v\|^2=\sum_{\tau\in\Phi}\tau(h(v,v))$.

Let $K^0\supset K_X$ be the group of integral elements of $U(X_0)(\mathbb A_{F,f})$ that are congruent to one at the chosen places above $p_0p_1$, without a condition at $N$, and $\mathcal C^0$ its set of classes. Lemma~\ref{lem:free-level} applies to $K^0$, so its classes have trivial stabilizers. Reduction of $K^0$ at $w\in\mathcal W_N$ is onto $\operatorname{GL}_k(\mathbb F_N)$, and $K_X$ is the inverse image of the stabilizers of the last row. Hence $k\mapsto(\text{last row of }k^{-1}\bmod w)_w$ identifies $K^0/K_X$ with the set $\mathcal R$ of tuples of nonzero rows, $|\mathcal R|=(N^k-1)^f$, and
\begingroup
\begin{equation}\label{f3:eq:row-classes}
 \mathcal C_X\cong\mathcal C^0\times\mathcal R,\qquad
 \Lambda^0_{(u,\mathsf r)}=\{v\in\Lambda_u:\mathsf r_w(a_u^{-1}v)\equiv0\bmod w\ \text{ for }w\in\mathcal W_N\},
\end{equation}
\endgroup
where $a_u$ represents $u\in\mathcal C^0$ and $\Lambda_u=u_{\rm gr}X_0(E)\cap a_u(\bigoplus_i\widehat{\mathcal O}_Ex'_i\oplus\widehat{\mathcal O}_Ey)$ is unimodular. In fact multiplication by $u_{\rm gr}^{-1}$ carries it onto the ordinary rational intersection with $a_u^\natural\widehat{\mathcal O}_E^k$, where $a_u^\natural=u_{\rm gr}^{-1}a_u\in U(X_0)(\mathbb A_{F,f})$. Multiplication by this central idele permutes the unmarked classes and also the marked classes. For the representatives $a_uk$ of a marked fiber it sends $a_uk$ to $a_u^\natural k$ with the same marking $\mathsf r$. Equivalently, the residue of $a_u^{-1}v$ for a scaled rational vector $v$ equals that of $(a_u^\natural)^{-1}u_{\rm gr}^{-1}v$. Thus the weighted count over the actual source classes is the ordinary genus count over the permuted classes; the row condition at each chosen $w\in\mathcal W_N$ is unchanged. The description of the lattice follows from \eqref{f3:eq:mid-intersection}, since $\pi$ is a uniformizer at the places of $\mathcal W_N$ and a unit at all other places. Another representative of the class $c$ replaces $\Lambda_c^0$ by its image under a rational isometry of $X_0$, which does not change the sums below.

\begin{lemma}[Lattices in the standard genus]\label{f3:lem:genus}
Let $\Lambda_u$ be as above, $T\subset X_0$ an $E$-subspace of codimension $l$ and $L_T=\Lambda_u\cap T$.
\begin{enumerate}[label=(\roman*)]
\item $d(L_T)=d(L_{T^\perp})\ge1$, and every nonzero $v\in\Lambda_u$ has $\|v\|\ge1$.
\item The lattice $L_T$ has covolume $(\operatorname{rd}(E)/2)^{f\dim T}d(L_T)$ in $T\otimes_\Q\mathbb R$.
\item There are $E$-independent $x_1,\ldots,x_l\in L_{T^\perp}$ with $\prod_i\|x_i\|^{2f}\le(2fl\operatorname{rd}(E))^{fl}d(L_T)$.
\item $\sum_Td(L_T)^{-(k+1)}\le(50fk\operatorname{rd}(E))^{f(k+1)l}$, where $T$ ranges over the subspaces of codimension $l$.
\item For a projective $\mathcal O_E$-module $P$ of rank $q\le k$ and $\mu_0=2\rho+4$, if $f\le2^{2\rho}$ then $\sum_{L\subset P}[P:L]^{-q-\mu_0}\le2^q$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The lattice $L_T$ is a direct summand of the unimodular lattice $\Lambda_u$, so restriction maps $\Lambda_u$ onto $L_T^\vee$ with kernel $L_{T^\perp}$. Hence $L_T^\vee/L_T\cong\Lambda_u/(L_T\oplus L_{T^\perp})$, and the same holds for $T^\perp$. For $v\ne0$ the number $h(v,v)$ is a totally positive element of $\mathcal O_F$, its norm is at least one, and the inequality of the arithmetic and geometric means gives $\|v\|^2\ge f$.

(ii) The ring $\mathcal O_E$ has covolume $2^{-f}|\operatorname{disc}(E)|^{1/2}=(\operatorname{rd}(E)/2)^f$ in $\C^\Phi$. For a free lattice with $\mathcal O_E$-basis $v_1,\ldots,v_q$ and Gram matrix $G_0=(h(v_i,v_j))$, the map $\mathcal O_E^q\to T\otimes_\Q\mathbb R$ is complex linear at each $\tau$ with real Jacobian $\tau(\det G_0)$. The covolume is therefore $(\operatorname{rd}(E)/2)^{fq}\operatorname{Nm}_{F/\Q}\det G_0$, and $\operatorname{Nm}_{F/\Q}\det G_0=d$ of the lattice. Both sides are multiplied by the index under passage to a sublattice of finite index, and every lattice has a free sublattice of finite index.

(iii) Let $\lambda_1\le\cdots\le\lambda_{2fl}$ be the successive minima of $L_{T^\perp}$. The $E$-span of fewer than $i$ vectors has real dimension at most $2f(i-1)$, so we can choose $x_i$ outside the $E$-span of $x_1,\ldots,x_{i-1}$ with $\|x_i\|\le\lambda_{2f(i-1)+1}$. Minkowski's second theorem, (i) and (ii) give
\[
 \prod_i\|x_i\|^{2f}\le\prod_j\lambda_j\le\frac{2^{2fl}\,(\operatorname{rd}(E)/2)^{fl}d(L_T)}{\pi^{fl}/(fl)!}\le(2fl\operatorname{rd}(E))^{fl}d(L_T).
\]

(iv) The subspace $T$ is the orthogonal complement of the vectors in (iii), so distinct $T$ give distinct tuples. Raising (iii) to the power $k+1$ gives
\[
 d(L_T)^{-(k+1)}\le\prod_{i=1}^l(2fk\operatorname{rd}(E))^{f(k+1)}\|x_i\|^{-2f(k+1)}.
\]
The points of $\Lambda_u$ have mutual distance at least one by (i), so at most $(2R+1)^{2fk}$ of them have norm at most $R$, and a dyadic decomposition gives $\sum_{0\ne v\in\Lambda_u}\|v\|^{-2f(k+1)}\le5^{2f(k+1)}$.

(v) The module $P$ is locally free, and the Hermite normal form gives $\sum_{L\subset P}[P:L]^{-t}=\prod_{i<q}\zeta_E(t-i)$ for $t>q$. Each factor at $t=q+\mu_0$ is at most $\zeta_E(\mu_0)$, and $\log\zeta_E(\mu_0)\le2f\log\zeta(\mu_0)\le6f2^{-\mu_0}<\log2$.
\end{proof}

\begin{theorem}[Weighted count of sublattices]\label{f3:thm:lattice-count}
Let $x$ be so large that $(50fk\operatorname{rd}(E))^{1000}\le b$, $f\le2^{2\rho}$, $k+1\le f$, $N\le b^{50n_B}$ and $k\ge8n_B^4+16n_B^3+200n_B+4$. Put $\tau_*=b^{kf/4}$. For $0\le l\le k$,
\[
 \sum_{c\in\mathcal C_X}\ \sum_{\substack{L_0\subset\Lambda_c^0,\ \operatorname{rank}L_0=k-l\\d(L_0)\le b^{n_B^3f}}}d(L_0)^{-k}\le|\mathcal C_X|N^{-kf}\tau_*^{\,l+1}.
\]
\end{theorem}
\begin{proof}
Put $H_0=b^{n_B^3f}$ and $\mu_0=2\rho+4$. Fix $u\in\mathcal C^0$ and a sublattice $L\subset\Lambda_u$ of rank $k-l$ with $d(L)\le H_0$. Let $T=EL$, $P=L_T$ and $i=[P:L]$, so that $d(L)=d(P)i$ with $d(P)\ge1$. At $w\in\mathcal W_N$ the image of $P$ in $\Lambda_u/\pi_w\Lambda_u\cong\mathbb F_N^k$ has dimension $k-l$, and the image of $L$ has dimension $k-l-e_w$ with $N^{e_w}\le[P_w:L_w]$. A row vanishes on the image of $L$ for at most $N^{l+e_w}$ choices, so by \eqref{f3:eq:row-classes} the lattice $L$ lies in $\Lambda^0_{(u,\mathsf r)}$ for at most $N^{fl}i$ tuples $\mathsf r\in\mathcal R$. Since $d(P)i\le H_0$ and $d(P),i\ge1$, we have $i\,(d(P)i)^{-k}\le H_0^{\mu_0+2}d(P)^{-(k+1)}i^{-(k-l)-\mu_0}$. Lemma~\ref{f3:lem:genus}(iv) and (v) therefore bound the left side of the theorem by
\[
 |\mathcal C^0|\,N^{fl}H_0^{\mu_0+2}\,2^k\,(50fk\operatorname{rd}(E))^{f(k+1)l}.
\]
We have $|\mathcal C^0|=|\mathcal C_X|(N^k-1)^{-f}\le2|\mathcal C_X|N^{-kf}$. The assumptions give $2^{k+1}H_0^{2\rho+6}\le b^{(2n_B^4+4n_B^3+1)f}\le\tau_*$ and $N^f(50fk\operatorname{rd}(E))^{f(k+1)}\le b^{(50n_B+(k+1)/1000)f}\le\tau_*$.
Multiplying the two bounds gives $|\mathcal C_X|N^{-kf}\tau_*^{l+1}$, as asserted.
\end{proof}

\endgroup

\begingroup
\begingroup

\subsection{Discriminants, frame counting and cut amplitudes}\label{rsix:sec:orbit-estimates}
\begin{proposition}[Integral and real comparisons of the terms]\label{rsix:hyp:orbital-binding}
Under the conditions of Theorem~\ref{hyp:bessel-period-coordinates}, use the terms and labels of Section~\ref{f3:sec:cells}. The completed link and frame lattices below are the completions of the rational lattices in the count in the scaled rational structure of Section~\ref{sec:orbit-moment}. Their identification preserves discriminants, indices, the marked places over $N$, and the residues in $H$. The integral corrections below act on the same rational terms. For the cut amplitudes the adapted domains, the volume-ratio, column-lattice and colour comparisons, and the averaging identities of the subsequent frame and size calculations use the same Bessel vector, term representatives and Haar measures.
\end{proposition}
\begin{proof}
Write $u=u_{\rm gr}$ and $S=u^{-1}\one_{Y_0}$ on the finite adelic space. By \eqref{f3:eq:graded-lattice} and Theorem~\ref{f3:thm:graded-frame},
\[
 S\Lambda_{\rm gr}=j_X(u^{-1})B_{\rm gr}\widehat{\mathcal O}_E^r,
 \quad S\Lambda_c=j_X(u^{-1}a_c)B_{\rm gr}\widehat{\mathcal O}_E^r,
 \quad S\phi_a=f_a.
\]
In the last equality $\phi_a=uf_a$ is the scaled frame. Put $h_c^\natural=j_X(u^{-1}a_c)$. The matrix $Sx_f$ is $j_X(u^{-1})B_{\rm gr}q_f$. In particular, for a rational term $\gamma$,
\[
 \begin{aligned}
 q_f^{-1}B_{\rm gr}^{-1}(h_c^\natural)^{-1}\gamma_f h_{c'}^\natural B_{\rm gr}q_f
  &=(Sx_f)^{-1}h_c^{-1}\gamma_fh_{c'}(Sx_f)\\
  &=x_f^{-1}h_c^{-1}\gamma_fh_{c'}x_f.
 \end{aligned}
\]
Here $S$ is scalar on the ambient space, so it commutes with every matrix in the expression; centrality of $j_X(u^{-1})$ in the ambient group is not required. The matrices are equal before reduction, at every finite place. Hence the integral group, its principal congruences in the transported basis and the residue $s$ are exactly those of the original term. In particular, $\gamma_f\Lambda_{c'}=\Lambda_c$ if and only if $\gamma_f S\Lambda_{c'}=S\Lambda_c$. The last-row condition at the chosen places over $N$ follows from the middle intersection \eqref{f3:eq:mid-intersection}: after applying $S$ it is the condition for $a_c^\natural=u^{-1}a_c$, with the identical row in the basis used in \eqref{f3:eq:row-classes}. The class reindexing in the proof of the weighted count changes no term of a fixed block.

All maps defining $A+\gamma A$, its perpendicular, the two residual projections, the link and the projections to $X_{12}$ and its orthogonal complement are defined over $E$. Their finite-adelic extensions commute with scalar multiplication by $u$. If $L_f$ is a lattice in a rational subspace $T$, Lemma~\ref{rnext:lem:lattice-completion} applied to $SL_f$ gives $(T(E)\cap SL_f)\otimes\widehat{\mathcal O}_E=SL_f$. Applying $S^{-1}$ gives the corresponding equality in the scaled structure. The same argument applies to images of lattices under rational linear maps: tensoring with each local integer ring is exact on finitely generated modules, and formation of the image commutes with this tensor product. For projections one takes a rational basis of their image; for the defining conditions of $L_\gamma$ one first intersects $(\Lambda_c\cap X_0)\oplus A_R$ with the kernel of $(v,a)\mapsto(h(\gamma f_b,v+Ma))_{b\le\rho}$ and then projects to $v$. This gives exactly the local existence condition for the term lattice. Thus the lattices used in the discriminant of the pair, the common-lattice count and the column lattice have these completions. The isometry $S$ preserves pairings, hence duals, discriminants, and indices. All of the constructions, including the marked reductions, use the actual $\Lambda_c$ in the scaled structure.

For a correction requiring an adelic solution of linear equations, apply $S$ to the equations first. The coefficient matrices are rational, so the solution space is a rational affine space. Membership in the specified completed lattice is an open condition on its finite adelic points. Rational points are dense there by the Chinese remainder theorem in affine coordinates. Multiplication by $S^{-1}$ then gives a solution in the scaled rational lattice. In particular the choices of Lemma~\ref{f3:lem:lift-classes} are rational in this sense. The integral moves of Lemma~\ref{f3:lem:integral-moves}, followed by the corrections of Lemmas~\ref{f3:lem:anisotropic} and~\ref{f3:lem:isotropic}, preserve $\Lambda_c$ and act as the identity on its reduction modulo $M$. They preserve the marked places and the residue of $h_c^{-1}\gamma_fh_{c'}$. All their real norm statements refer to the unscaled rational vectors, whose Gram products agree with those of the scaled vectors. This proves the integral comparisons needed in the frame count.

For the real calculations keep $h_c$, $W$, the Haar measure and the real matrices $d_\tau$ fixed. The transported finite lattice has the same group $U_c$ since $S$ is scalar, and therefore the same subgroup $U_c^0$. Lemma~\ref{f3:lem:fixer-domains} chooses the cutoffs using just these groups and the normalized length. Its two partition identities, and the independence of stable pieces in Lemma~\ref{f3:lem:cutoff-independence}, allow that choice for the actual amplitudes. If $\mathsf x_b$ is the $X_0$ component of $\gamma\phi_b$, put $x_b=S\mathsf x_b\in X_0(E)$. The real frame of $\gamma_\tau=d_\tau^{-1}\tau(\gamma)d_\tau$ then has entries
\[
 \langle e_a,\gamma_\tau e_b\rangle=\overline{c_{\tau a}}c_{\tau b}\tau(h(f_a,\gamma f_b)),
 \qquad(\gamma_\tau e_b)_{\mathsf X}=c_{\tau b}\tau(x_b).
\]
These are the entries of \eqref{f3:eq:real-coordinates}. The column lattice is the image of $(X_0(E)\cap S\Lambda_c^0)^i$ under the real coordinate map, exactly as in Lemma~\ref{f3:lem:column-lattice}; the index defining the colours is the index of the same row modules, by Lemma~\ref{f3:lem:colours}. The Gram matrices in Proposition~\ref{f3:prop:local-majorant} are therefore the matrices of the actual real terms. The pointwise frame bounds follow from the reduced domains, without changing the Bessel vector.

Finally the cutoff partitions yield the frame sum in \eqref{f3:eq:frame-sum}: terms with the same frame differ by the right frame stabilizer, and their cutoff sum is $\one_{\mathfrak N_{c'}}$. The weighted sum $\Phi_{\mathcal O}$ is invariant under $U_c^0$ by reindexing the actual rational terms. For fixed $y\in\mathfrak N_c$, $m\mapsto\one_{\mathfrak F_c^0}(my)$ is a partition of unity on $\mathscr N$ for $U_c^0$. Apply Lemma~\ref{f3:lem:averaging} with $\Psi(m)=\Phi_{\mathcal O}(my)$ and any $t=s(x)\in\mathscr N$. This yields the averaging equality of the size calculation. Tonelli applies to its nonnegative summands, and the quotient integral uses the same Haar measure of Section~\ref{f3:sec:covolume}; no rescaling is made. For the vector-valued amplitudes the absolute convergence in Theorem~\ref{hyp:bessel-period-coordinates} and Lemma~\ref{f3:lem:absolute} justifies the corresponding changes of variables. These verifications concern the prescribed Bessel map. Its identification with the common theta-chain map uses Theorem~\ref{hyp:seesaw} on its ramified source.
\end{proof}
The following calculations give the estimates in these coordinates. The large-discriminant part of the top cell will require a separate bound.
\subsubsection{The discriminant of a pair of terms}\label{f3:sec:pair}
This subsection proves the inequality between the discriminant $d_{12}$ of the common lattice of two terms and the factors $Q_\gamma$, $Q_{\gamma'}$. We keep the notation of Sections~\ref{sec:orbit-moment} and~\ref{f3:sec:cells}.

\paragraph{Conventions for lattices.} In this subsection and the next two, a rational lattice in Section~\ref{sec:orbit-moment} is replaced by its adelic completion when taking local indices or intersections. The discriminant and index are unchanged under completion. For a Hermitian space $V$ over $E$ a lattice is an $\widehat{\mathcal O}_E$-module $L=B\widehat{\mathcal O}_E^{\,n}\subset V\otimes_E\mathbb A_{E,f}$ with $n=\dim V$ and $B\in\operatorname{GL}_n(\mathbb A_{E,f})$ in a rational basis, and we write $V$ for $V\otimes_E\mathbb A_{E,f}$ when we intersect with lattices. At a finite place $v$ of $F$ the ring $R_v=\mathcal O_E\otimes\mathcal O_{F_v}$ is a discrete valuation ring or a product of two, the component $L_v$ is a free $R_v$-module, and an index of lattices is the product of the local indices. For $a\in\mathbb A_{E,f}^\times$ put $\operatorname{ind}(a)=\prod_w|a_w|_w^{-1}$, so that $\operatorname{ind}(a)=|\operatorname{Nm}_{E/\Q}a|$ for $a\in E^\times$ and $\operatorname{ind}(M)=M^{2f}$, $\operatorname{ind}(N)=N^{2f}$. The scalar $u_{\rm gr}$ satisfies $u_{\rm gr}\bar u_{\rm gr}=1$, hence $\operatorname{ind}(u_{\rm gr})=1$. For a nondegenerate $V$ the dual lattice is $L^\vee=\{x:h(x,L)\subset\widehat{\mathcal O}_E\}$, and for vectors $x_1,\ldots,x_n$ with $L=\bigoplus_i\widehat{\mathcal O}_Ex_i$ the discriminant of Section~\ref{sec:orbit-moment} is
\[
 d(L)^2=\operatorname{ind}\det\bigl(h(x_i,x_j)\bigr),\qquad d(L)^2=[L^\vee:L]\ \text{ if }L\subset L^\vee .
\]
We write
\[
 \phi_a=u_{\rm gr}f_a\quad(0\le a\le\rho),\qquad\Lambda=\Lambda_c,\qquad A_R=\Lambda_c\cap A,\qquad A'_R=\Lambda_{c'}\cap A .
\]
The vectors $\phi_a$ belong to $\Lambda_c$ and to $\Lambda_{c'}$, the lattices $A_R$ and $A'_R$ equal $\bigoplus_{a<\rho}\widehat{\mathcal O}_E\phi_a$, and $h(\phi_a,\gamma\phi_b)=h(f_a,\gamma f_b)$. The lattice $\Lambda\cap A^\perp$ is $A_R\oplus\Lambda^{\rm mid}$ with $\Lambda^{\rm mid}=h_c\Lambda_{\rm mid}$, and $\Lambda^{\rm mid}\cap X_0=\Lambda_c^0$, $\Lambda^{\rm mid}\cap Ez=\widehat{\mathcal O}_E\phi_\rho$ by Lemma~\ref{f3:lem:lattice}.

\begin{lemma}[Completion of a rational lattice]\label{rnext:lem:lattice-completion}
Let $V$ be a finite dimensional $E$-vector space, let $L_f\subset V\otimes_E\mathbb A_{E,f}$ be a full adelic $\widehat{\mathcal O}_E$-lattice, and put $L=V\cap L_f$. Then
\[
 L\otimes_{\mathcal O_E}\widehat{\mathcal O}_E=L_f.
\]
The analogous identity holds for $L\cap V'$ for every rational subspace $V'\subset V$. For nested full lattices the index of the rational lattices is the product of the completed local indices. Rational linear maps and reduction at the specified finite places commute with these identifications.
\end{lemma}
\begin{proof}
Choose a rational basis of $V$ and a nonzero integer $a$ such that
\[
 a\widehat{\mathcal O}_E^d\subset L_f\subset a^{-1}\widehat{\mathcal O}_E^d,
 \qquad d=\dim_E V.
\]
The Chinese remainder theorem identifies the finite module $a^{-1}\mathcal O_E^d/a\mathcal O_E^d$ with the product of its completions at the places dividing $a$. The submodule corresponding to $L_f/a\widehat{\mathcal O}_E^d$ has inverse image $L$ in $a^{-1}\mathcal O_E^d$. Completing this inverse image gives precisely $L_f$ at every place. The same argument in a basis of $V'$ applies to $L_f\cap(V'\otimes_E\mathbb A_{E,f})$, which is a full lattice in that subspace. For two nested full lattices their quotient is a finite module, whose cardinality is the product of the cardinalities of its primary parts. Tensoring the rational maps with each completion gives the stated compatibility, and passage to a quotient by the prime ideal gives the assertion about reduction.
\end{proof}
Applied after division by $u_{\rm gr}$, this lemma gives the completion statement used in Proposition~\ref{rsix:hyp:orbital-binding}. It does not require $u_{\rm gr}$ to be rational or integral.

\begin{lemma}[Discriminants]\label{f3:lem:disc-rules}
Let $V$ be a nondegenerate Hermitian space over $E$ and $L$ a lattice in $V$.
\begin{enumerate}[label=(\roman*)]
\item $d(L')=[L:L']\,d(L)$ for a sublattice $L'$ of finite index, and $d(L^\vee)=d(L)^{-1}$.
\item Let $V=V_1\oplus V_2$ be an orthogonal sum with $V_1$ nondegenerate. Then $d(L)=d(L\cap V_1)\,d(\operatorname{pr}_{V_2}L)$, and the dual of $\operatorname{pr}_{V_2}L$ in $V_2$ is $L^\vee\cap V_2$. Hence
\[
 d(L^\vee\cap V_2)=\frac{d(L\cap V_1)}{d(L)} .
\]
\item If $x_1,\ldots,x_m\in L$ form a basis of $V_1$, then $d(L\cap V_1)=\bigl(\operatorname{ind}\det(h(x_i,x_j))\bigr)^{1/2}\,[L\cap V_1:\bigoplus_i\widehat{\mathcal O}_Ex_i]^{-1}$.
\item Let $L$ be unimodular and $I\subset V$ a totally isotropic subspace. Then $(L\cap I^\perp)/(L\cap I)$ is a unimodular lattice in $I^\perp/I$.
\item Let $V$ be positive definite at a real place. For vectors $x_1,\ldots,x_m$ and $w_1,\ldots,w_m$,
\[
 |\det(h(x_i,w_j))|^2\le\det(h(x_i,x_j))\det(h(w_i,w_j)),
\]
with equality if the two families span the same subspace. For an orthogonal projection $\operatorname{pr}$ we have $\det(h(\operatorname{pr}x_i,\operatorname{pr}x_j))\le\det(h(x_i,x_j))$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Both statements follow from the definition by a change of basis at each place. (ii) At a place $v$ the module $L_v\cap V_1$ is saturated in $L_v$, hence a direct summand. In a basis of $L_v$ that extends a basis of $L_v\cap V_1$ the Gram matrix is $\left(\begin{smallmatrix}G_1&B\\B^*&G_2\end{smallmatrix}\right)$ with $\det G_1\ne0$, its determinant is $\det G_1\det(G_2-B^*G_1^{-1}B)$, and $G_2-B^*G_1^{-1}B$ is the Gram matrix of the projections of the last basis vectors to $V_2$, which form a basis of $\operatorname{pr}_{V_2}L_v$. For $x\in V_2$ and $\ell\in L$ we have $h(x,\ell)=h(x,\operatorname{pr}_{V_2}\ell)$, which gives the dual. The last formula follows from (i). (iii) is (i) applied to $\bigoplus_i\widehat{\mathcal O}_Ex_i\subset L\cap V_1$. (iv) Put $L_1=L\cap I^\perp$, a direct summand of $L$ at each place. A linear form on $L_1/(L\cap I)$ extends to $L$ and is $h(y,\cdot)$ for some $y\in L$ by unimodularity. It vanishes on $L\cap I$, which spans $I$, so $y\in L\cap I^\perp$. Thus every linear form on the quotient is given by an element of the quotient, and the form on $I^\perp/I$ is nondegenerate. (v) The matrix $(h(x_i,w_j))$ is the Gram matrix of the two families between the exterior powers $x_1\wedge\cdots\wedge x_m$ and $w_1\wedge\cdots\wedge w_m$, and the inequality is the Cauchy--Schwarz inequality in $\bigwedge^mV$. If the spans coincide, the two exterior products are proportional. For the projection, $h(x_i,x_j)=h(\operatorname{pr}x_i,\operatorname{pr}x_j)+h(x_i-\operatorname{pr}x_i,x_j-\operatorname{pr}x_j)$ is a sum of two positive semidefinite matrices, and the determinant is monotone on such sums.
\end{proof}

\paragraph{The link lattice.} Let $\gamma\in\mathcal G(c,s,c')$ have cell rank $j$, and put $j_0=\min(\rho,j)$ and $I=I_\gamma$. By Theorem~\ref{f3:thm:cell-rank} and Lemma~\ref{f3:lem:discriminant}, $\dim I=\rho-j_0$ and
\begin{equation}\label{f3:eq:frame-splitting}
 A=\operatorname{span}\{f_a:a<j_0\}\oplus I,\qquad\gamma A=\operatorname{span}\{\gamma f_a:a<j_0\}\oplus I .
\end{equation}
We identify the link $\mathcal L_\gamma$ with $P$ by its first projection, so that the link map is
\[
 \operatorname{lk}_\gamma:(A+\gamma A)^\perp\to P,\qquad\operatorname{lk}_\gamma(t)=v+\lambda z^+,
\]
where $t\equiv v+\lambda'z$ and $\gamma^{-1}t\equiv v'+\lambda z$ modulo $A$, with $v,v'\in X_0$. Its kernel is $I$, and $U_\gamma\operatorname{lk}_\gamma(t)=v'+\lambda'z^+$. Pairing with $z$ and with $\gamma z$ gives
\begin{equation}\label{f3:eq:z-forms}
\begin{gathered}
 N\lambda'=-h(z,t),\qquad N\lambda=-h(\gamma z,t),\\
 h_P(\operatorname{lk}_\gamma t,\operatorname{lk}_\gamma t)=h(t,t)+N^{-1}|h(z,t)|^2+N^{-1}|h(\gamma z,t)|^2 .
\end{gathered}
\end{equation}
Define the lattices
\begin{align*}
 T_\gamma&=\{t\in MA_R\oplus\Lambda^{\rm mid}:t\perp\gamma A\},&L_\gamma^+&=\operatorname{lk}_\gamma(T_\gamma),\\
 N_\gamma&=\Lambda\cap(A+\gamma A)^\perp,&L_\gamma^0&=\operatorname{lk}_\gamma(N_\gamma),
\end{align*}
and the index
\[
 \mathfrak t_\gamma=\bigl[\Lambda\cap(A+\gamma A):A_R+\gamma A'_R\bigr].
\]
The lattice $\gamma A'_R$ equals $\Lambda\cap\gamma A$, because $\gamma_f\Lambda_{c'}=\Lambda_c$. Let $\delta_*(\gamma)$ be the minor of $Z_\gamma$ on the rows and columns $\{0,\ldots,j_0-1,\rho\}$.

\begin{lemma}[The bordered minor]\label{f3:lem:bordered-minor}
For $\gamma$ of cell rank $j$ we have $\operatorname{ind}(\delta_*(\gamma))=N^{2f}\mu_\gamma$. In particular $\delta_*(\gamma)\ne0$.
\end{lemma}
\begin{proof}
For $j=n_B$ this is the definition \eqref{f3:eq:gauge}, since $\delta_*=\delta_{n_B}$. For $j=\rho$ we have $g_\gamma=0$ and $\delta_*=\delta_{n_B}$, so \eqref{f3:eq:frame-discriminant} gives $\delta_*\bar\delta_*=N^2\delta_\rho\bar\delta_\rho$. Let $j<\rho$. Theorem~\ref{f3:thm:cell-rank} gives a common vector $w_\rho\in(\zeta z+A)\cap\gamma(z+A)$ with $\zeta\bar\zeta=1$. Subtracting its component in $I$ along \eqref{f3:eq:frame-splitting} we get
\[
 w'\in\zeta z+\operatorname{span}\{f_a:a<j\},\qquad w'=\gamma z+\sum_{b<j}Y_b\gamma f_b+i_2,\quad i_2\in I .
\]
The vector $i_2$ is orthogonal to $F_B$. Pairing $w'$ with $f_a$, $a<j$, and with $z$ gives
\[
 \sum_{b<j}Z_{ab}Y_b+Z_{a\rho}=0\quad(a<j),\qquad\sum_{b<j}Z_{\rho b}Y_b+Z_{\rho\rho}=-N\zeta .
\]
The first $j$ equations determine $Y$, because $\delta_j(\gamma)\ne0$, and the last equation says that the Schur complement of the leading block in the matrix of $\delta_*$ equals $-N\zeta$. Hence $\delta_*=-N\zeta\,\delta_j(\gamma)$.
\end{proof}

\begin{proposition}[Discriminant of the link lattice]\label{f3:prop:link-lattice}
Let $\gamma\in\mathcal G(c,s,c')$ have cell rank $j$. Then $L_\gamma^0$ and $L_\gamma^+$ are lattices of rank $k+1$ in $P$, and
\[
 d(L_\gamma^0)=\frac{\mu_\gamma}{i_\gamma\,i_{\gamma^{-1}}\,\mathfrak t_\gamma},\qquad
 d(L_\gamma^+)\le M^{2fj_0}\,d(L_\gamma^0).
\]
\end{proposition}
\begin{proof}
\emph{Reduction modulo $I$.} Put $\bar V=I^\perp/I$ and $\bar\Lambda=(\Lambda\cap I^\perp)/(\Lambda\cap I)$, a unimodular lattice by Lemma~\ref{f3:lem:disc-rules}(iv). The spaces $A$, $\gamma A$ and the vectors $z$, $\gamma z$ lie in $I^\perp$. By \eqref{f3:eq:frame-splitting} the images $\bar A$ and $\gamma\bar A$ of $A$ and $\gamma A$ have the bases $\bar\phi_a$ and $\gamma\bar\phi_a$, $a<j_0$, and $(A+\gamma A)^\perp/I$ is the orthogonal complement of $\bar A+\gamma\bar A$ in $\bar V$. The image $\bar N$ of $N_\gamma$ is $\bar\Lambda\cap(\bar A+\gamma\bar A)^\perp$, and $\operatorname{lk}_\gamma$ is injective on $(A+\gamma A)^\perp/I$.

\emph{A positive model.} Let $V'=\bar V\oplus Ez_1^+\oplus Ez_2^+$ be the orthogonal sum with $h(z_i^+,z_i^+)=N$, and $\mathfrak L=\bar\Lambda\oplus\widehat{\mathcal O}_Eu_{\rm gr}z_1^+\oplus\widehat{\mathcal O}_Eu_{\rm gr}z_2^+$. Then $d(\mathfrak L)=\operatorname{ind}(N^2)^{1/2}=N^{2f}$ and $\mathfrak L^\vee=\bar\Lambda\oplus N^{-1}\widehat{\mathcal O}_Eu_{\rm gr}z_1^+\oplus N^{-1}\widehat{\mathcal O}_Eu_{\rm gr}z_2^+$. Consider the $2j_0+2$ vectors of $\mathfrak L$
\[
 \bar\phi_a,\quad\gamma\bar\phi_a\quad(a<j_0),\qquad\xi_1=\phi_\rho-u_{\rm gr}z_1^+,\qquad\xi_2=\gamma\phi_\rho-u_{\rm gr}z_2^+,
\]
and let $V_1$ be their span. All of them are isotropic, the first $j_0$ together with $\xi_1$ are mutually orthogonal, and so are the next $j_0$ together with $\xi_2$. The Gram matrix of the family is therefore $\left(\begin{smallmatrix}0&Z_*\\Z_*^*&0\end{smallmatrix}\right)$, where $Z_*$ is the submatrix of $Z_\gamma$ whose determinant is $\delta_*(\gamma)$. By Lemma~\ref{f3:lem:bordered-minor} its determinant has index $\operatorname{ind}(\delta_*)^2=N^{4f}\mu_\gamma^2$, the family is a basis of $V_1$, and $V_1$ is nondegenerate. Let $V_2$ be its orthogonal complement, of dimension $k+1$. For $t\in(A+\gamma A)^\perp$ put
\[
 \iota(t)=\bar t+N^{-1}h(z,t)z_1^++N^{-1}h(\gamma z,t)z_2^+ .
\]
The vector $\iota(t)$ is orthogonal to $\bar A$, $\gamma\bar A$, $\xi_1$ and $\xi_2$, and by \eqref{f3:eq:z-forms} it has the norm $h_P(\operatorname{lk}_\gamma t,\operatorname{lk}_\gamma t)$. Thus $\operatorname{lk}_\gamma\circ\iota^{-1}$ is an isometry of $V_2$ onto $P$. An element $\bar t+\alpha u_{\rm gr}z_1^++\beta u_{\rm gr}z_2^+$ of $\mathfrak L^\vee$ lies in $V_2$ exactly when $\bar t\in\bar N$, $N\alpha=h(\phi_\rho,t)$ and $N\beta=h(\gamma\phi_\rho,t)$, and $h(\phi_\rho,t)$, $h(\gamma\phi_\rho,t)$ are integral for $t\in\Lambda$. Hence $\iota(N_\gamma)=\mathfrak L^\vee\cap V_2$, and Lemma~\ref{f3:lem:disc-rules}(ii), (iii) give
\begin{equation}\label{f3:eq:link-disc-h}
 d(L_\gamma^0)=d(\mathfrak L^\vee\cap V_2)=\frac{d(\mathfrak L\cap V_1)}{d(\mathfrak L)}=\frac{N^{2f}\mu_\gamma}{\mathsf h\,N^{2f}}=\frac{\mu_\gamma}{\mathsf h},
\end{equation}
where $\mathsf h$ is the index in $\mathfrak L\cap V_1$ of the lattice spanned by the family.

\emph{The index $\mathsf h$.} An element of $\mathfrak L\cap V_1$ is $x+c_1\xi_1+c_2\xi_2$ with $x\in\bar A+\gamma\bar A$. Its coordinates at $u_{\rm gr}z_i^+$ are $-c_i$, so $c_1,c_2$ are integral, and then $x\in\bar\Lambda$. Hence $\mathsf h=[\bar S:\bigoplus_{a<j_0}\widehat{\mathcal O}_E\bar\phi_a\oplus\bigoplus_{a<j_0}\widehat{\mathcal O}_E\gamma\bar\phi_a]$ with $\bar S=\bar\Lambda\cap(\bar A+\gamma\bar A)$, the image of $S=\Lambda\cap(A+\gamma A)$. Put $\Phi=\bigoplus_{a<j_0}\widehat{\mathcal O}_E\phi_a$ and consider the chain
\[
 B_0=\Phi+\gamma\Phi+(\Lambda\cap I)\ \subset\ B_1=A_R+\gamma\Phi\ \subset\ B_2=A_R+\gamma A'_R\ \subset\ S .
\]
All four lattices contain $\Lambda\cap I$, so $\mathsf h=[S:B_0]=\mathfrak t_\gamma[B_2:B_1][B_1:B_0]$. By \eqref{f3:eq:frame-splitting} we have $A\cap\operatorname{span}\{\gamma f_a:a<j_0\}=0$, so $B_1/B_0\cong A_R/(\Phi\oplus(\Lambda\cap I))$. The kernel of $\varphi_\gamma$ on $A$ consists of the vectors of $A$ orthogonal to $\gamma F_B$. Such a vector is an isotropic element of $\gamma(A\oplus X_0)$, hence it lies in $\gamma A$, and the kernel is $I$. Therefore $\varphi_\gamma(A_R)\cong A_R/(\Lambda\cap I)$ and $[B_1:B_0]=i_\gamma$. If $x\in\gamma A'_R$ lies in $B_1$, then $x$ minus an element of $\gamma\Phi$ lies in $A_R\cap\gamma A=\Lambda\cap I$. Hence $B_2/B_1\cong\gamma A'_R/(\gamma\Phi\oplus(\Lambda\cap I))$. Applying $\gamma^{-1}$ and the same argument to $\varphi'_\gamma$, whose kernel on $A$ is $\gamma^{-1}I$, we get $[B_2:B_1]=i_{\gamma^{-1}}$. Thus $\mathsf h=i_\gamma i_{\gamma^{-1}}\mathfrak t_\gamma$, and \eqref{f3:eq:link-disc-h} is the first assertion.

\emph{The sublattice $L_\gamma^+$.} An element of $N_\gamma$ is $a+m$ with $a\in A_R$ and $m\in\Lambda^{\rm mid}$. It lies in $T_\gamma+(\Lambda\cap I)$ exactly when $a\in MA_R+(\Lambda\cap I)$. The module $A_R/(\Lambda\cap I)$ is free of rank $j_0$ at each place, so $[L_\gamma^0:L_\gamma^+]=[N_\gamma:T_\gamma+(\Lambda\cap I)]\le\operatorname{ind}(M)^{j_0}=M^{2fj_0}$. Lemma~\ref{f3:lem:disc-rules}(i) gives the second assertion.
\end{proof}

\paragraph{Two terms.} Let $\gamma,\gamma'\in\mathcal G(c,s,c')$ have positive cell ranks. Put
\[
 D=1-U_\gamma^{-1}U_{\gamma'},\qquad P_{12}=\ker D=\ker(U_\gamma-U_{\gamma'}).
\]
Then $I_{12}$ is the graph of $U_\gamma$ on $P_{12}$, $\dim P_{12}=k+1-q$, and $X_{12}=\{p\in P_{12}\cap X_0:U_\gamma p\in X_0\}$. The operator $D$ is normal, so its image is $P_{12}^\perp$, and $\|D\|\le2$. We use the orthogonal decomposition
\[
 P=X_{12}\oplus Q_z\oplus P_{12}^\perp,\qquad Q_z=P_{12}\cap X_{12}^\perp,
\]
and the lattices
\[
 C_\gamma=L_\gamma\cap X_{12},\qquad L_{z,\gamma}=\operatorname{pr}_{X_{12}^\perp}(L_\gamma^+\cap P_{12})\subset Q_z,\qquad Y_\gamma=\operatorname{pr}_{P_{12}^\perp}(L_\gamma^+)\subset P_{12}^\perp .
\]

\begin{lemma}[Splitting of the link lattice]\label{f3:lem:link-splitting}
The lattices above satisfy
\[
 L_\gamma^+\cap X_{12}=C_\gamma,\qquad d(L_\gamma^+)=d(C_\gamma)\,d(L_{z,\gamma})\,d(Y_\gamma).
\]
\end{lemma}
\begin{proof}
Let $t\in T_\gamma$ with $\operatorname{lk}_\gamma(t)=v\in X_{12}$. Then $\lambda=0$, and $\lambda'=0$ because $U_\gamma v\in X_0$. Hence $t=v+Ma$ with $a\in A_R$ and $v\in\Lambda^{\rm mid}\cap X_0=\Lambda_c^0$, and $t$ is orthogonal to $\gamma A$ and, by \eqref{f3:eq:z-forms}, to $\gamma z$. Thus $v\in L_\gamma\cap X_{12}$. Conversely, for $v\in L_\gamma\cap X_{12}$ choose $a\in A_R$ with $t=v+Ma\perp\gamma F_B$. Then $t\in T_\gamma$ and $\operatorname{lk}_\gamma(t)=v$. For the discriminant apply Lemma~\ref{f3:lem:disc-rules}(ii) to $X_{12}\subset P$ and then to $Q_z\subset X_{12}^\perp$, and note that $\operatorname{pr}_{X_{12}^\perp}(L_\gamma^+)\cap Q_z=\operatorname{pr}_{X_{12}^\perp}(L_\gamma^+\cap P_{12})$, since $X_{12}\subset P_{12}$.
\end{proof}

\begin{lemma}[The two exceptional forms]\label{f3:lem:z-lattice}
Let $e=\dim Q_z$. Then $e\le2$, and $e\le1$ if $g_\gamma=0$. With $H_\gamma=\max\{N^f\mu_\gamma,D_\gamma\}$,
\[
 d(L_{z,\gamma})\ \ge\ \frac{\mu_\gamma}{H_\gamma}\,\operatorname{ind}(\Delta_\gamma)^{\epsilon},
\]
where $\epsilon=0$ and $\Delta_\gamma=1$ if $e\le1$, and for $e=2$ we put $\epsilon=1$ and let $\Delta_\gamma$ be a generator of the ideal generated by the determinants
\[
 \det\begin{pmatrix}h(\phi_\rho,t_1)&h(\phi_\rho,t_2)\\h(\gamma\phi_\rho,t_1)&h(\gamma\phi_\rho,t_2)\end{pmatrix},\qquad t_1,t_2\in T_\gamma,\ \operatorname{lk}_\gamma t_i\in P_{12}.
\]
These determinants are integral, so $\operatorname{ind}(\Delta_\gamma)\ge1$.
\end{lemma}
\begin{proof}
The forms $\lambda$ and $\lambda'$ of \eqref{f3:eq:z-forms} satisfy $N\lambda(p)=h_P(z^+,p)$ and $N\lambda'(p)=h_P(U_\gamma^{-1}z^+,p)$ on $P$, and $X_{12}$ is their common kernel in $P_{12}$. Hence $(\lambda,\lambda')$ is injective on $Q_z$ and $e\le2$. If $g_\gamma=0$ then $\lambda'=\zeta\lambda$ by Proposition~\ref{f3:prop:link-cells}(i) and $e\le1$. Let $b_1,b_2$ be the projections of $z^+$ and $U_\gamma^{-1}z^+$ to $Q_z$. They span $Q_z$, and we choose $e$ of them that form a basis, say the family $\mathsf b$. For $x=\operatorname{pr}_{X_{12}^\perp}\operatorname{lk}_\gamma(t)$ with $t\in T_\gamma$ and $\operatorname{lk}_\gamma t\in P_{12}$, \eqref{f3:eq:z-forms} gives
\[
 \bar u_{\rm gr}h(b_1,x)=-h(\gamma\phi_\rho,t),\qquad\bar u_{\rm gr}h(b_2,x)=-h(\phi_\rho,t),
\]
which are integral. Let $x_1,\ldots,x_e$ be rational vectors with $L_{z,\gamma}=\bigoplus_i\widehat{\mathcal O}_Ex_i\,\mathsf e$ for a matrix $\mathsf e\in\operatorname{GL}_e(\mathbb A_{E,f})$. The matrix $(h(b,x_i))_{b\in\mathsf b}\,\mathsf e$ has integral entries up to the factor $\bar u_{\rm gr}$ of index one, and its determinant is not zero. For $e=2$ its determinant generates the ideal of $\Delta_\gamma$ up to that factor. Therefore
\[
 \operatorname{ind}(\Delta_\gamma)^\epsilon\le\operatorname{ind}\bigl(\det(h(b,x_i))\det\mathsf e\bigr)=\bigl|\operatorname{Nm}_{E/\Q}\det(h(b,x_i))\bigr|\operatorname{ind}(\det\mathsf e).
\]
By Lemma~\ref{f3:lem:disc-rules}(v), with equality of spans, $|\tau\det(h(b,x_i))|^2=\tau\det(h(b,b'))\,\tau\det(h(x_i,x_j))$ at every $\tau\in\Phi$. The product over $\tau$ of the last factor times $\operatorname{ind}(\det\mathsf e)$ is $d(L_{z,\gamma})$, so
\[
 \operatorname{ind}(\Delta_\gamma)^\epsilon\le d(L_{z,\gamma})\prod_{\tau\in\Phi}\tau\det\bigl(h(b,b')\bigr)_{b,b'\in\mathsf b}.
\]
The Gram matrix of $z^+,U_\gamma^{-1}z^+$ is $N\left(\begin{smallmatrix}1&\mathsf u\\\bar{\mathsf u}&1\end{smallmatrix}\right)$ with $N\mathsf u=h_P(z^+,U_\gamma^{-1}z^+)$. By Lemma~\ref{f3:lem:disc-rules}(v) the Gram determinant of $\mathsf b$ is at most the corresponding principal minor, which is $1$, $N$ or $N^2(1-\mathsf u\bar{\mathsf u})$ for $e=0,1,2$. For $e\le1$ the product over $\tau$ is at most $N^f\le H_\gamma/\mu_\gamma$. Let $e=2$, so that $g_\gamma\ne0$. The vector $p=U_\gamma^{-1}z^+$ is $\operatorname{lk}_\gamma(t)$ with $\gamma^{-1}t\equiv\mathsf uz$ and $t\equiv v+z$ modulo $A$. Thus $t=\gamma\sum_{b\le\rho}y_bf_b$ with $y_\rho=\mathsf u$, and the conditions $h(f_a,t)=0$ for $a<\rho$ and $h(z,t)=-N$ read $Z_\gamma y=-Ne_\rho$. Cramer's rule gives $\mathsf u=-N\delta_\rho(\gamma)/\delta_{n_B}(\gamma)$, and with \eqref{f3:eq:frame-discriminant}
\begin{equation}\label{f3:eq:link-angle}
 N^2(1-\mathsf u\bar{\mathsf u})=\frac{N^2g_\gamma}{\delta_{n_B}(\gamma)\overline{\delta_{n_B}(\gamma)}},\qquad
 \prod_{\tau\in\Phi}\tau\bigl(N^2(1-\mathsf u\bar{\mathsf u})\bigr)=\frac{N^{2f}D_\gamma}{N^{2f}\mu_\gamma}\le\frac{H_\gamma}{\mu_\gamma}.
\end{equation}
\end{proof}

\begin{lemma}[Congruence gain]\label{f3:lem:congruence-gain}
For $t\in N_\gamma$ and $t'\in N_{\gamma'}$,
\[
 h_P\bigl(\operatorname{lk}_\gamma t,D\operatorname{lk}_{\gamma'}t'\bigr)=h\bigl(t,(1-\gamma\gamma'^{-1})t'\bigr)\in M\widehat{\mathcal O}_E .
\]
Consequently $d(Y_\gamma)\,d(Y_{\gamma'})\ge(M/2)^{2qf}$.
\end{lemma}
\begin{proof}
Write the data of $t$ as $(v,\lambda,v',\lambda')$ and those of $t'$, for $\gamma'$, as $(v_1,\lambda_1,v_1',\lambda_1')$. The space $A$ is the radical of $A^\perp$, and $t,t',\gamma^{-1}t,\gamma'^{-1}t'$ lie in $A^\perp$. Hence
\begin{align*}
 h(t,t')-h(\gamma^{-1}t,\gamma'^{-1}t')&=\bigl(h(v,v_1)-N\bar\lambda'\lambda_1'\bigr)-\bigl(h(v',v_1')-N\bar\lambda\lambda_1\bigr)\\
 &=h_P(v+\lambda z^+,v_1+\lambda_1z^+)-h_P(v'+\lambda'z^+,v_1'+\lambda_1'z^+),
\end{align*}
and the last expression is $h_P(p,p_1)-h_P(U_\gamma p,U_{\gamma'}p_1)=h_P(p,Dp_1)$ for $p=\operatorname{lk}_\gamma t$, $p_1=\operatorname{lk}_{\gamma'}t'$. The left side is $h(t,(1-\gamma\gamma'^{-1})t')$. Both $h_c^{-1}\gamma_fh_{c'}$ and $h_c^{-1}\gamma'_fh_{c'}$ lie in $K$ with reduction $s$, so $h_c^{-1}(\gamma\gamma'^{-1})_fh_c\in K_f$ and $(1-\gamma\gamma'^{-1})\Lambda\subset M\Lambda$. This proves the first assertion.

The form $h_P(p,Dp_1)$ depends on the projections of $p$ and $p_1$ to $P_{12}^\perp$ only, and $D$ is invertible on that space. Choose rational bases $y$ of $P_{12}^\perp$ and matrices $\mathsf e,\mathsf e'$ with $Y_\gamma=\bigoplus_i\widehat{\mathcal O}_Ey_i\,\mathsf e$ and $Y_{\gamma'}=\bigoplus_i\widehat{\mathcal O}_Ey_i\,\mathsf e'$. The matrix $\mathsf e^*(h_P(y_i,Dy_j))\mathsf e'$ has entries in $M\widehat{\mathcal O}_E$ and a nonzero determinant, so
\[
 M^{2qf}=\operatorname{ind}(M^q)\le\bigl|\operatorname{Nm}_{E/\Q}\det(h_P(y_i,Dy_j))\bigr|\operatorname{ind}(\det\mathsf e)\operatorname{ind}(\det\mathsf e').
\]
At each $\tau\in\Phi$ the matrix $(h_P(y_i,Dy_j))$ is the product of the Gram matrix of $y$ and the matrix of $D$ on $P_{12}^\perp$, and $|\det D|_{P_{12}^\perp}|\le2^q$, so
\[
 |\tau\det(h_P(y_i,Dy_j))|^2\le4^q\,\bigl(\tau\det(h_P(y_i,y_j))\bigr)^2 .
\]
Put $\mathsf g=\operatorname{Nm}_{F/\Q}\det(h_P(y_i,y_j))$. The product over $\tau$ of the left side is at most $4^{qf}\mathsf g^2$, and
\[
 d(Y_\gamma)=\mathsf g\operatorname{ind}(\det\mathsf e),\qquad d(Y_{\gamma'})=\mathsf g\operatorname{ind}(\det\mathsf e').
\]
Hence $M^{2qf}\le4^{qf}d(Y_\gamma)d(Y_{\gamma'})$.
\end{proof}

\begin{lemma}[Crossed torsion]\label{f3:lem:crossed-torsion}
The index $[C_\gamma:L_{12}]$ divides $\mathfrak t_{\gamma'}$, and $[C_{\gamma'}:L_{12}]$ divides $\mathfrak t_\gamma$.
\end{lemma}
\begin{proof}
We have $L_{12}=C_\gamma\cap L_{\gamma'}$. Let $v\in C_\gamma$ and choose $a\in A_R$ with $y=v+Ma\perp\gamma F_B$. Then $\gamma^{-1}y=v'+a_1$ with $v'=U_\gamma v\in X_0$ and $a_1\in A$. Since $v\in X_{12}$, the proof of Proposition~\ref{f3:prop:link-cells}(ii) gives $a_0\in A$ with $y'=v+a_0\perp\gamma'F_B$ and $\gamma'^{-1}y'=v'+a_2$, $a_2\in A$. With $\delta=\gamma'\gamma^{-1}$ we get
\[
 (\delta-1)y=(\delta y-y')+(y'-y)=\gamma'(a_1-a_2)+(a_0-Ma)\in A+\gamma'A .
\]
As in Lemma~\ref{f3:lem:congruence-gain}, $(\delta-1)\Lambda\subset M\Lambda$. Hence $\mathsf w(v)=M^{-1}(\delta-1)y$ lies in $S'=\Lambda\cap(A+\gamma'A)$. Another choice of $a$ differs by $a_5\in A_R$ with $Ma_5\in I_\gamma$, and it changes $\mathsf w(v)$ by $\gamma'(\gamma^{-1}a_5)-a_5$ with $\gamma^{-1}a_5\in\Lambda_{c'}\cap A$. Thus $v\mapsto\mathsf w(v)$ is a well defined homomorphism from $C_\gamma$ to $S'/(A_R+\gamma'A'_R)$, a group of order $\mathfrak t_{\gamma'}$. Suppose $\mathsf w(v)=a_3+\gamma'a_4$ with $a_3\in A_R$ and $a_4\in A'_R$. Then
\[
 a_0-M(a+a_3)=\gamma'(Ma_4-a_1+a_2)\in A\cap\gamma'A=I_{\gamma'},
\]
so $v+M(a+a_3)$ differs from $y'$ by an element of $I_{\gamma'}$ and is orthogonal to $\gamma'F_B$. Hence $v\in L_{\gamma'}$. The kernel $K_0$ of the homomorphism is therefore contained in $L_{12}$. Hence $[C_\gamma:L_{12}]$ divides $[C_\gamma:K_0]$, which divides $\mathfrak t_{\gamma'}$. The second assertion follows by symmetry.
\end{proof}

\paragraph{Agreeing residues and meeting places.} Let $\bar U\subset H$ be the image of $U(\mathbb A_{F,f})\cap K$. For $u$ in this group the coefficient of $\phi_a$ in $u\phi_{a+1}$ is integral, and it lies in $M\widehat{\mathcal O}_E$ if $u\in K_f$. By \eqref{f3:eq:sigma-coefficients} the character $\chi_f$ therefore defines a character $\bar\chi$ of $\bar U$, and $\chi(u)=\bar\chi(\bar u)$ for $u\in U(F)$ with $h_c^{-1}u_fh_c\in K$ and reduction $\bar u$, since $\sigma_0$ is invariant under conjugation by $j_X(a_c)$. We say that $s\in H$ \emph{agrees} if $\bar\chi(\bar u)=\bar\chi(\bar u')$ for all $\bar u,\bar u'\in\bar U$ with $\bar us=s\bar u'$, and we call a block $(c,s,c')$ agreeing if $s$ agrees. For a place $w$ of $E$ above $M$ let $k_w$ be its residue field, $\bar\Lambda_w=\Lambda_{\rm gr}/\mathfrak p_w\Lambda_{\rm gr}$, and $\bar F_w\subset\bar\Lambda_w$ the span of the reductions $\bar\phi_0,\ldots,\bar\phi_\rho$. The residue $s$ \emph{meets at} $w$ if $s\bar F_w\cap\bar F_w\ne0$, and $\operatorname{meetNorm}(s)$ is the product of $|k_w|$ over the places $w$ above $M$ at which $s$ meets.

\begin{lemma}[Independence of the cutoffs]\label{f3:lem:cutoff-independence}
Let $\Phi$ be a measurable matrix valued function on $G_\infty\times G_\infty$ with $\Phi(u_\infty y,u'_\infty y')=\Phi(y,y')$ for $u\in U_c$ and $u'\in U_{c'}$. Let $\beta_c,\tilde\beta_c$ and $\beta_{c'},\tilde\beta_{c'}$ be nonnegative measurable functions with $\sum_{u\in U_c}\beta_c(u_\infty y)=1$, and likewise for the others, and let $T\subset G_Y(F)$ satisfy $U_cTU_{c'}=T$. If $\sum_{\gamma\in T}\int\beta_c(y)\beta_{c'}(\gamma_\infty^{-1}y)\|\Phi(y,\gamma_\infty^{-1}y)\|\,dy$ is finite, then it is finite for the other cutoffs, and
\[
 \sum_{\gamma\in T}\int\beta_c(y)\beta_{c'}(\gamma_\infty^{-1}y)\Phi(y,\gamma_\infty^{-1}y)\,dy=\sum_{\gamma\in T}\int\tilde\beta_c(y)\tilde\beta_{c'}(\gamma_\infty^{-1}y)\Phi(y,\gamma_\infty^{-1}y)\,dy .
\]
\end{lemma}
\begin{proof}
Insert $1=\sum_{u\in U_c}\tilde\beta_c(u_\infty y)$, substitute $y\mapsto u_\infty^{-1}y$ and replace $\gamma$ by $u^{-1}\gamma$. The integrand becomes $\beta_c(u_\infty^{-1}y)\tilde\beta_c(y)\beta_{c'}(\gamma_\infty^{-1}y)\Phi(y,\gamma_\infty^{-1}y)$, and the sum over $u$ of the first factor is one. This replaces $\beta_c$ by $\tilde\beta_c$. Inserting $1=\sum_{u'\in U_{c'}}\tilde\beta_{c'}(u'_\infty\gamma_\infty^{-1}y)$ and replacing $\gamma$ by $\gamma u'$ replaces $\beta_{c'}$ in the same way. For $\|\Phi\|$ these steps are valid by Tonelli's theorem, and then for $\Phi$ by Fubini's theorem.
\end{proof}

\begin{lemma}[Residues that do not agree]\label{f3:lem:residue-agreement}
If $s\in H$ does not agree, then for all $c,c'\in\mathcal C_X$ the stable piece and the stable cut piece of $\mathcal G(c,s,c')$ vanish. In particular $B_s=0$.
\end{lemma}
\begin{proof}
Choose $\bar u,\bar u'\in\bar U$ with $\bar us=s\bar u'$ and $\bar\chi(\bar u)\ne\bar\chi(\bar u')$. The group $U(F)$ is dense in $U(\mathbb A_{F,f})$, so there are $u,u'\in U(F)$ with $h_c^{-1}u_fh_c\in K$, $h_{c'}^{-1}u'_fh_{c'}\in K$ and reductions $\bar u,\bar u'$. The map $\gamma\mapsto u\gamma u'^{-1}$ is a bijection of $\mathcal G(c,s,c')$. The elements $u$ and $u'$ normalize $U_c$ and $U_{c'}$, because $K_f$ is normal in $K$, so $\beta_c(u_\infty\,\cdot\,)$ and $\beta_{c'}(u'_\infty\,\cdot\,)$ are cutoffs for $U_c$ and $U_{c'}$. The substitution $y\mapsto u_\infty y$ and the law $W(u_\infty y)=\chi(u)^{-1}W(y)$ give
\[
 F_{u\gamma u'^{-1}}(c,c')=\chi(u)^{-1}\chi(u')\int\beta_c(u_\infty y)\beta_{c'}(u'_\infty\gamma_\infty^{-1}y)W(y)\otimes W(\gamma_\infty^{-1}y)^*\,dy .
\]
Summing over $\gamma$ and applying Lemma~\ref{f3:lem:cutoff-independence} to $\Phi=W\otimes W^*$, which is invariant because $\chi$ is trivial on $U_c$ and $U_{c'}$, we find that the stable piece equals itself times $\bar\chi(\bar u)^{-1}\bar\chi(\bar u')\ne1$. The same argument applies to $W^\flat$, since $\zeta$ is invariant under $U_\infty$. Lemma~\ref{lem:bessel-unfold-blocks} gives $B_s=0$.
\end{proof}

\begin{lemma}[Climbing at a meeting place]\label{f3:lem:finite-climbing}
Let $s\in H$ agree and meet at a place $w$ above $M$. Then there are $x,y\in k_w^{\,n_B}$ with $(x_\rho,y_\rho)\ne(0,0)$ and
\[
 \sum_{a\le\rho}x_a\bar\phi_a=s\sum_{a\le\rho}y_a\bar\phi_a\quad\text{in }\bar\Lambda_w .
\]
\end{lemma}
\begin{proof}
The primes $p_0,p_1$ split completely in $E$, so $k_w$ is a prime field and $\widehat{\mathcal O}_E/M\widehat{\mathcal O}_E$ is the product of the fields $k_{w'}$, $w'\mid M$. The form $h$ induces a perfect pairing $\langle\cdot,\cdot\rangle$ between $\bar\Lambda_{\bar w}$ and $\bar\Lambda_w$ with values in $k_w$, and $s$ preserves it. Choose a relation $\sum_{a\le j}x_a\bar\phi_a=s\sum_{a\le j}y_a\bar\phi_a\ne0$ with the least possible $j$. Then $(x_j,y_j)\ne(0,0)$. Suppose $j<\rho$. Let $v\in\bar\Lambda_{\bar w}$ be orthogonal to $\bar\phi_b$ and $s\bar\phi_b$ for $b\le j$, and $t_0\in k_w$. Put
\[
 a=t_0\sum_{a\le j}x_a\bar\phi_a\in\bar\Lambda_w,\qquad a'=t_0\sum_{a\le j}y_a\bar\phi_a\in\bar\Lambda_w,\qquad v'=s^{-1}v\in\bar\Lambda_{\bar w},
\]
and regard them as elements of $\bar\Lambda=\Lambda_{\rm gr}/M\Lambda_{\rm gr}$ supported at $w$ and at $\bar w$. Then $h(a,a)=h(v,v)=h(a,v)=0$, and the map $\mathsf E(a,v)x=x+h(v,x)a-h(a,x)v$ is an isometry of $\bar\Lambda$. As in Lemma~\ref{f3:lem:general-eichler} it preserves the flag of the $\bar\phi_b$ with trivial graded action and acts trivially on $A^\perp/A$. At the places above $M$ the group $K$ is a general linear group and such unipotent elements lift, so $\mathsf E(a,v)\in\bar U$. The same holds for $\mathsf E(a',v')$, and $\mathsf E(a,v)s=s\mathsf E(a',v')$ because $a=sa'$ and $v=sv'$. The simple-root coordinates are $t_0x_j\langle v,\bar\phi_{j+1}\rangle$ and $t_0y_j\langle v,s\bar\phi_{j+1}\rangle$, supported at $w$. Agreement gives
\[
 \psi_{E,f}\Bigl(-\frac{t_0c_0}{M\Delta_E}\Bigr)=1\quad(t_0\in k_w),\qquad c_0=x_j\langle v,\bar\phi_{j+1}\rangle-y_j\langle v,s\bar\phi_{j+1}\rangle,
\]
where $t_0c_0$ denotes a lift supported at $w$. The ideal $\Delta_E^{-1}\mathcal O_E$ is the inverse different, so the character $x\mapsto\psi_{E,f}(x/(M\Delta_E))$ of $\mathcal O_E/M\mathcal O_E$ is not trivial on any factor $k_w$, and $c_0=0$. This holds for every such $v$, and the pairing is perfect. Hence $x_j\bar\phi_{j+1}-y_js\bar\phi_{j+1}$ lies in the span of the $\bar\phi_b$ and $s\bar\phi_b$ with $b\le j$, which is a relation with the coefficients $(x_j,y_j)$ at the index $j+1$. Repeating the step we reach the index $\rho$.
\end{proof}

\begin{theorem}[The discriminant of a pair]\label{f3:thm:pair-gain}
Let $\gamma,\gamma'\in\mathcal G(c,s,c')$ have positive cell ranks. Then
\[
 d_{12}^2\le\Bigl(\frac2M\Bigr)^{2qf}Q_\gamma Q_{\gamma'} .
\]
If $s$ agrees, $g_\gamma\ne0$, $g_{\gamma'}\ne0$ and $q=0$, then $(z\,d_{12})^2\le Q_\gamma Q_{\gamma'}$ for every real $z$ with $1\le z\le\operatorname{meetNorm}(s)$.
\end{theorem}
\begin{proof}
By Lemma~\ref{f3:lem:crossed-torsion} and Lemma~\ref{f3:lem:disc-rules}(i), $d_{12}=[C_\gamma:L_{12}]\,d(C_\gamma)\le\mathfrak t_{\gamma'}d(C_\gamma)$ and $d_{12}\le\mathfrak t_\gamma d(C_{\gamma'})$. Lemma~\ref{f3:lem:link-splitting}, Proposition~\ref{f3:prop:link-lattice} and Lemma~\ref{f3:lem:z-lattice} give
\[
 \mathfrak t_\gamma d(C_\gamma)=\frac{\mathfrak t_\gamma d(L_\gamma^+)}{d(L_{z,\gamma})d(Y_\gamma)}
 \le\frac{M^{2fj_0}\mu_\gamma}{i_\gamma i_{\gamma^{-1}}}\cdot\frac{H_\gamma}{\mu_\gamma\operatorname{ind}(\Delta_\gamma)^\epsilon}\cdot\frac1{d(Y_\gamma)} .
\]
If $j<n_B$ then $D_\gamma=0$, and if $j=n_B$ then $i_\gamma=i_{\gamma^{-1}}=1$. In both cases $H_\gamma/(i_\gamma i_{\gamma^{-1}})=G_\gamma$, so
\[
 \mathfrak t_\gamma d(C_\gamma)\le\frac{Q_\gamma}{\operatorname{ind}(\Delta_\gamma)^\epsilon\,d(Y_\gamma)},
\]
and the same holds for $\gamma'$. Multiplying the two bounds for $d_{12}$ and using Lemma~\ref{f3:lem:congruence-gain} we obtain
\[
 d_{12}^2\le\mathfrak t_{\gamma'}d(C_\gamma)\,\mathfrak t_\gamma d(C_{\gamma'})\le\frac{Q_\gamma Q_{\gamma'}}{\operatorname{ind}(\Delta_\gamma)^\epsilon\operatorname{ind}(\Delta_{\gamma'})^{\epsilon'}}\Bigl(\frac2M\Bigr)^{2qf},
\]
which proves the first assertion. Under the assumptions of the second assertion, Proposition~\ref{f3:prop:link-cells}(iii) gives $P_{12}=P$ and $e=2$ for both terms. Let $w$ be a place above $M$ at which $s$ meets, and take $x,y$ as in Lemma~\ref{f3:lem:finite-climbing}. The class representatives fix the $\phi_a$, so the relation reads $\sum_ax_a\phi_a\equiv\gamma\sum_ay_a\phi_a$ modulo $\mathfrak p_w\Lambda$. For $t\in T_\gamma$ the vector $t$ is orthogonal to $A$ and to $\gamma A$, and pairing with $t$ gives $x_\rho h(t,\phi_\rho)\equiv y_\rho h(t,\gamma\phi_\rho)$ in the component at $w$. Conjugation interchanges the components at $w$ and $\bar w$, so $\bar x_\rho h(\phi_\rho,t)\equiv\bar y_\rho h(\gamma\phi_\rho,t)$ in the component at $\bar w$. The two rows of each determinant in Lemma~\ref{f3:lem:z-lattice} are therefore linearly dependent modulo the prime at $\bar w$, and $\Delta_\gamma$ is divisible by that prime. Distinct meeting places $w$ give distinct places $\bar w$, with residue fields of the same cardinality. Hence $\operatorname{ind}(\Delta_\gamma)\ge\operatorname{meetNorm}(s)$, the same holds for $\gamma'$, and $d_{12}^2\le Q_\gamma Q_{\gamma'}/\operatorname{meetNorm}(s)^2$.
\end{proof}

\paragraph{The amplitude of a term.} The terms of a block are the double cosets $U_c^0\gamma U_{c'}^0$, and they partition $\mathcal G(c,s,c')$. Every block sum, stable piece and stable cut piece is therefore the sum of the amplitudes of its terms, each taken once. The next lemma writes the amplitude of a term as one integral for the Haar measure $dy$ of Section~\ref{f3:sec:covolume}, with no further factor.

\begin{lemma}[Unfolded amplitude of a term]\label{f3:lem:term-amplitude}
Let $\gamma\in\mathcal G(c,s,c')$, $\Gamma^0_\gamma=U_c^0\cap\gamma U_{c'}^0\gamma^{-1}$, and
\[
 b_{c'}(y)=\sum_{u'\in U_{c'}^0}\beta_{c'}(u'_\infty y),\qquad b_c^\gamma(y)=\sum_{u\in U_c^0/\Gamma_\gamma^0}\beta_c(u_\infty y).
\]
Then $0\le b_{c'}\le1$, $0\le b_c^\gamma\le1$, the function $b_{c'}$ is invariant under $U_{c'}^0$, and
\[
 \sum_{\gamma'\in U_c^0\gamma U_{c'}^0}F_{\gamma'}(c,c')=\int_{G_\infty}b_c^\gamma(y)\,b_{c'}(\gamma_\infty^{-1}y)\,W(y)\otimes W(\gamma_\infty^{-1}y)^*\,dy .
\]
The same formula holds for the cut amplitudes with $W^\flat$ in place of $W$. For the cutoffs $\beta_c=\one_{\mathfrak F_c}$ the function $b_{c'}$ is the indicator function of $U_{c'}^0\mathfrak F_{c'}$.
\end{lemma}
\begin{proof}
The map $(u,u')\mapsto u\gamma u'^{-1}$ from $U_c^0\times U_{c'}^0$ onto the double coset has the fibers $\{(uv,u'\gamma^{-1}v\gamma):v\in\Gamma_\gamma^0\}$. The character $\chi$ is trivial on $U_c$ and $U_{c'}$, so $W(u_\infty y)=W(y)$ and $W(u'_\infty y')=W(y')$. By Lemma~\ref{f3:lem:absolute} the sum of the integrals of the norms is finite. Summing first over $u'$ and substituting $y\mapsto u_\infty y$ in the term of $u\gamma u'^{-1}$ gives the formula. The bounds follow from $\sum_{u\in U_c}\beta_c(u_\infty y)=1$. The function $\zeta$ is invariant under $U_\infty$, which gives the cut case. The last statement holds because $\mathfrak F_{c'}$ meets every orbit of $U_{c'}$ once.
\end{proof}
In Lemma~\ref{lem:orbit-pair-sum} and Proposition~\ref{prop:square-moment} the terms enter through the weights $t_\gamma$, the labels and the lattices $L_\gamma$, $L_{12}$, which are functions of the terms by Lemma~\ref{f3:lem:orbit-invariants}. The covolume $\nu$ enters through Proposition~\ref{hyp:orbit-size} and the normalization of $\mathscr M$ alone.

\subsubsection{The frame count}\label{f3:sec:frame-count}
This subsection bounds the number of near terms over a class $c$ with a given label whose term lattice contains a given lattice. We keep the conventions for lattices of Section~\ref{f3:sec:pair} and write $n=n_B$, $\Lambda=\Lambda_c$, $\phi_a^*=u_{\rm gr}e_a^*$ and $A_R^*=\bigoplus_{a<\rho}\widehat{\mathcal O}_E\phi_a^*$, so that
\[
 \Lambda=A_R\oplus\Lambda^{\rm mid}\oplus A_R^*,\qquad\Lambda^{\rm mid}\cap X_0=\Lambda_c^0 .
\]
We call a vector of $Y_0\otimes_E\mathbb A_{E,f}$ rational if it is $u_{\rm gr}$ times a vector of $Y_0$. The $\phi_a$, $\phi_a^*$ and $\gamma\phi_b$ are rational, a rational vector $w=u_{\rm gr}w_0$ has $h(w,w)=h(w_0,w_0)$, and a rational vector $w\in\Lambda_c^0$ with $\tau(h(w,w))<1$ for all $\tau\in\Phi$ is zero, because $h(w,w)$ is a totally nonnegative element of $\mathcal O_F$.

\paragraph{Frame coordinates.} For $\gamma\in\mathcal G(c,s,c')$ and $b\le\rho$ write
\begin{equation}\label{f3:eq:frame-coordinates}
 \gamma\phi_b=\sum_{a<\rho}\mathsf B_{ab}\phi_a+\mathsf x_b+\zeta_b\phi_\rho+\sum_{a<\rho}P_{ab}\phi_a^*,\qquad\mathsf x_b\in X_0\otimes_E\mathbb A_{E,f}.
\end{equation}
Pairing with $\phi_a$ and $\phi_\rho$ gives $P_{ab}=h(\phi_a,\gamma\phi_b)=(Z_\gamma)_{ab}$ for $a<\rho$ and $\zeta_b=-(Z_\gamma)_{\rho b}/N$. Thus $P_\gamma=(P_{ab})$ is the matrix of the first $\rho$ rows of $Z_\gamma$. The matrix $\mathsf B_\gamma=(\mathsf B_{ab})$ has entries in $\mathcal O_E$, the vectors $\mathsf x_b=\mathsf x_b(\gamma)$ are rational, and $\mathsf x_b+\zeta_b\phi_\rho\in\Lambda^{\rm mid}$. If $\gamma_1\in\mathcal G(c,s_1,c_1)$ has $Z_{\gamma_1}=Z_\gamma$, then
\begin{equation}\label{f3:eq:same-Z}
 \mathsf x_b(\gamma_1)-\mathsf x_b(\gamma)\in\Lambda^{\rm mid}\cap X_0=\Lambda_c^0\qquad(b\le\rho).
\end{equation}
For $v\in\Lambda_c^0$ and $a=\sum_aa_a\phi_a\in A_R$ we have $h(v+Ma,\gamma\phi_b)=h(v,\mathsf x_b)+M\sum_a\bar a_aP_{ab}$. A lattice $L_0\subset\Lambda_c^0$ of full rank in a rational subspace $T\subset X_0$ is free at each place, so a choice of $a$ on a basis extends linearly. With the dual lattice $L_0^\vee\subset T$ this gives
\begin{equation}\label{f3:eq:term-lattice-criterion}
 L_0\subset L_\gamma\iff\text{there are }\lambda_a\in L_0^\vee\ (a<\rho)\text{ with }\operatorname{pr}_T\mathsf x_b(\gamma)=M\sum_{a<\rho}\lambda_aP_{ab}\quad(b\le\rho).
\end{equation}
For a term of cell rank $j$ put $j_0=\min(\rho,j)$, $\delta=\delta_j(\gamma)$, and let $Y_\gamma$ be the $n\times n$ matrix whose first $j$ rows are those of $Z_\gamma$ and whose other rows are those of the identity matrix. Then $\det Y_\gamma=\delta\ne0$, the adjugate $\operatorname{adj}Y_\gamma$ has entries in $\mathcal O_E$, and we let $\alpha_\gamma$ be the matrix of its first $\rho$ columns. Define
\[
 W_\gamma=\bigl((\mathsf B_\gamma\operatorname{adj}Y_\gamma)_{ak}\bigr)_{a<\rho,\ j\le k\le\rho}.
\]
These objects depend on $Z_\gamma$, except $\mathsf x_b$, $\mathsf B_\gamma$ and $W_\gamma$.

\begin{lemma}[Integral moves]\label{f3:lem:integral-moves}
Let $\eta_a\in\Lambda_c^0$ be rational vectors, $a<\rho$, and let $\sigma\in M_\rho(\mathcal O_E)$ satisfy $\sigma^*=-\sigma$. There is $u\in U_c^0$ such that for every $\gamma\in\mathcal G(c,s,c')$ the element $u\gamma$ has $Z_{u\gamma}=Z_\gamma$ and
\[
 \mathsf x_b(u\gamma)=\mathsf x_b(\gamma)-M\sum_{a<\rho}\eta_aP_{ab}\qquad(b\le\rho).
\]
If all $\eta_a$ vanish, then $\mathsf B_{u\gamma}=\mathsf B_\gamma+M\sigma P_\gamma$.
\end{lemma}
\begin{proof}
Put $G=(h(\eta_a,\eta_b))\in M_\rho(\mathcal O_E)$, $S=\sigma-M\tau_0G$ with $\tau_0=-\zeta_3$, and
\[
 Qx=\sum_a\phi_a\,h(\eta_a,x)-\sum_a\eta_a\,h(\phi_a,x)+\sum_{a,b}\phi_aS_{ab}\,h(\phi_b,x),\qquad u=1+MQ .
\]
The scalar $u_{\rm gr}$ cancels in each summand, so $Q$ is defined over $E$. The three summands $Q_1,-Q_2,Q_3$ satisfy $Q_1^\dagger=Q_2$ for the adjoint with respect to $h$, and $Q_3+Q_3^\dagger=\sum\phi_a(S+S^*)_{ab}h(\phi_b,\cdot)$ with $S+S^*=-MG$. The vectors $\phi_a$ are isotropic and orthogonal to the $\eta_b$, so every product of two of the operators $Q_1,Q_2,Q_3,Q_3^\dagger$ vanishes except $Q_1Q_2=\sum\phi_aG_{ab}h(\phi_b,\cdot)$. Hence $Q+Q^\dagger+MQ^\dagger Q=0$, that is, $u$ is unitary, and $Q^3=0$, $u^{-1}=1-MQ+M^2Q^2$. The operator $Q$ maps $\Lambda$ into itself, because $\phi_a,\eta_a\in\Lambda$ and $S$ is integral. Therefore $u\Lambda=\Lambda$ and $(u-1)\Lambda\subset M\Lambda$. The operator $Q$ vanishes on $A\oplus Ez$, maps $X_0$ into $A$ and $A^*$ into $A\oplus X_0$. Thus $u\in U(F)$, $u$ fixes the frame, and $u\in U_c^0$. For $x=\gamma\phi_b$ we have $h(\phi_a,x)=P_{ab}$, so the component of $MQx$ in $X_0$ is $-M\sum_a\eta_aP_{ab}$, its components at $\phi_a^*$ and $\phi_\rho$ vanish, and for $\eta=0$ its component at $\phi_a$ is $M(\sigma P_\gamma)_{ab}$.
\end{proof}

\begin{lemma}[Shared columns]\label{f3:lem:shared-columns}
Let $\gamma\in\mathcal G(c,s,c')$ have cell rank $j$, and for $k\le\rho$ put $v_k=\gamma\sum_{b\le\rho}(Y_\gamma^{-1})_{bk}\phi_b$.
\begin{enumerate}[label=(\roman*)]
\item If $j\le k\le\rho$, then $v_k\in A\oplus Ez$. Its component in $X_0$ vanishes and $\delta$ times its coordinates at the $\phi_a$, $a<\rho$, are the entries $(W_\gamma)_{ak}$.
\item If $j=n$, the component $w$ of $v_\rho$ in $X_0$ satisfies $\tau(h(w,w))\le1/N$ for all $\tau\in\Phi$.
\end{enumerate}
Consequently $W_\gamma$ is the same for all elements of a term.
\end{lemma}
\begin{proof}
(i) Here $j\le\rho$ and $g_\gamma=0$. The vector $y=Y_\gamma^{-1}e_k$ satisfies $y_i=\delta_{ik}$ for $i\ge j$ and $\sum_bZ_{ab}y_b=0$ for $a<j$. By Theorem~\ref{f3:thm:cell-rank} there are common vectors $w_i=\gamma\sum_{b\le i}y^{(i)}_bf_b\in F_B$ with $y^{(i)}_i=1$ for $j\le i\le\rho$. They are orthogonal to $f_a$ for $a<j$, so the $y^{(i)}$ are $n-j$ independent solutions of the homogeneous equations $\sum_bZ_{ab}y_b=0$, $a<j$, whose rank is $j$ because $\delta\ne0$. Hence $y$ is a combination of the $y^{(i)}$ and $v_k$ is a combination of the $u_{\rm gr}w_i$. The coordinates follow from \eqref{f3:eq:frame-coordinates} and $\operatorname{adj}Y_\gamma=\delta Y_\gamma^{-1}$. (ii) Here $Y_\gamma=Z_\gamma$, and $x=Z_\gamma^{-1}e_\rho$ gives $h(\phi_a,v_\rho)=0$ for $a<\rho$ and $h(\phi_\rho,v_\rho)=1$. Thus $v_\rho=a_0+w-N^{-1}\phi_\rho$ with $a_0\in A$, and $h(v_\rho,v_\rho)=h(w,w)-N^{-1}$. On the other hand $h(v_\rho,v_\rho)=-Nx_\rho\bar x_\rho\le0$ at every $\tau$. For the last statement, the elements of $U_c^0$ fix $A\oplus Ez$ pointwise, and those of $U_{c'}^0$ fix the $\phi_b$.
\end{proof}

\begin{lemma}[Equal components along the common lattice]\label{f3:lem:lift-classes}
Let $L_0\subset\Lambda_c^0$ be a lattice of full rank in a rational subspace $T\subset X_0$, and let $\mathcal S$ be a set of elements $\gamma\in\bigcup_{s,c'}\mathcal G(c,s,c')$ with a common matrix $Z_\gamma$ and with $L_0\subset L_\gamma$. There is a map from $\mathcal S$ to a set of at most $d(L_0)^{2\rho}$ elements with the following property. If $\gamma,\gamma_1\in\mathcal S$ have the same image, then there is $u\in U_c^0$ with
\[
 \mathsf x_b(u\gamma_1)-\mathsf x_b(\gamma)\in\Lambda_c^0\cap T^\perp\qquad(b\le\rho).
\]
\end{lemma}
\begin{proof}
Let $P$ be the common matrix of the first $\rho$ rows, and $\mathcal K\subset(L_0^\vee)^\rho$ the module of all $\kappa$ with $\sum_a\kappa_aP_{ab}=0$ for all $b$. For $\gamma\in\mathcal S$ choose $\lambda(\gamma)\in(L_0^\vee)^\rho$ as in \eqref{f3:eq:term-lattice-criterion} and map $\gamma$ to the class of $\lambda(\gamma)$ in $(L_0^\vee)^\rho/(L_0^\rho+\mathcal K)$. This group is a quotient of $(L_0^\vee/L_0)^\rho$, which has $d(L_0)^{2\rho}$ elements. Let $\gamma,\gamma_1$ have the same image. Then there are $\mu_a\in L_0$ with
\begin{equation}\label{f3:eq:lift-system}
 \operatorname{pr}_T\bigl(\mathsf x_b(\gamma_1)-\mathsf x_b(\gamma)\bigr)=M\sum_{a<\rho}\mu_aP_{ab}\qquad(b\le\rho).
\end{equation}
The left sides are scaled rational vectors and $P$ has entries in $E$. After division by $u_{\rm gr}$, \eqref{f3:eq:lift-system} is a system of linear equations over $E$ for the unknowns in $T$. It has a solution over $\mathbb A_{E,f}$, hence over $E$, and its solutions over $\mathbb A_{E,f}$ form the adelic points of an affine space over $E$, in which the rational points are dense. Here the condition on the unknowns is membership in the completion of $u_{\rm gr}^{-1}L_0$, which is open. By Lemma~\ref{rnext:lem:lattice-completion} we can choose rational solutions in $u_{\rm gr}^{-1}L_0$; multiplication by $u_{\rm gr}$ gives scaled rational vectors $\eta_a\in L_0$ in place of the adelic $\mu_a$. Lemma~\ref{f3:lem:integral-moves} gives $u\in U_c^0$ with $\mathsf x_b(u\gamma_1)=\mathsf x_b(\gamma_1)-M\sum_a\eta_aP_{ab}$, so $\mathsf x_b(u\gamma_1)-\mathsf x_b(\gamma)$ is orthogonal to $T$. It lies in $\Lambda_c^0$ by \eqref{f3:eq:same-Z}.
\end{proof}

\begin{lemma}[The correction in $X_0$]\label{f3:lem:anisotropic}
Let $\gamma\in\mathcal G(c,s,c')$ and $\gamma_1\in\mathcal G(c,s_1,c_1)$ have the same cell rank $j$ and the same matrix $Z$, and suppose $N\ge5$ and
\[
 \mathsf x_b(\gamma_1)-\mathsf x_b(\gamma)\in M\delta\,\Lambda_c^0\qquad(b\le\rho).
\]
Then there is $u\in U_c^0$ with $\mathsf x_b(u\gamma_1)=\mathsf x_b(\gamma)$ for all $b\le\rho$.
\end{lemma}
\begin{proof}
Put $\Delta_b=\mathsf x_b(\gamma_1)-\mathsf x_b(\gamma)$ and $\eta'_k=(M\delta)^{-1}\sum_b\Delta_b(\operatorname{adj}Y)_{bk}$ for $k\le\rho$, with $Y=Y_\gamma=Y_{\gamma_1}$. The $\eta'_k$ are rational vectors of $\Lambda_c^0$, and $M\eta'_k=\sum_b\Delta_b(Y^{-1})_{bk}$ is the difference of the components in $X_0$ of the vectors $v_k$ of Lemma~\ref{f3:lem:shared-columns} for $\gamma_1$ and for $\gamma$. For $j\le k\le\rho$ both components vanish, so $\eta'_k=0$. If $j=n$, the vector $M\eta'_\rho\in\Lambda_c^0$ is a difference of two vectors of squared length at most $1/N$ at every $\tau$, so its squared length is at most $4/N<1$ and $\eta'_\rho=0$. In all cases $\eta'_k=0$ unless $k<j_0$. The rows $k<j_0$ of $Y$ are rows of $P$, so
\[
 \Delta_b=\sum_{k\le\rho}M\eta'_kY_{kb}=M\sum_{k<j_0}\eta'_kP_{kb}.
\]
Apply Lemma~\ref{f3:lem:integral-moves} to $\gamma_1$ with $\eta_a=\eta'_a$ for $a<j_0$, $\eta_a=0$ for $j_0\le a<\rho$, and $\sigma=0$.
\end{proof}

\begin{lemma}[The correction in $A$]\label{f3:lem:isotropic}
Let $\gamma\in\mathcal G(c,s,c')$ and $\gamma_1\in\mathcal G(c,s_1,c_1)$ have the same cell rank $j$, the same matrix $Z$, the same vectors $\mathsf x_b$ and the same matrix $W$. Suppose that all entries of $\mathsf B_{\gamma_1}-\mathsf B_\gamma$ are divisible by $M\delta\bar\delta$ in $\mathcal O_E$. Then there is $u\in U_c^0$ with $u\gamma\phi_b=\gamma_1\phi_b$ for all $b\le\rho$.
\end{lemma}
\begin{proof}
Write $\mathsf B_{\gamma_1}-\mathsf B_\gamma=M\delta\bar\delta X$ with $X\in M_{\rho\times n}(\mathcal O_E)$, and $P=P_\gamma$, $Y=Y_\gamma$, $\alpha=\alpha_\gamma$. By \eqref{f3:eq:frame-coordinates}, $\gamma_1\phi_b=\gamma\phi_b+M\delta\bar\delta\sum_aX_{ab}\phi_a$. Both frames have the Gram matrix of the $\phi_b$, and $h(\phi_a,\gamma\phi_b)=P_{ab}$, so
\begin{equation}\label{f3:eq:skew-relation}
 X^*P+P^*X=0 .
\end{equation}
The equality of $W$ gives $X\operatorname{adj}Y\,e_k=0$ for $j\le k\le\rho$. If $j=n$ then $Y=Z$ and $P\operatorname{adj}Y\,e_\rho=0$, because $P$ consists of the first $\rho$ rows of $Z$. By \eqref{f3:eq:skew-relation}, $P^*X\operatorname{adj}Y\,e_\rho=0$, and $P^*$ is injective since $Z$ is invertible, so $X\operatorname{adj}Y\,e_\rho=0$ in this case too. Hence $X\operatorname{adj}Y\,e_k=0$ unless $k<j_0$, and with $\operatorname{adj}Y\cdot Y=\delta$ and the rows $k<j_0$ of $Y$ we get
\begin{equation}\label{f3:eq:skew-input}
 X\alpha P=\delta X .
\end{equation}
Put $\sigma=\bar\delta X\alpha-\delta(X\alpha)^*-\alpha^*P^*X\alpha\in M_\rho(\mathcal O_E)$. The matrix $P^*X$ is skew-Hermitian by \eqref{f3:eq:skew-relation}, so $\sigma^*=-\sigma$. By \eqref{f3:eq:skew-relation} and \eqref{f3:eq:skew-input},
\[
 \sigma P=\bar\delta\delta X+\delta\alpha^*P^*X-\alpha^*P^*\delta X=\delta\bar\delta X .
\]
Lemma~\ref{f3:lem:integral-moves} with $\eta=0$ gives $u\in U_c^0$ with $\mathsf B_{u\gamma}=\mathsf B_\gamma+M\delta\bar\delta X=\mathsf B_{\gamma_1}$, and the other coordinates in \eqref{f3:eq:frame-coordinates} agree.
\end{proof}

\begin{lemma}[A frame and a label determine the term]\label{f3:lem:frame-injectivity}
Let $\gamma\in\mathcal G(c,s,c')$ and $\gamma_1\in\mathcal G(c,s_1,c_1)$ satisfy $\gamma\phi_b=\gamma_1\phi_b$ for all $b\le\rho$, and suppose $s$ and $s_1$ have the same label. Then $s=s_1$, $c'=c_1$ and $\gamma_1\in\gamma U_{c'}^0$.
\end{lemma}
\begin{proof}
The element $g=\gamma^{-1}\gamma_1$ fixes $f_0,\ldots,f_\rho$. As in the proof of Theorem~\ref{f3:thm:packing} it is $n_0\,j_X(\delta_0)$ with $\delta_0\in U(X_0)(F)$ and $n_0\in U(F)$ fixing the frame. The element $h_{c'}^{-1}g_fh_{c_1}=(h_{c'}^{-1}n_{0,f}h_{c'})\,j_X(a_{c'}^{-1}\delta_0a_{c_1})$ lies in $R(\mathbb A_{F,f})\cap K$ and has the reduction $s^{-1}s_1$. Hence $s_1\in sR_B$, and equal labels give $s_1=s$. Now $h_{c'}^{-1}g_fh_{c_1}\in K_f$, and the proof of Theorem~\ref{f3:thm:packing} gives $c'=c_1$, $\delta_0=1$ and $n_0\in U_{c'}$. Since $n_0$ fixes the frame, $n_0\in U_{c'}^0$.
\end{proof}

\begin{lemma}[Size of the shared columns]\label{f3:lem:shared-size}
Let $x$ be so large that Proposition~\ref{f3:prop:near-bounds} holds and $n\ge12$. For a near term $\gamma$ of cell rank $j\le\rho$ every entry of $W_\gamma$ is an element of $\mathcal O_E$ with $|\tau(W_\gamma)_{ak}|\le b^{80n^2}$ for all $\tau\in\Phi$. The near terms of cell rank $j$ over all blocks have at most $b^{162n^4f}$ matrices $W_\gamma$.
\end{lemma}
\begin{proof}
By Lemma~\ref{f3:lem:shared-columns} we may take the near element of the term, with $y$ and $y'=\gamma_\infty^{-1}y$ as in Proposition~\ref{f3:prop:near-bounds}. Fix $\tau$ and write $F_a=y_\tau^{-1}e_a$, $F'_a=y_\tau'^{-1}e_a$, so that $\|F_a\|,\|F'_a\|\le b^{6n+4}$. Choose $s_\tau=u_\tau h_\tau\in R_1$ with $\|s_\tau y_\tau\|\le2\ell_1(y_\tau)\le2b^{6n+2}$, and let $\mathsf T$ be the unitriangular matrix with $u_\tau e_a=\sum_b\mathsf T_{ba}e_b$. From $s_\tau y_\tau F_a=u_\tau e_a$ we get $|\mathsf T_{ba}|\le2b^{12n+6}$ and, for $\tilde x\in\C^n$, $|(\mathsf T\tilde x)_b|\le2b^{6n+2}\|\sum_a\tilde x_aF_a\|$. The inverse of $\mathsf T$ is its adjugate, with entries at most $\rho!\,(2b^{12n+6})^\rho\le b^{(12n+8)\rho}$. Hence
\begin{equation}\label{f3:eq:coefficient-recovery}
 |\tilde x_a|\le n\,b^{(12n+8)\rho}\,2b^{6n+2}\Bigl\|\sum_a\tilde x_aF_a\Bigr\|\le b^{12n^2+2n}\Bigl\|\sum_a\tilde x_aF_a\Bigr\| .
\end{equation}
Let $k\ge j$ and let $x_a$ be the coordinates of $\delta v_k=\gamma\sum_b(\operatorname{adj}Y_\gamma)_{bk}\phi_b$ at the $\phi_a$, $a\le\rho$, so that $x_a=(W_\gamma)_{ak}$ for $a<\rho$. Transporting by $d_\tau$ and applying $y_\tau^{-1}$ as in Proposition~\ref{f3:prop:near-bounds}, with $c_{\tau a}=N^{-1/2}t_\tau^{\rho-a}$, we get
\[
 \sum_{a\le\rho}\frac{\tau(x_a)}{c_{\tau a}}F_a=\sum_{b\le\rho}\frac{\tau((\operatorname{adj}Y_\gamma)_{bk})}{c_{\tau b}}F'_b .
\]
The entries of $\operatorname{adj}Y_\gamma$ are minors of order $n-1$ of a matrix whose entries are bounded by $b^{62n+8}$, so they are at most $b^{(62n+9)n}$ in absolute value, and $|c_{\tau b}|^{-1}\le N^{1/2}\le b^{25n}$. The right side has norm at most $n\,b^{(62n+9)n+25n+6n+4}\le b^{62n^2+41n}$. With \eqref{f3:eq:coefficient-recovery} and $|c_{\tau a}|\le b^{23\rho}$ we obtain
\[
 |\tau(x_a)|\le b^{23n+12n^2+2n+62n^2+41n}=b^{74n^2+66n}\le b^{80n^2}.
\]
The entries are integral because $\mathsf B_\gamma$ and $\operatorname{adj}Y_\gamma$ are. As in Section~\ref{f3:sec:cells}, the number of such matrices with at most $\rho n$ entries is at most $(1+2b^{80n^2})^{2f\rho n}\le b^{162n^4f}$.
\end{proof}

\begin{theorem}[Frame count]\label{f3:thm:frame-count}
Let $x$ be so large that Proposition~\ref{f3:prop:near-bounds} holds, $n_B\ge12$, $N\ge5$ and $n_B+1\le b^f$. Fix $c\in\mathcal C_X$, a label and a lattice $L_0\subset\Lambda_c^0$ of rank $k-l$ in a rational subspace with $d(L_0)\le b^{n_B^3f}$. Consider the pairs $(c',\gamma)$ in which $c'\in\mathcal C_X$ and $\gamma$ is a near term with a cell rank of a block $(c,s,c')$ whose residue $s$ has this label. At most
\[
 b^{(704n_B^4+270n_B^3+46n_B^2+1)f+(270n_B^3+46n_B)lf}\le b^{2000n_B^6(l+1)f}
\]
of these pairs have $L_0\subset L_\gamma$.
\end{theorem}
\begin{proof}
Let $\mathcal S$ be the set of these pairs with $L_0\subset L_\gamma$, and $T$ the span of $L_0$. The cell rank $j$, the matrix $Z_\gamma$ and the matrix $W_\gamma$ are functions of the term, by Lemmas~\ref{f3:lem:orbit-invariants} and~\ref{f3:lem:shared-columns}. There are $n+1\le b^f$ cell ranks and at most $b^{270n^3f}$ matrices $Z_\gamma$ by Section~\ref{f3:sec:cells}. Fix both, and let $\mathcal S_1\subset\mathcal S$ be the corresponding subset. Then $\delta=\delta_j$ is fixed, and $\operatorname{ind}(\delta)\le b^{270n^2f}$ by Proposition~\ref{f3:prop:near-bounds}. Choose one element $\gamma$ in each term of $\mathcal S_1$. Replacing an element by $u\gamma$ with $u\in U_c^0$ does not change its term.

Apply Lemma~\ref{f3:lem:lift-classes} to the chosen elements. In each fiber of its map fix one element $\gamma_0$ and replace every other element $\gamma_1$ of the fiber by $u\gamma_1$, so that $\mathsf x_b(\gamma_1)-\mathsf x_b(\gamma_0)$ lies in $P_0=\Lambda_c^0\cap T^\perp$ for all $b$. The lattice $P_0$ has rank $l$, so $P_0/M\delta P_0$ has $\operatorname{ind}(M\delta)^l$ elements. Sort the elements of the fiber by the classes of the $n$ vectors $\mathsf x_b(\gamma_1)-\mathsf x_b(\gamma_0)$ in $P_0/M\delta P_0$. Two elements in one class satisfy the assumption of Lemma~\ref{f3:lem:anisotropic}. In each class fix one element and replace every other element by the element of that lemma, so that all elements of the class have the same vectors $\mathsf x_b$. Sort the elements of the class by the matrix $W_\gamma$ and by the reduction of $\mathsf B_\gamma$ modulo $M\delta\bar\delta$. By Lemma~\ref{f3:lem:isotropic} two elements with the same data have the same frame after a move in $U_c^0$, and by Lemma~\ref{f3:lem:frame-injectivity} they give the same pair. Hence
\[
 |\mathcal S_1|\le d(L_0)^{2\rho}\cdot\operatorname{ind}(M\delta)^{ln}\cdot b^{162n^4f}\cdot\operatorname{ind}(M\delta\bar\delta)^{\rho n},
\]
where the third factor is the bound of Lemma~\ref{f3:lem:shared-size} and is not needed for $j=n$. We have $\operatorname{ind}(M)=M^{2f}\le b^{46f}$, so $\operatorname{ind}(M\delta)\le b^{(46+270n^2)f}$ and $\operatorname{ind}(M\delta\bar\delta)\le b^{(46+540n^2)f}$, and $d(L_0)^{2\rho}\le b^{2n^4f}$. The exponent of $b$ in the bound for $|\mathcal S|$ is therefore at most $f$ times
\begin{align*}
 &1+270n^3+2n^4+(46+270n^2)ln+162n^4+(46+540n^2)n^2\\
 &\qquad=704n^4+270n^3+46n^2+1+(270n^3+46n)l,
\end{align*}
which is at most $2000n^6(l+1)$.
\end{proof}

\subsubsection{The size of the stable cut pieces}\label{f3:sec:size}
This subsection bounds the cut amplitude of a term by Schur's test. The test uses the norm of $W$ in $L^2(U_\infty\backslash G_\infty)$ alone. We write $n=n_B$ and, for a term $\gamma$ of cell rank $j$ with the factor $G_\gamma$ of \eqref{f3:eq:gauge},
\begin{equation}\label{f3:eq:size-weights}
 \tau_*=b^{kf/4},\quad Q_\gamma=M^{2\min(\rho,j)f}G_\gamma,
 \quad n_p=|\bar R_0|\,|\mathcal C_X|N^{-kf},
 \quad t_\gamma=\tau_*^2\sqrt{D_j/(n_p Q_\gamma^k)},
\end{equation}
where $D_j=I/\tau_*^{16}$ for $j<n$ and $D_n=D_{\rm mom}$. The size conditions of this subsection are those of Lemma~\ref{f3:lem:reduced-cutoff} and Theorem~\ref{f3:thm:packing} together with
\begin{equation}\label{f3:eq:size-conditions}
 b\ge16,\qquad n\ge44,\qquad 10^3n^3\le k .
\end{equation}
They hold for large $x$, since $k\ge x^5/2$, $n\le2\sqrt x$ and $b$, $n$ tend to infinity with $x$.

\paragraph{Two determinant inequalities.}
For positive integers $i,k$ we give the space $M_{i\times k}(\C)$ of complex matrices with $i$ rows and $k$ columns the Lebesgue measure $dQ$ of the real and imaginary parts of the entries.

\begin{lemma}[A matrix integral]\label{f3:lem:hua}
Let $i\ge1$ and $k\ge7$. Let $H$ be a positive definite Hermitian matrix of order $k$, $T$ an invertible matrix of order $i$, and $C\in M_{i\times k}(\C)$. Then
\[
 \int_{M_{i\times k}(\C)}\det\bigl(H+(TQ+C)^*(TQ+C)\bigr)^{-(k+i)}\,dQ\le|\det T|^{-2k}(\det H)^{-k}.
\]
\end{lemma}
\begin{proof}
Put
\[
 c_{i,k}=\int_{M_{i\times k}(\C)}\det(1_k+Q^*Q)^{-(k+i)}\,dQ .
\]
We first show $c_{i,k}=\prod_{t=1}^i\pi^k(t-1)!/(k+t-1)!$ by induction on $i$. Write $Q$ as a first row $q\in M_{1\times k}(\C)$ above a matrix $Q_1$ with $i-1$ rows, and put $B=1_k+Q_1^*Q_1$. Then $\det(1_k+Q^*Q)=\det(B+q^*q)=\det B\,(1+qB^{-1}q^*)$. The substitution $q=q'B^{1/2}$ has real Jacobian $\det B$, and $\int_{\C^k}(1+|q'|^2)^{-(k+i)}dq'=\pi^k(i-1)!/(k+i-1)!$. Hence
\[
 c_{i,k}=\frac{\pi^k(i-1)!}{(k+i-1)!}\int_{M_{(i-1)\times k}(\C)}\det(1_k+Q_1^*Q_1)^{-(k+i-1)}\,dQ_1 ,
\]
which is the induction step, and the case $i=1$ is the same computation with $B=1_k$. Each factor is at most $\pi^k/k!\le\pi^7/7!<1$, so $c_{i,k}\le1$.

The substitution $Q'=TQ+C$ acts on each of the $k$ columns by an affine map of $\C^i$ with linear part $T$, so $dQ'=|\det T|^{2k}dQ$. The substitution $Q'=Q''H^{1/2}$ acts on each of the $i$ rows by $H^{1/2}$, so $dQ'=(\det H)^i\,dQ''$, and $\det(H+Q'^*Q')=\det H\det(1_k+Q''^*Q'')$. The integral of the lemma is therefore $|\det T|^{-2k}(\det H)^{i-(k+i)}c_{i,k}$.
\end{proof}

\begin{lemma}[Matrices with a definite Hermitian part]\label{f3:lem:hermitian-part}
Let $K$ and $H_0$ be square matrices of order $m$ with $H_0$ positive definite Hermitian and $-(K+K^*)-H_0$ positive semidefinite. Then $|\det K|\ge2^{-m}\det H_0$.
\end{lemma}
\begin{proof}
Write $-K=S_0+\sqrt{-1}\,T_0$ with Hermitian $S_0=-(K+K^*)/2$ and $T_0$. Then $S_0-H_0/2$ is positive semidefinite, so $\det S_0\ge2^{-m}\det H_0$. The matrix $S_0^{-1/2}T_0S_0^{-1/2}$ is Hermitian with real eigenvalues $t_l$, and $|\det K|=\det S_0\prod_l|1+\sqrt{-1}\,t_l|\ge\det S_0$.
\end{proof}

\paragraph{The volume ratio at one place.}
We work in the real model $\C^r$ of Section~\ref{f3:sec:covolume} with the form $\langle v,w\rangle=v^*J_1w$, where $J_1=J_1^*=J_1^{-1}$, and with the group $G_1=U(J_1)$. Its frame consists of the isotropic vectors $e_0,\ldots,e_{\rho-1}$, which span a totally isotropic space $\mathsf A$, and of the vector $e_\rho$ with $\langle e_\rho,e_\rho\rangle=-1$ that corresponds to $z$. The vector $e_\rho$ is orthogonal to $\mathsf A$. Let $\mathsf X$ be the image of $X_0\otimes\C$, a space of dimension $k$ on which $J_1$ is the identity and which is orthogonal to $\mathsf A$, $J_1\mathsf A$ and $e_\rho$. We fix an orthonormal basis of $\mathsf X$ and write $v_{\mathsf X}\in\C^k$ for the coordinates of the orthogonal projection of $v$ to $\mathsf X$. Thus
\begin{equation}\label{f3:eq:frame-perp}
 (\mathsf A\oplus\C e_\rho)^\perp=\mathsf A\oplus\mathsf X,\qquad\langle d,d\rangle=\|d_{\mathsf X}\|^2\quad(d\in\mathsf A\oplus\mathsf X).
\end{equation}
Let $\mathsf F$ be the matrix with the columns $e_0,\ldots,e_\rho$, so that $\mathsf F^*J_1\mathsf F=-E_{\rho\rho}$, where $E_{\rho\rho}$ is the diagonal matrix unit at the last index. For a set $S$ of indices $\mathsf F_S$ is the matrix of the columns $e_a$, $a\in S$, and $(g\mathsf F_S)_{\mathsf X}$ is the matrix of the coordinates in $\mathsf X$ of the columns of $g\mathsf F_S$. The space $V_-=\ker(J_1+1)$ has dimension $n$ and the form is negative definite on it. Let $\mathsf K$ be a matrix whose columns are an orthonormal basis of $V_-$. Let $N_1$ be the group of all $u\in U_1$ with $ue_a=e_a$ for $0\le a\le\rho$. For $y,g\in G_1$ put
\[
 v(y)=\bigl|\det(\mathsf K^*y^{-1}\mathsf F)\bigr|,\qquad r_g(y)=\frac{v(g^{-1}y)}{v(y)} .
\]

\begin{lemma}[The volume function]\label{f3:lem:volume}
Let $y,g\in G_1$.
\begin{enumerate}[label=(\roman*)]
\item $v(y)>0$.
\item If $\Omega$ is a matrix whose $n$ columns form a basis of $yV_-$, then
\[
 r_g(y)=\frac{|\det(\Omega^*J_1g\mathsf F)|}{|\det(\Omega^*J_1\mathsf F)|}.
\]
\item $v(ty)=v(y)$ and $r_g(ty)=r_{t^{-1}g}(y)$ for every $t\in G_1$ that fixes $e_0,\ldots,e_\rho$, and $r_{g^{-1}}(g^{-1}y)=r_g(y)^{-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
The relation $y^*J_1y=J_1$ gives $(y\mathsf K)^*J_1=\mathsf K^*J_1y^{-1}=-\mathsf K^*y^{-1}$. Hence $v(y)=|\det((y\mathsf K)^*J_1\mathsf F)|$, and $v(g^{-1}y)=|\det((y\mathsf K)^*J_1g\mathsf F)|$ by the same relation for $g$. Every $\Omega$ in (ii) is $y\mathsf K$ times an invertible matrix, which gives (ii). If $v(y)=0$, some nonzero $w\in\mathsf A\oplus\C e_\rho$ is orthogonal to $yV_-$. The orthogonal complement of the maximal negative space $yV_-$ is positive definite, so $\langle w,w\rangle>0$, whereas the form is negative semidefinite on $\mathsf A\oplus\C e_\rho$. This proves (i). For (iii), $(ty)^{-1}\mathsf F=y^{-1}\mathsf F$ gives the invariance of $v$, then $r_g(ty)=v(g^{-1}ty)/v(y)=r_{t^{-1}g}(y)$, and the last formula is the definition.
\end{proof}

\begin{proposition}[Majorant of the volume ratio]\label{f3:prop:local-majorant}
Let $k\ge7$, $1\le i\le\rho$ and $\epsilon\in\{0,1\}$, with $i=\rho$ if $\epsilon=1$, and put $S=\{0,\ldots,i-1,\rho\}$. Let $Z$ be a matrix of order $n$ whose submatrix $Z_S$ with rows and columns in $S$ has determinant $\delta\ne0$. Let $\mathcal G_Z$ be the set of all $g\in G_1$ with $\mathsf F^*J_1g\mathsf F=Z$ that satisfy the following condition if $\epsilon=0$: for every index $a$ with $i\le a\le\rho$ there are a vector $w_a\in e_a+\operatorname{span}\{e_b:b<a\}$ and a number $\zeta_a$ of absolute value one with $gw_a\in\zeta_ae_a+\operatorname{span}\{e_b:b<a\}$. Let $g_0\in\mathcal G_Z$, $R\ge1$, and let $y\in G_1$ satisfy $\|y^{-1}e_a\|\le R$ for $a\in S$. There is a continuous function $\varphi>0$ on $M_{i\times k}(\C)$ with
\[
 \int_{M_{i\times k}(\C)}\varphi(Q)\,dQ\le\frac{(2R^2)^{i(i+1)}\,(2^{i+1}R^{2\epsilon})^k}{|\delta|^{k+i}}
\]
such that $r_g(y)^{-(k+i)}\le\varphi(Q)$ for all $g\in\mathcal G_Z$ and $Q\in M_{i\times k}(\C)$ with
\begin{equation}\label{f3:eq:local-family}
 (g\mathsf F_S)_{\mathsf X}=(g_0\mathsf F_S)_{\mathsf X}+Q^*(Z_S)_{<i},
\end{equation}
where $(Z_S)_{<i}$ is the matrix of the first $i$ rows of $Z_S$.
\end{proposition}
\begin{proof}
We order $S$ as $0,\ldots,i-1,\rho$ and call $\rho$ its last index. Let $I_S$ be the matrix of the columns of $1_n$ with index in $S$, so that $\mathsf F_S=\mathsf FI_S$ and $Z_S=I_S^*ZI_S$. Put $\Omega=y\mathsf K$, $M_0=\Omega^*J_1\mathsf F$, which is invertible by Lemma~\ref{f3:lem:volume}, and
\[
 P=ZI_SZ_S^{-1},\qquad\Omega_0=\Omega(M_0^*)^{-1}P .
\]
Then $I_S^*P=1$ and $\mathsf F^*J_1\Omega_0=P$. The $i+1$ columns of $\Omega_0$ lie in $yV_-$ and are linearly independent.

\emph{Reduction to the columns in $S$.} Let $g\in\mathcal G_Z$. We claim
\begin{equation}\label{f3:eq:ratio-reduced}
 r_g(y)=\bigl|\det(\Omega_0^*J_1g\mathsf F_S)\bigr| .
\end{equation}
Put $X=M_0^{-1}\Omega^*J_1g\mathsf F$, so that $r_g(y)=|\det X|$ by Lemma~\ref{f3:lem:volume}(ii) and $\Omega_0^*J_1g\mathsf F_S=P^*XI_S$. If $\epsilon=1$, then $S$ is the set of all indices, $P=1$, and \eqref{f3:eq:ratio-reduced} holds. Let $\epsilon=0$ and write $w_a=\mathsf Fu_a$, $gw_a=\mathsf Fc_a$ for $i\le a\le\rho$, with $u_a,c_a\in\C^n$. Then $Xu_a=M_0^{-1}\Omega^*J_1\mathsf Fc_a=c_a$. The vector $u_a$ has the entry one at $a$ and vanishes after $a$, and $c_a$ has the entry $\zeta_a$ at $a$ and vanishes after $a$. From $g^*J_1g=J_1$ we get
\[
 Z^*c_a=(g\mathsf F)^*J_1gw_a=\mathsf F^*J_1\mathsf Fu_a=-E_{\rho\rho}u_a ,
\]
which is zero for $a<\rho$ and is minus the last basis vector for $a=\rho$. Hence $P^*c_a=(Z_S^*)^{-1}I_S^*Z^*c_a=0$ for $i\le a<\rho$. These $\rho-i$ vectors are linearly independent and $P^*$ has rank $i+1$, so they span $\ker P^*$. The function $(x_1,\ldots,x_{i+1})\mapsto\det(x_1,\ldots,x_{i+1},c_i,\ldots,c_{\rho-1})$ on $(\C^n)^{i+1}$ is multilinear and alternating and vanishes if some $x_l$ lies in $\ker P^*$. It is therefore $\lambda\det(P^*x_1,\ldots,P^*x_{i+1})$, and the choice of the columns of $I_S$ for the $x_l$ gives $\lambda=\pm\det\bigl((c_a)_b\bigr)_{i\le a,b<\rho}=\pm\prod_{i\le a<\rho}\zeta_a$, a number of absolute value one. Let $X_b$ be the columns of $X$. The matrix with the columns $e_0,\ldots,e_{i-1},u_i,\ldots,u_\rho$ is unitriangular, so
\[
 |\det X|=\bigl|\det(X_0,\ldots,X_{i-1},c_i,\ldots,c_\rho)\bigr|=\bigl|\det(P^*X_0,\ldots,P^*X_{i-1},P^*c_\rho)\bigr| .
\]
For $i\le a<\rho$ the relation $P^*Xu_a=0$ expresses $P^*X_a$ by the $P^*X_b$ with $b<a$, so $P^*X_a$ lies in the span of $P^*X_0,\ldots,P^*X_{i-1}$. Then $P^*c_\rho=P^*Xu_\rho$ differs from $P^*X_\rho$ by an element of this span, and \eqref{f3:eq:ratio-reduced} follows.

\emph{Orthonormalization.} The Gram matrix $\Omega_0^*J_1\Omega_0$ is negative definite. The Gram--Schmidt process, applied to the columns of $\Omega_0$ from the last to the first, gives a lower triangular matrix $L$ of order $i+1$ such that $\Omega_1=\Omega_0L$ satisfies $\Omega_1^*J_1\Omega_1=-1$. The columns $\omega_b$ of $\Omega_1$ are $y\kappa_b$ with orthonormal $\kappa_b\in V_-$, and $\mathsf F_S^*J_1\Omega_1=I_S^*PL=L$. Thus $L_{ab}=\langle e_a,y\kappa_b\rangle=\langle y^{-1}e_a,\kappa_b\rangle$ and $|L_{ab}|\le\|y^{-1}e_a\|\le R$. Write
\[
 L=\begin{pmatrix}T^*&0\\ l&L_{zz}\end{pmatrix}
\]
with a lower triangular matrix $T^*$ of order $i$. Then $|\det T|\le R^i$, $|L_{zz}|\le R$, and \eqref{f3:eq:ratio-reduced} gives $r_g(y)=|\det(\Omega_1^*J_1g\mathsf F_S)|/|\det L|$.

\emph{The lower bound.} Put $\Omega'=g\mathsf F_SZ_S^{-1}L$ and $K=\Omega_1^*J_1\Omega'$. Then
\begin{equation}\label{f3:eq:ratio-K}
 |\det K|=r_g(y)\,|\det L|^2/|\delta| .
\end{equation}
We have $\mathsf F^*J_1\Omega'=ZI_SZ_S^{-1}L=PL=\mathsf F^*J_1\Omega_1$, so the columns of $\mathsf D=\Omega'-\Omega_1$ are orthogonal to $\mathsf A\oplus\C e_\rho$. With $V=\mathsf D_{\mathsf X}\in M_{k\times(i+1)}(\C)$, \eqref{f3:eq:frame-perp} gives $\mathsf D^*J_1\mathsf D=V^*V$. Since $\Omega'^*J_1\Omega'=L^*(Z_S^*)^{-1}(\mathsf F_S^*J_1\mathsf F_S)Z_S^{-1}L$ is negative semidefinite and
\[
 \Omega'^*J_1\Omega'=-1+\Omega_1^*J_1\mathsf D+\mathsf D^*J_1\Omega_1+V^*V,\qquad K=-1+\Omega_1^*J_1\mathsf D ,
\]
the matrix $-(K+K^*)-(1+V^*V)=-\Omega'^*J_1\Omega'$ is positive semidefinite. Lemma~\ref{f3:lem:hermitian-part} and \eqref{f3:eq:ratio-K} give
\begin{equation}\label{f3:eq:ratio-lower}
 r_g(y)\ge\frac{|\delta|\det(1+V^*V)}{2^{i+1}|\det L|^2} .
\end{equation}

\emph{The dependence on $Q$.} Let $V_0$ be the matrix $V$ of the element $g_0$, let $V_z\in\C^k$ be its last column and $V_0'$ the matrix of its first $i$ columns. If $g$ and $Q$ satisfy \eqref{f3:eq:local-family}, then $(\Omega')_{\mathsf X}$ changes by $Q^*(Z_S)_{<i}Z_S^{-1}L=Q^*(T^*\ 0)$, so
\[
 V=\bigl(V_0'+Q^*T^*\ \ V_z\bigr),\qquad\det(1+V^*V)=\det(1+VV^*)=\det\bigl(H+(TQ+C)^*(TQ+C)\bigr),
\]
with $H=1_k+V_zV_z^*$ and $C=V_0'^*$. Define
\[
 \varphi(Q)=\left(\frac{2^{i+1}|\det L|^2}{|\delta|\det\bigl(H+(TQ+C)^*(TQ+C)\bigr)}\right)^{k+i}.
\]
Then $r_g(y)^{-(k+i)}\le\varphi(Q)$ by \eqref{f3:eq:ratio-lower}. Lemma~\ref{f3:lem:hua}, $|\det L|=|\det T|\,|L_{zz}|$ and the bounds for $T$ and $L_{zz}$ give
\[
 \int\varphi\,dQ\le\frac{2^{(i+1)(k+i)}|\det T|^{2i}|L_{zz}|^{2i}}{|\delta|^{k+i}}\left(\frac{|L_{zz}|^2}{\det H}\right)^k
 \le\frac{(2R^2)^{i(i+1)}2^{(i+1)k}}{|\delta|^{k+i}}\left(\frac{|L_{zz}|^2}{\det H}\right)^k .
\]
If $\epsilon=1$ we use $\det H\ge1$ and $|L_{zz}|\le R$. Let $\epsilon=0$. We show $|L_{zz}|^2=\det H=1+\|V_z\|^2$. The vectors $u_a$ of the element $g_0$ satisfy $Zu_a=\mathsf F^*J_1g_0w_a=-\zeta_a(E_{\rho\rho})_{\cdot a}$, which vanishes for $i\le a<\rho$ and is $-\zeta_\rho$ times the last basis vector for $a=\rho$. Subtracting from $u_\rho$ a combination of the $u_a$ with $i\le a<\rho$ we obtain a vector $u=I_S\bar u$ supported on $S$ with last entry one and $Zu=-\zeta_\rho I_Se_{\rm last}$. Hence $Z_S\bar u=-\zeta_\rho e_{\rm last}$, and the last column of $\Omega'$ for $g_0$ is
\[
 L_{zz}\,g_0\mathsf F_SZ_S^{-1}e_{\rm last}=-\bar\zeta_\rho L_{zz}\,g_0\mathsf Fu\in-L_{zz}e_\rho+\mathsf A ,
\]
because $g_0\mathsf Fu$ is a combination of the vectors $g_0w_a$. Its coordinates in $\mathsf X$ vanish, so $V_z=-(\omega_z)_{\mathsf X}$ for the last column $\omega_z$ of $\Omega_1$. The equality $\mathsf F^*J_1\Omega_1=\mathsf F^*J_1\Omega'$ shows that $\omega_z$ is orthogonal to $\mathsf A$ and $\langle e_\rho,\omega_z\rangle=L_{zz}$. Thus $\omega_z\in\mathsf A\oplus\mathsf X\oplus\C e_\rho$ with the coefficient $-L_{zz}$ at $e_\rho$, and $-1=\langle\omega_z,\omega_z\rangle=\|V_z\|^2-|L_{zz}|^2$.
\end{proof}

\paragraph{Frame fixers and the choice of the domains.}
Let $\mathscr N=\prod_{\tau\in\Phi}N_1\subset U_\infty$. For $u\in U_c^0$ the element $u_\infty$ lies in $\mathscr N$, because $d_\tau$ multiplies the frame vectors by scalars. Let $e_a^*=J_1e_a$ be the isotropic vectors dual to the $e_a$, $a<\rho$. Put
\[
 \Lambda_c^\natural=\{x\in X_0:u_{\rm gr}x\in\Lambda_c^0\},
\]
a lattice in $X_0$ that is a projective $\mathcal O_E$-module of rank $k$, and for $p\in G_Y(F)$ and $b\le\rho$ let $x_b(p)\in X_0$ be the component of $pf_b$ in $X_0$, so that $\mathsf x_b(p)=u_{\rm gr}x_b(p)$ in \eqref{f3:eq:frame-coordinates}.

\begin{lemma}[Frame fixers]\label{f3:lem:frame-fixers}
\begin{enumerate}[label=(\roman*)]
\item For $m\in N_1$ and $a<\rho$ put $\eta_a(m)=((m-1)e_a^*)_{\mathsf X}$. Then $(mv)_{\mathsf X}=v_{\mathsf X}+\sum_{a<\rho}\eta_a(m)\langle e_a,v\rangle$ for all $v\in\C^r$, and $\mathsf F^*J_1mg\mathsf F=\mathsf F^*J_1g\mathsf F$ for $g\in G_1$.
\item For every $\eta=(\eta_a)_{a<\rho}\in(\C^k)^\rho$ there is $\mathsf n(\eta)\in N_1$ with $\eta_a(\mathsf n(\eta))=-\eta_a$, and $\eta\mapsto\mathsf n(\eta)$ is continuous.
\item The group $\mathscr N$ is closed, normal in $U_\infty$ and unimodular.
\item For $u\in U_c^0$ and $a<\rho$ the component $\omega_a(u)$ of $(u-1)e_a^*$ in $X_0$ lies in $M\Lambda_c^\natural$, and $x_b(up)=x_b(p)+\sum_{a<\rho}\omega_a(u)\,h(e_a,pf_b)$ for $p\in G_Y(F)$, $b\le\rho$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The element $m$ fixes $\mathsf A\oplus\C e_\rho$ pointwise and acts trivially on $\mathsf A^\perp/\mathsf A$, so $(m-1)\mathsf X\subset\mathsf A$. For $b\le\rho$ we have $\langle e_b,me_a^*\rangle=\langle m^{-1}e_b,e_a^*\rangle=\langle e_b,e_a^*\rangle$, so $(m-1)e_a^*\in\mathsf A\oplus\mathsf X$ by \eqref{f3:eq:frame-perp}. The coefficient of $e_a^*$ in $v$ is $\langle e_a,v\rangle$, which gives the formula. The second statement holds because $m^{-1}$ fixes the frame.
(ii) Let $G=(\eta_a^*\eta_b)$ and regard $\eta_a$ as a vector of $\mathsf X$. Put $\mathsf n(\eta)=1+\mathsf Q$ with
\[
 \mathsf Qv=\sum_ae_a\langle\eta_a,v\rangle-\sum_a\eta_a\langle e_a,v\rangle-\tfrac12\sum_{a,b}e_aG_{ab}\langle e_b,v\rangle .
\]
The computation in the proof of Lemma~\ref{f3:lem:integral-moves}, with $M=1$ and $S=-G/2$, shows that $\mathsf n(\eta)$ is unitary and $\mathsf Q^3=0$. The map $\mathsf Q$ vanishes on $\mathsf A\oplus\C e_\rho$, maps $\mathsf X$ into $\mathsf A$ and $J_1\mathsf A$ into $\mathsf A\oplus\mathsf X$, so $\mathsf n(\eta)\in N_1$, and its component in $\mathsf X$ is as stated.
(iii) The group $N_1$ is the kernel of the action of $U_1$ on the frame, and it is a connected nilpotent Lie group.
(iv) The proof of (i) applies to the rational form and shows that the component of $(u-1)v$ in $X_0$ is $\sum_a\omega_a(u)h(e_a,v)$. Since $h_c^{-1}u_fh_c\in K_f$, we have $(u-1)\Lambda_c\subset M\Lambda_c$, so $(u-1)\phi_a^*\in M\Lambda_c=M(A_R\oplus\Lambda^{\rm mid}\oplus A_R^*)$. Its component in $X_0\otimes\mathbb A_{E,f}$ is $u_{\rm gr}\omega_a(u)$ and lies in $M(\Lambda^{\rm mid}\cap X_0)=M\Lambda_c^0$.
\end{proof}

\begin{lemma}[Domains adapted to the frame fixers]\label{f3:lem:fixer-domains}
Under the conditions of Lemma~\ref{f3:lem:reduced-cutoff} its domains can be chosen as $\mathfrak F_c=\mathfrak N_c\cap\mathfrak F_c^0$, where
\begin{enumerate}[label=(\roman*)]
\item $\mathfrak N_c$ is a Borel set with $\mathscr N\mathfrak N_c=\mathfrak N_c$, on which $\|y_\tau^{-1}e_a\|\le b^2\ell_1(y_\tau)$ for all $\tau$ and $a\le\rho$, and for every $y\in G_\infty$ exactly one coset $uU_c^0\in U_c/U_c^0$ satisfies $u_\infty y\in\mathfrak N_c$;
\item $\mathfrak F_c^0$ is a Borel set that meets every orbit of $U_c^0$ in exactly one point.
\end{enumerate}
Then $\sum_{u\in U_c^0}\beta_c(u_\infty y)=\one_{\mathfrak N_c}(y)$ for the cutoff $\beta_c=\one_{\mathfrak F_c}$.
\end{lemma}
\begin{proof}
Let $\mathfrak S$ be the set of all $y$ that satisfy the inequalities in (i). It is invariant under $\mathscr N$, because the elements of $\mathscr N$ fix the frame and $\ell_1$ is invariant under $R_1$, and the proof of Lemma~\ref{f3:lem:reduced-cutoff} shows $U_c\mathfrak S=G_\infty$. Since $\mathscr N$ is normal in $U_\infty$, the group $U_c$ acts on $\mathscr N\backslash G_\infty$ by $u\cdot \mathscr N y=\mathscr N u_\infty y$, and the action factors through $U_c/U_c^0$, which is a discrete subgroup of $U_\infty/\mathscr N$ by the description of $\mathsf T(U_c)$ in that proof. The group $U_\infty/\mathscr N$ acts freely and properly on $\mathscr N\backslash G_\infty$. Hence $U_c/U_c^0$ has a Borel fundamental domain in $\mathscr N\backslash G_\infty$, and the enumeration argument of Lemma~\ref{f3:lem:reduced-cutoff} moves it into the image of $\mathfrak S$. Let $\mathfrak N_c$ be its preimage in $G_\infty$, and let $\mathfrak F_c^0$ be a Borel fundamental domain of the discrete group $U_c^0$ in $G_\infty$. For $y\in G_\infty$ let $uU_c^0$ be the coset in (i). Exactly one $u_0\in U_c^0$ has $u_{0,\infty}u_\infty y\in\mathfrak F_c^0$, and this point lies in $\mathfrak N_c$. Thus $\mathfrak N_c\cap\mathfrak F_c^0$ meets every orbit of $U_c$ once and lies in $\mathfrak S$. The last statement holds because $\mathfrak N_c$ is invariant under $U_c^0$.
\end{proof}
Lemma~\ref{f3:lem:reduced-cutoff}, Theorem~\ref{f3:thm:packing} and all later statements hold for every choice of the domains with the two properties of Lemma~\ref{f3:lem:reduced-cutoff}. From now on we choose them as in Lemma~\ref{f3:lem:fixer-domains}. By Lemma~\ref{f3:lem:cutoff-independence} the stable pieces and the stable cut pieces do not depend on this choice.

\paragraph{The column lattice and the colours.}
Let $1\le i\le\rho$ and $\mathcal V_i=\prod_{\tau\in\Phi}M_{i\times k}(\C)$ with the product of the Lebesgue measures. For $q=(q_a)_{a<i}\in X_0^i$ let $\lambda(q)\in\mathcal V_i$ be the point whose component at $\tau$ has the rows $\tau(q_a)^*$, $a<i$, where $\tau(q_a)\in\C^k$ is the coordinate vector of the image of $q_a$ in $X_0\otimes_{E,\tau}\C=\mathsf X$.

\begin{lemma}[The column lattice]\label{f3:lem:column-lattice}
The set $\mathcal L_{c,i}=\lambda((\Lambda_c^\natural)^i)$ is a lattice of full rank in $\mathcal V_i$, the map $\lambda$ is injective, and the covolume of $\mathcal L_{c,i}$ is at least $2^{-fik}$.
\end{lemma}
\begin{proof}
The space $X_0\otimes_\Q\mathbb R$ is the product of the spaces $X_0\otimes_{E,\tau}\C$, $\tau\in\Phi$, so the lattice $\Lambda_c^\natural$ of rank $2fk$ over $\Z$ embeds as a lattice of full rank in $\prod_\tau\C^k$, and $\mathcal L_{c,i}$ is the image of its $i$-th power under a real linear isometry. For $q,q'\in\Lambda_c^\natural$ the Euclidean inner product of their images is
\[
 \sum_{\tau\in\Phi}\operatorname{Re}\tau(h(q,q'))=\tfrac12\operatorname{Tr}_{E/\Q}h(q,q')\in\tfrac12\Z ,
\]
because $h(q,q')=h(u_{\rm gr}q,u_{\rm gr}q')\in\mathcal O_E$ for the integral lattice $\Lambda_c$. Twice the Gram matrix of a $\Z$-basis of $\mathcal L_{c,i}$ is therefore a positive definite integral matrix of order $2fik$, its determinant is at least one, and the covolume, which is the square root of the Gram determinant, is at least $2^{-fik}$.
\end{proof}

\begin{lemma}[Colours]\label{f3:lem:colours}
Let $\gamma\in\mathcal G(c,s,c')$ have cell rank $j\ge1$, put $i=\min(\rho,j)$, and let $P_{<i}$ be the matrix of the first $i$ rows of $P_\gamma$. The term $\mathcal O=U_c^0\gamma U_{c'}^0$ is the union of at most $i_\gamma^k$ subsets, called colours, with the following property. For two elements $p,p_0$ of one colour there is a unique $q\in(\Lambda_c^\natural)^i$ with
\begin{equation}\label{f3:eq:colour}
 x_b(p)=x_b(p_0)+M\sum_{a<i}q_a\,(P_\gamma)_{ab}\qquad(b\le\rho).
\end{equation}
Moreover $Z_p=Z_\gamma$ for all $p\in\mathcal O$, and the index $i_\gamma$ of \eqref{f3:eq:gauge} is the index of the $\mathcal O_E$-module spanned by the rows of $P_{<i}$ in the module spanned by the rows of $P_\gamma$.
\end{lemma}
\begin{proof}
Lemma~\ref{f3:lem:orbit-invariants}(ii) gives $Z_p=Z_\gamma$. Let $\mathcal R$ and $\mathcal R'$ be the $\mathcal O_E$-modules spanned by the rows of $P_\gamma$ and of $P_{<i}$ in $\mathcal O_E^{\,n}$. For $v=\sum_aa_a\phi_a\in A_R$ we have $\varphi_\gamma(v)=(\sum_aa_a\overline{(P_\gamma)_{ab}})_b$ up to the unit $u_{\rm gr}$, so $\varphi_\gamma(A_R)$ and the module in the definition of $i_\gamma$ are the completions of the complex conjugates of $\mathcal R$ and $\mathcal R'$, and $i_\gamma=[\mathcal R:\mathcal R']$. We show that the rows of $P_{<i}$ are linearly independent. For $j\ge\rho$ this holds because $\delta_\rho(\gamma)\ne0$ or $\delta_n(\gamma)\ne0$, and then $P_{<i}=P_\gamma$. Let $j<\rho$. By Theorem~\ref{f3:thm:cell-rank}(ii), for every $a$ with $j\le a\le\rho$ there are $x,y\in E^{a+1}$ with $\sum_{b\le a}x_bf_b=\gamma\sum_{b\le a}y_bf_b$ and $y_a=1$. Pairing with $f_{a'}$, $a'<\rho$, gives $\sum_b(P_\gamma)_{a'b}y_b=0$. These $n-j$ vectors $y$ are linearly independent, so $P_\gamma$ has rank at most $j$, and $\delta_j(\gamma)\ne0$ shows that its first $j$ rows are independent. Hence $\mathcal R'$ has finite index $i_\gamma$ in $\mathcal R$ in all cases, and $q\mapsto qP_{<i}$ is injective on $X_0^i$.

The module $\Lambda_c^\natural$ is projective of rank $k$, so $\Lambda_c^\natural\otimes\mathcal R'\subset\Lambda_c^\natural\otimes\mathcal R$ are lattices in $X_0^{\,n}$ and the index is $i_\gamma^k$, as one sees at each prime, where $\Lambda_c^\natural$ is free. The first is the set of all $(\sum_{a<i}q_a(P_\gamma)_{ab})_b$ with $q_a\in\Lambda_c^\natural$, and the second is the set of all $(\sum_{a<\rho}\omega_a(P_\gamma)_{ab})_b$ with $\omega_a\in\Lambda_c^\natural$. An element $p=u\gamma u'^{-1}$ of $\mathcal O$ has $pf_b=u\gamma f_b$, and Lemma~\ref{f3:lem:frame-fixers}(iv) shows that $M^{-1}(x_b(p)-x_b(\gamma))_b$ lies in $\Lambda_c^\natural\otimes\mathcal R$. Its class modulo $\Lambda_c^\natural\otimes\mathcal R'$ is the colour of $p$.
\end{proof}

\paragraph{Schur's test on a term.}
\begin{lemma}[Translation of a cutoff]\label{f3:lem:averaging}
Let $\mathsf N$ be a unimodular locally compact group with countable basis, $\Gamma$ a discrete subgroup, and $\beta,\Psi\ge0$ measurable functions on $\mathsf N$ with $\sum_{\eta\in\Gamma}\beta(\eta m)=1$ and $\Psi(\eta m)=\Psi(m)$ for $\eta\in\Gamma$, $m\in\mathsf N$. Then $\int_{\mathsf N}\beta(m)\Psi(mt)\,dm=\int_{\mathsf N}\beta(m)\Psi(m)\,dm$ for every $t\in\mathsf N$.
\end{lemma}
\begin{proof}
Let $\beta'(m)=\beta(mt^{-1})$. Then $\sum_\eta\beta'(\eta m)=1$, and the left side is $\int\beta'\Psi$. Insert $\sum_\eta\beta(\eta m)=1$ and substitute $m\mapsto\eta^{-1}m$ in the summand of $\eta$:
\[
 \int\beta'\Psi=\sum_\eta\int\beta'(m)\beta(\eta m)\Psi(m)\,dm=\sum_\eta\int\beta'(\eta^{-1}m)\beta(m)\Psi(m)\,dm=\int\beta\Psi .\qedhere
\]
\end{proof}

For $p\in G_Y(F)$ and $y\in G_\infty$ put $r_p(y)=\prod_{\tau\in\Phi}r_{p_\tau}(y_\tau)$ with $p_\tau=d_\tau^{-1}\tau(p)d_\tau$. The numbers $c_{\tau a}=N^{-1/2}t_\tau^{\rho-a}$ satisfy $d_\tau e_a=c_{\tau a}f_a$, and $d_\tau$ maps $\mathsf X$ isometrically to $X_0\otimes_{E,\tau}\C$. Hence, for $a,b\le\rho$,
\begin{equation}\label{f3:eq:real-coordinates}
 \langle e_a,p_\tau e_b\rangle=\overline{c_{\tau a}}\,c_{\tau b}\,\tau\bigl(h(f_a,pf_b)\bigr),\qquad(p_\tau e_b)_{\mathsf X}=c_{\tau b}\,\tau(x_b(p)) .
\end{equation}

\begin{theorem}[Schur's test on a term]\label{f3:thm:schur-term}
Use the data of Theorem~\ref{hyp:bessel-period-coordinates}, the size conditions \eqref{f3:eq:size-conditions} and the domains of Lemma~\ref{f3:lem:fixer-domains}. Let $\mathcal O=U_c^0\gamma U_{c'}^0$ be a term of agreeing elements of the block $(c,s,c')$ of cell rank $j\ge1$, put $i=\min(\rho,j)$, and for $p\in\mathcal O$ let
\[
 A(p)=\int_{G_\infty}\beta_c(y)\beta_{c'}(p_\infty^{-1}y)\,\|W^\flat(y)\|\,\|W^\flat(p_\infty^{-1}y)\|\,dy .
\]
Then
\[
 \sum_{p\in\mathcal O}A(p)\le\nu\,|I_X|\,\tau_*\left(\frac{b^{13}}{M^2}\right)^{ikf}\left(\frac{i_\gamma i_{\gamma^{-1}}}{\mu_\gamma}\right)^{k/2}.
\]
\end{theorem}
\begin{proof}
Let $\epsilon=\epsilon_j$, $S=\{0,\ldots,i-1,\rho\}$, $R=b^{6n+4}$ and $e=k+i$. Let $\chi_0$ be the indicator function of the set where $\zeta\ne0$. On this set $\ell_1(y_\tau)<b^{6n+2}$ for all $\tau$, so
\begin{equation}\label{f3:eq:boxed}
 \|y_\tau^{-1}e_a\|\le R\qquad(a\le\rho,\ \tau\in\Phi)\qquad\text{if }y\in\mathfrak N_c\cup\mathfrak N_{c'}\text{ and }\chi_0(y)=1 .
\end{equation}
The functions $\chi_0$, $\|W\|$, $\|W^\flat\|$, $\one_{\mathfrak N_c}$ and $y\mapsto v(y)=\prod_\tau v(y_\tau)$ are invariant under left translation by $\mathscr N$.

\emph{Step 1, the two weighted integrals.} For $p\in\mathcal O$ put
\[
 J_p=\int\beta_c(y)\beta_{c'}(p_\infty^{-1}y)\chi_0(y)\chi_0(p_\infty^{-1}y)\|W^\flat(y)\|^2r_p(y)^{-e}\,dy ,
\]
and let $J'_p$ be the same integral with $\|W^\flat(p_\infty^{-1}y)\|^2r_p(y)^{e}$ in place of $\|W^\flat(y)\|^2r_p(y)^{-e}$. The integrand of $A(p)$ vanishes unless $\chi_0(y)\chi_0(p_\infty^{-1}y)=1$, so the Cauchy--Schwarz inequality gives $A(p)^2\le J_pJ'_p$ and
\[
 \sum_{p\in\mathcal O}A(p)\le\Bigl(\sum_{p\in\mathcal O}J_p\Bigr)^{1/2}\Bigl(\sum_{p\in\mathcal O}J'_p\Bigr)^{1/2}.
\]
The substitution $y=p_\infty y'$ and Lemma~\ref{f3:lem:volume}(iii) show that $J'_p$ is the integral $J_{p^{-1}}$ of the term $\mathcal O^{-1}=U_{c'}^0\gamma^{-1}U_c^0$ of the block $(c',s^{-1},c)$. The matrix $Z_{\gamma^{-1}}$ is the conjugate transpose of $Z_\gamma$. The element $\gamma^{-1}$ therefore has the cell rank $j$ and $\mu_{\gamma^{-1}}=\mu_\gamma$, and the index of Lemma~\ref{f3:lem:colours} for $\gamma^{-1}$ is the number $i_{\gamma^{-1}}$ of \eqref{f3:eq:gauge}. It suffices to prove
\begin{equation}\label{f3:eq:schur-half}
 \sum_{p\in\mathcal O}J_p\le\nu\,|I_X|\,\tau_*\left(\frac{b^{13}}{M^2}\right)^{ikf}\frac{i_\gamma^k}{\mu_\gamma^{k/2}}
\end{equation}
for every term of cell rank $j$, and to apply it to $\mathcal O$ and $\mathcal O^{-1}$.

\emph{Step 2, the sum over the term.} Put $\omega'=\one_{\mathfrak N_{c'}}\chi_0$ and
\[
 \Phi_{\mathcal O}(y)=\sum_{p\in\mathcal O}\beta_{c'}(p_\infty^{-1}y)\chi_0(p_\infty^{-1}y)r_p(y)^{-e},\qquad\sum_{p\in\mathcal O}J_p=\int\beta_c(y)\chi_0(y)\|W^\flat(y)\|^2\Phi_{\mathcal O}(y)\,dy .
\]
We call $(pf_b)_{b\le\rho}$ the frame of $p$. If $p,p'\in\mathcal O$ have the same frame, the first step of the proof of Theorem~\ref{f3:thm:packing} shows $p'=pm$ with $m\in U_{c'}$ and $\mathsf T(m)=1$, that is, $m\in U_{c'}^0$. Conversely $pm$ has the frame of $p$ for $m\in U_{c'}^0$. Lemma~\ref{f3:lem:volume}(iii) gives $r_{pm}=r_p$, and Lemma~\ref{f3:lem:fixer-domains} gives $\sum_{m\in U_{c'}^0}\beta_{c'}(m_\infty^{-1}y')=\one_{\mathfrak N_{c'}}(y')$. Therefore
\begin{equation}\label{f3:eq:frame-sum}
 \Phi_{\mathcal O}(y)=\sum_{p}\omega'(p_\infty^{-1}y)\,r_p(y)^{-e},
\end{equation}
where $p$ ranges over a set of representatives of the frames of $\mathcal O$. For $u\in U_c^0$ the map $p\mapsto u^{-1}p$ permutes $\mathcal O$ and $r_p(u_\infty y)=r_{u^{-1}p}(y)$, so $\Phi_{\mathcal O}(u_\infty y)=\Phi_{\mathcal O}(y)$. More generally, for $t\in \mathscr N$,
\begin{equation}\label{f3:eq:shifted-sum}
 \Phi_{\mathcal O}(ty)=\sum_p\omega'\bigl((t^{-1}p_\infty)^{-1}y\bigr)\,r_{t^{-1}p_\infty}(y)^{-e},
\end{equation}
with the product of the local ratios of the real element $t^{-1}p_\infty$.

\emph{Step 3, the kernel at one point.} Fix $y\in\mathfrak N_c$ with $\chi_0(y)=1$ and $t_0\in \mathscr N$. For $x\in\mathcal V_i$ let $s(x)\in \mathscr N$ be the element whose inverse has the component $\mathsf n(\eta_\tau)$ at $\tau$, where $\eta_{\tau,a}$ is minus the $a$-th column of $(T_\tau x_\tau)^*$ for $a<i$ and zero for $a\ge i$, with
\[
 T_\tau=\operatorname{diag}\bigl(M/c_{\tau a}\bigr)_{a<i}.
\]
We bound the integral of $x\mapsto\Phi_{\mathcal O}(t_0s(x)y)$ over a fundamental domain of $\mathcal L_{c,i}$. Fix a colour of Lemma~\ref{f3:lem:colours} and an element $p_0$ of it. Let $p$ be an element of this colour, $q$ the element of \eqref{f3:eq:colour}, and put $g_0=(t_0^{-1}p_{0,\infty})_\tau$, $g=((t_0s(x))^{-1}p_\infty)_\tau$ and $Z^{(\tau)}=\mathsf F^*J_1g_0\mathsf F$. By \eqref{f3:eq:real-coordinates} and $Z_p=Z_\gamma$ the entries of $Z^{(\tau)}$ are $\overline{c_{\tau a}}c_{\tau b}\tau((Z_\gamma)_{ab})$, and Lemma~\ref{f3:lem:frame-fixers}(i) gives $\mathsf F^*J_1g\mathsf F=Z^{(\tau)}$. The first $i$ rows of $Z^{(\tau)}_S$ are $\operatorname{diag}(\overline{c_{\tau a}})_{a<i}\,\tau((P_\gamma)_{ab})_{a<i,b\in S}\operatorname{diag}(c_{\tau b})_{b\in S}$. With \eqref{f3:eq:colour}, \eqref{f3:eq:real-coordinates} and Lemma~\ref{f3:lem:frame-fixers}(i), (ii) we obtain
\[
 (g\mathsf F_S)_{\mathsf X}=(g_0\mathsf F_S)_{\mathsf X}+Q_\tau^*\,(Z^{(\tau)}_S)_{<i},\qquad Q_\tau=T_\tau\bigl(\lambda(q)_\tau+x_\tau\bigr).
\]
Indeed the element $t_0^{-1}$ adds to the coordinates in $\mathsf X$ of the two frames the same combination of the rows of $Z^{(\tau)}$, the difference of $(p_\tau\mathsf F_S)_{\mathsf X}$ and $(p_{0,\tau}\mathsf F_S)_{\mathsf X}$ is the matrix with the columns $M\tau(q_a)/\overline{c_{\tau a}}$ times $(Z^{(\tau)}_S)_{<i}$, and $s(x)^{-1}$ adds $(T_\tau x_\tau)^*(Z^{(\tau)}_S)_{<i}$.

We verify the hypotheses of Proposition~\ref{f3:prop:local-majorant} for $Z^{(\tau)}$, $g_0$, $g$, the point $y_\tau$ and the radius $R$. The bound $\|y_\tau^{-1}e_a\|\le R$ is \eqref{f3:eq:boxed}. The determinant of $Z^{(\tau)}_S$ is
\begin{equation}\label{f3:eq:delta-tau}
 \delta_\tau=\prod_{a\in S}|c_{\tau a}|^2\,\tau(\delta_*(\gamma)),\qquad|\delta_\tau|=w_\tau^2N^{-(i+1)}|\tau(\delta_*(\gamma))|,\quad w_\tau=|t_\tau|^{\sum_{a<i}(\rho-a)},
\end{equation}
where $\delta_*(\gamma)$ is the minor of $Z_\gamma$ on $S$, which is not zero by Lemma~\ref{f3:lem:bordered-minor}. If $j=n$, then $\epsilon=1$ and $i=\rho$. If $j\le\rho$, then $\epsilon=0$, $i=j$, the elements of $\mathcal O$ agree, and Theorem~\ref{f3:thm:cell-rank}(ii) gives for every $a$ with $j\le a\le\rho$ vectors $\sum_{b\le a}x_bf_b=p\sum_{b\le a}y_bf_b$ with $y_a=1$ and $x_a=\zeta$, $\zeta\bar\zeta=1$. Applying $d_\tau^{-1}\tau(\cdot)$ and dividing by $c_{\tau a}^{-1}$ gives the vectors $w_a$ of the proposition for $p_\tau$ with $\zeta_a=\tau(\zeta)$, and the elements of $N_1$ preserve the sets $\zeta_ae_a+\operatorname{span}\{e_b:b<a\}$. Thus $g_0,g\in\mathcal G_{Z^{(\tau)}}$. The proposition gives functions $\varphi_\tau$, which depend on $y$, $t_0$ and $p_0$ alone, with
\[
 r_{(t_0s(x))^{-1}p_\infty}(y)^{-e}\le\prod_{\tau\in\Phi}\varphi_\tau\bigl(T_\tau(\lambda(q)_\tau+x_\tau)\bigr).
\]
\emph{Step 4, packing at a fixed $q$.} Let $\tilde y=t_0s(x)y$. We bound the number of frames in the fixed colour with a given $q$ and $\omega'(p_\infty^{-1}\tilde y)\ne0$. Each such frame has a representative $p\in\mathcal O$ with $p_\infty^{-1}\tilde y\in\mathfrak F_{c'}$, and $\ell_1((p_\infty^{-1}\tilde y)_\tau)<b^{6n+2}$. These are terms over $\tilde y$ in the sense of the proof of Theorem~\ref{f3:thm:packing} with $\mathsf L=b^2$. By that proof their points $\mathsf w(p)=(\tilde y_\tau^{-1}p_\tau e_a)_{\tau,a}$ lie in the ball of radius $R_1=b^{6n+4}$, distinct frames have distance at least $\epsilon_*=(b^{50n}R_1)^{-1}$, and $\mathsf w(p)$ determines the frame. By \eqref{f3:eq:colour} and $Z_p=Z_\gamma$ the frames of two elements with the same $q$ differ by vectors of $A$, so these points lie in an affine real subspace of dimension at most $2fn\rho$. The balls of radius $\epsilon_*/2$ in this subspace around the points are disjoint and lie in a ball of radius $2R_1+\epsilon_*/2$. The number of the frames is therefore at most
\[
 (1+4R_1/\epsilon_*)^{2fn\rho}\le\bigl(b^{62n+10}\bigr)^{2fn^2}\le b^{130n^3f}.
\]
\emph{Step 5, integration over the column lattice.} By \eqref{f3:eq:shifted-sum}, Steps 3 and 4 and the injectivity of $\lambda$,
\[
 \Phi_{\mathcal O}(t_0s(x)y)\le b^{130n^3f}\sum_{\text{colours}}\ \sum_{l\in\mathcal L_{c,i}}\ \prod_{\tau}\varphi_\tau\bigl(T_\tau(l_\tau+x_\tau)\bigr).
\]
Let $\mathcal D$ be a measurable fundamental domain of $\mathcal L_{c,i}$ in $\mathcal V_i$. Integration over $\mathcal D$ unfolds the sum over $l$, the substitution $x_\tau\mapsto T_\tau x_\tau$ has the Jacobian $|\det T_\tau|^{2k}$, and there are at most $i_\gamma^k$ colours. With Lemma~\ref{f3:lem:column-lattice} we get
\begin{equation}\label{f3:eq:kernel-mean}
 \frac1{\operatorname{vol}\mathcal D}\int_{\mathcal D}\Phi_{\mathcal O}(t_0s(x)y)\,dx\le b^{130n^3f}\,i_\gamma^k\,2^{fik}\prod_{\tau\in\Phi}K_\tau,\qquad
 K_\tau=\frac{(2R^2)^{i(i+1)}(2^{i+1}R^{2\epsilon})^k}{|\det T_\tau|^{2k}\,|\delta_\tau|^{k+i}} .
\end{equation}
We have $|\det T_\tau|=(M\sqrt N)^i/w_\tau$. With \eqref{f3:eq:delta-tau} the powers of $w_\tau$ in $K_\tau$ combine to $w_\tau^{-2i}\le1$, and the powers of $\mathscr N$ to $N^{i(i+1)+k}$, so
\[
 K_\tau\le\left(\frac{(2R^2N)^{i+1}}{|\tau(\delta_*(\gamma))|}\right)^{i}\left(\frac{2^{i+1}R^{2\epsilon}N}{M^{2i}|\tau(\delta_*(\gamma))|}\right)^{k}.
\]
Lemma~\ref{f3:lem:bordered-minor} gives $\prod_\tau|\tau(\delta_*(\gamma))|=N^f\mu_\gamma^{1/2}\ge1$. Since $2R^2N\le b^{62n+9}$ and $i(i+1)\le n^2$,
\[
 2^{fik}\prod_\tau K_\tau\le b^{71n^3f}\left(\frac{2^{2i+1}R^{2\epsilon}}{M^{2i}}\right)^{kf}\mu_\gamma^{-k/2}\le b^{71n^3f}\left(\frac{b^{13}}{M^2}\right)^{ikf}\mu_\gamma^{-k/2}.
\]
The last step is $2^{2i+1}\le b^{13i}$ for $\epsilon=0$, and for $\epsilon=1$, $i=n-1$ it is $2^{2n-1}b^{12n+8}\le b^{13n-13}$, which holds by \eqref{f3:eq:size-conditions}.

\emph{Step 6, the averaging.} Let $y\in\mathfrak N_c$ with $\chi_0(y)=1$. The function $\beta_y(m)=\one_{\mathfrak F_c^0}(my)$ on $\mathscr N$ satisfies $\sum_{u\in U_c^0}\beta_y(u_\infty m)=1$, and $\Psi_y(m)=\Phi_{\mathcal O}(my)$ is invariant under $U_c^0$ by Step 2. Lemma~\ref{f3:lem:averaging} with $t=s(x)$, the mean over $x\in\mathcal D$, Tonelli's theorem and \eqref{f3:eq:kernel-mean} with $t_0=m$ give
\[
 \int_{\mathscr N}\beta_y(m)\Phi_{\mathcal O}(my)\,dm=\frac1{\operatorname{vol}\mathcal D}\int_{\mathscr N}\beta_y(m)\int_{\mathcal D}\Phi_{\mathcal O}(m\,s(x)y)\,dx\,dm\le C_{\mathcal O}\int_{\mathscr N}\beta_y(m)\,dm ,
\]
where $C_{\mathcal O}=b^{201n^3f}(b^{13}/M^2)^{ikf}i_\gamma^k\mu_\gamma^{-k/2}$. The function $\mathsf G=\one_{\mathfrak N_c}\chi_0\|W^\flat\|^2$ is invariant under $\mathscr N$ and $\beta_c=\one_{\mathfrak N_c}\one_{\mathfrak F_c^0}$. We integrate over $G_\infty$ in the form $\int_{\mathscr N\backslash G_\infty}\int_{\mathscr N}$, which is possible because $\mathscr N$ and $G_\infty$ are unimodular:
\[
 \sum_{p\in\mathcal O}J_p=\int_{\mathscr N\backslash G_\infty}\mathsf G(y)\int_{\mathscr N}\beta_y(m)\Phi_{\mathcal O}(my)\,dm\,d\dot y\le C_{\mathcal O}\int_{G_\infty}\beta_c(y)\|W^\flat(y)\|^2\,dy\le C_{\mathcal O}\,\nu\,|I_X| .
\]
The last inequality uses $0\le\zeta\le1$, the invariance of $\|W\|$ under $U_\infty$, \eqref{f3:eq:fiber-integral} and the orthonormality of the coordinates of $W$ on $U_\infty\backslash G_\infty$. Finally $201n^3\le k/4$ by \eqref{f3:eq:size-conditions}, so $b^{201n^3f}\le\tau_*$, which proves \eqref{f3:eq:schur-half}.
\end{proof}

\begin{theorem}[Size of the cut amplitude of a term]\label{f3:thm:size-schur}
Assume the conditions of Theorem~\ref{f3:thm:schur-term}, $M\ge2b^{18}$, $I\le D_{\rm mom}$, and that $W$ has $|I_X|=d_\infty\le b^{2kf}$ coordinates. Let $\mathcal O=U_c^0\gamma U_{c'}^0$ be a term of cell rank $j\ge1$ and $F^\flat_{\mathcal O}(c,c')$ its cut amplitude.
\begin{enumerate}[label=(\roman*)]
\item If $j<n$, or if $j=n$ and $D_\gamma\le N^f\mu_\gamma$, then $\|F^\flat_{\mathcal O}(c,c')\|_{\rm HS}\le\nu\,t_\gamma$.
\item If $j=n$ and $D_\gamma>N^f\mu_\gamma$, then $\|F^\flat_{\mathcal O}(c,c')\|_{\rm HS}\le\nu\,t_\gamma\,(D_\gamma/(N^f\mu_\gamma))^{k/2}\le\nu\,t_\gamma N^{kf/2}$.
\end{enumerate}
Consequently, if $T\subset\mathcal G(c,s,c')$ is a stable set of agreeing elements without elements of cell rank zero and $D_\gamma\le N^f\mu_\gamma$ for all its elements of the top cell, then $\|F_T^\flat(c,c')\|_{\rm HS}\le\nu\sum_\gamma t_\gamma$, where $\gamma$ ranges over the near terms in $T$.
\end{theorem}
\begin{proof}
The Hilbert--Schmidt norm of $W^\flat(y)\otimes W^\flat(y')^*$ is $\|W^\flat(y)\|\,\|W^\flat(y')\|$, so $\|F^\flat_{\mathcal O}(c,c')\|_{\rm HS}\le\sum_{p\in\mathcal O}A(p)$. Put $i=\min(\rho,j)$ and $G'=N^f\mu_\gamma/(i_\gamma i_{\gamma^{-1}})$, and let $t'$ be the number \eqref{f3:eq:size-weights} with $G'$ in place of $G_\gamma$. Then
\[
 t'=\tau_*^2\sqrt{D_j/n_p}\;M^{-ikf}N^{-kf/2}\left(\frac{i_\gamma i_{\gamma^{-1}}}{\mu_\gamma}\right)^{k/2}.
\]
By Theorem~\ref{f3:thm:schur-term} the inequality $\sum_pA(p)\le\nu t'$ follows from $|I_X|^2(b^{13}/M)^{2ikf}N^{kf}n_p\le\tau_*^2D_j$. The identity \eqref{f3:eq:np-identity} below gives $N^{kf}n_p=I/|I_X|$, and $M\ge2b^{18}$ gives $(b^{13}/M)^{2ikf}\le b^{-10ikf}=\tau_*^{-40i}$. With $|I_X|\le\tau_*^8$ and $i\ge1$ the left side is at most $\tau_*^{-32}I$, which is at most $D_j$ in both cases $D_j=I/\tau_*^{16}$ and $D_n=D_{\rm mom}\ge I$. If $j<n$, then $D_\gamma=0$ and $G_\gamma=G'$. If $j=n$, then $i_\gamma=i_{\gamma^{-1}}=1$, and $G_\gamma=G'$ exactly when $D_\gamma\le N^f\mu_\gamma$. This proves (i). In (ii) we have $G_\gamma=D_\gamma$ and $t'=t_\gamma(D_\gamma/(N^f\mu_\gamma))^{k/2}$, and $D_\gamma\le|\operatorname{Nm}_{E/\Q}\delta_n(\gamma)|=N^{2f}\mu_\gamma$ by Lemma~\ref{f3:lem:discriminant}(iii).

The cell rank, $\mu_\gamma$, $D_\gamma$ and the indices are functions of the term. The stable cut piece of $T$ is the sum of the cut amplitudes of the near terms in $T$, each of which has a cell rank $j\ge1$ and satisfies the condition of (i).
\end{proof}

\begin{corollary}[An enlarged range in the top cell]\label{rsix:cor:open-amplitude-range}
Under the hypotheses of Theorem~\ref{f3:thm:size-schur}, put
\[
 C_{\rm top}=\left(\frac{\tau_*^2D_{\rm mom}}{d_\infty I}\right)^{1/k}
                 \left(\frac{M}{b^{13}}\right)^{2\rho f}.
\]
If a term of the top cell satisfies $D_\gamma\le C_{\rm top}N^f\mu_\gamma$, then $\|F^\flat_{\mathcal O}(c,c')\|_{\rm HS}\le\nu t_\gamma$. In particular this holds when
\[
 \frac{D_\gamma}{N^f\mu_\gamma}\le b^{(10\rho-2)f}.
\]
\end{corollary}
\begin{proof}
For the top cell $i=\rho$, $i_\gamma=i_{\gamma^{-1}}=1$ and $D_j=D_{\rm mom}$. The estimate of Theorem~\ref{f3:thm:schur-term}, divided by the required bound, gives
\begin{align*}
 \frac{\|F^\flat_{\mathcal O}(c,c')\|_{\rm HS}}{\nu t_\gamma}
 &\le \frac{d_\infty}{\tau_*}\sqrt{\frac{n_p}{D_{\rm mom}}}
       \left(\frac{b^{13}}M\right)^{\rho kf}
       \left(\frac{G_\gamma}{\mu_\gamma}\right)^{k/2}\\
 &=\frac{\sqrt{d_\infty}}{\tau_*}\sqrt{\frac I{D_{\rm mom}}}
       \left(\frac{b^{13}}M\right)^{\rho kf}
       \left(\max\left(1,\frac{D_\gamma}{N^f\mu_\gamma}\right)\right)^{k/2},
\end{align*}
where the second line uses \eqref{f3:eq:np-identity}. Since $d_\infty\le\tau_*^8$, $I\le D_{\rm mom}$ and $M\ge2b^{18}$, the prefactor before the last power is at most $b^{(3/4-5\rho)kf}<1$. It follows that $C_{\rm top}\ge b^{(10\rho-3/2)f}>1$ and that the first condition makes the ratio at most one. The simpler displayed condition gives a ratio at most $b^{-kf/4}$ whenever $D_\gamma>N^f\mu_\gamma$; the other case already follows from Theorem~\ref{f3:thm:size-schur}(i).
\end{proof}

\paragraph{The remaining terms of the top cell.}
Corollary~\ref{rsix:cor:open-amplitude-range} leaves the terms of the top cell with $D_\gamma>C_{\rm top}N^f\mu_\gamma$. On this range the preceding estimate alone does not yield $\nu t_\gamma$. The frame fixer integrates $i=\rho$ of the $n$ directions in which the volume ratio decays, and the remaining direction requires the integral over the orbit of the full unipotent group on one side. The following lemma shows that this orbit is free. In particular the stabilizers $\Gamma_\gamma^0$ of Lemma~\ref{f3:lem:term-amplitude} are trivial in the top cell, and $(u,u')\mapsto u\gamma u'^{-1}$ is a bijection from $U_c^0\times U_{c'}$ to $U_c^0\gamma U_{c'}$.

\begin{lemma}[Freeness in the top cell]\label{f3:lem:open-free}
Let $\gamma\in G_Y(F)$ with $g_\gamma\ne0$. Let $u\in U(F)$ fix the frame $f_0,\ldots,f_\rho$ and let $u'\in U(F)$ satisfy $u\gamma=\gamma u'$. Then $u=u'=1$.
\end{lemma}
\begin{proof}
Put $v_b=\gamma^{-1}f_b$ for $b\le\rho$. Then $u'v_b=\gamma^{-1}uf_b=v_b$. The matrix $Z'=(h(f_a,v_b))_{a,b\le\rho}$ is the conjugate transpose of $Z_\gamma$, and it is invertible by Theorem~\ref{f3:thm:cell-rank}(i). For $a\le\rho$ the vector $d_a=u'f_a-f_a$ lies in $A$, and $h(d_a,v_b)=h(u'f_a,u'v_b)-h(f_a,v_b)=0$ for all $b\le\rho$. Writing $d_a=\sum_{c<\rho}d_{ca}f_c$ we get $\sum_{c<\rho}\overline{d_{ca}}Z'_{cb}=0$ for all $b$, so $d_a=0$. Thus $u'$ fixes the frame. The proof of Lemma~\ref{f3:lem:frame-fixers}(i) applies to the rational form and shows that the component of $(u'-1)v_b$ in $X_0$ is $\sum_{a<\rho}\omega_aZ'_{ab}$, where $\omega_a$ is the component of $(u'-1)e_a^*$ in $X_0$. These components vanish for all $b\le\rho$ and the first $\rho$ rows of $Z'$ are linearly independent, so $\omega_a=0$ for all $a$. Then $(u'-1)e_a^*\in A$. For $x\in X_0$ the vector $u'x-x$ lies in $A$ and $h(u'x-x,e_a^*)=h(u'x,u'e_a^*)-h(x,e_a^*)=0$, so $u'$ fixes $X_0$. Hence $u'-1=\sum_{a,c<\rho}f_aS_{ac}\,h(f_c,\cdot)$ with a matrix $S$ over $E$. The component of $(u'-1)v_b$ in $A$ is $\sum_af_a\sum_cS_{ac}Z'_{cb}$, which vanishes for all $b$, and $S=0$ by the independence of the first $\rho$ rows of $Z'$. Hence $u'=1$ and $u=\gamma u'\gamma^{-1}=1$.
\end{proof}

The label set is $\bar R_0=R_B$ and the source stabilizers are trivial. Writing $d_\infty=|I_X|$ gives $d_X=|\mathcal C_X|d_\infty$, and hence
\begin{equation}\label{f3:eq:np-identity}
 n_p=|\bar R_0||\mathcal C_X|N^{-kf}=\frac{I}{N^{kf}d_\infty}.
\end{equation}
\endgroup

\begingroup
\subsubsection{The top cell: the unipotent orbit and the remaining range}\label{f3:sec:top-cell}
This subsection treats the terms of the top cell. It expresses the stable cut piece of a double coset of the top cell as one integral over $G_\infty$, proves the $L^2$ inequality for the Bessel vector that the formal degree gives, determines the range of the frame discriminant that Schur's test covers in terms of the parameters of Section~\ref{sec:level-primes}, and compares the weights $t_\gamma$ with the constants of Section~\ref{sec:open-pairing}. We keep the notation of Section~\ref{f3:sec:size} and write $n=n_B$.

\paragraph{Domains invariant under the full fixer of the frame.}
Let $H_\infty=\prod_{\tau\in\Phi}H_1$ and $R^0=NH_\infty$. The group $H_\infty$ normalizes $N$, and $R^0$ is the group of all elements of $\prod_\tau R_1$ that fix the frame vectors $e_0,\ldots,e_\rho$ at every $\tau$.

\begin{lemma}[Invariance under the full fixer]\label{f3:lem:full-fixer-domains}
The sets $\mathfrak N_c$ of Lemma~\ref{f3:lem:fixer-domains} can be chosen with $R^0\mathfrak N_c=\mathfrak N_c$.
\end{lemma}
\begin{proof}
For $u\in U_\infty$ and $h\in H_\infty$ the element $h^{-1}uhu^{-1}$ lies in $U_\infty$ and acts trivially on the frame, because $h$ fixes the frame. Hence $uhu^{-1}\in hN$, and $U_\infty$ normalizes $R^0$. Moreover $R^0\cap U_\infty=N$. The set $\mathfrak S$ of the proof of Lemma~\ref{f3:lem:fixer-domains} is invariant under $R^0$, since the elements of $R^0$ fix the frame and $\ell_1$ is invariant under $R_1$. The proof of that lemma applies with $R^0\backslash G_\infty$ in place of $N\backslash G_\infty$: the group $U_\infty/N$ acts freely and properly on $R^0\backslash G_\infty$, and the discrete group $U_c/U_c^0$ has a Borel fundamental domain there, which the enumeration argument moves into the image of $\mathfrak S$.
\end{proof}
From now on the sets $\mathfrak N_c$ are chosen in this way. The statements of Section~\ref{f3:sec:size} use the invariance under $N$ alone and remain valid.

\paragraph{The stable piece of a double coset of the top cell.}
By Proposition~\ref{prop:bessel-covariance} the matrix $M_u$ is the identity for $u\in U_c$, so that
\begin{equation}\label{f3:eq:level-invariance}
 W(u_\infty y)=W(y),\qquad W^\flat(u_\infty y)=W^\flat(y)\qquad(u\in U_c,\ y\in G_\infty),
\end{equation}
the second because $\zeta$ is invariant under $U_\infty$.

\begin{proposition}[The unipotent orbit in the top cell]\label{f3:prop:top-unfold}
Let $\gamma\in\mathcal G(c,s,c')$ with $g_\gamma\ne0$.
\begin{enumerate}[label=(\roman*)]
\item The map $(u,u')\mapsto u\gamma u'^{-1}$ is a bijection from $U_c^0\times U_{c'}$ to $\mathcal O^+=U_c^0\gamma U_{c'}$, and
\[
 \sum_{p\in\mathcal O^+}\int_{G_\infty}\beta_c(y)\beta_{c'}(p_\infty^{-1}y)W^\flat(y)\otimes W^\flat(p_\infty^{-1}y)^*\,dy
 =\int_{G_\infty}\one_{\mathfrak N_c}(y)\,W^\flat(y)\otimes W^\flat(\gamma_\infty^{-1}y)^*\,dy .
\]
\item Let $\Gamma_\gamma$ be the group of all $u\in U_c$ with $\gamma^{-1}u\gamma\in U_{c'}$, and let $\mathcal U\subset U_c$ be a set of representatives of the double cosets $U_c^0u\Gamma_\gamma$. The function $\omega_\gamma(y)=\sum_{u\in\mathcal U}\one_{\mathfrak N_c}(u_\infty y)$ takes the values $0$ and $1$, it is invariant under left translation by $R^0$, and the stable cut piece of $T=U_c\gamma U_{c'}$ is
\[
 F_T^\flat(c,c')=\int_{G_\infty}\omega_\gamma(y)\,W^\flat(y)\otimes W^\flat(\gamma_\infty^{-1}y)^*\,dy .
\]
\item If $\Gamma_\gamma\subset U_c^0$, then $\Gamma_\gamma=1$, $\omega_\gamma=1$, and
\[
 F_T^\flat(c,c')=\int_{G_\infty}W^\flat(y)\otimes W^\flat(\gamma_\infty^{-1}y)^*\,dy .
\]
\end{enumerate}
The same formulas hold for the stable pieces with $W$ in place of $W^\flat$.
\end{proposition}
\begin{proof}
All series converge absolutely by Lemma~\ref{f3:lem:absolute}, so the sums and integrals below may be interchanged.

(i) If $u\gamma u'^{-1}=u_1\gamma u_1'^{-1}$, then $u_1^{-1}u\in U_c^0$ fixes the frame and $(u_1^{-1}u)\gamma=\gamma(u_1'^{-1}u')$, so Lemma~\ref{f3:lem:open-free} gives $u=u_1$ and $u'=u_1'$. For $p=u\gamma u'^{-1}$ we have $p_\infty^{-1}y=u'_\infty y'$ with $y'=\gamma_\infty^{-1}u_\infty^{-1}y$. By \eqref{f3:eq:level-invariance} and the partition of unity of $U_{c'}$,
\[
 \sum_{u'\in U_{c'}}\beta_{c'}(u'_\infty y')W^\flat(u'_\infty y')=W^\flat(y') .
\]
The sum over $\mathcal O^+$ is therefore $\sum_{u\in U_c^0}\int\beta_c(y)W^\flat(y)\otimes W^\flat(\gamma_\infty^{-1}u_\infty^{-1}y)^*dy$. The substitution $y\mapsto u_\infty y$, \eqref{f3:eq:level-invariance} and Lemma~\ref{f3:lem:fixer-domains} give the right side.

(ii) The group $U_c^0$ is normal in $U_c$. For $u,u_1\in U_c$ the sets $U_c^0u\gamma U_{c'}$ and $U_c^0u_1\gamma U_{c'}$ coincide if and only if $u_1\in U_c^0u\Gamma_\gamma$, and they are disjoint otherwise. Hence $T$ is the disjoint union of the sets $U_c^0u\gamma U_{c'}$, $u\in\mathcal U$. The frame discriminant of $u\gamma$ is $g_\gamma$ by Lemma~\ref{f3:lem:orbit-invariants}, so (i) applies to $u\gamma$ and gives the contribution
\[
 \int\one_{\mathfrak N_c}(y)W^\flat(y)\otimes W^\flat(\gamma_\infty^{-1}u_\infty^{-1}y)^*dy=\int\one_{\mathfrak N_c}(u_\infty y)W^\flat(y)\otimes W^\flat(\gamma_\infty^{-1}y)^*dy .
\]
Summation over $\mathcal U$ gives the formula. Distinct elements of $\mathcal U$ lie in distinct cosets of $U_c^0$, and by Lemma~\ref{f3:lem:fixer-domains} exactly one coset $uU_c^0$ has $u_\infty y\in\mathfrak N_c$, so $\omega_\gamma\le1$. For $s\in R^0$ and $u\in U_c$ the element $u_\infty su_\infty^{-1}$ lies in $R^0$ by the proof of Lemma~\ref{f3:lem:full-fixer-domains}, so $\one_{\mathfrak N_c}(u_\infty sy)=\one_{\mathfrak N_c}(u_\infty y)$.

(iii) An element $u\in\Gamma_\gamma\cap U_c^0$ satisfies $u\gamma=\gamma u'$ with $u'\in U_{c'}$ and fixes the frame, so $u=1$ by Lemma~\ref{f3:lem:open-free}. Then $\mathcal U$ is a set of representatives of $U_c/U_c^0$ and $\omega_\gamma=1$ by Lemma~\ref{f3:lem:fixer-domains}.
\end{proof}

\paragraph{The $L^2$ inequality of the formal degree.}
Let $\pi_\tau$ be the prescribed discrete series representation of $G_1$ at $\tau$ and $v_\tau$ its selected unit vector, so that $c_\tau(g)=\langle v_\tau,\pi_\tau(g)v_\tau\rangle$ by \eqref{f3:eq:prescribed-coefficient} and Theorem~\ref{f3:thm:real-coefficient}(i), with a Hermitian product that is linear in the second variable. Put
\[
 \pi=\bigotimes_{\tau\in\Phi}\pi_\tau,\qquad v=\bigotimes_\tau v_\tau,\qquad c(g)=\prod_\tau c_\tau(g_\tau)=\langle v,\pi(g)v\rangle,\qquad\mathfrak d_\infty=\prod_\tau\mathfrak d_\tau .
\]
The representation $\pi$ of $G_\infty$ is irreducible and square integrable, $\mathfrak d_\infty$ is its formal degree for $dy$, and the orthogonality relations (D2) read
\begin{equation}\label{f3:eq:schur-orthogonality}
 \int_{G_\infty}\langle a,\pi(h)a'\rangle\,\overline{\langle a'',\pi(h)a'''\rangle}\,dh=\frac{\langle a,a''\rangle\,\langle a''',a'\rangle}{\mathfrak d_\infty}.
\end{equation}
The function $c$ is integrable by Theorem~\ref{f3:thm:real-coefficient}(ii). Let $e=\mathfrak d_\infty c$ and $\varepsilon(g)=e(g^{-1})=\mathfrak d_\infty\langle\pi(g)v,v\rangle$. For $\varphi\in L^1(G_\infty)$ put $\varphi^*(g)=\overline{\varphi(g^{-1})}$ and $\pi(\varphi)=\int\varphi(g)\pi(g)\,dg$.

\begin{lemma}[The corner of the idempotent]\label{f3:lem:corner}
For every $\varphi\in L^1(G_\infty)$ we have $\varepsilon*\varphi*\varepsilon=\bigl(\int_{G_\infty}\varphi(g)c(g)\,dg\bigr)\varepsilon$. For $\beta\in L^1(G_\infty)\cap L^2(G_\infty)$,
\[
 \int_{G_\infty}(\beta^**\beta)(g)\,c(g)\,dg=\|\pi(\beta)v\|^2\le\frac{\|\beta\|_2^2}{\mathfrak d_\infty}.
\]
\end{lemma}
\begin{proof}
By definition $(\varepsilon*\varphi)(x)=\mathfrak d_\infty\int\varphi(g)\langle\pi(x)\pi(g)^{-1}v,v\rangle\,dg$, and
\[
 (\varepsilon*\varphi*\varepsilon)(x)=\mathfrak d_\infty^2\int\varphi(g)\int\langle\pi(g)^{-1}v,\pi(h)\pi(x)^{-1}v\rangle\,\overline{\langle v,\pi(h)v\rangle}\,dh\,dg .
\]
The integrals converge absolutely because $\varphi$ and $c$ are integrable and the other coefficient is bounded. By \eqref{f3:eq:schur-orthogonality} the inner integral is $\mathfrak d_\infty^{-1}\langle\pi(g)^{-1}v,v\rangle\langle v,\pi(x)^{-1}v\rangle=\mathfrak d_\infty^{-1}c(g)\langle\pi(x)v,v\rangle$, which proves the first formula. Next, $(\beta^**\beta)(g)=\int\overline{\beta(hg^{-1})}\beta(h)\,dh$, and the substitution $g=k^{-1}h$ gives
\[
 \int(\beta^**\beta)(g)c(g)\,dg=\int\!\!\int\overline{\beta(k)}\beta(h)\langle\pi(k)v,\pi(h)v\rangle\,dk\,dh=\|\pi(\beta)v\|^2 .
\]
For a unit vector $a$, Cauchy--Schwarz and \eqref{f3:eq:schur-orthogonality} give
\[
 |\langle a,\pi(\beta)v\rangle|\le\|\beta\|_2\left(\int|\langle a,\pi(h)v\rangle|^2dh\right)^{1/2}=\|\beta\|_2\mathfrak d_\infty^{-1/2}.
\]
\end{proof}

\begin{proposition}[The $L^2$ inequality for the Bessel vector]\label{f3:prop:schur-inequality}
Assume (D1), (D2), (D3), and let $W$ be the Bessel vector of Theorem~\ref{hyp:bessel-period-coordinates}. For $\beta\in L^1(G_\infty)\cap L^2(G_\infty)$ the function $B_\beta(g)=\int_{G_\infty}\beta(y)W(gy)\,dy$ satisfies $B_\beta(ug)=\prod_\tau\psi_1(u_\tau)B_\beta(g)$ for $u\in U_\infty$ and
\[
 \int_{U_\infty\backslash G_\infty}\|B_\beta(g)\|^2\,d\dot g=|I_X|\,\|\pi(\beta)v\|^2\le\frac{|I_X|}{\mathfrak d_\infty}\int_{G_\infty}|\beta(y)|^2\,dy .
\]
\end{proposition}
\begin{proof}
Let $\mathcal H$ be the Hilbert space of the measurable functions $f$ on $G_\infty$ with $f(uy)=\prod_\tau\psi_1(u_\tau)f(y)$ for $u\in U_\infty$ and $\int_{U_\infty\backslash G_\infty}|f|^2d\dot y<\infty$. Right translation $(\mathsf R(g)f)(x)=f(xg)$ is a unitary representation of $G_\infty$ on $\mathcal H$, and $\mathsf R(\varphi)f(x)=\int\varphi(g)f(xg)\,dg$ for $\varphi\in L^1(G_\infty)$ satisfies $\mathsf R(\varphi)\mathsf R(\varphi')=\mathsf R(\varphi*\varphi')$ and $\mathsf R(\varphi)^*=\mathsf R(\varphi^*)$ for the convolution of Theorem~\ref{f3:thm:real-coefficient}(iii). That theorem gives $e*e=e$ and $e^*=e$, hence $\varepsilon*\varepsilon=\varepsilon$ and $\varepsilon^*=\varepsilon$, and $\mathsf R(\varepsilon)$ is an orthogonal projection. By Theorem~\ref{hyp:bessel-period-coordinates}(ii) every coordinate $W_i$ of $W$ is a unit vector of $\mathcal H$, and the identity $W*e=W$ is $\mathsf R(\varepsilon)W_i=W_i$. The coordinate $i$ of $B_\beta$ is $\mathsf R(\beta)W_i$. With Lemma~\ref{f3:lem:corner},
\[
 \|\mathsf R(\beta)W_i\|^2=\langle W_i,\mathsf R(\varepsilon*\beta^**\beta*\varepsilon)W_i\rangle=\|\pi(\beta)v\|^2\,\langle W_i,\mathsf R(\varepsilon)W_i\rangle=\|\pi(\beta)v\|^2 ,
\]
and the sum over $i\in I_X$ gives the statement.
\end{proof}
For each fixed $\beta$ the proposition bounds the right translates of $W$ in mean over $U_\infty\backslash G_\infty$, with the gain $\mathfrak d_\infty^{-1}$. Schur's test of Theorem~\ref{f3:thm:schur-term} uses the norm of $W$ alone and has no such gain.

\paragraph{The range covered by Schur's test.}
Section~\ref{sec:level-primes} gives $b^{20}\le M\le b^{22}$ and, by \eqref{eq:level-window} with $\bar w\ge0$ and $\operatorname{rd}(E)\ge1$,
\begin{equation}\label{f3:eq:N-lower}
 \log N\ge(m-1)\log\frac{M}{2\pi}-\frac{15}2L,\qquad m-1=2\rho+1 .
\end{equation}
For a term of the top cell put $\kappa_\tau(\gamma)=\tau(g_\gamma)/|\tau(\delta_n(\gamma))|^2$. By Lemma~\ref{f3:lem:discriminant} and \eqref{f3:eq:frame-discriminant} we have $0<\kappa_\tau(\gamma)\le1$ and
\begin{equation}\label{f3:eq:kappa-product}
 \frac{D_\gamma}{N^f\mu_\gamma}=N^f\prod_{\tau\in\Phi}\kappa_\tau(\gamma).
\end{equation}

\begin{proposition}[The threshold of Schur's test in the top cell]\label{f3:prop:threshold}
Assume the conditions of Theorem~\ref{f3:thm:size-schur}, the bounds $b^{20}\le M$ and \eqref{eq:moment-window}, and $\rho\ge41$. Put
\[
 C^\sharp=\left(\frac{\tau_*^4D_{\rm mom}}{d_\infty I\,b^{402n^3f}}\right)^{1/k}\left(\frac{M^\rho}{2^{2\rho+1}b^{12n+8}}\right)^{2f}.
\]
\begin{enumerate}[label=(\roman*)]
\item If a term $\mathcal O$ of the top cell satisfies $D_\gamma\le C^\sharp N^f\mu_\gamma$, then $\|F^\flat_{\mathcal O}(c,c')\|_{\rm HS}\le\nu t_\gamma$.
\item $C^\sharp\ge b^{(15\rho-31)f}$.
\item $C^\sharp\le b^{-23nf}N^f$.
\end{enumerate}
The terms outside the range proved here are those with $\prod_\tau\kappa_\tau(\gamma)>C^\sharp N^{-f}$, and $C^\sharp N^{-f}\le b^{-23nf}$.
\end{proposition}
\begin{proof}
(i) We may assume $D_\gamma>N^f\mu_\gamma$ by Theorem~\ref{f3:thm:size-schur}(i). In the top cell $i=\rho$, $\epsilon=1$ and $i_\gamma=i_{\gamma^{-1}}=1$. Steps 5 and 6 of the proof of Theorem~\ref{f3:thm:schur-term}, before the last simplification of the bound for $2^{fik}\prod_\tau K_\tau$, give with $R=b^{6n+4}$
\[
 \sum_{p\in\mathcal O}A(p)\le\nu\,d_\infty\,b^{201n^3f}\left(\frac{2^{2\rho+1}R^2}{M^{2\rho}}\right)^{kf}\mu_\gamma^{-k/2}.
\]
Here $\nu t_\gamma=\nu\tau_*^2\sqrt{D_{\rm mom}/n_p}\,M^{-\rho kf}D_\gamma^{-k/2}$ and $d_\infty\sqrt{n_p}=\sqrt{d_\infty I}\,N^{-kf/2}$ by \eqref{f3:eq:np-identity}. The square of the quotient is therefore
\[
 \frac{d_\infty I\,b^{402n^3f}}{\tau_*^4D_{\rm mom}}\left(\frac{2^{2\rho+1}R^2}{M^\rho}\right)^{2kf}\left(\frac{D_\gamma}{N^f\mu_\gamma}\right)^k=\left(\frac{D_\gamma}{C^\sharp N^f\mu_\gamma}\right)^k .
\]
(ii) We have $\tau_*^4=b^{kf}$, $D_{\rm mom}\ge b^{11kf}I$, $d_\infty\le b^{2kf}$ and $402n^3\le k/2$, so the first factor of $C^\sharp$ is at least $b^{19f/2}$. The second factor is at least $b^{(40\rho-24n-16)f}4^{-(2\rho+1)f}=b^{(16\rho-40)f}4^{-(2\rho+1)f}$, and $4^{2\rho+1}\le b^{\rho+1/2}$ for $b\ge16$.
(iii) We have $d_\infty\ge1$ and $D_{\rm mom}\le(M/b^6)^{kf}I$, so the first factor of $C^\sharp$ is at most $(M/b^5)^f$, and
\[
 C^\sharp\le M^{(2\rho+1)f}\,b^{-5f}\,4^{-(2\rho+1)f}\,b^{-(24n+16)f}.
\]
By \eqref{f3:eq:N-lower}, $N^f\ge M^{(2\rho+1)f}(2\pi)^{-(2\rho+1)f}b^{-15f/2}$. Hence
\[
 C^\sharp N^{-f}\le b^{5f/2}\,(\pi/2)^{(2\rho+1)f}\,b^{-(24n+16)f}\le b^{-23nf},
\]
because $(\pi/2)^{2n}\le b^n$. The last statement follows from (i) and \eqref{f3:eq:kappa-product}.
\end{proof}
The bound (iii) shows that the sufficient range obtained from this Schur estimate is contained in the range where the product of the numbers $\kappa_\tau(\gamma)$ is at most $b^{-23nf}$. The constant $C^\sharp$ is at least the constant $(\tau_*^2D_{\rm mom}/(d_\infty I))^{1/k}(M/b^{13})^{2\rho f}$ that follows from the statement of Theorem~\ref{f3:thm:schur-term}, since the quotient of the two constants is at least $(b^{2\rho-40}4^{-(2\rho+1)})^f\ge1$ for $b\ge16$ and $\rho\ge41$.

\paragraph{The weight of the top cell and the constants of the energy bound.}
We compare the weight $t_\gamma$ of a term of the top cell with the constants $H_0$, $U_0=M^{f\rho(2k+2\rho+1)}$, $S_0=H_0U_0$, $c_S$, $\widetilde c_S=S_0U_0|\mathcal C_X|c_S$ and $w$ of Section~\ref{sec:open-pairing}.

\begin{proposition}[The allowance of the top cell]\label{f3:prop:allowance}
\begin{enumerate}[label=(\roman*)]
\item We have $H_0=|H_X|$, $S_0=|R_B|$ and
\[
 n_pM^{2\rho fk}=\frac{\widetilde c_S}{c_S\,N^{kf}\,M^{f\rho(2\rho+1)}} .
\]
\item Under the mass and class-count formulas of Section~\ref{sec:orbit-moment}, the first inequality of Lemma~\ref{lem:energy-constants} holds independently of the real and finite kernel hypotheses. Thus every term of the top cell with $G_\gamma=D_\gamma$ satisfies
\[
 (\nu t_\gamma)^2\ge\frac{\tau_*^4\,M^{f\rho(2\rho+1)}}{1+b^{-9}}\cdot\frac{c_SN^{kf}\,w}{\mathfrak d\,D_\gamma^{\,k}} .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The number $H_0$ is the index of the principal congruence subgroup of level $M$ in the local source group, which is the order of the residue group $H_X$; this agrees with the two formulas $d_X=|H_X|(N^k-1)^f\mu_kd_\infty$ of Section~\ref{sec:orbit-moment} and $|\mathcal C_X|=H_0(N^k-1)^f\mu_k$ of Section~\ref{sec:open-pairing}, since $d_X=|\mathcal C_X|d_\infty$. Hence $S_0=|H_X|U_0=|R_B|$. Then
\[
 n_p=|R_B|\,|\mathcal C_X|N^{-kf}=\frac{\widetilde c_S}{U_0\,c_S\,N^{kf}},\qquad U_0=M^{2\rho fk}\,M^{f\rho(2\rho+1)} .
\]
(ii) We have $(\nu t_\gamma)^2=\nu^2\tau_*^4D_{\rm mom}/(n_pM^{2\rho fk}D_\gamma^k)$. Insert (i) and the assumed inequality in the form $D_{\rm mom}\nu^2\ge\widetilde c_Sw/((1+b^{-9})\mathfrak d)$.
\end{proof}
The factor $U_0$ occurs twice in $\widetilde c_S$. One factor is the order of the unipotent part of the label set $R_B$, which enters $n_p$ and $I$. The other is the measure factor $\ell_U^{-1}$ of the level, which also occurs in the covolume \eqref{f3:eq:covolume-lambda}. Statement (i) shows that the second factor exceeds the power $M^{2\rho fk}$ of $Q_\gamma$ by $M^{f\rho(2\rho+1)}$. By the proof of Lemma~\ref{lem:energy-constants}, $w=V_E^{n}(d_\infty/\Lambda)^2/c_G^f$ and $c_SN^{kf}=(\pi^k/(k-1)!)^f\mathfrak d_E^{1/4}V_E^k$. The lower bound of (ii) is therefore
\[
 \frac{\tau_*^4M^{f\rho(2\rho+1)}}{1+b^{-9}}\left(\frac{\pi^k}{(k-1)!}\right)^f\mathfrak d_E^{1/4}V_E^{k+n}\,\frac{d_\infty^2}{\mathfrak d\,c_G^f\,\Lambda^2\,D_\gamma^{\,k}} ,
\]
and a bound for the square of the norm of the stable cut piece of a top-cell double coset by this quantity proves the assertion of Proposition~\ref{hyp:orbit-size} for that double coset.

\paragraph{Determinant twists.}
For integers $p_\tau$, $\tau\in\Phi$, let $\chi_\tau(g)=(\det g)^{-p_\tau}$ on $G_1$ and $\chi_\infty(g)=\prod_\tau\chi_\tau(g_\tau)$ on $G_\infty$. These are unitary characters, trivial on $U_\infty$.

\begin{lemma}[Twisting the Bessel data by a determinant character]\label{f3:lem:det-twist}
Assume (D1), (D2), (D3), and let $x$ be so large that $p_0>8f^2$. Put $c'_\tau=\chi_\tau c_\tau$ and $W'=\chi_\infty W$.
\begin{enumerate}[label=(\roman*)]
\item The function $c'_\tau$ is the coefficient of $\chi_\tau\otimes\pi_\tau$ at $v_\tau$. It has the formal degree $\mathfrak d_\tau$, and the pair $(c'_\tau,\mathfrak d_\tau)$ satisfies \eqref{f3:eq:kernel-hypotheses} with the same constants as $(c_\tau,\mathfrak d_\tau)$.
\item The function $W'$ is bounded and continuous, its coordinates are orthonormal on $U_\infty\backslash G_\infty$, $W'*\bigotimes_\tau\mathfrak d_\tau c'_\tau=W'$, and
\[
 W'(uhy)=\prod_\tau\psi_1(u_\tau)\,\chi_\infty(h)\bigotimes_\tau\tau_{X,\tau}(h_\tau)\,W'(y),\qquad W'(\gamma_\infty y)=\chi_\infty(\gamma_\infty)M_\gamma W'(y)
\]
for $u\in U_\infty$, $h\in H_\infty$ and $\gamma\in R(F)$.
\item The determinant is constant on every set $\mathcal G(c,s,c')$. With the same cutoffs, the amplitudes and the cut amplitudes of the twisted data are $\chi_\infty(\gamma_\infty)$ times those of $W$, and the blocks of Lemma~\ref{lem:bessel-unfold-blocks} are $(B'_s)_{c,c'}=\overline{\theta(c,s,c')}\,(B_s)_{c,c'}$, where $\theta(c,s,c')=\chi_\infty(\gamma_\infty)$ for any $\gamma\in\mathcal G(c,s,c')$.
\end{enumerate}
In particular the Hilbert--Schmidt norms of all amplitudes, stable pieces and blocks, the terms, the cells and every bound of Sections~\ref{f3:sec:cells} to~\ref{f3:sec:top-cell} are the same for $W'$ and for $W$.
\end{lemma}
\begin{proof}
(i) We have $c'_\tau(g)=\langle v_\tau,\chi_\tau(g)\pi_\tau(g)v_\tau\rangle$ and $|c'_\tau|=|c_\tau|$, which gives the formal degree and the decay. For $e=\mathfrak d_\tau c_\tau$ the multiplicativity of $\chi_\tau$ gives $(\chi_\tau e)*(\chi_\tau e)=\chi_\tau(e*e)$, and $\chi_\tau(g^{-1})=\overline{\chi_\tau(g)}$.
(ii) The first statements follow from $|\chi_\infty|=1$, from $\chi_\infty(xg^{-1})\chi_\infty(g)=\chi_\infty(x)$ in the convolution, and from the law of $W$ in Corollary~\ref{f3:cor:normalized-bessel} and Theorem~\ref{hyp:bessel-period-coordinates}(ii), since $\det u=1$ for unipotent $u$.
(iii) Let $\gamma,\gamma'\in\mathcal G(c,s,c')$ and $g=\gamma'^{-1}\gamma$. Then $h_{c'}^{-1}g_fh_{c'}$ lies in $K$ and has trivial reduction, so $\det g$ is a unit at every finite place and is congruent to one modulo $M$. Since $g$ is unitary, $\det g$ has absolute value one at every embedding of $E$, so it is a root of unity $\zeta$ of some order $d$ with $\varphi(d)\le2f$, hence $d\le2\varphi(d)^2\le8f^2$. If $\zeta\ne1$, then $1-\zeta$ divides $d$ in $\mathcal O_E$, and a prime of $E$ above $p_0$ would divide $d<p_0$. Hence $\det\gamma'=\det\gamma$. The integrand of $F_\gamma(c,c')$ for $W'$ is that of $W$ times $\chi_\infty(y)\overline{\chi_\infty(\gamma_\infty^{-1}y)}=\chi_\infty(\gamma_\infty)$, and the function $\zeta$ of \eqref{f3:eq:cut} does not depend on $W$. The formula for the blocks is Lemma~\ref{lem:bessel-unfold-blocks}.
\end{proof}
The condition $p_0>8f^2$ holds in the range of the parameters for all sufficiently large $x$: Section~\ref{sec:parameters} gives $p_0\ge b^{10}$, $b\ge e^{W^6}=e^{x^\varepsilon}$ and $f\le x^{12}$, so it suffices that $10x^\varepsilon>\log8+24\log x$.

\endgroup

\begingroup
\subsubsection{The frame products as coordinates and the Haar measure}\label{f3:sec:frame-gram}
This subsection computes the Haar measure of $G_1$ in the coordinates given by the two fixers of the frame and by the matrix of the frame products. The constant of the formula is the number $c_G$ of Section~\ref{sec:open-pairing}. We work at one real place, with the notation of Section~\ref{f3:sec:size}: $\langle v,w\rangle=v^*J_1w$, $n=\rho+1$, $\mathsf F=(e_0,\ldots,e_\rho)$, $N_1$, $H_1$, and $R_1^0=N_1H_1$ for the group of all elements of $G_1$ that fix $e_0,\ldots,e_\rho$. Let $\mathsf E=(e_0,\ldots,e_{\rho-1})$, let $\mathsf X$ be the matrix of the fixed orthonormal basis of the space $\mathsf X$, and put
\[
 T_0=\mathsf F^*J_1\mathsf F=-E_{\rho\rho},\qquad\iota=\binom{1_\rho}{0}\in M_{n\times\rho}(\C),\qquad Z(g)=\mathsf F^*J_1g\mathsf F\quad(g\in G_1).
\]
The columns of $J_1\mathsf F$, $\mathsf E$, $\mathsf X$ form an orthonormal basis of $\C^r$. For $Z\in M_n(\C)$ let $Z_{<\rho}$ be its leading block of order $\rho$ and
\[
 \Delta(Z)=|\det Z|^2-|\det Z_{<\rho}|^2,\qquad\Omega=\{Z\in M_n(\C):\Delta(Z)>0\}.
\]
Matrices in $\Omega$ are invertible. By \eqref{f3:eq:real-coordinates} a rational element $\gamma$ has, at the place $\tau$,
\begin{equation}\label{f3:eq:delta-normalized}
 \Delta\bigl(Z(\gamma_\tau)\bigr)=s_\tau^2\,\tau(g_\gamma),\qquad s_\tau=\prod_{a=0}^{\rho}r_{\tau a},
\end{equation}
so the top cell is the set of the rational elements with $Z(\gamma_\tau)\in\Omega$ for all $\tau$.

\paragraph{Measures.}
Lebesgue measure on Hermitian or skew-Hermitian matrices is taken in the coordinates given by the diagonal entries and the real and imaginary parts of the entries above the diagonal, and on complex matrices in the real and imaginary parts of all entries. The Lie algebra of $G_1$ is the set of the matrices $J_1S$ with $S$ skew-Hermitian. Let $\mu$ be the Haar measure of $G_1$ whose density at the identity is the Lebesgue measure $dS$. For $J_1=1$ this is the measure of $U(r)$ of total mass $\operatorname{vol}U(r)=\prod_{i=1}^r2\pi^i/(i-1)!$, and the map $S\mapsto J_1S$ corresponds to the passage from $U(r)$ to $G_1$ that multiplies the off-block part of the Lie algebra by $\sqrt{-1}$. We put
\[
 dy_B=\frac{\mu}{\operatorname{vol}U(r)} .
\]
Every element of $N_1$ is $\mathsf n(\eta,S)=1+\mathsf Q$ for a unique $\eta=(\eta_a)_{a<\rho}\in M_{k\times\rho}(\C)$ and a unique skew-Hermitian matrix $S$ of order $\rho$, with
\begin{equation}\label{f3:eq:fixer-coordinates}
 \mathsf Qv=\sum_ae_a\langle\eta_a,v\rangle-\sum_a\eta_a\langle e_a,v\rangle+\sum_{a,b}e_a\bigl(S-\tfrac12G\bigr)_{ab}\langle e_b,v\rangle,\qquad G=(\eta_a^*\eta_b),
\end{equation}
where $\eta_a$ is regarded as a vector of $\mathsf X$. Indeed these maps are unitary by the computation in the proof of Lemma~\ref{f3:lem:frame-fixers}(ii), an element $m\in N_1$ determines $\eta$ by Lemma~\ref{f3:lem:frame-fixers}(i), and $m\,\mathsf n(\eta,0)^{-1}$ fixes the frame and $\mathsf X$ and is therefore $\mathsf n(0,S)$, as in the proof of Lemma~\ref{f3:lem:open-free}. The product is $\mathsf n(\eta,S)\mathsf n(\eta',S')=\mathsf n(\eta+\eta',S+S'+\tfrac12(\eta'^*\eta-\eta^*\eta'))$, as one sees from the action in Lemma~\ref{f3:lem:frame-cell}(iii) below, so the Lebesgue measure $dn=d\eta\,dS$ is a Haar measure of $N_1$. Let $dh$ be the Haar measure of $H_1$ of total mass one and $ds=dn\,dh$ the Haar measure of $R_1^0$.

\paragraph{Frames with the frame products $Z$.}
Let $M^\times$ be the set of all $Y\in M_{r\times n}(\C)$ with $\det(\mathsf F^*J_1Y)\ne0$, and $\mathcal Y=\{Y:Y^*J_1Y=T_0,\ \operatorname{rank}Y=n\}$. The group $G_1$ acts on $\mathcal Y$ by left multiplication, $\mathsf F\in\mathcal Y$, and $\mathsf F^*J_1(g\mathsf F)=Z(g)$.

\begin{lemma}[Coordinates on the frames]\label{f3:lem:frame-cell}
\begin{enumerate}[label=(\roman*)]
\item The map $(Z,A',B')\mapsto Y=(J_1\mathsf F+\mathsf EA'+\mathsf XB')Z$ is a bijection from $\operatorname{GL}_n(\C)\times M_{\rho\times n}(\C)\times M_{k\times n}(\C)$ to $M^\times$. It satisfies $\mathsf F^*J_1Y=Z$, $dY=|\det Z|^{2(\rho+k)}dZ\,dA'\,dB'$ and
\[
 Y^*J_1Y=Z^*\bigl(T_0+\iota A'+A'^*\iota^*+B'^*B'\bigr)Z .
\]
\item Write $A'=(A_0\ a)$ and $B'=(B_0\ b)$ with the last columns $a\in\C^\rho$, $b\in\C^k$, and let $u=(Z^*)^{-1}e_n$ with the first $\rho$ entries $u_<$ and the last entry $u_n$, where $e_n$ is the last basis vector. Then $Y\in\mathcal Y$ if and only if
\[
 A_0+A_0^*=-u_<u_<^*-B_0^*B_0,\qquad a=-\overline{u_n}\,u_<-B_0^*b,\qquad|b|^2=1-|u_n|^2=\frac{\Delta(Z)}{|\det Z|^2}.
\]
Hence $Z(g)\in\Omega$ or $\Delta(Z(g))=0$ for every $g\in G_1$ with $\det Z(g)\ne0$, and for $Z\in\Omega$ the set $\mathcal Y_Z$ of all $Y\in\mathcal Y$ with $\mathsf F^*J_1Y=Z$ is parametrized by $B_0\in M_{k\times\rho}(\C)$, the skew-Hermitian part $K$ of $A_0$, and $b$ on the sphere of radius $\nu(Z)=\Delta(Z)^{1/2}/|\det Z|$.
\item In these coordinates $h\in H_1$ maps $(Z,B_0,K,b)$ to $(Z,hB_0,K,hb)$, and $\mathsf n(\eta,S)$ maps it to $(Z,\ B_0-\eta,\ K+S+\tfrac12(\eta^*B_0-B_0^*\eta),\ b)$. For $Z\in\Omega$ the group $R_1^0$ acts transitively on $\mathcal Y_Z$, and for every $Y\in\mathcal Y_Z$ the map $s\mapsto sY$ carries $ds$ to the measure $dB_0\,dK\,d\sigma(b)$, where $\sigma$ is the invariant measure of total mass one on the sphere.
\item The group $G_1$ acts transitively on $\mathcal Y$, and $R_1^0$ is the stabilizer of $\mathsf F$. Every $g\in G_1$ with $Z(g)\in\Omega$ is $s'g's$ with $s,s'\in R_1^0$ for every $g'\in G_1$ with $Z(g')=Z(g)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Every $Y$ is $J_1\mathsf FZ_Y+\mathsf EA+\mathsf XB$ with unique coefficients. The relations $\mathsf F^*\mathsf F=1$, $\mathsf F^*J_1\mathsf E=0$, $\mathsf F^*J_1\mathsf X=0$ give $\mathsf F^*J_1Y=Z_Y$, and on $M^\times$ we put $A'=AZ^{-1}$, $B'=BZ^{-1}$. Right multiplication by $Z$ on the rows of $A$ and $B$ has the Jacobian $|\det Z|^{2(\rho+k)}$. The formula for $Y^*J_1Y$ follows from $(J_1\mathsf F)^*J_1(J_1\mathsf F)=T_0$, $(J_1\mathsf F)^*J_1\mathsf E=\mathsf F^*\mathsf E=\iota$, $\mathsf F^*\mathsf X=0$, $\mathsf E^*J_1\mathsf E=0$, $\mathsf E^*J_1\mathsf X=0$ and $\mathsf X^*J_1\mathsf X=1$.

(ii) The condition is $T_0+\iota A'+A'^*\iota^*+B'^*B'=(Z^*)^{-1}T_0Z^{-1}=-uu^*$. Its blocks are the three stated equations. Cramer's rule gives $\overline{u_n}=(Z^{-1})_{nn}=\det Z_{<\rho}/\det Z$.

(iii) The element $h$ acts on the coordinates in $\mathsf X$. For $\mathsf n(\eta,S)$ we use \eqref{f3:eq:fixer-coordinates} with $\langle e_a,Y\rangle=(\iota^*Z)_a$ and $\langle\eta_a,Y\rangle=(\eta^*B'Z)_a$: the matrix $A'$ becomes $A'+\eta^*B'+(S-\tfrac12G)\iota^*$ and $B'$ becomes $B'-\eta\iota^*$. Thus $B_0$ becomes $B_0-\eta$, $b$ is unchanged, and the skew-Hermitian part of $A_0$ changes by $S+\tfrac12(\eta^*B_0-B_0^*\eta)$. For fixed $(B_0,K)$ the map $(\eta,S)\mapsto(B_0-\eta,K+S+\tfrac12(\eta^*B_0-B_0^*\eta))$ is a bijection that preserves Lebesgue measure, and $H_1=U(k)$ acts transitively on the sphere and carries $dh$ to $\sigma$. Since $H_1$ normalizes $N_1$ and preserves $dn$, this proves (iii).

(iv) The columns of $Y\in\mathcal Y$ and of $\mathsf F$ have the same Gram matrix and are linearly independent, so Witt's theorem gives $g\in G_1$ with $g\mathsf F=Y$. An element that fixes the frame preserves $\mathsf A\oplus\mathsf X$ and induces a unitary map $h$ of $(\mathsf A\oplus\mathsf X)/\mathsf A$; after division by $h\in H_1$ it lies in $U_1$ and fixes the frame, so it lies in $N_1$. The last statement follows from (iii), since $g\mathsf F$ and $g'\mathsf F$ lie in $\mathcal Y_Z$.
\end{proof}

\begin{theorem}[The Haar measure in the coordinates of the frame products]\label{f3:thm:coarea}
Let $k\ge1$ and let $Z\mapsto\gamma_Z$ be a Borel map from $\Omega$ to $G_1$ with $Z(\gamma_Z)=Z$. The set of all $g\in G_1$ with $Z(g)\notin\Omega$ has Haar measure zero, and for every Borel function $a\ge0$ on $G_1$
\[
 \int_{G_1}a(g)\,dy_B(g)=c_G\int_\Omega\Delta(Z)^{k-1}\int_{R_1^0}\int_{R_1^0}a(s'\gamma_Zs)\,ds\,ds'\,dZ,\qquad
 c_G=\frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)}\cdot\frac{2\pi^k}{(k-1)!}.
\]
A Borel map $Z\mapsto\gamma_Z$ with $Z(\gamma_Z)=Z$ exists.
\end{theorem}
\begin{proof}
\emph{Step 1, the measure on the frames.} The Gram map $Y\mapsto Y^*J_1Y$ from the open set of the matrices of rank $n$ to the Hermitian matrices of order $n$ is a submersion, because $Y^*J_1$ is onto $\C^n$. Let $m_T$ be the measures on its fibres with $dY=dm_T\,dT$ and $m=m_{T_0}$, a smooth measure on $\mathcal Y$. Left multiplication by $g\in G_1$ preserves $dY$ and the Gram map, so $m$ is invariant under $G_1$.

\emph{Step 2, the comparison with $\mu$.} We compute the densities at $\mathsf F$ and at the identity. A tangent vector at $\mathsf F$ is $dY=\mathsf EP+\mathsf XQ+J_1\mathsf FB$ with $P\in M_{\rho\times n}$, $Q\in M_{k\times n}$, $B\in M_n$, and $dY=dP\,dQ\,dB$. The differential of the Gram map is $B+B^*$. The decomposition $B=B_h+K$ into Hermitian and skew-Hermitian parts has $dB=2^{n(n-1)}dB_h\,dK$, and $d(2B_h)=2^{n^2}dB_h$. Hence $m$ has the density $2^{-n}dP\,dQ\,dK$ at $\mathsf F$. For a skew-Hermitian matrix $S$ of order $r$ the vector $J_1S\mathsf F$ has the coordinates $P,Q,K$ given by the blocks of $S$ with rows in $J_1\mathsf A$, in $\mathsf X$, and in $\mathsf A\oplus\C e_\rho$, and columns in $\mathsf A\oplus\C e_\rho$. The remaining independent entries of $S$ form a skew-Hermitian matrix $S_{\mathfrak r}$ on $\mathsf X\oplus J_1\mathsf A$, and $dS=dP\,dQ\,dK\,dS_{\mathfrak r}$. The matrices $J_1S_{\mathfrak r}$ form the Lie algebra of $R_1^0$. Its part on $\mathsf X$ is the Lie algebra of $U(k)$ with the measure of total mass $\operatorname{vol}U(k)$, and by \eqref{f3:eq:fixer-coordinates} the other entries are the coordinates $(\eta,S)$ of $N_1$ to first order. Hence the Haar measure of $R_1^0$ with the density $dS_{\mathfrak r}$ at the identity is $\operatorname{vol}U(k)\,ds$. The groups $G_1$ and $R_1^0$ are unimodular, and by Lemma~\ref{f3:lem:frame-cell}(iv) $\mathcal Y=G_1/R_1^0$. The comparison of the densities at the base points gives, with any Borel choice of $g_Y$ with $g_Y\mathsf F=Y$,
\begin{equation}\label{f3:eq:haar-frames}
 \int_{G_1}a\,d\mu=2^n\operatorname{vol}U(k)\int_{\mathcal Y}\int_{R_1^0}a(g_Ys)\,ds\,dm(Y).
\end{equation}
\emph{Step 3, the measure $m$ on $\mathcal Y\cap M^\times$.} In the coordinates of Lemma~\ref{f3:lem:frame-cell}(i) put $T'=T_0+\iota A'+A'^*\iota^*+B'^*B'$, so that the Gram matrix is $T=Z^*T'Z$ and $dT=|\det Z|^{2n}dT'$ for fixed $Z$. The blocks of $T'$ are $A_0+A_0^*+B_0^*B_0$, $a+B_0^*b$ and $|b|^2-1$. For fixed $B_0$ we have $dA_0=2^{-\rho}dT'_{<<}\,dK$ by the computation of Step 2 in order $\rho$, $da=dT'_{<n}$, and $db=\frac{\pi^k}{(k-1)!}t^{k-1}dt\,d\sigma$ with $t=|b|^2=1+T'_{nn}$. Therefore
\[
 dY=2^{-\rho}\frac{\pi^k}{(k-1)!}\,|\det Z|^{2(\rho+k)-2n}\bigl(1+((Z^*)^{-1}TZ^{-1})_{nn}\bigr)^{k-1}\,dZ\,dB_0\,dK\,d\sigma(b)\,dT
\]
on the part of $M^\times$ with $b\ne0$, and the complement is a null set. Both sides depend continuously on $T$ when integrated against a continuous function with compact support in $M^\times$. At $T=T_0$ the bracket is $1-|u_n|^2=\Delta(Z)/|\det Z|^2$ and $\rho+k-n=k-1$, so
\begin{equation}\label{f3:eq:frame-measure}
 dm=2^{-\rho}\frac{\pi^k}{(k-1)!}\,\Delta(Z)^{k-1}\,dZ\,dB_0\,dK\,d\sigma(b)\qquad\text{on }\mathcal Y\cap M^\times,
\end{equation}
where $Z$ ranges over $\Omega$.

\emph{Step 4, the complement.} The manifold $\mathcal Y=G_1/R_1^0$ is connected and real analytic, and $Y\mapsto|\det(\mathsf F^*J_1Y)|^2$ and $Y\mapsto\Delta(\mathsf F^*J_1Y)$ are real analytic functions on it that are not identically zero, since $t1_n\in\Omega$ for any real $t>1$ and Lemma~\ref{f3:lem:frame-cell}(iv) realizes this matrix as frame products. Their zero sets are null sets for $m$. By Lemma~\ref{f3:lem:frame-cell}(ii) every frame $Y\in\mathcal Y$ with $\mathsf F^*J_1Y\notin\Omega$ lies in one of these zero sets. With \eqref{f3:eq:haar-frames} the set of all $g$ with $Z(g)\notin\Omega$ is a null set of $G_1$.

\emph{Step 5.} For $Z\in\Omega$ and $Y\in\mathcal Y_Z$ we may take $g_Y=s'\gamma_Z$ with $s'\gamma_Z\mathsf F=Y$. By Lemma~\ref{f3:lem:frame-cell}(iii) the map $s'\mapsto s'\gamma_Z\mathsf F$ carries $ds'$ to $dB_0\,dK\,d\sigma(b)$ on $\mathcal Y_Z$. Formulas \eqref{f3:eq:haar-frames} and \eqref{f3:eq:frame-measure} give
\[
 \int_{G_1}a\,d\mu=2^{n-\rho}\operatorname{vol}U(k)\frac{\pi^k}{(k-1)!}\int_\Omega\Delta(Z)^{k-1}\int_{R_1^0}\int_{R_1^0}a(s'\gamma_Zs)\,ds\,ds'\,dZ,
\]
and division by $\operatorname{vol}U(r)$ gives the theorem, since $2^{n-\rho}=2$. A Borel map $\gamma_Z$ exists: the frame $Y_Z\in\mathcal Y_Z$ with $B_0=0$, $K=0$ and $b=\nu(Z)x_0$ for a fixed unit vector $x_0$ depends continuously on $Z\in\Omega$, and the principal bundle $G_1\to G_1/R_1^0$ has a Borel section.
\end{proof}

\paragraph{The constants.}
The statements of Sections~\ref{f3:sec:real-coefficient} to~\ref{f3:sec:top-cell} hold for every Haar measure $dy$ of $G_\infty$. If $dy=\theta\prod_\tau dy_B$ with $\theta>0$, then the formal degrees for $dy$ satisfy $\prod_\tau\mathfrak d_\tau=\theta^{-1}\prod_\tau\mathfrak d_\tau^B$, where $\mathfrak d_\tau^B$ is the formal degree for $dy_B$, and the constant of Theorem~\ref{f3:thm:coarea} on $G_\infty$ is $\theta c_G^f$. The product of the formal degree and of this constant does not depend on $\theta$. The explicit degree normalization follows from the proportionality theorem of Harish-Chandra \cite[Theorem 16]{HC66}. For a fixed Haar measure the formal degree is a group-dependent constant times the absolute product of the positive roots at the parameter. We compute that constant in the measure above. Write $p,q$ for the positive and negative ranks, and $v_j=\operatorname{vol}U(j)=\prod_{h=1}^j2\pi^h/(h-1)!$, with $v_0=1$.
\begin{theorem}[Formal degree in the coarea measure]\label{int:thm:degree}
For a discrete series representation of $G_1$ with Harish-Chandra parameter $\lambda=(\lambda_1,\ldots,\lambda_r)$, the formal degree for $dy_B$ is
\[
 d_\lambda^B=\prod_{1\le i<j\le r}\frac{|\lambda_i-\lambda_j|}{j-i}.
\]
\end{theorem}
\begin{proof}
A unitary change of basis takes $J_1$ to $J=\operatorname{diag}(I_p,-I_q)$. Conjugation by the change of basis preserves the trace inner product on the real vector space of skew-Hermitian matrices, hence also the coordinate density $dS$, which is a constant multiple of its Euclidean density. It suffices to compute for $J$. For $pq=0$, $dy_B$ is probability Haar measure on $U(r)$, and the assertion follows from Schur orthogonality and the Weyl dimension formula. Suppose $pq>0$.

Let $\mathcal D=\{Z\in M_{p,q}(\C):P(Z)=I_q-Z^*Z>0\}$. The block matrix $g=\left(\begin{smallmatrix}A&B\\ C&D_0\end{smallmatrix}\right)$ acts by $gZ=(AZ+B)(CZ+D_0)^{-1}$. The relation $g^*Jg=J$ gives
\[
 P(gZ)=(CZ+D_0)^{-*}P(Z)(CZ+D_0)^{-1}.
\]
The complex differential is $d(gZ)=(A-(gZ)C)dZ(CZ+D_0)^{-1}$. The determinant of the block matrix obtained by multiplying $g$ on the right by $\left(\begin{smallmatrix}I_p&Z\\0&I_q\end{smallmatrix}\right)$ gives
\[
 \det(A-(gZ)C)\det(CZ+D_0)=\det g.
\]
Left and right matrix multiplication on $M_{p,q}(\C)$ have complex determinants equal to the $q$th and $p$th powers of the respective determinants. Since $|\det g|=1$, the real Jacobian is $|\det(CZ+D_0)|^{-2r}$. Thus $\det P(Z)^{-r}dZ$ is an invariant density on $\mathcal D$.

The stabilizer of zero is $K=U(p)\times U(q)$. The differential of $g\mapsto g0$ in the tangent coordinates $X=JS$ identifies the independent off-block coordinates of $S$ with the coordinates of $Z$. Its quotient density at zero is $dZ$. The Haar density on the fiber $K$ is the product of the two skew-Hermitian coordinate densities. To see that the compact volume is $v_j$, use the first-column map $U(j)\to S^{2j-1}$. Its fiber is $U(j-1)$; in skew-Hermitian coordinates at the identity the quotient density is the ordinary sphere density. Invariance gives $v_j=v_{j-1}2\pi^j/(j-1)!$. Consequently, if $dk$ has total mass one and $g_Z0=Z$, then for a nonnegative Borel function $F$
\[
 \int_G F(g)\,dy_B(g)=\frac{v_pv_q}{v_r}\int_{\mathcal D}\int_K F(g_Zk)\,dk\,\frac{dZ}{\det P(Z)^r}.
\]

Choose an integer $s>r-1$. Equip the space of holomorphic functions on $\mathcal D$ square-integrable for $\det P(Z)^{s-r}dZ$ with the inner product normalized so that $1$ has norm one. On this space define
\[
 (\pi_s(g)h)(Z)=\det(C_{g^{-1}}Z+D_{g^{-1}})^{-s}h(g^{-1}Z).
\]
The matrix identity for $P$, the Jacobian above and the determinant cocycle show that this defines a unitary representation. Circle averaging in the matrix variable gives $\langle 1,h\rangle=h(0)$; this follows first on each circle contained in $\mathcal D$ from holomorphy and then by integration against the rotation-invariant finite weight. In particular the translates of $1$ span densely: a vector orthogonal to them has value zero at every $g0$ and thus vanishes. The $K$-character $\det(D_0)^s$ occurs on the constants, and its isotypic space is one-dimensional, since invariance under the circle in the $U(p)$ block forces a holomorphic function to be constant. An orthogonal projection onto a closed invariant subspace therefore maps $1$ either to $0$ or to $1$. Cyclicity proves irreducibility.

The coefficient of the unit constant vector satisfies
\[
 |\langle 1,\pi_s(g)1\rangle|^2=|\det D_{g^{-1}}|^{-2s}=\det P(g0)^s.
\]
For the last equality use $D_{g^{-1}}=D_0^*$ and the identity for $P(gZ)$ at $Z=0$. We compute its squared integral using the displayed quotient integration formula. For $\alpha>-1$ let $I_{p,q}(\alpha)=\int_{\mathcal D}\det P(Z)^\alpha dZ$. Write the first $p-1$ rows as $T$ and the last row as $z$. With $P_T=I_q-T^*T$, the change $z=uP_T^{1/2}$ has real Jacobian $\det P_T$ and
\[
 \det(P_T-z^*z)=\det P_T(1-\|u\|^2).
\]
The last row ranges over $\|u\|<1$. Polar coordinates give
\[
 I_{p,q}(\alpha)=\frac{\pi^q\Gamma(\alpha+1)}{\Gamma(\alpha+q+1)}I_{p-1,q}(\alpha+1).
\]
Iteration starting with $I_{0,q}=1$ yields
\[
 I_{p,q}(\alpha)=\pi^{pq}\prod_{i=1}^p\frac{\Gamma(\alpha+i)}{\Gamma(\alpha+i+q)}.
\]
The coefficient is square-integrable, so $\pi_s$ is a discrete series. Orthogonality of matrix coefficients (D2) gives
\begin{align*}
 d(\pi_s)^{-1}&=\frac{v_pv_q}{v_r}I_{p,q}(s-r),\\
 d(\pi_s)&=\prod_{i=1}^p\prod_{j=1}^q\frac{s-p+i-j}{q+i-j}.
\end{align*}
Indeed $v_r/(v_pv_q\pi^{pq})=\prod_{i=1}^p (i-1)!/(q+i-1)!$.

To compute the infinitesimal character of this calibration representation, order the diagonal Cartan entries with the positive block first. On the constant vector the upper triangular root operators within each block vanish, as does each upper-right root operator $E_{i,p+j}$: in the complexified differential of the holomorphic action it acts by $-\partial/\partial Z_{ij}$. Thus the constant is a highest-weight vector for this positive system of weight $(0^p,s^q)$. Adding the half-sum of positive roots gives the parameter, up to permutation,
\[
 \lambda_{+,i}=\frac{r+1-2i}{2},\qquad
 \lambda_{-,j}=s+\frac{r+1-2(p+j)}2.
\]
The differences across the blocks are $\lambda_{-,j}-\lambda_{+,i}=s-p+i-j>0$. Within each block consecutive entries differ by one. In decreasing order the negative block precedes the positive block, so the Weyl dimension product is exactly $\prod_{i,j}(s-p+i-j)/(q+i-j)$.

By the formal-degree theorem the quotient of $d_\lambda^B$ by $\prod_{i<j}|\lambda_i-\lambda_j|$ is independent of the discrete series. For $U(p,q)$ this follows from the semisimple theorem by restriction to $SU(p,q)$ and disintegration along the compact center. The restriction is irreducible, since the center acts by scalars and its product with $SU(p,q)$ is the whole group; the compact factor has a fixed measure independent of the central character. Subtracting the central mean of $\lambda$ leaves the root differences unchanged. The calculation for $\pi_s$ determines the quotient as $1/\prod_{i<j}(j-i)$, as asserted.
\end{proof}

We refer to the degree formula of Theorem~\ref{int:thm:degree} as (D4).
The parameters in this formula can be identified explicitly with the
parameters of the definite space used in the arithmetic count.

\begin{lemma}[The common parameter and its degree]\label{orb:lem:common-parameter}
For the prescribed good spaces, the parameter of the real Bessel
representation in Section~\ref{f3:sec:stationary} is the ordered parameter
of the definite good space in Section~\ref{sec:equal-multiplicities}.
Consequently, with the measure $dy_B$,
\[
 \prod_{\tau\in\Phi}d_{\lambda_\tau}^{B}=\mathfrak d.
\]
\end{lemma}
\begin{proof}
Write $\Delta=2r^8$ and use the stage indices $j=1,\ldots,m$.
The weights of the common single-descent construction are
$w_{j,\tau}=\kappa_\tau+(j+\tfrac12)\Delta$.
The common parameter, with indices $i=0,\ldots,r-1$, is
\[
 \varsigma_{i,\tau}=
 \begin{cases}
  k/2-1-i,&0\le i<k-1,\\
  \Delta/2-w_{i+2-k,\tau},&k-1\le i<r.
 \end{cases}
\]
These are the specified weights of the good spaces, rather than a
parameter chosen from the value of their dimension; the signed-minor
calculation in Section~\ref{sec:equal-multiplicities} and
Proposition~\ref{astra:c6:descent-fit} uses this same list.
If $i=k-1+a$, then $i+2-k=a+1$ and
\[
 \varsigma_{k-1+a,\tau}
 =\Delta/2-\bigl(\kappa_\tau+(a+\tfrac32)\Delta\bigr)
 =-\kappa_\tau-2(a+1)r^8
 =\lambda_{M,a}.
\]
The first $k-1$ entries are exactly $\lambda_{X,i}$. The sign assignment
on the Bessel space is positive on this first block and alternates on
the final $m$ entries. The definite member assigns the positive sign
to all entries, while retaining the parameter. Thus no change of
central character or reversal of the second block enters the comparison.

For completeness, the highest weight of the definite representation
at $\tau$ is $\mu_i=\varsigma_{i,\tau}-(r-1)/2+i$.
The list $\varsigma_{i,\tau}$ is strictly decreasing. Its Weyl dimension is
\[
 \dim V_{\mu_\tau}
 =\prod_{0\le i<j<r}\frac{\mu_i-\mu_j+j-i}{j-i}
 =\prod_{0\le i<j<r}\frac{|\lambda_{i,\tau}-\lambda_{j,\tau}|}{j-i}
 =d_{\lambda_\tau}^{B},
\]
where the last equality is Theorem~\ref{int:thm:degree}.
Multiplication over $\tau$ gives the asserted equality with the
defined Weyl dimension $\mathfrak d$.
\end{proof}

The first inequality of Lemma~\ref{lem:energy-constants} is an inequality between defined numbers. Its proof uses the definitions of $\widetilde c_S$, $w$ and $D_{\rm mom}$, the covolume \eqref{f3:eq:covolume-lambda}, the class count $|\mathcal C_X|=H_0(N^k-1)^f\mu_k$ and the mass ratio \eqref{eq:mass-rank-ratio} of Section~\ref{sec:orbit-moment}. It is independent of the local-kernel construction in Proposition~\ref{hyp:open-head-energy}. The lower bound of Proposition~\ref{f3:prop:allowance}(ii) therefore holds under its arithmetic hypotheses alone.

\paragraph{The cut integrals as functions of the frame products.}
Let $R^0=\prod_\tau R_1^0$ and $\Omega_\infty=\Omega^\Phi$, write $Z(g)=(Z(g_\tau))_\tau$ for $g\in G_\infty$, and let $G_\infty^\circ$ be the set of all $g\in G_\infty$ with $Z(g)\in\Omega_\infty$. For $g\in G_\infty^\circ$ put
\begin{equation}\label{f3:eq:cut-integral}
 \mathcal A_c(g)=\int_{G_\infty}\one_{\mathfrak N_c}(y)\,W^\flat(y)\otimes W^\flat(g^{-1}y)^*\,dy .
\end{equation}
Extend $\mathcal A_c$ by zero on the Haar-null complement of $G_\infty^\circ$ when integrating on the whole group. For $\gamma\in\mathcal G(c,s,c')$ in the top cell, $\mathcal A_c(\gamma_\infty)$ is the right side of Proposition~\ref{f3:prop:top-unfold}(i).

\begin{lemma}[Invariance under the two fixers]\label{f3:lem:two-sided}
\begin{enumerate}[label=(\roman*)]
\item For $g\in G_1$ the $2n$ columns of $\mathsf F$ and $g\mathsf F$ have the Gram matrix
\[
 \begin{pmatrix}T_0&Z(g)\\ Z(g)^*&T_0\end{pmatrix}\qquad\text{of determinant }(-1)^n\Delta(Z(g)).
\]
\item For $g\in G_\infty^\circ$ and $R>0$ the set of all $y\in G_\infty$ with $\|y_\tau^{-1}e_a\|\le R$ and $\|y_\tau^{-1}g_\tau e_a\|\le R$ for all $\tau$ and $a$ is compact. The integral \eqref{f3:eq:cut-integral} converges absolutely, and $g\mapsto\mathcal A_c(g)$ is a Borel function on $G_\infty^\circ$.
\item For $s,s'\in R^0$ and $g\in G_\infty^\circ$ there are unitary maps $\varrho(s),\varrho(s')$ of the coefficient space with $\mathcal A_c(s'gs)=\varrho(s')\mathcal A_c(g)\varrho(s)$. Hence $\|\mathcal A_c(g)\|_{\rm HS}$ depends on $Z(g)$ alone. We write $a_c(Z)$ for its value at the elements $g$ with $Z(g)=Z$.
\item For every Borel function $\chi\ge0$ on $G_\infty$ and every Borel map $Z\mapsto\gamma_Z$ from $\Omega_\infty$ to $G_\infty$ with $Z(\gamma_Z)=Z$,
\[
 \int_{G_\infty}\chi(g)\,\|\mathcal A_c(g)\|_{\rm HS}^2\,\prod_\tau dy_B(g_\tau)
 =c_G^f\int_{\Omega_\infty}\prod_{\tau}\Delta(Z_\tau)^{k-1}\,a_c(Z)^2\int_{R^0}\int_{R^0}\chi(s'\gamma_Zs)\,ds\,ds'\,dZ .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The blocks are $\mathsf F^*J_1\mathsf F=T_0$, $\mathsf F^*J_1g\mathsf F=Z$ and $(g\mathsf F)^*J_1g\mathsf F=T_0$. If $Z$ is invertible, the exchange of the two block columns and the Schur complement give the determinant $(-1)^n\det Z\cdot\det(Z^*-T_0Z^{-1}T_0)$. Here $T_0Z^{-1}T_0=(Z^{-1})_{nn}E_{\rho\rho}$ and $\det(Z^*-cE_{\rho\rho})=\overline{\det Z}\,(1-c\,\overline{(Z^{-1})_{nn}})$, so the determinant is $(-1)^n|\det Z|^2(1-|(Z^{-1})_{nn}|^2)=(-1)^n\Delta(Z)$ by the proof of Lemma~\ref{f3:lem:frame-cell}(ii). Both sides are polynomials in the entries of $Z$ and $\overline Z$, so the formula holds for all $Z$.

(ii) We may argue at one place. By (i) the vectors $\mathsf F$, $g\mathsf F$ span a nondegenerate subspace $V$ of dimension $2n$. Let $\mathcal Y_2$ be the set of all $Y\in M_{r\times2n}(\C)$ with the Gram matrix of (i). It is closed, its elements have rank $2n$, and $G_1$ acts transitively on it by Witt's theorem. The stabilizer of $(\mathsf F,g\mathsf F)$ is the unitary group of $V^\perp$. The space $V^\perp$ has dimension $k-1$ and is positive definite: by Lemma~\ref{f3:lem:frame-cell}(iv) and the transitivity of $R_1^0$ we may take $g\mathsf F$ to be the frame with $B_0=0$, $K=0$, $b=\nu(Z)x_0$, and then $V^\perp$ is the orthogonal complement of $x_0$ in $\mathsf X$. A continuous bijective equivariant map from a homogeneous space of a Lie group with countable basis onto a locally compact Hausdorff space is a homeomorphism, so $y\mapsto y^{-1}(\mathsf F,g\mathsf F)$ induces a homeomorphism from $G_1$ modulo the compact stabilizer onto $\mathcal Y_2$, and the preimage of a bounded closed set is compact. If the integrand of \eqref{f3:eq:cut-integral} is nonzero, then $y\in\mathfrak N_c$ and $\zeta(y)\zeta(g^{-1}y)\ne0$. Put $A=y^{-1}\mathsf F$ and $B=y^{-1}g\mathsf F$ at one real place. The reduced-domain inequality bounds every column of $A$ by $b^{6n+4}$. The cutoff at $g^{-1}y$ bounds its invariant length, not the individual columns of $B$. Choose $s=uh\in R_1$ with $1+\|s g^{-1}y\|\le2\ell_1(g^{-1}y)$. Then
\[
 B T=(s g^{-1}y)^{-1}\mathsf F,\qquad T=\mathsf T(u^{-1}),
\]
since $h$ fixes the frame. The columns of $BT$ have norm at most $2b^{6n+2}$. The mixed Gram matrix is fixed and invertible, so
\[
 A^*J_1B=Z(g),\qquad T=Z(g)^{-1}A^*J_1(BT).
\]
Thus $T$ is bounded for fixed $g$. It is upper unitriangular; writing $T=1+Q$ gives $T^{-1}=\sum_{j=0}^{n-1}(-Q)^j$. The columns of $B=(BT)T^{-1}$ are therefore bounded, with a constant depending on $g$. The same argument holds at every real place. The joint-frame compactness proved above applies. Continuity of $W$ gives a bounded integrand supported on this compact set, proving absolute convergence. Its real and imaginary parts are Borel functions of $(g,y)$. Applying Tonelli to their positive and negative parts gives the asserted Borel measurability of the integral.

(iii) Let $s=mh$ with $m\in\prod_\tau N_1$ and $h\in H_\infty$, and $\varrho(s)=\prod_\tau\psi_1(m_\tau)\,\tau_X(h)$, so that $W(sy)=\varrho(s)W(y)$ by Theorem~\ref{hyp:bessel-period-coordinates}. The function $\zeta$ is invariant under left translation by $\prod_\tau R_1$, and $\mathfrak N_c$ is invariant under $R^0$ by Lemma~\ref{f3:lem:full-fixer-domains}. The substitution $y\mapsto s'y$ in the integral for $\mathcal A_c(s'gs)$ gives
\[
 \mathcal A_c(s'gs)=\int\one_{\mathfrak N_c}(y)\,\varrho(s')W^\flat(y)\otimes\bigl(\varrho(s)^{-1}W^\flat(g^{-1}y)\bigr)^*dy=\varrho(s')\,\mathcal A_c(g)\,\varrho(s) .
\]
The elements of $R^0$ fix the frame, so $Z(s'gs)=Z(g)$, and Lemma~\ref{f3:lem:frame-cell}(iv) gives the second statement.

(iv) This is Theorem~\ref{f3:thm:coarea} at every place, applied to $\chi\|\mathcal A_c\|^2$, together with (iii).
\end{proof}

\begin{proposition}[The residual orbital comparison]\label{f3:prop:open-cell-target}
Assume the conditions of Proposition~\ref{f3:prop:threshold}, $936n^3\le k$ and $k\operatorname{rd}(E)^2\le b^{1/4}$. Let $\gamma\in\mathcal G(c,s,c')$ be an element of the top cell such that $U_c^0\gamma U_{c'}$ contains a near term, put $Z_\gamma=Z(\gamma_\infty)$ and $\Delta_\tau=\Delta(Z(\gamma_\tau))$, and assume
\begin{equation}\label{f3:eq:open-cell-target}
 c_G^f\prod_{\tau\in\Phi}\Delta_\tau^{\,k-1}\;a_c(Z_\gamma)^2\le2^{(k-1)f}\,b^{kf/4}\,\frac{d_\infty^2}{\mathfrak d} .
\end{equation}
Then $\|\mathcal A_c(\gamma_\infty)\|_{\rm HS}\le\nu t_\gamma$. If \eqref{f3:eq:open-cell-target} holds for all elements $u\gamma$, $u\in U_c$, then the stable cut piece of $T=U_c\gamma U_{c'}$ satisfies the inequality of Proposition~\ref{hyp:orbit-size}.
\end{proposition}
\begin{proof}
We may assume $D_\gamma>N^f\mu_\gamma$, so that $G_\gamma=D_\gamma$. By Proposition~\ref{f3:prop:allowance}(ii), the formulas for $w$ and $c_SN^{kf}$ after that proposition, $\Lambda^2=\prod_\tau s_\tau^{2k}\prod_{\tau,a}r_{\tau a}^{4(\rho-a)}$ and \eqref{f3:eq:delta-normalized},
\[
 (\nu t_\gamma)^2\ge\frac{\tau_*^4M^{f\rho(2\rho+1)}}{(1+b^{-9})\prod_{\tau,a}r_{\tau a}^{4(\rho-a)}}\left(\frac{\pi^k}{(k-1)!}\right)^f\mathfrak d_E^{1/4}V_E^{k+n}\cdot\frac{d_\infty^2}{\mathfrak d\,c_G^f}\prod_\tau\Delta_\tau^{-k}.
\]
We have $\tau_*^4=b^{kf}$, $\mathfrak d_E^{1/4}V_E^{k+n}\ge2^{(k+n)f}\operatorname{rd}(E)^{-(k+n)f}$ and $r_{\tau a}\le|t_\tau|^{2\rho}\le b^{46\rho}$, so the product of the $r_{\tau a}^{4(\rho-a)}$ is at most $b^{184n^3f}$. The number $\Delta_\tau$ is the same for all elements of $U_c^0\gamma U_{c'}$: an element of $U_c^0$ fixes the frame, and right multiplication by an element of $U_{c'}$ multiplies $Z(\gamma_\tau)$ on the right by an upper unitriangular matrix. Let $p$ be the element in the definition of a near term in $U_c^0\gamma U_{c'}$, with $y$ and $y'=p_\infty^{-1}y$ as in the proof of Proposition~\ref{f3:prop:near-bounds}, so that $\|y_\tau^{-1}e_a\|,\|y_\tau'^{-1}e_a\|\le b^{6n+4}$. The entries $\langle y_\tau^{-1}e_a,y_\tau'^{-1}e_b\rangle$ of $Z(p_\tau)$ are at most $b^{12n+8}$ in absolute value, and $\Delta_\tau\le|\det Z(p_\tau)|^2\le n^{2n}b^{(24n+16)n}\le b^{50n^2}$. The quotient of the bound for $a_c(Z_\gamma)^2$ in \eqref{f3:eq:open-cell-target} by the lower bound for $(\nu t_\gamma)^2$ is therefore at most
\[
 \Bigl((1+b^{-9})\,b^{-3k/4}\,b^{184n^3+50n^2}\,2^{-n-1}\,(k-1)!\,\operatorname{rd}(E)^{k+n}\Bigr)^f\le1,
\]
because $184n^3+50n^2\le k/4$ and $(k-1)!\operatorname{rd}(E)^{k+n}\le(k\operatorname{rd}(E)^2)^k\le b^{k/4}$. The last statement follows from Proposition~\ref{f3:prop:top-unfold}(ii): the stable cut piece of $T$ is the sum over $u\in\mathcal U$ of the integrals $\mathcal A_c((u\gamma)_\infty)$, each such integral vanishes unless $U_c^0u\gamma U_{c'}$ contains a near term, the sets $U_c^0u\gamma U_{c'}$ are disjoint, and $t_{u\gamma}=t_\gamma$. Hence the norm of the stable cut piece is at most $\nu t_\gamma$ times the number of the near terms in $T$.
\end{proof}
The conditions $936n^3\le k$ and $k\operatorname{rd}(E)^2\le b^{1/4}$ hold for all sufficiently large $x$, because $n\le\sqrt x$, $x^5/2\le k\le3x^5$, $\operatorname{rd}(E)\le q_1d$ is bounded by a power of $x$ by Lemma~\ref{lem:field-parameters} and \eqref{eq:scale-choices}, and $b\ge e^{x^\varepsilon}$. The left side of \eqref{f3:eq:open-cell-target} does not depend on the choice of the Haar measure $dy$: if $dy$ is multiplied by $\theta$, then the vector $W$ with orthonormal coordinates is multiplied by $\theta^{-1/2}$ and $\mathcal A_c$ is unchanged. By Lemma~\ref{f3:lem:two-sided}(iv), the left side of \eqref{f3:eq:open-cell-target} is the density at $Z_\gamma$ of the measure $\|\mathcal A_c(g)\|_{\rm HS}^2\prod_\tau dy_B(g_\tau)$ in the coordinates $(s',Z,s)$, with respect to $ds'\,dZ\,ds$. The density includes $c_G^f$ exactly once. The formal-degree comparison identifies the remaining representation-theoretic constant with the Weyl dimension $\mathfrak d$. By Lemma~\ref{orb:lem:common-parameter}, $\mathfrak d$ is the formal degree $\prod_\tau\mathfrak d_\tau$ for $\prod_\tau dy_B$, the number in the $L^2$ inequality of Proposition~\ref{f3:prop:schur-inequality} for this measure. Proposition~\ref{f3:prop:schur-inequality} applies to fixed test functions. The following trace and averaging argument supplies the arithmetic top-cell estimate directly, including the cutoff error, under the same normalization.

\paragraph{The weighted estimate on the open cell.}
We combine a trace estimate on the frame Gram coordinates with averaging
on the frame fixer. The trace estimate is applied to the smooth uncut
Bessel vector. The absolute cutoff error is added only after this
estimate has been obtained.

\paragraph{Data and measures.}

Use the real groups, frames, vector and measures of the preceding results. Write \(G=U(J_1)\), \(U=U_1\), \(U^0=N_1\), \(R^0=U^0H_1\), \(n=\rho+1\), \(r=k+2\rho+1\), \(d_{I,\tau}=\dim I_\tau\). At each real place use \(dy_B\), quotient measure relative to the same \(du\), and the orthonormal Bessel vector \(W_\tau\) of Corollary \ref{f3:cor:normalized-bessel}. A constant Haar rescaling together with the inverse square-root rescaling of this analytic orthonormal vector leaves the integrated amplitudes unchanged, as explained in Section~\ref{f3:sec:frame-gram}. This is not a rescaling of any arithmetic map. Write \(d_\tau^B\) for the actual formal degree for \(dy_B\), \(d_\infty=\prod_\tau d_{I,\tau}\). Lemma~\ref{orb:lem:common-parameter} identifies these actual degrees with the arithmetic Weyl dimension: \(\prod_\tau d_\tau^B=\mathfrak d\).

For \(Z=F^*J_1gF\), \(F=\mathsf F\), put \(\Delta=|\det Z|^2-|\det Z_{<\rho}|^2\), and write \(v(Z)=(1-|(Z^{-1})_{nn}|^2)^{1/2}\). These are the frame products and positive radius of Lemma~\ref{f3:lem:frame-cell}. Let \(R=b^{6n+4}\). The box means \(\|y^{-1}e_a\|\le R\) for all the \(n\) frame columns. The length cut requires \(\ell_1(y)<b^{6n+2}\le R\). It is invariant under \(U H_1\). Use the reduced domain \(\mathfrak N_c\) of \ref{f3:lem:full-fixer-domains}, invariant under \(R^0\), and the actual row-tail estimate of \ref{lem:cutoff-assembly}. Throughout, \(x\) is sufficiently large for the fixed \(d,\varepsilon\).

\begin{lemma}[Derivatives of the normalized Bessel vector]\label{orb:lem:derivative-schur}

The moving cutoff requires a trace estimate in addition to the fixed-test Schur inequality. At one real place let \(\pi\) be the prescribed discrete series, \(v\) its unit selected highest weight vector in the minimal compact type. Set \(D_0=2n^2\) (local derivative order, not the target dimension). For every word \(w\) of at most \(D_0\) complex matrix units, the actual Bessel vector is smooth and its right derivative \(V_w\) is bounded and satisfies

\[
 \int_{U\backslash G}\left\|\int_G\beta(y)V_w(gy)dy_B\right\|^2d\dot g
 \le P^{2|w|}\frac{d_{I,\tau}}{d_\tau^B}\|\beta\|_2^2,\qquad P\ge b^5,
\]

for compactly supported \(L^1\cap L^2\) weights. The squared norm is invariant under left translation by \(UH_1\), by the unitary Bessel covariance.\end{lemma}

\begin{proof} The minimal-kernel corner in \ref{f3:lem:corner} shows that each unit coordinate of \(W_\tau\), under right translation, has the same matrix coefficient as \(v\); applying the corner identity to approximations of point masses proves the equality for every group element. Its cyclic representation is therefore isometric to the cyclic representation generated by \(v\) in \(\pi\). In particular the right derivatives in the Hilbert space correspond to \(v_w=d\pi(w)v\). Smooth bounded representatives are obtained as follows. The compact matrix-coefficient projector \(q\) onto the highest line of the minimal compact type has image \(\mathbb Cv\) in \(\pi\), by its multiplicity one. Choose a smooth compactly supported approximate identity \(\alpha\) with \(\langle v,\pi(\alpha)v\rangle\ne0\). Then the compactly supported smooth convolution \(\beta_0=q*\alpha*q/\langle v,\pi(\alpha)v\rangle\) fixes \(v\). Hence right convolution by \(\beta_0\) fixes the continuous bounded \(W_\tau\), first in the quotient Hilbert space and then everywhere. Differentiating this compact kernel gives smooth bounded derivatives, so the Hilbert-space identities use the actual continuous functions.

On the degree-\(s\) PBW filtration from the minimal compact type, the compact highest weights have coordinates bounded by \(\max_i|\Lambda_i|+s\): the filtration is a quotient of the tensor product with up to \(s\) adjoint factors, whose weights are zero or differences of coordinate weights. With the trace-normalized orthonormal bases \(X_a\) of the off-block real Lie algebra and \(Y_b\) of the compact part, unitarity gives

\[
 \sum_a\|d\pi(X_a)u\|^2+\sum_b\|d\pi(Y_b)u\|^2
 =\langle u,(2C_K-C_G)u\rangle .
\]

Here \(C_G\) acts by \(\|\lambda\|^2-\|\rho\|^2\) and \(C_K\) on highest weight \(\eta\) acts by \(\|\eta+\rho_c\|^2-\|\rho_c\|^2\), exactly the Casimir conventions of \ref{f3:thm:real-coefficient}(iv). With \(A=2\max_i|\lambda_i|+2r+2n^2+1\), the right side is at most \(8r A^2\|u\|^2\) for \(s\le2n^2\). A complex matrix unit is the sum of a real-form element and \(i\) times a real-form element, each of Hilbert--Schmidt norm at most one (the real-form involution is \(Z\mapsto-J_1Z^*J_1\)). Cauchy--Schwarz bounds its action by \((r+1)^4 A\). The Euclidean unitary frame change preserves this estimate. Since \(\max|\lambda_i|\le3(\kappa_\tau+r^8)\), the other ranks are polynomial in \(x\), and \(b\) dominates every fixed power of \(x\), this is at most \(b^5\) eventually. Thus \(\|v_w\|\le P^{|w|}\). Schur orthogonality for the matrix coefficients with second vector \(v_w\) gives the claimed inequality, summing over the \(d_{I,\tau}\) coordinates. Only the uncut vector has been differentiated.\end{proof}

\begin{proposition}[Averaged estimate on the Gram slice]\label{orb:prop:weighted-cell}

Suppose \(\gamma\) and a witness have both moved frames in the box of radius \(R\); suppose \(\Delta(Z(\gamma))>0\). Write

\[Q=R^{9n}/\Delta(Z(\gamma)),\qquad A_n=200000 n^4.\]

Define

\[
 \mathcal B_\tau(\gamma)=Q^{A_n}\frac{d_{I,\tau}^2}{d_\tau^B c_G(\Delta/2)^{k-1}}.
\]

For every bounded measurable weight on the product group, invariant
under the product of the pointwise frame fixers, supported on the
reduced frame box and of modulus at most one, the norm of its cut
pairing is at most \(\sqrt{\prod_\tau\mathcal B_\tau}\) plus the integral
of the norm of its full-minus-cut difference. The assertion allows
weights that do not factor over the infinite places.
\end{proposition}
\begin{proof}

\emph{The section.} The two boxed frames give \(|Z_{ab}|\le R^2\) and \(\Delta\le R^{8n}\), hence \(Q\ge R\ge8r\) and \(\Delta\ge Q^{-1}\). Let \(F'=(J_1e_0,\ldots,J_1e_{\rho-1},x_0)\) for a unit vector \(x_0\in\mathsf X\). The frames \(F,F'\) are jointly Euclidean orthonormal; their Gram blocks are \(-E,D_0,E\) where \(E\) is the last-coordinate projector and \(D_t=\operatorname{diag}(1,\ldots,1,t)\), here \(D_0\) means the diagonal matrix. Put

\[
 C(Z,Y)=-E-\tfrac12 D_0Y^{-1}EZ^{-1}D_2,\quad
 F^\vee(Z)=FC(Z,Z^*)+F'D_{v(Z)}.
\]

Here is the Gram calculation. Put \(A=Z^{-*}EZ^{-1}\). The three
Gram blocks of \((F,F')\) are \(-E,D_0,E\), and
\[
 \tfrac12(D_0AD_2+D_2AD_0)=A-EAE,
 \qquad EAE=|(Z^{-1})_{nn}|^2E.
\]
Substitution of \(C=-E-\tfrac12D_0AD_2\), together with
\(D_0^2=D_0\), \(ED_0=0\) and
\(v^2=1-|(Z^{-1})_{nn}|^2\), therefore gives
\[
 F^*J_1F^\vee=1,\qquad
 (F^\vee)^*J_1F^\vee=-A=Z^{-*}(-E)Z^{-1}.
\] The ordered bases \((FZ^{-1},F^\vee(Z^*))\) and \((F^\vee(Z),FZ^{-*})\) of \(\operatorname{span}(F,F')\) have the same Gram matrix. The unique isometry between them, identity on the remaining positive space, is the section \(\gamma_Z\). In particular

\[
 \gamma_Z F=F^\vee(Z)Z,\qquad \gamma_Z^{-1}F=F^\vee(Z^*)Z^*,\quad
 \gamma_Z F'=(FZ^{-*}-\gamma_ZF C(Z^*,Z))D_{v(Z)^{-1}}.
\]

These formulas specify the section in the prescribed frame. From \(|Z_{ab}|\le Q^2\) and \(\Delta\ge Q^{-1}\), Cramer's rule gives \(\|Z\|,\|Z^{-1}\|,v(Z)^{-1}\le Q^{8n}\). For \(P\ge Q^{9n}\) and \(\|Y-Z\|<P^{-6}\), the inverse identity and the determinant identity \(\det Y/\det Z=\det(1+Z^{-1}(Y-Z))\) give \(\|Y\|,\|Y^{-1}\|,v(Y)^{-1}\le P\) and \(\Delta(Y)\ge\Delta(Z)/2\): the three initial bounds are at most \(P/2\), the change in \(v^2\) is at most \(2P^{-4}\) against \(v^2\ge4P^{-2}\), and the change in log determinant modulus is at most \(P^{-4}\). In these coordinates differentiation gives \(\|(Y^{-1})'\|\le P^2\), \(|v'|\le P^3\), \(|(v^{-1})'|\le P^5\) for a unit real matrix increment. The section formula then gives \(\|\gamma_Y\|\le P^8\), \(\|D\gamma_Y\|\le P^{12}\): \(\|C\|\le2P^2\), \(\|C'\|\le2P^3\), the bounds for \(\gamma_YF\) and its derivative are \(3P^3,5P^4\), and those for \(\gamma_YF'\) are \(7P^6,30P^{10}\); the section fixes the orthogonal complement. These coarse constants are within the displayed powers for \(P\ge8\).

\emph{Capture of the cut support.} Suppose \(z^{-1}F\) is boxed and \(\ell_1(\gamma_Z z)\le R\). Take \(u\in U\) with \(\|u\gamma_Zz\|\le2R\); the compact factor in the definition of length can be dropped. Write \(u^{-1}F=F T_u\), with \(T_u\) upper unitriangular. The columns of \(z^{-1}\gamma_Z^{-1}F T_u\) have norm at most \(2R\), and their mixed Gram with \(z^{-1}F\) is \(Z^* T_u\). Hence \(\|T_u\|\le2nR^2\|Z^{-1}\|\le Q^{10n}\), and the nilpotent inverse series gives \(\|T_u^{-1}\|\le Q^{11n^2}\) for \(n\ge2\). Consequently \(\|z^{-1}\gamma_Z^{-1}F\|\le Q^{12n^2}\). The formula for \(\gamma_Z^{-1}F\) above now yields

\[z^{-1}F'=(z^{-1}\gamma_Z^{-1}F(Z^*)^{-1}-z^{-1}FC(Z^*,Z))D_{v(Z)^{-1}},\]

of norm at most \(Q^{40n^2}\). All negative directions are contained in the Euclidean span of \(F,F'\). In the positive/negative block decomposition of a unitary matrix of signature \((p,q)\), the norms of the two off-diagonal blocks agree, and the diagonal block norms are at most the square root of one plus the squared off-diagonal norm. Thus control of the columns on the negative subspace controls the whole operator norm, giving \(\|z\|=\|z^{-1}\|\le Q^{50n^2}\). No dependence on \(k\) enters the exponent of this capture estimate.

\emph{A compact tube.} Put \(T=P=Q^{60n^2}\). Write \(U^0\) in the Eichler coordinates \((\eta,C)\) of \ref{f3:eq:fixer-coordinates}, with \(C+C^*=-\eta^*\eta\). Let \(\mathcal H(a)=\{\|\eta\|\le a,\|C\|\le a^2\}\). The group law gives \(\mathcal H(a)\mathcal H(b)\subset\mathcal H(a+b)\), \(\|u\|\le(1+a)^2\) on \(\mathcal H(a)\), and \(\|u\|\le a\Rightarrow u\in\mathcal H(a)\) for \(a\ge1\). Dilation \((\eta,C)\mapsto(t\eta,t^2C)\) multiplies Haar by \(t^{2\rho(k+\rho)}\). Define \(\mathcal O=\mathcal H(r^2T^2)\) and \(A=\mathcal O\{g:\|g\|\le T\}\). They are compact, \(\mathcal O\) has positive finite measure, \(\|g\|\le T^{10}\) on \(A\), and every left \(U^0\) orbit has \(A\)-slice measure at most \(3\operatorname{vol}\mathcal O\). Indeed, choose a point \(y\) on that orbit with \(\|y\|\le T\) by translating a point of \(A\) by \(\mathcal O^{-1}\). If \(uy=u_1y_1\) with \(u_1\in\mathcal O\), \(\|y_1\|\le T\), then \(\|u_1^{-1}u\|\le T^2\). The slice therefore lies in \(\mathcal H((r^2+1)T^2)\), whose volume ratio to \(\mathcal O\) is at most \((1+r^{-2})^{r^2}\le e<3\). Thus the tube has uniformly bounded mass on every unipotent fiber, relative to its averaging set.

\emph{Trace on the Gram coordinates.} The quotient \(U/U^0\) is the group of upper unitriangular frame matrices, with Haar the ordinary complex strict-upper-entry measure (triangular multiplication has Jacobian one). In the Eichler coordinates of \ref{f3:eq:fixer-coordinates}, each strict-upper frame entry is its literal complex coordinate; eliminating those entries changes the remaining vector and skew coordinates only by triangular shears. The real absolute Jacobian is one. Thus this is the same product Haar used in Theorem~\ref{f3:thm:coarea}. Consequently if \(w\ge0\) is left \(UH_1\)-invariant, \(\chi\ge0\) has \(U^0\)-slice integrals at most \(K\), and the frame matrix of \(u\) has entries bounded by \(J\ge1\) whenever \(\chi(g)\chi(ug)>0\), then

\[\int_G\chi(g)w(g)dg\le K(2J)^{2n^2}\int_{U\backslash G}w(g)d\dot g.\]

To prove this, unfold along \(U\), choosing a support point in each nonempty orbit and integrating first on the \(U^0\) fibers and then on the bounded upper entries. Their product disk volume is at most \((2J)^{2n^2}\). Choose a measurable nonnegative \(U^0\) cutoff of fiber integral one, using local sections and a normalized compact fiber bump. Multiply it by the indicator of a measurable Gram set \(S\) on which \(\|Y\|,\|Y^{-1}\|,v(Y)^{-1}\le P\) and \(\Delta(Y)\ge\Delta(Z)/2\). If both \(g\) and \(ug\) occur, writing \(uF=FS_u\), the frame matrix satisfies \(S_u^*=Z(g)Z(ug)^{-1}\), so its entries are bounded by \(P^2\). Applying the current coarea theorem, the left fixer integral is one (the compact Haar is probability); inversion preserves the right fixer measure. Therefore

\[c_0\int_S\int_{H_1}\int_{U^0}w(\gamma_Y(vh)^{-1})dv\,dh\,dY\le(2P^2)^{2n^2}\int_{U\backslash G}w,\qquad c_0=c_G(\Delta(Z)/2)^{k-1}.\]

Take a scalar \(L^2\) weight \(\beta\) supported on \(\|y\|\le P^{20}\), with compact support. Let \(B_w(g)\) be the integrals of the derivatives \(V_{w_1}(gy)\) against weights \(\beta_w(y)\), constructed by adjoining letters \(((a,b),c,d)\) and multiplying the preceding weight by \((y^{-1})_{ad}y_{cb}/P^{40}\). The empty word is the desired integral and \(w_1\) retains the matrix-unit indices. All \(|\beta_w|\le|\beta|\). Along \(g'=gX\) differentiation of \(gy\) gives the expansion

\[B_w'(g)=P^{40}\sum_{((a,b),c,d)} X_{dc} B_{((a,b),c,d)w}(g).\]

For words of length at most \(2n^2\), the derivative estimate above bounds the quotient integral of \(\|B_w\|^2\) by
\[P^{4n^2}(d_{I,\tau}/d_\tau^B)\|\beta\|_2^2.\] The norm is left \(UH_1\)-invariant. Take the cube of real side \(P^{-8}\) starting at \(Z\) in its \(2n^2\) coordinates; it lies inside the section neighborhood above. For \(g(Y)=\gamma_Y(vh)^{-1}\) with \(\|v\|\le P^{20}\), the logarithmic coordinate derivative has norm at most \(P^{60}\). Thus every coordinate derivative of \(B_w(g(Y))\) is bounded by \(P^{100}\) times the sum of the norms of its at most \(r^4\) extensions. Iterating the elementary one-dimensional trace inequality

\[\|F(0)\|^2\le (2/s)\int_0^s\|F(t)\|^2dt+2s\int_0^s\|F'(t)\|^2dt,\]

with \(s=P^{-8}\), bounds the corner by the cube-integral bound times at most \([2P^8(1+(r^4P^{100})^2)]^{2n^2}\le P^{440n^2}\). This iteration takes derivatives of the extended functions, not of their variable coefficients or of a cutoff. Integrate over the fixer ball and apply the coarea inequality to each word. Including its factor \((2P^2)^{2n^2}\) and the derivative Schur factor gives the convenient bound

\[c_0\int_{H_1}\int_{\|v\|\le P^{20}}\|B_{\varnothing}(\gamma_Z(vh)^{-1})\|^2dv\,dh\le P^{2000n^2}\frac{d_{I,\tau}}{d_\tau^B}\|\beta\|_2^2.\]

This is the required trace estimate for the actual coarea measure.

\emph{Pairing and tensoring.} The two-sided fixer classification in \ref{f3:lem:frame-cell} gives \(\gamma=s_0\gamma_Zt_0^{-1}\) for \(s_0,t_0\in R^0\). Take the probability shifts \(t=t_0(vh)^{-1}\), with \(v\in\mathcal O\) uniform and \(h\in H_1\) probability Haar. On \(A\) use each column weight \(\beta_j=1_A\phi\overline{W_{\tau,j}}\) in the trace estimate. Bessel covariance at \(s_0,t\) supplies only unitary matrices constant in \(z\). Summing over columns gives

\[\mathbb E_t\left\|\int_A\phi(z)W_\tau(\gamma tz)\otimes W_\tau(tz)^*dz\right\|_{HS}^2\le\int|\phi|^2d\nu_A,\]

where \(d\nu_A=P^{2000n^2}(d_{I,\tau}/d_\tau^B)1_A\|W_\tau\|^2dz/(c_0\operatorname{vol}\mathcal O)\). The tube slice bound and the preceding unfolding with \(J=P^{20}\) give \(\int_A\|W_\tau\|^2\le3\operatorname{vol}\mathcal O(2P^{20})^{2n^2}d_{I,\tau}\). Hence \(\nu_A(G)\le\mathcal B_\tau\): the exponent before replacing \(P\) by \(Q^{60n^2}\) is at most \(2084n^2\), and \(60\cdot2084<200000\). Tensor these bounded operators over all places. They are contractions from the product \(L^2\) space of the \(\nu_A\) to the Hilbert space of the shifted matrix-valued outputs, by the Hilbert tensor-product norm; finite sums of products are dense. Thus a non-factorizing weight \(|\phi|\le1\) is permitted. In particular take the reduced-domain indicator, which is left \(\prod R^0\)-invariant. For every supported shift, if the shifted cut integrand is nonzero, \(z^{-1}F\) is boxed and \(\ell_1(\gamma_Z(vh)^{-1}z)\le R\). The capture bound applied to \((vh)^{-1}z\) puts \(v^{-1}z\) in the ball of radius \(T\), hence \(z\in A\). At a choice of shifts with full-pairing norm at most \(\sqrt{\prod\mathcal B_\tau}\), replace the full kernel by the cut kernel on the product tube. Since the cut is supported there, translate back and bound the difference by its nonnegative integral over the entire group. For the orientation of \(\mathcal A_c(\gamma_\infty)\) use \(\gamma^{-1}\) and take adjoints; \(Z(\gamma^{-1})=Z(\gamma)^*\) and \(\Delta\) is unchanged. The cutoff error is finite by Lemma~\ref{lem:cutoff-assembly}. This proves the assertion.\end{proof}

\begin{proposition}[The arithmetic top-cell bound]\label{orb:prop:arithmetic-top}
At the prescribed scales, for sufficiently large \(x\), the stable
cut piece of every agreeing top-cell double coset satisfies
\[
 \|F_T^\flat(c,c')\|_{\rm HS}
 \le \nu\sum_{\substack{\gamma\text{ near}\\\gamma\in T}}t_\gamma.
\]
The sum has the same indexing convention as the stable cut pieces in
Proposition~\ref{f3:prop:top-unfold}.
\end{proposition}
\begin{proof}
The range of Proposition~\ref{f3:prop:threshold} is already covered
there. Consider a double coset in its complementary range.

In a contributing smaller double coset \(U_c^0\gamma U_{c'}\) choose a near representative. The existence of a near representative whenever its cut integral is nonzero follows from \ref{f3:prop:top-unfold} and the partition of unity. The cut integral is unchanged by replacing \(\gamma\) by such a representative, using left fixer invariance of the reduced domain and the level invariance of the vector at the right. The two moved frames satisfy the box with \(R=b^{6n+4}\) by \ref{f3:prop:near-bounds}. The arithmetic identity \ref{f3:eq:delta-normalized} is crucial:

\[\prod_\tau\Delta_\tau=\prod_\tau s_\tau^2\,D_\gamma,\qquad s_\tau\ge N^{-n}\ge b^{-50n^2},\qquad D_\gamma=|\operatorname{Nm}_{F/\mathbb Q}g_\gamma|\ge1.\]

The last inequality uses the actual integral frame discriminant, \ref{f3:lem:discriminant}, not a lower bound at each real place. It follows that

\[\prod_\tau Q_\tau\le b^{(154n^2+36n)f}\le b^{200n^2f},\qquad \prod_\tau Q_\tau^{200000n^4}\le b^{40000000n^6f}\le b^{kf/8}.\]

The final inequality holds eventually since \(k\ge x^5/2\) and \(n\le2\sqrt x\). No change to the previous error budget or any weakened rank target is needed. By Lemma~\ref{orb:lem:common-parameter}, the bound of Proposition~\ref{orb:prop:weighted-cell} therefore gives

\[c_G^f\prod_\tau\Delta_\tau^{k-1}\prod_\tau\mathcal B_\tau\le 2^{(k-1)f}b^{kf/8}d_\infty^2/\mathfrak d.\]

The quotient of this bound for \(\prod_\tau\mathcal B_\tau\) by the
lower bound for \((\nu t_\gamma)^2\) in
Proposition~\ref{f3:prop:open-cell-target} is at most
\[
 \left((1+b^{-9})b^{-7k/8}b^{184n^3+50n^2}
       2^{-n-1}(k-1)!\operatorname{rd}(E)^{k+n}\right)^f.
\]
For sufficiently large \(x\),
\(184n^3+50n^2\le k/4\) and
\((k-1)!\operatorname{rd}(E)^{k+n}\le b^{k/4}\).
The expression is consequently at most \(b^{-kf/8}\), with further
slack, since \((1+b^{-9})2^{-n-1}\le1\).
It follows that
\[
 \sqrt{\prod_\tau\mathcal B_\tau}
 \le b^{-kf/16}\nu t_\gamma\le\tfrac12\nu t_\gamma.
\]
This comparison uses Proposition~\ref{f3:prop:allowance}, the same
\(\Lambda,c_G,s_\tau\), and the stated moment window. Its proof does
not use the open-head energy estimate.

For the cut error, repeat the nonnegative unfolding in Proposition~\ref{f3:prop:top-unfold}(i) with the norm of the full-minus-cut difference in place of the matrix kernel. Unitarity of the Bessel covariance preserves this norm, so the actual row-tail lemma bounds its unfolded integral by \(\nu b^{-k^3f}/2\). In the remaining discriminant range \(G_\gamma=D_\gamma\). Since \(n_p=I/(d_\infty N^{kf})\le I\le D_{\rm mom}\) and \(D_\gamma\le b^{270n^2f}\), the definition of \(t_\gamma\) gives \(t_\gamma\ge b^{-k^3f}\): indeed \(Q_\gamma\le b^{(44\rho+270n^2)f}\) and \((44\rho+270n^2)k/2\le k^3\) eventually. Thus the actual error is at most \(\nu t_\gamma/2\). Adding yields \(\|\mathcal A_c(\gamma_\infty)\|_{HS}\le\nu t_\gamma\). Summing the disjoint contributing smaller double-coset pieces by Proposition~\ref{f3:prop:top-unfold}(ii), each represented by a near term, gives the asserted inequality. Absolute convergence follows from the existing row-tail lemma. \end{proof}

\endgroup

\endgroup

\begin{proposition}[Rational orbit estimates]\label{hyp:orbit-size}
Use the weights $t_\gamma$ and $Q_\gamma$ of \eqref{f3:eq:size-weights} and the conditions of Theorem~\ref{f3:thm:size-schur}. At the prescribed scales, for sufficiently large $x$, if $T\subset\mathcal G(c,s,c')$ is a stable set of agreeing elements in the top cell with $D_\gamma>C^\sharp N^f\mu_\gamma$, where $C^\sharp$ is as in Proposition~\ref{f3:prop:threshold} (under its parameter conditions), then
\[
 \|F_T^\flat(c,c')\|_{\rm HS}\le\nu\sum_\gamma t_\gamma,
\]
where $\gamma$ ranges over the near terms in $T$.
\end{proposition}
\begin{proof}
Apply Proposition~\ref{orb:prop:arithmetic-top} to the double cosets
constituting $T$. The bound sums over their disjoint near pieces;
absolute convergence is supplied by Lemma~\ref{lem:cutoff-assembly}.
\end{proof}
Under these hypotheses, Theorem~\ref{f3:thm:pair-gain} gives the pair-discriminant bound, and Theorem~\ref{f3:thm:frame-count} gives the frame count. For an arbitrary stable set of agreeing elements of positive cell rank, split it into the regime of the proposition and its complement. Theorem~\ref{f3:thm:size-schur}(i) and Proposition~\ref{f3:prop:threshold} bound the complement and Proposition~\ref{hyp:orbit-size} bounds the first regime. The triangle inequality yields the same stable cut-piece bound for the entire set.

Proposition~\ref{f3:prop:open-cell-target} gives a sufficient scalar estimate for the remaining top-cell pieces, with its stated coverage of the near terms. The sum in this estimate is over double cosets of the pointwise frame stabilizers, rather than over rational elements. Proposition~\ref{rsix:hyp:orbital-binding} gives the identifications of the lattices, class points and cutoff used in these estimates.

\begin{lemma}[Pair summation]\label{lem:orbit-pair-sum}
Under the parameter conditions of Proposition~\ref{hyp:orbit-size} and \eqref{eq:moment-window}, The sum of $t_\gamma t_{\gamma'}$ over ordered pairs of near agreeing terms of positive cell rank in the same block that do not lie in a common positive link is at most $b^{-kf}I$. The sum over pairs in a common positive link with meet norm at least $z\ge1$ is at most $(b^{2f}/z)^kD_{\rm mom}$.
\end{lemma}
\begin{proof}
Since $M\le b^{23}$, \eqref{f3:eq:gauge-bound} gives
\[
 Q_\gamma\le b^{(270n_B^2+106n_B)f}\le b^{n_B^3f}.
\]
The lower bound $M\ge2b^{18}$, Theorem~\ref{f3:thm:pair-gain} and Proposition~\ref{f3:prop:link-cells} imply
\[
 1\le d_{12}\le b^{(n_B^3-18q)f},\qquad 18q\le n_B^3,\qquad l\le n_B^3.
\]
For each $c$, label and common lattice $L_0$, count the ordered pairs by squaring the bound on the number of terms. The parameter inequality $k\ge4\cdot10^5 n_B^9$ holds for sufficiently large $x$ by Lemma~\ref{lem:scale-bounds}. Hence
\[
 b^{4000 n_B^6(l+1)f}\le b^{10^5 n_B^9 f}\le\tau_*.
\]
Each ordered pair determines its common lattice and label. Summing the bound on each fiber gives, at a fixed corank $l$,
\begin{align*}
 \sum_{\text{pairs of corank }l}d_{12}^{-k}
 &\le |\bar R_0|\tau_*\sum_{c\in\mathcal C_X}\sum_{L_0}d(L_0)^{-k}\\
 &\le n_p\tau_*^{l+2}.
\end{align*}
The inner sum has the rank and cutoff of Theorem~\ref{f3:thm:lattice-count}. If $(\eta_0d_{12})^2\le Q_\gamma Q_{\gamma'}$ and both $D_j,D_{j'}\le D_*$, then
\begin{align*}
 t_\gamma t_{\gamma'}&=\frac{\tau_*^4\sqrt{D_jD_{j'}}}{n_p(Q_\gamma Q_{\gamma'})^{k/2}}
 \le\frac{\tau_*^4D_*}{n_p\eta_0^k}d_{12}^{-k},\\
 \sum_{\text{pairs of corank }l}t_\gamma t_{\gamma'}&\le\frac{\tau_*^{l+6}D_*}{\eta_0^k}.
\end{align*}
For pairs outside a common positive link with $q=0$, both terms have $j<n_B$ and $l=0$ by Proposition~\ref{f3:prop:link-cells}(iii). Taking $D_*=I/\tau_*^{16}$ gives the bound $I/\tau_*^{10}$. For the other pairs, at a fixed corank $l$, $q\ge\max(1,l-1)$, so one may take $\eta_0=(M/2)^{f\max(1,l-1)}$. Put $z_*=\tau_*(2/M)^{kf}\le1$. The estimate at any such corank is at most
\begin{align*}
 \tau_*^7 z_* D_{\rm mom}
 &\le\tau_*^8(2/M)^{kf}(M/b^6)^{kf}I\\
 &\le\tau_*^8 b^{-5kf}I=\tau_*^{-12}I.
\end{align*}
There are at most $n_B^3+1\le\tau_*$ coranks. Adding these estimates gives $I(\tau_*^{-10}+\tau_*^{-11})\le b^{-kf}I$. For a common positive link take $\eta_0=z$ and $D_*=D_{\rm mom}$. The two coranks $l=0,1$ give at most $2\tau_*^7D_{\rm mom}/z^k\le\tau_*^8D_{\rm mom}/z^k$.
\end{proof}

\begin{proposition}[Square comparison]\label{prop:square-moment}
Assume the hypotheses of Lemma~\ref{lem:orbit-pair-sum}. For any $\Omega\subseteq H$ containing no reduction of $\zeta R$ for a nonidentity rational integral scalar $\zeta$ of norm one,

\begin{align}
 \left(\sum_{s\in\Omega}\|E_s\|_{\rm HS}^2\right)^{1/2}
 &\le\sqrt{\mathscr L(\Omega)}+b^{-15}\sqrt I,\label{eq:square-moment}\\
 \mathscr L(\Omega)&\le(b^{2f}/z)^kD_{\rm mom}
 \quad\text{if }\operatorname{meetNorm}(s)\ge z\ (s\in\Omega).\label{eq:meet-moment}
\end{align}
\end{proposition}
\begin{proof}
Proposition~\ref{f3:prop:nonagreeing} gives zero for both the full and cut amplitudes of each nonagreeing double orbit $U_c\gamma U_{c'}$. Proposition~\ref{f3:prop:zero-cell} identifies the agreeing zero-cell terms with the scalar Bessel cosets. Under the scalar exclusion, the remaining blocks of $B_s-r_\psi(s)$ are the normalized $F_{\rm rem}$ blocks. The cutoff estimate gives
\begin{align*}
 \mathscr M(F_{\rm rem}-F_{\rm rem}^\flat;\Omega)
 &\le\nu^{-2}\sum_{c\in\mathcal C_X}\sum_{s\in\Omega}
       \left(\sum_{c'\in\mathcal C_X}\|F_{\rm rem}-F_{\rm rem}^\flat\|_{\rm HS}\right)^2\\
 &\le\tfrac14 I b^{23r^2 f-2k^3 f}\le b^{-40}I.
\end{align*}
We used $|H|\le M^{r^2 f}$ and $|\mathcal C_X|\le I$. Decompose a cut block as $a_0+\sum_\lambda a_\lambda$, where $a_0$ collects terms of zero discriminant and $\lambda$ ranges over positive links of the block. Expanding its squared norm gives
\[
 \left\|a_0+\sum_\lambda a_\lambda\right\|^2
 \le\sum_\lambda\|a_\lambda\|^2+\nu^2\sum_{\substack{\gamma,\gamma'\text{ in block}\\\text{no common positive link}}}t_\gamma t_{\gamma'}.
\]
Sum over blocks and use Lemma~\ref{lem:orbit-pair-sum}. The term residue identifies the block in the residue sum, so each pair enters the count once. We obtain
\[
 \mathscr M(F_{\rm rem}^\flat;\Omega)\le\mathscr L(\Omega)+b^{-kf}I.
\]
Squaring the size bound on each positive-link piece and summing instead over pairs in that link gives \eqref{eq:meet-moment}. Absolute convergence and the nonnegative pair bounds justify the sums by finite exhaustion. Minkowski's inequality now gives
\begin{align*}
 \sqrt{\mathscr M(F_{\rm rem};\Omega)}
 &\le\sqrt{\mathscr L(\Omega)+b^{-kf}I}+b^{-20}\sqrt I\\
 &\le\sqrt{\mathscr L(\Omega)}+(b^{-kf/2}+b^{-20})\sqrt I\\
 &\le\sqrt{\mathscr L(\Omega)}+b^{-15}\sqrt I.
\end{align*}
\end{proof}

\begin{proposition}[Subgroup moments]\label{prop:subgroup-moment}
Assume the hypotheses of Proposition~\ref{prop:square-moment}. Suppose the reduced Bessel frame has its prescribed diagonal-one isotropic action. Then, for $i\in\{0,1\}$,
\[
 \sum_{s\in R_BH_i}\|E_s\|_{\rm HS}^2\le b^{-12}I.
\]
\end{proposition}
\begin{proof}
An element of $R_BH_i$ has Bessel component at $p_{1-i}$. A scalar Bessel term in this subgroup must have $\zeta\equiv1$ at the $f$ chosen places above $p_{1-i}$, by the diagonal-one action. If $\zeta\ne1$, then
\[
 p_{1-i}^f\le|\operatorname{Nm}_{E/\Q}(\zeta-1)|
 =\prod_{\tau\in\Phi}|\tau(\zeta)-1|^2\le 2^{2f},
\]
contrary to $p_{1-i}\ge b^{10}$. The two conjugate frame components at every place above $p_{1-i}$ meet, so their product of norms is at least $p_{1-i}^{2f}$. Since $p_{1-i}^2\ge M/b$, \eqref{eq:meet-moment} gives
\begin{align*}
 \mathscr L(R_BH_i)&\le(b^2/p_{1-i}^2)^{kf}D_{\rm mom}\\
 &\le(b^3/M)^{kf}(M/b^6)^{kf}I=b^{-3kf}I\le b^{-30}I.
\end{align*}
Equation~\eqref{eq:square-moment} bounds the centered squared norm by $4b^{-30}I\le b^{-12}I$.
\end{proof}

\subsection{Local norm fibers and the open energy}\label{sec:open-energy}
The open-link estimate requires a disintegration of the local norm form even at the zero fiber. The following Fourier calculation specifies the measure that enters such a disintegration.
\begin{lemma}[Disintegration of the norm form]\label{lem:norm-fiber-measure}
Let $L'/K'$ be an unramified quadratic extension of nonarchimedean local fields, or the split quadratic algebra, with involution $x\mapsto\bar x$. Give their integer rings volume one, choose a character $\chi$ of conductor $\mathcal O_{K'}$, and let $q(x)=\sum_{j=1}^k\bar x_jx_j$ on $(L')^k$, $k\ge2$. For each $a\in K'$ there is a unique Radon measure $\mu_a$ on $q^{-1}(a)$ whose integrals of compactly supported continuous functions depend continuously on $a$ and which disintegrates Haar measure along $q$. For a Schwartz--Bruhat function $F$,
\[
 \int F(x)d\mu_a(x)=\int_{K'}\left(\int_{(L')^k}F(x)\chi(zq(x))\,dx\right)\chi(-za)\,dz,
\]
with absolute convergence of the outer integral.
\end{lemma}
\begin{proof}
Write $\pi$ for the uniformizer of $K'$, $Q_*=|\mathcal O_{K'}/\pi|$, and $\mathcal L=\mathcal O_{L'}^k$. It suffices initially to consider the indicator of a coset $x_0+\pi^a\mathcal L$. If this coset omits zero, $x_0$ has a coordinate with valuation less than $a$. For $v(z)=-t$ with $t$ sufficiently large, translation by a vector $y\in\pi^a\mathcal L$ with $v(y)>a$ gives
\[
 q(x+y)-q(x)=\operatorname{Tr}_{L'/K'}(\bar x y)+q(y).
\]
Choose $y$ in one coordinate with $v(y)=t-v(x_{0,j})-1$, using the perfect integral trace pairing to make $\chi(z\operatorname{Tr}(\bar x_0y))\ne1$. Then $zq(y)$ and $z\operatorname{Tr}(\overline{x-x_0}y)$ are integral for large $t$. The integral over the coset equals itself times this nontrivial character, and hence vanishes.

For the coset containing zero, rescale to $\mathcal L$. For $u\in\mathcal O_{K'}^\times$ put
\[
 G_t:=\int_{\mathcal O_{L'}}\chi(\pi^{-t}u\bar x x)\,dx.
\]
Taking the product with its conjugate and substituting $x=y+h$ yields
\begin{align*}
 |G_t|^2&=\int_{\mathcal O_{L'}}\chi(\pi^{-t}u\bar h h)
    \int_{\mathcal O_{L'}}\chi(\pi^{-t}u\operatorname{Tr}(\bar y h))dy\,dh\\
 &=\int_{\pi^t\mathcal O_{L'}}dh=Q_*^{-2t}\qquad(t\ge0).
\end{align*}
The same trace calculation holds in the split algebra. Products over $k$ coordinates bound the absolute Fourier transform by $O_F(|z|^{-k})$, so its integral in $z$ converges. Fourier inversion, first over balls $B\subset K'$ with annihilator $B^\perp$, gives for the pushforward measure $\lambda=q_*(Fdx)$
\[
 \int_B\widehat\lambda(z)\chi(-za)dz=\operatorname{vol}(B)\lambda(a+B^\perp).
\]
As $B$ increases to $K'$, the left side converges uniformly to a continuous function $D_F(a)$. If $F\ge0$, then $D_F\ge0$. Fourier inversion against locally constant compactly supported test functions shows $\lambda=D_F(a)da$. The bound $|D_F(a)|\le\|F\|_\infty D_{\one_C}(a)$ for a compact open $C$ containing the support extends these positive functionals to $C_c((L')^k)$ by uniform approximation. The Riesz representation theorem gives $\mu_a$, with continuous integrals in $a$. For a test function supported away from the fiber at a fixed $a$, its fiber integral vanishes on an open neighborhood of $a$, since the pushforward has no mass there and the density is continuous. This proves support for every $a$, including zero. Uniqueness follows from equality of the continuous fiber integrals almost everywhere. Iterated disintegration gives the product version.
\end{proof}

For the finite-head sum, the open normal form writes every contributing term as $u^{-1}w_{\mathbf p}\sigma u'$. The head coordinates $p_a$ are ratios of consecutive nonzero integral minors. The set of integral elements with $|\tau(\delta)|^2\le b^{270n_B^2}$ for all $\tau\in\Phi$ is finite because $\mathcal O_E$ is a lattice in $\C^f$. Thus under this minor bound all the pivots and the last coordinate $t$ lie in a fixed finite set of ratios $\mathcal A$. At primes outside the supports of these ratios and the frame denominators, Lemma~\ref{lem:open-floor} proves integrality of the normal form. The open energy calculation can then use the same local floor measures, including the fiber measure of Lemma~\ref{lem:norm-fiber-measure}, for every head.

\subsection{The global frequency sum and successive summation}\label{sec:global-frequency}
Use the additive measures and Fourier scales of Section~\ref{sec:fourier-scale}.

\begin{lemma}[Height sum]\label{lem:frequency-height}
For $y\in E$ put $\mathfrak b_y=\{a\in\mathcal O_E:ay\in\mathcal O_E\}$ and $H_E(y)=\operatorname{Nm}(\mathfrak b_y)\prod_{\tau\in\Phi}\max(1,|\tau(y)|)^2$. Then
\[
 \sum_{y\in E}H_E(y)^{-3}\le(64\cdot38\cdot4)^f.
\]
\end{lemma}
\begin{proof}
For each nonzero integral ideal $\mathfrak b$, the quotient $\mathfrak b^{-1}/\mathcal O_E$ has $\operatorname{Nm}\mathfrak b$ elements. In each coset use half-open squares of side $1/2$ in each of the $f$ complex coordinates. Two elements of the coset in the same product of squares have difference $u\in\mathcal O_E$ with $|\tau(u)|<1$ for every $\tau$. The norm identity $|\operatorname{Nm}u|=\prod_{\tau\in\Phi}|\tau(u)|^2$ forces $u=0$. The lower-left corners of these squares lie in $(\frac12\Z[i])^f$. In one complex coordinate there are at most $25t^2$ such corners in the disk of radius $t\ge1$ (count them in the containing square). Therefore
\[
 \sum_{z\in\frac12\Z[i]}\max(1,|z|)^{-6}
 =6\int_1^\infty t^{-7}\#\{z\in\tfrac12\Z[i]:|z|\le t\}\,dt
 \le150\int_1^\infty t^{-5}dt<38.
\]
For a corner $z$ and $y$ in its square, $\max(1,|z|)\le 2\max(1,|y|)$; thus one coset contributes at most $(64\cdot38)^f$ to the archimedean sum. Summing over the cosets for each denominator ideal gives
\begin{align*}
 \sum_{y\in E}H_E(y)^{-3}
 &\le (64\cdot38)^f\sum_{0\ne\mathfrak b\subseteq\mathcal O_E}(\operatorname{Nm}\mathfrak b)^{-2}\\
 &\le (64\cdot38)^f\zeta(2)^{2f}\le(64\cdot38\cdot4)^f.
\end{align*}
The middle bound follows by grouping the Euler factors above each rational prime.
\end{proof}

Let $T$ now be any finite conjugation-stable set of finite places containing the places of $M$, and $E_T=\{y\in E:y\text{ integral off }T\}$. For $y\in E_T\setminus\{0\}$ define $g_T(y)=\prod_{w\in T}|y|_w^{-1}$ and $d_T(y)=\prod_{w\in T}\max(1,|y|_w)$. On the multiplicative group of $A_T$ use the same formulas. Write $d_j(u)=u^j\min(1,u)^6$ for $u\ge0$.

\begin{lemma}[Damped frequency sum]\label{lem:damped-frequency}
Let $j>0$, $B_0\ge1$, $c_\tau\in\C^\times$, and $x_\tau\in\mathbb R$ with $|c_\tau|^{-1}\le |x_\tau|\le B_0$ for $\tau\in\Phi$. For every subset $Y\subseteq E_T\setminus\{0\}$, and sufficiently large $b$,
\[
 \sum_{y\in Y}\frac{g_T(y)^{j/2}}{d_T(y)^3}
 \prod_{\tau\in\Phi}d_j(|c_\tau\tau(y)|^{-1})
 \le (bB_0^2)^{3f}\prod_{\tau\in\Phi}|x_\tau|^j.
\]
\end{lemma}
\begin{proof}
Here $d_T(y)=\operatorname{Nm}\mathfrak b_y$, and the product formula gives $g_T(y)\le\prod_{\tau\in\Phi}|\tau(y)|^2$. Put $v_\tau=|\tau(y)|$ and $a_\tau=|c_\tau|^{-1}$. For each $\tau\in\Phi$,
\begin{align*}
 d_j(a_\tau/v_\tau)v_\tau^j
 &=a_\tau^j\min(1,a_\tau/v_\tau)^6\\
 &\le |x_\tau|^j B_0^6\max(1,v_\tau)^{-6}.
\end{align*}
Multiplying over $\Phi$ and dividing by $d_T(y)^3$ bounds the summand by $B_0^{6f}H_E(y)^{-3}\prod_{\tau\in\Phi}|x_\tau|^j$. Lemma~\ref{lem:frequency-height} proves the estimate, since $64\cdot38\cdot4\le b^3$.
\end{proof}

\begin{lemma}[One-sided Poisson summation]\label{lem:positive-poisson}
For $r_\tau>0$, put $a_r(y)=((r_\tau\tau(y))_{\tau\in\Phi},y_T)$ and $c_r=V_E\prod_{\tau\in\Phi}r_\tau^{-2}$. On $\C^\Phi\times A_T$ use the character
\[
 \chi_T(\xi z)=\prod_{\tau\in\Phi}\exp\bigl(2i\operatorname{Im}(\xi_\tau z_\tau)\bigr)\,\psi_T(\xi_T z_T).
\]
Equivalently the archimedean factor is $\prod_{\tau\in\Phi}\exp(\xi_\tau z_\tau-\overline{\xi_\tau z_\tau})$. Write $\widehat F$ for integration against this character and put
\[
 \xi_r(y)=\bigl((2\pi i\tau(y)/(r_\tau\tau(\Delta_E)))_{\tau\in\Phi},y_T\bigr).
\]
Suppose $F\ge0$ is integrable, lower semicontinuous at $a_r(y)$ for $y$ in a finite set $Y\subset E_T$, and $\sum_{y\in E_T\setminus\{0\}}|\widehat F(\xi_r(y))|\le L_0$. Then $\sum_{y\in Y}F(a_r(y))\le c_r(\int F+L_0)$.
\end{lemma}
\begin{proof}
On $\mathbb A_E$ put $G(z)=1_{\mathrm{integral\ off\ }T}(z_f)F((r_\tau z_\tau)_{\tau\in\Phi},z_T)$. The integral of $G$ equals $c_r\int F$. Under the usual trace character, the dual of $E\backslash\mathbb A_E$ consists of the characters indexed by $y/\Delta_E$ with $y\in E$. This follows by prescribing the archimedean character on a fractional ideal contained in the kernel of the finite character, using its trace dual, and using density of $E$ in the finite adeles. The codifferent condition gives the exact Fourier coefficients (with the common sign convention of the finite character):
\[
 \widehat G(y/\Delta_E)=
 \begin{cases}c_r\widehat F(\xi_r(y)),&y\in E_T,\\0,&y\notin E_T.\end{cases}
\]
Indeed, translation by an integral adele off $T$ leaves $G$ invariant and makes the Fourier coefficient vanish unless $y$ is integral there. On the remaining coordinates substitute $u_\tau=r_\tau z_\tau$ in the trace character. Consequently
\[
 \sum_{y\in E}|\widehat G(y/\Delta_E)|\le c_r(\int F+L_0).
\]
The nonnegative periodization $P(z)=\sum_{y\in E}G(z+y)$ belongs to $L^1(E\backslash\mathbb A_E)$ by Tonelli's theorem. Its Fourier series converges absolutely and uniformly to a continuous function $P_0$, which equals $P$ almost everywhere by uniqueness of Fourier coefficients on the compact quotient. Lower semicontinuity at each $y\in Y$ implies $\sum_{y\in Y}G(z+y)$ is lower semicontinuous at zero. Since $P\ge\sum_{y\in Y}G(z+y)$, a strict inequality $P_0(0)<\sum_{y\in Y}G(y)$ would give an open neighborhood of zero of positive measure on which $P_0<P$. Thus $\sum_{y\in Y}F(a_r(y))\le P_0(0)$, proving the claim.
\end{proof}

\subsubsection{A summation lemma for the floor kernels}
Set $K_*=k-n_B^7$, $X_\tau=|t_\tau|^{2\rho+1}/(MN)$, and let $\mathcal V_*>0$ be the real volume factor in the floor estimates. Define
\begin{align*}
 \mathcal D_*&=\prod_{\tau\in\Phi}\mathcal V_* X_\tau^{K_*},\\
 \beta(\xi)&=b^{2001n_B^9 f}\frac{g_T(\xi_T)^{K_*/2}}{d_T(\xi_T)^3}
    \prod_{\tau\in\Phi}\mathcal V_* d_{K_*}(|\xi_\tau|^{-1}).
\end{align*}
For a head $p=(p_0,\ldots,p_{i-1})$ in $(\C^\Phi\times A_T)^i$ with invertible components put $\delta_j(p)=\prod_{0\le a<j}p_a$, and define
\[
 \Lambda_i(p)=\prod_{1\le j\le i}\left[
 1_{\delta_j(p)_T\in R_T}g_T(\delta_j(p)_T)^{n_B^6/2}
 \prod_{\tau\in\Phi}1_{|\delta_j(p)_\tau|\le b^{60n_B^2}}
 \max(1,|\delta_j(p)_\tau|^{-1})^{n_B^6}\right].
\]
An empty head has weight one. The following lemma separates the global counting and summation from the local orbital-integral comparisons.

\begin{proposition}[Global floor summation]\label{prop:global-floor-sieve}
Let $\mathcal A\subset E^\times$ be finite with all its elements units off $T$. Let $J_i(p,q)$ be kernels on pairs of length-$i$ heads, $0\le i\le n_B$, and assume:
\begin{enumerate}[label=(\roman*)]
 \item For $p,q$ of length $i$, the function $x\mapsto J_{i+1}(p[x],q[x])$ is integrable, with integral $J_i(p,q)$, and its Fourier transform at componentwise invertible $\xi$ has modulus at most $\beta(\xi)\Lambda_i(p)\Lambda_i(q)$.
 \item $J_{n_B}$ is continuous at the sampled heads (and their variable common suffixes), and its restriction to heads with the same final entry is positive semidefinite. The iterated common-suffix integrals admit the lower semicontinuous nonnegative representative given by Fatou's lemma at sampled rational points.
 \item $|J_0|\le B_*$.
 \item For $i<\rho$, if the entries $p_i,q_i$ differ in every component, then
 \[
 |J_{i+1}(p,q)|\le\beta(\xi)\Lambda_{i+1}(p)\Lambda_{i+1}(q),
 \quad \xi_\tau=p_{i,\tau}^{-1}-q_{i,\tau}^{-1},\quad
 \xi_T=M^{-1}(p_{i,T}^{-1}-q_{i,T}^{-1}).
 \]
\end{enumerate}
Write $\widetilde p=((r_{\tau a}\tau(p_a))_{\tau\in\Phi},p_{a,T})_{0\le a<i}$ for a rational head $p\in\mathcal A^i$. For every $U_0\subseteq\mathcal A$,
\[
 \sum_{t\in U_0}\sum_{p,q\in\mathcal A^\rho}
 J_{n_B}(\widetilde p[a_{r_\rho}(t)],\widetilde q[a_{r_\rho}(t)])
 \le\mathcal C_{n_B}(B_*+b^{2403n_B^9 f}\mathcal D_*).
\]
\end{proposition}
\begin{proof}
For any $0\le i\le\rho$ and $c_\tau$ with $|c_\tau|^{-1}\le |t_\tau|/M$, Lemma~\ref{lem:damped-frequency} applies to the arguments $(c_\tau\tau(y)/r_{\tau i},y_T)$, since
\[
 r_{\tau i}|c_\tau|^{-1}\le X_\tau\le b^{23(2\rho+1)}.
\]
In the damping factor its loss is at most $b^{f(3+138(2\rho+1))}\le b^{n_B^9f}$. Thus

\begin{equation}\label{eq:freq-budget}
 \sum_{y\in E_T\setminus\{0\}}\beta((c_\tau\tau(y)/r_{\tau i})_{\tau\in\Phi},y_T)
 \le\epsilon_*=b^{2002n_B^9 f}\mathcal D_*.
\end{equation}
We next count heads with nonzero weight. Write $c_{j\tau}=\prod_{0\le a<j}r_{\tau a}$ and $\delta_j=\prod_{0\le a<j}p_a\in E^\times$. Such a head has integral $\delta_j$ off $T$ and at $T$, and hence $\delta_j\in\mathcal O_E$. Also
\[
 c_{j\tau}^{-1}\le N^j\le b^{60n_B^2},\qquad
 |\tau(\delta_j)|\le b^{60n_B^2}c_{j\tau}^{-1}\le R_0=b^{120n_B^2}.
\]
The product formula gives
\[
 g_T(\delta_j)^{1/2}\prod_{\tau\in\Phi}\max(1,|c_{j\tau}\tau(\delta_j)|^{-1})
 \le\prod_{\tau\in\Phi}\max(|\tau(\delta_j)|,c_{j\tau}^{-1})\le R_0^f.
\]
Each integral $\delta_j$ in that box has a distinct product of half-unit squares by the argument of Lemma~\ref{lem:frequency-height}, so there are at most $(4R_0+3)^{2f}$ choices. The map $p\mapsto(\delta_1,\ldots,\delta_i)$ is injective. Therefore, with $S_i=\sum_{p\in\mathcal A^i}\Lambda_i(\widetilde p)$,
\begin{align*}
 S_i&\le (4R_0+3)^{2fi}R_0^{fn_B^6 i}\le b^{130n_B^9 f},\\
 \mathcal C_i&\ge b^{-i(1+92\rho)f}\ge b^{-100n_B^2f},\qquad S_i^2\le b^{400n_B^9 f}\mathcal C_i.
\end{align*}
The second line uses $V_E\ge b^{-f}$ and $r_{\tau a}\le b^{46\rho}$.

Put $F_i(x)=\sum_{p,q\in\mathcal A^i}J_{i+1}(\widetilde p[x],\widetilde q[x])$ and $D_{i+1}=\sum_{t\in\mathcal A}F_i(a_{r_i}(t))$, with $D_0=J_0$. Positivity of the last kernel implies $F_\rho\ge0$. For $i<\rho$, the integral rule expresses $F_i$ as the integral of the sum of the last kernels over identical suffixes in both arguments, so $F_i\ge0$ as well. The integrals and Fourier coefficients satisfy
\[
 \int F_i=\sum_{p,q\in\mathcal A^i}J_i(\widetilde p,\widetilde q),
 \qquad |\widehat F_i(\xi)|\le\beta(\xi)S_i^2.
\]
Apply Lemma~\ref{lem:positive-poisson} with $r_\tau=r_{\tau i}$. The scalar in its frequency satisfies $|2\pi i/\tau(\Delta_E)|^{-1}=|t_\tau|/M$, so \eqref{eq:freq-budget} yields
\[
 D_{i+1}\le C_i\left(\sum_{p,q\in\mathcal A^i}J_i(\widetilde p,\widetilde q)+\epsilon_*S_i^2\right).
\]
For $i\ge1$, the sum with equal last entries equals $D_i$. If the last entries are distinct $t,s\in\mathcal A$, put $y=M^{-1}(t^{-1}-s^{-1})\in E_T\setminus\{0\}$. The frequency in (iv) is $(M\tau(y)/r_{\tau,i-1},y_T)$; its scalar meets the bound of \eqref{eq:freq-budget} because $|t_\tau|\ge1$. The singleton estimate bounds the total contribution of these unequal heads in absolute value by $\epsilon_* S_i^2$. We obtain the recurrence
\[
 D_{i+1}\le C_i(D_i+2\epsilon_*S_i^2),\qquad
 \frac{D_{i+1}}{\mathcal C_{i+1}}\le\frac{D_i}{\mathcal C_i}+2b^{400n_B^9 f}\epsilon_*.
\]
Iterating and using $2n_B\le b^{n_B^9 f}$ gives $D_{n_B}\le\mathcal C_{n_B}(B_*+b^{2403n_B^9 f}\mathcal D_*)$. The positivity of each $F_\rho(a_{r_\rho}(t))$ gives the same bound for the partial sum over $U_0$.
\end{proof}

\subsection{Pairing the real and finite orbital integrals}\label{sec:open-pairing}
For $p\in\mathcal A^\rho$, write $w_p=\prod_{0\le a<\rho}w_a(p_a)$ for the Weyl operator of the open normal form in Section~\ref{sec:fixer-minors}. Put $\gamma=w_p\sigma$, where $\sigma$ fixes the external hyperbolic pairs. Enlarge $T$ to contain the primes of $M,N$, the frame denominators, and every place at which an element of $\mathcal A$ is not a unit. The inverse head is then integral off $T$. Use the character $\chi=\chi_M$ and the Haar measures of Section~\ref{sec:finite-mass-proof} on this semilocal group, with integral volume one on the vector and skew coordinates. The proof of Lemma~\ref{lem:mass-floor-haar} applies also at the unramified nonsplit places in $T$; their norm-fiber measures use Lemma~\ref{lem:norm-fiber-measure}.

\begin{lemma}[Rational unipotent cosets]\label{lem:open-rational-cosets}
Let $U_c^{(T)}=\{u\in U(F):h_c^{-1}u_fh_c\text{ integral off }T\}$. Projection after conjugation by $h_c$ gives a bijection
\[
 U_c^{(T)}/U_c\longrightarrow U(A_T)/(U(A_T)\cap K_M).
\]
The finite Bessel character of $u$ equals $\chi((h_c^{-1}u_fh_c)_T)$, and its real character is the inverse.
\end{lemma}
\begin{proof}
In the coordinates of $N_a$ from Section~\ref{sec:finite-mass-proof}, multiplication of the factors $N_0,\ldots,N_{\rho-1}$ gives triangular polynomial coordinates for $U$ over $F$. For each vector coordinate prescribe its finite values modulo a fractional ideal at the finitely many specified places. Multiplication by a common denominator reduces the simultaneous congruences to the Chinese remainder theorem in $\mathcal O_E$. For each skew coordinate the same argument uses $E^-=\delta_0F$. In particular rational points approximate a given point of $U(A_T)$ modulo the open group $U(A_T)\cap K_M$ while remaining integral off $T$ in the conjugated coordinates. This proves surjectivity. Equality of the projected right cosets means precisely that the quotient belongs to $U_c$, giving injectivity. The class representative fixes the Bessel frame, so $\sigma_0(h_c^{-1}uh_c)=\sigma_0(u)$. Off $T$, $M$ is a unit and the codifferent condition makes the character trivial. At $T$ it equals $\psi_T(M^{-1}\sigma_0(u))$. The product over all places of the character of a rational unipotent is one, giving the asserted inverse at infinity.
\end{proof}

Write $\mathcal U=U(A_T)/(U(A_T)\cap K_M)$. For an integral lift $s_T$ of a residue $s$, put
\[
 \operatorname{Kl}(x,s_T)=\sum_{u,u'\in\mathcal U}
 1_{s_T^{-1}u^{-1}xu'\in K_M}\chi(u)\overline{\chi(u')}.
\]
The sum concerns positions $x=(h_c^{-1}\gamma h_{c'})_T$ in the open cell. In applying the formula below we require the absolute unfolding and cutoff changes of Theorem~\ref{hyp:bessel-period-coordinates}, for the cut vector as well as the full vector. These permit the indicated sum over cosets of $U_c\times U_{c'}$ in the rational orbit. Write
\[
 A_\infty(\gamma)=\int_{G_Y(F\otimes\mathbb R)}W^\flat(y)\otimes W^\flat(\gamma^{-1}y)^*\,dy,
\]
where $W^\flat$ has the prescribed left Bessel law. We first verify absolute integrability on the open cell; the cutoff partition identities are those for the prescribed cut vector of Theorem~\ref{hyp:bessel-period-coordinates}.

\begin{lemma}[Coordinates and support on the open cell]\label{a2:lem:open-coordinates}
Work in the flag coordinates of Lemma~\ref{lem:open-normal-form}, over a real completion or over the product of local fields at $T$. On the locus $\delta_j(g)\ne0$ for $1\le j\le\rho$ (componentwise at $T$), the expression
\[
 g=a\,w_{\mathbf p}\sigma b^{-1},\qquad a,b\in U,\quad \sigma\in G^{(\rho)},
\]
is unique. The factors are continuous functions of $g$ on this locus. In particular, on any compact set on which the leading minors are invertible, the factors range over compact sets. For the continuous Bessel vector and prescribed real cutoff $W^\flat$ of Theorem~\ref{hyp:bessel-period-coordinates}, the full integral $A_\infty(g)$ is absolutely convergent and continuous on this open locus.
\end{lemma}
\begin{proof}
Put $A=\operatorname{span}\{e_a:a<\rho\}$, $A^*=\operatorname{span}\{e_a^*:a<\rho\}$ and $Y=X_0\perp Ez$. The action of $U$ on $A$ is upper unitriangular, and its action on $A^\perp/A$ is the identity. The elimination of Lemma~\ref{lem:open-floor} applies over each local algebra, using inversion only of the nonzero pivots. It gives the displayed expression. If $a_0 w_{\mathbf p}\sigma_0 b_0^{-1}=a_1w_{\mathbf p}\sigma_1 b_1^{-1}$, then $u=a_1^{-1}a_0$ satisfies $uw_{\mathbf p}\sigma_0=w_{\mathbf p}\sigma_1 v$ with $v=b_1^{-1}b_0\in U$. Since $w_{\mathbf p}A=A^*$, both sides applied to $A$ show that $u$ preserves $A^*$. The matrices on $A,A^*$ of an isometry preserving both spaces are inverse adjoints. Hence $u|_{A^*}$ is lower unitriangular in the basis $(e_a^*)_{a<\rho}$. But $uw_{\mathbf p}|_A=w_{\mathbf p}v|_A$, since $\sigma_i$ fixes both spaces, so $u|_{A^*}$ is also upper unitriangular. Both restrictions are the identity. The orthogonal complement $Y$ is invariant under $u$, and its induced action on $A^\perp/A$ is trivial. Thus $u=1$. Now $\sigma_0=\sigma_1 v$ and $U\cap G^{(\rho)}=\{1\}$, giving uniqueness. These arguments apply at split places by using both paired components.

In the elimination the vector $p^{-1}ge_j$ and its components determine the left factor. The right factor is obtained by the same formula from the inverse of the remaining matrix. Iterating uses only matrix products, adjoints, inverses of isometries and division by the pivots $\delta_{j+1}/\delta_j$. All are continuous on the open locus. For fixed $g^{-1}=a_0w_{\mathbf q}\sigma_0 b_0^{-1}$, the open coordinates of $u_2g^{-1}u_1^{-1}$, with $u_i\in U$, are therefore
\[
 (u_2a_0,\ \mathbf q,\ \sigma_0,\ u_1b_0).
\]
In particular if $u_2g^{-1}u_1^{-1}$ lies in a fixed compact set then $u_1,u_2$ lie in compact sets: the minors of the former matrix are those of $g^{-1}$ and hence are bounded away from zero. The assertion is uniform for $g$ in a compact neighborhood within the open locus, by the same argument and continuity of the coordinates of $g^{-1}$. The leading minors of $g^{-1}$ are conjugates of those of $g$, since $h(e_a,g^{-1}e_b)=\overline{h(e_b,ge_a)}$.

At one real place, the nonzero cut product requires $\ell_1(y),\ell_1(g^{-1}y)<b^{6n_B+2}$. Choose $r_i=h_i u_i$ with $h_i\in H_1$, $u_i\in U_1$, for which $\|r_1y\|,\|r_2g^{-1}y\|\le 2b^{6n_B+2}$. Here $H_1$ is compact. Both these matrices and their inverses lie in compact sets, since inversion of an isometry is conjugate transpose in the $J_1$ metric. Thus
\[
 u_2g^{-1}u_1^{-1}=h_2^{-1}(r_2g^{-1}y)(r_1y)^{-1}h_1
\]
lies in a compact set. The preceding coordinate calculation bounds $u_i$ and therefore bounds $y=r_1^{-1}(r_1y)$. The same holds at each $\tau\in\Phi$, uniformly on compact open-cell neighborhoods of $g$. Finally, $\ell_1$ is continuous: for $h\in G_1$, the inequalities $\ell_1(yh)\le\max(1,\|h\|)\ell_1(y)$ and $\ell_1(y)\le\max(1,\|h^{-1}\|)\ell_1(yh)$ follow by taking infima. The given cutoff and $W$ are continuous. Integration over the common compact support and dominated convergence give the assertions for $A_\infty$.
\end{proof}

For an open rational normal form, $U\cap\gamma U\gamma^{-1}=\{1\}$ by uniqueness in Lemma~\ref{a2:lem:open-coordinates}. Thus the rational orbit at principal levels has no unipotent stabilizer. Whenever it meets the prescribed class positions, summing the cut product over its $U_c\times U_{c'}$ translates unfolds to the full cut integral. Indeed, the two partition sums of $\beta_c$ and $\beta_{c'}$ equal one after translating the integration variable, and the sum of the absolute integrals is bounded by the full integral of $\|W^\flat(y)\|\,\|W^\flat(\gamma_\infty^{-1}y)\|$, which is finite by the lemma. This argument also applies to open leading minors when the last norm fiber has index zero; it does not cover the whole locus $g_\gamma\ne0$ with some vanishing leading minor.

\begin{lemma}[Finite coset phases]\label{lem:open-kl}
Assume the absolute unfolding just specified, the integral Bessel-level identification of Theorem~\ref{hyp:bessel-period-coordinates}, and the open-cell normal form at the integral translated frames. Then
\[
 C(c,s,c';w_p\sigma)=\operatorname{Kl}(x,s_T)A_\infty(w_p\sigma).
\]
\end{lemma}
\begin{proof}
Off $T$ each pivot in the elimination of Lemma~\ref{lem:open-floor} is a unit. At an elimination step the formula is
\[
 \begin{pmatrix}1&0\\-ca^{-1}&I\end{pmatrix}
 \begin{pmatrix}a&b\\c&D'\end{pmatrix}
 \begin{pmatrix}1&-a^{-1}b\\0&I\end{pmatrix}
 =\begin{pmatrix}a&0\\0&D'-ca^{-1}b\end{pmatrix}.
\]
The unitary equations determine the opposite entries and the skew coordinate, using the integral trace-one element $\tau_0$. Applying this formula at each successive pivot gives the integral left and right unipotent factors off $T$. Uniqueness in the open normal form identifies rational terms modulo $U_c\times U_{c'}$ with the pairs in Lemma~\ref{lem:open-rational-cosets} satisfying the level condition. In the integral for $A_\infty(u^{-1}\gamma u')$ substitute $y=u^{-1}z$. The Bessel law and its conjugate in the second factor give
\begin{align*}
 W^\flat(u^{-1}z)&=\chi(u_T)W^\flat(z),\\
 W^\flat(u'^{-1}\gamma^{-1}z)^*&=\overline{\chi(u'_T)}W^\flat(\gamma^{-1}z)^*,\\
 A_\infty(u^{-1}\gamma u')&=\chi(u_T)\overline{\chi(u'_T)}A_\infty(\gamma).
\end{align*}
For a rational pair the finite phases in these equalities use the inverse-character identity of Lemma~\ref{lem:open-rational-cosets}. Integrate the translated cutoffs over the two unipotent quotients; their partition identities leave one orbital integral per pair. Absolute convergence permits summation and yields the formula.
\end{proof}

For the next calculation let $K_M\le Z\le K$ be the preimage of the specified residue fixer, $q_Z=[Z:K_M]$, $\mathcal Z=K_M\backslash Z$, and $W_Z(y)_a=\chi_M(ya^{-1})$ for $a\in\mathcal Z$. Put $h_\rho(p_T,1)=\prod_{0\le a<\rho}|p_{a,T}|_T^{(k-1+2(\rho-a))/2}$. On the finite group define the matrix
\[
 O_p(l)=h_\rho(p_T,1)\int W_Z(y)\otimes W_Z(lw_{p_T}^{-1}y)^*\,d\mu(y).
\]
\begin{lemma}[Finite support of the open link]\label{a2:lem:finite-link-support}
For a componentwise invertible head $p$, the product defining $O_p(l)$ is supported in finitely many right $K_M$-cosets for every $l\in G^{(\rho)}(A_T^+)$. The function $l\mapsto O_p(l)$ is locally constant and compactly supported on $G^{(\rho)}(A_T^+)$. Consequently its pairings integrated over $H_{\mathrm{loc}}$ define finite, locally constant, compactly supported functions on the last quadric.
\end{lemma}
\begin{proof}
The support of $W_Z$ is contained in $UZ$ and $W_Z$ is right $K_M$-invariant, since $K_M$ is normal in $Z$. Put $g=w_p l^{-1}$. If the two factors of the integrand are nonzero, write $y=u_1 z_1$ and $g^{-1}y=u_2z_2$ with $u_i\in U$ and $z_i\in Z$. Then $u_2^{-1}g^{-1}u_1=z_2z_1^{-1}\in Z$. Its inverse-head pivots are fixed by $p$. Lemma~\ref{a2:lem:open-coordinates} implies that the unipotent factors and the middle factor of this matrix range over compact sets, since $Z$ is compact and the pivots are fixed and invertible. Since $g^{-1}=w_p^{-1}l$, its middle factor is $l$. Thus $l$ lies in a fixed compact set depending on $p$ and $Z$, and $y$ lies in a compact set as well. At fixed $l$ this gives finitely many right cosets, as $K_M$ is open. The integrand is locally constant; over the compact support the dependence on $l$ is locally constant, by a finite cover by product neighborhoods. This proves the assertions about $O_p$.

For the integrated pairing $\int_{H_{\mathrm{loc}}}\langle O_p(hl),O_q(hl)\rangle_{\rm HS}\,dh$, the variable $hl$ must lie in the intersection of the two compact supports. For $l$ in a compact neighborhood, the corresponding $h$ therefore lie in a compact set. Integration preserves local constancy by the same finite-cover argument. Left $H_{\mathrm{loc}}$-invariance follows by right translation of its Haar measure. Its image under $l\mapsto l^{-1}z$ has compact support, being contained in the image of the compact support of $O_p$. The quotient map is open, so the function on the quadric is locally constant. The affine map to that quadric at fixed $t$ is the restriction of an injective affine linear map; the inverse image of a compact set is compact. In particular the last norm-fiber integrals of these functions are finite for every index in the scope of Lemma~\ref{lem:norm-fiber-measure}.
\end{proof}

With $l=(h_c^{-1}\sigma h_{c'})_T^{-1}$, the class representatives commute with $w_p$ and $x=w_{p_T}l^{-1}$. If $s_T^{-1}ab^{-1}\in K_M$, change variables $y\mapsto yb$ in the $(a,b)$ matrix coefficient. This gives
\begin{align*}
 h_\rho(p_T,1)^{-1}O_p(l)_{ab}
 &=\int\chi_M(ys_T^{-1})\overline{\chi_M(x^{-1}y)}\,d\mu(y)\\
 &=v_M\sum_{u,u'\in\mathcal U}1_{s_T^{-1}u^{-1}xu'\in K_M}\chi(u)\overline{\chi(u')}.
\end{align*}
The last equality partitions the support into right $K_M$-cosets: $yK_M=us_TK_M=xu'K_M$. It follows from Lemma~\ref{lem:open-kl} that

\begin{equation}\label{eq:open-dictionary}
 O_p(l)_{ab}A_\infty(w_p\sigma)=h_\rho(p_T,1)v_M C(c,s,c';w_p\sigma).
\end{equation}

\subsubsection{Packing pairs of frames}
For each complex embedding let $d_{I,\tau}$ denote the dimension of the coefficient space and put $d_I=\prod_{\tau\in\Phi}d_{I,\tau}$. Let
\[
 c_G=\frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)}\frac{2\pi^k}{(k-1)!},\quad
 R_* =d_I^{-1}\prod_{\tau\in\Phi}\left[\sqrt{c_G}\prod_{a=0}^\rho r_{\tau a}^{k-1+2(\rho-a)}\right].
\]
Here $\operatorname{vol}U(j)=\prod_{i=1}^j(2\pi^i/(i-1)!)$ in the raw invariant skew coordinates. If $t=h(z,\sigma z)$ satisfies $|\tau(t)|>N$ at every $\tau$, define $G_t=\prod_{\tau\in\Phi}(|\tau(t)|^2-N^2)^{k-1}$. For $p\in\mathcal A^\rho$ let
\[
 r_p=\prod_{\tau\in\Phi}\left[\frac{\sqrt{c_G}}{d_{I,\tau}}
 (|\tau(t)/N|^2-1)^{(k-1)/2}\prod_{0\le a<\rho}|r_{\tau a}\tau(p_a)|^{k-1+2(\rho-a)}\right].
\]
The product formula for each $p_a$ and $r_{\tau\rho}=1/N$ give the exact scalar
\begin{align*}
 r_p h_\rho(p_T,1)
 &=R_*\sqrt{G_t}\prod_{0\le a<\rho}
 \left(|p_{a,T}|_T^{1/2}\prod_{\tau\in\Phi}|\tau(p_a)|\right)^{k-1+2(\rho-a)}\\
 &=R_*\sqrt{G_t}=:w_t.
\end{align*}
Put $R_{pq}=\langle r_pA_\infty(w_p\sigma),r_qA_\infty(w_q\sigma)\rangle$. The real Gram matrix at fixed $t$ is independent of the middle factor by the compact source action. For two real middle factors $\sigma,\sigma'$ with $h(z,\sigma z)=h(z,\sigma'z)=t$, write $\sigma z=x-(t/N)z$ and $\sigma'z=x'-(t/N)z$. Their source components have equal positive Hermitian norm at each real place. The compact group $H_\infty$ acts transitively on each such sphere (also on the zero sphere). Choose $h_1\in H_\infty$ with $h_1\sigma z=\sigma'z$. Then $h_2=\sigma^{-1}h_1^{-1}\sigma'$ fixes $z$ and belongs to $H_\infty$, and $\sigma'=h_1\sigma h_2$. These elements commute with every $w_p$. The Bessel covariance and left invariance of the cutoff give, after substituting $y=h_1 y'$ in the full cut integral,
\[
 A_\infty(w_p\sigma')=\varrho(h_1)A_\infty(w_p\sigma)\varrho(h_2),
\]
where $\varrho$ is the unitary representation of $H_\infty$ on the real Bessel coefficient space. Since $r_p$ depends only on $p$ and $t$, multiplication on the left and right by these same unitary matrices preserves all the Hilbert--Schmidt pairings defining $R$. Thus $R$ is independent of $\sigma$ and is positive semidefinite. This does not establish the product formula for the real floor kernels.

Use the conjugate-linear-first convention in both inner products. For the same $c,c',\sigma$ and distinct residues $s_i$ in the fixer, choose for each $a\in\mathcal Z$ the unique $b(i,a)\in\mathcal Z$ with $s_i^{-1}ab(i,a)^{-1}\in K_M$. Distinct $(i,a)$ give distinct $(a,b(i,a))$. Equation~\eqref{eq:open-dictionary} implies
\begin{align*}
 q_Zv_M^2w_t^2\sum_i\left\|\sum_{p\in\mathcal A^\rho} C(c,s_i,c';w_p\sigma)\right\|^2
 &=\sum_{i,a}\left\|\sum_{p\in\mathcal A^\rho}O_p(l)_{a,b(i,a)}r_p A_\infty(w_p\sigma)\right\|^2\\
 &\le\sum_{a,b\in\mathcal Z}\left\|\sum_{p\in\mathcal A^\rho}O_p(l)_{ab}r_p A_\infty(w_p\sigma)\right\|^2\\
 &=\sum_{p,q\in\mathcal A^\rho}R_{pq}\langle O_p(l),O_q(l)\rangle_{\mathrm{HS}}.
\end{align*}
For fixed $(c,\sigma z)$, the pairs $(c',\sigma)$ give distinct inverse links modulo $K_M$ on the left. Indeed two links with the same left coset give $\sigma_2^{-1}\sigma_1\in U(X_0)(F)$, whose finite conjugate lies in the prescribed source level at $T$ and is integral off $T$. The source-level identification in Theorem~\ref{hyp:bessel-period-coordinates} then makes $c'_1=c'_2$. Freeness of that class at level $K_X$ gives $\sigma_1=\sigma_2$.

For $e=l^{-1}z$ in the last quadric define the fiber pairing
\[
 \Phi_{pq}(e)=\int_{H_{\mathrm{loc}}}\langle O_p(hl),O_q(hl)\rangle_{\mathrm{HS}}\,dh.
\]
The quotient $H_{\mathrm{loc}}\backslash G^{(\rho)}$ identifies $e$, so right invariance of Haar makes the definition independent of the representative. If $l_i$ are distinct links with the same $e$, choose $l_0$ in this fiber and $h_i=l_i l_0^{-1}\in H_{\mathrm{loc}}$. The cosets $(H_{\mathrm{loc}}\cap K_M)h_i$ are disjoint and the integrand at $hl_0$ has its value at $l_i$ on the $i$-th coset, because for $h\in H_{\mathrm{loc}}\cap K_M$ the equality $hU h^{-1}=U$, preservation of $\chi$, and $a^{-1}ha\in K_M$ for $a\in\mathcal Z$ give $W_Z(hy)_a=W_Z(y)_a$. Positivity of the Gram matrix gives
\[
 \mu_H(H_{\mathrm{loc}}\cap K_M)\sum_i\sum_{p,q\in\mathcal A^\rho}
 R_{pq}\langle O_p(l_i),O_q(l_i)\rangle\le\sum_{p,q\in\mathcal A^\rho}R_{pq}\Phi_{pq}(e).
\]
In fact each term is a sum of squared norms as in the preceding display. At the specified integral levels put $H_0=[H_{\mathrm{loc}}\cap K:H_{\mathrm{loc}}\cap K_M]$, $U_0=\ell_U^{-1}=M^{f\rho(2k+2\rho+1)}$, $S_0=H_0U_0$, and $R_Z=z_Zv_M/\ell_U^2$. The measure factors satisfy
\[
 z_Z=q_Zv_M,\quad \mu_H(H_{\mathrm{loc}}\cap K_M)=H_0^{-1},\quad
 \mu_H(H_{\mathrm{loc}}\cap K_M)q_Zv_M^2=\frac{R_Z}{S_0U_0}.
\]
Combining the two packing inequalities therefore gives

\begin{equation}\label{eq:open-pointpacking}
 \frac{R_Z}{S_0U_0}R_*^2G_t\sum_{(c',s,\sigma)}\left\|\sum_{p\in\mathcal A^\rho}C(c,s,c';w_p\sigma)\right\|^2
 \le\sum_{p,q\in\mathcal A^\rho}R_{pq}\Phi_{pq}(e),
\end{equation}
where the left class and vector $\sigma z$ are fixed in the sum.

\subsubsection{The last norm fiber and the energy bound}
Write $\varpi_N$ for the finite idele of $\pi_N$ and $\sigma z=x-(t/N)z$ for $x\in X_0$. The norm equation is
\[
 h(x,x)-|t|^2/N=-N,\qquad h(x,x)=(t\bar t-N^2)/N=: \alpha(t),
\]
where $|t|^2=t\bar t$. Let $B_f^{\rm gr}=L_{\rm gr}$ be the change from the graded lattice coordinates of Theorem~\ref{f3:thm:graded-frame} to the rational coordinates of $Y_0$, and transport the quotient identification $e=l^{-1}z$ using this same change of basis. Set
\[
 j_{\varpi_N,t}(x)=(B_f^{\rm gr})^{-1}(0,x,-t/N,0),\quad
 D_{pq}(t)=|\varpi_N|_T^{-1}\int\Phi_{pq}(j_{\varpi_N,t}(y))d\mu_{\alpha(t)}(y).
\]
Use the positive norm-fiber measure of Lemma~\ref{lem:norm-fiber-measure} on $X_0(A_T)$ and put
\[
 c_S=\left(\frac{\pi^k}{(k-1)!N^k}\right)^f\mathfrak d_E^{1/4}V_E^k.
\]

\begin{proposition}[The last norm-fiber class sum]\label{a2:prop:class-sum}
Use the source classes and levels of Proposition~\ref{f3:prop:bessel-level} and the finite link integrals above, with the actual last-quadric map and the quotient identification transported in the same coordinates. For $t\in E$ with $|\tau(t)|>N$ for all $\tau\in\Phi$, put $\Psi(e)=\sum_{p,q\in\mathcal A^\rho}R_{pq}\Phi_{pq}(e)$. For any finite set of distinct pairs $(c,v)$ with $h(v,v)=\alpha(t)$ and $h_c^{-1}v$ integral off $T$, one has
\[
 \sum_{(c,v)}\Psi(j_{\varpi_N,t}((h_c^{-1}v)_T))
 \le (1+b^{-6})|\mathcal C_X|c_S G_t\sum_{p,q\in\mathcal A^\rho}R_{pq}D_{pq}(t)
\]
for sufficiently large $x$ in the standing parameter range. The class sum includes the level at $N$.
\end{proposition}
\begin{proof}
First verify invariance under the source level. Write $\mathcal B=B_f^{\rm gr}$ for the fixed change of basis in the last-quadric map, and use $\mathcal B^{-1}z$ for the transported $z$ in the finite group. The transported source element is $k=\mathcal B^{-1}j_X(a)\mathcal B$ for $a\in K_X$. By Proposition~\ref{f3:prop:bessel-level} it belongs to $H_{\mathrm{loc}}\cap K_M$ in the graded coordinates. More explicitly, the equality $L_{\rm gr}=u_{\rm gr}j_X(\eta_0)B_{\rm gr}$ and centrality of $\eta_0$ in the source group give
\[
 \mathcal B^{-1}j_X(a)\mathcal B
 =B_{\rm gr}^{-1}j_X(a)B_{\rm gr}
 =L_{\rm gr}^{-1}j_X(a)L_{\rm gr}
 =q_f x_f^{-1}j_X(a)x_f q_f^{-1}.
\]
Conjugation by the integral $q_f$ preserves the principal kernel. The assertion holds in the corresponding orthonormal coordinates as well, by transporting the lattice, group and all the vectors together. For $a\in K_X$ and $v\in X_0(A_T)$ the affine formula gives exactly
\[
 j_{\varpi_N,t}(a^{-1}v)=k^{-1}j_{\varpi_N,t}(v),
\]
because $j_X(a)$ fixes $z$. In particular, with the finite $l$ of the packing formula transported by the same $\mathcal B$, the point $l^{-1}(\mathcal B^{-1}z)$ is $j_{\varpi_N,t}((h_c^{-1}x)_T)$ when $\sigma z=x-(t/N)z$. If translated source representatives are used in the period formula, they must be the representatives in both of these identities.

The element $k\in H_{\mathrm{loc}}\cap K_M$ normalizes $U$, preserves its character and normalizes $K_M$. It follows that $\chi_M(ky)=\chi_M(y)$: the support $UK_M$ is preserved and $\chi_M(kuk')=\chi_M(u)$ for $u\in U$, $k'\in K_M$. Apply this to $ya^{-1}$ for each coefficient index $a\in\mathcal Z$ to obtain $W_Z(ky)=W_Z(y)$. Also $k$ commutes with $w_p$, since it acts on the middle space. Changing $y$ to $k^{-1}y$ in the definition of $O_p(lk)$ gives
\[
 O_p(lk)=h_\rho(p_T,1)\int W_Z(k^{-1}y)\otimes W_Z(lk w_p^{-1}k^{-1}y)^*d\mu(y)=O_p(l).
\]
Hence $\Phi_{pq}(k^{-1}e)=\Phi_{pq}(e)$. The tensor-product Gram identity gives $\Psi(e)\ge0$ (the integrand is a squared norm in a tensor product). It follows from Lemma~\ref{a2:lem:finite-link-support} that $F_T(v):=\Psi(j_{\varpi_N,t}(v))$ on $h(v,v)=\alpha(t)$ is nonnegative, compactly supported, locally constant and invariant under $(K_X)_T$. If the finite base vector is $u_{\rm gr}z$ in the $L_{\rm gr}$ basis rather than $z$ in the $B_{\rm gr}$ basis, then $u_{\rm gr}L_{\rm gr}^{-1}=B_{\rm gr}^{-1}j_X(\eta_0)^{-1}$; hence the corresponding affine formula in the $B_{\rm gr}$ basis replaces $a_c$ by $a_c\eta_0$. This central translation permutes the source classes, and off $T$ it preserves the integral box after including the finitely many nonunit places of $u_{\rm gr}$ in $T$. The class average below holds in either consistent convention. Identification of the actual last floor kernel with these link integrals remains the separate comparison in (i) below.

We give the genus average with its measure factor. Let $G_X=U(X_0)$ over $F$ and $S_\alpha=\{v\in X_0:h(v,v)=\alpha\}$ for $\alpha=\alpha(t)$. If $S_\alpha(F)$ is empty, the desired inequality follows from nonnegativity. Otherwise choose $v_0\in S_\alpha(F)$ and let $J_\alpha=\operatorname{Stab}_{G_X}(v_0)\simeq U(v_0^\perp)$. Witt's theorem identifies $J_\alpha(F)\backslash G_X(F)$ with $S_\alpha(F)$ by $g\mapsto g^{-1}v_0$. The same assertion holds adelically: outside finitely many places $v_0$ and the integral vectors of the fiber have unit norm, and a primitive vector of unit norm splits off a unimodular line. The complements have isometric unimodular lattices by the unramified and split orthonormal-basis argument of Lemma~\ref{lem:finite-frames}. Thus the local maps have integral lifts at almost all places. In particular this is an identification of restricted products, not just of the individual local orbits.

Use the additive measures on $\mathbb A_E$ and $\mathbb A_F$ giving the additive rational quotients volume one. In the standard real and finite coordinates of the source these are the products of ordinary Lebesgue measures at infinity and the integral-volume-one finite measures, multiplied respectively by $V_E$ and $V_F=|\operatorname{disc}(F)|^{-1/2}$. The extension $E/F$ is unramified at every finite place, so $V_F=\mathfrak d_E^{-1/4}$. The Leray measure for $h(v,v)=\alpha$ is therefore
\[
 d\mu_\alpha^{\mathbb A}=\frac{V_E^k}{V_F}\prod_{v}d\mu_{\alpha,v},
\]
where the product on the right uses the unscaled local measures of Lemma~\ref{lem:norm-fiber-measure} and the Euclidean real measures. To check its quotient normalization, choose an $F$-rational volume form $\omega$ on the vector space $X_0$ and the induced Leray form $\omega/dh(v,v)$ on the smooth fiber. Both are invariant under $G_X$, since the determinant on the underlying $F$-space is $\operatorname{Nm}_{E/F}\det_E(g)=1$. Choose invariant rational top forms on $G_X$ and $J_\alpha$ whose quotient at $v_0$ is this Leray form; the exact sequence of tangent spaces gives such a choice. Invariance then gives the quotient form at every point. The global products of gauge measures are computed with the volume-one additive measures on $\mathbb A_F$; the induced additive measure on $X_0(\mathbb A_F)$ is the volume-one measure for $X_0(F)\backslash X_0(\mathbb A_F)$, independent of the rational basis by the product formula. Consequently the quotient of the gauge measures has exactly the displayed factor. The character modules of both unitary groups are the rank-one sign module of $\operatorname{Gal}(E/F)$, with the determinant giving the identification under inclusion. In the definition of Tamagawa measure the convergence factors are those of the rational character module. These two modules agree, so their local factors and the global leading $L$-value factor cancel in the quotient. Finally both Tamagawa numbers equal two, by \cite[(4.3)]{GHY}, since $k-1\ge1$. Thus no group-volume ratio remains in the normalized orbit average.

Extend $F_T$ to a nonnegative function $F_f$ on the finite adelic fiber by imposing the integral box $\mathcal O_{E_v}^k$ at each $v\notin T$. It is $K_X$-invariant, since $K_X$ is integral off $T$ and the places of $M,N$ belong to $T$. The function
\[
 g\longmapsto\sum_{v\in S_\alpha(F)}F_f(g_f^{-1}v)
\]
is invariant under $G_X(F)$ on the left and $G_X(F\otimes\mathbb R)K_X$ on the right. Every source class has trivial stabilizer at $K_X$ by Lemma~\ref{lem:free-level}; its quotient volume is the same, independently of its representative. Its normalized integral is consequently the sum over all $(c,v)$ divided by $|\mathcal C_X|$. Unfolding the nonnegative rational orbit sum by Tonelli's theorem and the identification of the stabilizer gives
\[
 \frac{1}{|\mathcal C_X|}\sum_{c\in\mathcal C_X}\sum_{v\in S_\alpha(F)}F_f(a_c^{-1}v)
 =\frac{\tau(J_\alpha)}{\tau(G_X)}\int_{S_\alpha(\mathbb A_F)}F_f(v_f)d\mu_\alpha^{\mathbb A}(v)
 =\int_{S_\alpha(\mathbb A_F)}F_f(v_f)d\mu_\alpha^{\mathbb A}(v).
\]
All measures here use the same source norm. At an infinite place, the radial density at $\alpha_\tau>0$ is $\pi^k\alpha_\tau^{k-1}/(k-1)!$. At a finite place outside $T$ use $l_{\alpha,v}(\mathcal O_{E_v}^k)$ for the norm-fiber density of the integral box. Therefore the last integral equals
\[
 \mathfrak d_E^{1/4}V_E^k\left(\frac{\pi^k}{(k-1)!}\right)^f
 G_t N^{-f(k-1)}\prod_{v\notin T} l_{\alpha,v}(\mathcal O_{E_v}^k)
 \int_{S_\alpha(A_T^+)}F_T(y)d\mu_{\alpha,T}(y).
\]
By the definition of $D_{pq}(t)$ and $|\varpi_N|_T=N^{-f}$, the last integral is $N^{-f}\sum_{p,q\in\mathcal A^\rho}R_{pq}D_{pq}(t)$. This gives precisely $c_SG_t$ times this sum and the outside-$T$ density product. Lemma~\ref{lem:mass-density} bounds the latter by $\zeta_F(k-4)\le\exp(3f2^{4-k})\le1+b^{-6}$ for sufficiently large $x$. Restrict the full class sum to the given distinct pairs using nonnegativity. This proves the claim.
\end{proof}

\subsubsection{Local Fourier estimates and the normalizations of the floors}

\begin{lemma}[Fourier transform between norm fibres]\label{a8:lem:two-block}
Use either a real floor in the basis of Section~\ref{f3:sec:real-bessel}, or a finite floor in the integral frame of Section~\ref{sec:finite-mass-proof}. Let $Q$ be its norm-fibre measure, with real index $h(y,y)/2$ or finite index $h(y,y)$, respectively. Put $A=\C$ in the real case, $A=A_T$ in the finite case, and give its complex or finite additive coordinates the measures used above. Let $D=k-5$ in the real case and $D=D_f$ in the finite case. For the real boxes of coordinate radius $L_0^j$, $L_0\ge\max(4,8r)$, set $\Lambda_0=L_0^2$; for the finite boxes $\alpha^{-j}R_T^r$, where $\alpha\in A_T^+\cap R_T\cap A_T^\times$, set $\Lambda_0=2/|\alpha|_T$. Write $B_j$ for these boxes, intersected with the floor space. If $F$ is supported in $B_j$ on a norm fibre and $\nu$ is either the same norm-fibre measure (at any fixed index) or ambient additive Haar, then
\[
 \int_{B_i}\left|\int \psi(\xi h(v,y))F(y)\,dQ(y)\right|^2d\nu(v)
 \le \Lambda_0^{99n_B(i+6)+99n_B(j+6)}
 \left(\frac{c}{|\xi|_A}\right)^D\int|F(y)|^2dQ(y),
\]
where $\xi\in A^\times$, $|\xi|_A=|\xi|^2$, $c=\pi^2$, $\psi(z)=\exp(z-\bar z)$ in the real case, and $c=1$, $\psi=\psi_T$ in the finite case. The orthonormal free block of dimension $D$ is the same on the input and output sides.
\end{lemma}
\begin{proof}
At each real floor choose, within $X_0$, disjoint positive blocks $E,B,B'$ of dimensions $k-5,2,2$; the remaining part contains the required hyperbolic coordinates and the negative line. At each finite floor use the free orthonormal block and the two blocks of $B_f$ orthonormal coordinates already constructed. In either case write the orthogonal decomposition as $E\oplus B\oplus B'\oplus C$. The input norm equation is solved in $B$ and the output equation in $B'$. Denote the free input coordinate by $u$, its $B$ coordinate by $z$, and its remaining coordinates $(B',C)$ by $s$. Write the output coordinates as $(v_E,v_B,v_{B'},v_C)$. The disintegration at the input level is ordinary additive Haar in $(u,s)$ followed by the conditional measure on $z$ with its prescribed norm. This holds at all indices: in the finite case use Lemma~\ref{lem:norm-fiber-measure}; in the real case the two-positive-coordinate density for the index $h(z,z)/2$ is $2\pi^2 a$ at $h(z,z)=a>0$, by polar coordinates in $\R^4$, and zero at $a\le0$. The disintegration is continuous on compact continuous tests, including at index zero. The same applies to the output with $B'$ in place of $B$.

For fixed $s$ and $v_B$, put
\[
 F_{s,v_B}(u)=\int F(u,z,s)\psi(\xi h(v_B,z))\,dQ_{u,s}(z),
\]
where $Q_{u,s}$ is the input conditional measure. The original transform is the integral over $s$ of
\[
 \psi\bigl(\xi h((v_{B'},v_C),s)\bigr)\int F_{s,v_B}(u)\psi(\xi h(v_E,u))\,du.
\]
Cauchy--Schwarz in $s$ bounds its square by the volume of the $s$ box times the integral of the squared inner transform. The latter expression is independent of the solved output coordinate $v_{B'}$. We may therefore integrate $v_{B'}$ first, using a uniform bound for its conditional mass, then enlarge the $v_E$ integral to the entire free block. Fourier Plancherel in that block has constant $(\pi^2/|\xi|^2)^D$ over $\C$, and $|\xi|_T^{-D}$ at $T$, by the self-dual trace pairing. Applying Cauchy--Schwarz to the definition of $F_{s,v_B}$ costs the uniform input conditional mass and leaves the integral of $|F|^2$ in the original fibre measure. Integration over the remaining unsolved output coordinates costs only their box volumes. These operations apply first to bounded compactly supported functions and then to $L^2$ functions by approximation.

For completeness the four volume factors are as follows. At a real place the input unsolved coordinates outside $E\oplus B$, and the output unsolved coordinates outside $E\oplus B'$, have dimension at most $2n_B+2$. Their box volumes at radius $L_0^h$ are at most $(\pi L_0^{2h})^{2n_B+2}$. Each solved sphere contributes at most $4\pi^2L_0^{2h}$; if the output measure is ambient Haar the corresponding two-coordinate box contributes at most $\pi^2L_0^{4h}$. Allowing a change from the prescribed orthonormal coordinates to the flag coordinates increases each radius by at most $L_0^4$ (the changes use fixed unitary blocks or the indicated hyperbolic basis). With $\pi<4\le L_0$, the product at each side is bounded by $\Lambda_0^{99n_B(h+6)}$. In the finite case each solved block has conditional mass at most $\zeta_T|\alpha|_T^{-h(B_f-1)}$ by Lemma~\ref{lem:mass-density}, or at most $|\alpha|_T^{-hB_f}$ for ambient Haar. The unsolved coordinates off the free block and the solved block have volume at most $|\alpha|_T^{-h(C_f-B_f)}$. Thus each side costs at most $2|\alpha|_T^{-hC_f}$, with the same size-four allowance if using the integral floor coordinates. The inequality $C_f=20\rho+42\le42n_B$ bounds this by $\Lambda_0^{99n_B(h+6)}$. This proves the estimate. It is essential that the solved blocks be disjoint: the Cauchy--Schwarz step removes the output fibre variable before applying Plancherel in $v_E$.
\end{proof}

\begin{lemma}[The quotient Jacobian of the head twist]\label{a8:lem:head-jacobian}
For two heads $p,q$ of length $j\le\rho$, put $D_{pq}=w_q^{-1}w_p$ and $d_a=k+1+2(\rho-a-1)$. Write $d\dot y$ for the quotient of group Haar by the specified unipotent Haar. Then
\[
 \int_{U\backslash G}f(D_{pq}y)\,d\dot y
 =\prod_{a<j}|p_a/q_a|_A^{d_a+1}\int_{U\backslash G}f(y)\,d\dot y
\]
for nonnegative $f$. The same formula applies to the squared absolute value of a pairing kernel in its second quotient variable.
\end{lemma}
\begin{proof}
The element $D_{pq}$ acts on $e_a$ by $s_a=p_a/q_a$, on $e_a^*$ by $\bar s_a^{-1}$, and on the other pairs by their corresponding scalars or the identity. Conjugation of $N_a$ sends its vector parameter to $\bar s_aD_{pq}|_{V_{a+1}}\omega$ and its skew parameter to $s_a\bar s_a\beta$. The vector Jacobian is $|s_a|_A^{d_a}$ since the other factor is an isometry, and the skew Jacobian is $|s_a|_A$. Both the real and finite measures have this latter modulus: multiplication by $s_a\bar s_a$ on the fixed field (or on its skew line) has precisely the modulus of $s_a$ on the quadratic algebra. Triangular multiplication of the $N_a$ gives the unipotent Jacobian $J=\prod_{a<j}|s_a|_A^{d_a+1}$. For a nonnegative test $\varphi$ on the group, invariance of Haar gives
\[
 \int\varphi(g)\,dg=\int\int\varphi(D_{pq}u y)\,du\,d\dot y
 =J^{-1}\int\int\varphi(uD_{pq}y)\,du\,d\dot y.
\]
The quotient integration formula proves the claim. For kernels, absolute values descend to the quotient by the unitary Bessel character. In particular, if $h_j=\prod_{a<j}|p_aq_a|_A^{d_a/2}$ and $H_p=\prod_{a<j}|p_a|_A^{-2d_a-1}$, then $h_j^2H_pJ=\prod_{a<j}|q_a|_A^{-1}$. This is the head-factor cancellation in the weighted square integrals.
\end{proof}

\begin{proposition}[The finite initial floor and the last-vector measure]\label{a8:prop:finite-ends}
The actual finite bottom pairing, divided by $R_Z$, is $\kappa(Z)/(z_Zv_M)$. Its bound on the entire semilocal group is \eqref{a8:eq:full-finite-bottom}. At the other end, with $\pi=\varpi_N|_T$, the pushforward of
\[
 |\pi|_T^{-1}\,dt\,d\mu_{\alpha(t)}(x),\qquad \alpha(t)=t\bar t/N-N,
\]
under $x-(t/N)z$, expressed in the prescribed lattice basis, is the last quadric measure. The finite terminal form is $D_{pq}(t)/R_Z$, including the zero norm fibre.
\end{proposition}
\begin{proof}
Put $P_Z(x)=\int k_Z(y,yx)d\dot y$. Equation~\eqref{eq:finite-conjugacy-pair} gives $C_Z=\ell_U P_Z$, and the empty-head pairing is $\int|P_Z|^2d\mu$. Dividing by $R_Z=z_Zv_M/\ell_U^2$ gives the first identity, with no additional unipotent measure.

For the last quadric use the isometric basis with the final vector $\pi^{-1}z$. Its Gram determinant and that of the original middle lattice have equal modulus one, so the basis change preserves ambient additive Haar. The last coordinate is $-\bar\pi^{-1}t$ and contributes $|\pi|_T^{-1}$ to the Jacobian, since $T$ is conjugation-stable. Disintegration in the other coordinates gives the claimed measure: the equation for the norm of the remaining vector is $h(x,x)=\alpha(t)$. This disintegration holds at every index by Lemma~\ref{lem:norm-fiber-measure}, so it does not discard a singular fibre. Inserting the pairing $\Phi_{pq}$ in this identity gives exactly the definition of $D_{pq}(t)$ above.

There is also a direct compatibility check with the translated graded frame. In the actual finite coordinate map $x_f=u_{\rm gr}j_X(\eta_0)B_{\rm gr}q_f$ of Section~\ref{sec:bessel-poincare}, suppose $\sigma z=x-(t/N)z$ and $h_c=j_X(a_c)$. Then
\[
 q_f x_f^{-1}u_{\rm gr}h_c^{-1}\sigma z
 = B_{\rm gr}^{-1}\left((a_c\eta_0)^{-1}x-(t/N)z\right).
\]
Here the scalar $u_{\rm gr}$ cancels in the actual finite coordinates, $j_X(\eta_0)$ fixes $z$, and the central multiplication $a_c\mapsto a_c\eta_0$ permutes the marked definite classes. Thus the affine map in the genus average of Proposition~\ref{a2:prop:class-sum} and that in the last quadric agree after this one class permutation. This is compatible with the separate scaled rational structure of Section~\ref{sec:orbit-moment}; no real embedding of a finite idele is used.
\end{proof}

\begin{lemma}[The real cutoff error]\label{a8:lem:cut-norm-error}
At one real place write $d_I=|I_\tau|$, $d_\tau$ for the formal degree of the prescribed coefficient in the Haar measure $dy$, and $F=W^\flat_\tau$. Put $P(A,B)(x)=\int_{U_1\backslash G_1}\langle A(y),B(yx)\rangle d\dot y$. Then
\[
 \|W_\tau-F\|_2\le b^{-r^3f}\sqrt{d_I},\qquad
 \int_{G_1}|P(W_\tau,W_\tau)(x)|^2dy\le d_I^2/d_\tau.
\]
Consequently, on $\|x\|\le b^{700n_Br}$, the squared $L^2$ error of $P(F,F)-P(W_\tau,W_\tau)$ is at most $b^{-24}d_I^2/d_\tau$ for all sufficiently large $x$.
\end{lemma}
\begin{proof}
The one-place construction in Proposition~\ref{f3:prop:majorant} supplies $w_\tau$ with $L_1^{3r^3f}\|W_\tau\|\le w_\tau$ and $\|w_\tau\|_\infty\int w_\tau d\dot y\le d_I b^{25r^2}$. On the set where the cutoff is not one, $\ell_1>b^{6n_B+2}/2$, so $L_1>b^2/2\ge b$. Therefore the squared error is at most $b^{-6r^3f+25r^2}d_I\le b^{-2r^3f}d_I$. The idempotent and Schur orthogonality argument of Proposition~\ref{f3:prop:schur-inequality}, applied at this one place, gives for any compactly supported test $\beta$ and each normalized coordinate $W_i$,
\[
 \left|\int \beta(x)\langle W_i,\mathsf R(x)W_i\rangle\,dy\right|
 \le d_\tau^{-1/2}\|\beta\|_2.
\]
By $L^2$ duality its coefficient has squared integral at most $d_\tau^{-1}$. Summing the $d_I$ coordinates in $L^2$ gives the second assertion. Cauchy--Schwarz and the isometry of right translation bound the correlation error pointwise by $2d_I b^{-r^3f}$.

To integrate it on the stated ball, use Lemmas~\ref{det-lem:near1} and \ref{det-lem:cover}. There is an operator-norm ball at the identity of radius at least $b^{-4}$ on which $|c_\tau|\ge1/2$, since $|\lambda_i|\le3a$, $r\le3x^5$, and $b$ exceeds every fixed power of $x$. Its Haar volume is at most $4/d_\tau$ by Schur orthogonality. The covering argument for the operator-norm ball of radius $T\ge1$ bounds $d_\tau\operatorname{vol}\{g:\|g\|\le T\}$ by $b^{20r^2}T^{4r^2}$ for large $x$: take a separated set at distance $b^{-4}/(2T)$ and compare the Euclidean packing volumes in the $2r^2$-dimensional real matrix space. Multiplying this bound at $T=b^{700n_Br}$ by the squared pointwise error gives at most
\[
 4d_I^2 d_\tau^{-1}b^{-2r^3 f+2800n_Br^3+20r^2}\le b^{-24}d_I^2/d_\tau.
\]
The last inequality follows from $f/n_B\to\infty$. This is the bounded-position part of the real bottom estimate. The complementary tail must still use the quantitative deep-floor estimate, rather than integrating the uniform error over the whole noncompact group.
\end{proof}

\begin{lemma}[Real floor measure]\label{a8:lem:real-floor-haar}
Use the real Gram basis of Section~\ref{sec:bessel-poincare} and the norm-value coordinate $h(y,y)/2$ in each successive real quotient. Let $d\mu_{\rm fl}$ be the group measure obtained from these quotient measures, product vector and skew measure on $U_1$, and probability Haar on the terminal $U(k)$. For the measure $dy_B$ of Section~\ref{f3:sec:frame-gram},
\[
 d\mu_{\rm fl}=\lambda_G\,dy_B,\qquad
 \lambda_G=\frac{\operatorname{vol}U(r)}{\operatorname{vol}U(k)}.
\]
In particular the volume factor $\Theta=\pi^{(2\rho+1)k}/\lambda_G$ satisfies $\Theta/c_G=\pi^{2\rho k}(k-1)!/2$.
\end{lemma}
\begin{proof}
In the raw invariant measure of Section~\ref{f3:sec:frame-gram} the tangent coordinates at the identity are the independent entries of the skew-Hermitian matrix $S$ in $J_1S$. At a lower floor the tangent of its orbit map at $e_a$ consists of the complex coordinates of the column $J_1Se_a$ in the orthogonal remaining space and along $e_a$, together with the skew coordinate along $e_a^*$. Differentiating the norm-value coordinate gives $\operatorname{Re}h(e_a,J_1Se_a)$; the normal real coordinate therefore has Jacobian one. The quotient coordinates, together with the independent entries in the Heisenberg column at $e_a^*$, partition the independent real coordinates of $S$ except those on the smaller unitary block. All changes are coordinate permutations, multiplication by signs, or conjugation on a complex coordinate. At the top, the column at the negative unit vector gives the $k$ complex coordinates and the one imaginary coordinate, with the same unit Jacobian for the real normal coordinate. The remaining independent entries are the raw skew coordinates on $U(k)$. Thus repeated disintegration of raw Haar in these coordinates uses exactly the product vector, skew and norm-fibre measures, with raw Haar on $U(k)$. The latter has total mass $\operatorname{vol}U(k)$; replacing it by probability Haar divides by that number. The formula for $dy_B$ divides the same raw Haar by $\operatorname{vol}U(r)$. This proves the comparison. Substitution into the displayed definition of $c_G$ proves the final identity.
\end{proof}

\subsubsection{Weighted square integrals at an arbitrary head}
\label{fl:sec:weighted}

We use the quotient measures already fixed above. At a real place put
$A=\C$, $|u|_A=|u|^2$, $\mathsf M=1$, $D=k-5$, $s=k-3n-6$,
and $\mathfrak c=\pi^2$, where $n=\rho+1$. At the finite places put
$A=A_T$, $\mathsf M=M$, $D=D_f$, $s=s_f$ and $\mathfrak c=1$.
An auxiliary scale has boxes
$A_{(i)}=\{|z|\le L^i\}$ and loss $\Lambda=L^2$ in the first case,
where $L\ge\max(b^{6n+2},8r)$, and boxes
$A_{(i)}=\alpha^{-i}R_T$ and loss $\Lambda=2/|\alpha|_T$ in the second,
where $\alpha$ is integral, self-conjugate and invertible in $A_T$.
All matrix and vector sizes below are entrywise sizes in these boxes.
Thus a sum increases the larger size by at most one, a matrix
product increases the sum of the sizes by at most one, and the
unitary inverse increases size by at most four. These deliberately
uniform rules cover both kinds of places.

Let $\eta_a$ be Haar measure on $N_a$ for $a<\rho$ and the unit
mass for $a\ge\rho$. Let $\theta_a$ be the specified floor measure,
including $\theta_n$, the terminal measure on $H$.
Write
\[
 Q_a=\theta_n*\cdots *\theta_a,\qquad
 m_j=(\eta_{j-1}*\theta_{j-1})*\cdots*(\eta_0*\theta_0),\qquad
 \mu=m_{n+1}.
\]
These products denote their pushforwards under multiplication. On
left $U$-invariant functions, $Q_0$ is the quotient of $\mu$ by the
same product Haar on $U$. At a real place it is
$\lambda_G\,d\dot g_B$ by Lemma~\ref{a8:lem:real-floor-haar}.
We use a cut vector $F$ with character
$\psi(\mathsf M^{-1}\sigma_0(u))$ and the prescribed box support.
At the finite places $F$ is the actual vector $W_Z$ of
Section~\ref{sec:finite-mass-proof}, or one common scalar multiple
of that vector. This restriction supplies the congruence between
two contributing points that is used below.

For a head $p$ of length $j$, write $P_a(p)=\prod_{h<a}p_h$.
The scale is \emph{adapted} to the head if $P_a(p)^{-1}$ has size
one for $a\le j$. A common scale can always be chosen for finitely
many nonzero heads. At the finite places we also require
$\mathsf M^{-1}$ to have size one when $j>0$.
Put
\[
 d_a=k+1+2(\rho-a-1),\qquad
 \mathfrak m_a(u)=|u|_A^{d_a+1/2},\qquad
 C_a=\mathfrak m_a(\mathsf M)\mathfrak c^D\Lambda^{4900n},
 \qquad L_\Gamma=\Lambda^{10^6n^3}.
\]
Only $a<\rho$ occurs in $C_a$; the terminal cost is one.

At a real place a pair $(v,v')$ is close when
$\|v\|^2+\|v'\|^2<1$. At the finite places closeness means
$v\in R_T^r$ and $\mathsf M^{-1}(v-v')\in R_T^r$.
Let $\mathfrak d_a(g,y)$ be the set of products $h(e_a,\omega)$
where $\omega\in L_a^\perp$ has a lift
$\omega'\equiv\omega\pmod {L_a}$ such that
$(g^{-1}\omega,y^{-1}\omega')$ is close. Define
\[
 \Delta_a(g,y)=\operatorname{vol}(\mathfrak d_a(g,y))^{-1},
 \qquad P_j(g,y)=\prod_{a<j}\Delta_a(g,y)^{-s}.
\]
This agrees with the finite depth of Section~\ref{sec:finite-mass-proof}.
A point is near at $j$ when an element of $R^{(j)}$ moves it into
the fixed box. A relative position is arbitrary at a real place;
at the finite places it is a position as defined in that section.
The position ball $B_\Gamma$ consists of such positions for which
$\mathsf M^{-1}(x-1)$ has size one.

\begin{lemma}[Common vectors at a real place]\label{fl:lem:common}
Let $E:\C^D\longrightarrow V_\rho$ be the orthonormal free block.
Given $g,y\in G$ and a matrix $A_0$ with at most $\rho$ rows, put
\[
 \mathcal W=\{w:A_0w=0,\
       \|g^{-1}Ew\|^2+\|y^{-1}Ew\|^2<1\}.
\]
There is a nonnegative measurable function $\phi$ such that
$\phi(u)$ bounds both the reciprocal area of
$\{\langle u,w\rangle:w\in\mathcal W\}$ and the area of
$\{c:\langle cu,\mathcal W\rangle\subset\{|z|\le1\}\}$, and
\[
 \int_{\{|u_i|\le L^h\}}\phi(u)^s\,du
 \le\Lambda^{99n(h+1)}\qquad(h\ge0).
\]
\end{lemma}
\begin{proof}
Impose, in addition to $A_0w=0$, the vanishing of the negative
coordinates of $g^{-1}Ew$ and $y^{-1}Ew$. There are at most $3n$
linear conditions. Their kernel contains an $(s+1)$-dimensional
subspace, since $D=s+3n+1$. Let $O$ have orthonormal columns spanning
such a subspace. On this subspace the two transformed vectors lie
in the positive eigenspace of $J_1$, so each has Euclidean norm
$\|w\|$, by preservation of the Hermitian form.
The ball $\{Ot:\|t\|\le1/2\}$ is therefore contained in $\mathcal W$.
With $q(u)=\|O^*u\|^2$, the image of this ball under pairing with
$u$ contains the disk of radius $\sqrt{q(u)}/2$.
Both asserted area bounds follow with $\phi(u)=36/q(u)$, assigning
$+\infty$ when $q(u)=0$.

Complete $O$ to a unitary basis. The image of the original box
lies in the ball of radius $L^{h+1}$ in every new coordinate,
because $D\le r\le L$. Integrating first in its first $s+1$
coordinates and then in the remaining $3n$ gives
\[
 \int_{q\le R}(36/q)^s\,\frac{\pi^{s+1}q^s}{s!}\,dq
   =\frac{\pi(36\pi)^s}{s!}R
   \le 4\cdot3^{144}R,\qquad R=L^{2h+3}.
\]
Here $(36\pi)^s/s!\le e^{36\pi}<3^{144}$.
The remaining coordinates contribute at most
$(\pi L^{2h+2})^{3n}$. The product is bounded by
$L^{198n(h+1)}$, since $L\ge4$ and
$145+(2h+3)(3n+1)\le198n(h+1)$.
\end{proof}

At the finite places Lemma~\ref{lem:mass-common} gives these same
two bounds and the moment bound, with the smaller exponent $s_f$.
Indeed $D_f-s_f=6\rho+10$ and
$\zeta_T|\alpha|_T^{-h(6\rho+10)}
\le\Lambda^{99n(h+1)}$. Thus the following argument applies to
the actual local spaces on both sides.

\begin{lemma}[Comparison of successive quotient lengths]
\label{fl:lem:quotient-descent}
Suppose lengths on $L_{a+1}^\perp/L_{a+1}$ at $g,y$ differ
by size at most $t$ after division of their difference by
$\mathsf M$. Suppose $e_a$ has lifts $f,f'$ at the two points
of size $c$, and has dual lifts $\zeta,\zeta'$ with
$h(e_a,\zeta)=1$, $\zeta'\equiv\zeta\pmod {L_a}$,
$g^{-1}\zeta$ of size $c$, and
$\mathsf M^{-1}(g^{-1}\zeta-y^{-1}\zeta')$ of size $c$.
Then the comparison on $L_a^\perp/L_a$ has loss at most
$t+4c+12$.
\end{lemma}
\begin{proof}
For $\omega\in L_a^\perp$ with $g^{-1}\omega$ of size $i$,
put $\beta=h(e_a,\omega)$ and $\omega_0=\omega-\beta\zeta$.
Then $\omega_0\in L_{a+1}^\perp$.
Choose its comparison lift $\omega_0'$, and write
$\omega_0'-\omega_0=\mu e_a+v$ with $v\in L_a$.
With $A=g^{-1}\zeta$, $A'=y^{-1}\zeta'$,
$B=g^{-1}\omega_0$, $B'=y^{-1}\omega_0'$, one has
\[
 \mu/\mathsf M
 =-((A-A')/\mathsf M)^*JB-A'^*J(B-B')/\mathsf M.
\]
The lift $\widetilde\omega=\beta\zeta'+\omega_0'-\mu f'$
agrees with $\omega$ modulo $L_a$, and
\[
 \frac{g^{-1}\omega-y^{-1}\widetilde\omega}{\mathsf M}
 =\frac{B-B'}{\mathsf M}
   +\beta\frac{A-A'}{\mathsf M}
   +\frac{\mu}{\mathsf M}y^{-1}f'.
\]
The size rules bound these three terms by, respectively,
$i+2c+4+t$, $i+2c+3$, and $i+4c+10+t$.
Their sum has size at most $i+t+4c+12$.
\end{proof}

\begin{lemma}[Bounds supplied by two near heads]\label{fl:lem:head-box}
If $p$ is adapted of length $j\le\rho$, and $g,w_p^{-1}g$
are near at $j$, then some $\sigma\in G^{(j)}$ makes
$\sigma g$ of size $60n^2$ and $\sigma w_p^{-1}g$
of size $99n^2$. Moreover, if $sg$ and $\eta w_p^{-1}g$
are in the box, with $s,\eta\in R^{(j)}$, then
$p_a,p_a^{-1}$ and every entry of $se_a^*$ have size
$10n$ for $a<j$.
\end{lemma}
\begin{proof}
The matrix $X=sw_p\eta^{-1}=(sg)(\eta w_p^{-1}g)^{-1}$
has size at most seven. Its minor on the first $a+1$
isotropic columns, the first $a$ dual rows, and a row $i$
is
\[
 P_{a+1}(p)(se_a^*)_i.
\]
This follows by triangular expansion: the first $a$ pivots
are $p_0,\ldots,p_{a-1}$, and the last column has pivot
$p_a(se_a^*)_i$. A determinant of order at most $\rho$
whose entries have size seven has size at most $8\rho$.
Multiplying by the adapted inverse product proves the
dual-column bound. The same minors give the bounds for
$P_a(p)$, hence for $p_a=P_a(p)^{-1}P_{a+1}(p)$
and its inverse.

Write a near multiplier as $\sigma\nu$, with
$\sigma\in G^{(j)}$ and $\nu\in U_{<j}$.
After conjugating $\nu$ by $\sigma$, it suffices to bound
$s^{-1}$ for $s\in U_{<j}$ with the just bounded dual
columns. On $L_j^\perp/L_j$ this unipotent is the identity.
The vectors $e_a^*$ are dual comparison lifts of size
$10n+1$ at $1$ and $s^{-1}$. Applying
Lemma~\ref{fl:lem:quotient-descent} through $j$ floors
bounds the entries of $s^{-1}$ by size
$(4(10n+1)+12)j+5$. Multiplication by the box element
gives $60n^2$. The entries of $w_p^{-1}$ are
$0,1,\bar p_a,p_a^{-1}$, so its multiplication costs at
most $10n+1$, within $99n^2$. It commutes with $\sigma$.
\end{proof}

\begin{lemma}[Depth integration and the inverse head weight]
\label{fl:lem:depth-integrals}
For the actual local data and an adapted head $p$ of length
$j\le\rho$,
\begin{align*}
 \int_{\sigma g\ {\rm near\ at}\ a+1}
       \Delta_a(\sigma g,\sigma y)^s\,d\theta_a(\sigma)
       &\le\Lambda^{10000n},\\
 \int_{U_{<j}}\!1_{B_\Gamma}(g^{-1}\nu y)P_j(g,\nu y)\,d\nu
       &\le\prod_{a<j}C_a \quad(g\ {\rm near\ at}\ j),\\
 \int_{U_{<j}}\!
       1_{\{w_p\nu g\ {\rm near\ at}\ j\}}
       P_j(w_p\nu g,w_p\nu gx)^{-1}\,d\nu
       &\le L_\Gamma\prod_{a<j}\mathfrak m_a(p_a)^{-1}
       \quad(g\ {\rm near\ at}\ j).
\end{align*}
The last estimate also holds after multiplication by a
nonnegative $R^{(j)}$-invariant function supported on the
near set and unfolding the lower floor variables.
\end{lemma}
\begin{proof}
The proof uses the common-vector bound and records the coordinate
costs. For the first inequality move the first point to the box.
Each common vector $Ew$ gives a stable vector $\sigma Ew$,
so
$\Delta_a(\sigma g,\sigma y)
\le\phi(E^*J\sigma^{-1}e_a)$.
On the active set the orbit vector has size seven.
Solving the norm in one reserved block leaves the free
coordinates with density at most $\Lambda^{99n(h+6)}$
on size $h$; this is the projection estimate in the proof of
Lemma~\ref{a8:lem:two-block}.
Use it at size eleven, then the common-vector moment.
The resulting exponent is at most
$99n\cdot13+99n\cdot12\le10000n$.

For the second inequality first take $g$ in the box.
For a stable pair $\zeta,\zeta'$ at $(g,n_a(\omega,\beta)y)$
and a common vector $o=Ew$, the Eichler formula gives
\[
 \overline{h(e_a,\zeta)}\,h(\omega,o)
 =h(g^{-1}\zeta,g^{-1}o)
   -h((n_a y)^{-1}\zeta',y^{-1}o).
\]
After division by $\mathsf M$, the right side is in the
product-difference set of close pairs: the unit disk at
infinity and $R_T$ at the finite places.
The second common-vector bound therefore gives
$\Delta_a(g,n_a y)^{-1}
\le\phi(E^*J\mathsf M^{-1}\omega)$.
If two translates contribute to $B_\Gamma$, their difference
has the form
$g\mathsf M^{-1}(h_0-h_1)h_1^{-1}g^{-1}$
with $h_i\in B_\Gamma$.
The corresponding dual column has size at most seventeen.
For fixed vector coordinate, its skew coordinates have mass
at most $|\mathsf M|_A^{1/2}\Lambda^{19}$.
Changing $\omega=\mathsf M v$ contributes
$|\mathsf M|_A^{d_a}$.
Projection and the common moment, at sizes twenty-one and
twenty-two, thus cost at most
\[
 \mathfrak m_a(\mathsf M)
 \Lambda^{19+99n\cdot23+99n\cdot22}
 \le\mathfrak m_a(\mathsf M)\Lambda^{4600n}.
 \]
Successive integration over $N_0,\ldots,N_{j-1}$ proves
the second estimate, since earlier factors preserve the next
depth and $C_a$ is larger than this one-step cost.
For a general near point conjugate the unipotent variable
by the $G^{(j)}$ factor of its near multiplier.
This preserves Haar and the relative position.

For the final inequality use the section
$z_c(n)=c\,n^{-1}e_a^*$ with $c=\bar p_a$.
Lemma~\ref{fl:lem:head-box} puts this section on the active
set in size $20n$. Its measure is
$|c|_A^{d_a}$ times the image of $dn$.
Integrating the skew coordinate first and projecting to the
free block bounds its density by
\[
 |c|_A^{-1/2}
 \Lambda^{h+3+99n(h+7)}
\]
at size $h$. Indeed the vector change has modulus
$|c|_A^{-d_a}$, which cancels the displayed section multiplier.
The skew fibre has mass at most
$|c|_A^{-1/2}\Lambda^{h+3}$. To see this without requiring
$c$ to be self-conjugate, fix the vector coordinate and let
$S$ be the allowed skew coordinates. The formula for
$z_c(n)$ gives $c(\beta-\beta')$ of size $h+2$ for
$\beta,\beta'\in S$. The measure-preserving additive map
$(\beta_1,\beta_2)\mapsto\tau\delta^{-1}\beta_1+\beta_2$
from two skew coordinates to $A$, with
$(\tau,\delta)=(1/2,i/2)$ over $\C$ and
$(\tau_0,\delta_0)$ at the finite places, shows
$\operatorname{vol}(S)^2\le |c|_A^{-1}\Lambda^{2h+6}$:
the image of the differences of $S\times S$, multiplied
by $c$, lies in the box of size $h+4$, whose volume is
at most $\Lambda^{h+5}\le\Lambda^{2h+6}$.
Taking square roots proves the bound. This is a fibre
inequality; multiplication by an arbitrary $c$ need not
preserve the skew subspace.
Apply the common-vector bound with the additional
$\rho$ rows that force the lower unipotent coordinates to
vanish. Reversing the section measure supplies the remaining
$|p_a|_A^{-d_a}$.
At $h=20n$ the total cost is at most
\[
 \mathfrak m_a(p_a)^{-1}
 \Lambda^{20n+3+99n(20n+7)+99n(20n+6)}
 \le\mathfrak m_a(p_a)^{-1}\Lambda^{10^6n^2}.
\]
Integrate through the $j$ floors. Their sum of loss exponents
is at most $10^6n^3$; all changes are triangular translations
or unitary conjugations and preserve the specified Haar.
Tonelli gives the weighted version.
\end{proof}

\paragraph{Correlations and their weighted squares.}
Let $d=w_q^{-1}w_p$, so $d$ commutes with $G^{(j)}$, and put
$k^d(g,y)=\langle F(g),F(dy)\rangle$.
For either $k^1$ or $k^d$ define
\[
 k_a(g,y)=\int k(zg,zy)\,dQ_a(z),\qquad
 a_a(x,g)=P_a(g,gx)|k_{a+1}(g,gx)|^2,
\]
\[
 N_j^k(x)=\sum_{a=j}^{\rho}
       \int a_a(x,g)\,d(\theta_a*\cdots*\theta_0)(g),\qquad
 \mathcal N(k)=\iint|k(g,y)|^2\,dQ_0(g)dQ_0(y).
\]
The finite partial correlations have the absolute quotient
bounds already proved for $W_Z$. At infinity they have the
same property by boundedness, box support and the floor
density bound. Stabilizer characters cancel in simultaneous
translation, and have modulus one in each separate variable.
Thus the following calculations are with functions on the
indicated quotients.

\begin{proposition}[One frame with a prescribed head]
\label{fl:prop:one-frame}
For $k=k^d$ and $j\le\rho$,
\[
 \int_{B_\Gamma}N_j^k(x)\,d\mu(x)
 \le n\left(\prod_{a<\rho}C_a\right)\mathcal N(k).
\]
\end{proposition}
\begin{proof}
Set
$m_a(g,y)=\int_{U_{<a}}1_{B_\Gamma}(g^{-1}\nu y)d\nu$
and $Q_a^k(g,y)=1_{\{m_a(g,y)>0\}}|k_{a+1}(g,y)|^2$.
For $j\le a<\rho$, the character computation gives
\[
 k_{a+1}(g,n_a(\omega,\beta)y)
 =\int\psi(-\mathsf M^{-1}h(\omega,\sigma^{-1}e_{a+1}))
     k_{a+2}(\sigma g,\sigma y)\,d\theta_{a+1}(\sigma).
\]
The twist $d$ makes no change here, because it commutes with
$G^{(a)}$. Center the support at a point $n_0$ where the
cut square is nonzero. More explicitly, decompose a near
multiplier as $tr\nu$, with $t\in G^{(a+1)}$,
$r\in N_a$, $\nu\in U_{<a}$, and substitute
$n=r^{-1}t^{-1}n_a(v)trn_0$.
This preserves Heisenberg Haar, and
$trn_0(trn)^{-1}=n_a(v)^{-1}$.
Two contributing positions therefore give
a dual-column difference of size seventeen after division
by $\mathsf M$, as in Lemma~\ref{fl:lem:depth-integrals}.
Move the first point into the box and use the orbit
coordinate $\sigma^{-1}e_{a+1}$.
Its support has size at most seven. Integrating the skew
coordinate first, and then applying
Lemma~\ref{a8:lem:two-block} with vector scale
$u=\mathsf M$ and frequency $\xi=\mathsf M^{-1}$,
gives
\[
 \int_{N_a}Q_a^k(g,ny)\,dn
 \le C_a\int Q_{a+1}^k(\sigma g,\sigma y)
                       \,d\theta_{a+1}(\sigma).
\]
The frequency-scale product is one. The coordinate exponent
is $100n(1+17+31)=4900n$, and its measure multiplier is
$\mathfrak m_a(\mathsf M)$, explaining all factors of $C_a$.
If $m_{a+1}=0$, both the support assertion and the inequality
follow by Tonelli. Otherwise the right cut is one throughout
the quotient orbit. At $a=\rho$, the same step is
Cauchy--Schwarz on the terminal compact support, of mass
at most one.

Let $\rho_a$ be the quotient of $\mu$ by $U_{<a}$, represented
by the remaining convolution factors. Then
$\rho_a=\eta_a*\rho_{a+1}$. Define
\[
 \mathcal A_a=\iint Q_a^k(g,y)\,d\rho_a(y)
                    d(\theta_a*\cdots*\theta_0)(g).
\]
Moving the $G^{(a+1)}$ factor through the lower unipotent
factors preserves Haar. The preceding inequality therefore
gives $\mathcal A_a\le C_a\mathcal A_{a+1}$ and
$\mathcal A_\rho\le\mathcal N(k)$.
In the integral of $a_a$, substitute $x=g^{-1}\nu y$.
The modulus of $k_{a+1}(g,\nu y)$ is independent of $\nu$.
The second estimate of Lemma~\ref{fl:lem:depth-integrals}
bounds its depth-weight integral by $\prod_{h<a}C_h$.
Thus each of the at most $n$ terms of $N_j^k$ has integral
at most $(\prod_{a<\rho}C_a)\mathcal N(k)$.
\end{proof}

\begin{proposition}[Integration of a two-frame gain]
\label{fl:prop:two-frame}
Put $\mathcal N=\mathcal N(k^1)$ and
\[
 D_p=\prod_{a<j}\mathfrak m_a(p_a)^{-2},\qquad
 \mathcal W_\Gamma(x)=D_pL_\Gamma^3
                         N_0^{k^1}(x)N_j^{k^d}(x).
\]
If $S\subset B_{\Gamma'}$, the scale $\Gamma$ is adapted to
both heads, and $f\ge0$ satisfies
$f(x)^2\le e^2\mathcal W_\Gamma(x)$ on $S$, then
\[
 h_j(p,q)\int_S f\,d\mu
 \le e\,\mathcal N
       \left(\prod_{a<\rho}\mathfrak m_a(\mathsf M)\right)
       \mathfrak c^{D\rho}
       \Lambda^{1500000n^3+1}(\Lambda')^{25000n^2}.
\]
\end{proposition}
\begin{proof}
Let $V'=\prod_{a<\rho}C'_a$ and
$J=\prod_{a<j}|p_a/q_a|_A^{d_a+1}$.
Lemma~\ref{a8:lem:head-jacobian} and
Proposition~\ref{fl:prop:one-frame} give
\[
 \int_{B_{\Gamma'}}N_0^{k^1}\le nV'\mathcal N,\qquad
 \int_{B_{\Gamma'}}N_j^{k^d}\le nV'J\mathcal N.
\]
Cauchy--Schwarz hence bounds the square of $\int_S f$ by
$e^2D_pL_\Gamma^3(nV')^2J\mathcal N^2$.
The exact cancellation
$h_j(p,q)^2D_pJ=|P_j(q)|_A^{-1}$
is at most $\Lambda^2$ by adaptation.
Finally $n\le(\Lambda')^n$ and
$n+4900n\rho\le25000n^2$.
Taking square roots proves the assertion.
\end{proof}

A point $g$ is \emph{active} for $(j,p,q,x)$ when
$k^1(g,gx)\ne0$ and the points $w_p^{-1}g$ and
$w_q^{-1}gx$ are near at $j$. At a finite place choose a nonzero
coordinate in the pairing $\langle W_Z(g),W_Z(gx)\rangle$.
Both factors then use the same class $c\in K_M\backslash Z$.
The support formula preceding \eqref{eq:finite-pair-unfold}
gives $u,v\in U$ with $ug,vgx\in K_Mc\subset K$.
Consequently $\mathsf M^{-1}(vgx-ug)$ is integral.
This conclusion uses the actual coordinate pairing, as well as
the support of its factors.

\begin{lemma}[Separation and the first large depth]
\label{fl:lem:deep-gain}
Let $\mathcal M_j(x)$ be the absolute double-pivot majorant
of the floor form. Let $V\ge1$ bound the mass of a near pivot
at the chosen scale. Then
\[
 \mathcal M_j(x)^2\le V^2\mathcal W_\Gamma(x).
\]
If every active pair at $x$ has some depth
$\Delta_a\ge\epsilon^{-1}$ with $j\le a<\rho$,
where $0<\epsilon<1$, then
\[
 \mathcal M_j(x)^2\le\epsilon^s V^2\mathcal W_\Gamma(x).
\]
\end{lemma}
\begin{proof}
For a partial correlation define $b_l(x,g)$ recursively by
$b_l=\int(a_l+b_{l+1})(x,\sigma g)d\theta_l(\sigma)$
and $b_n=0$. Its integral over the lower floors is $N_l^k$.
Cauchy--Schwarz on a pivot of mass at most $V$ gives
$(\int|k_{l+1}|d\theta_l)^2\le Vb_l/P_l$.
Under the depth assumption, expand the quotient integrals
until the first depth at least $\epsilon^{-1}$. Higher
floor factors preserve all earlier depths. The terminal
term with no such depth is zero by the active-pair
assumption. On the piece first cut at $a$,
$P_{a+1}\le\epsilon^sP_a$.
Weighted Cauchy--Schwarz and the first estimate of
Lemma~\ref{fl:lem:depth-integrals}, iterated over at most
$\rho$ floors, give
\[
 \left(\int|k_{l+1}|d\theta_l\right)^2
 \le\epsilon^s\Lambda^{10^6n^3}b_l/P_l.
\]
The loss absorbs the number of pieces, since
$2\rho+10000n\rho\le10^6n^3$.

To combine the two pivots use crossed Cauchy--Schwarz:
pair the numerator $b_j$ of the first frame with
the inverse weight of the second, and conversely.
Unfold $m_j$ into its lower unipotents and quotient floors.
The last estimate of Lemma~\ref{fl:lem:depth-integrals},
once for $p$ and once after $g\mapsto w_pg$, costs
$D_pL_\Gamma^2$.
The remaining integrals are $N_j^{k^1}$ and $N_j^{k^d}$,
and $N_j^{k^1}\le N_0^{k^1}$.
The spare third power of $L_\Gamma$ absorbs the first-depth
loss. If the active pair arises in the second pivot, make
the same argument with the conjugate head. This proves
both inequalities with precisely $\mathcal W_\Gamma$.
\end{proof}

\begin{lemma}[Distant positions force a large depth]
\label{fl:lem:far-depth}
At a real place, suppose $p,q$ are adapted to $L$ and
$T\ge L^{11n}$. If $x$ has an active pair and some entry
of $x-1$ exceeds $T^{99n}$, then the reciprocal squared
radius of $\mathfrak d_a(g,gx)$ is at least $T^2$
for some $a\ge j$. At the finite places put
$J_x=\{c\in R_T:c\mathsf M^{-1}(x-1)\text{ integral}\}$
and $N_x=|J_x|_T^{-1}$.
If $0<\epsilon<1$ and
$\Lambda^{990n^2}\le\epsilon^{400n^2}N_x$,
then every active pair has $\Delta_a\ge\epsilon^{-2}$
for some $a\ge j$.
\end{lemma}
\begin{proof}
First record the bounded-position implication. At a real place,
nonzero correlation supplies $ug,vgx$ in the box for $u,v\in U$;
their difference has size at most two and $\mathsf M=1$.
At the finite places use the same-coordinate congruence just
proved for an active point. In both cases
$(vgx-ug)/\mathsf M$ has size at most two.
On $L_\rho^\perp/L_\rho$ choose the comparison lift
$v^{-1}u\omega$. The identity
\[
 \frac{g^{-1}\omega-(gx)^{-1}v^{-1}u\omega}{\mathsf M}
 =(vgx)^{-1}\frac{vgx-ug}{\mathsf M}\,g^{-1}\omega
\]
has loss nine. If each stable-product set contains a unit
whose inverse has size one, division of its stable lift
gives dual lifts of size five.
The lifts of $e_a$ supplied by $u^{-1},v^{-1}$ have the
same bound. Lemma~\ref{fl:lem:quotient-descent} therefore
gives loss $9+32\rho$ on the whole space.
Passing from $x^{-1}-1$ to $x-1$ costs at most four,
so $\mathsf M^{-1}(x-1)$ has size $99n$.

Over $\C$, homogeneity of the close-pair condition makes
$\mathfrak d_a$ the disk $|c|^2d_a<1$, where $d_a$ is
the infimum of the sum of squared lengths of stable dual
lifts. Thus $\Delta_a=d_a/\pi$.
If every $d_a<T^2$ after the head, the number $T^{-1}$
belongs to every such disk. Before the head, the
dual-column estimate in Lemma~\ref{fl:lem:head-box}
gives stable equal lifts
$L^{-(8\rho+9)}e_a^*$: their two squared lengths sum to
at most $2rL^{-4}<1$.
Their products have inverses of size one at scale $T$.
The bounded-position implication contradicts the stated
entry bound.

At the finite places the stable products are principal
fractional ideals. On the near set their generators
$c_a$ are integral. If all depths after the head are
less than $\epsilon^{-2}$, choose generators with
$|c_a|_T>\epsilon^2$ and set
$C=\prod_{j\le a<\rho}c_a\bar c_a$.
Then $|C|_T>\epsilon^{4n}$.
The preceding head columns give stable products of size
$10n$ before the head. At the scale $\alpha^{10n}C$
every stable-product ideal therefore contains a generator
whose inverse has size one. The bounded-position
implication yields $(\alpha^{10n}C)^{99n}\in J_x$, whence
\[
 |C|_T^{99n}\le N_x^{-1}\Lambda^{990n^2}
       \le\epsilon^{400n^2}.
\]
But $|C|_T^{99n}>\epsilon^{396n^2}$, a contradiction.
\end{proof}

\begin{lemma}[Shells and their covering cost]\label{fl:lem:shells}
The relative positions can be partitioned into dyadic
shells of height $H=2^i$. Each shell is covered by at most
$2H^{9n}$ position balls of loss at most $\Lambda H^2$.
For $0<\epsilon<1$, the inequality
$\Lambda^{1200n^2}\le\epsilon^{400n^2}H$
forces a depth at least $\epsilon^{-2}$ after the head
at every active point in that shell.
\end{lemma}
\begin{proof}
At infinity use the least $i$ bounding every entry of
$x-1$ by $2^i$. A single ball at scale $LH$ covers the
shell. Put $T=L^{11n+1}/\epsilon$.
The displayed inequality implies $2T^{99n}\le H$,
since $(11n+1)99n+1\le2400n^2$.
Minimality of $i$ and Lemma~\ref{fl:lem:far-depth}
give $d_a\ge T^2\ge4\epsilon^{-2}$ and hence
$\Delta_a=d_a/\pi\ge\epsilon^{-2}$.

At the finite places use $H/2<N_x\le H$, putting the
integral positions in the first shell. The number of
nonzero ideals of index at most $H$ is at most
$H^{m_f}\zeta_T\le2H^{9n}$.
For $J_x=cR_T$, the scale $\alpha\bar cc$ has loss
$\Lambda N_x^2\le\Lambda H^2$ and its ball contains
the corresponding positions. Since $H\le2N_x$,
the displayed condition implies that of
Lemma~\ref{fl:lem:far-depth}.
\end{proof}

\subsubsection{The two frequency gains}
\label{fl:sec:gains}

Retain the measures and the two pairing kernels of
Section~\ref{fl:sec:weighted}. Put $d=w_q^{-1}w_p$ and define
\begin{align*}
 \mathcal A_j(x,g;\omega)
 &=\iint\omega(\sigma\tau^{-1})
       k^1_{j+1}(\sigma g,\sigma gx)
       \overline{k^d_{j+1}(\tau w_p^{-1}g,\tau w_p^{-1}gx)}
                               \,d\theta_j(\tau)d\theta_j(\sigma),\\
 I_j(p,q;\omega)&=h_j(p,q)\iint
       \mathcal A_j(x,g;\omega)\,dm_j(g)d\mu(x).
\end{align*}
For a bounded weight $\omega$, write
$\mathcal F_j(x;\omega)=\int|\mathcal A_j(x,g;\omega)|dm_j(g)$.
The absolute double-pivot majorant $\mathcal M_j$ is obtained
by putting absolute values inside both pivot integrals.
Thus
\[
 |I_j(p,q;\omega)|\le
 h_j(p,q)\int\mathcal F_j(x;\omega)\,d\mu(x),\qquad
 \mathcal F_j(x;\omega)\le\mathcal M_j(x)
 \quad (|\omega|\le1).
\]
Here $I_j$ includes the head density $h_j$ and the two measures
$m_j,\mu$; no quotient measure is multiplied into it a second time.

\begin{lemma}[Frequency at the next pivot]\label{fl:lem:free-gain}
Suppose the scale is adapted to $p$, $j\le\rho$, and $x$ is a
relative position. If $\xi\in A^\times$ and the character
$\psi(\eta z)$ agrees with $\psi(\xi z)$ on the box of size
$200n^2$, then
\[
 \mathcal F_j\bigl(x;y\mapsto
       \psi(\eta h(e_j,ye_j))\bigr)^2
 \le (\mathfrak c/|\xi|_A)^D\mathcal W_\Gamma(x).
\]
At the last pivot $e_\rho$ denotes the negative frame vector.
\end{lemma}
\begin{proof}
Put $d=w_q^{-1}w_p$ and, with $g$ fixed, set
\[
 f(\sigma)=k^1_{j+1}(\sigma g,\sigma gx),\qquad
 f'(\tau)=k^d_{j+1}(\tau w_p^{-1}g,\tau w_p^{-1}gx).
\]
The double-pivot integral is
\[
 \iint\psi\bigl(\eta h(o_j(\sigma),o_j(\tau))\bigr)
       f(\sigma)\overline{f'(\tau)}
                  \,d\theta_j(\tau)d\theta_j(\sigma),
 \qquad o_j(\sigma)=\sigma^{-1}e_j.
\]
If it is nonzero, both $g$ and $w_p^{-1}g$ are near at $j$.
Lemma~\ref{fl:lem:head-box} supplies a single $t\in G^{(j)}$
for which $tg$ has size $60n^2$ and $tw_p^{-1}g$ has size
$99n^2$. On the support of $f$, the vector $to_j(\sigma)$
has size $60n^2+6$; on the support of $f'$ the corresponding
size is $99n^2+6$. Indeed, a further near multiplier fixes
$e_j$; moving it across the inverse in $o_j$ leaves just
the bounded first point and a box vector. Invariance of the
Hermitian form makes the phase unchanged under $t$. Its argument
has size at most $200n^2$, so the character can be replaced by
the one of frequency $\xi$.

Apply Cauchy--Schwarz in the first orbit variable and
Lemma~\ref{a8:lem:two-block} in the second. The constant apart
from $(\mathfrak c/|\xi|_A)^D$ is at most $L_\Gamma$, since
\[
 99n(60n^2+12)+99n(99n^2+12)\le10^6n^3.
\]
The remaining factors are the two squared pivot norms.
Integrate in the lower variable by crossed Cauchy--Schwarz,
using the inverse-head estimate of
Lemma~\ref{fl:lem:depth-integrals} on each side. Its multiplier
is $D_pL_\Gamma^2$. The numerator integrations give
$N_j^{k^1}$ and $N_j^{k^d}$; the first is at most
$N_0^{k^1}$. Their product, with the three powers of
$L_\Gamma$, is exactly $\mathcal W_\Gamma$.
\end{proof}

\begin{lemma}[Frequency from unequal last head entries]
\label{fl:lem:head-gain}
Let $j=i+1\le\rho$, let the scale be adapted to $p$,
let $x$ be a relative position, and suppose
\[
 \xi=\mathsf M^{-1}(p_i^{-1}-q_i^{-1})\in A^\times.
\]
Then
$\mathcal F_j(x;1)^2\le
(\mathfrak c/|\xi|_A)^D\mathcal W_\Gamma(x)$.
\end{lemma}
\begin{proof}
On $N_i$ the characters of the two frames differ by
\[
 \mathsf M^{-1}\bigl(\sigma_0(dnd^{-1})-\sigma_0(n)\bigr)
       =-\xi p_i\sigma_0(n),\qquad d=w_q^{-1}w_p.
\]
To verify the identity, conjugate the vector and skew
coordinates in the Eichler matrix by $d$. The simple-root
entry is multiplied by $p_i/q_i$; hence its difference is
$\mathsf M^{-1}(p_i/q_i-1)=-\xi p_i$.
Use the section vector $y'(n)=\bar p_i n^{-1}e_i^*$,
which satisfies $h(e_i,y'(n))=\bar p_i$.
If $\omega$ is the vector coordinate of $n$, then the
Eichler formula gives
$h(y'(n),o_{i+1})=-p_i h(\omega,o_{i+1})$;
the other coordinates are orthogonal to $o_{i+1}$.
The next-pivot expansion reads
\[
 k^d_{i+1}(ng,ng')
 =\int\psi\bigl(-\xi h(y'(n),o_{i+1}(\sigma))\bigr)
       k^d_{i+2}(\sigma g,\sigma g')\,d\theta_{i+1}(\sigma).
\]
This follows by writing $\sigma n\sigma^{-1}$ in its
unipotent coordinates. Its simple-root character is the
displayed pairing; the remaining factors fix $e_{i+1}$
and their characters cancel in the two arguments.

We apply the section Parseval calculation on the set
$S=\{n\in N_i:ng,\ w_p ng\text{ are near at }i+1\}$.
For every $n\in S$, the head bound gives a multiplier
$t_n\in G^{(i+1)}$ for which $t_nng$ has size $99n^2$.
Fix $n_0\in S$. The dual-column difference
\[
 ((t_{n_0}n_0(t_{n_0}n)^{-1}-1)e_i^*)
\]
has size $198n^2+6$, since it can be computed using
$t_{n_0}n_0g$ and $t_nng$ and the remaining floor factor
fixes $e_i^*$. Multiplication by $p_i$ gives size at most
$999n^2$. Thus the section calculation has centre size
$99n^2$, vector-difference size $999n^2$ and scale
$p_i^{-1}$. Its frequency is $-\xi p_i$; the product
of frequency and scale is $-\xi$. The vector Jacobian
and the skew-fibre bound give
\begin{align*}
 &\int_S |k^d_{i+1}(ng,ng')|^2\,dn\\
 &\qquad\le (\mathfrak c/|\xi|_A)^D
        \mathfrak m_i(p_i)^{-1} L_\Gamma
        \int |k^d_{i+2}(\sigma g,\sigma g')|^2
                                      \,d\theta_{i+1}(\sigma).
\end{align*}
The loss is valid because
$100n(99n^2+999n^2+31)\le10^6n^3$.
The skew contribution here is the fibre inequality of
Lemma~\ref{fl:lem:depth-integrals}; arbitrary head entries
are not assumed to preserve the skew line.

For completeness, the crossing uses the weight of length
$i$ on the first correlation and length $i+1$ on the second.
On their common support,
\[
 P_i(w_{p|i}w_p^{-1}g,w_{p|i}w_p^{-1}gx)^{-1}
      =P_i(g,gx)^{-1},
\]
where $w_{p|i}$ is the Weyl product with the last factor
omitted. The quotient $w_{p|i}w_p^{-1}$ belongs to the
partial triangular subgroup that fixes the preceding
isotropic vectors; those depths are invariant under its
simultaneous action on both arguments.
Crossed Cauchy--Schwarz, followed by the inverse-head
estimate for lengths $i$ and $i+1$, costs
$D_pL_\Gamma^2$ after the displayed section factor has
been included. The two remaining numerator integrals
are bounded by $N_0^{k^1}$ and $N_{i+1}^{k^d}$.
This gives the asserted three powers of $L_\Gamma$ and
the exact head multiplier $D_p$.
\end{proof}

\subsubsection*{Summation of the local floor bounds}
We now sum the real shell bounds, following the numerical organization of \cite{sernau-grh}. The preceding local estimates apply to the same correlations and the head Jacobian of Lemma~\ref{a8:lem:head-jacobian}. They give the quantitative frequency bound used in the common-entry sieve.

Write $n=n_B$, let $R_b$ denote the real box radius, bounded by $b^{7n}$ for sufficiently large $x$, and set $s=k-3n-6$. Fix a pair of heads $p,q$ of length $j\le\rho$. Write $H_j(p,q)$ for their positive head-density multiplier, $C_F$ for the real floor normalization, and $\mathcal M_j(g)$ for the ordinary absolute floor majorant of the integrand at relative position $g$. For a nonnegative test $F(g)\le\mathcal M_j(g)$, the local gain has the form
\[
 F(g)^2\le V_b^2 t^{-2s} Q_j(g)\quad(t>1),\qquad
 V_b=(\pi R_b^{24})^kR_b^{9999n}.
\]
Here $Q_j$ is the product of the weighted square integrals in the same gauge, and $t=1$ uses the absolute majorant. Let $L_0\ge R_b$ be a gauge adapted to both heads and put $\Lambda_0=L_0^2$. The local weighted-square estimate on a relative-position box of radius $H$ bounds the integral with head factor over the box by
\[
 \Lambda_0^{2\cdot10^6n^3}H^{10^5n^2}\pi^{2(k-5)\rho}\mathcal N_j
\]
times the square-root gain, where $\mathcal N_j$ is the squared-correlation integral with the two original quotient measures. In the real normalized calculation $d_I C_F\mathcal N_j\le\lambda_G^{-1}$, with $d_I$ the Bessel coordinate dimension and $\lambda_G$ of Lemma~\ref{a8:lem:real-floor-haar}. The normalization uses the Hermitian head cancellation; no factor for the unipotent measure is inserted again.

Partition relative positions by the least dyadic radius $H=2^i$ of their matrix entries, with $i\ge0$. On the shells with $H\le\Lambda_0^{2400n^2}$ use the gain $g_H=t^{-1}$. On larger shells the deep-floor bound supplies the additional gain $H^{-1/(800n^2)}$; use
\[
 g_H=\min(t^{-1},H^{-1/(800n^2)}).
\]
For sufficiently large parameters $s\ge10^{10}n^4$. We check the summation explicitly. In the small range,
\[
 H^{1+10^5n^2}g_H^{9\cdot10^7n^4}\le
 \Lambda_0^{2400n^2(1+10^5n^2)}\le\Lambda_0^{9\cdot10^8n^4}.
\]
In the large range,
\[
 H^{1+10^5n^2}g_H^{9\cdot10^7n^4}
 \le H^{1+10^5n^2-(9\cdot10^7/800)n^2}
 =H^{1-12500n^2}\le1.
\]
In both ranges $g_H^{s-9\cdot10^7n^4}\le t^{10^8n^4-s}$. Thus we can sum with the factor $H^{-1}$; the sum of these factors for $i\ge0$ is two. Including the weighted-square factor and $V_b$ gives a bound of the form
\[
 d_I C_F H_j(p,q)\int F(g)\,dg
 \le \Theta L_0^{2\cdot10^9n^4} R_b^{24k}\, t^{10^8n^4-s},
 \qquad \Theta=\frac{\pi^{(2\rho+1)k}}{\lambda_G}.
\]
The exponent $2\cdot10^9n^4$ here is a convenient slightly larger bound: the box factor contributes $4\cdot10^6n^3$, the small-shell estimate $1.8\cdot10^9n^4$, and $R_b^{9999n}$ and the dyadic factor can be absorbed in the remaining allowance. The power of $\pi$ before enlarging it to $\pi^{(2\rho+1)k}$ is $k+2(k-5)\rho$. Together with the preceding per-shell and deep-floor inequalities, this proves absolute convergence at $t=1$ and the quantitative decay on the whole group.

For a frequency $\xi\ne0$, choose $t=\max(1,R_b^{24}|\xi|)$. The two-block Fourier estimate of Lemma~\ref{a8:lem:two-block} is applied to the appropriate pivot integrals with the integrated weighted-square norm. If the resulting local gain is $(\pi/|\xi|)^{k-5}$, then, for $t>1$, it is bounded by $(\pi R_b^{24})^k t^{-s}$ because $s\le k-5$ and $t\ge1$. This gives the displayed gain with $V_b$ and permits the shell estimate. The same calculation is used for the difference of inverse head entries; the frequency is then the actual difference, not a separately chosen scalar. Let $w_j(p)$ be the head weight that vanishes if a partial product $P_a(p)$, $1\le a\le j$, exceeds $b^{60n^2}$ and otherwise equals the product of $\max(1,|P_a(p)|^{-1})^{n^6}$ over the partial products $P_a(p)$. On the nonzero part choose the gauge $L_0$ to be the maximum of $R_b$ and the inverse partial-product norms of both heads, enlarged by the fixed basis bound if needed. Then $L_0^{n^6}\le R_b^{n^6}w_j(p)w_j(q)$. The local vanishing for an oversized partial product is the support assertion of the prescribed floor. Since $2\cdot10^9n^4\le n^6$ and $10^8n^4+3n+12\le n^7$ for the stated sufficiently large ranks, put $K_*=k-n^7$. We have $10^8n^4-s\le -K_*-6$ eventually. Consequently
\begin{align*}
 L_0^{2\cdot10^9n^4}R_b^{24k}t^{10^8n^4-s}
 &\le R_b^{n^6}w_j(p)w_j(q)
      R_b^{24(k-K_*)}|\xi|^{-K_*}\min(1,|\xi|^{-1})^6\\
 &\le b^{2000n^9}w_j(p)w_j(q)
      |\xi|^{-K_*}\min(1,|\xi|^{-1})^6.
\end{align*}
For the first inequality use $R_b^{24}/t\le|\xi|^{-1}$ and $1/t\le\min(1,|\xi|^{-1})$; for the second use $R_b\le b^{7n}$. This is the real frequency bound used in the sieve, with its measure constant $\Theta$. The preceding weighted-square, support, deep-floor and pivot estimates supply its stated inputs.

\subsubsection{The actual local kernels}
\label{fl:sec:actual-kernels}

The preceding local estimates apply to the cut real Bessel
vector and to the finite vector $W_Z$ on the same integral
frame. We now give the kernels, including their initial and
terminal measures.

\begin{proposition}[Finite shell integral and frequencies]
\label{fl:prop:finite-frequencies}
At the finite places let $j\le\rho$, let $e\ge0$,
and let $r_0,t,K_0$ be nonnegative integers. If
$r_0+10^8n^4\le k$, $0\le f\le\mathcal M_j$, and
$f^2\le e^{2s_f}\mathcal W_\Gamma$ when $e<1$, then
\[
 h_j(p,q)\int f\,d\mu\le
       \min(1,e)^{r_0}R_Z\Lambda^{10^9n^4}.
\]
In particular every absolute floor majorant is integrable.
For $K_0\ge10^{10}n^4$ and $t+10^{10}n^4\le k$ put
\[
 H_{T,K_0}(j,p)=\prod_{a=1}^j
       1_{P_a(p)\in R_T}|P_a(p)|_T^{-K_0/2}.
\]
For the weight $\omega(y)=\psi_T(\xi h(e_j,ye_j))$, or
for $\omega=1$, $j=i+1$ and
$\xi=M^{-1}(p_i^{-1}-q_i^{-1})$, with $\xi\in A_T^\times$,
\[
 \frac{|I_j(p,q;\omega)|}{R_Z}
 \le g_T(\xi)^{t/2}d_T(\xi)^{-6}
       (2/|M|_T)^{K_0}
       H_{T,K_0}(j,p)H_{T,K_0}(j,q).
\]
\end{proposition}
\begin{proof}
Nonzero majorants are supported on positions: a nonzero
coordinate pairing supplies $ug,vgx\in K_Mc$, so
$x=g^{-1}v^{-1}ugk_0$ for some $k_0\in K_M$.
Use the shells of Lemma~\ref{fl:lem:shells}.
The mass of a near pivot is at most $V=2^{1287n}$,
by the norm-fibre projection bound at integral scale,
where $99n(7+6)=1287n$.
The square-pairing estimate in
Section~\ref{sec:finite-mass-proof} gives
\[
 \left(\prod_{a<\rho}\mathfrak m_a(M)\right)\mathcal N
       =\ell_U\mathcal N_Z\le R_Z.
\]
On a shell of height $H$, Proposition~\ref{fl:prop:two-frame}
and the at most $2H^{9n}$ covering balls give the cost
$\Lambda^{2\cdot10^6n^3}H^{10^5n^2}R_Z$ times its gain.
For $H\le\Lambda^{2400n^2}$ use $e_0=\min(1,e)$.
For larger $H$, Lemmas~\ref{fl:lem:far-depth} and
\ref{fl:lem:deep-gain} give the additional gain
$H^{-s_f/(800n^2)}$.
Since $s_f\ge r_0+9\cdot10^7n^4$, the small-shell
inequality is
\[
 H^{1+10^5n^2}e_0^{9\cdot10^7n^4}
       \le\Lambda^{2.9\cdot10^8n^4},
\]
and the large-shell inequality, with
$u=\min(e_0,H^{-1/(800n^2)})$, is
$H^{1+10^5n^2}u^{9\cdot10^7n^4}\le1$.
Leave the factor $H^{-1}$ to sum over the dyadic shells.
The sum is two. The remaining exponents, including $V$,
are at most $10^9n^4$. This proves the first bound.
Taking $e=1$ proves integrability once a common scale is
chosen; such a scale exists for every pair of nonzero heads.

If the majorant is nonzero, every partial product of each
head is integral. In fact it is a leading minor of the
Gram matrix of two integral boxed frames, by the same
triangular expansion as in Lemma~\ref{fl:lem:head-box}.
Let $\beta=\prod_{a=1}^jP_a(p)$,
$\gamma=\prod_{a=1}^jP_a(q)$, and set
$\alpha=M\overline{\beta\gamma}\beta\gamma$.
This scale is integral and self-conjugate. Each prefix
divides $\beta$ or $\gamma$, and each individual head entry
does as well, since $\beta/p_i=(\beta/P_{i+1})P_i$.
Thus the scale adapts both heads, $M^{-1}$ and all
$p_i^{-1}-q_i^{-1}$. Moreover,
\[
 \Lambda^E\le(2/|M|_T)^{K_0}
       H_{T,K_0}(j,p)H_{T,K_0}(j,q)
       \quad(4E\le K_0).
\]
This follows directly from
$|\alpha|_T=|M|_T|\beta\gamma|_T^2$; the three bases
$2/|M|_T$, $|\beta|_T^{-1/2}$ and $|\gamma|_T^{-1/2}$
are all at least one.

Put $b_0=\alpha^{200n^2}$. For the free frequency choose
$\eta$ componentwise to be $\xi$ when its valuation is
smaller than that of $b_0$, and $b_0$ otherwise. Then
$\eta-\xi\in b_0R_T$, $\xi/\eta\in R_T$ and
$w=b_0/\eta\in R_T$. The characters agree on the size
$200n^2$ box. For unequal heads take $\eta=\xi$ and
$w=b_0$; adaptation gives $\xi w\in R_T$.
In both cases Lemmas~\ref{fl:lem:free-gain} and
\ref{fl:lem:head-gain} give the gain with
$e=\sqrt{g_T(\eta)}$, and
\[
 w,\xi w,\xi/\eta\in R_T,\qquad
 \min(1,e)^2\le |w|_T\Lambda^{200n^2}.
\]
Since $wR_T\subset R_T\cap\xi^{-1}R_T$, its volume
is at most $d_T(\xi)^{-1}$. Also
$g_T(\eta)\le g_T(\xi)$ by integrality of $\xi/\eta$.
Consequently
\[
 \min(1,e)^{t+12}\le
 g_T(\xi)^{t/2}d_T(\xi)^{-6}\Lambda^{1200n^2}.
\]
Apply the shell bound with $r_0=t+12$. The total loss
exponent $E=10^9n^4+1200n^2$ satisfies $4E\le K_0$,
which proves the claimed inequality. If a head has zero
weight, the leading-minor support assertion already
makes the floor form zero.
\end{proof}

\begin{proposition}[Real initial floor]\label{fl:prop:real-bottom}
At one infinite place put $d_I=|I_\tau|$ and
\[
 C_F=\lambda_G^{-3}d_I^{-2},\qquad
 J_{\tau,j}(p,q)=C_F I_j(p,q;1)\quad(j\le\rho).
\]
Then $0\le J_{\tau,0}\le(1+b^{-10})/d_\tau^B$.
\end{proposition}
\begin{proof}
At the empty head both Weyl elements are one. With
$Q_F(x)=\int_{U\backslash G}\langle F(y),F(yx)\rangle
d\dot y_B$, the three Haar factors give
\[
 C_FI_0=d_I^{-2}\int_G|Q_F(x)|^2dy_B.
\]
The two quotient factors each contribute $\lambda_G$,
and group Haar contributes the third; this explains the
power $\lambda_G^{-3}$.
For the full vector $W$, Schur orthogonality gives
$\int|Q_W|^2dy_B\le d_I^2/d_\tau^B$.
On the ball of position scale
$b^{6r}R_b^{11n}$, Lemma~\ref{a8:lem:cut-norm-error}
and Minkowski give
\[
 d_I^{-2}\int_B|Q_F|^2dy_B
       \le(1+b^{-12})^2/d_\tau^B.
\]
The ball is contained in $\|x\|\le b^{700nr}$ for large
$x$, since its entry bound is
$(b^{6r}R_b^{11n})^{99n}$ and $R_b\le b^{7n}$.

For its complement, the far-depth estimate supplies
the real shell bound above with $t=b^{6r}$ and $L_0=R_b$.
The squared pairing norm used there is bounded by
$\lambda_G^2d_I$: writing
$A_F=\int FF^*d\dot y_B$, the scalar cutoff and the
orthonormality of $W$ give $0\le A_F\le1$ and
$\operatorname{tr}(A_F^2)\le d_I$.
Thus $d_I C_F\mathcal N\le\lambda_G^{-1}$ exactly.
The normalized tail is at most
\[
 \Theta R_b^{2\cdot10^9n^4+24k}
       b^{6r(10^8n^4-s)}\le b^{-12}/d_\tau^B.
\]
For the last inequality use
$d_\tau^B\Theta\le b^{4r^2}$, which follows from
the degree product and compact-group volume formulas:
the degree is at most $(3a)^{r(r-1)/2}\le b^{r^2}$,
and the factorial and $\pi$ factors in $\Theta$ cost
at most $b^{3r^2}$.
The required scalar inequality is
\[
 4r^2+7n(2\cdot10^9n^4+24k)
       +6r\,10^8n^4+12\le6rs.
\]
With $r=k+2n-1$, $s=k-3n-6$ and
$k/n^4\longrightarrow\infty$, the leading term on the
right minus the left is $2k^2$ and all negative terms
are $O(kn^4+n^5)$. It is therefore positive in the
prescribed sufficiently large range. Adding the two
parts and using $(1+b^{-12})^2+b^{-12}\le1+b^{-10}$
proves the assertion.
\end{proof}

\begin{proposition}[Common-entry descent and the terminal Gram]
\label{fl:prop:kernel-descent}
Set $J_{T,j}=I_j/R_Z$ for $j\le\rho$. At the last floor set
\[
 J_{T,n}(p,q)=D_{p|\rho,q|\rho}(p_\rho)/R_Z.
\]
At a real place, for $|c|\ge1$, let $\sigma_c$ act on a
fixed positive vector and the negative vector by
\[
 \begin{pmatrix}-\bar c&\sqrt{|c|^2-1}\\
                 \sqrt{|c|^2-1}&-c\end{pmatrix}.
\]
With $\mathcal J_F(\gamma)=\int_G F(y)\otimes
F(\gamma^{-1}y)^*dy_B$, put
\[
 \Xi(p)=\frac{\sqrt{c_G}}{d_I}
 (|p_\rho|^2-1)_+^{(k-1)/2}
 \prod_{a<\rho}|p_a|^{d_a}\,
       \mathcal J_F(w_{p|\rho}\sigma_{p_\rho}),
 \qquad J_{\tau,n}(p,q)=\langle\Xi(p),\Xi(q)\rangle,
\]
extending $\Xi$ by zero for $|p_\rho|\le1$.
For either kind of place, setting the next entry of both
heads equal to $c$ gives an integrable function, and
\begin{align*}
 \int\psi(\xi c)J_{\tau,j+1}(p[c],q[c])\,dc
       &=C_FI_j(p,q;\omega_\xi),\\
 \int\psi_T(\xi c)J_{T,j+1}(p[c],q[c])\,dc
       &=I_j(p,q;\omega_\xi)/R_Z,
 \qquad\omega_\xi(y)=\psi(\xi h(e_j,ye_j)).
\end{align*}
The zero frequency is included. The finite definition ignores
$q_\rho$; on the common-entry domain $p_\rho=q_\rho=t$
it is the density at that common entry. The top kernels are
continuous and are positive semidefinite on the common-entry
domain.
\end{proposition}
\begin{proof}
For $j<\rho$, the null-quadric chart has coordinates
$t=c$, $w=-c\omega$ and
$s=-\beta+(\tau_0-\bar\tau_0)h(\omega,\omega)$.
Indeed the inverse orbit vector is
$c(e_j^*-\omega-(\beta+\bar\tau_0h(\omega,\omega))e_j)$.
At a real place $\tau_0=1/2$, so $s=-\beta$ there.
At the finite places the added term is skew; for fixed
$\omega$ it is a translation in the skew coordinate.
The vector Jacobian is $|c|_A^{d_j}$ and the skew
change has Jacobian one. Accordingly
\[
 d\theta_j=(c,u\mapsto w_j(c)^{-1}u)_*
       (|c|_A^{d_j}\,dc\,du).
\]
In the double-pivot form substitute
$\tau=w_j(c)^{-1}u\sigma$. The $u$ factors are in the
next partial triangular stabilizer, so their Bessel
characters in the two factors cancel. The extra
head density is exactly
$h_{j+1}(p[c],q[c])/h_j(p,q)=|c|_A^{d_j}$.
This proves both lower descent formulas. Their absolute
versions are dominated by the now integrable majorants,
so all changes of order are justified.

At the real last floor, polar coordinates in the
$k$ positive coordinates give the density
\[
 a(c)=\frac{2\pi^k}{(k-1)!}(|c|^2-1)_+^{k-1}.
\]
The factor two comes from using $h(y,y)/2$ as norm
coordinate. The remaining $U(k)$ measure is probability
Haar. Each element with last Gram entry $c$ is
$h_1\sigma_ch_2$ with $h_1,h_2\in U(k)$.
These factors commute with the lower Weyl product and
act unitarily on the coefficient space. Expanding the
two orbital integrals and making the substitutions
$y_1=g\sigma y$, $y_2=y_1x$ turns their pairing into
the terminal double-pivot form. If $N_p(c)$ is the
scalar multiplying $\mathcal J_F$ in $\Xi$, the constants
agree because
\[
 N_p(c)N_q(c)=C_Fh_\rho(p,q)a(c)\lambda_G^2,
 \qquad c_G=\frac{2\pi^k}{\lambda_G(k-1)!}.
\]
This proves real descent and the asserted actual Gram
identity. Head bounds give compact support for the
orbital integral uniformly near a fixed head: move one
contributing point into the box and apply the common
size bound to the second. The integrands are continuous
and bounded there. Dominated convergence gives
continuity, and the vanishing density extends it across
$|c|=1$. Positivity is the Gram formula.

At the finite last floor expand the already defined
$O_p(l)$ and $O_q(l)$. The same substitutions, followed
by $l=h\tau(g\sigma)^{-1}$, identify the floor form
with the last-quadric integral of $\Phi_{pq}$.
Proposition~\ref{a8:prop:finite-ends} gives its exact
disintegration as
$|\varpi_N|_T^{-1}dt\,d\mu_{\alpha(t)}$,
including the zero norm fibre. Thus it is precisely
$D_{pq}(t)$, not a separately normalized density.
The orbital functions are uniformly locally constant
in the lower heads on a compact support, by the box
bound and right $K_M$ invariance. They admit the compact
step extension to the ambient vector space used in
Proposition~\ref{a2:prop:class-sum}. Fix such a compact
locally constant extension $\Phi$ at a given head and
last entry $t$. On a sufficiently small head neighborhood
the orbital pairings agree uniformly on that support.
The affine shift caused by $t'-t$ lies in a translation
subgroup fixing $\Phi$. Thus the varying density is
$|\varpi_N|_T^{-1}\int\Phi(j_{\varpi_N,t}(y))
d\mu_{\alpha(t')}(y)$, with a fixed compact test.
The norm-fibre measures are weakly continuous at every
index by Lemma~\ref{lem:norm-fiber-measure}; hence the
integral is continuous also when $t\bar t=N^2$. Its quadratic
forms are integrals of Gram quadratic forms, so are
nonnegative. Continuity of this density suffices;
local constancy of the moving norm-fibre integral is
not needed.
\end{proof}

\begin{proposition}[Assembly of the energy kernels]
\label{fl:prop:assembled}
The product of these local kernels satisfies all four
conditions of Proposition~\ref{prop:global-floor-sieve},
with the displayed $\beta$, $\Lambda_i$ and
\[
 B_*\le(1+b^{-6})b^{-6k|F_0|}
          \prod_{\tau\in\Phi}(1+b^{-10})/d_\tau^B.
\]
Its top real matrix and top finite density are exactly
$R$ and $D_{pq}(t)/R_Z$ in Section~\ref{sec:open-pairing}.
\end{proposition}
\begin{proof}
The descent assertion is Proposition~\ref{fl:prop:kernel-descent}.
The real shell sum, using the two gains of
Lemmas~\ref{fl:lem:free-gain} and \ref{fl:lem:head-gain},
gives
\[
 |C_FI_j(p,q;\omega)|\le
 \Theta b^{2000n^9}w_j(p)w_j(q)
      |\xi|^{-K_*}\min(1,|\xi|^{-1})^6.
\]
Choose $K_0=n^6$, $t=K_*=k-n^7$ in
Proposition~\ref{fl:prop:finite-frequencies}; the
necessary rank inequalities hold eventually. The
factor $(2/|M|_T)^{n^6}$ is at most $b^{n^9f}$, since
$|M|_T=M^{-2f}$ and $M\le b^{23}$.
Weakening $d_T^{-6}$ to $d_T^{-3}$ gives the finite
factor of $\beta$. Its head weight and the real weights
multiply to exactly $\Lambda_i$.
The unequal-head frequency is
$p_i^{-1}-q_i^{-1}$ at infinity and
$M^{-1}(p_i^{-1}-q_i^{-1})$ at $T$, as required.

The real bottom bound is
Proposition~\ref{fl:prop:real-bottom}; the finite bottom
bound is Proposition~\ref{a8:prop:finite-ends} and
\eqref{a8:eq:full-finite-bottom}. Their product gives
the stated $B_*$. The tensor product of the top Gram
kernels is positive semidefinite on common last entries.
Each sum over a finite set of heads is therefore a
nonnegative function. Iterated descent writes every
lower common-suffix sum as its integral. Continuity of
the top kernels and Fatou's lemma give a nonnegative
lower semicontinuous representative at all sampled
points; the sampled heads have nonzero entries in
every component. These are exactly the representatives
used by one-sided Poisson summation.

Finally, at the scaled rational head $\widetilde p$,
\[
 N_{\widetilde p,\tau}(\tau(t)/N)
 =\frac{\sqrt{c_G}}{d_{I,\tau}}
   (|\tau(t)/N|^2-1)^{(k-1)/2}
   \prod_{a<\rho}|r_{\tau a}\tau(p_a)|^{k-1+2(\rho-a)}.
\]
Its product over $\tau$ is exactly $r_p$ in
Section~\ref{sec:open-pairing}. The associated real
orbital integral is $A_\infty(w_p\sigma)$, by the
same scaled coordinates and compact-source covariance.
The finite terminal map is the
literal affine map checked in
Proposition~\ref{a8:prop:finite-ends}. Thus the
assembled kernels use the same classes, characters,
levels and coordinate identifications as the class-sum
inequality, completing the assertion.
\end{proof}

\begin{proposition}[Real kernels, finite kernels and the last norm fiber]\label{hyp:open-head-energy}
For the prescribed cut vector, levels and integral frame:
\begin{enumerate}[label=(\roman*)]
\item The real Gram matrix $R$ above is the product of the top real floor kernels; the finite kernel at the last entry is $D_{pq}(t)/R_Z$. The local factors have the integrable support, principal-level invariance and continuity needed for the preceding calculations. Their product satisfies the four conditions of Proposition~\ref{prop:global-floor-sieve}, with $B_*\le(1+b^{-6})b^{-6k|F_0|}\prod_{\tau\in\Phi}(1+b^{-10})/\mathfrak d_\tau$, where $\mathfrak d_\tau$ is the real formal degree in the Haar measure of $B$.
\item In the common coordinates of Proposition~\ref{a2:prop:class-sum}, use the following class sum inequality for the nonnegative step function $\Psi(e)=\sum_{p,q\in\mathcal A^\rho}R_{pq}\Phi_{pq}(e)$ and its finite norm-fiber integral:
\[
 \sum_{(c,x)}\Psi(j_{\varpi_N,t}((h_c^{-1}x)_T))
 \le(1+b^{-6})|\mathcal C_X|c_S G_t\sum_{p,q\in\mathcal A^\rho}R_{pq}D_{pq}(t).
\]
The sum ranges over any finite set of distinct pairs with $h(x,x)=\alpha(t)$ and $h_c^{-1}x$ integral off $T$.
\item The actual real formal degrees satisfy $\prod_{\tau\in\Phi}\mathfrak d_\tau=\mathfrak d$, in the measure defining $B$, and the real volume factor satisfies
\[
 \frac{\mathcal V_*}{c_G}=\frac{\pi^{2\rho k}(k-1)!}{2}.
\]
\end{enumerate}
Proposition~\ref{f3:prop:covolume} gives the unipotent covolume in the actual frame coordinates. By \eqref{f3:eq:covolume-lambda},
\[
 \Lambda=\prod_{\tau\in\Phi}\prod_{a=0}^\rho r_{\tau a}^{k+2(\rho-a)},\qquad
 \nu=U_0N^{-kf}V_E^{-\rho(k+\rho)}\mathfrak d_E^{\rho/4}\Lambda^{-1}.
\]
In the application the local bounds in (i) include nonzero and zero last fibers, the full frequency bound at unequal heads, and the common Haar factors of the finite fixer group. The class sum in (ii) concerns the norm sphere in the actual source level, with the last-row condition at $N$.
\end{proposition}
\begin{proof}
Proposition~\ref{fl:prop:assembled} constructs the local kernels for the prescribed cut vector and proves all four global-floor conditions, including the displayed bottom bound. Proposition~\ref{fl:prop:kernel-descent} identifies their terminal values with the actual real Gram matrix and the finite density $D_{pq}(t)/R_Z$, with the same last-quadric map, class level and Haar measure. The finite continuity argument includes the zero norm fiber, and the frequency bounds apply to the differences of inverse head entries. These results prove (i). Proposition~\ref{a2:prop:class-sum} proves (ii) for this common realization. Lemmas~\ref{orb:lem:common-parameter} and~\ref{a8:lem:real-floor-haar} prove both identities in (iii). Finally Proposition~\ref{f3:prop:covolume} gives the stated covolume in these frame coordinates.
\end{proof}

\begin{lemma}[Comparison of energy constants]\label{lem:energy-constants}
With the class count and the defined mass and Weyl-dimension constants of Section~\ref{sec:orbit-moment}, and the covolume \eqref{f3:eq:covolume-lambda}, put $\widetilde c_S=S_0U_0|\mathcal C_X|c_S$ and $w=\mathcal C_{n_B}/R_*^2$. Then
\[
 \widetilde c_S w\le(1+b^{-9})D_{\rm mom}\nu^2\mathfrak d,
 \qquad \widetilde c_S w\mathcal D_*\le b^{n_B^9f}d_I I\nu^2.
\]
\end{lemma}
\begin{proof}
The definitions give $w=V_E^{n_B}(d_I/\Lambda)^2/c_G^f$. Set $w_\tau=|\tau(\Delta_E)|$ and
\[
 F_\tau=N^k\prod_{j=k}^{r-1}\frac{(2\pi)^{j+1}}{w_\tau^{j+1/2}j!}.
\]
Substitute the compact group volume in $c_G$ and $\prod_{\tau\in\Phi}w_\tau=w_E^f$. With $r=k+2\rho+1$,
\begin{align*}
 \sum_{j=k}^{r-1}(j+1)&=(2\rho+1)(k+\rho+1),\\
 \sum_{j=k}^{r-1}(j+1/2)&=(2\rho+1)(k+\rho+1/2),\\
 \left(\prod_{\tau\in\Phi}F_\tau\right)c_G^f\mathfrak d_E^{\rho/2}
 &=c_SN^{2kf}V_E^{n_B+2\rho(k+\rho)}.
\end{align*}
For the last identity, the exponent of $w_E$ per embedding on the left is $-(2\rho+1)(k+\rho+1/2)+\rho$ and on the right it is $1/2-k-n_B-2\rho(k+\rho)$; they are equal. The powers of $N$, $\pi$, $2$ and the factorials agree by the displayed rank sums and the definition of $c_G$.
Write $n_X=|\mathcal C_X|$. Cancelling $U_0^2$, $\Lambda^{-2}$ and the norm-index factors using the identity gives
\[
 \frac{\widetilde c_S w}{\nu^2}=H_0n_X d_I^2\prod_{\tau\in\Phi} F_\tau.
\]
The class count of Section~\ref{sec:orbit-moment} is $n_X=H_0(N^k-1)^f\mu_k$, and $D_{\rm mom}\mathfrak d=n_X^2d_I^2/\mu_r$. Apply \eqref{eq:mass-rank-ratio}:
\begin{align*}
 \frac{\widetilde c_S w}{D_{\rm mom}\nu^2\mathfrak d}
 &=\frac{H_0\mu_r}{n_X}\prod_{\tau\in\Phi}F_\tau\\
 &=(1-N^{-k})^{-f}\prod_{l=k+1}^r L_F(l,\chi_{E/F}^l)\le1+b^{-9}.
\end{align*}
Indeed the absolute logarithm of the last expression is at most $2fN^{-k}+4fm2^{-k}=o(b^{-9})$.

For the decay term write $s=\sqrt{w_E}$, $x_0=(Ms^2/(2\pi))^{2\rho+1}/(MN)$ and $D'=\rho(2k+2\rho+1)$. Thus $U_0=M^{fD'}$ and $\prod_{\tau\in\Phi}X_\tau=x_0^f$. Substitution of the same covolume identity gives
\begin{align*}
 \frac{\widetilde c_S w\mathcal D_*}{d_I I\nu^2}
 &=\left[
 \frac{M^{D'}\pi^k s(2/s^2)^{k+n_B}\mathcal V_* x_0^{k-n_B^7}}
 {(k-1)!N^kc_G\left\{M^{D'}N^{-k}(s^2/2)^{\rho(k+\rho)}s^\rho\right\}^2}
 \right]^f\\
 &=\left[\frac{(2/s^2)^{n_B+2\rho^2}s^{1-2\rho}}
 {2M^{\rho(2\rho+1)}}x_0^{-n_B^7}\right]^f.
\end{align*}
In the second line insert $\mathcal V_*/c_G=\pi^{2\rho k}(k-1)!/2$ and
$x_0^k=M^{2\rho k}s^{(4\rho+2)k}(2\pi)^{-(2\rho+1)k}N^{-k}$; the powers of $\pi,N$ and $M^{2\rho k}$ cancel. Since $|t_\tau|\ge1$, $Ms^2/(2\pi)\ge1$, hence $x_0^{-1}\le MN\le b^{23+60n_B}$. Also $s\ge1$ and $2/s^2\le b$. The bracket is at most $b^{n_B+2\rho^2+(23+60n_B)n_B^7}\le b^{n_B^9}$. This proves the second inequality.
\end{proof}

\begin{proposition}[Open head energy]\label{prop:proved-open-energy}
With the data of Theorem~\ref{hyp:bessel-period-coordinates}, Propositions~\ref{hyp:orbit-size} and~\ref{hyp:open-head-energy} and the integral and real orbital comparisons of Lemma~\ref{lem:open-kl} give the following bound: the normalized sum of squares of open-link blocks in $H(F_0,\mathbf d)$ is at most $(1+b^{-4})b^{-6k|F_0|}D_{\rm mom}$.
\end{proposition}
\begin{proof}
First take a finite collection of blocks with fixed final coordinate $t$. The open normal form identifies the link with the middle factor; its uniqueness makes the block labels $(c,c',s,\sigma)$ distinct. Group the blocks by the pair $(c,x)$ with $\sigma z=x-(t/N)z$ and apply \eqref{eq:open-pointpacking} followed by the class sum in Proposition~\ref{hyp:open-head-energy}(ii). After canceling $G_t>0$ the result is
\[
 R_*^2\sum_{(c,c',s,\sigma)}\left\|\sum_{p\in\mathcal A^\rho}C(c,s,c';w_p\sigma)\right\|^2
 \le(1+b^{-6})\widetilde c_S\sum_{p,q\in\mathcal A^\rho}R_{pq}\frac{D_{pq}(t)}{R_Z}.
\]
Sum over the finite set of final coordinates. By (i) and Proposition~\ref{prop:global-floor-sieve}, the right side is bounded by
\[
 (1+b^{-6})\widetilde c_S\mathcal C_{n_B}(B_*+b^{2403n_B^9 f}\mathcal D_*).
\]
Divide by $R_*^2\nu^2$ and put $Y=b^{-6k|F_0|}D_{\rm mom}$. The main term inside the factor $1+b^{-6}$ is at most $(1+b^{-9})^2(1+b^{-6})Y$, since $(1+b^{-10})^f\le1+b^{-9}$. Apply Lemma~\ref{lem:energy-constants}. For the error, use $d_I\le b^{2kf}$, $I\le b^{-11kf}D_{\rm mom}$ and $|F_0|\le f$. These give
\begin{align*}
 b^{2403n_B^9 f}\widetilde c_S w\mathcal D_*/\nu^2
 &\le b^{2404n_B^9 f+2kf-11kf+6k|F_0|}Y\\
 &\le b^{-10}Y,
\end{align*}
where $k\ge512000n_B^9$ for sufficiently large $x$. For $b$ sufficiently large, direct expansion gives
\[
 (1+b^{-6})\bigl[(1+b^{-9})^2(1+b^{-6})+b^{-10}\bigr]\le1+b^{-4}.
\]
Every head square is nonnegative, so the estimate for finite collections extends to the full sum by monotone convergence. Thus

\begin{equation}\label{eq:open-link-energy}
 \mathscr L(H(F_0,\mathbf d)\cap\mathcal O)\le(1+b^{-4})b^{-6k|F_0|}D_{\rm mom}.
\end{equation}
\end{proof}

\begin{proposition}[Full and open fixer moments]\label{prop:fixer-moments}
Assume the hypotheses of Proposition~\ref{prop:proved-open-energy}, the mass window \eqref{eq:moment-window}, and the subgroup hypotheses of Proposition~\ref{prop:subgroup-moment}. Then

\begin{equation}\label{eq:fixer-moments}
 \begin{split}
 \mu(H(F_0,\mathbf d))&\le b^{-6kf}D_{\rm mom}\qquad(|F_0|=f),\\
 \mu(H(F_0,\mathbf d)\cap\mathcal O)&\le(1+4b^{-4})b^{-6k|F_0|}D_{\rm mom}\qquad(|F_0|<f).
 \end{split}
\end{equation}
\end{proposition}
\begin{proof}
First put $T=BB^*$. The subgroup bound gives $\|B^*B-1\|_{\rm HS}\le b^{-6}\sqrt{d_X}$. Thus for $s\in H$,
\begin{align*}
 \theta(s)&=\operatorname{tr}(TsTs^{-1})\le\|T\|_{\rm HS}^2=\|B^*B\|_{\rm HS}^2\\
 &\le(1+b^{-6})^2d_X\le2d_X.
\end{align*}
The integral scalar residues at the $2f$ chosen places number at most $M^f$, so all their Bessel cosets contain at most $M^f|R_B|$ elements. For $|F_0|=f$, put $C=b^{-6kf}D_{\rm mom}$. The total mass of these scalar cosets is at most
\[
 2M^f I\le C/4,
\]
using $8M^f\le b^{5kf}$ and \eqref{eq:moment-window}. Outside the scalar cosets $r_\psi(s)=0$. At each chosen place a fixer of a frame vector gives a nonzero intersection of the frame with its translate; a contragredient fixer gives such an intersection at the conjugate place. Hence a full fixer has meet norm at least $p_0^f$. With $\Omega$ the complement of the scalar cosets inside the fixer, \eqref{eq:meet-moment} gives
\[
 \mathscr L(\Omega)\le(b^2/p_0)^{kf}D_{\rm mom}\le b^{-8kf}D_{\rm mom}\le C/8,
 \qquad b^{-30}I\le C/8.
\]
The square comparison therefore gives $\sum_{s\in\Omega}\theta(s)\le2\mathscr L(\Omega)+2b^{-30}I\le C/2$. Adding the scalar contribution proves the full-fixer estimate.

For the open part, a scalar Bessel coset has first leading minor zero at every place, since the first isotropic vector maps to its own line. It therefore lies outside $\mathcal O$. Put $C=b^{-6k|F_0|}D_{\rm mom}$; the mass window implies $C\ge I$. By \eqref{eq:open-link-energy} and \eqref{eq:square-moment},
\begin{align*}
 \sqrt{\mu(H(F_0,\mathbf d)\cap\mathcal O)}
 &\le\sqrt{(1+b^{-4})C}+b^{-15}\sqrt I\\
 &\le(1+\tfrac12 b^{-4}+b^{-15})\sqrt C\le(1+b^{-4})\sqrt C.
\end{align*}
Squaring and using $(1+b^{-4})^2\le1+4b^{-4}$ gives the second estimate.
\end{proof}

\section{Near-spanning and the upper covolume}\label{sec:upper-covolume}

\subsection{The centered moment and the good projection}
\begin{lemma}\label{lem:near-isometry}
Under the hypotheses of Propositions~\ref{prop:subgroup-moment} and~\ref{prop:bessel-character-mean}, every subspace $U\subset X$ satisfies
\[
 \|e_0B\operatorname{pr}_U\|_{\rm HS}^2\ge\dim U-5b^{-4}d_X.
\]
In particular $D>0$.
\end{lemma}
\begin{proof}
For $h\in R_B$ and $s\in H$, Proposition~\ref{prop:bessel-covariance} gives
\[
 B_{hs}=B^*hsB=r_\psi(h)B_s,\qquad E_{hs}=r_\psi(h)E_s.
\]
In particular
\[
 |R_B|\|B^*B-1\|_{\rm HS}^2=\sum_{h\in R_B}\|E_h\|_{\rm HS}^2\le b^{-12}I.
\]
Let $z\in\C[H_i]$ be a self-adjoint idempotent. Define right convolution on functions $F:H\to\operatorname{End}(X)$ by $C_zF(h)=\sum_{s\in H_i}z(s)F(hs)$. The identities $C_z^*=C_z$ and $C_z^2=C_z$ follow by reindexing the finite sums. For $F(h)=\one_{R_BH_i}(h)E_h$, covariance gives
\begin{align*}
 |R_B|\left\|\sum_{s\in H_i}z(s)E_s\right\|_{\rm HS}^2
 &=\sum_{h\in R_B}\|C_zF(h)\|_{\rm HS}^2\\
 &\le\sum_{h\in H}\|C_zF(h)\|_{\rm HS}^2
 \le\sum_{h\in R_BH_i}\|E_h\|_{\rm HS}^2\le b^{-12}I.
\end{align*}
Take $z=1-e^{(i)}$. Its group-algebra identity coefficient satisfies $z(1)=\sum_{s\in H_i}|z(s)|^2$. Because $z$ is central, the trace relation of Proposition~\ref{prop:bessel-covariance} and Proposition~\ref{prop:bessel-character-mean} give
\begin{align*}
 \|zB\|_{\rm HS}^2
 &=\operatorname{tr}(B^*zB)=\sum_{s\in H_i}z(s)\operatorname{tr}B_s\\
 &=d_X\sum_{s\in H_i}z(s)\psi_U^\#(s)+\operatorname{tr}\left(\sum_{s\in H_i}z(s)E_s\right)\\
 &\le d_X\sqrt{2z(1)}+b^{-6}d_X\le2b^{-4}d_X.
\end{align*}
The two central projections commute, and $1-e_0=(1-e^{(0)})+e^{(0)}(1-e^{(1)})$ is an orthogonal sum. Thus $\|(1-e_0)B\|_{\rm HS}^2\le4b^{-4}d_X$. For $P=\operatorname{pr}_U$,
\begin{align*}
 \|e_0BP\|_{\rm HS}^2
 &=\operatorname{tr}(PB^*BP)-\|(1-e_0)BP\|_{\rm HS}^2\\
 &\ge\dim U-\sqrt{\dim U}\,b^{-6}\sqrt{d_X}-4b^{-4}d_X\\
 &\ge\dim U-5b^{-4}d_X.
\end{align*}
Taking $U=X$ shows that $e_0B$ has nonzero image.
\end{proof}

\paragraph{Nonvanishing of the common datum.}
Under the same moment hypotheses and the common-seesaw construction, the zero-datum branch in Theorem~\ref{hyp:seesaw} does not occur for sufficiently large $x$. The source has $d_X>0$ by its definite class and weight construction. Lemma~\ref{lem:ramified-source-codim}, the parameter bounds and Lemma~\ref{lem:near-isometry} give
\[
 \|e_0B\operatorname{pr}_{X^{\rm ram}}\|_{\rm HS}^2
 \ge\bigl(1-f/(N-1)-5b^{-4}\bigr)d_X
 \ge(1-b^{-8}-5b^{-4})d_X>0.
\]
Since $\mathcal P=(\operatorname{vol}(K_f)\nu)^{1/2}B$, some $\phi\in X^{\rm ram}$ has $v=e_0\mathcal P\phi\ne0$. If $c_0C=0$, the unfolded identity gives $\Theta_1\mathcal P\phi=0$. Here $\Theta_1$ denotes the lower-row composite on the full principal-level space before restriction to $V$, as in Section~\ref{sec:seesaw}. Its covariance under the coherent integral lifts, proved there and in Section~\ref{sec:good-projection}, gives
\[
 \Theta_1(h\mathcal P\phi)=0\quad(h\in H),
 \qquad \Theta_1(e_0\mathcal P\phi)=0.
\]
The second equality follows by the fixed group-algebra expression for $e_0$. Its argument belongs to $V$, where $\Theta_1$ is injective by Theorem~\ref{thm:chain-determinant-factorization}; hence $v=0$, a contradiction. Thus $c_0C\ne0$. The same argument with the common-seesaw identity excludes $\Psi_1=0$.

\subsection{The finite Fourier estimate}
\begin{lemma}\label{lem:singular-minor}
Let $G$ be a finite group acting by $s\mapsto g_s\in\operatorname{GL}_r(\mathbb F_q)$ and $\theta\ge0$ a function of positive type. For $r\times l$ matrices $A_0,A_1$ of full column rank, suppose each fixer of $A_0v$ and dual fixer of $A_1v$, $v\ne0$, has mass at most $Y$. Then
\[
 q\mu\{s:\det(A_1^{\mathsf T}g_s A_0)=0\}\le2\mu(G)+q^{l+r/2}Y.
\]
\end{lemma}
\begin{proof}
Choose vectors $u_s$ with $\langle u_a,u_b\rangle=\theta(a^{-1}b)$, taking the inner product conjugate-linear in the first variable. In $\ell^2(\mathbb F_q^r)$ let $e_z$ be the delta vector at $z$ and $f_x(z)=q^{-r/2}\psi(-x^{\mathsf T}z)$, for a nontrivial additive character $\psi$. For $z=A_0v$, $x=A_1y$ with $v,y\ne0$ set
\[
 U_z=\sum_{b\in G}e_{g_bz}\otimes u_b,
 \qquad V_x=\sum_{a\in G}f_{g_a^{-\mathsf T}x}\otimes u_a.
\]
The orthonormality of each basis gives
\begin{align*}
 \|U_z\|^2&=\sum_{a,b\in G}\one_{\{g_az=g_bz\}}\theta(a^{-1}b)
 =|G|\sum_{s\in G:g_sz=z}\theta(s)\le |G|Y,\\
 \|V_x\|^2&=|G|\sum_{s\in G:g_s^{-\mathsf T}x=x}\theta(s)\le|G|Y,\\
 \langle V_x,U_z\rangle&=q^{-r/2}\sum_{a,b\in G}\psi(x^{\mathsf T}g_a^{-1}g_bz)\theta(a^{-1}b)\\
 &=|G|q^{-r/2}\sum_{s\in G}\psi(x^{\mathsf T}g_sz)\theta(s).
\end{align*}
Cauchy--Schwarz therefore bounds the last character sum in absolute value by $q^{r/2}Y$. For $Z_s=A_1^{\mathsf T}g_sA_0$, orthogonality in $y$ gives
\begin{align*}
 q\mu\{s\in G:\det Z_s=0\}
 &\le\sum_{s\in G}\theta(s)\#\ker Z_s\\
 &=q^{-l}\sum_{y,v\in\mathbb F_q^l}\sum_{s\in G}\theta(s)\psi(y^{\mathsf T}Z_sv)\\
 &\le q^{-l}(2q^l-1)\mu(G)+q^{-l}(q^l-1)^2q^{r/2}Y\\
 &\le2\mu(G)+q^{l+r/2}Y.
\end{align*}
\end{proof}

\begin{proposition}\label{prop:total-moment}
Under the hypotheses of Proposition~\ref{prop:fixer-moments},
\[
 \sum_{s\in H}\|B_s\|_{\rm HS}^2\le (1+9b^{-4})D_{\rm mom}.
\]
\end{proposition}
\begin{proof}
Put $T=BB^*$. For $a,b\in H$,
\[
 \langle aTa^{-1},bTb^{-1}\rangle_{\rm HS}
 =\operatorname{tr}(Ta^{-1}bTb^{-1}a)=\theta(a^{-1}b).
\]
Thus $\theta$ and its restriction to each subgroup have positive type. We keep the open-fixer constant variable: suppose the full-fixer bound in \eqref{eq:fixer-moments} holds and
\[
 \mu(H(F_0,\mathbf d)\cap\mathcal O)
 \le\beta b^{-6k|F_0|}D_{\rm mom}\quad(|F_0|<f),\qquad \beta\ge1.
\]
Set $\sigma_x=3(m/2-1)b^{-10}$, which is less than one for large $x$. We claim that these estimates imply
\[
 \mu(H)\le\frac{\beta}{1-\sigma_x}D_{\rm mom}.
\]
Maximize $b^{6k|F_0|}\mu(H(F_0,\mathbf d))$ over all fixer choices, including the empty set, and write $G_*=H(F_0,\mathbf d)$, $C=\mu(G_*)$. If $|F_0|=f$, maximality and the full-fixer bound give $\mu(H)\le D_{\rm mom}$, proving the claim. Otherwise choose an unused place $w$. Every additional fixer there has mass at most $b^{-6k}C$ inside $G_*$. Apply Lemma~\ref{lem:singular-minor} to the first $l$ columns of the frame at $w$, with $q=p_0$ and $Y=b^{-6k}C$. For $1\le l<m/2$, the inequalities $p_0\le b^{11}$ and $r=k+m-1$ give, for sufficiently large $x$,
\[
 11(l+r/2)\le \tfrac{11}{2}(k+2m-3)\le6k.
\]
Hence each singular-minor mass is at most
\[
 \mu\{s\in G_*:\det Z_s=0\}
 \le p_0^{-1}(2C+p_0^{l+r/2}b^{-6k}C)\le3b^{-10}C.
\]
The complement of $\mathcal O$ is contained in the union of these $m/2-1$ singular loci at the selected place. Consequently
\[
 (1-\sigma_x)C\le\mu(G_*\cap\mathcal O)
 \le\beta b^{-6k|F_0|}D_{\rm mom}.
\]
Maximality gives $\mu(H)\le b^{6k|F_0|}C$ and proves the claim. For Proposition~\ref{prop:fixer-moments}, take $\beta=1+4b^{-4}$. Since $\sigma_x\le b^{-4}$ eventually,
\[
 \mu(H)\le\frac{1+4b^{-4}}{1-b^{-4}}D_{\rm mom}
 \le(1+9b^{-4})D_{\rm mom}.
\]
\end{proof}

\subsection{The dimension of the sum of images}
\begin{lemma}[Selection at variable tolerance]\label{int:lem:greedy}
Suppose $D>0$, $0<\eta<1/16$, and the three independent estimates
\begin{gather*}
 DD_{\rm mom}\le |H|d_X^2,\qquad
 \|e_0B\operatorname{pr}_U\|_{\rm HS}^2\ge\dim U-\eta d_X\quad(U\subseteq X),\\
 \sum_s\|B_s\|_{\rm HS}^2\le(1+\eta)D_{\rm mom}.
\end{gather*}
hold. There is a set $\mathcal S\subset H$ with
\[
 |\mathcal S|d_X\le\tfrac52D(1+\log(1/(16\eta))),\qquad
 \operatorname{codim}_V\sum_{s\in\mathcal S}P_s(X)\le16\eta D.
\]
\end{lemma}
\begin{proof}
For $W\subset V$ of dimension $\alpha D$, put $Q_B=\sum_s sBB^*s^{-1}$. Cyclicity of the trace gives
\begin{align*}
 \|Q_B\|_{\rm HS}^2&=\sum_{s,t\in H}\operatorname{tr}(sBB^*s^{-1}tBB^*t^{-1})\\
 &=|H|\sum_{u\in H}\operatorname{tr}(B^*uBB^*u^{-1}B)
 =|H|\sum_{u\in H}\|B_u\|_{\rm HS}^2,\\
 \sum_{s\in H}\|\operatorname{pr}_W sB\|_{\rm HS}^2&=\operatorname{tr}(\operatorname{pr}_W Q_B).
\end{align*}
Cauchy--Schwarz bounds the second expression by $|H|d_X\sqrt{\alpha(1+\eta)}$. Some $s$ therefore satisfies $\|\operatorname{pr}_W sB\|_{\rm HS}^2\le (1+\alpha+\eta)d_X/2$. For $U=(e_0sB)^{-1}W$, commutation of $e_0$ with $s$ and the near-isometry inequality give
\[
 \dim U-\eta d_X\le\|e_0B\operatorname{pr}_U\|_{\rm HS}^2
 \le\|\operatorname{pr}_W sB\|_{\rm HS}^2.
\]
Since $P_s$ is a nonzero scalar multiple of $e_0sB$, the map $X\to (W+P_s(X))/W$ has kernel $U$. The dimension increment satisfies
\[
 \dim(W+P_s(X))-\dim W=d_X-\dim U\ge\frac{1-\alpha-3\eta}{2}d_X.
\]
If $c_W=D-\dim W>16\eta D$, this is at least $2c_Wd_X/(5D)$. At the first step $W=0$, the increment cannot exceed $D$, hence $\lambda:=2d_X/(5D)\le1$. After $j$ steps, provided the iteration has not stopped, the codimension $c_j$ satisfies
\[
 c_j\le(1-\lambda)c_{j-1}\le (1-\lambda)^jD\le e^{-\lambda j}D.
\]
Therefore at most $J=\lceil\lambda^{-1}\log(1/(16\eta))\rceil$ steps suffice. Repeated translates cannot increase the span at a nonterminal step. Consequently
\begin{align*}
 |\mathcal S|d_X&\le Jd_X\le\tfrac52D\log(1/(16\eta))+d_X\\
 &\le\tfrac52D(1+\log(1/(16\eta))).
\end{align*}
The stopping condition is $c_j\le16\eta D$.
\end{proof}

\begin{theorem}\label{thm:near-spanning}
Under the hypotheses of Lemma~\ref{lem:near-isometry}, Proposition~\ref{prop:total-moment} and the spectral inputs of Theorem~\ref{thm:equal-multiplicities}, a finite subset $\mathcal S\subset H$ satisfies

\begin{align}
 |\mathcal S|d_X&\le5D\log(1+2b^2),\label{eq:target-translate-count}\\
 \dim\sum_{s\in\mathcal S}P_s(X)&\ge(1-2b^{-2})D.\label{eq:target-span}
\end{align}
\end{theorem}
\begin{proof}
Take $\eta=1/(8b^2)$. Lemma~\ref{lem:near-isometry} and Proposition~\ref{prop:total-moment} give the two analytic estimates of Lemma~\ref{int:lem:greedy} for large $x$, and the spectral comparison gives $DD_{\rm mom}\le |H|d_X^2$. That lemma yields both assertions, since $16\eta=2b^{-2}$ and $\tfrac52(1+\log(b^2/2))\le5\log(1+2b^2)$.
\end{proof}

\subsection{Selection and the upper determinant}\label{sec:common-selection}
\begin{theorem}[Common independent list]\label{thm:upper-selection}
Under the hypotheses of Theorem~\ref{thm:near-spanning}, Proposition~\ref{hyp:short-upper} and Corollary~\ref{cor:common-carry}, one can select independent forms $y_1,\ldots,y_n$ from the union $\bigcup_{s\in\mathcal S}A_s(\mathcal Q)$ with

\begin{equation}\label{eq:target-selection}
 n\ge(1-4b^{-2})D,\qquad
 \delta\le30DfaL^4,\qquad
 c\le n(\Main-m\R+faL^4).
\end{equation}
\end{theorem}
\begin{proof}
For the rank bound, quotient $\sum_{s\in\mathcal S} P_s(X)$ by $\sum_{s\in\mathcal S}P_s(X^{\rm ram})$. The map
\[
 \bigoplus_{s\in\mathcal S}X/X^{\rm ram}\longrightarrow
 \frac{\sum_{s\in\mathcal S}P_s(X)}{\sum_{s\in\mathcal S}P_s(X^{\rm ram})},\qquad
 ([v_s])_{s\in\mathcal S}\longmapsto[\sum_{s\in\mathcal S}P_s(v_s)]
\]
is well-defined and surjective. Hence restriction loses at most $|\mathcal S|(d_X-d_S)$ dimensions. By Lemma~\ref{lem:scale-bounds} and Proposition~\ref{prop:level-N}, $f/(N-1)\le b^{-8}$ for large $x$. Equations \eqref{eq:target-translate-count} and \eqref{eq:target-span} therefore give
\[
 n\ge (1-2b^{-2})D-5Db^{-8}\log(1+2b^2)\ge(1-4b^{-2})D.
\]
The set $\mathcal Q$ spans $X^{\rm ram}$ and the scalar in \eqref{eq:common-source-maps} is nonzero. Choose an independent sublist $y_j=A_{s_j}\phi_j$ from the union, with $s_j\in\mathcal S$ and $\phi_j\in\mathcal Q$ for $1\le j\le n$, that spans the sum of the ramified images.

Every chosen $\phi_j$ belongs to $M_\iota^S$ at every finite embedding,
by Proposition~\ref{prop:common-short-source}. Corollary~\ref{cor:common-carry}
therefore applies directly to the selected list $(A_{s_j}\phi_j)_{j=1}^n$.
Its row matrices act on these selected indices and work for every allowed
twist. Consequently
\begin{align*}
 \delta&\le|\mathcal S|d_XfaL^3\\
 &\le5DfaL^3\log(1+2b^2)\le30DfaL^4.
\end{align*}
Finally put $Y_\sigma=((y_1)_\sigma,\ldots,(y_n)_\sigma)$ in the rational Gram coordinates of Section~\ref{sec:twisted-lattices}. For every $\sigma\in\operatorname{Aut}(\C)$, Hadamard's inequality and \eqref{eq:target-short-image} give
\[
 \det(Y_\sigma^*GY_\sigma)\le\prod_{j=1}^n\|A_{s_j}\phi_j\|_\sigma^2
 \le\exp\bigl(n(\Main-m\R+faL^4)\bigr).
\]
The three bounds therefore hold for a single list and the common integral normalization of Section~\ref{sec:normalized-source}.
\end{proof}

\section{Integral completion of the selected family}\label{sec:lower-determinant}

Let $y$ denote the independent list of Section~\ref{sec:common-selection} and put $n'=D-n$. We retain its common target and the family of twists of Section~\ref{sec:regular-specialization}.

\subsection{Completion of the selected family}\label{sec:auxiliary-forms}

\subsubsection{Initial form spaces and restriction}\label{sec:initial-restriction-spaces}
Use the initial spaces, real coefficient kernels and finite levels of
Section~\ref{sec:initial-spaces}. In the real and adelic restriction
estimates below, write $H=H_0$ and $G=G_0$.
\begin{proposition}[Initial types and levels]\label{det-hyp:det-levels}
The good space lies in $P$, whose elements are cuspidal. The translated test series of Section~\ref{det-sec:Poinc} belong to $P^\flat_0$. The real kernels in these assertions are the ones of Proposition~\ref{det-hyp:real-det}.
\end{proposition}
\begin{proof}
The good space is the image of the finite central idempotent on the full principal-level form space at the initial parameter. Finite integral translates commute with real convolution and preserve the level and boundedness. The split-place computation below identifies this principal level with $K_{H_0}(M)$.

For cuspidality, work first on a real arithmetic quotient obtained by fixing the finite component of a form in $P$. Its arithmetic stabilizer $\Gamma$ has finite covolume. Boundedness gives square integrability. For a nonzero vector $F$ fixed by $R(e_\lambda)$, Schur orthogonality gives $e_\lambda*\delta_g*e_\lambda=\psi_\lambda(g)e_\lambda$ (use a compactly supported approximate identity in the convolution identity above, with products over the infinite places). Hence
\[
 \langle F,R(g)F\rangle=\psi_\lambda(g)\|F\|^2.
\]
The Gram matrices of finite linear combinations of translates identify the cyclic unitary representation with the discrete series, with $F$ corresponding to a multiple of its chosen lowest-type vector. All its compact-finite vectors are smooth automorphic functions of moderate growth: project convolutions of $F$ by smooth compactly supported functions to the desired compact types. They span each such finite-dimensional isotypic space by cyclicity and admissibility, and derivatives of the convolutions are bounded by the corresponding $L^1$ norms times $\|F\|_\infty$.

To use the tempered cuspidality theorem \cite[Theorem~4.3]{Wal84}, pass to $\Gamma\cap\operatorname{SU}(V_0)(F)$, which has finite index in $\Gamma$ since determinants of lattice-preserving rational unitary elements are norm-one algebraic units and hence roots of unity. The real group is the product of its special unitary group and compact center, up to a finite central overlap. A vector in the cyclic discrete series has its specified central character; restricting it to the special unitary group thus gives a square-integrable vector of the tempered discrete series there. The semisimple group is defined over $\Q$ by restriction of scalars, and the stabilizer is arithmetic. Wallach's theorem makes its rational proper-parabolic constant terms vanish. The unipotent radicals of the unitary group are those of its derived group. Strong approximation for each such unipotent radical, together with the fixed open finite level, identifies the adelic constant term at a given finite component with the real constant term multiplied by a positive finite volume. Consequently $F$ is cuspidal. The same argument applies to $P^\flat_0$, with rank $r+1$ and its own integral finite level. The zero vector needs no argument. Both spaces are finite dimensional by the usual finiteness theorem for cusp forms at fixed level, infinitesimal character and compact type. Alternatively, at fixed parameters the cusp estimate below, with the rank and level of the relevant group, makes their bounded unit balls uniformly small outside the compact sets of the arithmetic quotient supplied by the first-minimum criterion. The $L^1$ continuity of translations of the real kernel gives equicontinuity, and the finite level gives local constancy in the finite variable. Arzel\`a--Ascoli in the supremum norm makes the closed unit balls compact; this implies finite dimensionality.

The proof in Section~\ref{det-sec:Poinc} shows, before using any orthogonality of restrictions, that the translated series are bounded, continuous, automorphic, at the indicated finite level, and fixed by the real kernel. They therefore lie in the full space $P^\flat_0$ by its definition. This proves the membership required for detection; it does not require the first-column descent to be onto.
\end{proof}
Proposition~\ref{prop:level-pair} gives $\pi_M\overline{\pi_M}=M$, and $|\Phi_w(\overline{\pi_M}^{\,b})|=M^{b/2}$ for $w\in\Phi$. Each place $v$ above $p_0$ or $p_1$ splits in $E/F$. In the dual bases of Lemma~\ref{lem:finite-frames}, an element of the integral unitary group has coordinates $(A,A^{-\mathsf T})$, with $A\in\mathrm{GL}_{r}(\mathcal O_{F_v})$ for $H_0$, and the same formula with $r+1$ for $G_0$. At the factor of $E_v$ on which $\overline{\pi_M}$ has valuation one, congruence to the identity modulo its $b$th power imposes $A\equiv I\pmod{p_i^b}$ or $A^{-\mathsf T}\equiv I\pmod{p_i^b}$. These conditions are equivalent, since
\[
 A^{-\mathsf T}-I=-A^{-\mathsf T}(A^{\mathsf T}-I).
\]
The other factor imposes no additional condition. At all other finite places $\overline{\pi_M}$ and $M$ are units. Consequently, in each of the displayed lattices,
\[
 K(\overline{\pi_M}^{\,b}\mathcal O_E)=K(M^b)\subseteq K(M).
\]
This proves the principal-level identification and the required deep-level invariance. The same calculation applies to the other choice of half of the split places.

\subsubsection{The cusp estimate}\label{det-sec:A2}

For $x\in H(\mathbb A)$ put
\[
 L_x:=V_0\cap x_f\widehat L,\qquad
 \|v\|_x^2:=\sum_{w\in\Phi}\|x_w^{-1}v_w\|_2^2,\qquad
 \lambda(x):=\min(1,\min_{0\ne v\in L_x}\|v\|_x).
\]
The finite self-duality of $L_x$ follows from Lemma~\ref{lem:finite-frames}. Put $N_0=q_1d$ and
\[
\kappa_E=8f{n_{\mathrm{det}}}\operatorname{rd}(E)+48{n_{\mathrm{det}}}^6f^2N_0+1.
\]
The integer $N_0$ lies in the different of $E/\mathbb Q$: the relative different divides $g'(\zeta_{q_1})$, where $g$ is the minimal polynomial over $K$, and $g'(\zeta_{q_1})$ divides $q_1\zeta_{q_1}^{q_1-1}$ in the ring of integers. Also $d$ belongs to the quadratic different.

\begin{lemma}\label{det-lem:Nparam}
Let $a\in M_{{n_{\mathrm{det}}}\times i}(E)$ have independent columns spanning a totally isotropic subspace $W$. For an $E$-algebra $R$ with involution extending conjugation and with $2$ invertible and $Z\in M_{{n_{\mathrm{det}}}\times i}(R)$ with $a^*J_EZ=0$ (columns in $W^\perp$) put
\[
\mathsf n(Z)=1+2\bigl(Za^*-aZ^*-aZ^*J_EZa^*\bigr)J_E .
\]
Then $\mathsf n(Z)\in N_W(R)$, the unipotent radical of the stabilizer of $W$; $\mathsf n(Z_1)\mathsf n(Z_2)=\mathsf n(Z_1+Z_2+aZ_2^*J_EZ_1)$; and every element of $N_W(R)$ is some $\mathsf n(Z)$.
\end{lemma}

\begin{proof}
Write $T_k=Z_ka^*$. Because $a^*J_Ea=0$ and $a^*J_EZ_k=0$, every product $T_kJ_ET_l$, $T_kJ_ET_l^*$, $T_k^*J_ET_l^*$, and every product with a factor $T_k^*J_ET_k$ next to some $T_l$ or $T_l^*$ vanishes, except $T_k^*J_ET_l=aZ_k^*J_EZ_la^*$. With $R_k=T_k-T_k^*-T_k^*J_ET_k$ this gives $R_k^*J_ER_k=T_k^*J_ET_k$ and $R_k+R_k^*=-2T_k^*J_ET_k$, hence $(1+2R_kJ_E)^*J_E(1+2R_kJ_E)=J_E$, and $R_kJ_Ea=0$, $R_kJ_EW^\perp\subset aE^i$, $R_kJ_EV_0\subset W^\perp$; so $\mathsf n(Z)\in N_W$. Also $R_1J_ER_2=-aZ_1^*J_EZ_2a^*$, so $\mathsf n(Z_1)\mathsf n(Z_2)=1+2(R_1+R_2-2aZ_1^*J_EZ_2a^*)J_E$, and a direct expansion with $Z_3=Z_1+Z_2+aD$ shows $R_3=R_1+R_2-2aZ_1^*J_EZ_2a^*$ exactly when $D-D^*=Z_2^*J_EZ_1-Z_1^*J_EZ_2$, for instance $D=Z_2^*J_EZ_1$.

For surjectivity choose $b\in M_{{n_{\mathrm{det}}}\times i}(E)$ with $a^*J_Eb=1$. Given $u\in N_W(R)$, put $w=\tfrac12(u-1)b$, whose columns lie in $W^\perp$. From $(ub)^*J_E(ub)=b^*J_Eb$, the matrix $S=w^*J_Eb+w^*J_Ew$ satisfies $S+S^*=0$. With $Z=w+\tfrac12aS$ one computes $\mathsf n(Z)b=b+2Z-2a(Z^*J_Eb+Z^*J_EZ)=b+2w=ub$. So $v=\mathsf n(Z)^{-1}u\in N_W$ fixes $b$ and $W$. For $y\in W^\perp$, $(v-1)y=ac$ for some $c$, and $\langle b,vy\rangle=\langle vb,vy\rangle=\langle b,y\rangle$ forces $b^*J_Eac=c=0$. Since $V_0=W^\perp\oplus bE^i$, $v=1$.
\end{proof}

\begin{lemma}[Approximation]\label{det-lem:approx}
For every $z\in\mathbb A_E$ there is $e\in E$ with $(z-e)_v\in\mathcal O_{E,v}$ at every finite $v$ and $\lvert(z-e)_w\rvert\le fN_0/2$ at every complex place $w$.
\end{lemma}

\begin{proof}
$\mathbb A_{E,f}=E+\widehat{\mathcal O}_E$, so after subtracting an element of $E$ the finite part is integral; it remains to reduce the archimedean part modulo $\mathcal O_E\subset E_\infty\cong\mathbb C^f$. For the inner product $\mathrm{Re}\sum_w\Phi_w(a)\overline{\Phi_w(b)}=\tfrac12\mathrm{Tr}_{E/\mathbb Q}(a\bar b)$, the dual lattice of $\mathcal O_E$ is $2\bar{\mathfrak d}^{-1}\subset2N_0^{-1}\mathcal O_E$, whose nonzero vectors have length at least $2\sqrt f/N_0$. Banaszczyk's theorem \cite{Ban93} bounds the covering radius by $(2f/2)/(2\sqrt f/N_0)=\sqrt fN_0/2\le fN_0/2$.
\end{proof}

\begin{proposition}[Cusp estimate]\label{det-prop:A2}
Let $F$ be a cusp form on $H(\mathbb A)$, right invariant under the principal congruence subgroup $K(M)$, $M\in\mathbb Z_{\ge1}$. Let $0<\delta\le1$, $x\in H(\mathbb A)$ with $\lambda(x)<(\delta/(M\kappa_E^2))^{n_{\mathrm{det}}}$, and suppose $\lvert F(xy)-F(x)\rvert\le C$ for every $y\in H_\infty$ with $\lVert y_w-1\rVert\le\delta$ at every $w$. Then $\lvert F(x)\rvert\le C$.
\end{proposition}

\begin{proof}
\emph{Short vectors.} Let $s_1\le\cdots\le s_{2f{n_{\mathrm{det}}}}$ be the successive minima of $L_x$ in its positive real metric. The trace lattice has absolute discriminant $|\operatorname{disc}(E)|^{n_{\mathrm{det}}}$ by finite self-duality. Changing from the signed trace metric to the positive Euclidean metric in the real orthonormal frames leaves the absolute determinant unchanged apart from the factor $2^{2f{n_{\mathrm{det}}}}$. Hence the covolume is $2^{-f{n_{\mathrm{det}}}}|\operatorname{disc}(E)|^{{n_{\mathrm{det}}}/2}$. Minkowski's second theorem, with the inscribed cube of side $2/\sqrt{2f{n_{\mathrm{det}}}}$ in the unit ball, gives
\[
 \prod_{j=1}^{2f{n_{\mathrm{det}}}}s_j\le (2f{n_{\mathrm{det}}})^{f{n_{\mathrm{det}}}}2^{-f{n_{\mathrm{det}}}}|\operatorname{disc}(E)|^{{n_{\mathrm{det}}}/2}.
\]
Choose $Y_j\in L_x$ successively, independent over $E$, with $\|Y_j\|_x\le s_{2f(j-1)+1}$. Indeed an $E$-span of $j-1$ vectors has rational dimension at most $2f(j-1)$. Monotonicity of the minima gives
\begin{align*}
 \left(\prod_{j=1}^{n_{\mathrm{det}}}\|Y_j\|_x\right)^{2f}&\le\prod_{i=1}^{2f{n_{\mathrm{det}}}}s_i,\\
 \prod_{j=1}^{n_{\mathrm{det}}}\|Y_j\|_x&\le(f n_{\mathrm{det}}\operatorname{rd}(E))^{{n_{\mathrm{det}}}/2}
 \le(8f n_{\mathrm{det}}\operatorname{rd}(E))^{{n_{\mathrm{det}}}/2}.
\end{align*} Add a vector $\xi\in L_x$ with $\lVert\xi\rVert_x<(\delta/(M\kappa_E^2))^{n_{\mathrm{det}}}$, and list the ${n_{\mathrm{det}}}+1$ lengths increasingly as $m_0\le\dots\le m_{n_{\mathrm{det}}}$. Then $\prod_{i=0}^{n_{\mathrm{det}}}(m_im_{{n_{\mathrm{det}}}-i})=(\prod m_i)^2<(\delta/(M\kappa_E^2))^{2{n_{\mathrm{det}}}}(8f n_{\mathrm{det}}\,\operatorname{rd}(E))^{n_{\mathrm{det}}}\le(\delta/(M\kappa_E))^{{n_{\mathrm{det}}}+1}$, using $8f n_{\mathrm{det}}\,\operatorname{rd}(E)\le\kappa_E$, $\delta\le1$ and $M,\kappa_E\ge1$. So some $i$ has $m_im_{{n_{\mathrm{det}}}-i}<\varrho:=\delta/(M\kappa_E)$, and we may take $m_i\le m_{{n_{\mathrm{det}}}-i}$.

\emph{An isotropic subspace.} If $a,b\in L_x$ and $\lVert a\rVert_x\lVert b\rVert_x<1$, then $\langle a,b\rangle=0$: it lies in $\mathcal O_E$ because $L_x$ is self-dual, and $\lvert\Phi_w\langle a,b\rangle\rvert\le\lVert x_w^{-1}a\rVert\lVert x_w^{-1}b\rVert<1$ at every $w$, so its norm vanishes. Let $S$ (resp.\ $T$) be the vectors of length at most $m_i$ (resp.\ $m_{{n_{\mathrm{det}}}-i}$); $S\subset T$, and every vector of $S$ is orthogonal to every vector of $T$. Among any $k+1$ of the ${n_{\mathrm{det}}}+1$ vectors at least $k$ belong to the basis, so $W=\mathrm{span}\,S$ has dimension at least $i$ and $\mathrm{span}\,T$ dimension at least ${n_{\mathrm{det}}}-i$. Since $\mathrm{span}\,T\subset W^\perp$, $\dim W=i$, $W$ is totally isotropic and $\mathrm{span}\,T=W^\perp$. (This forces $i\ge1$: if $i=0$ the shortest vector would be orthogonal to everything.) Choose a basis $a$ of $W$ from $S$ and a basis $Y_\perp$ of $W^\perp$ from $T$.

\emph{Covering $N_W(F)\backslash N_W(\mathbb A)$.} Let $u\in N_W(\mathbb A)$. By Lemma~\ref{det-lem:Nparam}, $u=\mathsf n(Y_\perp C)$ with $C\in M_{({n_{\mathrm{det}}}-i)\times i}(\mathbb A_E)$. By Lemma~\ref{det-lem:approx} choose $C_0\in M(E)$ with $C+C_0=M\Gamma_1$, and then $D_0\in M_i(E)$ with $D_0+C^*Y_\perp^*J_EY_\perp C_0=M\Gamma_2$, where $\Gamma_1,\Gamma_2$ have integral finite parts and archimedean entries at most $fN_0/2$. With $\gamma=\mathsf n(Y_\perp C_0+aD_0)\in N_W(F)$, the product law and $Y_\perp^*J_Ea=0$ give $\gamma u=\mathsf n(MZ_1)$ with $Z_1=Y_\perp\Gamma_1+a\Gamma_2$. Conjugating by $x$, and using $a^*J_Ex=(x^{-1}a)^*J_E$ for $x\in U(J_E)$,
\[
x^{-1}(\gamma u-1)x=2M\bigl(\tilde Z\tilde a^*-\tilde a\tilde Z^*-M\tilde a\tilde Z^*J_E\tilde Z\tilde a^*\bigr)J_E,\qquad\tilde Z=x^{-1}Z_1,\ \tilde a=x^{-1}a .
\]
In the finite integral frames, the columns of $\tilde a$ and $\tilde Z$ are integral and the Gram matrix is unimodular, so $x_f^{-1}\gamma ux_f\in K(M)$. At a complex place $w$, change to the signed orthonormal frame so that $J_E$ becomes $J$; then $\lVert\tilde a_w\rVert\le\sqrt {n_{\mathrm{det}}}\,m_i$ and $\lVert\tilde Z_w\rVert\le {n_{\mathrm{det}}}^{3/2}fN_0m_{{n_{\mathrm{det}}}-i}$, so
\[
\lVert x_w^{-1}\gamma ux_w-1\rVert\le4M{n_{\mathrm{det}}}^2fN_0\varrho+2M^2{n_{\mathrm{det}}}^4f^2N_0^2\varrho^2\le\delta ,
\]
since $\kappa_E\ge48{n_{\mathrm{det}}}^6f^2N_0$. Hence $\gamma ux=xyk$ with $\lVert y_w-1\rVert\le\delta$ and $k\in K(M)$, and $F(ux)=F(xy)$.

\emph{Averaging.} $W$ is a nonzero isotropic $E$-subspace, so $N_W$ is the unipotent radical of a proper rational parabolic and $\int_{N_W(F)\backslash N_W(\mathbb A)}F(ux)\,du=0$. Therefore $\lvert F(x)\rvert=\lvert\int(F(x)-F(ux))\,du\rvert\le C$ for the probability measure $du$.
\end{proof}

\subsubsection{The Poincar\'e period estimate}\label{det-sec:Poinc}

Keep $V_0$, $Z_0=V_0\oplus E\tilde e$, $H\subset G$ as in Section~\ref{sec:initial-spaces}, ${n_{\mathrm{det}}}=\mathrm{rk}\,V_0$ and ${D_{\mathrm{orb}}}=2f({n_{\mathrm{det}}}+1)$. Let $\mathfrak a=a\mathcal O_E$ with $\lvert\Phi_w(a)\rvert\ge R\ge1$ at every complex place, $K_G(\mathfrak a)$, $K_H(\mathfrak a)$ the principal congruence subgroups and $v=\mathrm{vol}(K_H(\mathfrak a))$. Let $A\ge\max(8({n_{\mathrm{det}}}+1)^2+1,{D_{\mathrm{orb}}}+1)$ be an integer, and let $\varphi=\prod_w\varphi_w$ on $G_\infty$ satisfy
\[
\lvert\varphi_w(g)\rvert\le\bigl(2/\lVert P_wgQ_w\rVert\bigr)^{2A}\qquad(g\in G_w)
\]
for fixed $P_w,Q_w\in G_w$; put $\nu=\max_w\lVert P_w\rVert\lVert Q_w\rVert$. For $x\in H(\mathbb A)$ let
\[
\mathcal P_x(g)=\sum_{\gamma\in G(F)}(\varphi\otimes\mathbf 1_{K_G(\mathfrak a)})\bigl((x\oplus1)^{-1}\gamma g\bigr).
\]

\begin{proposition}[Poincar\'e period estimate]\label{det-prop:Poinc}
Let $F$ be a function on $H(F)\backslash H(\mathbb A)$, right invariant under $K_H(\mathfrak a)$, with $\lvert F\rvert\le S$. Put $\sigma=R\min(1,\lambda(x))$ and assume $\sigma\ge2\sqrt f$. Then
\begin{multline*}
\Bigl\lvert\int_{[H]}F(h)\mathcal P_x(h\oplus1)\,dh-v\int_{H_\infty}F(xr)\varphi(r\oplus1)\,dr\Bigr\rvert\\
\le v\,S\cdot2\cdot4^{D_{\mathrm{orb}}}\Bigl(\frac{2^{f+1}\sqrt f\,\nu}{\sigma}\Bigr)^A\prod_w(16\lVert Q_w\rVert)^A\,\mathrm{vol}(B_1(H_\infty)).
\end{multline*}
\end{proposition}

\begin{proof}
$H(F)$ is the stabilizer of $\tilde e$ in $G(F)$, so $G(F)/H(F)$ is in bijection with the orbit $\{\gamma\tilde e\}$. Unfolding (justified by the absolute bounds below),
\[
\int_{[H]}F(h)\mathcal P_x(h\oplus1)\,dh=\sum_{\gamma\in G(F)/H(F)}\int_{H(\mathbb A)}F(h)(\varphi\otimes\mathbf 1)\bigl((x\oplus1)^{-1}\gamma(h\oplus1)\bigr)dh .
\]
\emph{Finite support.} The term of $\gamma$ is nonzero only if $(x_f^{-1}\oplus1)\gamma(h_f\oplus1)\in K_G(\mathfrak a)$ for some $h_f$. Applying this to $\tilde e$ gives $(x_f^{-1}\oplus1)\gamma\tilde e\equiv\tilde e\bmod\mathfrak a$. Let $\mathcal W$ consist of the cosets admitting such a finite point. For $\gamma\in\mathcal W$ admitting such $h_f$, the identity $K_G(\mathfrak a)\cap H(\mathbb A_{F,f})=K_H(\mathfrak a)$ implies that the admissible $h_f$ form one coset $h_\gamma K_H(\mathfrak a)$, on which $F$ is constant in $h_f$.

\emph{Separation.} For $\gamma\in\mathcal W$ put $p_\gamma=(x_\infty^{-1}\oplus1)\gamma\tilde e\in E_\infty^{{n_{\mathrm{det}}}+1}\cong\mathbb R^{D_{\mathrm{orb}}}$. For $\gamma\ne\gamma'$ in $\mathcal W$, $\gamma\tilde e-\gamma'\tilde e=ad'$ with $0\ne d'\in L_x\oplus\mathcal O_E\tilde e$. The first minimum of this lattice is at least $\min(1,\lambda(x))$, since $\mathcal O_E\tilde e$ has first minimum $\sqrt f\ge1$, so $\lVert p_\gamma-p_{\gamma'}\rVert\ge\sigma$. The identity coset $o$ has $p_o=\tilde e$, of length $\sqrt f$, so $\lVert p_\gamma\rVert\ge\sigma/2$ for $\gamma\ne o$.

\emph{The identity coset.} Writing $h=x(r,k)$ with $r\in H_\infty$, $k\in K_H(\mathfrak a)$ gives $v\int_{H_\infty}F(xr)\varphi(r\oplus1)\,dr$.

\emph{Other cosets.} For $\gamma\in\mathcal W\setminus\{o\}$ put $Y=(x_\infty^{-1}\oplus1)\gamma$. The term is at most $Sv\int_{H_\infty}\lvert\varphi(Y(r\oplus1))\rvert dr$. Split $(2/\lVert\cdot\rVert)^{2A}$ into two factors of exponent $A$. For the first factor, use
\[
 \lVert P_wgQ_w\rVert\ge\frac{\lVert g\tilde e\rVert}{\lVert P_w\rVert\lVert Q_w\rVert}.
\]
We have $(Y(r\oplus1))_w\tilde e=p_{\gamma,w}$. Since each norm is at least $1$, the product over $w$ is at least $\max_w\lVert p_{\gamma,w}\rVert/\nu\ge\lVert p_\gamma\rVert/(\sqrt f\nu)$, so the first factor is at most $(2^f\sqrt f\nu/\lVert p_\gamma\rVert)^A$. For the second, $\lVert P_wY_w(r\oplus1)Q_w\rVert=\lVert Q_w^{-1}(r^{-1}\oplus1)Y_w^{-1}P_w^{-1}\rVert\ge\lVert(r^{-1}\oplus1)Y_w^{-1}P_w^{-1}\rVert/\lVert Q_w\rVert$, so Lemma~\ref{det-lem:decayint} (with $r\mapsto r^{-1}$) bounds its integral by $\prod_w(16\lVert Q_w\rVert)^A\mathrm{vol}(B_1(H_w))$.

\emph{Summation.} The $p_\gamma$, $\gamma\ne o$, are $\sigma$-separated with $\lVert p_\gamma\rVert\ge\sigma/2$. Balls of radius $\sigma/2$ around those with $2^k\sigma/2\le\lVert p_\gamma\rVert<2^{k+1}\sigma/2$ are disjoint and lie in the ball of radius $2^{k+2}\sigma/2$, so there are at most $2^{(k+2){D_{\mathrm{orb}}}}$ of them, and
\[
\sum_{\gamma\ne o}\lVert p_\gamma\rVert^{-A}\le(\sigma/2)^{-A}4^{D_{\mathrm{orb}}}\sum_{k=0}^\infty2^{k({D_{\mathrm{orb}}}-A)}\le2\cdot4^{D_{\mathrm{orb}}}(2/\sigma)^A .
\]
Combining the three bounds gives the claim.
\end{proof}

For the Poincar\'e series we also require square integrability, not just the absolute bound on its period. Write $K_f=K_G(\mathfrak a)$ and
\[
 F_0(g):=\mathbf1_{K_f}(g_f)\prod_{w\in\Phi}(2/\|P_wg_wQ_w\|)^{2A}.
\]
The integral estimate above, applied on the ambient group, gives $F_0\in L^1(G(\mathbb A))$. Fix $x$ and put $\Gamma=(x\oplus1)^{-1}G(F)(x\oplus1)$. Choose a symmetric compact identity neighborhood $U=U_\infty K_f'$ with $K_f'\subseteq K_f$ and $U^{-1}U\cap\Gamma=\{1\}$. Since $P_wu_wP_w^{-1}$ is uniformly bounded for $u\in U$, some $C_U>0$ satisfies $F_0(uz)\ge C_U^{-1}F_0(z)$. The sets $U(x\oplus1)^{-1}\gamma g$, $\gamma\in G(F)$, are disjoint. Thus
\begin{align*}
 \sum_{\gamma\in G(F)}F_0((x\oplus1)^{-1}\gamma g)
 &\le \frac{C_U}{\operatorname{vol}(U)}
 \sum_{\gamma\in G(F)}\int_{U(x\oplus1)^{-1}\gamma g}F_0(z)\,dz\\
 &\le \frac{C_U}{\operatorname{vol}(U)}\int_{G(\mathbb A)}F_0(z)\,dz .
\end{align*}
The bound holds for every $g$. Comparison under right translation on a compact neighborhood of $g$ gives locally uniform absolute convergence. Unfolding the absolute sum gives an $L^1$ bound by $\int F_0$, so the uniform bound implies square integrability.

For the seed $\varphi(g)=\prod_{w\in\Phi}\psi_{\kappa_w}(P_wg_w\omega_w)$, the right translate $\mathcal P_x(g\omega^{-1})$ has type $e_\kappa$. In fact the translated real seed has coefficient $\langle v_{\kappa_w},\pi_{\kappa_w}(P_wg_w)v_{\kappa_w}\rangle$. Right convolution by $e_{\kappa_w}$ inserts the operator $\pi_{\kappa_w}(e_{\kappa_w})$ on $v_{\kappa_w}$, and this operator fixes the vector. The absolute bound and $e_{\kappa_w}\in L^1$ justify termwise convolution. The translated series therefore belong to $P^\flat_0$.

\begin{lemma}[The Bessel type and its orientation]\label{r3:lem:bessel-type}
Use the real coefficient and the Poincar\'e map of Theorem~\ref{hyp:bessel-period-coordinates}. At every real place the parameter of the coefficient is the parameter $\lambda$ of Lemma~\ref{det-lem:steep}. The image of the Poincar\'e map, and its finite right translates, are fixed by the right projector of that parameter. The conjugate discrete series has parameter $-\lambda$, with the order within each sign reversed.
\end{lemma}
\begin{proof}
In the notation of Section~\ref{f3:sec:stationary}, the change of coordinates $C$ is unitary and $C^*JC=J_1$. The parameter of $c_\tau(g)=\psi_{\lambda}(CgC^{-1})$ has the entries $k/2-1-i$ on $X$ and $-\kappa_\tau-2(a+1)r^8$ on the alternating block. These are the entries of the parameter on $V_0$ in Lemma~\ref{det-lem:steep}, with $h=2r^8$ and $w_0=\kappa_\tau+h_2$. Put
\[
 e(g)=\prod_{\tau\in\Phi}\mathfrak d_\tau c_\tau(g_\tau),\qquad
 (R_e F)(y)=\int_{G_\infty} \overline{e(g)}F(yg)\,dg .
\]
The coefficient identity $e(g^{-1})=\overline{e(g)}$ and inversion invariance of Haar measure give $R_eW=W*e=W$. In the coset expression of Lemma~\ref{lem:bessel-unfold-blocks} each term of $\mathcal P e_{ci}$ equals
\[
 \one_{K_f}(h_c^{-1}\gamma_f g_f)W_i(\gamma_\infty y),
 \qquad\gamma\in U_c\backslash G_Y(F).
\]
The cutoff partition and Lemma~\ref{f3:lem:absolute} give a uniform bound for the sum of the absolute values. Thus $|e(g)|$ times this bound is an integrable majorant for the right convolution. Applying $R_e$ under the sum fixes each term. Finite right translation commutes with $R_e$, proving the assertion for the finite translates.

The conjugate Hilbert space carries the conjugate representation. Its compact weight vector has weight $-\Lambda_\lambda$ and is highest for the reversed ordering of compact roots. Both $\rho$ and $\rho_c$ change sign when $\lambda$ changes sign. Consequently
\[
 \Lambda_{-\lambda}=-\lambda-\rho+2\rho_c=-\Lambda_\lambda.
\]
The classification and multiplicity-one assertion (D1) of Section~\ref{f3:sec:real-coefficient} identify this representation with the series of parameter $-\lambda$. Its normalized coefficient is $\overline{\psi_\lambda(g)}$.
\end{proof}

For the coefficient pairing, let $D(g)=\mathcal A_\tau R_{\lambda_\tau}(\bar g)\mathcal A_\tau^{-1}$ be the source transformation from Section~\ref{f3:sec:real-bessel}. It is unitary. The bilinear contraction $v^{\mathsf T}W$ transforms by
\[
 (D(g)v)^{\mathsf T}\overline{D(g)}W
 =v^{\mathsf T}D(g)^{\mathsf T}\overline{D(g)}W=v^{\mathsf T}W.
\]
This is the reason the coefficient action on $W$ is $\overline{D(g)}$. For the Hermitian matrix of $B_s$, the conjugation of the amplitude in Lemma~\ref{lem:bessel-unfold-blocks} is still necessary.

Corollary~\ref{f1:cor:stage-weights} also imposes a restriction on a direct identification with a Fock polynomial of a definite source. Before a compensating character twist, a positive definite source has nonnegative weights on the positive target block and weights at most minus the source rank on the negative target block. A negative definite source interchanges the roles of the blocks. For $m\ge4$, the alternating string contains both signs. The strictly negative entries of $\Lambda_\lambda$ on both signs cannot form the highest weight of either such untwisted definite-source polynomial representation. The same test excludes the strictly positive entries of $\Lambda_\kappa$ on both signs. A comparison through the actual successive pair maps must account for the determinant characters and the changes of type. Lemma~\ref{r3:lem:bessel-type} establishes the right type of the constructed source family; it does not identify the whole good space with that family. Proposition~\ref{det-hyp:det-levels} concerns the full form spaces, not surjectivity of this construction.

\begin{lemma}[A determinant twist of the real projector]\label{rsix:lem:twisted-projector}
Let $G=U(J)$ at a real place, let $\pi_\lambda$ and its unit lowest-type vector $v$ be those of Theorem~\ref{f3:thm:real-coefficient}, and let $p$ be an integer. Put $\chi_p(g)=(\det g)^{-p}$. The representation $\chi_p\pi_\lambda$ has parameter $\lambda-p\mathbf1$, lowest compact weight $\Lambda_\lambda-p\mathbf1$, and the same formal degree $d_\lambda$. Its normalized coefficient and idempotent are respectively $\chi_p\psi_\lambda$ and $\chi_p d_\lambda\psi_\lambda$.
\end{lemma}
\begin{proof}
The determinant character has differential $-p\operatorname{tr}$ on the complexified Lie algebra. Thus every diagonal weight is translated by $-p\mathbf1$ and all root operators are unchanged. The compact and noncompact positive root systems depend only on the differences of entries of $\lambda$. In particular $\rho$ and $\rho_c$ are unchanged and the lowest compact type becomes $\lambda-p\mathbf1+\rho-2\rho_c$. The infinitesimal character is translated by the same central linear form; the classification in (D1) of Section~\ref{f3:sec:real-coefficient} identifies the twisted representation. Since $|\chi_p|=1$ on $G$,
\[
 \langle v,\chi_p(g)\pi_\lambda(g)v\rangle=\chi_p(g)\psi_\lambda(g),\qquad
 \int_G|\chi_p(g)\psi_\lambda(g)|^2\,dg=d_\lambda^{-1}.
\]
For integrable functions $a,b$ the convolution law gives $(\chi_pa)*(\chi_pb)=\chi_p(a*b)$, because $\chi_p(xg^{-1})\chi_p(g)=\chi_p(x)$. This proves the idempotent assertion, with no change of Haar measure. The coefficient of the conjugate representation is $\overline{\chi_p\psi_\lambda}$, of parameter $-\lambda+p\mathbf1$ with reversed compact ordering.
\end{proof}
The source twist in Proposition~\ref{f1:prop:ex-twists} gives this character at a real place. Its unramified finite component preserves the principal levels. Consequently such a common twist, when identified on the actual stage, preserves the real norm and formal-degree estimates and changes the normalized main-row weight only by the corresponding central shift. Lemma~\ref{rsix:lem:weight-shift} applies if the net normalized shift has magnitude at most $r$ at each embedding and the slots retain their prescribed normalization. Neither conclusion proves the compatibility of successive actual theta arrows with their prescribed representations or supplies the gluing comparison.

\subsubsection{The restriction period}\label{sec:restriction-period}

Put $N=(2{n_{\mathrm{det}}}+1)^2$ and $\beta=10^{12}({n_{\mathrm{det}}}+2)^4(6B)^{2m+6}$. Then $\beta\ge2{n_{\mathrm{det}}}+1+3B$, and $\log\beta$ is at most a fixed power of $x$ times $\log b$. By Lemma~\ref{det-lem:steep}, $\gamma(\lambda),\gamma(\kappa)\ge r^8\ge10^{33}N^3\log^3\beta$ for $x$ large.

\begin{proposition}[Cone inequality]\label{det-prop:cone}
Let $\epsilon=\beta^{-50N}$. For every $s\in H_w$,
\[
\lvert\theta(s)\rvert\le2\,\mathrm{Re}\,\theta(s)+4\epsilon\,(2/\lVert s\rVert)^{8N}.
\]
\end{proposition}

\begin{proof}
Write $\mathsf g=2/\lVert s\rVert$. If $\lvert\theta(s)\rvert\le\epsilon\mathsf g^{8N}$ the inequality holds, since $2\mathrm{Re}\,\theta\ge-2\lvert\theta\rvert$. Otherwise, Proposition~\ref{det-prop:A1} with $c=18N\le\gamma(\lambda)$ gives $\mathsf g^{18N}\ge\lvert\psi_\lambda(s)\rvert\ge\lvert\theta(s)\rvert>\epsilon\mathsf g^{8N}$, so $\mathsf g^{10N}>\epsilon$, so $\epsilon\mathsf g^{8N}>\epsilon^{9/5}$ and $\lvert\psi_\lambda(s)\rvert,\lvert\psi_\kappa(s')\rvert>\beta^{-90N}$. By Proposition~\ref{det-prop:A1}, $(1+\lVert s-a_s\rVert_F^2)^{\gamma}<\beta^{360N}$, so $\lVert s-a_s\rVert_F^2\le720N\log\beta/\gamma$, and the same for $s'$. Thus Lemma~\ref{det-lem:transport} applies with $r_s^2=1440N\log\beta/\gamma$ and gives $t=us$ with $\theta(t)=\theta(s)$ and both $t-1$, $t'-1$ of Frobenius norm at most $\delta=5r_s$. With $T=N\log\beta$ the hypotheses of Lemma~\ref{det-lem:G} hold for $\lambda$ at $t$ and for $\kappa$ at $t'$ (the gap condition gives $10^{12}\delta T\le1$). So $\psi_\lambda(t)=e^{\mathrm{tr}(\Lambda_\lambda\log t)}(\kappa_1+E_1)$ and $\psi_\kappa(t')=e^{\mathrm{tr}(\Lambda_\kappa\log t')}(\kappa_2+E_2)$ with $\lvert E_i\rvert\le\kappa_i/10+\eta$, $\eta=e^{-100T}=\beta^{-100N}$. The two exponents are equal and purely imaginary (Lemma~\ref{det-lem:omega} with $\ell=\log$; $\log t$ has imaginary diagonal), so $\theta(t)=(\kappa_1+E_1)\overline{(\kappa_2+E_2)}$. Hence $\mathrm{Re}\,\theta\ge0.79\kappa_1\kappa_2-3.2\eta$ and $\lvert\theta\rvert\le1.21\kappa_1\kappa_2+3.2\eta$, which give $\lvert\theta\rvert\le2\mathrm{Re}\,\theta+25\eta$ in both cases $\mathrm{Re}\,\theta\ge0$ and $\mathrm{Re}\,\theta<0$. Finally $25\eta\le4\beta^{-90N}<4\epsilon\mathsf g^{8N}$.
\end{proof}

\begin{theorem}[Restriction period]\label{det-thm:A3}
With $\omega$ from Lemma~\ref{det-lem:omega},
\[
\Bigl\lvert\int_{H_w}\psi_\lambda(s)\,\overline{\psi_\kappa(\omega^{-1}(s\oplus1)\omega)}\,ds\Bigr\rvert\ge\beta^{-3N}\,\mathrm{vol}(B_1(H_w)).
\]
\end{theorem}

\begin{proof}
Let $\varrho=\rho_0({n_{\mathrm{det}}}+1,3B)/(\sqrt {n_{\mathrm{det}}}\lVert\omega\rVert^2)$, with $\rho_0$ from Lemma~\ref{det-lem:near1}. For $s\in B_\varrho$, $\lVert s-1\rVert_F\le\sqrt {n_{\mathrm{det}}}\varrho$ and $\lVert s'-1\rVert_F\le\lVert\omega\rVert^2\sqrt {n_{\mathrm{det}}}\varrho$, so both coefficients have absolute value at least $\frac12$ and $\lvert\theta\rvert\ge\frac14$. By Proposition~\ref{det-prop:cone} and Lemma~\ref{det-lem:decayint} (with $c=8N\ge8{n_{\mathrm{det}}}^2+1$),
\[
\tfrac14\mathrm{vol}(B_\varrho)\le\int_{H_w}\lvert\theta\rvert\le2\Bigl\lvert\int\theta\Bigr\rvert+4\epsilon\,16^{8N}\mathrm{vol}(B_1).
\]
By Lemma~\ref{det-lem:cover}, $\mathrm{vol}(B_1)\le(1+16/\varrho)^{2{n_{\mathrm{det}}}^2}\mathrm{vol}(B_\varrho)$, and $1+16/\varrho\le\beta$ by the choice of $\beta$ and $\lVert\omega\rVert\le(m+1)(6B)^{m+1}$. So $\mathrm{vol}(B_1)\le\beta^{2{n_{\mathrm{det}}}^2}(8\lvert\int\theta\rvert+16\epsilon16^{8N}\mathrm{vol}(B_1))$. Since $16\beta^{2{n_{\mathrm{det}}}^2}\epsilon16^{8N}\le\frac12$, we get $\mathrm{vol}(B_1)\le16\beta^{2{n_{\mathrm{det}}}^2}\lvert\int\theta\rvert\le\beta^{3N}\lvert\int\theta\rvert$.
\end{proof}

\subsubsection{Detection by restriction}\label{det-sec:prop919}

Fix the constants, and put $B_{\max}:=\max_{w\in\Phi}w_0(w)$. ${n_{\mathrm{det}}}=r$ is the rank of $V_0$; $A=r^4$, so $A\ge8({n_{\mathrm{det}}}+1)^2+1$ and $A\ge {D_{\mathrm{orb}}}+1$ with ${D_{\mathrm{orb}}}=2f({n_{\mathrm{det}}}+1)$; at every place the gaps of $\lambda$ and $\kappa$ are at least $r^8\ge4A$ (Lemma~\ref{det-lem:steep}). Let $\omega=(\omega_w)$ from Lemma~\ref{det-lem:omega}, $W=\max_w\lVert\omega_w\rVert$, $\beta=\max_w\beta_w$ with $\beta_w$ as in Section~\ref{sec:restriction-period}, and $\Delta=4(1+16\sqrt {n_{\mathrm{det}}}/\rho_0)^{2{n_{\mathrm{det}}}^2}$ with $\rho_0=\rho_0({n_{\mathrm{det}}},3B_{\max})$. Each of $\log W$, $\log\beta$, $\log\Delta$, $\log\kappa_E$ and $\log M$ is at most a fixed power of $x$ times $\log b$.

\begin{lemma}\label{det-lem:dvol}
At each place, $d_{\lambda_w}\mathrm{vol}(B_1(H_w))\le\Delta$, and $\int_{H_w}\lvert\psi_{\lambda_w}\rvert\le16^{4A}\mathrm{vol}(B_1(H_w))$.
\end{lemma}

\begin{proof}
By Lemma~\ref{det-lem:near1},
\[
 d^{-1}=\int_{H_w}|\psi|^2\ge\tfrac14\mathrm{vol}(B_{\rho_0/\sqrt{n_{\mathrm{det}}}}).
\]
Then Lemma~\ref{det-lem:cover} compares $\mathrm{vol}(B_{\rho_0/\sqrt {n_{\mathrm{det}}}})$ with $\mathrm{vol}(B_1)$. The second bound is Proposition~\ref{det-prop:A1} with $c=4A$ together with Lemma~\ref{det-lem:decayint}.
\end{proof}

\begin{lemma}[Continuity of forms of type $e_\lambda$]\label{det-lem:lip}
There is $\delta_0>0$ with $\log(1/\delta_0)$ at most a fixed power of $x$ times $\log b$ such that every form $F$ of type $e_\lambda$ with $\lvert F\rvert\le S$ satisfies $\lvert F(xy)-F(x)\rvert\le S/2$ whenever $\lVert y_w-1\rVert\le\delta_0$ at every $w$.
\end{lemma}

\begin{proof}
$F(xy)-F(x)=\int(e_\lambda(y^{-1}u)-e_\lambda(u))F(xu)\,du$, so it suffices to make the $L^1$ norm of $e_\lambda(y^{-1}\cdot)-e_\lambda$ at most $\frac12$. Telescoping over the $f$ places and Lemma~\ref{det-lem:dvol} reduce this to one place, at the cost of the factor $f(16^{4A}\Delta)^{f}$. At one place, $e(y^{-1}u)-e(u)=d\,\langle\pi(u^{-1})(\pi(y)-1)v,v\rangle$. On $\{\lVert u\rVert\le R_0\}$ this is at most $d\cdot3{n_{\mathrm{det}}}({n_{\mathrm{det}}}+L)\lVert\log y\rVert_F$ (Lemma~\ref{det-lem:near1}), integrated over a set of volume at most $(1+4R_0^2)^{2{n_{\mathrm{det}}}^2}\mathrm{vol}(B_1)$ (Lemma~\ref{det-lem:cover}). On the complement, Proposition~\ref{det-prop:A1} and Lemma~\ref{det-lem:decayint} bound the integral by $2d(128/R_0)^{2A}\mathrm{vol}(B_1)$. Choose $R_0=128(8f(16^{4A}\Delta)^f)^{1/(2A)}$, then $\delta_0$ so small that the first part is also at most $\frac18$ of the target. The logarithms are as stated.
\end{proof}

\begin{theorem}[Detection at deep level]\label{det-thm:919}
Let $y\in P$ be Petersson orthogonal to $h\mapsto F((h\oplus1)\omega)$ for every test series $F$ constructed in Section~\ref{det-sec:Poinc} at type $e_\kappa$ and level $K_G(\overline{\pi_M}^{\,b}\mathcal O_E)$. If
\[
\tfrac b2\log M\ \ge\ {n_{\mathrm{det}}}\log(M\kappa_E^2/\delta_0)+A^{-1}\log(2\Xi),
\]
where $\Xi=2\cdot4^{D_{\mathrm{orb}}}(2^{f+1}\sqrt fW^2)^A(16W)^{Af}8192^{Af}\beta^{3Nf}\Delta^f$,
then $y=0$. The right side is at most a fixed power of $x$ times $\log b$, so the condition holds for $x$ large.
\end{theorem}

\begin{proof}
Let $S=\sup\lvert y\rvert<\infty$ (by the definition of $P$). We show $\lvert y(x)\rvert\le S/2$ for every $x\in H(\mathbb A)$.

\emph{Near the cusps.} If $\lambda(x)<(\delta_0/(M\kappa_E^2))^{n_{\mathrm{det}}}$, Lemma~\ref{det-lem:lip} and Proposition~\ref{det-prop:A2} with $C=S/2$ give $\lvert y(x)\rvert\le S/2$.

\emph{Away from the cusps.} Otherwise $\sigma=M^{b/2}\min(1,\lambda(x))\ge M^{b/2}(\delta_0/(M\kappa_E^2))^{n_{\mathrm{det}}}\ge2\sqrt f$. For $u\in H_\infty$ let $F_u(g)=\mathcal P_{x}(g\omega^{-1})$, the Poincar\'e series of $\varphi_u(g)=\psi_\kappa(\omega^{-1}(u^{-1}\oplus1)g\omega)$ at level $K_G(\overline{\pi_M}^{\,b}\mathcal O_E)$. It is a form of type $e_\kappa$ (Section~\ref{det-sec:Poinc}), so $\langle y,F_u((\cdot\oplus1)\omega)\rangle=0$. Apply Proposition~\ref{det-prop:Poinc} to $\overline{\varphi_u}$, with $P_w=\omega_w^{-1}(u_w^{-1}\oplus1)$, $Q_w=\omega_w$, $\nu\le W^2\max_w\lVert u_w\rVert$ and $R=M^{b/2}$. With $\phi_1(r)=\overline{\psi_\kappa(\omega^{-1}(r\oplus1)\omega)}$ this gives
\[
\Bigl\lvert\int_{H_\infty}y(xr)\,\phi_1(u^{-1}r)\,dr\Bigr\rvert\le S\cdot2\cdot4^{D_{\mathrm{orb}}}\Bigl(\frac{2^{f+1}\sqrt fW^2\max_w\lVert u_w\rVert}{\sigma}\Bigr)^A\prod_w(16\lVert\omega_w\rVert)^A\,\mathrm{vol}(B_1(H_\infty)).
\]
Multiply by $e_\lambda(u)$ and integrate over $u$. On the left, $\int e_\lambda(u)\int y(xr)\phi_1(u^{-1}r)\,dr\,du=(R(e_\lambda\ast\phi_1)y)(x)$; since $y=R(e_\lambda)y$ and $e_\lambda\ast\phi_1\ast e_\lambda=c\,e_\lambda$ with
\[
c=\int_{H_\infty}\psi_\lambda(r)\phi_1(r)\,dr=\prod_w\int_{H_w}\psi_{\lambda_w}(r)\overline{\psi_{\kappa_w}(\omega_w^{-1}(r\oplus1)\omega_w)}\,dr ,
\]
the left side is $c\,y(x)$. On the right, use $\max_w\lVert u_w\rVert^A\le\prod_w\lVert u_w\rVert^A$, $\lvert e_\lambda(u)\rvert\le d_\lambda\prod_w(2/\lVert u_w\rVert)^{4A}$ and Lemma~\ref{det-lem:decayint} with exponent $3A$; then Lemma~\ref{det-lem:dvol}. Theorem~\ref{det-thm:A3} gives $\lvert c\rvert\ge\beta^{-3Nf}\mathrm{vol}(B_1(H_\infty))$. Together,
\[
\lvert y(x)\rvert\le S\,\Xi\,\sigma^{-A}\le S\,\Xi\,M^{-Ab/2}\bigl(M\kappa_E^2/\delta_0\bigr)^{A{n_{\mathrm{det}}}}\le S/2
\]
under the stated condition.

So $S\le S/2$, and $S=0$.
\end{proof}

To check the large-gap requirement in Proposition~\ref{det-prop:cone}, write $B_{\max}=\max_{w\in\Phi}w_0(w)$. For sufficiently large $x$, $B_{\max}\le 2b$ and $\log\beta=O(m\log b+\log r)$. With $N=(2r+1)^2$,
\[
 \frac{N^3(\log\beta)^3}{r^8}=O\left(\frac{m^3(\log b)^3}{r^2}\right)=o(1)
\]
by Lemma~\ref{lem:scale-bounds}. The logarithms of the other constants in the detection threshold are bounded by a fixed power of $x$ times $\log b$, whereas $b\log M/2\ge10b\log b$. The latter dominates every such polynomial bound. The threshold therefore holds for large $x$ with $d,\varepsilon$ fixed.

Let $p_{\rm good}$ denote the orthogonal projector of $P$ onto the good space $V$ and let $R_\omega F(h)=F((h\oplus1)\omega)$. If $y\in V$ and $\langle y,p_{\rm good}R_\omega F\rangle=0$ for all $F$ in the prescribed restriction space, then
\[
 \langle y,R_\omega F\rangle=\langle p_{\rm good}y,R_\omega F\rangle
 =\langle y,p_{\rm good}R_\omega F\rangle=0.
\]
The detection theorem gives $y=0$. Thus the projected restrictions span $V$. To obtain integral completion vectors, we must realize those restrictions through the prescribed last path of theta lifts and bound the coefficients of its integral realization.

\subsubsection{Short vectors in the definite value lattices}
The definite end of the second grid has an integral value lattice, in contrast to the initial restriction space. We first give the estimates for a standard definite group of rank $u$ with the convention of Section~\ref{sec:integral-petersson}. Write $N_0=q_1d$, and take a finite adelic point $g$ and the Hermitian lattice $L_g=E^u\cap g\widehat{\mathcal O}_E^u$. Use the embedding $\mathcal A:E^u\to\prod_{\tau\in\Phi}\C^u$ and the real Euclidean product $\tfrac12\operatorname{Tr}_{E/\Q}(\bar v^{\mathsf T}w)$.

Apply Lemma~\ref{lem:completion-short-bases} to this lattice. We use the same bound in the definite completion and in the upper source.

\begin{proposition}[Short integral forms]\label{prop:completion-short-forms}
Let the level $\mathcal U$ have trivial stabilizers, and let $\chi$ be its finite-order character. For weights $(\lambda_\tau,e_\tau)_{\tau\in\Phi}$ put $q=\sum_{\tau\in\Phi}|\lambda_\tau|$. The definite forms of this level, character and weight admit an algebraic spanning family integral at every $\iota$, whose squared conjugate norms are at most
\[
 (fu^2N_0)^{2(q+fu)}(q!)^7.
\]
\end{proposition}
\begin{proof}
For a class representative $g_c$, choose the matrix $Y_0$ of Lemma~\ref{lem:completion-short-bases} at $g_c$, and for each $\tau$ choose $Y_\tau$ at $g_c^{e_\tau}$. For a tuple $T=(T_\tau)_{\tau\in\Phi}$ of fillings of the diagrams, put
\[
 v_T=\left(\prod_{\tau\in\Phi}\tau(\overline{\det Y_\tau})\right)
 \bigotimes_{\tau\in\Phi} S_{\lambda_\tau}(\tau(\bar Y_0))\eta_{T_\tau} .
\]
The frames of Corollary~\ref{cor:tight-frame} span their respective weight spaces. All matrices $Y_0,Y_\tau$ are invertible, so the $v_T$ span the full value space. Extend each $v_T$ by \eqref{eq:form-equivariance} to a form supported on the class of $g_c$; the stabilizer condition gives well-definedness. At $g_c$, the coordinates of the finite gauge \eqref{eq:transported-value} are
\[
 \left(\prod_{\tau\in\Phi}\lambda_{\tau,\iota}(\det(g_c^{-e_\tau}Y_\tau))\right)
 \bigotimes_{\tau\in\Phi}
 S_{\lambda_\tau}(\lambda_{\tau,\iota}(g_c^{-1}Y_0))\eta_{T_\tau}.
\]
Every determinant and every entry of the polynomial substitution matrix belongs to $\mathcal O_\iota$. This argument applies to negative $e_\tau$ as well. Equivariance extends integrality to the class.

In the filling coordinates of Section~\ref{sec:branching}, Cauchy--Binet intertwines $S_\lambda(A)$ with the tensor product
\[
 \bigotimes_{c\in\mathrm{Cols}(\lambda)}\bigwedge^{h_c} A^{\mathsf T}.
\] Since $\|\bigwedge^{h_c}A\|\le\|A\|^{h_c}$, the intertwining isometry gives $\|S_\lambda(A)\|_\lambda\le\|A\|^{|\lambda|}$. Lemma~\ref{lem:completion-short-bases} implies $\|\sigma\tau(\bar Y_0)\|\le fu^2N_0$, and Hadamard bounds each determinant factor by $(fu^2N_0)^u$. The rational frame satisfies $\|\eta_{T_\tau}\|^2\le(|\lambda_\tau|!)^6$. Thus, using the normalized pairing \eqref{eq:definite-petersson},
\begin{align*}
 \|v_T\|_\sigma^2&\le (fu^2N_0)^{2fu+2q}
 \prod_{\tau\in\Phi}(|\lambda_\tau|!)^6\\
 &\le (fu^2N_0)^{2(q+fu)}(q!)^7.
\end{align*}
Taking these forms over all classes gives the spanning family.
\end{proof}

For a node of rank $u\le x^6$ with at most $br^4$ boxes at each embedding, $q\le81x^{32}b$. With $f,N_0\le x^{12}$, $\log(fu^2N_0)\le36\log x$. Consequently the last proposition gives, for sufficiently large $x$,
\begin{equation}\label{eq:completion-short-size}
 \log\|\phi\|_\sigma^2
 \le 72(q+fu)\log x+7q\log\max(1,q)\le1000x^{32}bL.
\end{equation}
These rank and weight bounds concern the outer definite nodes. In particular, the bound in \eqref{eq:completion-short-size} must enter the completion estimate before multiplication by $D-n$.

\begin{lemma}[Class count]\label{lem:completion-class-count}
For the standard definite group of rank $u$, let $K_0$ be the full integral level and $K$ contain the principal congruence subgroup of ideal $\mathfrak a$ in $K_0$. Put $B_0=u(fuN_0)^2$. Then
\begin{align*}
 \log h(K_0)&\le2fu^2\log(1+(2B_0+1)\sqrt{2f})\\
 &\qquad+4f^2u^2(\log u+\log B_0),\\
 \log h(K)&\le\log h(K_0)+u^2\log\operatorname{Nm}_{E/\Q}\mathfrak a.
\end{align*}
In particular if $\mathfrak a\mid M^2\mathcal O_E$ and $u\le x^6$, then $\log h(K)\le x^{37}+88x^{24}L$ for large $x$.
\end{lemma}
\begin{proof}
A short basis $Y$ of $L_g$ has Gram matrix $H_Y=Y^*Y$ with integral entries and conjugates bounded by $B_0$. Two different algebraic integers cannot have difference of Euclidean length less than one in the embedding lattice. Covering the cube of possible entries by cubes of side smaller than $1/\sqrt{2f}$ bounds the number of entries by $(1+(2B_0+1)\sqrt{2f})^{2f}$ (or by its upper integer rounding in each coordinate). The matrix of the $\mathcal O_E$-basis of $M_Y=Y\mathcal O_E^u$ gives
\[
 M_Y\subset L_g\subset M_Y^\#,
 \qquad |M_Y^\#/M_Y|=|\operatorname{Nm}_{E/\Q}\det H_Y|
 \le (u!B_0^u)^{2f}.
\]
Every subgroup of this finite quotient has at most $2fu$ generators. Counting their possible generating tuples gives at most $(u!B_0^u)^{4f^2u}$ overlattices. Each Gram matrix identifies $M_Y$ with a fixed Hermitian lattice, so the two counts bound the number of isometry classes of $L_g$. Multiplying by $[K_0:K]\le (\operatorname{Nm}_{E/\Q}\mathfrak a)^{u^2}$ gives the second bound. For the stated parameters $\log B_0\le66\log x$, and the first two logarithmic terms are $O(x^{36}\log x)$. Also $\log\operatorname{Nm}_{E/\Q}\mathfrak a\le4f\log M\le88fL$.
\end{proof}

\subsubsection{Restriction and transport along the two grids}
Let $\mathcal F^\flat$ be the forms at the definite end of the untwisted second grid, at the prescribed depth above $M$. In the grid notation alone the superscript and subscript are integers between $0$ and $m$. The grid consists of spaces $Y_b^a$ and $\widetilde Y_b^a$, $0\le a,b\le m$, with initial nodes $Y_0$ and $Z_0$ as in the restriction calculation. The second array is read in the orientation $Z[a,b]=\widetilde Y_a^b$, so its first column runs from $\widetilde Y_0^0$ to $\widetilde Y_0^m$. A vertical step uses the lift with its stage character; the reverse horizontal step uses the transposed lift. Denote the transpose of the composite of the $m$ untwisted lifts in the first column of the second grid by $\Theta^\flat$. The restriction at the point $\omega$ of Theorem~\ref{det-thm:919} is $R_\omega F(h)=F((h\oplus1)\omega)$.

\begin{proposition}[Restriction and path data]\label{hyp:completion-path-data}
The prescribed arrows in both grids have the signed real types and finite levels determined by their parameter arrays. The untwisted first-column chain of the second grid is injective. The outer definite nodes have the ranks, weights and integral levels used in Proposition~\ref{prop:completion-short-forms}, with principal congruence conditions at $p_0$ and $p_1$. For every elementary square, the joint harmonic vectors, finite indicator data and exchanged characters satisfy the signed exchange comparison of Section~\ref{sec:theta-chains}, including the diagonal reversal described below. The good projector commutes with transport by $\Theta_\xi$ on the restriction family, and the finite action of $H$ on the final definite level is the action of the integral level normalizer in the fixed Weyl coordinates. The final definite pairings use the dual Weyl lattice and the level conventions of \eqref{eq:definite-petersson}.
\end{proposition}
\begin{proof}
Lemma~\ref{int:lem:actual-grid-edges} verifies both signed parameter arrays, all fitted edge vectors and characters, and the actual outer weights. Lemma~\ref{int:lem:first-path-levels} proves the level conditions and exact bilinear transposition; Lemma~\ref{int:lem:first-path-injective} proves injectivity on the full deep-level initial space. Proposition~\ref{int:prop:first-path-datum} constructs the node-equivariant finite datum with its exact level normalization. Lemmas~\ref{int:lem:actual-turned-datum} and \ref{int:lem:actual-diagonal-flip}, and Proposition~\ref{int:prop:actual-grid-transport}, prove the signed comparison at every turn, including the line reversal. Finally Lemma~\ref{int:lem:first-path-good-action} proves the actual finite action, its integral Weyl transport and its intertwining with the chain. At the definite nodes the dual highest weight and the invariant integral pairing of Section~\ref{sec:branching} give the dual Weyl lattice. Their quotient measures are the fixed class measures of \eqref{eq:definite-petersson}. These statements establish all the asserted comparisons.
\end{proof}

Use the single restriction map of Proposition~\ref{int:prop:first-path-restriction},
\[
 r\phi=R(e_\lambda)A_JR_\omega\Theta^\flat\phi,
       \qquad J=K_{H_0}(M).
\]
The actual conjugate-transpose argument and the restriction theorem give
\begin{equation}\label{eq:completion-surjectivity}
 r(\mathcal F^\flat)=P.
\end{equation}
For every allowed twist, this same map has the required period against the source-type tests. Lemma~\ref{int:lem:first-path-good-action} then projects to the good subspace using the integral operator $|H|e_0$ and its actual action on the final level. Its squared conjugate norm cost is at most $|H|^4$. Thus projecting the spanning family does not change the selected list $y$.

Write $\mathcal E(\Gamma)$ for the directed edges of a monotone path and $\mathcal A_e$ for its finite matrix set. The period is
\[
 I_\Gamma(\Psi)=\sum_{S\in\prod_{e\in\mathcal E(\Gamma)}\mathcal A_e}
          \Psi(S)\langle\Gamma_S^0y',\Gamma_S^1\phi\rangle_\omega.
\]
For the first path, $\Psi$ is the product-of-cosets sum of Proposition~\ref{int:prop:first-path-datum}; its repeated corner coset and its positive scalar $\alpha$ are retained. This supplies the exact initial normalization used in the following square comparisons.

Proposition~\ref{int:prop:actual-grid-transport} supplies the comparison at every turn, with the signed real vectors, the actual deep finite modulus and the unnormalized Fourier sums. Write $c_{ij}(\xi)$ for its nonzero turn scalar. Its trivial-twist quotient is
\begin{equation}\label{eq:completion-turn}
 |c_{ij}(\xi)/c_{ij}(1)|^2
 =\operatorname{Nm}\mathfrak q(\xi)^{e_{ij}}\rho^{\rm turn}_{ij}(\xi)^2,
\end{equation}
where
\[
 e_{ij}=t_0^2\quad(i\ne j),\qquad
 e_{jj}=t_0^2+r+(2j+1)t_0.
\]
In particular the diagonal exponent includes the squared modulus of the line-flip scalar. Each prescribed turn occurs once. Taking the product of its exchange scalars, with the phases supplied by the period identities, gives
\begin{equation}\label{eq:completion-gamma-ratio}
 \gamma(\xi):=\frac{c(\xi)}{c(1)},\qquad
 |\gamma(\xi)|=\operatorname{Nm}\mathfrak q(\xi)^{e'/2}
 \prod_{0\le i,j<m}\rho^{\rm turn}_{ij}(\xi),\qquad
 e'=m^2t_0^2+mr+m^2t_0.
\end{equation}
All ratios equal one at the trivial twist. The fixed real harmonic factors remain in the common period coefficient; the transport proof does not divide by them. For a nonzero source, the injective lower chain and \eqref{eq:completion-surjectivity} test that coefficient by a nonzero period.

At the last path both grids are definite. Schur orthogonality at infinity gives the rational dual branching matrix, and integration at the finite places gives the class weights from \eqref{eq:definite-petersson}. Let $\Xi_\xi(\Psi;y',\phi)$ be the resulting finite sum of branching pairings of the lifted values. For the dual point form $\delta_g(v)$ supported on the class of $g$ with dual coordinate vector $v$, the last-path identity, with the common finite-level index included, becomes
\begin{equation}\label{eq:completion-reading}
 v^{\mathsf T}P_{\rm dual}\bigl(\gamma(\xi)\Theta_\xi(r\phi)(g)\bigr)
 =\beta'\Xi_\xi(\Psi_\xi;\delta_g(v),\phi).
\end{equation}
Here $P_{\rm dual}$ is the rational matrix pairing the two value lattices and $\beta'$ is independent of $\xi,\phi,g,v$. To use this identity at finite places we transport both coordinates by the gauges in \eqref{eq:transported-value}; the duality then reads values in the chosen integral frame. The identity requires the actual common level normalization, rather than a choice of phase based solely on \eqref{eq:completion-gamma-ratio}.

\subsubsection*{The actual two grids and their finite path data}
\label{sec:actual-grid-transport}
To keep the second array's orientation explicit, write
\[
       Y[a,b]=Y_b^a,\qquad Z[a,b]=\widetilde Y_a^b
                         \qquad(0\le a,b\le m).
\]
Thus $Z[0,m]=\widetilde Y_0^m$ is the initial definite space for the second half of a path. The arrays have different physical orientations; their indices in the following formulas are the array coordinates $[a,b]$. In this subsection write $b_{\rm lev}$ for the fixed large parameter $b$, to distinguish it from the second array coordinate.

\begin{lemma}[The signed grid edges]\label{int:lem:actual-grid-edges}
Every prescribed edge in both arrays has the joint harmonic and real character required by the signed exchange. The same real vector works for every allowed twist. All outer nodes $Y[0,m]$, $Z[0,m]$, $Y[m,m]$ and $Z[m,m]$ are definite; their actual Weyl weights have the rank, box and determinant bounds used in the last-path calculation.
\end{lemma}
\begin{proof}
Put $z=0$ for $Y$ and $z=1$ for $Z$, and write $w_l=\kappa_{l,\tau}$ at a fixed real place. The basis consists of $r+z$ stem entries, $a$ positive blocks of length $t_0+z$, and $b$ negative-centre blocks of length $t_0-z$. Its rank is
\[
                 n_z(a,b)=r+z+a(t_0+z)+b(t_0-z).
\]
Here ``negative-centre'' describes the parameter centre; every added basis vector has Hermitian sign $+1$. Let $\lambda_s$ denote the original target entries, including the extra entry $s=r$ for $z=1$. Define the two block lists
\begin{align*}
 U_z(a)&=\bigl(2w_l+t_0+z-1-2v\bigr)_{
                      1\le l\le a,\,0\le v<t_0+z},\\
 D_z(b)&=\bigl(-2w_l+t_0-z-1-2v\bigr)_{
                      1\le l\le b,\,0\le v<t_0-z}.
\end{align*}
The doubled arrays are
\begin{align*}
 \ell_{0,a,b}&=\bigl(\{2\lambda_s\}_{s<r},U_0(a),D_0(b)\bigr)
                      -\one[a+b\text{ odd}],\\
 \ell_{1,a,b}&=\bigl(\{2\lambda_s+1\}_{s\le r},U_1(a),D_1(b)\bigr).
\end{align*}
The physical parameter on $Z[a,b]$ is $-\ell_{1,a,b}/2$. The path uses conjugate forms on the first array and ordinary forms on the second: in both cases the path form has doubled parameter $-\ell_{z,a,b}$. On stem coordinate $s$, let $u=(s+1-k)_+$. Its sign is
\[
                   (-1)^{u+\min(u,b)}.
\]
It is negative exactly at $u=b+1,b+3,\ldots$, so the negative index is $\lfloor(m-b+z)/2\rfloor$. This proves definiteness at $b=m$, and fixes the sign of the extra line on the diagonal.

These lists are separated centre systems, with up centres $w_l$ and down centres $-w_l$. The stem is at least $\Delta/2$ from every down centre, by the exact target formula $\lambda_{k-1+s}=\Delta/2-w_{s+1}$, and lies below all up centres. Distinct centres differ by at least $\Delta$. Therefore their doubled separation is at least $h=\Delta-t_0-2$. The block lengths have the parity of $r+z$, and the stem entries have the opposite parity. The lowering in the first array restores the rank parity; the ranks of the second array are already even. For a stem entry the number of missing down centres above it is $u-\min(u,b)$, congruent to $u+\min(u,b)$ modulo two. No missing up centre is below it. All the counted centres below an added up block, or above an added down block, have already been inserted. This proves the sign rule for the entire displayed lists.

For two adjacent ranks $n,n'$ one has
\[
 500(n+n')^3\le500(4n_m)^3<\Delta-t_0-2,
                   \qquad n_m=k+m(t_0+1).
\]
Insert an up block to pass from $[a,b]$ to $[a+1,b]$, and negate both parameter lists. After the character shifts, the new list is the old list together with the block centred at zero; a common entry changes sign precisely when its shifted value is negative. Insert a down block for $[a,b]\to[a,b+1]$ without negating the lists; the same assertion follows by removing that down centre from the sign count. The two rank-dependent character exponents are
\[
       \lceil n/2\rceil-w_{a+1}\quad\hbox{for the up edge},
       \qquad \lfloor n/2\rfloor-w_{b+1}\quad\hbox{for the down edge}.
\]
On the second array floors and ceilings agree. Thus Proposition~\ref{c9:block-rule}, whose proof uses precisely these shifted lists and signs, supplies the actual joint harmonic: the product of the four fitted-block highest minors with column multiplicities determined by consecutive shifted entries. The vector has nonzero highest coefficient and the required lowest compact types. The real projector of Proposition~\ref{hyp:real-harmonic} consequently applies to all these edges, including the reversed arrows. This is the specialization proved in Proposition~\ref{c9:grid-matching}, with the arrays and twists now fixed explicitly.

To specify the full characters, for an endpoint of rank $n$ define
\[
 a_{c,l}(n)=\mu^0_{l+1}\xi^{c(l+1)}
                   \upsilon^{\lfloor(n+1-c)/2\rfloor},\qquad c=0,1.
\]
The up edge of array $z$ uses $a_{z,a}$ at its two ends; the down edge uses $a_{1-z,b}$. Its weight is exactly the exponent just computed. Hence all twist dependence is finite. The chosen tame character has order greater than $8m$, and each power $\xi^l$, $1\le l\le m$, remains ramified at the twist places. These are the actual characters used on both first columns.

Finally $n_z(a,b)\le2n_m\le x^6$ and every entry of $\ell_{z,a,b}$ has modulus at most $\lceil20b_{\rm lev}\rceil$. Sorting the definite parameter gives the unique diagram and determinant exponent: consecutive differences, less the staircase difference two, give its nonnegative column multiplicities, and the last entry fixes the determinant exponent. Each row length is at most $\lceil20b_{\rm lev}\rceil$, and $|e_\tau|\le\lceil20b_{\rm lev}\rceil$. Summing boxes over all places gives at most $f(2n_m)\lceil20b_{\rm lev}\rceil\le b_{\rm lev}r^4$. These are the actual integral polynomial Weyl lattices used in Section~\ref{sec:twisted-lattices}, with the dual lattice on the conjugate endpoint. No change of the source list or of its weights is involved.
\end{proof}

At the common path modulus $\mathfrak m_\xi=\varpi^{b_{\rm lev}}\mathfrak q(\xi)$ put $R_\xi=\mathcal O_E/\mathfrak m_\xi$ and $q_\xi=|R_\xi|$. On $Y[0,j]$ use the full principal condition modulo $\mathfrak m_\xi$; at every other node use the kernel of reduction from $R_\xi$ to $R_1=\mathcal O_E/(\varpi^{b_{\rm lev}})$. Thus the latter nodes retain full level at the twist places. The actual first-column data factor through the smaller modulus $\varpi\mathfrak q(\xi)$ on $Y$ and through $\varpi^{b_{\rm lev}}$ on $Z$.

An edge tuple assigns a matrix $S_e$ over $R_\xi$ to each oriented edge. For a family $g_p$ of invertible node matrices set
\[
        (gS)_{p\to q}=g_q^{-1}S_{p\to q}g_p,\qquad
 \chi_\Gamma(g)=\prod_{p\to q\in\Gamma}
                    \chi_{p\to q}(\det g_q/\det g_p).
\]
The family is identity at the first-array endpoint, belongs to the prescribed second-endpoint level there, and on diagonal nodes its second-array value is the block sum of its first-array value with $1$ on the extra line. A path datum obeys $\chi_\Gamma(g)\Psi(gS)=\Psi(S)$, depends only on its path edges, and vanishes unless each twist-bearing edge matrix is split injective. The first path datum is the character-weighted sum of the inclusion indicators over the prescribed product of node-level cosets. Its coefficients are sums of roots of unity; the exact multiplicities and level indices are established in the first-path calculation below.

\begin{lemma}[The actual datum after a turn]\label{int:lem:actual-turned-datum}
An old path datum with at most $B$ roots of unity in a coefficient gives a new path datum at a turn. Off the diagonal its coefficient bound remains $B$. On the diagonal it is at most $q_\xi^{\dim S_j}B$, where $S_j=Y[j+1,j]$. The construction introduces no division into the coefficients.
\end{lemma}
\begin{proof}
Let the kept spaces be $W_1,W_2$, the removed common space be $A_-$ and the new one be $A_+$. Write an old pair of edge matrices as a column $Y:A_-\to W_1\oplus W_2$, with a column $v:T\to W_2$ if the extra line is present. Here $T=0$ off the diagonal and $T=E$ on it. A new pair is a row $X:W_1\oplus W_2\to A_+$ with a row $v':W_2\to T$. Keep all other edge matrices fixed and take the unnormalized Fourier transform
\[
             \widehat\Psi(Y,v')=\sum_{v:T\to W_2}
                        \psi(\operatorname{tr}(v'v))\Psi(Y,v).
\]
Let $\chi=(\chi_{A_-W_1}\chi_{A_-W_2})^{-1}$ and fix the actual coordinate bijection $A_-\oplus A_+\simeq W_1\oplus W_2$. Define
\[
 \Psi_{\rm new}(X,v')=
 \begin{cases}
 \chi(\det\gamma)\widehat\Psi(\gamma|_{A_-},v'),
               &X=(\gamma^{-1})|^{A_+},\quad\gamma\in\mathrm{GL}(W_1\oplus W_2,R_\xi),\\
 0,&\text{if there is no such }\gamma.
 \end{cases}
\]
Here $\gamma|_{A_-}$ denotes its first columns and $(\gamma^{-1})|^{A_+}$ its last rows. If two choices of $\gamma$ have the same last inverse rows, their first columns differ by an invertible right factor $h$, and their determinants differ by $\det h$. The old node equivariance gives $\widehat\Psi(Yh,v')=\chi(\det h)^{-1}\widehat\Psi(Y,v')$, proving independence of the choice.

If $\widehat\Psi(Y,v')\ne0$, at least one summand of its Fourier sum is nonzero. An old twist-bearing block of $Y$ then has a left inverse, so $Y$ itself is split injective. Over $R_\xi$, a product of local principal Artinian rings, such a matrix extends to an invertible matrix: complete a basis of its direct-summand image at each local factor and apply the Chinese remainder theorem. Thus these functions have exactly the complementary-column and complementary-row support required for matched data.

Under a node change $g$, the Fourier column is replaced by $g_{W_2}^{-1}v$, its row by $v'g_{W_2}$, and their trace is unchanged. Multiplication of $\gamma$ by the block matrix on $W_1\oplus W_2$ supplies its determinant factor. For a change at the new node take $\gamma'=\gamma\operatorname{diag}(I,g_{A_+})$: its first columns are unchanged, its last inverse rows are $g_{A_+}^{-1}X$, and its determinant gains $\det g_{A_+}$. Thus the new coefficient gains $\chi(\det g_{A_+})$. The incoming edge product at that node is $\chi^{-1}$; together with the kept-edge factors this gives $\chi_{\Gamma_{\rm new}}(g)^{-1}$. This proves the required new equivariance.

The twist-bearing support remains split injective. For an invertible $\gamma$, a split-injective row block of its first columns implies a split-injective opposite column block of its last inverse rows. Indeed the first-column image is the kernel of the last inverse rows. Its projection onto that row block is split injective, so quotienting embeds the opposite coordinate block as a direct summand. This gives the asserted left inverse. On the diagonal, adjoining the row $v'$ preserves a left inverse by extending it by zero on the extra row. Untouched edges keep their old support.

Every nonzero new coefficient is one root of unity times a sum over $q_\xi^{\dim W_2\dim T}$ old coefficients multiplied by roots of unity. Its bound is therefore $q_\xi^{\dim W_2\dim T}B$. No Haar factor belongs in this coefficient transform; the normalized Weil factor is computed next.
\end{proof}

\begin{lemma}[Reversal of the actual diagonal line]\label{int:lem:actual-diagonal-flip}
Put $S_j=Y[j+1,j]$, $d_j=\dim S_j=r+(2j+1)t_0$ and $\epsilon_j=(-1)^{j+1}$. There are a signed transpose $\tau_j$ on polynomials, independent of $\xi$, a primitive additive character $\psi_{j,\xi}$ of $R_\xi$, and $c_{\rm line,j}(\xi)\ne0$ such that
\begin{align*}
 &\theta^{E_{-\epsilon_j},S_j}_{1,a_{0,j}}
       [\delta_v,P](u_\xi^j,g)\\
 &\quad=c_{\rm line,j}(\xi)
       \sum_{v'\in\operatorname{Hom}_{R_\xi}(S_j,E)}
       \psi_{j,\xi}(\operatorname{tr}(v'v))
       \theta^{S_j,E_{\epsilon_j}}_{a_{1,j},\upsilon}
                [\delta_{v'},\tau_jP](g,u_\xi^{j+1}),
       \qquad
 |c_{\rm line,j}(\xi)|^2q_\xi^{d_j}=1.
\end{align*}
Here $u_\xi=\overline{t_\xi\alpha}/(t_\xi\alpha)$, with $t_\xi$ generating $\mathfrak m_\xi$. The formula includes the character and finite-point changes on the line.
\end{lemma}
\begin{proof}
Let $s_h$ be the signs of $S_j$ in its prescribed frame. The real change of coordinates is the signed transpose
\[
        \tau_j(X_{\tau,h,1})=-s_h\epsilon_jX_{\tau,1,h}.
\]
It carries the Fock vacuum to the vacuum and conjugates each creation operator into the indicated signed creation operator. Applying it to a product of creation operators therefore gives exactly $\tau_jP$. At the finite places use the fixed unit $c_{-1}$ with $\bar c_{-1}c_{-1}=-1$, and put $c_0=c_{-1}^{\epsilon_j}$. Adjoint followed by multiplication by $-c_0\alpha/\bar\alpha$ carries the line of sign $-\epsilon_j$ to that of sign $\epsilon_j$. It interchanges the position and momentum subgroups of the finite Heisenberg group. On their residue coordinates the resulting transform is
\[
 (\mathcal F_jD)(v')=
       \sum_{v\in\operatorname{Hom}_{R_\xi}(E,S_j)}
       \psi_{j,\xi}(\operatorname{tr}(v'v))D(v),\qquad
 \psi_{j,\xi}(x)=\psi_{\mathfrak m_\xi}(-\bar c_0x).
\]
The multiplier $-\bar c_0$ is a unit, so this additive character is primitive even at the higher powers of the chosen primes. Orthogonality of its characters gives
\[
 \sum_{v'}\psi_{j,\xi}(\operatorname{tr}(v'(v-w)))
       =q_\xi^{d_j}\one[v=w],\qquad
 \|\mathcal F_jD\|_2^2=q_\xi^{d_j}\|D\|_2^2.
\]
To determine the coefficient in the theta identity, retain both the finite vacuum factor and the theta-functional phase. For an integral lift of $v$, translate the vacuum by $-\alpha v/t_\xi$ at the places of $\mathfrak m_\xi$, and by zero elsewhere; denote this vector by $T_v$. The finite scalar $u_0=\bar t_\xi/t_\xi$ sends it to
\[
 \omega_{1,a_{0,j}}((1,u_0),1)T_v
       =A_\xi\,\operatorname{Schr}(\delta_v)V_0,
                        \qquad |A_\xi|^2=q_\xi^{d_j}.
\]
Indeed, in the split Schr\"odinger model the moved integral box is the residue class of $v$, and its half-density is $q_\xi^{d_j/2}$. Its remaining character multiplier has modulus one and is independent of $v$. The adjoint change of frame sends $T_v$ to the vector named by $v'\mapsto\psi_{j,\xi}(\operatorname{tr}(v'v))$. It preserves the vacuum and intertwines the rational Heisenberg actions. Lemma~\ref{lem:cm-model-comparison} therefore compares the two mean-square-normalized theta functionals by a phase $\zeta_\xi$, with $|\zeta_\xi|=1$. With its orientation fixed by the old-to-new intertwiner, the kernel identity is
\[
 \zeta_\xi A_\xi\,\theta_{\rm old}[\delta_v,P]
       =\sum_{v'}\psi_{j,\xi}(\operatorname{tr}(v'v))
                        \theta_{\rm new}[\delta_{v'},\tau_jP].
\]
The line point in this identity is multiplied by
$u_0\bar\alpha/\alpha=u_\xi$. Set
$C_j(\xi)=(\zeta_\xi A_\xi)^{-1}$. Then
$|C_j(\xi)|^2=q_\xi^{-d_j}$. Heisenberg covariance and the creation-operator calculation make the same coefficient valid for every $D,P,g$, by expanding $D$ in its residue indicators.

For clarity, the character obtained directly from this flip on the $S_j$ side is $a_{0,j}^{-1}\upsilon^{d_j}$. Replacing it by the required $a_{1,j}$ multiplies the kernel by
\[
 \mu_j(\det g_{\rm line}),\qquad
 \mu_j=a_{0,j}^{-1}\upsilon^{d_j}/a_{1,j},\qquad
 g_{\rm line}=(1,u_\xi^{j+1}).
\]
This factor has modulus one. The finite adjoint calculation sends the old point $(1,u_\xi^j)$ to $(1,u_\xi^{j+1})$, so it is constant throughout the period. Take $c_{\rm line,j}=C_j\mu_j(\det g_{\rm line})$. Substituting $D=\delta_v$ in the transform gives the displayed formula and its squared modulus.
\end{proof}

\begin{proposition}[Transport through every prescribed turn]\label{int:prop:actual-grid-transport}
The first path datum is carried to a last path datum by the $m^2$ prescribed turns. If a coefficient initially contains at most $B_0(\xi)$ roots of unity, a last-path coefficient contains at most
\[
                    q_\xi^{2n_m m^2}B_0(\xi)
\]
roots of unity. There are nonzero scalars $c(\xi)$, obtained from the signed exchange identities, for which backward transport of periods divides by $c(\xi)$ and multiplies only by constants independent of the twist and of the two forms. Their ratio satisfies
\[
 \left|\frac{c(\xi)}{c(1)}\right|^2
 =\operatorname{Nm}\mathfrak q(\xi)^{m^2t_0^2+mr+m^2t_0}
                 \prod_{0\le i,j<m}\rho^{\rm turn}_{ij}(\xi)^2.
\]
The backward assertion means that if all periods on the later path, as functions of $(\xi,y',\phi)$, lie on a fixed line $\C\Xi$, then those on the earlier path lie on $\C(\Xi/c)$. It includes all real translates of the period.
\end{proposition}
\begin{proof}
For a square with lower corner $[a,b]$ in array $z$, put
\[
 \nu_{ab}=\mu^0_{a+1}\mu^0_{b+1},\qquad
 s_{zab}=\begin{cases}b+1,&z=0,\\a+1,&z=1.\end{cases}
\]
Its old common space has rank $n_z(a,b)$, its new common space rank $n_z(a,b)+2t_0$, and its kept sum has their total rank. Their negative indices add to the negative index of the kept sum. Moreover the kept sum has at least two more positive signs than negative signs, and
\[
 \dim(U_1\oplus U_2)\le4n_m
       \le2(w_{a+1}+w_{b+1})+2q_s
\]
at each real place, since $n_m\le\Delta/2\le w_l$. These are the signed rank and weight inequalities of the complementary exchange. By the full edge characters in Lemma~\ref{int:lem:actual-grid-edges}, the product of the two kept characters is
\[
 (\nu_{ab}\xi^{s_{zab}})
                \upsilon^{\dim(U_1\oplus U_2)/2}.
\]
The exchange character is consequently $(\nu_{ab}\xi^{s_{zab}})^{-1}$. The tame part $\chi_M^{a+b+2}$ is ramified at every chosen place, because its chosen order exceeds $8m$ and $2\le a+b+2\le2m$. The twist power is ramified at each twist place by the definition of an $m$-fold twist. Thus the character has exactly the required nonempty split tame support.

At a chosen prime the datum is read modulo $\varpi^{b_{\rm lev}}$, while the tame character factors through $\varpi$. This is allowed in Lemma~\ref{lem:ex-residue-lift}: invertible residue matrices lift to invertible integral matrices, and refinement of a residue indicator is its disjoint sum of finer indicators with the same coefficients. The complementary-column determinant relation is preserved, and the identical finite function has the same Schr\"odinger vector. There is no additional averaging or Haar factor. A tame multiplicative character need not be primitive at the deeper modulus. The primitive character used in Lemma~\ref{int:lem:actual-diagonal-flip} is additive and is supplied by the self-dual finite model. Hence the finite data of Lemma~\ref{int:lem:actual-turned-datum} satisfy the matching relation at the actual modulus, including its deep chosen-prime factors.

Theorem~\ref{thm:ex-complementary-complete}, with the joint harmonic types of Lemma~\ref{int:lem:actual-grid-edges}, gives a fixed scalar $\kappa_{zab}$ and a nonzero scalar $c^\square_{zab}(\xi)$ such that
\[
 \sum_Y\Psi(Y)L_-(Y)
       =\frac{\kappa_{zab}}{c^\square_{zab}(\xi)}
                           \sum_X\Psi_{\rm new}(X)L_+(X).
\]
Here $L_-$ is the transpose followed by the lift through the old corner, and $L_+$ is the lift followed by the transpose through the new corner. We verify that the real scalar is independent of the finite datum, forms and twist. For fixed forms on the kept corners, let $\Lambda_x(Q)$ be the pairing of the two lifts through the new corner with finite datum $x$ and polynomial real vector $Q$. Write $P^0=P_1^0\otimes P_2^0$ for their prescribed joint harmonics. For $Q=Q_1\otimes Q_2$, harmonic projection expresses the two lifted functions as $R(\alpha_{Q_1})F$ and $R(\alpha_{Q_2})F'$, for compactly supported real convolution functions $\alpha_{Q_1},\alpha_{Q_2}$, where $R(e)F=F$ and $R(e)F'=F'$. Here $\pi$ is the prescribed real representation, $v$ is its unit lowest-type vector, and $e=d_\pi\overline{\psi_\pi}$. The compact convolution calculation gives
\begin{align*}
 \Lambda_x(Q)&=\langle R(\alpha_{Q_1})F,R(\alpha_{Q_2})F'\rangle\\
 &=\langle F,R(e*\alpha_{Q_1}^**\alpha_{Q_2}*e)F'\rangle\\
 &=\left\langle v,\pi(\alpha_{Q_1}^**\alpha_{Q_2})v\right\rangle
                                      \Lambda_x(P^0).
\end{align*}
The coefficient depends only on $Q$ and the fixed real type. Finite sums of products span the polynomial vectors. If $\mathcal J$ indexes all forms, finite data and twists, their image under $Q\mapsto(\Lambda_x(Q))_{\mathcal J}$ therefore lies in the line spanned by $(\Lambda_x(P^0))_{\mathcal J}$. The mixed-model slice estimates make these period functionals continuous in the Schwartz topology. Polynomial Fock density and closedness of this line in the product topology extend the same assertion to the real Schwartz vector supplied by the exchange theorem. This proves the claimed uniformity of $\kappa_{zab}$. It permits $\kappa_{zab}=0$ and never divides by that scalar.

Write
\[
 \mathcal L_{C\cup Q}(\beta,t_0)=
       \left(\prod_{w\in C\cup Q}Nw\right)^{t_0^2}
                         \prod_{a=1}^{t_0}|L^{C\cup Q}(a,\beta)|^2.
\]
The same theorem gives
\[
 |c^\square_{zab}(\xi)|^2
      =C_{zab}\mathcal L_{C\cup Q}
             ((\nu_{ab}\xi^{s_{zab}})^{-1},t_0),\qquad C_{zab}>0,
\]
where $C$ is the chosen set and $Q$ the twist set. Dividing by the trivial-twist identity gives a conductor exponent $t_0^2$. In the first array the indices of the turn are $(i,j)=(a,b)$; in the second they are $(i,j)=(b,a)$. In both cases this quotient is exactly
\[
 \left|c^\square_{zab}(\xi)/c^\square_{zab}(1)\right|^2
      =\operatorname{Nm}\mathfrak q(\xi)^{t_0^2}
                                  \rho^{\rm turn}_{ij}(\xi)^2.
\]

Off the diagonal, insert this square identity into the finite path sum. The other edge matrices are fixed during the replacement. Their theta lifts supply the form and functional on the two kept corners, and Lemma~\ref{int:lem:actual-turned-datum} supplies the new matching datum. Thus the backward period assertion follows with $c_{ij}=c^\square_{zab}$ and without a Fourier factor.

On the diagonal use the prescribed isometries
\begin{align*}
 Z[j,j]&=Y[j,j]\perp E_{(-1)^j},\\
 Z[j,j+1]&\simeq S_j=Y[j+1,j],\\
 Z[j+1,j+1]&=Y[j+1,j+1]\perp E_{(-1)^{j+1}}.
\end{align*}
These are fixed sign-preserving permutations of the standard bases. Their existence follows from the displayed ranks and negative indices; at $j=0$ the first is the literal inclusion with its added line. Use the same permutations on finite matrix rows and columns and on the real polynomial alphabets throughout.
In the first identity the finite point on the line is $u_\xi^j$, and in the last it is $u_\xi^{j+1}$. The rank parities give
\[
 a_{0,j}(\dim Z[j,j])=a_{0,j}(\dim Y[j,j]),\qquad
 a_{1,j}(\dim Z[j+1,j+1])
      =a_{1,j}(\dim Y[j+1,j+1])\upsilon.
\]
Consequently, cutting the old edge matrix into columns $(Y,v)$ and the new one into rows $(X,v')$ gives exact kernel factorizations
\begin{align*}
 \theta^{Z[j,j],S_j}[\delta_{(Y,v)},AB]
       ((h,u_\xi^j),g)
   &=\theta^{E_{(-1)^j},S_j}[\delta_v,B](u_\xi^j,g)
                          \theta^{Y[j,j],S_j}[\delta_Y,A](h,g),\\
 \theta^{S_j,Z[j+1,j+1]}[\delta_{(X,v')},AB]
       (g,(h,u_\xi^{j+1}))
   &=\theta^{S_j,E_{(-1)^{j+1}}}[\delta_{v'},B](g,u_\xi^{j+1})
                          \theta^{S_j,Y[j+1,j+1]}[\delta_X,A](g,h).
\end{align*}
The characters in these identities are the full edge characters already displayed. Point indicators factor as products of their block indicators, the real creation operators have disjoint alphabets, and the pair character factors by the two parity equalities. Hence the identities follow term by term from the direct-sum oscillator model.

Let $I_j^{\rm col}(z,P;\xi,y',\phi)$ be the period on $S_j$ with the old column-line kernel of polynomial $P$ inserted as a weight, the two other factors being the forms reaching $S_j$ through the old square and the unchanged second half of the path. Define $I_j^{\rm row}$ by the new row-line kernel and new square. Fubini, the line flip and the square identity give
\[
 I_j^{\rm col}(z,P;\xi,y',\phi)
   =c_{\rm line,j}(\xi)\frac{\kappa_{0jj}}{c^\square_{0jj}(\xi)}
                I_j^{\rm row}(z,\tau_jP;\xi,y',\phi).
\]
The finite sum on the right is exactly the unnormalized column Fourier sum in Lemma~\ref{int:lem:actual-turned-datum}. Absolute convergence here follows from rapid decay of the two forms of the fitted types; the line theta kernel is a moderate weight, so the same weighted slice majorant applies after insertion of any polynomial and any compact real translate.

We explain why these weighted periods determine the required unweighted path periods. The polynomial algebra on the old edge is spanned by products $A(X)B(z)$ in its two column alphabets. The first kernel factorization and Fubini write their periods as real convolutions of $I_j^{\rm col}(z,B)$. The harmonic projection on the remaining edge expresses every such convolution using its fixed highest vector. If all the column periods lie on one line in the space of functions of $(\xi,y',\phi)$, this is therefore true for every polynomial on the old edge. Density of polynomial Fock vectors and continuity of each weighted period extend it to every real translate of the actual edge vector. Conversely, if all new-path periods lie on $\C\Xi$, the second factorization with $AP$ and the same convolution argument put every $I_j^{\rm row}(z,P)$ on $\C\Xi$. The coefficients of these real convolutions depend on $z,P$ and the fixed real types only. Combining the two implications with the displayed equality proves backward transport at the diagonal with
\[
                 c_{jj}(\xi)=c^\square_{0jj}(\xi)/c_{\rm line,j}(\xi).
\]
No nonzero value of a harmonic projection scalar has been assumed. If its value is zero, the relevant period functional is zero and the same containment in a line still holds.

The diagonal reversal contributes the additional exponent $d_j$ to the squared ratio, since
\[
 \left|c_{\rm line,j}(1)/c_{\rm line,j}(\xi)\right|^2
     =\left(\frac{|R_\xi|}{|R_1|}\right)^{d_j}
     =\operatorname{Nm}\mathfrak q(\xi)^{d_j}.
\]
Thus $e_{ij}=t_0^2$ off the diagonal and $e_{jj}=t_0^2+r+(2j+1)t_0$. The first and last boundary paths of the $m\times m$ square are connected by successively adding one outer corner to the set of crossed cells. Above the diagonal the cell belongs to the first array, below it to the second array with reversed coordinates, and on the diagonal the simultaneous replacement just proved joins the two halves. Every pair $(i,j)$ is crossed once. Multiplying the nonzero $c_{ij}(\xi)$ gives $c(\xi)$, and
\[
 \sum_{0\le i,j<m}e_{ij}
   =m^2t_0^2+\sum_{j=0}^{m-1}(r+(2j+1)t_0)
   =m^2t_0^2+mr+m^2t_0.
\]
At every turn the coefficient count is multiplied by at most $q_\xi^{2n_m}$, because $d_j\le2n_m$; off the diagonal this is an upper bound for the unchanged count. Composition of the backward line containments divides by the product of the $c_{ij}$ and proves the remaining assertions.
\end{proof}

\subsubsection{The first column, its transpose and the restriction map}
\label{int:sec:first-path}

Write $\mathfrak a=(\pi_M)$ and $\mathfrak b=\mathfrak a^b$, where
$b$ is the positive integer used for the deep level.  Choosing the
conjugate half of the places gives the same principal unitary levels,
by Proposition~\ref{det-hyp:det-levels}.  For a twist $\xi$ of modulus
$Q$ put
\[
 \mathfrak m_0=\mathfrak a Q,\qquad
 \mathfrak m=\mathfrak b Q,\qquad
 R_0=\mathcal O_E/\mathfrak m_0,\quad
 R_b=\mathcal O_E/\mathfrak b,\quad
 R=\mathcal O_E/\mathfrak m.
\]
Here and below $Q$ is the product of the specified places, including
every retained place in the modulus convention.  It is prime to
$\mathfrak a\bar{\mathfrak a}$.  Denote the two first columns by
\[
 Y_i=Y_i^0,\qquad Z_i=\widetilde Y_0^i\quad(0\le i\le m),
 \qquad d_i=r+it_0,\quad \widetilde d_i=r+1+i(t_0-1).
\]
Thus $Z_0=Y_0\perp\langle1\rangle$.  At every node use the signed
parameter, full pair character and highest harmonic of
Propositions~\ref{c9:grid-matching} and
\ref{hyp:real-harmonic}.  We keep their scalars and their quotient
Haar measures.

Let $\mathcal F_i^\flat$ be the full space of forms on $Z_i$ at its
prescribed kernel and principal level $\mathfrak b$.  Its complex
conjugate space has the conjugate kernel.  The forward lifts in the
second column act on these conjugate spaces; their transposes act on
$\mathcal F_i^\flat$.  This distinction is necessary because a
transposed theta integral is a bilinear transpose before conjugation.
Set
\[
 N_i(\xi)=|\operatorname{GL}_{d_i}(R_0)|,\qquad
 \widetilde N_i=|\operatorname{GL}_{\widetilde d_i}(R_b)|.
\]
In either column both directions of the edge with smaller endpoint
$i$ are multiplied by its displayed group order.  This is exactly the
conversion from the integral maximal level of volume one to the
principal source level of volume one.
Inside a quotient integral we use the scalar automorphic realization
of $\Theta_\xi$, before the fixed algebraic value identification at
the definite endpoint.  Thus these formulas use the same weighted
theta maps as the class-metric formulas.

\begin{lemma}[Levels and the exact transpose]
\label{int:lem:first-path-levels}
Every weighted transposed edge has principal level $\mathfrak m_0$
at its target in the $Y$ column, and principal level $\mathfrak b$
at its target in the $Z$ column.  Every nonempty weighted forward
chain has the corresponding principal level at its final node.
If $A_{z,i}$ and $T_{z,i}$ are the weighted forward and transposed
edges in column $z$, then
\[
 \int_{[U(V_{z,i+1})]} F\, A_{z,i}y
   =\int_{[U(V_{z,i})]} (T_{z,i}F)y,
 \qquad V_{0,i}=Y_i,\quad V_{1,i}=Z_i.
\]
The same identity holds for the composites, with no further scalar.
In particular $\Theta^\flat=T_{1,0}\cdots T_{1,m-1}$ is a map
$\mathcal F_m^\flat\to\mathcal F_0^\flat$ independent of $\xi$.
\end{lemma}
\begin{proof}
The finite datum of an edge is the indicator of the standard inclusion
matrix modulo the column modulus, with the vacuum at the other
places.  If $u,u'$ are integral and reduce to one modulo that
modulus, the transformation $X\mapsto u'^{-1}Xu$ fixes this datum.
The full determinant characters are trivial on these principal
units: their tame parts factor through the residue ring and the
splitting character is unramified.  Their finite absolute-value
factors are one on integral units.  Thus the full pair action, not
only its change-of-variable part, fixes the datum under $(u,1)$ and
$(1,u')$.  Changing variables in the theta integral gives the two
level assertions.  For a chain, apply this argument to its last
edge.  All characters in the $Z$ column are untwisted, and its
modulus is $\mathfrak b$, so the maps in that column are independent
of $Q$ and $\xi$.

For the transpose, write the two integrals as the double integral of
$F(h)\theta(g,h)y(g)$.  The fitted-pair cusp and weighted
Schwartz estimates in Proposition~\ref{hyp:real-harmonic} and
Lemma~\ref{ss:absolute-transpose} give absolute integrability.
Fubini therefore interchanges the integrations.  The same positive
integer $N_i(\xi)$, or $\widetilde N_i$, multiplies both directions,
so it does not change the identity.  Induction on the number of
edges proves the composite formula.  The conjugate kernels of the
two paired forms are those in the stated bilinear identity; no
identification with an adjoint between the wrong real types is used.
\end{proof}

\begin{lemma}[Injectivity on the full deep-level base]
\label{int:lem:first-path-injective}
The weighted forward chain in the $Z$ column is injective on
$\overline{\mathcal F_0^\flat}$.  The corresponding weighted chain
in the $Y$ column is injective on the full principal-level space $P$.
\end{lemma}
\begin{proof}
We prove the assertion for both signed triangles.  Put $z=0$ for
the $Y$ triangle and $z=1$ for the $Z$ triangle.  Their base rank and
block length are
\[
 R_z=r+z,\qquad t_z=t_0-z,
\]
so their first target rank is $R_z+t_z=6r$.  In particular
$6r>2R_z$ and, for the standing sufficiently large $x$, $r\ge4$.
The base space $V_z$ is $P$ for $z=0$ and
$\overline{\mathcal F_0^\flat}$ for $z=1$.  It consists of all
forms of the indicated type and level.  Its forms are cuspidal and
the space is finite dimensional by the argument in
Proposition~\ref{det-hyp:det-levels}; that argument applies unchanged
to the conjugate parameter and to its successive opposite-space
copies.  Write $j_i$ for the isometric identification with the
empty-interval node of row $i$.

\par\medskip\noindent\emph{The first arrow of every row.}\quad
Its datum is the inclusion cell modulo $\mathfrak m_0$ if $z=0$
and modulo $\mathfrak b$ if $z=1$.  Let $\mathfrak c$ denote this
modulus, $C$ its support, and
\[
 H=|\mathcal O_E/\mathfrak c|^{6rR_z},\qquad
 N_0=|\operatorname{GL}_{R_z}(\mathcal O_E/\mathfrak c)|.
\]
The datum is sharp at the entire indicated depth.  Indeed, if both
$X$ and $Xg$ reduce to the inclusion modulo a prime power dividing
$\mathfrak c$, their top $R_z\times R_z$ blocks are invertible
integral matrices congruent to one.  Hence $g$ and $g^{-1}$ are
integral and $g\equiv1$ modulo that prime power.  Conversely these
principal units fix the inclusion cell and its determinant
character.  Its mass is the reciprocal of the number of residue
matrices, namely $H^{-1}$, and the source principal-level volume is
$N_0^{-1}$.  This proves the exact sharp factor $(HN_0)^{-1}$.

Apply the convergent doubling calculation of
Theorem~\ref{astra:c3:global-norm}, with its arbitrary-signature
first-triangle argument preceding
\eqref{eq:triangle-actual-first}.  The small-rank parameter in
that argument is now $R_z$ and the target rank is $6r$.
If $w$ is the target Witt index, then
$6r-w\ge3r>R_z$, so the same convergent Siegel--Weil range applies.
The full-column-rank support, graph-orbit elimination and real
integrability use only this range, not definiteness of the target.
The real source contraction is positive for these actual signed
harmonics by Proposition~\ref{hyp:real-harmonic}.  We obtain,
for the unweighted first arrow $a_{i,0}$,
\[
 \langle a_{i,0}j_ix,a_{i,0}j_iy\rangle
  =\frac{c_i}{HN_0}\langle x,\mathcal R_i y\rangle,
 \qquad c_i>0.
\]
The constant includes the original target quotient volume and real
formal-degree factors.  The operator $\mathcal R_i$ is the
spherical vacuum convolution off $C$, with the original full
unitary source character.  We next check its invertibility on the
full base, so this step does not require a good finite type.

At a finite place outside $C$, put $q=|k_v|$.  The lattice count in
Proposition~\ref{o55:prop:spherical-local}, with source rank
$R_z$ and target rank $6r$, gives
\[
 \|\mathcal R_{i,v}-1\|\le\varepsilon_v,
 \quad
 \varepsilon_v=\begin{cases}
 (1-q^{-(3r-R_z+1)})^{-2R_z}-1,&v\text{ split},\\
 (1-q^{-2(3r-2R_z+1)})^{-R_z}-1,&v\text{ inert}.
 \end{cases}
\]
There are no ramified finite places of $E/F$, by
Lemma~\ref{lem:unramified-splitting}.  For completeness the
count underlying this estimate is as follows.  The number of
sublattices of a rank-$R_z$ integral lattice of index $q^a$ is at
most $\binom{a+R_z-1}{R_z-1}q^{(R_z-1)a}$, by triangular normal
forms.  At a split place apply this to the intersection with the
standard lattice and then to the over-lattice, giving the generating
series $(1-X)^{-2R_z}$.  At an inert place the residue field has
order $q^2$; self-duality puts every possible over-lattice inside
the dual of the intersection.  Its possible complements are at
most $(q^2)^{R_za}$, giving $(1-X)^{-R_z}$ with the second exponent.
Multiply these counts by the vacuum coefficient
$[L:L\cap gL]^{-3r}$.  The unitary determinant character has modulus
one and is trivial on the maximal compact subgroup, so the same
estimate holds for the full coefficient.

For $R_z\le r+1$ and $r\ge4$, these expressions satisfy
\[
 0\le\varepsilon_v\le4(r+1)q^{-(2r-2)}\le\tfrac12,
 \qquad \sum_v\varepsilon_v<\infty.
\]
For example, apply $(1-u)^{-N}-1\le2Nu$ when
$Nu\le1/4$: here the worst inert case has
$N=r+1$, $u\le2^{-(2r-2)}$, and the split case is smaller.
The elementary inequality follows from
$-\log(1-u)\le u/(1-u)$ and the power series for the exponential
on this interval.  The last sum converges because at most $f$
places lie above a rational prime and $2r-2\ge6$.
Each $\mathcal R_{i,v}$ is self-adjoint and has spectrum in
$[1-\varepsilon_v,1+\varepsilon_v]$.  These operators commute,
preserve the finite-dimensional base level, and their product
converges in operator norm.  Its least eigenvalue is at least
$\prod_v(1-\varepsilon_v)>0$.  Thus $\mathcal R_i$ is invertible
on the entire $V_z$.  The displayed norm identity proves
injectivity of $a_{i,0}j_i$.

\par\medskip\noindent\emph{Return to the base.}\quad
Choose the first descent $d_{i,0}$ as the actual transposed left
edge, with the opposite-space character and the conjugated finite
datum fixed by the first-edge adjunction.  The signed reversal and
harmonic projection in Proposition~\ref{hyp:real-harmonic}
give, for every source-type test $x$,
\[
 \langle d_{i,0}a_{i,0}j_iy,j_{i+1}x\rangle
    =\langle a_{i,0}j_iy,a_{i,0}j_ix\rangle.
\]
Since the sharp convolution preserves the base level, the norm
identity identifies this descent with
\[
 d_{i,0}a_{i,0}j_i y
   =j_{i+1}\frac{c_i}{HN_0}\mathcal R_i y.
\]
The identity is tested against the full real-type space; its
nondegenerate Petersson pairing gives equality of forms.  One can
also see preservation of the base level directly: an integral
$u$ on the source has an integral lift reducing to
$\operatorname{diag}(u,1)$ on the first target.  The pair fixes the
inclusion cell up to a unitary determinant scalar.  This scalar
cancels in the Gram form, so the first ascent--descent composite
commutes with every source level element.  The composite is
therefore a map of $V_z$ into its next signed copy and is injective.

\par\medskip\noindent\emph{Passage through the triangle.}\quad
Extend the first descent datum by the complementary-row operation
of Proposition~\ref{hyp:chain-identity}.  At depth
$\mathfrak c$ this operation uses the full finite ring and its
unnormalized sums.  The comparison is the tame-character exchange
at this modulus; it does not assert that a tame character is
primitive modulo a higher prime power.  Put
$w_n=|\operatorname{GL}_{R_z+nt_z}(\mathcal O_E/\mathfrak c)|$.
The raw square identity, before dividing by any real harmonic
scalar, is
\[
 w_n a_{i+1,n}d_{i,n}
   =s_{i,n}w_{n+2}d_{i,n+1}a_{i,n+1}.
\]
Its nonzero exchange denominator and finite modulus factors are
those retained in the matched-partner exchange.  We do not need
to assume $s_{i,n}\ne0$.  For
$X_{i,n}=w_{n-1}a_{i,n-1}\cdots w_0a_{i,0}$, successive
substitution gives
\[
 X_{i+1,n}d_{i,0}a_{i,0}
  =\frac{w_{n+1}}{w_1w_0}
     \left(\prod_{h=0}^{n-1}s_{i,h}\right)d_{i,n}X_{i,n+1}.
\]
Induct on $n$, uniformly over $i+n\le m$.  The length-zero chain
on the base is the isometry $j_i$.  If
$X_{i,n+1}j_i y=0$, the last identity shows that the length-$n$
chain of row $i+1$ kills $d_{i,0}a_{i,0}j_i y$, which is in its
base copy.  Induction makes this composite zero, and first-edge
injectivity gives $y=0$.  This proves every row's injectivity,
including the two first columns claimed.  If the base is nonzero,
the same argument also shows that every square scalar used here
is nonzero; this conclusion was not needed as an extra premise.
\end{proof}

\begin{proposition}[Onto descent and a single restriction map]
\label{int:prop:first-path-restriction}
The map $\Theta^\flat:\mathcal F_m^\flat\to
\mathcal F_0^\flat$ is onto.  For the fixed real point $\omega$ of
Theorem~\ref{det-thm:919}, the map
\[
 r=R(e_\lambda)A_JR_\omega\Theta^\flat,
 \qquad J=K_{H_0}(M),
\]
has range $P$, and for every allowed twist $\xi$, every
$\phi\in\mathcal F_m^\flat$ and every source-type form $y$ at
principal level $\mathfrak m_0$,
\[
 \langle y,r\phi\rangle
  =\int_{[U(Y_0)]}\overline{y(h)}
       (\Theta^\flat\phi)((h\oplus1)\omega)\,dh.
\]
The same $\omega$ and the same linear map $r$ work for all twists.
\end{proposition}
\begin{proof}
The initial and terminal level spaces are finite dimensional.
Let $z\in\mathcal F_0^\flat$ be orthogonal to the range of
$\Theta^\flat$, put $y=\bar z$, and let $U$ be its weighted
forward chain.  Lemma~\ref{int:lem:first-path-levels} gives
$\bar U\in\mathcal F_m^\flat$, and its exact transpose gives
\[
 \|U\|^2
  =\int_{[U(Z_0)]}\bar z\,\Theta^\flat(\bar U)
  =\langle z,\Theta^\flat(\bar U)\rangle=0.
\]
Lemma~\ref{int:lem:first-path-injective} implies $y=0$ and hence
$z=0$.  The range has zero orthogonal complement, proving it is
all of $\mathcal F_0^\flat$.

For $u=R_\omega\Theta^\flat\phi$, boundedness, continuity and
automorphy follow from those of the form being restricted and the
rational block embedding.  At the finite places above $M$, $u$
is fixed by the principal level $\mathfrak b$; outside them it is
fixed by the full integral level.  To verify the former assertion
in the chosen frames, if $k\equiv1\pmod{\mathfrak b}$ on $Y_0$,
then $\operatorname{diag}(k,1)\equiv1\pmod{\mathfrak b}$ on
$Z_0$; all entries outside the first block equal those of the
identity.  The finite block translation commutes with the real
translate $\omega$.

Both $A_J$ and $R(e_\lambda)$ are self-adjoint projections in
$L^2([U(Y_0)])$; the two commute because they act at disjoint
sets of places.  Since $e_\lambda\in L^1$, their composite on
$u$ is bounded, continuous, automorphic, fixed by $J$ and of
type $e_\lambda$.  It therefore belongs to $P$.
Factor $J=J_MJ^M$, where $J_M$ is supported above $M$ and $J^M$
away from $M$.  The test $y$ is fixed by $J_M$, whereas $u$ is
fixed by $J^M$.  Consequently
\[
 \langle y,A_Ju\rangle
 =\langle y,A_{J_M}A_{J^M}u\rangle
 =\langle A_{J_M}y,u\rangle
 =\langle y,u\rangle.
\]
Moving the real projection to $y$ proves the asserted pairing.
This verifies the statement even when $y$ has additional level
at $Q$; no average at $Q$ has been moved onto $y$.

Finally suppose $y\in P$ is orthogonal to the range of $r$.
The pairing formula and the surjectivity of $\Theta^\flat$
make it orthogonal to the restrictions of every form in
$\mathcal F_0^\flat$.  Proposition~\ref{det-hyp:det-levels}
puts every test series of Theorem~\ref{det-thm:919} in this
full space.  Its deep-level threshold holds for the prescribed
$b$, as checked immediately after that theorem.  Thus $y=0$.
Finite dimensionality now gives $r(\mathcal F_m^\flat)=P$.
\end{proof}

\subsubsection{The actual finite first-path datum}

For a first-column edge $e=(V_{z,i},V_{z,i+1})$, let
$\mathcal A_e=M_{n_{z,i+1}\times n_{z,i}}(R)$, where
$n_{0,i}=d_i$ and $n_{1,i}=\widetilde d_i$.  Let $J_e$ be the
standard inclusion matrix and put
\[
 p_e(S_e)=\begin{cases}
 \mathbf1_{S_e\bmod\mathfrak m_0=J_e},&z=0,\\
 \mathbf1_{S_e\bmod\mathfrak b=J_e},&z=1,
 \end{cases}
 \qquad \Psi^1(S)=\prod_e p_e(S_e).
\]
The matrices on the two columns are independent.  Denote by
$\mathcal J_\omega(S;y',\phi)$ the bilinear diagonal period of
the two unweighted single-matrix transposed chains, with
$y'$ the conjugate-type form on $Y_m$.  Thus the period is taken
on $Y_0$, after embedding it in $Z_0$ and translating by
$\omega$.

\begin{proposition}[Finite averaging and its fixed scalar]
\label{int:prop:first-path-datum}
There are actual first-path data $\Psi_\xi$ whose values are sums
of at most $\mathcal N_\xi^{2m}$ roots of unity, where
$\mathcal N_\xi$ bounds the number of matrices on an edge of
the grid.  They have the required node equivariance and vanish
unless every twisted edge matrix has a left inverse.  With the
unnormalized path period
\[
 I_{\Gamma_0}(\Psi_\xi;y',\phi)
    =\sum_S\Psi_\xi(S)\mathcal J_\omega(S;y',\phi),
\]
the exact identity is
\[
 \int_{[U(Y_m)]}y'(h)\Theta_\xi(r\phi)(h)\,dh
   =\alpha\,I_{\Gamma_0}(\Psi_\xi;y',\phi),
 \qquad
 \alpha=\left(\frac{|\mathcal O_E/\mathfrak a|}
 {|\mathcal O_E/\mathfrak b|}\right)^{\sum_{i=0}^{m-1}d_i^2}>0.
\]
In particular $\alpha$ is independent of the twist.
\end{proposition}
\begin{proof}
The node level modulo $\mathfrak m$ is trivial on $Y_i$ and is
the kernel of reduction to $\operatorname{GL}_{\widetilde d_i}(R_b)$
on $Z_i$.  Denote these levels by $L_{0,i}$ and $L_{1,i}$.
Form the finite product of coset spaces
\[
 \mathcal X_\xi=
 \prod_{z=0}^1\prod_{i=0}^{m-1}
       \operatorname{GL}_{n_{z,i}}(R)/L_{z,i}.
\]
For $x\in\mathcal X_\xi$, choose representatives at all these
nodes and set the representatives at the two endpoints $i=m$
equal to one.  Replace the representative at $Z_0$ by the block
sum of that at $Y_0$ with one.  Call the resulting family $d(x)$.
Thus the $Z_0$ coset in $x$ does not act, but is still counted.
This repeated multiplicity is part of the native normalization.

If $e$ runs from $p$ to $q$, let $\chi_e$ be its full residue
character, with the orientation of the transposed edge, and set
\begin{gather*}
 (d\cdot S)_e=d_q^{-1}S_ed_p,\qquad
 \chi_\Gamma(d)=\prod_e\chi_e(\det d_q/\det d_p),\\
 \Psi_\xi(S)=\sum_{x\in\mathcal X_\xi}
      \chi_\Gamma(d(x))\Psi^1(d(x)\cdot S).
\end{gather*}
These are finite sums, with no division by a group order.
Their independence of the chosen coset representatives follows
from the following direct level calculation.  At a $Y$ node the
residue level is the identity.  At a $Z$ node a level element
reduces to one modulo $\mathfrak b$.  It therefore fixes the
inclusion indicators adjacent to the node, and each adjacent
character is untwisted and factors through $\mathfrak b$, so
its character value is one.  Thus a family in the node levels
fixes $\Psi^1$ with its character multiplier.

An admissible family $g$ has its endpoint components in those
levels and satisfies $g_{Z_0}=\operatorname{diag}(g_{Y_0},1)$.
Left multiplication by its components permutes the cosets in
$\mathcal X_\xi$.  If $\sigma_gx$ is the resulting coset tuple,
then $d(\sigma_gx)^{-1}g\,d(x)$ is in the node levels at every
first-column node.  At $Z_0$ this assertion follows from the
corresponding assertion at $Y_0$ and the block condition; at
the endpoints it is the endpoint assumption.  The preceding
level calculation and reindexing the finite sum give
\[
 \chi_\Gamma(g)\Psi_\xi(g\cdot S)=\Psi_\xi(S).
\]
This is precisely the required path-data equivariance.

If $\Psi_\xi(S)\ne0$, some summand has $\Psi^1(d(x)\cdot S)\ne0$.
On a twisted edge its matrix $T$ reduces to the inclusion modulo
$\mathfrak m_0$.  The kernel of $R\to R_0$ is nilpotent, since
$\mathfrak m$ and $\mathfrak m_0$ have the same prime divisors.
Hence $J_e^{\mathsf T}T$, which reduces to one, is invertible in
$R$.  The matrix
$(J_e^{\mathsf T}T)^{-1}J_e^{\mathsf T}$ is a left inverse for
$T$.  Multiplication by the two invertible endpoint matrices
gives a left inverse for $S_e$ itself.  Each value of $\Psi^1$
is zero or one and each nonzero multiplier is a root of unity.
For each of the nodes being averaged, its next node has at
least the same rank, and therefore
\[
 |\operatorname{GL}_{n_{z,i}}(R)/L_{z,i}|
 \le |\operatorname{GL}_{n_{z,i}}(R)|
 \le |R|^{n_{z,i}^2}
 \le |R|^{n_{z,i}n_{z,i+1}}
 \le\mathcal N_\xi.
\]
There are $2m$
factors in $\mathcal X_\xi$, proving the coefficient bound.

We next compute its period.  The covariance of a single
transposed edge follows by changing variables in the Weil
action.  Move the integral lift of $d_p$ across that edge and
then across the next one.  The endpoint translates are one;
all internal translates cancel.  At the two corners the
remaining translates are $(u,\operatorname{diag}(u,1))$ and
are removed by $h\mapsto hu$ in the diagonal period.  This
gives the exact identity
\[
 \mathcal J_\omega(d(x)\cdot S;y',\phi)
  =\chi_\Gamma(d(x))\mathcal J_\omega(S;y',\phi).
\]
It contains no scalar from the real translate, since the latter
commutes with every finite element.  Reindex $S$ by $d(x)\cdot S$
in each summand to obtain
\[
 \sum_S\Psi_\xi(S)\mathcal J_\omega(S;y',\phi)
  =|\mathcal X_\xi|
       \sum_S\Psi^1(S)\mathcal J_\omega(S;y',\phi).
\]

Expanding each inclusion indicator in the basis of single
matrix indicators and using the linearity of each theta lift
gives a factor $N_i(\xi)$ or $\widetilde N_i$ from each edge.
The bilinear transpose of Lemma~\ref{int:lem:first-path-levels},
followed by Proposition~\ref{int:prop:first-path-restriction},
therefore identifies the left side in the proposition with
\[
 \left(\prod_{i=0}^{m-1}N_i(\xi)\widetilde N_i\right)
   \sum_S\Psi^1(S)\mathcal J_\omega(S;y',\phi).
\]
The source test appearing after transposition has principal
level $\mathfrak m_0$, by Lemma~\ref{int:lem:first-path-levels},
so this is within the exact scope of the restriction identity.

The reduction to $R_b$ is onto on general linear groups, by
the Chinese remainder theorem and invertible matrix lifting.
Consequently
\[
 |\mathcal X_\xi|=
   \prod_{i=0}^{m-1}|\operatorname{GL}_{d_i}(R)|\,
                         \widetilde N_i.
\]
In particular the unused $Z_0$ coset supplies the factor
$\widetilde N_0$, which cancels the corresponding weight in
the transposed auxiliary chain.  Lastly $R\to R_0$ is onto
with nilpotent kernel.  A matrix over $R$ is invertible exactly
when its reduction is invertible; every matrix over $R_0$
has $(|R|/|R_0|)^{d_i^2}$ lifts.  Thus
\[
 \frac{N_i(\xi)}{|\operatorname{GL}_{d_i}(R)|}
  =\left(\frac{|R_0|}{|R|}\right)^{d_i^2}
  =\left(\frac{|\mathcal O_E/\mathfrak a|}
               {|\mathcal O_E/\mathfrak b|}\right)^{d_i^2}.
\]
The factor $|\mathcal O_E/Q|$ cancels exactly.  Taking the
product proves the asserted positive, twist-independent
$\alpha$.
\end{proof}

\subsubsection{The finite good action on the actual final level}

\begin{lemma}[Integral translations and the good projector]
\label{int:lem:first-path-good-action}
Let $H=\prod_{w\mid\mathfrak a}\operatorname{GL}_r(k_w)$
be the finite translate group.  For every $s\in H$ and every
allowed twist $\xi$, there is an integral finite unitary element
$k_\xi(s)$ on $Y_m$ such that
\[
 \Theta_\xi(R(s)y)=R(k_\xi(s))\Theta_\xi y.
\]
Its reduction at $w\mid\mathfrak a$ is
$\operatorname{diag}(s_w,I_{mt_0})$, and at every place of $Q$
it is one.  These elements define an action of $H$ on the final
level and character space, preserve its integral Weyl lattices
at every finite embedding, and preserve its class metric.
For the good central idempotent $e_0$,
\[
 \Theta_\xi(|H|e_0R(s)y)(g)
   =\sum_{t\in H}|H|e_0(t)\,
          (\Theta_\xi y)(gk_\xi(ts)).
\]
In particular this operation preserves simultaneous integrality
and costs at most $|H|^4$ in squared conjugate class norms.
\end{lemma}
\begin{proof}
At a chosen split place, lift $s_w$ to an integral invertible
$r\times r$ matrix and form its block sum with the identity.
Use its inverse transpose at the conjugate place and use the
identity elsewhere.  This constructs an integral unitary
finite point with the stated reductions.  The places of $Q$
are disjoint from the chosen places, so the same construction
is available for every twist.  At each intermediate node use
the same first block and an identity on all added blocks.

The inclusion matrix of each edge is fixed by the simultaneous
source and target block transformations.  In the full pair
character the first-block determinant cancels between source
and target; the splitting-character factors are trivial on
integral units.  Equivalently, the general block-triangular
transformation formula leaves only the tame characters of
the added diagonal blocks, and every such block here is the
identity.  At the twist places both transformations are the
identity.  The one-edge covariance therefore has scalar
exactly one.  Induction through the $m$ edges proves the
displayed chain equivariance, including the fixed real
normalization and all level weights.

The final level is principal at the chosen places and is
block upper triangular, with blocks $(r,t_0,\ldots,t_0)$, at
the twist places.  Conjugation by $k_\xi(s)$ preserves it:
principal congruence subgroups are normal in the integral
group at the chosen places, while at $Q$ the reduction of
$k_\xi(s)$ is one.  The final character is a product of tame
characters of the added diagonal-block determinants, so it
is preserved as well.  Different integral lifts of the same
$s$ differ by an element in the kernel of all these residue
maps, on which that character is one.  The same holds for
$k_\xi(s_1)k_\xi(s_2)k_\xi(s_1s_2)^{-1}$.  Thus right
translation defines an actual group action of $H$ on the
final level space, not merely a set of unrelated translates.

For any finite embedding $\iota$, the value gauge of a
translated algebraic form satisfies
\[
 R(A_\iota(g^{-1}))\,\iota(\phi(gk))
   =R(A_\iota(k))\,
        R(A_\iota((gk)^{-1}))\,\iota(\phi(gk)).
\]
Both $k$ and $k^{-1}$ preserve the integral finite frames.
Their polynomial Weyl actions are therefore integral; every
determinant twist, including a negative one, is an integral
unit.  The two translations preserve the integral value
lattice in both directions.  This applies independently at
$\iota$ and $\bar\iota$.  The translation permutes the final classes and their stabilizers. Changing the rational class representative also applies a rational CM Weyl matrix and a unit character scalar. The CM Gram calculation preceding Lemma~\ref{lem:comparison-projection} applies here: every conjugate of the rational unitary matrix remains unitary, its polynomial Weyl action preserves the rational Gram matrix, and the determinant and level-character factors have modulus one. Therefore the translation is an isometry for each conjugate class metric.

Expand the group-algebra action.  If $\mathcal X_0$ is the
set of irreducible characters retained by $e_0$, its coefficients
satisfy
\[
 |H|e_0(t)=\sum_{\chi\in\mathcal X_0}
                 \chi(1)\chi(t^{-1}).
\]
They are algebraic integers and, for every complex embedding,
have absolute value at most
$\sum_{\chi\in\mathcal X_0}\chi(1)^2\le|H|$.
Applying the chain equivariance term by term gives the stated
formula.  Integrality follows from the nonarchimedean triangle
inequality, including at primes dividing $|H|$.  At a complex
embedding it is a sum of $|H|$ isometric translates with
coefficients of modulus at most $|H|$, so its operator norm
is at most $|H|^2$ and its squared norm cost is at most $|H|^4$.
\end{proof}

The terminal auxiliary level is principal of depth $b$ at
both chosen residue characteristics and full integral elsewhere.
Its rank is $r+1+m(t_0-1)$; the target of the lower chain has
rank $r+mt_0$.  Hence Lemma~\ref{lem:free-level} applies to
these actual outer levels.  The weight and dual-Weyl computations
for the outer nodes give the value lattices used in
Proposition~\ref{prop:completion-short-forms}; the preceding
proofs supply the first-column injectivity, onto restriction,
exact first-path normalization and finite action needed in its
transport to the final level.

\begin{proposition}[Integral last-path comparison]\label{hyp:completion-last-path}
For the actual path data of Proposition~\ref{hyp:completion-path-data}, the signed period identity \eqref{eq:completion-reading} holds with one scalar $\beta'$ and the actual dual pairing. There is a positive integer $h_\vee$ with $h_\vee P_{\rm dual}^{-1}$ integral, and a positive integer $N_{\rm clear}$ independent of the twist, such that the last-path kernel and middle branching denominators are cleared by $N_{\rm clear}$ away from $\operatorname{Nm}\mathfrak q(\xi)$. At the trivial twist the point evaluation bound of the last path is
\[
 |\sigma\Xi_1(\Psi_1;\delta_g(v),\phi)|
 \le e^{x^{200}b^2}\|\sigma v\|_{\vee}\,B_\phi^{1/2},
 \qquad B_\phi=\max_c\|\phi(g_c)\|_\sigma^2,
\]
with $\log N_{\rm clear}$ and $\log h_\vee$ at most $x^{99}b^2$. The norm $\|\cdot\|_\vee$ is dual to the value norm in the rational pairing of \eqref{eq:completion-reading}, including its scale; if the scale is incorporated into $h_\vee$, use that same $h_\vee$ in the bound. The class count and norm on the final target and its good projection are the ones used in Section~\ref{sec:twisted-lattices}.
\end{proposition}
\begin{proof}

Use the signed square comparisons of Proposition~\ref{hyp:completion-path-data}. We compute the definite integral and quantitative assertions at their last path. Put
\[
 R=2n_m,\qquad B=br^4,\qquad N_b=M^b,
 \qquad \mathfrak m_\xi=(\pi_M^b)\mathfrak q(\xi),\qquad
 q_\xi=\operatorname{Nm}\mathfrak q(\xi).
\]
The moduli are used with the chosen split factors, so $q_\xi N_b\in\mathfrak m_\xi$. The two arms of the last path have $m$ edges each. Their nodes have ranks at most $R$ and are positive definite. The level is the principal level of $\mathfrak m_\xi$ at the outer $Y_m$ node and the principal level of $(\pi_M^b)$ at the other nodes. All are contained in the chosen levels at both $p_0$ and $p_1$, and Lemma~\ref{lem:free-level} gives trivial rational stabilizers.

\paragraph{The actual weights and the middle pairing.}
Along either arm write $\kappa_z$ for the common column multiplicities and $e_{z,j}$ for the determinant exponent at node $j$. They can be read directly from the doubled parameters. In decreasing order, adjacent entries of a doubled parameter differ by twice a nonnegative column multiplicity plus two; its last entry determines the determinant exponent. Above the initial rank of the arm, the nonzero columns have precisely the successive node heights; their multiplicity is $\Delta-t_0-z$, where $z=0,1$ specifies the arm. There are no columns strictly between successive node ranks. The endpoint characters therefore satisfy the lift-weight identities
\[
 e_{z,j}=w_{z,j}^{\rm upper}+\kappa_z(n_{z,j}),\qquad
 e_{z,j+1}=w_{z,j}^{\rm lower}.
\]
This constructs one diagram family for each arm, rather than choosing unrelated diagrams at its nodes. The absolute values of its doubled parameter entries are at most $\lceil20b\rceil$. Reading the last entry and summing row lengths gives
\[
 |e_{z,j,\tau}|\le\lceil20b\rceil,\qquad
 \sum_{\tau}\sum_{h<n_{z,j}}h\kappa_z(\tau,h)
 \le fR\lceil20b\rceil\le B.
\]
For the last inequality, the standing parameters give $f=O_d(x^{11}\log x)$, $R=O(x^{11/2})$ and $r\ge x^5$; hence $21fR\le r^4$ for sufficiently large $x$. The count $B$ is a total over all embeddings.

At the common end the ranks are $n$ and $n+1$. Let $\lambda_0$ be the highest weight of parameter dual to the smaller endpoint. The interlacing of the grid parameters is equivalent to
\[
 e_\tau+\lambda_{\tau,i+1}
 \le e_{0,\tau}+\lambda_{0,\tau,i}
 \le e_\tau+\lambda_{\tau,i}\qquad(1\le i\le n).
\]
The quantities between consecutive bounds specify a horizontal strip: if a column of height $h$ loses its bottom box, count it in $\gamma_\tau(h)$, and put the other columns in $\kappa_{1,\tau}(h)$. Then
\[
 \gamma+\kappa_1=\kappa,\quad
 \kappa_0(\tau,h)=\kappa_1(\tau,h)+\gamma(\tau,h+1),\quad
 e_{0,\tau}=e_\tau+\kappa_1(\tau,n).
\]
The integral branching map of Theorem~\ref{thm:integral-branching} for this horizontal strip, followed by the integral dual pairing, is an integer matrix $B_{\rm mid}$. The scalar on the added line is
\[
 L_\tau=e_\tau+\sum_{h\ge1}\gamma_\tau(h),\qquad
 |L_\tau|\le B+\lceil20b\rceil.
\]
Thus for block matrices its pairing satisfies
\begin{equation}\label{int:eq:last-middle-equivariance}
 (R_-(g)v_-)^{\mathsf T}B_{\rm mid}
       R_+(\operatorname{diag}(g,u))v_+
 =\left(\prod_\tau\tau(u)^{L_\tau}\right)
                         v_-^{\mathsf T}B_{\rm mid}v_+.
\end{equation}
The branching estimate and the isometry of the dual pairing give
\begin{equation}\label{int:eq:last-middle-size}
 |v_-^{\mathsf T}B_{\rm mid}v_+|
 \le (B^B)^3\|v_-\|\|v_+\|.
\end{equation}
The same statement holds after any complex embedding: the matrix is integral and the Gram matrices are rational. Integration over the compact real group gives a scalar multiple of this branching pairing. Multiplicity one for the horizontal strip shows that this scalar depends only on the fixed real translate and the two weights. It does not depend on the twist or on the finite points. The finite measure is the class measure with the specified level given volume one; its conversion to the ambient measure contributes exactly the reciprocal level index.

\paragraph{The edge denominator.}
An edge of ranks $n,n'$ uses the Schur derivative at scale $j_*$ of the normalized finite vacuum indicator of its residue matrix $S$. Expanding that indicator by finite character orthogonality expresses it as a sum of translated normalized vacua. Multiplication by
\[
                         N_b^{2fnn'}
\]
puts it in the standard-data module $S_{N_b}$ of Section~\ref{sec:native-standard-gauge} away from $q_\xi$. To verify the denominator, the Fourier coefficient is the reciprocal order of the finite additive matrix group; the part of that order supported away from $q_\xi$ divides $\operatorname{Nm}_{E/\Q}(N_b)^{nn'}=N_b^{2fnn'}$. All phases are roots of unity. Every translation is killed by $\mathfrak m_\xi$, and $q_\xi N_b\in\mathfrak m_\xi$ makes $N_b$ times that translation integral above any prime not dividing $q_\xi$. This verifies both requirements of $S_{N_b}$, including its actual algebraic vacuum normalization.

For a diagram of $q$ boxes the integral derivative comparison of Theorem~\ref{hyp:cm-product} contributes $(N_bd)^q$, since the derivative scale here is $1\cdot j_*$. Lemma~\ref{nat:lem:diagonal-transport}, with diagonal matrix one, transports this entry estimate to every pair of finite points. Consequently the single integer
\begin{equation}\label{int:eq:last-edge-denominator}
 d_{\rm edge}=N_b^{2fR^2}(N_bd)^B
\end{equation}
clears every edge on either arm, uniformly in the twist and in the matrix $S$. This argument uses the entire Schur matrix and its determinant weights; no dimension factor is introduced.

\paragraph{The middle flip.}
Let $t_\xi$ be a finite idele generating $\mathfrak m_\xi$ and let $\alpha$ be the fixed CM idele for which $q_1\alpha$ and $\alpha^{-1}$ are integral. The middle point on the larger group is
\[
 \operatorname{diag}(g,u_\xi^m),\qquad
 u_\xi=\frac{\overline{t_\xi\alpha}}{t_\xi\alpha}.
\]
The adele $q_\xi N_bq_1u_\xi$ is integral, since it is the product of the three integral adeles
\[
 (q_\xi N_b)t_\xi^{-1},\qquad
 \overline{t_\xi(q_1\alpha)},\qquad \alpha^{-1}.
\]
Its conjugate $q_\xi N_bq_1u_\xi^{-1}$ is integral as well. Hence, for every integer $l$ and every embedding above a prime not dividing $q_\xi$,
\[
 \left|(N_bq_1)^{m|l|}\,\iota_\tau(u_\xi)^{ml}\right|_\ell\le1.
\]
Apply \eqref{int:eq:last-middle-equivariance} with $g^{-1}$ and $u_\xi^{-m}$. If $w_-,w_+$ are the two transported vectors, then
\[
 w_-^{\mathsf T}B_{\rm mid}w_+
   =\left(\prod_\tau\iota_\tau(u_\xi)^{-mL_\tau}\right)
                              \iota(v_-^{\mathsf T}B_{\rm mid}v_+).
\]
Its left side is integral whenever both transported vectors are integral. Thus
\begin{equation}\label{int:eq:last-middle-denominator}
 N_{\rm mid}=\prod_{\tau\in\Phi}(N_bq_1)^{m|L_\tau|}
\end{equation}
clears the middle pairing. The argument handles both signs of $L_\tau$ and all embeddings with the same positive integer.

\paragraph{The finite sum and its common clearer.}
The path datum $\Psi_\xi(S)$ is a sum of boundedly many roots of unity. Its node-character equivariance cancels the node characters of the product of the edge kernels. This matters before expanding a class integral: an individual fixed-$S$ term need not have the node level, whereas the sum over $S$ does. At an internal node, change its representative by a level element and simultaneously replace its incident residue matrices by their left or right products. This permutes the finite matrix tuples. The two edge characters and the character of $\Psi_\xi$ multiply to one. The aggregate integrand is therefore invariant. Repeating this at every node makes the two chains and the final integral a common finite class sum. Stabilizers are trivial, so this expansion contains no reciprocal class orders.

Induction on the depth $j$ now gives an exact integral statement: after $j$ edges, $d_{\rm edge}^j$ times every reached vector has integral transported coordinates if the initial vector does. Applying \eqref{int:eq:last-middle-denominator} to the two vectors reached after $m$ edges proves that
\begin{equation}\label{int:eq:last-common-clearer}
 N_{\rm clear}=N_{\rm mid}d_{\rm edge}^{2m}
\end{equation}
makes the full finite sum integral away from $q_\xi$. Every coefficient is an algebraic integer there, so arbitrary finite sums preserve the assertion.

The logarithm of the edge denominator is, exactly,
\begin{equation}\label{int:eq:last-denominator-log}
 \log d_{\rm edge}=2fR^2b\log M+B(b\log M+\log d).
\end{equation}
In particular its derivative contribution is quadratic in $b$. For a direct bound use, for sufficiently large $x$,
\[
 f,q_1\le x^{12},\quad m,r,R\le x^6,\quad
 \log M\le22L,\quad L\le x^{1/100},\quad \log d\le\log x.
\]
Together with $B\le bx^{24}$ and $|L_\tau|\le B+21b$, these give
\[
 \log d_{\rm edge}\le x^{27}b^2,\qquad
 \log N_{\rm mid}
 \le fm(B+21b)(22bL+12\log x)\le x^{45}b^2.
\]
It follows from \eqref{int:eq:last-common-clearer} that
\[
 \log N_{\rm clear}\le x^{46}b^2\le x^{99}b^2.
\]
All thresholds here depend only on the fixed $d,\varepsilon$ and the fixed CM normalization.

\paragraph{The conjugate norm bound.}
At the trivial twist put $G=\exp(x^{99}b^2)$. Lemma~\ref{lem:completion-class-count} applies to each last-path level, which contains the principal level of $N_b\mathcal O_E$. Its displayed general estimate bounds every class number by $G$: the additional logarithm is at most $2fR^2b\log M$, and the full-level contribution is polynomial in $x$.

Each single-edge vacuum indicator is one admissible normalized vacuum datum. The general Schur derivative bound of Section~\ref{sec:native-upper-size}, before its specialization to the upper-chain scale, applied with $c=1$ and growth parameter one gives the operator bound
\[
 \exp\left(C_d(q_1nn'+1)^2+fnn'\log4+
   \frac12\sum_{\tau,i}\{l_{\tau i}+\log(l_{\tau i}!)+l_{\tau i}\log\Omega_E^{-1}\}\right).
\]
Here $l_{\tau i}$ are the row lengths read on the source alphabet. Their sum is at most $B$, every $l_{\tau i}\le B$, and $x^{-13}\le\Omega_E\le1$. Thus the last sum is at most
\[
                 B(1+\log B+13\log x)/2.
\]
The preceding polynomial bounds make the entire exponential at most $G$. This argument applies to every $\sigma\in\operatorname{Aut}(\C)$ with the same constant, as required by the normalized-vacuum conjugate estimate.

Let $Q=|\mathcal O_E/\mathfrak m_1|$. There are at most $Q^{R^2}$ residue matrices on any edge and $Q^R$ vectors at any turn. The original two-arm datum has at most $Q^{2mR^2}$ terms, and the $m^2$ turns add at most $Q^{Rm^2}$ root terms. Summing over the final $2m$ edge matrices gives total multiplicity at most
\[
 J_{\rm root}\le Q^{Rm^2+4mR^2},\qquad
 \log Q\le2fb\log M.
\]
There are $2m+1$ class indices. The two lifted vectors cost at most $G^m$ each, and \eqref{int:eq:last-middle-size} costs $(B^B)^3$. Consequently, if the two initial pointwise norm bounds are $B_-^{1/2}$ and $B_+^{1/2}$, the triangle inequality gives
\begin{align*}
 |\sigma\Xi_1|
 &\le J_{\rm root}(B^B)^3G^{4m+1} B_-^{1/2}B_+^{1/2}\\
 &\le \exp(x^{200}b^2)B_-^{1/2}B_+^{1/2}.
\end{align*}
For the last inequality, the first two logarithms are at most fixed polynomials in $x$ times $bL$, while $(4m+1)x^{99}b^2\le x^{106}b^2$ for large $x$. No assumption on the cardinality of a twist modulus enters this trivial-twist norm bound.

\paragraph{Duality and point reading.}
Take the complementary-column duality of the weight on $Y_m$, normalized at its highest vector, and write $P_{\rm dual}$ for its invariant bilinear pairing matrix. It is integral. The integral differential reproduction identity gives an integer matrix $C_\vee$ with
\[
                  C_\vee P_{\rm dual}=h_\vee I,
 \qquad 1\le h_\vee\le(B^B)^3.
\]
Thus $h_\vee P_{\rm dual}^{-1}$ is integral and $\log h_\vee\le x^{99}b^2$. The duality is an isometry for the two Gram norms: for every $w$ in the original value space there is a dual vector $w^\vee$ of the same norm such that $v^{\mathsf T}P_{\rm dual}w=\langle w^\vee,v\rangle$. This follows either from the complementary-column signed isometry or by evaluating its Gram identity. Hence its dual norm is the norm $\|\cdot\|_\vee$ in the statement, with no additional scale.

The dual point form $\delta_g(v)$ is supported on the class of $g$. The free-level condition gives its value there as $v$, without a stabilizer multiplier. Finite characters have unit conjugates, and the rational unitary weight matrices remain unitary after permuting the CM embeddings. Therefore every conjugate value of this point form has norm at most $\|\sigma v\|_\vee$. It is integral if $v$ is integral in its transported frame. Apply the bound just proved with $B_-^{1/2}=\|\sigma v\|_\vee$ and $B_+=B_\phi$.

Finally, compact Schur orthogonality and the finite class sum give the exact evaluation identity
\[
 [K_0:K_\xi]\int\delta_g(v)(x)\Theta_\xi(r\phi)(x)\,dx
 =\frac{v^{\mathsf T}P_{\rm dual}\Theta_\xi(r\phi)(g)}{\dim W_{Y_m}}.
\]
The same level index occurs in the last-path period obtained by the signed turns of Proposition~\ref{hyp:completion-path-data}; its value is $\beta\Xi_\xi/c(\xi)$, where the compact real branching scalar $\beta$ is twist independent. The indices cancel, so with
\[
 \gamma(\xi)=c(\xi)/c(1),\qquad
 \beta'=\dim(W_{Y_m})\,\beta/c(1)
\]
we obtain \eqref{eq:completion-reading}, including its phase. This proves the common identity and all the asserted denominator, pointwise norm and normalization bounds.

\end{proof}

\begin{proposition}[Simultaneous integral completion]\label{prop:auxiliary-forms}
Under the real and initial-level hypotheses of Theorem~\ref{det-thm:919}, with the normalized chain, there is a spanning family $z$ of the good space $V$ satisfying
\[
 \gamma(\xi)\Theta_\xi z\in\Lambda_{\xi,\iota},\qquad
 \|z\|_\sigma^2\le e^{2x_1^2b^2}
\]
for every allowed twist, finite embedding $\iota$, and complex automorphism $\sigma$. The same $\gamma$ in \eqref{eq:completion-gamma-ratio} works for every vector.
\end{proposition}
\begin{proof}
Take the short integral spanning family of the outer definite space from Proposition~\ref{prop:completion-short-forms}, and the common constants of Proposition~\ref{hyp:completion-last-path}. To construct the common normalizing scalar, if $\beta'\ne0$, put $s=h_\vee N_{\rm clear}/\beta'$ and $\epsilon_0=1$. If $\beta'=0$, put $s=1$ and $\epsilon_0=0$. In both cases $s\ne0$ and $s\beta'=\epsilon_0 h_\vee N_{\rm clear}$. The scalar is fixed for all twists and all vectors. The period formula then holds with the factor $\epsilon_0 h_\vee N_{\rm clear}$ on its right-hand side. The following integrality and size estimates are unchanged, since $\epsilon_0$ is integral and $|\sigma\epsilon_0|\le1$. For each member $\phi$, multiply \eqref{eq:completion-reading} by $s$. With $w=\gamma(\xi)\Theta_\xi(sr\phi)(g)$ the finite coordinate identities give
\[
 P_{\rm dual}w\in h_\vee\mathcal O_\iota^q,
 \qquad w=(h_\vee P_{\rm dual}^{-1})(h_\vee^{-1}P_{\rm dual}w)\in\mathcal O_\iota^q,
\]
where $q$ now denotes the number of value coordinates at $g$. Apply this calculation at every finite frame and at both $\iota$ and $\bar\iota$; no scalar is chosen separately for a test vector. At the trivial twist $\gamma(1)=1$. By duality and \eqref{eq:completion-short-size},
\[
 \|\sigma\Theta_1(sr\phi)(g)\|^2
 \le (h_\vee N_{\rm clear})^2 e^{2x^{200}b^2+1000x^{32}bL}.
\]
Summing over the final classes in the fixed norm and applying the integral multiple $|H|e_0$ of the good projector produces the stated family. Lemma~\ref{int:lem:first-path-good-action} gives coefficients bounded at every conjugate by $|H|$ for $|H|e_0$ itself. The conjugate translations preserve the rational class metric. Thus the squared norm cost is at most $|H|^4$. The class count, finite index and $\log|H|=O(fr^2\log M)$ contribute a fixed polynomial in $x$ times $bL$. All these losses, together with the displayed bound, are at most $x^{202}b^2$ in the logarithm for large $x$. Since $x^{202}\le 2x_1^2$, the claimed size follows. Surjectivity \eqref{eq:completion-surjectivity} and the fact that $|H|e_0$ has range $V$ prove spanning.
\end{proof}

\begin{lemma}\label{lem:auxiliary-height}
Under the assumptions of Proposition~\ref{prop:auxiliary-forms}, the basis completion in Theorem~\ref{thm:twisted-determinant} has
\begin{equation}\label{eq:target-auxiliary}
 b_s\le2x_1^2b^2,\qquad b_d\le b.
\end{equation}
\end{lemma}
\begin{proof}
Successively choose members of the spanning family outside the span of the list already chosen until we obtain a basis. This uses no linear combinations. Proposition~\ref{prop:auxiliary-forms} gives $b_s$ and integrality. In the family $(\overline{\gamma(\xi_\iota)}\gamma(\xi_\iota))^{-1}$ the level power has finite absolute value one at $\iota$. By the ramified-pair height bound of Section~\ref{sec:regular-specialization}, each inverse turn ratio has height at most $t_0x_1$. Lemma~\ref{lem:height-calculus} bounds the height of their squared inverse product by $2m^2t_0x_1\le b$ for large $x$.
\end{proof}

\section{Glued forms and determinant heights}\label{sec:glued-determinant-heights}

\subsection{Comparison operators and single-lift heights}\label{sec:comparison-operators}
Fix $j$. Write $u_\vartheta=u_{j,\vartheta}:G_j\to F_\vartheta$ for the injective single lift and $R_\vartheta$ for its image. By the equal-multiplicity comparison of Section~\ref{sec:equal-multiplicities}, under its hypotheses $\dim G_j=\dim R_\vartheta=D$. Let $\pi_\vartheta$ denote orthogonal projection onto $R_\vartheta$. The integral comparison uses the glued map $g_\vartheta$ between the two form spaces, its adjoint in the rational value metrics, and the scalar $\kappa^\circ=n_{\rm Aut}t_jc_{\rm gl}^2$ of the class pairing, where $t_j$ clears the inverse tuple Gram matrix and $c_{\rm gl}$ is the common integral gluing multiplier specified below. Put
\[
 U_\vartheta=\kappa^\circ g_\vartheta g_\vartheta^*,\qquad
 Z_j(\vartheta)=\det(u_\vartheta^*u_\vartheta),\qquad
 \Delta_j(\vartheta)=\det(\pi_\vartheta U_\vartheta|_{R_\vartheta}).
\]
The integer $n_{\rm Aut}$ clears the actual class weights; the positive integer $t_j$ depends only on the tuple Weyl diagrams, not on the twist. Write $A_*=r\beta_*$.

\subsubsection{The value pairing and the glued operator}
The Hermitian metric of the definite form space has matrix $W_\vartheta=\operatorname{diag}(d_c^{-1}G_\vartheta)_{c\in\mathcal C}$ in its rational class coordinates. On the tuple space $\mathcal T$ of the gluing construction, the corresponding matrix is $W^\circ=I\otimes G_{\mu^-}$. We use the positive products
\[
 \langle v,w\rangle_\sigma=\sigma(v)^*W_\vartheta\sigma(w),\qquad
 \langle z,z'\rangle_{\mathcal T,\sigma}=\sigma(z)^*W^\circ\sigma(z').
\]
They involve conjugation after applying $\sigma$. For a linear operator $t$ between rational coordinate spaces with matrices $W_1,W_2$, the adjoint at $\sigma$ is
\begin{equation}\label{eq:comparison-adjoint}
 t^{\dagger_\sigma}=W_1^{-1}\sigma^{-1}(\sigma(t)^*)W_2.
\end{equation}
Indeed, $\sigma(v)^*\sigma(t)^*W_2\sigma(w)=\sigma(v)^*W_1\sigma(t^{\dagger_\sigma})\sigma(w)$ for all $v,w$. In particular this agrees with the Petersson adjoint when the entries of $t$ belong to an abelian number field. For arbitrary $t$ the identity $\sigma(c_0(z))=c_0(\sigma'(z))$, $\sigma'=c_0\sigma c_0$, replaces this commutation assertion.

Write $V_j=V''\oplus V^\circ$ for the divided source of the glued descent. The tuple coordinates of $\zeta\in\mathcal T$ are $\zeta_{i,c}$, indexed by the finite gluing choices $i\in\mathcal I_j$ and the classes $c\in\mathcal C^\circ$. Let $\gamma_i$ denote the glued points and $h_c^\circ$ the class representatives. The first-factor class set at its actual level $J_{\vartheta,\Lambda_i}$ is denoted $\mathcal C''_{\vartheta,i}$; it may depend on $i$ and $\vartheta$. Let $\varphi''_{\vartheta,i}$ be the first-factor forms on $V''$, and let $d_h,d_c$ be the respective class stabilizer orders. The gluing in the point-form convention of Section~\ref{sec:integral-petersson} is
\begin{equation}\label{eq:comparison-glued-sum}
 g_\vartheta\zeta=M^{l_1}\sum_{i\in\mathcal I_j}\sum_{h\in\mathcal C''_{\vartheta,i}}\sum_{c\in\mathcal C^\circ}
 \frac{1}{d_hd_c}\,\delta_{(h,h_c^\circ)\gamma_i}
 \bigl(\varphi''_{\vartheta,i}(h)\cdot\zeta_{i,c}\bigr).
\end{equation}
Here the dot denotes the Cartan product of the two Weyl values. To specify point-form normalization, let $\Gamma_c=U(F)\cap h_c\mathcal U h_c^{-1}$ be a stabilizer in any of the definite factors, $d_c=|\Gamma_c|$, and define
\[
 \rho_c(\gamma):=\chi(h_c^{-1}\gamma h_c)^{-1}
          R((\tau(\bar\gamma))_{\tau\in\Phi}),\qquad
 A_c:=\sum_{\gamma\in\Gamma_c}\rho_c(\gamma).
\]
Equation~\eqref{eq:form-equivariance} says that the permissible value vectors at $h_c$ are fixed by $\rho_c$. The matrix $\rho_c(\gamma)$ is unitary and preserves the transported integral value lattice: the finite gauge conjugates its matrix factor to $R(A_\iota(h_c^{-1}\gamma h_c))$, and the character is a unit. Hence $A_c v$ extends to an integral point form when $v$ is integral. For any form $F$ of this weight and character, the class-weighted pairing of that point form with $F$ is
\[
 \frac{(A_cv)^*G F(h_c)}{d_c}
 =\frac{1}{d_c}\sum_{\gamma\in\Gamma_c}v^*G\rho_c(\gamma)^{-1}F(h_c)
 =v^*G F(h_c).
\]
Thus an evaluation vector can use the integral stabilizer sum, without dividing the value vector by $d_c$. For a free class the sum is the identity. The factors in \eqref{eq:comparison-glued-sum} must still use the actual weighted point-form convention; the evaluation formula fixes the meaning of its class weights. The class weights in this formula use the descent convention. To see the factorization, let $d_\vartheta$ be the transpose theta integral. For a glued point, the finite kernel at the chosen places is the indicator of $A_{\gamma_i}x=\varpi I_0$ in the integral matrix coordinates. Lemma~\ref{int:lem:actual-glued-point} constructs the original divided point and partitions this solution set into the disjoint conditions indexed by $Y\in\mathcal J_i$, where $k_Y$ is an integral lift of $Y$ equal to one at the twist places. Its finite indicator identity is
\[
 \one[A_{\gamma_i}x=\varpi I_0]
 =\sum_{Y\in\mathcal J_i}\one[xY\text{ satisfies the two block conditions}].
\]
The two block conditions are the indicators of the first- and second-factor kernels. Their splitting characters multiply, and the harmonic polynomials in the two sets of variables multiply under the Cartan map. Linearity of the theta series then gives
\begin{align*}
 \theta_\vartheta(g,(h,h_c^\circ)\gamma_i)
 &=c_{\gamma_i}\sum_{Y\in\mathcal J_i}
 \theta''_\vartheta(gk_Y,h)\otimes\theta^\circ(gk_Y,h_c^\circ),\\
 d_\vartheta(g_\vartheta\zeta)(g)
 &=\sum_{i\in\mathcal I_j}M^{l_1}\overline{c_{\gamma_i}}
 \sum_{Y\in\mathcal J_i}\Xi_{\vartheta,i}(gk_Y)P_i(\zeta)(gk_Y),
\end{align*}
where
\begin{align*}
 \Xi_{\vartheta,i}(g)&=\sum_{h\in\mathcal C''_{\vartheta,i}}d_h^{-1}
 \overline{\theta''_\vartheta(g,h)}\,\varphi''_{\vartheta,i}(h),\\
 P_i(\zeta)(g)&=\sum_{c\in\mathcal C^\circ}d_c^{-1}
 \overline{\theta^\circ(g,h_c^\circ)}\,\zeta_{i,c}.
\end{align*}
The kernel denotes its functional on the value vector in the latter two sums. The complex conjugate of $c_{\gamma_i}$ comes from the transpose theta integral. The block indicator identity, actual signed Cartan identification, and equality of the measures in the two point-form expansions are needed for this application of the common seesaw of Section~\ref{sec:seesaw}.

Write $\Gamma_\vartheta=g_\vartheta^*u_\vartheta$ and $\Xi_j=\{1\}\cup\{\xi_\iota^j\}_\iota$ for the trivial and selected regular twists. Only the following comparisons on this set are needed.
\begin{proposition}[Glued period determinants]\label{hyp:comparison-period}
At every stage, for $\vartheta\in\Xi_j$, the actual glued map $g_\vartheta$ in the signed common model and its single lift satisfy:
\begin{enumerate}[label=(\roman*)]
\item $\Gamma_\vartheta$ is injective;
\item with the actual signed-height scalar $\rho_j(\vartheta)$ of Section~\ref{sec:signed-hecke}, $\rho_j(1)=1$ and
\begin{equation}\label{eq:comparison-det-form}
 \det(\Gamma_\vartheta^*\Gamma_\vartheta)=\rho_j(\vartheta)^D\det(\Gamma_1^*\Gamma_1);
\end{equation}
\item $g_\vartheta g_\vartheta^*u_\vartheta(G_j)$ is orthogonal to the false lifts of Section~\ref{sec:false-lift-periods}.
\end{enumerate}
\end{proposition}
\begin{proof}
The period identity, nonvanishing, and false-lift orthogonality are proved in Section~\ref{sec:native-period-comparison}, using the actual constructions in Lemma~\ref{int:lem:actual-glued-point}, Proposition~\ref{int:prop:first-factors}, Corollary~\ref{int:cor:false-adjoint-slices}, and Propositions~\ref{int:prop:actual-product-detection} and~\ref{int:prop:three-exchanges}.
\end{proof}
Here $t_j=\prod_{\tau\in\Phi}h_{\mu_\tau^-}$, with the common positive integer $c_{\rm gl}$ of Proposition~\ref{hyp:comparison-integral-glue}. For the auxiliary operators $U_\vartheta$ defined above put $U^\circ=u_1^*U_1u_1$. In particular
\[
 \det(u_\vartheta^*U_\vartheta u_\vartheta)
 = (\kappa^\circ)^D\det(\Gamma_\vartheta^*\Gamma_\vartheta)
 =\rho_j(\vartheta)^D\det U^\circ\ne0.
\]
The last condition gives the orthogonality of $U_\vartheta(R_\vartheta)$. A sufficient period identity, stronger than required, is $c'_\vartheta\Gamma_\vartheta=T^\circ k_\vartheta$, where $T^\circ$ is a common injective map, $k_1=1$, $|\det k_\vartheta|=1$, and $\rho_j(\vartheta)=|c'_1|^2/|c'_\vartheta|^2$, together with the corresponding false-lift orthogonality. The case $k_\vartheta=1$ is the point-form factorization above. The determinant identity does not require its phase or a twist-independent full operator.

\subsubsection{The integral pairing and its size}
The tuple pairing has matrix $W^\circ=I\otimes G_{\mu^-}$, where $G_{\mu^-}=\bigotimes_{\tau\in\Phi}G_{\mu_\tau^-}$. Lemma~\ref{lem:reproduction}, applied to each diagram, gives
\begin{equation}\label{eq:comparison-frame}
 t_j(W^\circ)^{-1}=I\otimes\bigotimes_{\tau\in\Phi}F_{\mu_\tau^-}
 \in M_{\dim\mathcal T}(\Z).
\end{equation}
The tuple factor is contragredient. To specify its lattice, put $T_\iota(h)=\bigotimes_{\tau\in\Phi}S_{\mu_\tau^-}(\lambda_{\tau,\iota}(h))$, with determinant exponent zero. On the component at $h_c^\circ$ define
\[
 J_\iota(z)_{i,c}=T_{\bar\iota}((h_c^\circ)^{-1})\,\bar\iota(\overline{z_{i,c}})
                 =T_{\bar\iota}((h_c^\circ)^{-1})\,\iota(z_{i,c}).
\]
Thus $z$ is integral precisely when the gauge of $\overline{z_{i,c}}$ at $h_c^\circ$ through $\bar\iota$ is at most one on every component. The maps $J_\iota,J_{\bar\iota}$ are semilinear isomorphisms with respective field isomorphisms $\iota,\bar\iota$. They obey the same paired Gram identity as the ordinary transported lattices. Indeed unitarity gives $\lambda_{\tau,\bar\iota}(h^{-1})=\lambda_{\tau,\iota}(h)^{\mathsf T}$, while Schur covariance of the Gram form gives $S(A^{-1})^{\mathsf T}G S(A^{\mathsf T})=G$. Applied componentwise, these equalities prove, for arbitrary tuples $z,z'$,
\[
 \iota(\langle z,z'\rangle_{\mathcal T})=J_{\bar\iota}(z)^{\mathsf T}W^\circ J_\iota(z').
\]
This uses the original class points and does not require their replacement by integral representatives.

\begin{proposition}[Integral gluing and point gauges]\label{hyp:comparison-integral-glue}
For the contragredient tuple lattice just defined, the original divided-point and first-factor construction gives $c_{\rm gl}=1$: the map $g_\vartheta$ takes integral tuples to integral forms at each embedding above $\ell$ whenever $\ell\nmid\operatorname{Nm}\mathfrak q(\vartheta)$. The integer $n_{\rm Aut}$ is a common multiple of the class stabilizer orders needed to clear the class weights of the target paired integral forms at the trivial and selected twists, with the bound used below. For the gluing at $\vartheta=1$, the divided columns in the inverse level matrices, the Weyl diagrams, and the first-factor conjugate norms satisfy the estimates used below.
\end{proposition}
\begin{proof}
Lemma~\ref{int:lem:actual-glued-point} constructs the divided points and their column vanishing. Lemmas~\ref{int:lem:mixed-inclusion}--\ref{int:lem:mixed-divided-gauge} prove integral landing for the mixed product with its exact determinant twist and the contragredient second gauge. Proposition~\ref{int:prop:first-factors} supplies the actual common first-factor scale, integral values and conjugate norm. The two factor levels are free, so Corollary~\ref{int:cor:glue-summands} proves the assertion with $c_{\rm gl}=1$. The stabilizer bound and the numerical estimates are proved below.
\end{proof}

In the application the auxiliary characters of Lemma~\ref{lem:auxiliary-class-character} are trivial on the decomposition groups at all places over the coefficient prime $\ell$, since those places belong to the prescribed excluded set. Thus $\ell\nmid\operatorname{Nm}\mathfrak q(\xi_\iota^j)$ for the selected family, including at the conjugate embedding. This deduction assumes the regular family is realized. Lemmas~\ref{int:lem:mixed-inclusion}--\ref{int:lem:mixed-divided-gauge} construct the integral mixed Cartan retraction and give its exact denominator at a divided point; the second gauge in that calculation is the contragredient gauge used here. The actual finite divided points and the first-factor forms must use that same construction.

\begin{lemma}\label{lem:comparison-frame-integral}
For the glued operator of Proposition~\ref{hyp:comparison-integral-glue}, $U_\vartheta$ preserves the integral form module at every $\iota$ above a prime away from the twist modulus.
\end{lemma}
\begin{proof}
Fix an integral form $v$ at $\iota$. For each standard unit vector $e_a$ in the transported tuple coordinates choose the tuple $z_a$ with $J_{\bar\iota}(z_a)=e_a$. Proposition~\ref{hyp:comparison-integral-glue} makes $c_{\rm gl}g_\vartheta z_a$ integral at $\bar\iota$. By the paired definite integral pairing and the adjoint identity,
\[
 n_{\rm Aut}c_{\rm gl}\iota(\langle z_a,g_\vartheta^*v\rangle_{\mathcal T})
 =n_{\rm Aut}\iota(\langle c_{\rm gl}g_\vartheta z_a,v\rangle)\in\mathcal O_{\C_\ell}.
\]
Testing all $a$ proves
\begin{equation}\label{eq:comparison-frame-operator}
 n_{\rm Aut}c_{\rm gl}W^\circ J_\iota(g_\vartheta^*v)\in\mathcal O_{\C_\ell}^{\dim\mathcal T}.
\end{equation}
Multiply by the integral matrix in \eqref{eq:comparison-frame}. The tuple $n_{\rm Aut}t_jc_{\rm gl}g_\vartheta^*v$ is integral at $\iota$ in the contragredient transported coordinates defined above. Applying $c_{\rm gl}g_\vartheta$ once more shows that $U_\vartheta v=c_{\rm gl}g_\vartheta(n_{\rm Aut}t_jc_{\rm gl}g_\vartheta^*v)$ is integral at $\iota$. No equality between two proposed hook normalizations or enlargement of the finite clearing budget is needed.
\end{proof}

Let $A_0=fmbL^2$. The required archimedean bound tolerates the larger scale $A_*=r\beta_*$. We give the numerical comparison explicitly. For a diagram $\lambda$, suppose the inverse of a gluing matrix has denominators at most $\varpi$ in the columns indexed by $S$, and integral entries elsewhere, after an integral change of basis. A minor with $h_c$ columns involves at most $\min(h_c,|S|)$ divided columns. Expanding the minor gives
\[
 \varpi^{\min(h_c,|S|)}\det(\gamma^{-1})_{I_c,J_c}\in\mathcal O,
 \qquad |I_c|=|J_c|=h_c.
\]
Multiplying over the diagram columns and using the integral straightening of Section~\ref{sec:branching} gives the Weyl clearing exponent $\sum_c\min(h_c,|S|)$. For the two factors at the gluing this gives
\[
 l_1=\sum_{\tau\in\Phi}\left(|S|\sum_{h<\operatorname{rk}V''}k^+(\tau,h)
 +\operatorname{rk}V^\circ\sum_{h<\operatorname{rk}V^\circ}k^-(\tau,h)\right).
\]
At the actual numerical bounds $|S|=3m$, $\operatorname{rk}V^\circ\le5r$, $\sum_h k^+(\tau,h)\le3b$ and $k^-(\tau,h)\le q_1x_1$, we have
\[
 l_1\le f(9mb+25r^2q_1x_1)\le10fmb,\qquad 2l_1\log M\le440fmbL.
\]
The matrix part of a choice has $3mN$ entries in $R$, with $|R|\le M^{4f}$. A choice also includes a class of $W^\flat$ and the selections of its $2m$ rows, independently at each of the $\Delta'$ top columns and each place. Accordingly
\[
 \log|\mathcal I_j|\le12fmN\log M+
       \log h_\flat+2fm\Delta'\log(6m+1).
\]
All three terms are bounded by fixed polynomials in $x$ times $1+L$, using Lemma~\ref{lem:completion-class-count} for $h_\flat$. Write $H''=\max_i|\mathcal C''_{1,i}|$ and $T_g=|\mathcal I_j|H''|\mathcal C^\circ|$. The first-factor levels at the trivial twist contain the principal level $\varpi^2$, so the same class-count bound applies uniformly to $H''$. At a target point $x$, let $d_x$ be the stabilizer order. The integral stabilizer-sum point form satisfies
\[
 \|\delta_x(w)\|_\sigma^2
 =d_x^{-1}\|A_xw\|_\sigma^2
 \le d_x\|w\|_\sigma^2\le n_{\rm Aut}\|w\|_\sigma^2.
\]
The Cartan norm identity of Lemma~\ref{int:lem:mixed-block-product}, the triangle inequality and Cauchy--Schwarz now give
\[
 \|g_1\zeta\|_\sigma^2\le M^{2l_1}T_gH''n_{\rm Aut}
 \max_{i,h}\|\varphi''_{1,i}(h)\|_\sigma^2\,
                         \|\zeta\|_{\mathcal T,\sigma}^2.
\]
Proposition~\ref{int:prop:first-factors} gives the actual first-factor bound
$\max_{i,h}\log\|\varphi''_{1,i}(h)\|_\sigma^2\le A_0$.
With $mk\beta_*=faL^3$, we obtain
\begin{align*}
 \frac{A_0}{r\beta_*}&=\frac{m^2k}{rxL}\le\frac4L,\\
 \frac{440fmbL}{r\beta_*}&=\frac{440m^2k}{rxL^2}\le\frac{1760}{L^2},\\
 \frac{\log(T_gH''n_{\rm Aut})}{r\beta_*}&=o(1).
\end{align*}
Hence $\|g_1\zeta\|_\sigma^2\le e^{2A_*}\|\zeta\|_{\mathcal T,\sigma}^2$ for large $x$. The inverse Gram factor also fits this scale. Put $q^-=\sum_{\tau\in\Phi}|\mu_\tau^-|\le25fr^2q_1x_1$. Corollary~\ref{cor:polynomial-denominator} gives $t_j\le\prod_\tau(|\mu_\tau^-|!)^3\le(q^-!)^3$ even with the original factorial bound. The class stabilizers act on a trace lattice of rank at most $2fx^6$. Their finite groups inject modulo $3$ (the kernel of reduction on a finite integral linear group has no nontrivial torsion at this odd modulus), so one common order multiple divides the order of $\mathrm{GL}_{2fx^6}(\mathbb F_3)$, rounding the rank up to an integer. This has logarithm $O(f^2x^{12})$. For the scalar $\kappa^\circ=n_{\rm Aut}t_jc_{\rm gl}^2$, the hook, stabilizer and gluing estimates give
\[
 \log\kappa^\circ=O(q^-\log(q^-+1)+f^2x^{12})+2\log c_{\rm gl}=o(r\beta_*).
\]
The scalar bound and the estimate for $g_1$ suffice for the archimedean comparison below. The integral comparison uses the paired transported coordinates, with inverse Gram multiplier \eqref{eq:comparison-frame}.

\begin{proposition}\label{prop:comparison-operator-size}
Under those inputs, $\|U_1v\|_\sigma^2\le e^{6A_*}\|v\|_\sigma^2$ for every $\sigma$.
\end{proposition}
\begin{proof}
In the rational class and tuple coordinates the ordinary adjoint is $g_1^*=(W^\circ)^{-1}\overline{g_1}^{\mathsf T}W_1$. Let $\sigma'=c_0\sigma c_0$. The identities
\begin{align*}
 \sigma(g_1^*)&=(W^\circ)^{-1}\sigma'(g_1)^*W_1,\\
 \langle \sigma(g_1^*)v',z'\rangle_{W^\circ}
   &=\langle v',\sigma'(g_1)z'\rangle_{W_1}
\end{align*}
show that the operator norm of $\sigma(g_1^*)$ is the operator norm of $\sigma'(g_1)$ in the stated rational metrics. Both $\|\sigma(g_1)\|$ and $\|\sigma'(g_1)\|$ are at most $e^{A_*}$ by the preceding bound. The size calculation for the class stabilizers and hook factor gives $\log\kappa^\circ=o(A_*)$, so $\kappa^\circ\le e^{A_*}$ for large $x$. Consequently,
\[
 \|\sigma(U_1)\sigma(v)\|_{W_1}
 \le \kappa^\circ\|\sigma(g_1)\|\,\|\sigma(g_1^*)\|\,\|\sigma(v)\|_{W_1}
 \le e^{3A_*}\|v\|_\sigma.
\]
Squaring gives the asserted bound. This estimate uses only the two conjugate norms of the glued map and the common scalar.
\end{proof}

\subsubsection{Spectral projection and restricted determinants}
Let $e_0$ denote the good projector at the actual finite level and $A_w=H_w(X_w)$ the Hecke polynomial at a split place $w$ off the level and twist. Put
\[
 \mathrm{FL}_w=\operatorname{ran} e_0\cap\ker A_w\cap R_\vartheta^\perp.
\]
For the actual type-II unramified correspondence, with target rank $r+t$, the extra factor of the reciprocal Hecke polynomial is
\[
             \prod_{0\le l<t}(1-q_w^l a_wX),\qquad
 a_w=F_r(\mu_W;w),\qquad |a_w|=q_w^{r/2},
\]
in the normalization of Section~\ref{sec:actual-restricted-clearing}. Thus $X_w=(q_w^{t-1}a_w)^{-1}$ has modulus $q_w^{1-t-r/2}$ and is a root for every lifted eigensystem. Finite equivariance of the actual lift preserves the good tuple projector. Since the good source has a basis of simultaneous spherical eigenforms, these two facts give
\[
              R_\vartheta\subset\operatorname{ran}e_0\cap\ker A_w
\]
for every split $w$ off the level and the twist. This is the same test value used in the false-lift periods and in \eqref{f2:eq:test-place}.

The finite group action is an isometry for every conjugate metric. Indeed its element $g$ acts as right translation by an integral residue lift multiplied by
\[
                 c(g)=\prod_{w\in C}\omega_w(\det g_w),
\]
a root of unity. The translated class coordinates are related by rational unitary elements of the standard definite group. At every embedding of the CM field their matrices remain unitary: an embedding commutes with complex conjugation on a CM field, and carries $\bar\gamma^{\mathsf T}\gamma=I$ to the same identity. The polynomial Weyl Gram identity, whose matrix is rational, therefore holds after every $\sigma\in\operatorname{Aut}(\C)$. The determinant factors in the weight representation have modulus one as well. Right translation permutes the class contributions with their stabilizer weights, and $|\sigma(c(g))|=1$. Hence it preserves $\langle\cdot,\cdot\rangle_\sigma$. This argument requires no rationality of the translation matrices themselves.

The same invariant pairing on smooth forms gives the spherical Hecke adjoint by changing variables in each double-coset integral. If a translation changes the finite level, compute both pairings at a common subgroup: refinement multiplies the number of cosets and the reciprocal quotient-volume factor by inverse factors. Thus the class-weight convention is unchanged. Inverting the double coset at $w$ is the double coset at $\bar w$, and the integer coefficients $q_w^{i(i-1)/2}$ in the Hecke polynomial are fixed by $\sigma$. It follows that
\[
 H_w(X)^{\dagger_\sigma}
       =H_{\bar w}(\sigma^{-1}(\overline{\sigma(X)})).
\]
The spherical algebras at $w$ and $\bar w$ commute, so these operators are normal in every conjugate metric.

\begin{lemma}[Contraction in conjugate metrics]\label{lem:comparison-projection}
Assume that the finite group action is isometric for each conjugate metric, that the unramified Hecke operators satisfy the displayed adjoint identity, and that $R_\vartheta\subset\operatorname{ran}e_0\cap\ker A_w$. For every $v\perp\mathrm{FL}_w$ and every $\sigma$,
\[
 \|\pi_\vartheta v\|_\sigma\le\|v\|_\sigma .
\]
\end{lemma}
\begin{proof}
For an irreducible character $\chi$ of the residue group $H_0'$, the idempotent
\[
 e_\chi=\frac{\chi(1)}{|H_0'|}\sum_{h\in H_0'}\chi(h^{-1})h
\]
has cyclotomic coefficients. Since $h^{\dagger_\sigma}=h^{-1}$, \eqref{eq:comparison-adjoint} gives
\[
 e_\chi^{\dagger_\sigma}=\frac{\chi(1)}{|H_0'|}\sum_{h\in H_0'}\overline{\chi(h^{-1})}h^{-1}=e_\chi .
\]
Thus $e_0$ is self-adjoint in every metric. At the split place the inverse of the double coset of $\operatorname{diag}(\varpi_w I_i,I)$ is the corresponding double coset at $\bar w$. Consequently
\[
 A_w^{\dagger_\sigma}=H_{\bar w}(\sigma^{-1}(\overline{\sigma(X_w)})),
 \qquad A_wA_w^{\dagger_\sigma}=A_w^{\dagger_\sigma}A_w,
\]
using commutativity of the spherical Hecke algebra. Now
\[
 (R_\vartheta+\ker e_0+\operatorname{ran} A_w)^\perp\subset\mathrm{FL}_w.
\]
Indeed $z$ in this orthogonal complement satisfies $e_0z=z$, $z\perp R_\vartheta$, and $A_w^{\dagger_1}z=0$, so normality gives $\|A_wz\|_1^2=\|A_w^{\dagger_1}z\|_1^2=0$. Taking orthogonal complements yields a decomposition $v=z+k+A_wv_0$ with $z\in R_\vartheta$ and $e_0k=0$. For every $z'\in R_\vartheta$,
\begin{align*}
 \langle k,z'\rangle_\sigma&=\langle e_0k,z'\rangle_\sigma=0,\\
 \|A_w^{\dagger_\sigma}z'\|_\sigma^2&=\|A_w z'\|_\sigma^2=0,\\
 \langle A_w v_0,z'\rangle_\sigma&=\langle v_0,A_w^{\dagger_\sigma}z'\rangle_\sigma=0.
\end{align*}
The decomposition at $\sigma=1$ gives $\pi_\vartheta v=z$; at every $\sigma$ it gives $\|v\|_\sigma^2=\|z\|_\sigma^2+\|k+A_w v_0\|_\sigma^2$.
\end{proof}

\begin{proposition}[Local and row identities at the restricted images]\label{hyp:comparison}
The actual good and spherical Hecke actions satisfy the spectral inputs of Lemma~\ref{lem:comparison-projection}. For each $\iota\mid\ell$ and each $1\le j\le m$, the restricted module $R_{\xi_\iota^j}$, with its actual integral value lattice and its tests orthogonal to false lifts, satisfies the application conditions of Theorem~\ref{thm:restricted-clearing-rows}. In particular the base-level projection has the matching-set support and agreement on the systems selected by $A\delta_0$, and the integral auxiliary-level operators satisfy \eqref{eq:first-order-clearing} on this lattice. The budgets are those of \eqref{eq:regular-budget} for the same regular family as in the signed height theorem.
\end{proposition}
\begin{proof}
The preceding actual-action calculation proves the spectral inputs, with the same $e_0$, root $X_w$ and conjugate Gram metrics as in the false-lift calculation. We check the application to the restricted image without changing its integral lattice. Take $\vartheta=\xi_\iota^j$ from Proposition~\ref{prop:actual-regular-family}. At every good source eigensystem, Proposition~\ref{prop:actual-labelled-rows} supplies an allowed tuple and the main representation before this twist is chosen. The spherical comparison puts the corresponding lifted eigensystem in the matching set. Its normalized representation and all its ambient systems, including the nonmatching systems at raised level, have the weights of Proposition~\ref{prop:actual-row-weights}.

Section~\ref{sec:actual-restricted-clearing} verifies the finite-depth relation losses, paired tame annihilators and fixed detecting set for these representations. Its local operator calculation uses $a(\operatorname{Frob}_w)=a_w^{-1}$, so its evaluation $q_w^{1-t}a(\operatorname{Frob}_w)$ is exactly $X_w$. Consequently Proposition~\ref{f2:prop:support} gives the matching-set support and agreement for the projection of every integral test orthogonal to all the spaces $\mathrm{FL}_w$. The auxiliary-level norm and diamond operators act on the transported Weyl value lattice and satisfy \eqref{eq:first-order-clearing} there, as proved in that section. No identification with a coefficient lattice is used.

Proposition~\ref{prop:actual-restricted-clearing} now gives one operator on the actual image $R_\vartheta$, with determinant bound
\[
 |\det C_{j,\iota}|_\iota\ge
       \exp(-\dim R_\vartheta\,rC_\ell\log\ell),
\]
clearing every such projected test. Injectivity of the single lift and the common spectral comparison give $\dim R_\vartheta=D$. The simultaneous-family construction uses the same character powers for these rows and for the signed tests of Section~\ref{sec:signed-hecke}; its modulus is prime to $\ell$. Finally $C_\ell\log\ell\le\gamma_\ell=\beta_{j,\ell}$ and \eqref{eq:regular-budget} give the stated budgets. In particular the tests $U_\vartheta(\mathscr L)$ used below qualify: Lemma~\ref{lem:comparison-frame-integral} gives their integrality, and Proposition~\ref{hyp:comparison-period}(iii) gives their orthogonality to the same false lifts at every allowed split place.
\end{proof}

\begin{proposition}[Restricted determinant]\label{prop:comparison-restricted}
Propositions~\ref{hyp:comparison}, \ref{hyp:comparison-period} and~\ref{hyp:comparison-integral-glue} give $|\Delta_j(\xi_\iota^j)|_\iota\le e^{Dr\beta_{j,\ell}}$.
\end{proposition}
\begin{proof}
Put $\vartheta=\xi_\iota^j$. Theorem~\ref{thm:restricted-clearing-rows} gives an operator $C_{j,\iota}$ clearing every integral test on this restricted image, with $|\det C_{j,\iota}|_\iota\ge e^{-Dr\beta_{j,\ell}}$, since $C_\ell\log\ell\le\gamma_\ell=\beta_{j,\ell}$. Write $\mathscr L$ for the intersection of $R_\vartheta$ with the integral form module at $\iota$. Lemma~\ref{lem:comparison-frame-integral} gives integrality of $U_\vartheta z$ for $z\in\mathscr L$, and the glued period identity gives its false-lift orthogonality. Therefore
\[
 C_{j,\iota}\pi_\vartheta U_\vartheta(\mathscr L)\subseteq\mathscr L.
\]
We compute the determinant on $\mathscr L$ using the transported coordinates, rather than the raw class values. The coordinates of \eqref{eq:transported-value} at a set of class representatives give, after applying $\iota$, an injective semilinear map into $\C_\ell^{N_1}$ for some finite $N_1$. Lemma~\ref{lem:finite-coordinate-max} identifies integrality with membership in $\mathcal O_{\C_\ell}^{N_1}$. Choose a basis of the transported image of $R_\vartheta$, and let $B\in M_{N_1,D}(\C_\ell)$ be its matrix of columns. Among the $D$-element subsets of $\{1,\ldots,N_1\}$ choose $I$ maximizing $|\det B_I|_\ell$. This minor is nonzero. Set $\widetilde B=B B_I^{-1}$. Its $I$-rows form the identity, and Cramer's rule for each row $b_a$ of $B$ gives
\[
 (\widetilde B)_{a,t}=\frac{\det B_I[t\leftarrow b_a]}{\det B_I}
 \in\mathcal O_{\C_\ell}\qquad(1\le a\le N_1,\ 1\le t\le D).
\]
Here $B_I[t\leftarrow b_a]$ replaces row $t$ of $B_I$ by $b_a$; its determinant is zero or a signed minor of $B$. It follows that the integral restricted lattice is exactly $\widetilde B\mathcal O_{\C_\ell}^D$: projection to the $I$-rows gives its inverse coordinate map. This argument applies over the valuation ring of $\C_\ell$ without a discrete valuation assumption. The restricted endomorphism preserving $\mathscr L$ now has a $D\times D$ integral matrix. Taking determinants gives
\[
 |\det C_{j,\iota}|_\iota\,|\Delta_j(\vartheta)|_\iota\le1,
 \qquad |\Delta_j(\vartheta)|_\iota\le e^{Dr\beta_{j,\ell}}.
\]
In particular this proof needs the clearing inclusion only for the tests $U_\vartheta(\mathscr L)$, not for every ambient vector orthogonal to the false lifts.
\end{proof}

\subsubsection*{The period of the glued form}
\label{sec:native-period-comparison}
We explain how the period comparison follows from the actual exchange identity and the slice tests in the construction of \cite{sernau-grh}. In particular, the nonvanishing of its exchange scalar is a consequence of detection. For this argument use the prescribed divided splitting, the gluing points in \eqref{eq:comparison-glued-sum}, and their block indicators, with the same measure as the single lift $u_\vartheta$. For a choice $i$, denote by $c_i$ the coefficient of the lattice comparison in its transpose kernel, including the finite signed Weil multiplier. Write $J_i$ for the finite congruence group of that block, acting by the lifts $k_Y$ of the preceding calculation. Denote the first-factor series by $\Xi_{\vartheta,i}$ and the second-factor period of a tuple by $P_i(\zeta)$, as above. The needed exchange is the existence of one scalar $c'_\vartheta$ for all choices $i$, with
\[
 c'_\vartheta\Xi_{\vartheta,i}(g)=c''F_i(g),\qquad
 |c'_\vartheta|^2=C/Q_j(\vartheta).
\]
Here $c''\ne0$ is the common first-factor scale, $F_i$ does not depend on the twist, and $Q_j$ is the positive product of the three exchange Hecke values with their prescribed level and norm normalizations. The scalar $C$ in this equation is independent of the twist and may initially be zero. Proposition~\ref{int:prop:three-exchanges} proves this identity for the actual signed data. Its three character formulas identify $Q_j(\vartheta)/Q_j(1)$ with the scalar $\rho_j(\vartheta)$ of Theorem~\ref{thm:signed-hecke}.

The first-factor class sum in the gluing is at a level contained in the principal level at a chosen odd split place. Its class stabilizers are trivial by the argument of Lemma~\ref{f2:lem:stabilizers}, using the kernel of reduction. With the probability and level factors of the actual transpose, pair $g_\vartheta^*u_\vartheta y$ with a tuple $\zeta$. The factorization of the point kernel and the finite indicator partition above give, after the integrations are interchanged,
\[
 \langle \zeta,g_\vartheta^*u_\vartheta y\rangle
 =M^{l_1}\sum_{i\in\mathcal I_j}c_i\sum_{Y\in J_i}
    \int_{[U(W_j)]}y(g)\Xi_{\vartheta,i}(gk_Y)P_i(\zeta)(gk_Y)\,dg.
\]
All factors are in the conjugate-linear-first convention; $c_i$ is the coefficient for this transpose rather than for the untransposed theta kernel. Proposition~\ref{int:prop:three-exchanges} identifies the first factor with the actual class sum and shows that its product with $y$ is rapidly decreasing; the second kernel has polynomial growth. Thus these integrals converge absolutely. Since $y(gk_Y)=y(g)$ at this level and quotient Haar is right invariant, each $Y$ gives the same integral. The coefficient is now $M^{l_1}c_i|J_i|$. The lattice coefficient and the cardinality of the finite group are independent of the twist, by the common block coordinates in Lemma~\ref{int:lem:actual-glued-point}. Multiplying by the exchange scalar gives
\begin{align*}
 c'_\vartheta\langle\zeta,g_\vartheta^*u_\vartheta y\rangle
 &=\sum_{i\in\mathcal I_j} a_i
    \int_{[U(W_j)]} y(g)F_i(g)P_i(\zeta)(g)\,dg,\\
 a_i&=M^{l_1}c_i|J_i|c'' .
\end{align*}
Here $a_i\ne0$ for every choice, since the lattice multiplier is nonzero. This is the explicit common functional: define $T^\circ=c'_1g_1^*u_1$. The formula proves by nondegeneracy of the tuple pairing that
\begin{equation}\label{eq:native-period-map}
 c'_\vartheta g_\vartheta^*u_\vartheta=T^\circ.
\end{equation}

Two detection assertions are required in this argument. They refer to the actual functions $F_i$, the actual space of good forms, and the actual signed second-factor kernels. The first is that if all integrals
\[
 \int_{[U(W_j)]} y(g)F_i(g)P_i(\zeta_i)(g)\,dg
\]
vanish for every $i$ and every tuple in the copy $i$, then $y=0$. The second is that the slice periods of a false lift $v$ vanish, so that $P_i((g_\vartheta^*v)_i)=0$ for each $i$. In the native proof the first assertion is the detection by the family of choices in the exchange construction, and the second follows by applying the false-lift slice identity at every glued point before taking the class sum. Corollary~\ref{int:cor:false-adjoint-slices} below proves the second assertion for the actual divided points and second-factor kernels. Proposition~\ref{int:prop:actual-product-detection} proves the first assertion by a quantitative argument for the prescribed choice functions.

Using the two detection assertions, injectivity of $T^\circ$ follows by testing $T^\circ y=0$ against tuples supported in one copy $i$; its other terms vanish and $a_i$ can be canceled. Thus $y=0$. In particular if $D>0$, \eqref{eq:native-period-map} shows that $c'_\vartheta$ cannot be zero for any twist, so $C>0$. This argument uses the nonzero good space, not nonvanishing of a period at an arbitrary test vector. The norm identity for the exchange now gives
\[
 \rho_j(\vartheta)=\frac{Q_j(\vartheta)}{Q_j(1)}
                   =\frac{|c'_1|^2}{|c'_\vartheta|^2}.
\]
If $v$ is a false lift, use the functional above with $\zeta=g_\vartheta^*v$. Each of its terms is zero by the second detection assertion. Hence $\langle v,g_\vartheta T^\circ y\rangle=0$. Together with \eqref{eq:native-period-map} this proves the required orthogonality of $g_\vartheta g_\vartheta^*u_\vartheta y$.

Finally set $\Gamma_\vartheta=g_\vartheta^*u_\vartheta$. Taking adjoints in the positive tuple metric gives
\[
 \Gamma_\vartheta^*\Gamma_\vartheta
 =|c'_\vartheta|^{-2}(T^\circ)^*T^\circ
 =\rho_j(\vartheta)\Gamma_1^*\Gamma_1.
\]
Both matrices are positive definite. Their determinants give the first two clauses of Proposition~\ref{hyp:comparison-period} and the preceding argument gives its last clause. If $D=0$, injectivity, orthogonality and the empty determinant identity are immediate; the preceding nonzero-scalar argument is needed only for $D>0$. Thus the proposition follows from the actual block and exchange formulas and the two detection statements proved below.

\subsubsection*{The finite divided points and the indicator identity}
The divided source has an ordered orthogonal splitting $V=V''\oplus V^\circ$, of ranks $N$ and $m_2$. Write $e:\{1,\ldots,r\}\hookrightarrow\{1,\ldots,N\}$ and $z:\{1,\ldots,r\}\hookrightarrow\{1,\ldots,m_2\}$ for its two fixed copies of the rank-$r$ source. The additional row index has size $a=3m$ and is embedded in the first block. On the chosen split factors put
\[
 R=\widehat{\mathcal O}_E/(\varpi^2),\qquad
 \pi=\varpi\bmod\varpi^2,
 \qquad W_s=\begin{pmatrix}s\\ \pi I_N\end{pmatrix}
 \quad(s\in M_{a,N}(R)).
\]
All calculations are componentwise over the finite product of the chosen discrete valuation rings. In particular $\pi^2=0$ and $\operatorname{ann}_R(\pi)=\pi R$. Denote the inclusion matrices of $e,z$ by $E,Z$ and the congruence subgroup by
\[
                 \mathcal J=\{Y\in\mathrm{GL}_r(R):Y\equiv I_r\pmod\pi\}.
\]
For $x=\binom{x_+}{x_-}\in M_{N+m_2,r}(R)$, the two block conditions are
\begin{equation}\label{int:eq:block-normalization}
                 x_-=Z,\qquad W_sx_+=W_sE.
\end{equation}

\begin{lemma}[Construction of the divided point]\label{int:lem:actual-glued-point}
For each $s$ there is a finite unitary point $\gamma_s$, supported at the chosen split places and their conjugates, such that $\varpi\gamma_s^{-1}$ is integral and
\begin{equation}\label{int:eq:actual-indicator}
 \one[(\varpi\gamma_s^{-1}\bmod\varpi^2)x=\pi I_0]
 =\sum_{Y\in\mathcal J}\one[xY\text{ satisfies }\eqref{int:eq:block-normalization}].
\end{equation}
Here $I_0$ is the original rank-$r$ inclusion into $V$. Every nonzero term on the right is unique. Moreover an integral change of the first-block columns makes the columns of $\varpi\gamma_s^{-1}\bmod\varpi^2$ outside the specified $a$ columns satisfy \eqref{int:eq:divided-vanishing}. The point and the change of columns are independent of the twist.
\end{lemma}
\begin{proof}
Lift $s$ to a matrix over each chosen valuation ring and take the row lattice generated by its rows together with those of $\varpi I_N$. This is a free lattice containing $\varpi\mathcal O^N$ and contained in $\mathcal O^N$. Choose a basis and let $D$ have those basis rows. Then $D$ is integral and $B=\varpi D^{-1}$ is integral, with $BD=\varpi I_N$. The two sets of generators span the same row lattice, so after reduction there are matrices $P,Q$ such that
\[
                 W_s=P\overline D,\qquad \overline D=QW_s.
\]
In particular $W_sX=W_sY$ if and only if $\overline D X=\overline D Y$.

Define integral block matrices
\[
 G=\begin{pmatrix}D&-DEZ^{\mathsf T}\\0&D_z\end{pmatrix},\qquad
 C=\begin{pmatrix}B&EZ^{\mathsf T}\\0&D'_z\end{pmatrix},
\]
where $D_z$ is diagonal with entry $\varpi$ on the image of $z$ and entry one elsewhere, while $D'_z$ has entry one on that image and entry $\varpi$ elsewhere. Direct block multiplication gives
\[
                         CG=\varpi I_{N+m_2}.
\]
For its upper right block, $-BDEZ^{\mathsf T}=-\varpi EZ^{\mathsf T}$ cancels $EZ^{\mathsf T}D_z=\varpi EZ^{\mathsf T}$; the two diagonal blocks have the required value. Both matrices are invertible over the fraction field.

Choose a row permutation $\epsilon'$ carrying the copy $z$ in the second block to the original inclusion $I_0$, while retaining the fixed column ordering $\epsilon$ of the two blocks. At a chosen place define $\gamma_s$ by the correspondingly reordered matrix $C$. Then $\varpi\gamma_s^{-1}$ is the reordered matrix $G$. At the conjugate place define the point by the inverse-transpose unitary relation, and use the identity at all other places. This gives a finite unitary point. Its inverse at the conjugate place is integral, being the conjugate transpose of $C$, so the asserted integrality holds on both halves of each split pair.

To prove the identity of indicators, temporarily use the block ordering. The equation on its left is $\overline Gx=\pi\binom0Z$. Reading the bottom block gives $x_-$ zero off the rows $z$, and
\[
                 \pi U=\pi I_r,\qquad U=Z^{\mathsf T}x_-.
\]
Since $\operatorname{ann}(\pi)=\pi R$, the matrix $U-I_r$ has entries in $\pi R$ and its square is zero. Thus $U$ is invertible and $Y=U^{-1}\in\mathcal J$. The upper block of the equation is
\[
                     \overline D(x_+-EU)=0.
\]
Right multiplication by $Y$ makes this $\overline D(x_+Y-E)=0$, equivalent to $W_sx_+Y=W_sE$. At the same time $x_-Y=Z$. Hence $xY$ satisfies \eqref{int:eq:block-normalization}.

Conversely, if $xY$ satisfies those two conditions for $Y\in\mathcal J$, the same block equations give $\overline GxY=\pi\binom0Z$. As $\pi Y^{-1}=\pi I_r$, this is equivalent to $\overline Gx=\pi\binom0Z$. Finally $x_-Y=Z$ forces $UY=I_r$, so $Y=U^{-1}$ is unique. This proves \eqref{int:eq:actual-indicator} including its multiplicity one, rather than merely equality of the supports.

For the column assertion, reduce $s$ modulo $\pi$. Over each residue field its rank is at most $a$. Choose a basis of its kernel, extend to a basis, and put the possible nonzero columns in the specified $a$ positions. Lift this basis change to $K\in\mathrm{GL}_N(R)$. Outside those positions, $sK$ has entries divisible by $\pi$; also $\pi(\pi K)=0$. It follows that $\pi W_sK$ vanishes in all these columns. Since $\overline D=QW_s$, the same is true of $\pi\overline DK$, hence of the first-block columns of $\pi\overline GK$. Reordering the rows gives exactly \eqref{int:eq:divided-vanishing}. The input $s$, modulus and block embeddings are fixed before choosing a twist, so all these choices can be made once for the entire family.
\end{proof}

Lift $Y\in\mathcal J$ to an integral point $k_Y$ on the source, equal to one at all twist places. Its chosen-place lift exists by lifting an invertible matrix over the residue ring; the inverse-transpose at the conjugate place gives the unitary lift. Equation~\eqref{int:eq:actual-indicator} is precisely the finite identity used to obtain the factorization following \eqref{eq:comparison-glued-sum}. There is no reciprocal $|\mathcal J|$ in this identity. A factor $|\mathcal J|$ occurs later when invariance permits replacing all the translates $gk_Y$ by $g$ under an integral. It must be kept there with the measures fixed in that factorization.

\subsubsection*{The integral mixed product}
We specify the mixed product in the value lattices. This also fixes the second, contragredient, coordinate convention. For a column multiplicity function $\kappa$ in rank $n$, write $\mathcal P_\kappa(n)$ for the integral lattice of flag-minor polynomials and $\mathcal W_\kappa(n)=\mathcal P_\kappa(n)^\vee$ for its coordinate dual. Its evaluation vector is denoted $v_\kappa(X)$. In the integral tableau coordinates the inclusion into the tensor product of exterior powers is a matrix $E_\kappa$, and
\[
 G_\kappa=E_\kappa^{\mathsf T}E_\kappa.
\]
Integral straightening gives an integral left inverse $Q_\kappa E_\kappa=1$. These are the coordinate and Gram conventions of Section~\ref{sec:integral-petersson}. All the following constructions are tensored over $\tau\in\Phi$; a formula in one alphabet applies independently in every alphabet.

\begin{lemma}[Integral mixed inclusion and retraction]\label{int:lem:mixed-inclusion}
Let $\kappa_+,\kappa_-$ have columns of heights strictly less than $n$, put
\[
 \kappa_c(\tau,h)=\kappa_-(\tau,n-h),\qquad
 \kappa_{\rm mix}=\kappa_++\kappa_c,\qquad
 d_\tau=\sum_{1\le h<n}\kappa_-(\tau,h).
\]
There are integral matrices
\[
 I:\mathcal W_{\kappa_{\rm mix}}(n)\longrightarrow
       \mathcal W_{\kappa_+}(n)\otimes\mathcal W_{\kappa_-}(n),
 \qquad
 L:\mathcal W_{\kappa_+}(n)\otimes\mathcal W_{\kappa_-}(n)
       \longrightarrow\mathcal W_{\kappa_{\rm mix}}(n)
\]
with $LI=1$. They satisfy
\begin{align*}
 I^{\mathsf T}(G_+\otimes G_-)I&=G_{\rm mix},\\
 I R_{\rm mix}(g)&=(S_+(g)\otimes S_-(g^{-\mathsf T}))I,
 \qquad
 R_{\rm mix}(g)=\Bigl(\prod_\tau\det(g_\tau)^{-d_\tau}\Bigr)
                         S_{\kappa_{\rm mix}}(g).
\end{align*}
The equality of Gram matrices and the intertwining identity hold after every change of coefficient field of characteristic zero.
\end{lemma}
\begin{proof}
Multiplication of flag-minor polynomials has an integral matrix. Its transpose is the matrix
\[
 \Delta:\mathcal W_{\kappa_++\kappa_c}(n)
       \longrightarrow\mathcal W_{\kappa_+}(n)\otimes\mathcal W_{\kappa_c}(n),
 \qquad
 \Delta v_{\kappa_++\kappa_c}(X)
       =v_{\kappa_+}(X)\otimes v_{\kappa_c}(X).
\]
It has an integral left inverse $P$. Here is a construction that does not divide by a representation dimension. Given a basis minor product of shape $\kappa_++\kappa_c$, assign its first $\kappa_+(\tau,h)$ columns of each height to the first factor and the remaining columns to the second. Expand the two resulting minor products in their integral tableau bases. Their tensor of coefficient rows is a row of $P$. Multiplying that row by $\Delta$ recovers the original basis minor product, so $P\Delta=1$. The kernels defining the Gram forms multiply under addition of column multiplicities. Testing on evaluation vectors therefore gives
\[
 \Delta^{\mathsf T}(G_+\otimes G_c)\Delta=G_{\rm mix},
 \qquad
 \Delta S_{\rm mix}(g)=(S_+(g)\otimes S_c(g))\Delta.
\]
Evaluation vectors span: a linear functional vanishing on all of them is a polynomial vanishing on every matrix, hence is zero over an infinite field.

We next construct the integral map from the complementary columns. For an ordered subset $A$ of $\{1,\ldots,n\}$, replace $A$ by its ordered complement and multiply by the sign of the permutation taking the two ordered blocks to $\{1,\ldots,n\}$. On the tensor products of exterior powers this is a signed permutation matrix $H$, with $H^{\mathsf T}H=1$. Jacobi's complementary-minor identity reads, with the corresponding order of the columns,
\[
 \operatorname{sgn}(A,A^c)\det(g_{A^c,\{1,\ldots,n-|A|\}})
 =\det(g)\det((g^{-\mathsf T})_{A,\{n,\ldots,n-|A|+1\}}).
\]
Multiplying over the columns shows that $H$ carries the evaluation tensors of shape $\kappa_c$ into those of shape $\kappa_-$, with the row order reversed and the factor $\prod_\tau\det(g_\tau)^{d_\tau}$. Set
\[
 J=Q_-H E_c.
\]
This is an integral matrix. On evaluation vectors the complementary-minor identity gives $E_-J=HE_c$. Since these vectors span, that is a matrix identity. Repeating the construction in the opposite direction gives an integral $J'$; applying the complementary-minor identity twice to the same spanning vectors proves $JJ'=J'J=1$. Furthermore,
\[
 J^{\mathsf T}G_-J
 =(E_-J)^{\mathsf T}(E_-J)=E_c^{\mathsf T}H^{\mathsf T}HE_c=G_c,
 \qquad
 S_-(g^{-\mathsf T})J
 =\Bigl(\prod_\tau\det(g_\tau)^{-d_\tau}\Bigr)J S_c(g).
\]
Consequently $I=(1\otimes J)\Delta$ and $L=P(1\otimes J')$ have all the stated properties. The construction uses integer matrices; its identities over characteristic zero follow from the polynomial identities just proved.
\end{proof}

\begin{lemma}[Product in two disjoint blocks]\label{int:lem:mixed-block-product}
Let $n=N+m_2$, and let $\epsilon$ be a fixed ordering of the two blocks. Suppose $\kappa_+$ has no columns of height in $[N,n)$ and $\kappa_-$ has no columns of height in $[m_2,n)$. For the two coordinate inclusions $j_+,j_-$ define
\[
 C_g(u,v)=L\left(S_+(gj_+)u\otimes S_-(g^{-\mathsf T}j_-)v\right).
\]
Then
\begin{align*}
 IC_1(u,v)&=S_+(j_+)u\otimes S_-(j_-)v,\\
 R_{\rm mix}(g)C_1(u,v)&=C_g(u,v),\\
 \|C_1(u,v)\|_{G_{\rm mix}}^2&=\|u\|_{G_+}^2\|v\|_{G_-}^2.
\end{align*}
In particular $C_1$ takes integral coordinate vectors to the integral mixed Weyl lattice, and commutes with every embedding of the coefficient field.
\end{lemma}
\begin{proof}
The first assertion requires showing that the indicated tensor lies in the image of $I$; the equality $LI=1$ alone would not show this. By bilinearity it is enough to take $u=S_+(a)v_+(1)$ and $v=S_-(b)v_-(1)$, since such vectors span their respective spaces. Order the first block increasingly and the second block decreasingly, and form the invertible block matrix with blocks $a$ and $b^{-\mathsf T}$. The highest-vector formula for $I$, followed by its intertwining identity in Lemma~\ref{int:lem:mixed-inclusion}, sends the translate of the mixed highest vector by this matrix to exactly
\[
 S_+(j_+a)v_+(1)\otimes S_-(j_-b)v_-(1).
\]
Indeed every minor in the first factor uses only first-block columns, and every complementary minor in the second uses only second-block columns; the stated bounds on column heights exclude a minor crossing either block. The reversed order is the one in Jacobi's identity above, so its determinant power is already the exponent $-d_\tau$ of $R_{\rm mix}$. This proves that the tensor lies in the image of $I$, and applying $IL$ on that image proves the first identity. Applying the intertwining identity to it, then applying $L$, proves the second. Finally $I$ is an isometry and each coordinate inclusion $j_\pm$ is an isometry for the corresponding exterior-power tensor metric. Taking norms of the first identity gives the third. Integrality follows directly from the displayed definition of $C_1$ and the integral Schur matrices of the two inclusions.
\end{proof}

\subsubsection*{The denominator of the divided columns}
Let $\varpi$ generate the chosen split modulus, let $R=\widehat{\mathcal O}_E/(\varpi^2)$ on its chosen factors, and put $\pi=\varpi\bmod\varpi^2$. Thus $\pi^2=0$. A divided point $\gamma$ has $\varpi\gamma^{-1}$ integral. The first block has a distinguished subset $S$ of $a=3m$ columns. Its gluing construction supplies an invertible matrix $K$ over $R$ for which
\begin{equation}\label{int:eq:divided-vanishing}
 \pi\bigl((\varpi\gamma^{-1}\bmod\varpi^2)j_+K\bigr)_{ij}=0
 \qquad(j\notin S).
\end{equation}
The construction of this $K$ is given by the finite matrix calculation below. Let $M\in(\varpi)\cap\Z_{>0}$ be the fixed level integer.

\begin{lemma}[The two transported gauges]\label{int:lem:mixed-divided-gauge}
Write
\[
 l_1=\sum_{\tau\in\Phi}
 \left(a\sum_{0\le h<N}\kappa_+(\tau,h)
       +m_2\sum_{0\le h<m_2}\kappa_-(\tau,h)\right).
\]
At every finite embedding $\iota$ and for every pair of finite points $h,h'$ in the two standard blocks,
\begin{equation}\label{int:eq:mixed-divided-gauge}
 \|C_1(u,v)\|_{\iota,(h,h')\gamma}
 \le |M|_\iota^{-l_1}
       \|u\|_{\iota,h}\,
       \|\overline v\|_{\bar\iota,h'}.
\end{equation}
Here the two gauges on the right have determinant exponent zero, and the gauge on the left has the mixed determinant exponent $-d_\tau$. The norm on the second factor is taken at the conjugate embedding of the conjugated vector.
\end{lemma}
\begin{proof}
Lift $K$ to an integral invertible finite matrix $k$. Changing $h$ by $hk^{-1}$ preserves its transported gauge. For the first-block columns, set
\[
 A=\gamma^{-1}j_+k\operatorname{diag}(M\text{ on }S,1\text{ off }S),
 \qquad
 D_S=\operatorname{diag}(M^{-1}\text{ on }S,1\text{ off }S).
\]
Every entry of $A$ is integral. For a column in $S$ this follows from $M\in(\varpi)$ and the integrality of $\varpi\gamma^{-1}$. For a column outside $S$, write $z$ for the corresponding entry of $\varpi\gamma^{-1}j_+k$. Equation~\eqref{int:eq:divided-vanishing} says $\varpi z\in(\varpi^2)$, hence $z\in(\varpi)$ and $z/\varpi$ is integral. Away from the chosen places $\gamma$ and $k$ are integral. Thus, after the harmless change of $h$, the first-block inverse columns at $(h,h')\gamma$ factor as
\[
                  A D_S h^{-1}.
\]
Schur matrices of integral rectangular matrices are integral and contract the maximum norm. The Schur matrix of $D_S$ is diagonal in tableau coordinates. Its diagonal entry is $M^{-w_S(T)}$, where $w_S(T)$ is the number of entries of $T$ belonging to $S$. A column is strictly increasing, so contains at most $a$ such entries. Consequently
\[
 w_S(T)\le\sum_\tau a\sum_{h<N}\kappa_+(\tau,h),
\]
and the first block costs at most the corresponding power of $|M|_\iota^{-1}$. For the second block use all its $m_2$ columns as $S$; no vanishing condition is needed, and the cost is the second summand of $l_1$.

For completeness, the second estimate is read at $\bar\iota$. If $g=(h,h')\gamma$ is unitary, $g^{\mathsf T}=\overline{g^{-1}}$. Therefore the second-column matrix in $C_{g^{-1}}$ at $\iota$ is the second-column matrix of $g^{-1}$ at $\bar\iota$. The vector identity $\iota(v)=\bar\iota(\overline v)$ gives exactly the second gauge in \eqref{int:eq:mixed-divided-gauge}. Lemma~\ref{int:lem:mixed-block-product} moves the full mixed action into these two Schur factors, and the integral matrix $L$ cannot increase their maximum norm. Multiplying the two estimates proves the result. There is no further determinant denominator: that determinant character is precisely the one already used to replace the second factor by its inverse transpose.
\end{proof}

\begin{corollary}[Integral summands of the glued map]\label{int:cor:glue-summands}
For the divided points satisfying \eqref{int:eq:divided-vanishing}, suppose the first-factor forms have integral transported values at $\iota$, and let the tuples be integral for the gauges $\|\overline{\zeta_{i,c}}\|_{\bar\iota,h_c^\circ}$. When the two factor levels are free, every summand of \eqref{eq:comparison-glued-sum}, with its factor $M^{l_1}$, is an integral form. Thus the glued map itself is integral and its additional multiplier is $c_{\rm gl}=1$.
\end{corollary}
\begin{proof}
Apply \eqref{int:eq:mixed-divided-gauge} to each pair of values. Multiplication by $M^{l_1}$ cancels the displayed denominator. The integral stabilizer sum at the target, followed by rational and level equivariance, extends an integral value to an integral point form; the target stabilizer need not be trivial. At a free level the stabilizer orders $d_h,d_c$ in the displayed sum are one, so the finite sum remains integral.
\end{proof}

\subsubsection*{The common integral normalization of the first factors}
We construct the first-factor forms that occur in the glued map. Fix $1\le j\le m$ and put
\begin{gather*}
 r_+=k+j-1,\qquad N=r+9m+1,\qquad
 W^\flat=E^{6m+1},\qquad C=E^{3m},\\
 W^{\rm add}=E^{3m-j}\oplus W^\flat\oplus C.
\end{gather*}
The first definite factor has rank $N$; its original ordering is that of $W_j$, the $j$ negative padding lines, the $3m-j$ positive padding lines, and $W^\flat$. Only the ordering, and not the signs of those summands, is used when this factor is read as the standard definite space. Its diagram is $\mu^+$, with column multiplicities $\kappa_+(\tau,h)$.

A choice $i$ consists of a matrix $\Lambda\in M_{3m,N}(R)$, a class $h^\flat$ of $W^\flat$ at the principal level $\varpi^2$, and, for each $\tau$ and each of the $\Delta'=\Delta/2-(t_0+1)/2$ columns of height $r_+$, an ordered list of $2m$ rows of a short basis matrix $Y$ for the lattice of $h^\flat$. These row selections are part of the choice set; they must be included in its cardinality. For a column of height $h<r_+$ use instead the $2m$ consecutive unit rows beginning at position $h$, moving into the $E^{3m-j}$ block if the end of the positive alphabet is reached. Let $c_{\tau,h,a}(Y)$ denote these $2m$ constant rows. They are supported in the first positive alphabet and $W^{\rm add}$ and have the covariance
\begin{equation}\label{int:eq:first-constant-rows}
 c(YB^{\mathsf T})=c(Y)\operatorname{diag}(I,I,B,A)^{\mathsf T},
\end{equation}
for arbitrary $B$ on $W^\flat$ and $A$ on $C$: the $C$ columns of the constant rows are zero.

\begin{lemma}[The determinant coordinates]\label{int:lem:first-polynomial}
Form the product $P_i(X,Z)$ of the determinants obtained by stacking these constant rows above the rows of $(X\;Z)$, one determinant for each column of $\mu^+$ at each $\tau$. Here $X$ has its $r_+$ columns in the positive alphabet of $W_j$ and $Z$ has its columns in $W^{\rm add}$. There is a unique polynomial vector $\zeta_i(Z)$ in the Weyl coordinates of $\mu^+$ such that
\[
                P_i(X,Z)=\sum_T(G_+\zeta_i(Z))_T p_T(X).
\]
Put
\[
 q=f(b+b_{\rm off}+\Delta+m\Delta),\qquad
 d_j=\sum_{\tau,h<N}(N-h)\kappa_+(\tau,h),
 \qquad b_{\rm off}=a/x_1.
\]
Every coordinate of $\zeta_i$ is homogeneous of degree $d_j$, and
\[
 d_j\le(10m+1)q\le M.
\]
There is one positive integer $H_j\le(d_j^{d_j})^3$, independent of $i$ and $Y$, such that every coefficient of $H_j\zeta_i$ belongs to the ring generated by the conjugates of the entries of $Y$. If all conjugates of those entries and of the entries of $Z$ have modulus at most $M^4$, then
\begin{equation}\label{int:eq:first-polynomial-norm}
 \|\sigma(H_j\zeta_i(Z))\|_{G_+}^2
          \le H_j^2 M^{9(12m+1)q}.
\end{equation}
\end{lemma}
\begin{proof}
For $h<r_+$ the constant unit rows meet every $X$ column after the first $h$: indeed $r_+-h\le j\le m<2m$ at each height with nonzero multiplicity. Expanding in these unit entries deletes those columns and the corresponding constant rows. For $h=r_+$ the constant rows lie entirely in the flat block and no $X$ column is deleted. In both cases the remaining dependence on $X$ is multilinear in its first $h$ columns. Laplace expansion writes it as a sum of $h$-minors of $X$, with coefficients the determinants in the remaining columns. Hence it is in the flag-minor module of one column of height $h$. Multiplication adds the column multiplicities, so the product is in $\mathcal P_{\mu^+}\otimes\C[Z]$. Invertibility of $G_+$ proves existence and uniqueness of $\zeta_i$.

The differences of the consecutive target-parameter entries vanish as column multiplicities for $h<k-1$; for $k-1\le h<r_+$ they give the prescribed multiplicities, and at $h=r_+$ they give $\Delta'$. There are no higher columns. Thus $N-h\le10m+1$ whenever $\kappa_+(\tau,h)\ne0$. The number of columns at $\tau$ is
\[
 q_\tau=\kappa_{j,\tau}-j-\lfloor(t_0+k-1)/2\rfloor
       \le b+b_{\rm off}+\Delta+m\Delta.
\]
In each determinant, degree in $Z$ is $N-h$, proving the stated degree and its bound. Since $q\le2fb$ for sufficiently large $x$, the degree is polynomial in $x$ times $b$, whereas $M\ge b^{20}$; hence $d_j\le M$.

Let $A$ be any ring containing all conjugates of the entries of $Y$. The determinant product has coefficients in $A$, and integral straightening implies $G_+\zeta_i\in A[Z]^{\dim W_+}$. Apply the complementary-column isometry of Lemma~\ref{int:lem:mixed-inclusion}. The complementary diagram has $d_j$ boxes. Its reproduction identity gives $H_jG_+^{-1}$ integral, with $1\le H_j\le(d_j^{d_j})^3$. Thus $H_j\zeta_i$ has coefficients in $A$. This uses the hook number of the complementary diagram; replacing it by a bound involving the much larger original degree would lose the required estimate.

For the norm, first consider one determinant as a polynomial of one $h$-column. The exterior-power norm of its coefficient vector is the sum of squared moduli of its values at the unit $h$-column frames. At such a frame Laplace expansion removes the $h$ unit columns. The remaining determinant has size
\[
                 s=2m+N-h\le12m+1.
\]
There are at most $N^{N-h}\le N^s$ frames, and each remaining determinant has modulus at most $s!M^{4s}$. For sufficiently large $x$, $N(s!)^{2/s}\le M$, uniformly in $s\le12m+1$, because $N,m$ are polynomial in $x$ and $\log M$ grows faster than $\log x$. The squared norm of this one-column vector is consequently at most $M^{9s}$. The norm of the Weyl vector of a product of flag-minor polynomials is at most the product of their norms: the multiplication inclusion $\Delta$ is an isometry, so this assertion follows by Cauchy--Schwarz applied to $\Delta\zeta$ and the tensor of the factor vectors. Multiplying over at most $q$ determinants gives the bound without $H_j$; multiplication by $H_j$ gives \eqref{int:eq:first-polynomial-norm}.
\end{proof}

\begin{lemma}[A definite-kernel normalizer]\label{int:lem:first-kernel-scale}
Let $\mathcal K_{L_0,N_0}(\Psi,Q;g,h)$ be the standard definite theta kernel in the common vacuum convention, with $Q$ homogeneous of degree $d_0$. Write $s_E$ for the rank-one integral vacuum scalar and $j_*$ for the fixed CM derivative scale. The nonzero scalar
\begin{equation}\label{int:eq:definite-kernel-scale}
 c(L_0,N_0,d_0)=(M^2)^{2fL_0N_0}s_E^{L_0N_0}
                         (M^2d\,j_*)^{d_0}
\end{equation}
has the following properties. If $q_0M^2\in\mathfrak m$, where $\mathfrak m$ is the ideal of the modulus of $\Psi$, its values are integral away from $q_0$, and $Q$ has integral coefficients at $\iota$, then $c\mathcal K$ is integral at $\iota$ whenever $g,h$ are integral there and $\iota$ lies above a prime not dividing $q_0$. If $L_0,N_0\le\Delta$, $d_0\le M$, $M^2\in\mathfrak m$, every conjugate value of $\Psi$ is at most $A$, and $|\sigma Q(Z)|\le B_0$ on the polydisc $|\sigma Z_{ab}|\le M^4$, then
\[
          |\sigma(c\mathcal K_{L_0,N_0}(\Psi,Q;g,h))|
                          \le e^{x_1}A B_0
\]
at all finite points $g,h$.
\end{lemma}
\begin{proof}
Finite Fourier inversion puts $(M^2)^{2fL_0N_0}s_E^{L_0N_0}\Psi$ in the standard module $S_{M^2}$ away from $q_0$, exactly as in \eqref{int:eq:last-edge-denominator}. The integral derivative comparison, at scale $M^2d\,j_*$, then makes every homogeneous differential coefficient integral. Stability of that standard module under an integral pair of points proves the first assertion.

For the second, the homogeneous differential identity identifies the normalized kernel with $(M^2)^{2fL_0N_0}$ times the derivative at scale $M^2d\,j_*$. Put $T=(M^2d)^2/\Omega_E$. The bounds $d_0\le M$ and $\Omega_E\ge x^{-13}$ imply
\[
                      T(2d_0+2)\le M^8
\]
for large $x$. If $\sum|\sigma Z_{ab}|^2\le T(2d_0+2)R_0$, then every coordinate is at most $e^{R_0}M^4$, using $R_0\le e^{2R_0}$. Homogeneity and the assumed polydisc estimate give $|\sigma Q(Z)|\le B_0 e^{d_0R_0}$. The Gaussian derivative estimate of Section~\ref{sec:native-upper-size} therefore bounds the kernel by $AB_0$ times
\[
 (M^2)^{2fL_0N_0}|\mathcal O_E/\mathfrak m|^{L_0N_0}
 \exp\{C_d(q_1L_0N_0+1)^2+fL_0N_0\log(2d_0+2)\}.
\]
The modulus assumption gives $|\mathcal O_E/\mathfrak m|\le M^{4f}$. With $L_0,N_0\le\Delta=2r^8$, the logarithm of this expression is a fixed polynomial in $x$ times $1+L$. It is at most $x_1$ for large $x$. All factors are the same for every complex embedding, so the asserted conjugate estimate follows.
\end{proof}

To describe the first factors, let $\nu''_\vartheta$ be their prescribed character, of weight $-q_\tau$ at $\tau$, and put $b'=(\nu''_\vartheta)^{-1}\upsilon^N$. The finite datum $\Psi^{\rm add}_{\vartheta,\Lambda}$ on $W^{\rm add}$ equals zero unless its $E^{3m-j}$ and $W^\flat$ columns are the fixed identity columns. On that support it is
\[
 \Psi^{\rm add}_{\vartheta,\Lambda}(Z)
       =\sum_{U\in\mathrm{GL}_{3m}(R)}
          \psi\bigl(\operatorname{tr}((Z_C\bmod\varpi^2)U\Lambda)\bigr).
\]
It is a sum of roots of unity, so is integral at every embedding, with each complex conjugate at most $|\mathrm{GL}_{3m}(R)|$. The datum $\Psi^-_\vartheta$ is the conjugated identity-column indicator after multiplication by the fixed norm-$-1$ element of the modulus; its values are zero or one.

Set $c_0=c(m,3m,0)$, $c_1=c(j,N,0)$ and $c_2=c(\dim W^{\rm add},N,d_j)$, and use the following three kernels:
\begin{align*}
 k_0(v,w)&=c_0\mathcal K_{m,3m}(1,1;v,w),\\
 k_1(h)&=c_1\mathcal K_{j,N}(\Psi^-_\vartheta,1;1,h),\\
 \theta_w(Q)&=\mathcal K_{\dim W^{\rm add},N}
     (\Psi^{\rm add}_{\vartheta,\Lambda},Q;
                          \operatorname{diag}(1,h^\flat,w),h).
\end{align*}
The pair characters in these lines are respectively $(\chi_M^j\vartheta,1)$, $(1,b')$ and $(\nu''_\vartheta,\nu''_\vartheta)$. The first kernel has unit modulus, and the last two have modulus $\varpi^2\mathfrak q(\vartheta)$.

Let $A_{\rm ch}$ be the original product of the orders of $\mathrm{GL}_{rt_0}(k_w)$ over all chosen places. It is a common multiple of the stabilizer orders of the definite classes used here: their ranks are at most $2n_m\le rt_0$, and reduction at the two different chosen residue characteristics injects each finite stabilizer into the corresponding product of finite linear groups. The kernel of one reduction is a group of prime-power order at that residue characteristic; the intersection of the two kernels is trivial. Moreover
\[
                     \log A_{\rm ch}\le f(rt_0)^2\log M.
\]
Here $\prod_{w\ {
m chosen}}|k_w|=M^f$.

\begin{proposition}[The actual first-factor forms]\label{int:prop:first-factors}
There is one nonzero scalar $c''_j$, independent of $\vartheta,i,h$, such that the first-factor form $\varphi''_{\vartheta,i}(h)=\overline{c''_j\Upsilon_{\vartheta,i}(h)}$ used in the common comparison has integral transported Weyl coordinates at every prime away from $\operatorname{Nm}\mathfrak q(\vartheta)$. At the trivial twist it satisfies
\[
                \|\sigma\varphi''_{1,i}(h)\|^2\le e^{fmbL^2}
\]
for every $i,h$ and $\sigma\in\operatorname{Aut}(\C)$.
\end{proposition}
\begin{proof}
Reversing the negative definite $E^j$ kernel gives the complex conjugate of the second kernel above, with a fixed scalar $\epsilon_j$ of modulus one. The scalar is independent of the finite datum and twist: conjugation changes the pair characters to $(1,b')$ and the residue indicator to $\Psi^-_\vartheta$, while the real Gaussian and the fixed signed Fourier normalization contribute $\epsilon_j$. Expanding the carrier coefficient as its defining class sum gives the coordinate identity
\begin{equation}\label{int:eq:first-factor-class-sum}
 \varphi''_{\vartheta,i}(h)
  =A_{\rm ch}^2\sum_{[w]}\frac1{d_w}
                 \sum_{[v]}\frac1{d_v}
       \overline{\,k_0(v,w)\overline{k_1(h)}\,
                         c_2\theta_w(H_j\zeta_i)\,},
\end{equation}
where the two sums are over full-level classes of $E^{3m}$ and $E^m$, and
\[
               c''_j=A_{\rm ch}^2c_2H_jc_0\overline{c_1}\epsilon_j.
\]
Every factor is nonzero. The identity follows by substituting the definitions of the three kernels, using linearity in the polynomial, and conjugating the finite sums. In particular the normalization is common to all choices and twists.

Fix a finite embedding $\iota$ away from the twist modulus. The first scalar $k_0$ is integral at every pair of finite points. Indeed rational approximation moves $v,w$ into the integral subgroup, and rational covariance leaves this scalar kernel unchanged because its polynomial is one and both character weights are zero. The same argument for the second kernel moves $h$ to an integral point: its source character is one, so the determinant factor for this target move is one. Lemma~\ref{int:lem:first-kernel-scale} then proves its integrality.

For the vector in the third kernel use rational points $B,A,\gamma'$ moving $h^\flat,w,h$ into the integral subgroups at all places above the coefficient prime. Replace $Y$ by $YB^{\mathsf T}$. Its entries are integral there, because
\[
                BY^{\mathsf T}=(Bh^\flat)
                                  ((h^\flat)^{-1}Y^{\mathsf T})
\]
is a product of integral matrices. Formula~\eqref{int:eq:first-constant-rows} describes the resulting change of constant rows. Under the two-sided change of variables in the determinant product, its factor at $\tau$ is
\[
            (\det(\gamma'^{-1})\det(\operatorname{diag}(1,B,A)))^{q_\tau}.
\]
Rational covariance of the theta kernel gives the reciprocal factor, since the character $\nu''_\vartheta$ has weight $-q_\tau$. They cancel. What remains on the value vector is precisely the Schur action of $\gamma'^{-1}$, followed by conjugation. Thus the gauge of the original vector at $h$ equals the gauge of the changed vector at the integral point $\gamma'h$. By Lemma~\ref{int:lem:first-polynomial}, $H_j\zeta_i$ now has integral coefficients at the conjugate embedding. Lemma~\ref{int:lem:first-kernel-scale} proves the required integral gauge. The scalar factors in \eqref{int:eq:first-factor-class-sum} are read at $\bar\iota$ when conjugated. All three conclusions hold there too. Finally $A_{\rm ch}^2/(d_wd_v)$ is an integer; therefore the entire double sum is integral.

For the norm take $\sigma$ arbitrary and apply the kernel bound to the two degree-zero factors, giving $e^{x_1}$ each. The short-basis bound makes all conjugates of the entries of $Y$ at most $M^4$. Lemma~\ref{int:lem:first-polynomial} therefore bounds the vector $H_j\zeta_i(Z)$ on the required polydisc by
\[
                    B_0=H_jM^{\frac92(12m+1)q}.
\]
Apply any linear functional of norm at most one to this vector. The resulting homogeneous polynomial has the same bound $B_0$, so the third kernel estimate bounds that functional on the output by $e^{x_1}|\mathrm{GL}_{3m}(R)|B_0$. Duality proves the corresponding vector norm estimate with no coordinate-dimension loss. With $h_{3m},h_m$ the two full-level class numbers, \eqref{int:eq:first-factor-class-sum} gives
\[
 \|\sigma\varphi''_{1,i}(h)\|
 \le A_{\rm ch}^2h_{3m}h_m e^{3x_1}
               |\mathrm{GL}_{3m}(R)|\,H_jM^{\frac92(12m+1)q}.
\]
To check the asserted budget, $\log h_{3m}$ and $\log h_m$ are polynomial in $x$ by Lemma~\ref{lem:completion-class-count}, and
\[
 \log|\mathrm{GL}_{3m}(R)|\le36fm^2\log M,\qquad
 \log A_{\rm ch}\le f(rt_0)^2\log M.
\]
Also $q\le2fb$, $d_j\le22fmb$, $\log d_j\le2L$ and $\log M\le22L$. The logarithm of the square of the last display is consequently at most $6000fmbL$ for sufficiently large $x$; the polynomial terms and $x_1$ are absorbed since $b/x_1$ exceeds every fixed power of $x$. Finally $L\to\infty$, so this is at most $fmbL^2$. The proof did not require $\sigma$ to commute with complex conjugation: for conjugated kernels it uses $\sigma\circ\mathfrak c$ as the field embedding, where $\mathfrak c$ denotes complex conjugation.
\end{proof}

The finite level of the first factor for the matrix $\Lambda$ is $J_{\vartheta,\Lambda}$: its elements are identity modulo $\varpi$, fix $\Lambda$ modulo $\varpi^2$, and at the twist places fix the columns outside the original $W_j$ block. The finite indicator and the determinant covariance above give this level directly. It is contained in the two chosen principal levels, so its stabilizers are trivial. The second factor is at principal level $\varpi^2$, with trivial stabilizers for the same reason. Accordingly the first-factor class set in \eqref{eq:comparison-glued-sum} is the set for $J_{\vartheta,\Lambda}$ and can depend on $i$ and $\vartheta$. The estimates use the maximum of its cardinalities at the trivial twist. Combining Proposition~\ref{int:prop:first-factors} with Lemma~\ref{int:lem:actual-glued-point} and Corollary~\ref{int:cor:glue-summands} proves the integral landing of the actual glued operator with $c_{\rm gl}=1$.

\subsubsection*{The actual false-lift slices}
Let $\mathcal N_\vartheta$ be the false-lift space for the $j$th pair. Its elements are in the image of $e_0$, perpendicular to $u_\vartheta(G_j)$, and killed at a split place $w$ outside the level by the target Hecke polynomial evaluated at its prescribed lift root $X_w$. Write
\[
 r=\dim W_j,\qquad n=r+t_0,
 \qquad N=r+9m+1,\qquad l=t_0-9m-1.
\]
The splitting in the gluing has ranks $N,l$. The rank condition for the block-period theorem is satisfied with these actual ranks:
\[
 2r+2N+3<n
 \quad\Longleftrightarrow\quad 3r+18m+5<5r.
\]
Indeed $r=k+m-1$ and $k>100m+9$ give $2r>202m+16>18m+5$.

\begin{lemma}[Vanishing of the actual block periods]\label{int:lem:false-block-period}
For $v\in\mathcal N_\vartheta$, any first-block finite point $h$, any vector $y$ of weight $\mu^+$ there, and every source point $g$, one has
\begin{equation}\label{int:eq:false-block-period}
 \sum_{c\in\mathcal C^\circ}
  \left\langle C_1\bigl(y,\overline{K^\circ(g,h_c)}\bigr),
          v\bigl(\operatorname{diag}(h,h_c)\gamma_i\bigr)\right\rangle=0.
\end{equation}
Here $C_1$ is the mixed Cartan product of Lemma~\ref{int:lem:mixed-block-product}, $K^\circ$ is the actual second-factor vector kernel at principal level $\varpi^2$, and $\gamma_i$ is the divided point of Lemma~\ref{int:lem:actual-glued-point}. Its datum is the inclusion-column indicator on the second block and its source character is $\upsilon_1^{m/2-j}$. All inner products use the original Gram matrices.
\end{lemma}
\begin{proof}
We first verify the hypotheses of the general vanishing argument in Section~\ref{sec:false-lift-periods}. For any principal-level form $a$ on $W_j$, self-adjointness of the good projector and equivariance of the lift give
\[
 \langle u_\vartheta a,v\rangle
 =\langle u_\vartheta a,e_0v\rangle
 =\langle e_0u_\vartheta a,v\rangle
 =\langle u_\vartheta(e_0a),v\rangle=0.
\]
The adjoint formula for the same lift therefore gives $\Theta_\vartheta^*v=0$, with its actual block datum and normalization. This conclusion holds on the full principal-level source space, although the defining orthogonality of $v$ is only to good lifts.

At a chosen residue place the tame part of the auxiliary twist is trivial. Write $\chi_{j,w}$ for the residue character in the pair; it is consequently the fixed power of $\chi_M$ used to define $e_0$. For any nonzero residue row $\lambda$, the weighted hyperplane sum
\[
 H_\lambda=\sum_{u:\,1+\lambda u\ne0}
       \chi_{j,w}(1+\lambda u)^{-1}[I+u\lambda]
\]
annihilates this projector. Thus it annihilates $v$. At a place of the exact twist modulus the residue character is nontrivial by the definition of that modulus. These are precisely the two local conditions used in the hyperplane-extension argument, and no unramified place has been added to the twist set.

For completeness, the passage from this block descent to the required arbitrary-data period has three parts. The fitted joint harmonic at infinity generates the required polynomial space under real convolution. Since convolution of a zero descent is zero, the descent for the block datum vanishes for every real polynomial. At a selected finite place write a matrix as $(A;B)$. A bad lattice coset is one for which $A$ is singular or $BA^{-1}$ fails the integral block-orbit condition. In either case one chooses integral rows $u,u'$ with $uA+u'B=0$, $\bar u\ne0$, and $u'\equiv0$ at a twist place. The shears
\[
       I+\binom{v'}0(u,u')
\]
fix the center and every sufficiently small coset about it. Their chosen-place sum kills $v$ by $H_{\bar u}$; at a twist place its scalar is
\[
       |k_w|^{r-1}\sum_{a\in k_w^\times}\chi_w(a)^{-1}=0.
\]
The pairing on that coset is therefore zero. On a good coset the source change $A^{-1}$ reduces the matrix to $(I;BA^{-1})$. Its signed Weil multiplier is nonzero, and averaging over the actual integral target level gives a multiple of the original block datum. That pairing is zero as well. A finite partition into these cosets proves vanishing for every finite datum supported at the selected places, with vacuum elsewhere. This is Lemma~\ref{lem:hyperplane-extension}, applied to the present rank-$r$ source.

Next add $p$ hyperbolic planes, $1\le p\le N$. The zero term of the new descent is the previous descent and is zero. In the mixed Schr\"odinger model the difference from the zero term is bounded: repeated finite differences along the short isotropic direction give $H(g)^{-a}$ for any prescribed $a$, which absorbs the moderate-growth power of the theta kernel. The target quotient is compact, so integration against a coefficient of $v$ preserves the bound. Put $r_p=r+2p$ and $h_p=n-r_p$. At $w$ the signed vacuum transfer of Section~\ref{sec:false-lift-periods} is
\[
 \prod_{a=0}^{h_p-1}(1-q^a\alpha X)\,
       P_{r_p}(q^{h_p}\alpha\beta^{-1}X)F=0,
 \qquad |\alpha|=q^{r_p/2},\quad |\beta|=q^{n/2},
\]
where $X=\overline{X_w}$ for the conjugated algebraic coefficient. To see the transfer at the integral vacuum, a residue matrix of rank $d$ gives the Gaussian-binomial identity
\[
 \prod_{a=0}^{n-d-1}(1-q^aZ)
 =\prod_{a=0}^{h_p-1}(1-q^aZ)
      \prod_{a=0}^{r_p-d-1}(1-q^{h_p+a}Z).
\]
The full pair-character values supply $\alpha,\beta$ when the elementary Hecke matrices are moved through the theta integral. The prescribed root has $|X|=q^{1-n+r/2}$, hence
\[
 q^{h_p}|\alpha X|=q^{1-p}\le1,
 \qquad
 q^{r_p+1}|q^{h_p}\alpha\beta^{-1}X|
       =q^{(2r+2p+4-n)/2}\le1.
\]
The rank inequality above gives the last inequality, including $p=N$. Every scalar factor in the product is nonzero. The bounded small-root argument for $P_{r_p}$ thus kills the descent. Induction proves that every descent to $W_j\oplus\mathbb H^N$ vanishes, with source character $a_W\upsilon_1^N$ and vacuum at all finite places outside the original selected set. Real translates of the highest target vector span its Weyl module, so the same statement holds for every coefficient vector of $v$.

Finally let $Y$ be one such scalar coefficient and let $\theta_2$ be an arbitrary kernel on $(W_j,I_l)$, with pair characters $(a_W,b)$. For each fixed $(g,h)$ there is a datum on $(W_j,I_N)$, vacuum at the same unselected places and with characters $(a_W,b^{-1})$, such that $\theta_1(g,h)\ne0$. Indeed a nonzero moved vacuum cannot have zero theta evaluation after every real Heisenberg translate: rational invariance and density would make all adelic Heisenberg evaluations zero, and Fourier inversion would then make the vector zero. The tensor identity for $\theta_1\theta_2$ has characters $(a_W,1)$. Multiplying by a split-source kernel of rank $N$ gives exactly the tower pair already killed. Proposition~\ref{prop:frame-orbit-separation}, whose Fourier coefficient selects the integral Gram-$I_N$ frame orbit, therefore yields
\[
 0=\theta_1(g,h)
        \int_{[U(I_l)]}
         Y(\operatorname{diag}(h,h')\gamma_i)\theta_2(g,h')\,dh'.
\]
The translation $\gamma_i$ is supported at the chosen places, so it changes only an allowed datum. Dividing by the nonzero first factor gives the required second-block period for every $b$ and every vector coefficient. This also verifies that the argument does not assume a nonzero unshifted vacuum theta constant.

Apply that period to the conjugate-linear map
\[
       \eta\longmapsto C_1(y,\bar\eta).
\]
It intertwines the second-block real action with the target action: for a unitary matrix $u$, $u^{-1}=u^*$, so the inverse transpose in the second factor of the mixed Cartan covariance becomes the conjugate matrix. This is exactly the covariance of $C_1(y,\bar\eta)$ under the conjugate Weyl representations. Thus expansion in Weyl coordinates gives the Gram pairing in \eqref{int:eq:false-block-period}, with the actual second-factor kernels. Their finite datum has modulus $\varpi^2$ and is vacuum off the chosen places; these are permitted data even when the main pair has additional twist places.

It remains to check the finite class sum. If $k\equiv I\pmod{\varpi^2}$ in the second block, then
\[
 \gamma_i^{-1}\operatorname{diag}(I,k)\gamma_i
 =I+\gamma_i^{-1}\operatorname{diag}(0,k-I)\gamma_i
\]
is integral and congruent to one modulo $\varpi$ at the chosen places, since both $\gamma_i$ and $\varpi\gamma_i^{-1}$ are integral there. At a twist place $\gamma_i=I$, and the original inclusion lies in the first block; the second-block action fixes it and has level character one. The slice is therefore fixed by the second principal level. Both its rational covariance and its real covariance have already been checked, so its adelic integral is the finite class sum with the usual positive common level factor. That level is free by the two chosen residue characteristics. All its stabilizer weights are consequently one, giving precisely \eqref{int:eq:false-block-period}.
\end{proof}

\begin{corollary}[The adjoint gluing kills the slice tests]\label{int:cor:false-adjoint-slices}
For $v\in\mathcal N_\vartheta$, every $i$ and every source point $g$,
\[
                   P_i((g_\vartheta^*v)_i)(g)=0.
\]
\end{corollary}
\begin{proof}
In the tuple space choose $\eta$ supported in copy $i$, with value $\overline{K^\circ(g,h_c)}$ at $c$. Expanding the polynomial of this vector in the Gram coordinates gives
\[
 \overline{P_i((g_\vartheta^*v)_i)(g)}
       =\langle\eta,g_\vartheta^*v\rangle
       =\langle g_\vartheta\eta,v\rangle.
\]
Use the defining class sum of $g_\vartheta$. For each first-block class, its inner sum over $c$ is \eqref{int:eq:false-block-period}, with $y=\varphi''_{\vartheta,i}(h)$. Every such sum is zero before the first-block sum and its class weights are taken. The scalar $M^{l_1}$ is common and does not affect vanishing. The displayed equality is therefore zero. Linearity gives the same conclusion on the sum of the false-lift spaces over the allowed split places.
\end{proof}

\subsubsection*{Quantitative estimates for the product tests}
Put $n_*=2ft_0^3$ and write $|h|$ for the largest operator norm of the real components of $h$. Thus $|h|\ge1$. Here $\lambda_1(V_g)$ is the smaller of $1$ and the Euclidean length of a shortest nonzero vector in the lattice in the adelic frame $g$. For a weight $u$ which is dominant within each sign block, in the order with the positive coordinates first, write $m_u$ for its holomorphic quotient of principal minors, normalized by $m_u(1)=1$. A holomorphic function of weight $u$ means one with the analytic triangular extension and diagonal character $u$; this convention fixes both $m_u$ and the signs in the following integrals.

\begin{lemma}[Short spanning vectors in any signature]\label{int:lem:indefinite-short-basis}
Let $V$ be a Hermitian space of rank $u\ge1$ with the adelic frame used in the comparison construction. Its finite lattice $L$ is Hermitian self-dual, and its real frame identifies the form at each $\tau\in\Phi$ with a diagonal matrix $J_\tau$ of signs. Write $\mathcal A(v)$ for the real frame coordinates and
\[
 \lambda=\min\bigl(1,\min_{0\ne v\in L}\|\mathcal A(v)\|\bigr).
\]
If $N_0$ is a positive integer in the different of $E$, then $L$ contains an $E$-basis $y_1,\ldots,y_u$ with
\[
              \|\mathcal A(y_i)\|\le\frac{6N_0(fu)^2}{\lambda}.
\]
This is a spanning basis over $E$; no assertion that it is an $\mathcal O_E$-basis of $L$ is needed.
\end{lemma}
\begin{proof}
Put $d_0=2fu$ and $\Gamma=(2/N_0)\mathcal A(L)$, a full Euclidean lattice in real dimension $d_0$. If $x\in\Gamma^*$, the rational nondegenerate trace pairing represents its functional on $L$ by an element $a\in V(E)$ satisfying
\[
       \operatorname{Tr}_{E/\Q}h(a,v)
                  =2\langle x,\mathcal A(v)\rangle\qquad(v\in L).
\]
Its real coordinates are $J_\tau x_\tau$, so $\|\mathcal A(a)\|=\|x\|$. The dual-lattice condition, tested on every $\alpha v$ with $\alpha\in\mathcal O_E$, says
\[
      h(a,L)\subset N_0\mathfrak d_E^{-1}\subset\mathcal O_E.
\]
Finite Hermitian self-duality therefore puts $a$ in $L$. Nonzero $x$ gives nonzero $a$, and hence $\lambda_1(\Gamma^*)\ge\lambda$. This step uses the sign matrix as an isometry of the Euclidean coordinates and does not require positive definiteness of the Hermitian form.

For completeness, a full lattice $\Gamma_0\subset\mathbb R^d$ whose dual has first minimum at least $\rho>0$ has covering radius at most $d^2/\rho$. Minkowski's theorem applied to the coordinate cube in the dual gives
\[
 \det\Gamma_0^*\ge(\rho/\sqrt d)^d,
 \qquad \det\Gamma_0\le(\sqrt d/\rho)^d.
\]
A second cube application gives a nonzero vector of $\Gamma_0$ of length at most $2d/\rho$. Choose a shortest such vector $v$; it is primitive. The orthogonal projection of $\Gamma_0$ to $v^\perp$ is a full lattice, with dual $\Gamma_0^*\cap v^\perp$, so the same lower bound $\rho$ holds there. Induct on $d$, approximate the projected point within $(d-1)^2/\rho$, and then round the remaining coordinate by a multiple of $v$. The resulting distance is at most
\[
      \frac{(d-1)^2}{\rho}+\frac{\|v\|}{2}
       \le\frac{(d-1)^2+d}{\rho}\le\frac{d^2}{\rho}.
\]
The zero-dimensional case is immediate. This proves the asserted weak transference bound.

Apply it to $\Gamma$ with $r=d_0^2/\lambda$. The vectors of $\Gamma$ of length at most $3r$ span the real coordinate space: otherwise, for a unit vector $e$ orthogonal to their span, an approximation to $2re$ within $r$ would itself have length at most $3r$ and a nonzero component along $e$. Rescaling by $N_0/2$ shows that the vectors of $L$ of length at most $3rN_0/2=6N_0(fu)^2/\lambda$ span after extending scalars to $\mathbb R$. They consequently span $V$ over $E$, and an $E$-basis may be selected among them.
\end{proof}

\begin{lemma}[Sparse kernel approximation]\label{int:lem:sparse-product-kernel}
Let $S,T$ have ranks at most $t_0$, and let $P$ be a nonzero homogeneous Fock polynomial of degree $d_P\le b^{3/2}$. Let $c_P(h,h')$ be the matrix coefficient of its Fock vector in the full real pair representation. If
\[
                    \lambda_1(S_g)\lambda_1(T_{g'})\ge b^{-13},
\]
then there is a finite datum $\Psi$ modulo $\varpi^2$ such that, for every $h,h'$,
\begin{equation}\label{int:eq:sparse-product-kernel}
 |\theta_{\Psi,P}(gh,g'h')-c_P(h,h')|
 \le b^{-20n_*}(|h||h'|)^{6n_*}|c_P(1,1)|.
\end{equation}
The datum can depend on $g,g'$; the polynomial and the finite modulus do not.
\end{lemma}
\begin{proof}
Write $v=P\,e^{-|z|^2/2}$ in the signed Fock coordinates, and let $D_0=f(\dim S)(\dim T)$. For a real pair matrix $A$ and a nonzero vector $z$, the elementary Fock estimate is
\[
 |\langle v,\rho(z)\omega(A)v\rangle|
 \le \|A\|^{D_0+2q}\|v\|^2
                 (4(d_P+D_0+q))^q|z|^{-2q}\qquad(q\ge0).
\]
Here the full determinant-character factors have modulus one. To prove the estimate, put $a=d_P+D_0$ and dilate the polynomial Gaussian by $c=(1+q/a)^{1/2}$. Homogeneity expresses its absolute value as that of the dilated vector times $\exp(-q|z|^2/(2(a+q)))$. The inequality
\[
 |y|^2\le2\|A\|^2\bigl(|z|^2+|Az+y|^2\bigr)
\]
makes the two Gaussian factors in the coefficient small simultaneously. Using $2uv\le u^2+v^2$ bounds the remaining integral by the norm square of the dilated vector. Its Jacobian and polynomial degree cost $c^{2a}\le e^q$, which cancels the exponential obtained from $t^q e^{-t}\le(q/e)^q$. The integral formula for the real Weil operator contributes at most $\|A\|^{D_0}$. These observations give the displayed bound, including $4^q$.

Let $\psi_\Lambda$ be the additive trace characters of the matrix group modulo $\varpi^2$, and choose
\[
 \Psi=\frac1{\#\mathcal A}\sum_{\Lambda\in\mathcal A}
           \overline{\theta_{\psi_\Lambda,P}(g,g')}\,\psi_\Lambda.
\]
The polarized theta square-mean identity and finite character orthogonality express its theta value as a sum over rational vectors $y$. Its term at zero is $c_P(h,h')$. A nonzero term can occur only when the finite coordinates of $y$ are integral and zero modulo $\varpi^2$. Its remaining finite factor is a phase of modulus one. Thus only the real Fock coefficients above must be bounded.

For clarity, the separation of these rational vectors uses the actual modulus. Set $c=q_1/\varpi^2\in E$. Since $q_1\alpha$ is integral in the fixed Weil data, multiplication by $c$ sends every such finite vector into the lattice of $\operatorname{Hom}(S_g,T_{g'})$. The spanning basis of Lemma~\ref{int:lem:indefinite-short-basis}, applied to $S_g$, gives
\[
 \lambda_1(\operatorname{Hom}(S_g,T_{g'}))
 \ge\frac{\lambda_1(S_g)\lambda_1(T_{g'})}
             {6N_0(f\dim S)^2\dim S\dim T}.
\]
Indeed a nonzero integral homomorphism has a nonzero image on one basis vector; that image has length at least the target minimum, while the source basis bound controls its length from above. At every $\tau$, $|\tau(c)|=q_1/M$. With $M\ge b^{20}$ and the fixed polynomial bounds on all other parameters, the real Fock coordinates of the nonzero terms are $b^6$-separated, and have length at least $b^6$.

If an $s$-separated set in $\mathbb R^{2D_0}$ has no point in the open ball of radius $s$ and $q>D_0$ is an integer, disjoint balls of radius $s/2$ and summation over concentric shells give
\[
                    \sum_{y\ne0}|y|^{-2q}\le(5/s)^{2q}.
\]
This also proves absolute convergence of the coefficient sum. Take $q=2n_*$, so $D_0<q$, and use $\|A\|\le|h||h'|$. Summing the Fock bound gives
\[
 (|h||h'|)^{6n_*}
       \left(\frac{100(d_P+4n_*)}{b^{12}}\right)^{2n_*}\|v\|^2.
\]
Since $d_P\le b^{3/2}$ and $n_*$ is polynomial in $x$, the parenthesis is at most $b^{-10}$ for large $x$. Finally $c_P(1,1)=\|v\|^2>0$, proving \eqref{int:eq:sparse-product-kernel}.
\end{proof}

\begin{lemma}[Integrals of the minor quotients]\label{int:lem:product-weighted-integral}
In rank $1\le n\le t_0$, suppose $u,u'$ are dominant within the sign blocks and every negative entry exceeds every positive entry by at least $300n_*$. Suppose also $|u_{\tau,a}|\le5b$. Then
\[
 I_u:=\int|m_u(h)|^2\,dh>0,
 \qquad
 \int |m_{u'}(h)|\,|h|^{6n_*}\,dh\le b^{n_*}I_u.
\]
Consequently a continuous function $A$ with $|A(h)|\le C|h|^{6n_*}$ satisfies
\[
               \left|\int A(h)m_{u'}(h)\,dh\right|
                          \le Cb^{n_*}I_u,
\]
and the integral is absolute.
\end{lemma}
\begin{proof}
Use the doubled Harish--Chandra parameter $2u_\tau+2\rho$. The sign order and the gap identify its unit coefficient with $m_{u_\tau}$ by the principal-minor realization of Section~\ref{f3:sec:real-coefficient}. Schur orthogonality gives $I_u=\prod_\tau\mathfrak d_\tau^{-1}>0$. The same realization for $u'$ and the gap $300n_*$ leave at least $8n_*$ powers of operator-norm decay. At a place of largest norm use $6n_*$ of these powers. Since $5n^3\le n_*=2ft_0^3$ (here $n\le t_0$ and $f\ge3$), one has $10n^3+6n_*\le8n_*$. The remaining powers give
\[
 |m_{u'}(h)|\,|h|^{6n_*}
       \le2^{6n_*}\prod_\tau(2/\|h_\tau\|)^{10n^3}.
\]
The integral tail estimate for these principal-minor coefficients, in the same Haar measure as their formal degrees, is
\[
\mathfrak d_\tau\int (2/\|h_\tau\|)^{10n^3}\,dh_\tau
 \le4\bigl(2000(n+L_0+1)^6\bigr)^{2n^2}16^{10n^3},
 \qquad L_0=2\lfloor5b\rfloor+n.
\]
Here Lemma~\ref{det-lem:near1} makes the coefficient at least $1/2$ on a ball of radius $\rho$ with $\rho^{-1}\le24n^2(n+L_0)$. Hence $\mathfrak d_\tau\operatorname{vol}(B_\rho)\le4$. Lemma~\ref{det-lem:cover} bounds $\operatorname{vol}(B_1)/\operatorname{vol}(B_\rho)$ by $(1+16/\rho)^{2n^2}$, and Lemma~\ref{det-lem:decayint} supplies $16^{10n^3}$ since $10n^3>8n^2$. The displayed bound follows because $1+16/\rho\le2000(n+L_0+1)^6$. Bounding $n\le t_0$ and $2000(n+L_0+1)^6\le b^7$ makes it at most $2^{43t_0^3}b^{14t_0^2}$. Multiplication over the $f$ real places gives
\[
 2^{6n_*}(2^{43t_0^3}b^{14t_0^2})^f
   =(2^{55})^{ft_0^3}b^{14ft_0^2}\le b^{2ft_0^3}=b^{n_*},
\]
since $b\ge2^{55}$ and $t_0\ge14$. This proves the bound and integrability. Multiplication by $A$ proves the last assertion by domination.
\end{proof}

\begin{lemma}[Peaks stay away from the cusp]\label{int:lem:product-peaks}
Let $F\ne0$ be bounded, automorphic and holomorphic of weight $u$, whose sign gap is at least one and whose entries have modulus at most $A\ge2$. Suppose its finite level contains the principal level of an imaginary integer $p$ with $0<\operatorname{Im}\tau(p)\le A'$ at every chosen CM embedding. At every point $g$ with $|F(g)|>\frac12\sup|F|$,
\[
                         \lambda_1(S_g)\ge(AA')^{-1/2}.
\]
\end{lemma}
\begin{proof}
If a nonzero lattice vector $y$ had length less than $(AA')^{-1/2}\le1$, its integral Hermitian norm would have all conjugates of modulus less than one. The product formula makes that norm zero. In adelic coordinates $Y=g^{-1}y$, the transvection
\[
                         T=I-pYY^*J
\]
is unitary, rational after conjugation by $g$, and in the principal level of $p$ at the finite places. Hence $F(gT_\infty h)=F(gh)$.

Put $\eta_\tau=\operatorname{Im}\tau(p)|Y_\tau|^2>0$. The assumed length gives $A\sum\eta_\tau<1$. The analytic triangular extension of $F(gh)$ along
\[
             X(z)_\tau=I-\tau(p)(z-i)Y_\tau Y_\tau^*J,
                    \qquad\operatorname{Im}z>0,
\]
is one-periodic by the transvection identity. Its triangular factor has weight character bounded by
\[
             \prod_\tau\frac{\exp(2A\eta_\tau)}
                                {\sqrt{1+\eta_\tau\operatorname{Im}z}}.
\]
For the finite-dimensional calculation behind this bound put $t=\tau(p)(z-i)$, $x_a=s_a|Y_a|^2$ and $p_v=1-2\operatorname{Re}(t)\sum_{o(a)<v}x_a$. The Gram matrix is $J-2\operatorname{Re}(t)JYY^*J$, and its signed leading minors are $p_v>0$. Completing squares gives the triangular diagonal $\sqrt{p_{o(a)+1}/p_{o(a)}}$. The logarithms of these ratios sum to zero on all coordinates and to $\log(1+(\operatorname{Im}z-1)\eta_\tau)$ on the positive coordinates. Their signs agree with $-\operatorname{Re}(t)s_a$. Separating the positive and negative weights by an integer, using their gap of one and $|u_a|\le A$, therefore bounds the logarithm of the weight character by $2A\eta_\tau-\frac12\log(1+\eta_\tau\operatorname{Im}z)$. In the last step use $\eta_\tau\le1/2$ and $\log y\le\log(y-\eta_\tau)+2\eta_\tau$ for $y=1+\eta_\tau\operatorname{Im}z$. This proves the asserted triangular-factor bound. The extension is consequently bounded by $e^2\sup|F|$ and tends to zero as $\operatorname{Im}z\to\infty$. It descends under $q=e^{2\pi iz}$ to a bounded holomorphic function on the disk, vanishing at zero. Schwarz's lemma at $z=i$ gives
\[
                 |F(g)|\le e^{2-2\pi}\sup|F|<\tfrac12\sup|F|,
\]
a contradiction.
\end{proof}

\begin{lemma}[The circle of peaks]\label{int:lem:product-isolation}
Let $F\ne0$ be bounded and holomorphic of weight $u$. Assume $u,u'$ satisfy Lemma~\ref{int:lem:product-weighted-integral}. Let $K_0$ be bounded. Suppose that at every peak $x$ there is a holomorphic function $K_x$ of weight $u-u'$ such that
\[
 |K_x(h)-K_0(h)|\le\delta|h|^{6n_*},\qquad
       \int\overline{F(xh)}K_x(h)m_{u'}(h)\,dh=0.
\]
Then $|K_0(1)|\le(4b^{n_*}+1)\delta$.
\end{lemma}
\begin{proof}
Fix one peak $z$, and let $r_\theta$ be the diagonal unitary circle whose entries are $e^{2\pi i\theta o(a)}$, with $o$ the positive-first order. Right multiplication by this torus changes $F(z)$ by its weight character $\chi_u(\theta)$, so every $zr_\theta$ is again a peak. Put
\[
 W_\theta(h)=\overline{F(zr_\theta h)\chi_u(\theta)^{-1}}.
\]
The circle mean of the triangular holomorphic extension is
\[
             \int_0^1W_\theta(h)\,d\theta
                    =\overline{F(z)m_u(h)}.
\]
To verify it, multiply the holomorphic function by the denominator defining $m_u$. Its weight is then dominant on the whole ordered basis. In the power series on the triangular cell, integration over $r_\theta$ removes every nonconstant strictly ordered term; its constant term is the product of the leading minors. Dividing by the nonzero denominator gives the displayed identity. The same identity and invariance of Haar measure give the reproducing formula $\int f\bar m_u=I_uf(1)$ for an integrable holomorphic function $f$ of weight $u$.

Choose $K=K_z$. For every $\theta$, replace $K_{zr_\theta}$ by $K$ in the vanishing integral. Their difference is at most $2\delta|h|^{6n_*}$, while $|W_\theta(h)|\le2|F(z)|$. Lemma~\ref{int:lem:product-weighted-integral} gives
\[
 \left|\int K(h)m_{u'}(h)W_\theta(h)\,dh\right|
                      \le4\delta|F(z)|b^{n_*}I_u.
\]
The same domination justifies averaging in $\theta$ and interchanging the two integrals. Since $Km_{u'}$ is holomorphic of weight $u$, the averaged integral equals $\overline{F(z)}I_uK(1)$. Both $F(z)$ and $I_u$ are nonzero, so $|K(1)|\le4\delta b^{n_*}$. Finally $|K_0(1)-K(1)|\le\delta$.
\end{proof}

\subsubsection*{Detection by the prescribed family of choices}
The functions in the comparison must be the functions attached to the fixed choice set. We give their formula and prove detection by them. Put $S=I_{2m}\oplus I_m^-$, $W^\flat=I_{6m+1}$ and
\[
 \widetilde W=W_j\oplus I_j^-\oplus I_{3m-j},\qquad
 W'=\widetilde W\oplus W^\flat.
\]
The signs of $W'$ are retained in this paragraph; the rank-$N$ first factor in the gluing is its definite partner. Let $q_\tau$ be the number of columns of $\mu^+$, including its $\Delta'$ columns of height $r_+=k+j-1$. For $h<r_+$ let $D_{\tau,h}^+$ be the $2m$-minor in the positive columns of $S$, with the unit rows beginning at source number $h$ and then in the positive padding, exactly as in the constant rows of Lemma~\ref{int:lem:first-polynomial}. Let $D_\tau^-$ be the $m$-minor in the negative columns of $S$ and all the $m$ negative rows of $\widetilde W$. Set
\[
 P=\prod_\tau(D_\tau^-)^{q_\tau+N+m}
                 \prod_{h<r_+}(D_{\tau,h}^+)^{\kappa_+(\tau,h)}.
\]
The chosen row maps are injective and all variables in these determinants have positive Hom sign. In particular $P\ne0$. Its degree is at most $10fmb\le b^{3/2}$ for large $x$.

For a flat class and its row selections $i$, let $Q_i^\flat$ be the product of the $\Delta'$ determinants of the selected $2m$ rows of the short basis, paired with the positive columns of $S$. Let $\phi^\circ$ be the carrier from $I_m^-$ to $S$, with polynomial $\prod_\tau\det(Y_\tau^-)^{2m}$, unit finite datum and pair characters $(\upsilon_1^m,1)$. Define $\nu^\flat=\nu''_\vartheta/(\chi_M^j\vartheta)$, independent of $\vartheta$, so its weight is $-q_\tau$ and its tame part is trivial. The prescribed functions are
\begin{equation}\label{int:eq:actual-choice-functions}
 F_i(g)=\int_{[U(S)]}\phi^\circ(x)
   \theta_{S,W'}[\psi_\Lambda,PQ_i^\flat]
       (x,(g,1,h_i^\flat))\,dx,
\end{equation}
with full pair characters $(\upsilon_1^m,\nu^\flat\upsilon_1^m)$ and modulus $\varpi^2$. This is the same $\Lambda$, flat class and row selection as in the first factors.

We need a finite-level reproducing formula. Its proof specifies which tests it uses.
\begin{lemma}[Reproduction by definite kernels]\label{int:lem:finite-theta-reproduction}
Let $A$ have rank $a$ and let $I_b$ be definite with $b>2a$. Let $\mathfrak m$ be a nonunit principal ideal whose support is disjoint from its complex conjugate. Use the inclusion-column indicator modulo $\mathfrak m$ and the vacuum outside it, with unramified pair characters. Let a nonzero polynomial Fock vector have holomorphic weight $v$, with $m_v$ integrable. At each definite class choose finitely many polynomial vectors whose span contains all definite real translates of this vector. Then, for every fixed $x$, the functional
\[
                       \psi\longmapsto\int\psi(xh)m_v(h)\,dh
\]
on rapidly decreasing automorphic functions of level $\mathfrak m$ is a finite linear combination of their pairings with the chosen theta kernels at the definite classes.
\end{lemma}
\begin{proof}
The definite class set is finite. If all the indicated pairings vanish, rational covariance and principal-level invariance reduce every value of the original theta lift to a linear combination of those pairings, because its real translates lie in their span. Thus that lift is identically zero.

At the places of $\mathfrak m$, put $K=K_0$ for the full integral group and $J=K(\mathfrak m)$ for the principal level. The finite datum is sharp for $J$. Indeed the inclusion matrix has a left inverse. For an integral matrix outside $J$ its translate has disjoint support; for a nonintegral matrix, intersecting supports would force integrality by that left inverse. With the stated self-dual and probability Haar conventions its mass is
\[
 \bigl(|\operatorname{Mat}_{b\times a}(\mathcal O_E/\mathfrak m)|
          |\mathrm{GL}_{a}(\mathcal O_E/\mathfrak m)|\bigr)^{-1}>0.
\]
The convergent-range doubling identity, with this sharp datum, expresses pairings of the lift as a nonzero constant times pairings with
\[
     \mathcal R\bigl(R(m_v)\psi\bigr),\qquad
 \mathcal R y=\sum_{[\gamma]}\operatorname{mc}_{\rm vac}(\gamma)R(\gamma)y.
\]
The real coefficient is $\|v_P\|^2m_v$: it is holomorphic, is Hermitian under inversion, and has value $\|v_P\|^2$ at one, so the triangular circle mean identifies it with that multiple of $m_v$. The absolute convergence required in the doubling integral follows from $b>2a$ and rapid decay. This is the same unfolding and sharp-support calculation as the single-lift norm of Section~\ref{sec:real-edge-projection}, before any Hecke eigenvalue is substituted.

We recall why the unramified series $\mathcal R$ is injective even on bounded functions. A lattice different from the standard one can be moved one step towards it through a residue line. If $s_w$ is the number of such steps times $q_w^{-b/2}$, counting residue lines gives
\[
 s_w\le(q_w-1)^{-1},\qquad
 s_w\le((q_w-1)\sqrt{q_w})^{-1}\quad\hbox{at a split place}.
\]
The second bound is used twice for a conjugate split pair. In the present CM field every residue field has at least four elements: the fixed roots of unity include the third and fourth roots, ruling out residue fields of order two or three. Thus each conjugate pair has total step weight at most $1/3$. The weights are summable: at split places they are $O(q_w^{-3/2})$, and at inert places $q_w$ is the square of the underlying residue norm. A set of places of total step weight $\rho\le1/3$ contributes nonidentity paths of total weight at most $\rho+\rho^2+\cdots\le1/2$. On that set $\mathcal R=1+T$, with $\|T\|_\infty\le1/2$, is injective. Outside finitely many places the total weight is at most $1/3$; separate the remaining conjugate pairs one by one. Disjoint-support multiplicativity of the vacuum coefficients gives the factorization of $\mathcal R$ into these injective operators. This proves injectivity on the full unramified set without an eigenfunction assumption.

The zero lift implies that $z=\mathcal R(R(m_v)\psi)$ is perpendicular to every rapidly decreasing test function. The function $z$ is a uniformly convergent sum of finite translates of the bounded real convolution of $\psi$. Pairing first with translates of $\psi$, then with their real convolution, and finally with the absolutely convergent series gives $\langle z,z\rangle=0$. Thus $z=0$, and injectivity of $\mathcal R$ gives $R(m_v)\psi=0$. In particular the displayed evaluation functional vanishes on the common kernel of the finitely many theta-pairing functionals. It factors through their finite-dimensional joint image, hence is a linear combination of them. This step does not require the full space of rapidly decreasing functions to be finite dimensional.
\end{proof}

\begin{lemma}[A common nonzero model for the choices]\label{int:lem:choice-model}
There is one bounded function $F_0$ on $U(W_j)_\infty$ with $F_0(1)\ne0$ such that, whenever $\lambda_1(W_{j,g})\ge(5b^{24})^{-1/2}$, a linear combination $F^g=\sum_i a_i(g)F_i$ satisfies
\begin{equation}\label{int:eq:choice-approximation}
 |F^g(gh)-F_0(h)|
          \le2b^{-19n_*}|F_0(1)|\,|h|^{6n_*}\qquad(h\in U(W_j)_\infty).
\end{equation}
\end{lemma}
\begin{proof}
The carrier is nonzero, holomorphic of weight $(0;3m)$, and rapidly decreasing, by Lemma~\ref{int:lem:carrier-properties} below. Choose a peak $g_1$ of it. Lemma~\ref{int:lem:product-peaks}, with $p=\sqrt{-d}$, $A=5b$ and $A'=\sqrt b$, gives $\lambda_1(S_{g_1})\ge(5b\sqrt b)^{-1/2}$. Adding the fixed definite padding to $W_j$ cannot lower its first minimum, because both padding lattices have minimum at least one. The two assumed minima therefore have product at least $b^{-13}$ for large $b$.

Let $c_P$ be the matrix coefficient of $P$ on $(S,\widetilde W)$, with weights $m$ and $m-q_\tau$. It is bounded by $c_P(1,1)=\|v_P\|^2>0$ by unitarity. Put
\[
 u_1=(-\Delta';6m+1),\quad
 u_2=(\Delta';q_\tau+r+2m),\quad
 u_3=(0;q_\tau+N+2m),\qquad
 J=\int|m_{u_3}|^2>0.
\]
Here the two entries indicate the constant weights on the positive and negative blocks of $S$. Direct determinant substitution gives
\[
 c_P(h',1)=c_P(1,1)m_{u_2}(h')\overline{m_{u_3}(h')},
 \qquad (0;3m)+u_1+u_2=u_3.
\]
For the substitution calculation, each $2m$-minor uses all positive columns of $S$ and each $m$-minor uses all negative columns. Their factors are the corresponding principal minors to the powers $\sum_{h<r_+}\kappa_+(\tau,h)=q_\tau-\Delta'$ and $q_\tau+N+m$. Multiplying by the signed vacuum and the determinant-character weight $m-q_\tau$ gives exactly $u_2,u_3$ above. This verifies the coefficient identity for the polynomial in \eqref{int:eq:actual-choice-functions}.

Both $u_1,u_3$ have gap at least $300n_*$, since $\Delta'=r^8-(t_0+1)/2$ and $r^8$ dominates $ft_0^3$. The entries of $u_3$ have modulus at most $5b$. Define
\[
 F_0(h)=\int_{U(S)_\infty}\phi^\circ(g_1h')
                   c_P(h',h\oplus1)m_{u_1}(h')\,dh'.
\]
Lemma~\ref{int:lem:product-weighted-integral} bounds this integral uniformly in $h$. At $h=1$, the coefficient identity and the holomorphic reproducing formula give
\[
                     F_0(1)=J\phi^\circ(g_1)c_P(1,1)\ne0.
\]

Apply Lemma~\ref{int:lem:sparse-product-kernel} to obtain a datum $\Psi$ on $(S,\widetilde W)$. Replacing $c_P$ by its theta kernel in the definition of $F_0$ produces a function of $g$ which belongs to the span of the prescribed $F_i$. To check this exact span, apply Lemma~\ref{int:lem:finite-theta-reproduction} to $(S,W^\flat)$, whose ranks satisfy $6m+1>2(3m)$. Its highest polynomial is a positive $2m$-minor to the power $\Delta'$, its weight is $u_1$, and its finite datum is the inclusion indicator. The real translates are spanned, at every flat class, by the polynomials $Q_i^\flat$: every row of a translated matrix is a linear combination of the rows of its invertible short basis, and determinant multilinearity expands the translate in exactly those row selections. Multiply its reproducing kernels by the kernel of $(S,\widetilde W)$. The tensor identity gives the kernel of $(S,W')$ with polynomial $PQ_i^\flat$. Finite Fourier expansion of the product datum on the common modulus $\varpi^2$ gives the trace characters $\psi_\Lambda$. This is precisely the choice set in \eqref{int:eq:actual-choice-functions}.

The error in the resulting integral is bounded using \eqref{int:eq:sparse-product-kernel} and $|\phi^\circ(g_1h')|\le2|\phi^\circ(g_1)|$. Lemma~\ref{int:lem:product-weighted-integral} makes it at most
\[
 2|\phi^\circ(g_1)|\,b^{-20n_*}|c_P(1,1)|\,
                    b^{n_*}J|h|^{6n_*},
\]
which is \eqref{int:eq:choice-approximation}. All interchanges involve a rapidly decreasing carrier times theta kernels of polynomial growth, or the displayed absolute majorant.
\end{proof}

\begin{proposition}[Detection by the actual products]\label{int:prop:actual-product-detection}
If $y\in G_j$ satisfies
\[
                \int_{[U(W_j)]}y(g)F_i(g)P_i(\zeta)(g)\,dg=0
\]
for every choice $i$ and every tuple $\zeta$ in copy $i$, then $y=0$.
\end{proposition}
\begin{proof}
Let $s=j-m/2$, $A_\tau=q_\tau=\kappa_{j,\tau}-j-\lfloor(t_0+k-1)/2\rfloor$, and let $d(a)$ be the original numbering within a sign. The positive-first order is $-1-d(a)$ on positive coordinates and $d(a)$ on negative coordinates. The holomorphic weights $u$ of $\bar y$ and $u^\circ$ of the second kernel are
\[
\begin{array}{c|cc}
 &u^\circ_{\tau,a}&u_{\tau,a}\\ \hline
 a\text{ positive}&s&A_\tau+s-\sum_{d(a)<h<N}\kappa_+(\tau,h)\\
 a\text{ negative}&s+l+\sum_{d(a)<h<l}\kappa_-(\tau,h)
                &A_\tau+N+u^\circ_{\tau,a}.
\end{array}
\]
The columns vanish above $N$ and $l$, so addition of the two staircase weights agrees with the lowest compact weight of the negative source parameter. The term $\kappa_-(\tau,m-j)$ is at least $300n_*$; it occurs in every negative-row sum. Thus $u,u^\circ$ have gap $300n_*$ and are dominant in the chosen order. Also $|u_{\tau,a}|\le5b$, since the doubled source parameter has modulus at most $4b$ and its compact shift has modulus at most $r\le b$.

To verify holomorphy for the actual $y$, let $L$ be the untwisted single lift on the full principal-level source space. The single-lift norm of Section~\ref{sec:real-edge-projection} makes $L$ injective. Hence $L^*L$ is invertible on that finite-dimensional space, and $y=L^*Lz$ for some $z$. The fitted highest polynomial for this descent is the product of joint harmonic minors with staircase weight $u$. Its real target translates span the value representation. Expanding the finite adjoint class sum therefore expresses $\bar y$ as a finite sum of theta kernels holomorphic of weight $u$. Similarly the first-factor expansion supplied by the three exchanges below expresses each $F_i$ as a finite sum of kernels in the positive letters with weight $u-u^\circ$. The functions $yF_i$ are rapidly decreasing at level $\varpi^2$: $y$ is cuspidal and the finite sums of theta kernels have polynomial growth and this finite level.

Apply Lemma~\ref{int:lem:finite-theta-reproduction} to $(W_j,V^\circ)$. Its rank condition is $l=t_0-9m-1>2r$, which follows from $k>100m+9$. The highest polynomial is the negative-letter highest vector of $\mu^-$ and its weight is $u^\circ$. At every second-block class the basis polynomials span all its real translates. A tuple supported at that class with conjugate basis value gives exactly that kernel in $P_i$. The assumed vanishing implies, for every $g$ and every linear combination of choices,
\begin{equation}\label{int:eq:product-real-vanishing}
 \int_{U(W_j)_\infty}y(gh)
                     \left(\sum_i a_iF_i(gh)\right)m_{u^\circ}(h)\,dh=0.
\end{equation}
The conjugate in the definition of $P_i$ is essential for this identification of a point tuple with its polynomial kernel.

Suppose $y\ne0$. The holomorphic function $F=\bar y$ has a peak. Its principal level contains that of $p=M\sqrt{-d}$, whose positive imaginary conjugates are at most $b^{23}$. Lemma~\ref{int:lem:product-peaks} gives $\lambda_1(W_{j,g})\ge(5b^{24})^{-1/2}$ at every peak. Lemma~\ref{int:lem:choice-model} supplies $K_g(h)=\sum_i a_i(g)F_i(gh)$, holomorphic of weight $u-u^\circ$, within
\[
                  \delta|h|^{6n_*},\qquad
                  \delta=2b^{-19n_*}|F_0(1)|,
\]
of the same bounded $F_0$. Equation~\eqref{int:eq:product-real-vanishing} is the orthogonality required by Lemma~\ref{int:lem:product-isolation}. Therefore
\[
 |F_0(1)|\le(4b^{n_*}+1)2b^{-19n_*}|F_0(1)|.
\]
Writing $B=b^{n_*}>10$, one has $(4B+1)2<B^2\le B^{19}$. The right coefficient is strictly less than one, contrary to $F_0(1)\ne0$. Thus $y=0$.
\end{proof}

\subsubsection*{The real determinant exchange for every choice of rows}
\label{sec:actual-explicit-real-exchange}
The complementary exchange supplies a real vector on its large side for a prescribed small-side vector.  The following argument identifies the particular large vectors used here and makes the exchange scalar independent of the constant rows.  This additional assertion is needed before applying that exchange to the first-factor polynomials.

Let $W$ have signature $(u,\ell)$, let $V'$ have signature $(p,\ell)$, and let $I_a$ be positive definite, where $a\ge1$ and $p,\ell,d$ are nonnegative integers, with
\[
 u=p+a,\qquad b=p+\ell,\qquad n=u+\ell=a+b,
 \qquad a=b+2d,\qquad 2\ell+2\le n.
\]
All averages over compact real groups below use probability Haar measure; the theta integrals retain their fixed quotient measures. All Hermitian products are conjugate linear in the first variable. The finite frames are the standard frames used in the complementary exchange.  At each real place choose a nonnegative integer $q_\tau$.  For matrices $\eta_{\tau,i}\in M_{p,u}(\C)$, $1\le i\le q_\tau$, put
\begin{align*}
 P_\eta(X)&=\prod_\tau\prod_{i=1}^{q_\tau}
                  \det\begin{pmatrix}\eta_{\tau,i}\\X_{\tau,+}\end{pmatrix},\\
 Q_\eta(Y)&=\prod_\tau\det(Y_{\tau,-})^{q_\tau+n-2\ell}
                 \prod_{i=1}^{q_\tau}\det(\eta_{\tau,i}Y_{\tau,+}).
\end{align*}
Here $X_{\tau,+}$ is the $a\times u$ positive-column block for $(W,I_a)$; $Y_{\tau,+}$ and $Y_{\tau,-}$ are the $u\times p$ positive-positive and $\ell\times\ell$ negative-negative blocks for $(V',W)$.  The order of the stacked rows and columns is fixed as displayed.  An empty determinant is one.  All the variables in these two polynomials have positive Hom sign.

For the chosen representatives $S_{\mathfrak m}$ of the split places of the modulus, use the convention
\[
 \mathcal L_{S_{\mathfrak m}}(\nu,d)
   =\left(\prod_{w\in S_{\mathfrak m}}Nw\right)^{d^2}
                    \prod_{s=1}^{d}|L^{S_{\mathfrak m}}(s,\nu)|^2.
\]
The partial $L$-function omits both places in each indicated split pair, as in Section~\ref{sec:signed-hecke}; the product is one when $d=0$.

\begin{lemma}[Explicit real matching]\label{int:lem:explicit-real-matching}
There is a real number $C\ge0$, chosen before the finite modulus and character, with the following property.  Let $\alpha$ have weight $\ell-q_\tau$ and be tame for the nonunit, conjugate-disjoint modulus $(\mathfrak m,\chi)$.  There is one number $\gamma_\alpha$ such that
\[
 |\gamma_\alpha|^2
   =\frac{C}{\mathcal L_{S_{\mathfrak m}}
                    (\alpha^{-1}\upsilon^{b+d},d)}
\]
and, for every family $\eta$, every matched residue pair $(\Phi,\Psi)$ for $\chi^{-1}$, every partner character $\beta$, and every $g\in U(W)(\mathbb A)$,
\begin{equation}\label{int:eq:explicit-real-matching}
 \gamma_\alpha\sum_{[h]\in U(I_a)}d_h^{-1}
       \theta^{W,I_a}_{\alpha,\beta}[\Phi,P_\eta](g,h)
 =\int_{[U(V')]}\theta^{V',W}_{\alpha/\beta,\alpha}
                       [\Psi,Q_\eta](x,g)\,dx.
\end{equation}
The scalar may be zero.  In particular its choice does not depend on $\eta$, the residue functions, $\beta$, or $g$.
\end{lemma}
\begin{proof}
Write $\eta_0=(I_p\;0)$ at every place and for every determinant, and put $Q_0=Q_{\eta_0}$.  This polynomial is fixed and nonzero.  Set
\[
 s_0=n/2-\ell\ge1,\qquad
 \nu=\alpha^{-1}\upsilon^{n/2},\qquad
 \mu_\tau=q_\tau+s_0.
\]
The exterior character is $\nu^{-1}\upsilon^{n/2}=\alpha$, and the two partner-space characters have product $\beta(\alpha/\beta)=\alpha$, so these are the characters of the complementary identity.
The upper weight condition of the complementary exchange is
$n\le2\mu_\tau+2\ell=n+2q_\tau$, so it holds, including when $q_\tau=0$.  The negative counts add to $\ell$, and $a-b=2d$.  Theorem~\ref{thm:ex-complementary-complete}, applied once with prescribed vector $v(Q_0)$, therefore gives one large real Schwartz vector $v$, chosen before all finite data, and a nonzero scalar $c_\alpha$ with
\[
 |c_\alpha|^2=C_0\mathcal L_{S_{\mathfrak m}}(\nu,d),
                         \qquad C_0>0.
\]
Since $C_0>0$ and $c_\alpha\ne0$, the factor $\mathcal L_{S_{\mathfrak m}}(\nu,d)$ is positive. Its reciprocal is therefore defined throughout this range, including $d=0$, where the product is empty. The identity holds at every real translate and for every matched residue pair.  We show that a single number $\kappa$, depending only on this real vector and the fixed ranks and weights, replaces $v$ by all the vectors $v(P_\eta)$ at once.

We use the signed Fock action with weight $\ell-q_\tau$ on the second member of the large pair, and weight zero on the first member.  For $k=(k_\tau)\in\prod_\tau U(u)$ let $\iota_+(k)$ be its embedding in the positive block of $U(W)_\infty$, and put
\[
                       D(k)=\prod_\tau\det(k_\tau)^{q_\tau}.
\]
The two explicit transformation laws are
\begin{align*}
 \omega_{W,I_a}(\iota_+(k),v_a)
       v(P_{\eta(k^{\mathsf T})^{-1}})
       &=D(k)^{-1}v(P_\eta)\qquad(v_a\in U(a)_\infty),\\
 \omega_{V',W}(1,\iota_+(k))v(Q_\eta)
       &=D(k)^{-1}v(Q_{\eta k^{\mathsf T}}).
\end{align*}
For the first law the polynomial substitution is the two-sided substitution on $X_{\tau,+}$.  Its left determinant factors are $\det(v_{a,\tau})^{q_\tau}$, and the signed vacuum and character supply $\det(v_{a,\tau})^{-q_\tau}$; these cancel.  Its right substitution gives $D(k)^{-1}$ after multiplying the stacked matrix on the right.  In the second law the negative block is fixed, while $Y_{\tau,+}$ is replaced by $k_\tau^{\mathsf T}Y_{\tau,+}$.  The vacuum and character again contribute $D(k)^{-1}$.  These computations fix the transpose and the determinant exponent in both laws.

We next prove the assertion about $\kappa$.  For $|z|=1$ let
\[
 t(z)_\tau=\operatorname{diag}(z^{-2}I_p,z^{-1}I_a),
 \qquad v_a(z)_\tau=z^{-1}I_a,\qquad Q=\sum_\tau q_\tau,
\]
and define the compact orbit
\[
             \mathcal O_z(v)=z^{-aQ}
                \omega_{W,I_a}(\iota_+(t(z)),v_a(z))v.
\]
For every continuous linear functional $L$ invariant under $U(a)_\infty$ there is the same scalar $\kappa$ such that
\begin{equation}\label{int:eq:determinant-circle-projection}
 \int_{|z|=1}L(\mathcal O_z(v))\,dz
                         =\kappa L(v(P_{\eta_0})),
\end{equation}
where the circle has probability measure.  To prove this first take a polynomial Fock vector.  The outside scalar cancels the vacuum character.  Entry by entry, the resulting substitution multiplies the variables in the first $p$ positive columns and in the $\ell$ negative columns by $z$, and leaves the remaining $a$ positive columns fixed.  The circle mean consequently sets all the former variables to zero.  Only a polynomial $H$ in the square $a\times a$ blocks $Z_\tau$ remains.

Average this remaining polynomial under $U(a)_\infty$ with weight $\prod_\tau\det(v_{a,\tau})^{-q_\tau}$.  The average is a polynomial, since one integrates its finitely many coefficients.  It is a semi-invariant for left substitution, of character $\prod\det^{q_\tau}$.  The only such polynomial in square matrices is a multiple of $\prod\det(Z_\tau)^{q_\tau}$: the identity under unitary substitutions extends to general linear substitutions by their Zariski density, and evaluation at identity determines the polynomial on invertible matrices and hence everywhere.  This is exactly $P_{\eta_0}$.  Invariance of $L$ means that this weighted average does not change its value.  The two compact averages thus give \eqref{int:eq:determinant-circle-projection}, with $\kappa$ determined by the averaged vector, independently of $L$.

Polynomial Fock vectors are dense in the Schwartz topology by finite Hermite expansion.  Both compact averages are continuous there, and their range, the one-dimensional space just identified, is closed.  Passing to the limit proves the same assertion for the Schwartz vector $v$ supplied by the exchange.  This also explains why $\kappa$ is permitted to be zero.

Fix the finite matched data and a point $g$.  Let $L_h$ denote the large theta integral, with its real argument translated by $h\in U(W)_\infty$, as a continuous functional of the large real vector.  Let $M$ be $c_\alpha$ times the corresponding small theta-integral functional on polynomials.  The theta covariance and the initial exchange give
\[
 L_h(\omega_{W,I_a}(h_1,v_a)w)=L_{hh_1}(w),
 \qquad
 L_h(v)=M(Q')\quad\hbox{if }\omega_{V',W}(1,h)v(Q_0)=v(Q').
\]
The first equality includes the $U(a)_\infty$ invariance needed above.  Absolute convergence and continuity follow from the full-rank matched support in the existing theta-integral bound.

For $\eta_k=\eta_0 k^{\mathsf T}$, apply \eqref{int:eq:determinant-circle-projection} to the functional $D(k)L_{\iota_+(k)}$.  The transformation laws give
\begin{align*}
 \kappa L_1(v(P_{\eta_k}))
 &=\int_{|z|=1}D(k)z^{-aQ}L_{\iota_+(kt(z))}(v)\,dz\\
 &=M(Q_{\eta_k}).
\end{align*}
For the second equality the integrand is constant.  Indeed
\[
 D(kt(z))=D(k)z^{-(2p+a)Q},\qquad
 \eta_0(kt(z))^{\mathsf T}=z^{-2}\eta_k,
 \qquad Q_{z^{-2}\eta_k}=z^{-2pQ}Q_{\eta_k}.
\]
The product of these factors with $D(k)z^{-aQ}$ is one.  Thus no row-dependent scalar is introduced by moving the standard frame.

To pass from these frames to arbitrary, independently chosen $\eta_{\tau,i}$, consider
\[
                  R_\eta(Y)=\prod_{\tau,i}\det(\eta_{\tau,i}Y_\tau).
\]
By Cauchy--Binet it belongs, at $\tau$, to the polynomial Weyl module with $q_\tau$ columns of height $p$.  The unitary translates of its nonzero standard vector $R_{\eta_0}$ span that module.  This follows from compact Schur orthogonality: if a linear functional killed all translates of a nonzero vector $v_0$, then
\[
 \frac{\langle v_0,v_0\rangle}{\dim V}\,\lambda(w)
   =\int\lambda(\rho(k)v_0)
                        \langle\rho(k)v_0,w\rangle\,dk=0
\]
for every $w$.  It would kill the whole module.  Thus there are finitely many $k_s$ and scalars $a_s$ such that $R_\eta=\sum_s a_sR_{\eta_{k_s}}$ as a polynomial identity.  The same coefficients give $Q_\eta=\sum_s a_sQ_{\eta_{k_s}}$, by multiplication by its fixed negative determinant factor.

They also give $P_\eta=\sum_s a_sP_{\eta_{k_s}}$.  At a full-row-rank matrix $X_{\tau,+}$ choose columns $Y_\tau$ spanning its kernel.  The alternating-volume identity supplies a scalar $d_\tau(X)$, independent of $\eta$, with
\[
          \det\begin{pmatrix}\eta\\X_{\tau,+}\end{pmatrix}
                         =d_\tau(X)\det(\eta Y_\tau).
\]
Substituting in the identity for $R$ proves the identity for $P$ on this dense open set, hence on all matrices.  Empty-column cases are immediate.  Linearity now gives $\kappa L_1(v(P_\eta))=M(Q_\eta)$ for every family $\eta$, with the same $\kappa$.

It remains to fix the class-sum convention.  The matched relation implies
$\Phi(A X)=\chi(\det A)\Phi(X)$ for $A\in\mathrm{GL}_a(\mathcal O_E/\mathfrak m)$: complete $X$ to the last inverse rows and change that completion by $\operatorname{diag}(I_b,A^{-1})$.  The character in the finite pair action cancels this factor.  The real transformation law above shows that $v(P_\eta)$ is fixed by $U(a)_\infty$.  Thus integration on the definite group is the displayed class sum multiplied by one fixed positive mass, independent of the modulus and of $\eta$.  Absorb this mass into $\kappa$.

Taking $\gamma_\alpha=\kappa/c_\alpha$ gives the asserted square norm, since $n/2=b+d$ and hence $\nu=\alpha^{-1}\upsilon^{b+d}$.  The constant is $C=|\kappa|^2/C_0\ge0$.  Finally replacing the partner character $1$ by $\beta$ multiplies both kernels by the same scalar $\beta(\det g)^{-1}$: on the small side this replaces its first character $\alpha$ by $\alpha/\beta$.  This proves \eqref{int:eq:explicit-real-matching} with all its quantifiers.
\end{proof}

For the three applications in the following subsection, the parameters are
\[
\begin{array}{c|ccccc|c}
 &n&a&b&\ell&d&q_\tau\\ \hline
 \text{first}&m&m&0&0&m/2&0\\
 \text{carrier}&4m&3m&m&m&m&0\\
 \text{third}&k+13m&k+10m&3m&m&(k+7m)/2&q_\tau.
\end{array}
\]
They have $a\ge1$, integral $d$, and $2\ell+2\le n$ because $m$ is positive and even.  Their character weights are respectively $0$, $m$, and $m-q_\tau$.  In each case the upper complementary-exchange weight inequality is exactly $n\le n+2q_\tau$.  The three explicit polynomial pairs are consequently covered by the lemma, including the zero-dimensional opposite space in the first application and all constant rows in the third.

\subsubsection*{The three exchanges for the actual first-factor series}
\label{sec:actual-three-exchanges}
We now prove the exchange identity used in the period comparison, with the finite datum and real polynomials of the preceding construction. Write $\upsilon=\upsilon_1$, $\mathfrak m_\vartheta=\varpi^2\mathfrak q(\vartheta)$, and
\[
 c_\vartheta=\chi_M^j\vartheta,\qquad
 e_j=j+\lfloor(t_0+k-1)/2\rfloor,\qquad
 \nu''_\vartheta=\mu_j^0\vartheta\upsilon^{e_j},\qquad
 b_j=\frac{\nu''_\vartheta\upsilon^m}{c_\vartheta}.
\]
The character $b_j$ is independent of $\vartheta$. It has trivial tame part and weight $m-q_\tau$, since $q_\tau+e_j=\kappa_{j,\tau}$. The finite character induced by $c_\vartheta$ on $\mathcal O_E/\mathfrak m_\vartheta$ is denoted $\chi_\vartheta$. It is nontrivial at every place of the modulus: at a chosen place the order of $\chi_M$ exceeds $8m$, so $\chi_M^j$ is nontrivial, and at a twist place this follows from the definition of the twist conductor. The modulus is nonunit and has disjoint support from its conjugate.

For an automorphic character $\beta$ and a positive integer $z$ put
\[
 \mathcal L_S(\beta,z)=
 \left(\prod_{w\in S}\mathrm Nw\right)^{z^2}
           \prod_{a=1}^{z}|L^S(a,\beta)|^2,
\]
with the base-change and omitted-place convention of Section~\ref{sec:signed-hecke}. This is the scalar of the signed exchange, including its conductor normalization. All class sums below are weighted by the reciprocal class stabilizer order. The complementary exchange is Theorem~\ref{thm:ex-complementary-complete}, with the actual-data proof of Theorem~\ref{thm:ex-actual-closure}. Lemma~\ref{int:lem:explicit-real-matching} identifies the prescribed determinant polynomials and supplies one scalar before every choice of constant rows and finite data. We now specify its three applications.

\begin{lemma}[The two exchanges defining the carrier]\label{int:lem:carrier-exchanges}
Let $S=I_{2m}\oplus I_m^-$ and $m$ be even. Define
\[
 A_c(h)=\sum_{[v]\in U(I_m)}d_v^{-1}
                 \theta^{I_m,I_{3m}}_{c,1}[1,1](v,h).
\]
For each weight-zero character $c$ tame for $(\mathfrak m,\chi)$ there is a scalar $\gamma_{\rm car}(c)$, independent of $h$ and $x$, such that
\begin{align}
 \gamma_{\rm car}(c)\sum_{[h]\in U(I_{3m})}d_h^{-1}A_c(h)
          \theta^{S,I_{3m}}_{\upsilon^m,c}[\chi\circ\det,1](x,h)
       &=\phi^\circ(x),\label{int:eq:carrier-exchange}\\
 |\gamma_{\rm car}(c)|^2
       &=\frac{C_{12}}{\mathcal L_S(c^{-1}\upsilon^m,m)
                           \mathcal L_S(c\upsilon^{m/2},m/2)}.\notag
\end{align}
Here the subscript of $\mathcal L_S$ denotes the places of $\mathfrak m$, whereas the superscript $S$ on a theta kernel denotes the Hermitian space. The form $\phi^\circ$ is the lift of $1$ from $I_m^-$ to that space with unit finite datum and the polynomial $\prod_\tau(\det Y^-_\tau)^{2m}$. The constant $C_{12}$ does not depend on $c$ or its modulus.
\end{lemma}
\begin{proof}
First apply Lemma~\ref{int:lem:explicit-real-matching} with $q_\tau=0$, common space $I_m$, definite space $I_m$, and the zero space. The ranks differ by $m=2(m/2)$. The matched real polynomials are both $1$, and the zero-dimensional integral is $1$. With character $c^{-1}$ it gives
\[
 \gamma_1\sum_{[h]\in U(I_m)}d_h^{-1}
        \theta^{I_m,I_m}_{c^{-1},c^{-1}}[\chi^{-1}\circ\det,1](g,h)=1,
 \qquad |\gamma_1|^2=\frac{C_1}{\mathcal L_S(c\upsilon^{m/2},m/2)}.
\]
Let $\eta$ be the fixed norm-$-1$ unit modulo $\mathfrak m$. Negating the first space and conjugating the kernel changes this to
\[
 \overline{\gamma_1}\,\epsilon_m\chi(\eta)^{-m}
 \sum_{[h]}d_h^{-1}
       \theta^{I_m^-,I_m}_{c\upsilon^m,c\upsilon^m}
                       [\chi\circ\det,1](y,h)=1,
                 \qquad |\epsilon_m|=1.
\]
The phase $\epsilon_m$ is the fixed signed Weil multiplier. The factor $\chi(\eta)^{-m}$ follows by evaluating the determinant character after the norm-$-1$ substitution; it must remain in the scalar identity.

For the second exchange apply Lemma~\ref{int:lem:explicit-real-matching} with common space $I_m\oplus S$, definite space $I_{3m}$, and opposite space $I_m^-$. The rank difference is $2m$. Use $\alpha=c\upsilon^m$ and no constant rows in the real determinant construction. The large-side polynomial is $1$; its matched polynomial is $(\det Y^-)^{4m-2m}=(\det Y^-)^{2m}$. The scalar $\gamma_2$ has square norm
\[
                    |\gamma_2|^2=\frac{C_2}{\mathcal L_S(c^{-1}\upsilon^m,m)}.
\]
The matched finite datum on the opposite side is $\chi(\det Y')$, where $Y'$ is the square block on $I_m$. On the large side it is $\chi(\det X'')$, independent of the other block. Tensor factorization on $I_m\oplus S$ makes the large kernel the product of the kernel defining $A_c$ and the kernel on $(S,I_{3m})$. Sum the first displayed identity on $I_m^-$ against the other factor of the second exchange. The finite sums commute, and the remaining integral is the defining carrier. The determinant character $c(\det x)$ occurs on both sides and cancels. Thus
\[
            \gamma_{\rm car}(c)=\gamma_2\overline{\gamma_1}
                                  \epsilon_m\chi(\eta)^{-m}.
\]
Both phase factors have modulus one, giving the asserted square norm. The common spaces and real polynomial vectors are fixed, so $C_{12}=C_1C_2$ is independent of the finite character and modulus.
\end{proof}

\begin{lemma}[Properties of the carrier]\label{int:lem:carrier-properties}
The carrier $\phi^\circ$ is nonzero, has full integral finite level, is rapidly decreasing, and is holomorphic of weight $(0;3m)$ on the positive and negative blocks of $S$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{int:lem:carrier-exchanges} to the available character $c=\chi_M^j$. In the resulting finite sum, a nonzero datum $\chi(\det Y)$ forces $Y$ invertible. The finite support therefore has a left inverse at a place of the nonunit modulus. The full-rank theta estimate gives rapid decay in $x$ for each kernel, so also for the carrier. Right translation by an integral $k$ contributes $c(\det k)^{-1}$ from the character and $\chi(\det k)$ from the datum; they cancel. This proves full integral level. The real polynomial is $1$ in that expression. Its signed vacuum weight, with the splitting characters $(\upsilon^m,c)$, is $(0;3m)$. Direct differentiation by the lowering operators therefore gives its holomorphy in the positive-first order.

Nonvanishing follows from the original definition of the carrier and does not assume that the exchange scalar is nonzero. The source $U(I_m^-)$ is compact at infinity, the target has rank $3m>2m$, and the unit finite datum is sharp at full level. Its nonzero real vector is $v=\prod_\tau(\det Y^-_\tau)^{2m}$ times the Gaussian. The determinant weight of this polynomial cancels the source vacuum character, so its source matrix coefficient is the constant $\|v\|^2$. If the carrier vanished, the sharp doubling and injective unramified-series argument in the proof of Lemma~\ref{int:lem:finite-theta-reproduction} would make the real convolution of $1$ by this coefficient zero. That argument uses the convergent-range identity and sharp datum before its final reduction to finitely many definite classes, and so applies to the present target $S$ as well. The convolution is instead
\[
                 \|v\|^2\operatorname{vol}(U(I_m^-)_\infty)>0.
\]
This contradiction proves nonvanishing.
\end{proof}

For the third exchange put
\[
 W'=W_j\oplus I_j^-\oplus I_{3m-j}\oplus I_{6m+1},\quad
 W=I_{3m}\oplus W',\quad V''=I_N,\quad N=r+9m+1.
\]
The signs of $W$ are $(k+12m,m)$, its rank is $k+13m$, and
\[
 N-3m=k+7m=2z_*,\qquad z_*=(k+7m)/2,\qquad
             2m+2\le\dim W.
\]
These are the rank and negative-index inequalities of the actual signed exchange. Order the positive vectors as the original $W_j$ positives followed by the added positive blocks, and the negatives as the original negatives followed by the $j$ negative padding vectors. This is the ordering used in the determinant coordinates of Lemma~\ref{int:lem:first-polynomial}.

For $i=(\Lambda,h^\flat,\text{rows})$, let
\[
 \Psi^{\rm inv}_\Lambda(Z)=\sum_{U\in\mathrm{GL}_{3m}(R)}
                \psi(\operatorname{tr}((Z\bmod\varpi^2)U\Lambda)),
         \qquad N_{\rm tr}=|\mathrm{GL}_{3m}(R)|.
\]
Right multiplication of $Z$ by an invertible matrix permutes this sum. Consider the finite functions
\[
 \Phi(X',X'')=\chi_\vartheta(\det X'')
                   \Psi^{\rm inv}_\Lambda((X'')^{-1}X'),\qquad
 \Psi(Y',Y'')=\chi_\vartheta(\det Y')\Psi^{\rm inv}_\Lambda(Y'').
\]
The character is zero when the square block is noninvertible. When it is invertible, the change between complementary rows and columns introduces $-(Y')^{-1}$ on the right of $Y''$; the invariance of $\Psi^{\rm inv}_\Lambda$ removes it. Thus these are exactly matched finite data for $\chi_\vartheta^{-1}$, including the sign.

Let $K_{\vartheta,i}(h',g,h)$ denote the $(W,V'')$ kernel with characters $c_\vartheta b_j,\nu''_\vartheta$, datum $\Phi$, and the stacked determinant polynomial of the chosen constant rows. Define its double class sum
\[
 B_{\vartheta,i}(g)=\sum_{[h']\in U(I_{3m})}d_{h'}^{-1}A_{c_\vartheta}(h')
                              \sum_{[h]\in U(V'')}d_h^{-1}K_{\vartheta,i}(h',g,h).
\]

\begin{proposition}[The actual common exchange functional]\label{int:prop:three-exchanges}
There are numbers $c'_\vartheta$ and a constant $C$, independent of $i$ and $\vartheta$, such that
\[
 c'_\vartheta B_{\vartheta,i}=F_i,\qquad
 c'_\vartheta\Xi_{\vartheta,i}=c''_jF_i,\qquad
                         |c'_\vartheta|^2=C/Q_j(\vartheta).
\]
The product $Q_j$ is precisely the product of the three exchange factors in Section~\ref{sec:signed-hecke}. Its characters and endpoints are
\[
\begin{array}{c|c|c|c}
 &\nu&z&\text{twist}\\ \hline
 -&\upsilon^{-m/2}\chi_M^{-j}&m/2&\vartheta^{-1}\\
 +&\upsilon^{-m}\chi_M^j&m&\vartheta\\
 *&\mu_j^0\upsilon^{j+(t_0-11m-1)/2}&(k+7m)/2&\vartheta.
\end{array}
\]
The factor in each row is $\mathcal L_{S_\vartheta}((\nu\,\text{twist})^{-1},z)$, where $S_\vartheta$ consists of the chosen and twist places. Moreover $F_i$ is holomorphic of weight $u-u^\circ$, and $yF_i$ is rapidly decreasing of principal level $\varpi^2$ for every $y\in G_j$.
\end{proposition}
\begin{proof}
There are $q_\tau$ determinants at $\tau$. The weight of $\alpha=c_\vartheta b_j$ is $m-q_\tau$, as required by signed matching with negative index $m$. The matching of the real stacked determinants gives
\[
 (\det Y^-_\tau)^{q_\tau+\dim W-2m}
                \prod_{a=1}^{q_\tau}\det(c_{\tau,a}Y^+_\tau).
\]
Its negative exponent is $q_\tau+N+m$. For a column of height $h<r_+$, the chosen constant unit rows give the prescribed consecutive positive minor; at height $r_+$ they give the selected flat determinant. No constant row meets $I_{3m}$. The matched polynomial is therefore exactly $P Q_i^\flat$ in \eqref{int:eq:actual-choice-functions}, supported on $W'$. This verifies the actual harmonic vector, including the negative exponent.

Apply Lemma~\ref{int:lem:explicit-real-matching} with this actual family of constant rows, opposite space $S$ and definite space $V''$. Its scalar $\gamma_3$ satisfies
\[
 |\gamma_3|^2=\frac{C_3}
 {\mathcal L_{S_\vartheta}((c_\vartheta b_j)^{-1}\upsilon^{3m+z_*},z_*)}.
\]
The character identity $\nu''_\vartheta\upsilon^m=c_\vartheta b_j$ makes the opposite kernel factor into the kernel on $(S,I_{3m})$ in \eqref{int:eq:carrier-exchange} and the kernel on $(S,W')$ with characters $(\upsilon^m,b_j)$. Multiply by $A_{c_\vartheta}(h')$ and sum over $h'$. Lemma~\ref{int:lem:carrier-exchanges} replaces the first factor by the carrier. Thus $\gamma_3\gamma_{\rm car}(c_\vartheta)B_{\vartheta,i}$ is the defining integral for $F_i$ with datum $\Psi^{\rm inv}_\Lambda$. Every translate in that datum gives the same integral, by full integral level of the carrier and right invariance of quotient measure. Consequently
\[
 c'_\vartheta=\gamma_3\gamma_{\rm car}(c_\vartheta)/N_{\rm tr},\qquad
                    c'_\vartheta B_{\vartheta,i}=F_i.
\]
All these integrals converge absolutely: the determinant support in the square carrier factor has a left inverse, and after summation the carrier is rapidly decreasing. The other factors have polynomial growth.

The three characters in the scalar are
\begin{align*}
 c_\vartheta\upsilon^{m/2}
    &=\vartheta/(\upsilon^{-m/2}\chi_M^{-j}),\\
 c_\vartheta^{-1}\upsilon^m
    &=\vartheta^{-1}/(\upsilon^{-m}\chi_M^j),\\
 (c_\vartheta b_j)^{-1}\upsilon^{3m+z_*}
    &=\vartheta^{-1}/(\mu_j^0\upsilon^{j+(t_0-11m-1)/2}).
\end{align*}
For the last equality use $N=k+10m$ and $\nu''_\vartheta=\mu_j^0\vartheta\upsilon^{e_j}$. Since $t_0$ is odd and $k$ is even, the exponent calculation is
\[
 2m+z_*-e_j
     =2m+(k+7m)/2-j-(t_0+k-1)/2
     =-\bigl(j+(t_0-11m-1)/2\bigr).
\]
These identities give the stated three rows and $C=C_3C_{12}/N_{\rm tr}^2$. In particular $Q_j(\vartheta)=H_j(\vartheta)$ in the notation of Section~\ref{sec:signed-hecke}; the fixed trace group contributes only to $C$. The critical-weight inequalities there make all three denominators positive. No nonvanishing of $C$ has been assumed.

It remains to identify the double class sum with the actual first-factor series. Stack $w=(\Lambda;\varpi I_N)$. Its row stabilizer fixes $\Lambda$ and is the identity modulo $\varpi$, and it fixes the columns off $W_j$ at the twist places. On that stabilizer the datum $\Phi$ is the product of the column datum for $w$ on $W_j$, the fixed identity columns off $W_j$, and $\Psi^{\rm inv}_\Lambda(X')$. Indeed a matrix with those fixed columns is $1+ZE^{\mathsf T}$; its determinant equals $\det(I+E^{\mathsf T}Z)$, while $wX''=w$ is equivalent to the column condition. Invariance of the trace under $wX''=w$ removes $(X'')^{-1}$. Averaging over the integral group partitions it into cosets of this row stabilizer. The weighted class sums on the two levels agree, because their stabilizer indices give exactly the number of those cosets; no extra group order is introduced.

Expand the stacked determinant polynomial in the coordinates of Lemma~\ref{int:lem:first-polynomial}, and split the theta kernel over $W_j$, the negative padding, and the added positive blocks. The latter factors are exactly the kernels and double class sum in \eqref{int:eq:first-factor-class-sum}. Thus
\[
 \Xi_{\vartheta,i}=c''_j B_{\vartheta,i}.
\]
This also checks its conjugations: $\varphi''=\overline{c''_j\Upsilon}$, and the transpose pairing uses $\overline{\varphi''}=c''_j\Upsilon$. Its common scale is $c''_j$, not its conjugate.

At the trivial twist the same calculation may use $w=\Lambda$ alone; its rows still generate those of $\Lambda$. It expresses $F_i$ as a scalar times a finite class sum of $(W_j,V'')$ kernels whose real polynomials use only the positive letters of $\mu^+$. The highest such polynomial is holomorphic of weight $u-u^\circ$: subtracting the two staircase weights in the table in Proposition~\ref{int:prop:actual-product-detection} leaves $q_\tau$ minus the positive column sums on positive coordinates and $q_\tau+N$ on negative coordinates. The vacuum and positive highest minors give exactly these entries. Definite real translates span all the coordinate polynomials, and the pair actions commute, so every polynomial in this class sum has the same holomorphy. Its finite datum has modulus $\varpi^2$. Finally $y$ is rapidly decreasing and every fixed theta polynomial has polynomial growth, proving the asserted level and decay of $yF_i$.
\end{proof}

\begin{lemma}[Compression]\label{lem:compression}
For an injective map $u$ of finite-dimensional Hermitian spaces with image $R$ and any operator $U$ on its codomain,
\[
 \det(u^*u)\det(\operatorname{pr}_R U|_R)=\det(u^*Uu).
\]
\end{lemma}
\begin{proof}
Factor $u=\jmath a$, where $a$ is the isomorphism onto $R$ and $\jmath$ the inclusion. In orthonormal bases of the source and $R$, the restriction of the compressed operator has matrix $C=\jmath^*U\jmath$. Since $\jmath^*\jmath=1$,
\begin{align*}
 u^*u&=a^*a,& u^*Uu&=a^*Ca,\\
 \det(u^*Uu)&=\overline{\det a}\,\det C\,\det a
              =\det(u^*u)\det C.
\end{align*}
The identity holds also when $C$ is singular.
\end{proof}

\begin{proposition}\label{prop:single-lift-height}
Propositions~\ref{hyp:comparison}, \ref{hyp:comparison-period} and~\ref{hyp:comparison-integral-glue}, together with the signed height bound of Theorem~\ref{thm:signed-hecke}, imply that the family $(Z_j(1)/Z_j(\xi_\iota^j))_\iota$ has height at most
\[
 D\{3A_*+r\beta_*+10mx_1+k(6\beta_*-J_0)\}.
\]
\end{proposition}
\begin{proof}
Lemma~\ref{lem:compression} and the comparison identity give $Z_j(\vartheta)\Delta_j(\vartheta)=\rho_j(\vartheta)^D\det U^\circ$. All factors are nonzero. Since $\rho_j(1)=1$,
\begin{equation}\label{eq:single-ratio}
 \frac{Z_j(1)}{Z_j(\xi_\iota^j)}=\frac{\Delta_j(\xi_\iota^j)}{\Delta_j(1)}\rho_j(\xi_\iota^j)^{-D}.
\end{equation}
Let $\lambda$ be an eigenvalue of $\pi_1 U_1|_{R_1}$ with eigenvector $v\ne0$. Proposition~\ref{prop:comparison-operator-size}, Lemma~\ref{lem:comparison-projection} and the false-lift condition give
\[
 |\sigma\lambda|^2\|v\|_\sigma^2=\|\pi_1U_1v\|_\sigma^2\le\|U_1v\|_\sigma^2\le e^{6A_*}\|v\|_\sigma^2.
\]
The rational positive definite metric gives $\|v\|_\sigma>0$. Multiplying over eigenvalues with multiplicities yields $|\sigma\Delta_j(1)|\le e^{3DA_*}$. Use $H=\Delta_j(1)$ in the height definition for the first factor in \eqref{eq:single-ratio}. Proposition~\ref{prop:comparison-restricted} and the regular-family sum \eqref{eq:regular-budget} bound its height by $3DA_*+Dr\beta_*$. Theorem~\ref{thm:signed-hecke} bounds the height of the second factor by $D(10mx_1+k(6\beta_*-J_0))$. Add the bounds.
\end{proof}

\subsection{The determinant of the chain}\label{sec:chain-determinant}
\begin{lemma}\label{lem:single-rounding}
For large $x$, $3A_*+r\beta_*+10mx_1+6k\beta_*\le k\beta_* L$.
\end{lemma}
\begin{proof}
Since $A_*=r\beta_*$ and $k\beta_*=faL^3/m$, the ratio of the left side to $k\beta_*$ equals
\[
 4r/k+6+\frac{10m^2x_1}{faL^3}.
\]
The first term tends to $4$, the last to zero by Lemma~\ref{lem:scale-bounds}, whereas $L\to\infty$.
\end{proof}
\begin{theorem}\label{thm:chain-height}
Under the assumptions of Theorem~\ref{thm:chain-determinant-factorization}, Propositions~\ref{hyp:comparison}, \ref{hyp:comparison-period} and~\ref{hyp:comparison-integral-glue} for every $j$, and Theorem~\ref{thm:signed-hecke}, the family $(Z(1)/Z(\xi_\iota))_\iota$ has height at most
\begin{equation}\label{eq:target-chain-height}
 b_v=D(b+faL^4-\Main).
\end{equation}
\end{theorem}
\begin{proof}
The inverse of \eqref{eq:chain-factorization} at the chosen regular family is
\[
 \frac{Z(1)}{Z(\xi_\iota)}=
 \left(\operatorname{Nm}\mathfrak q(\xi_\iota)^{-e/2}
 \prod_{1\le i<j\le m}\rho^{\rm quot}_{ij}(\xi_\iota)^{-1}\right)^D
 \prod_{j=1}^{m}\frac{Z_j(1)}{Z_j(\xi_\iota^j)}.
\]
Each quotient ratio contributes at most $t_0x_1$ to its inverse height, and the level norm power has valuation zero at the relevant finite embedding. By Proposition~\ref{prop:single-lift-height}, Lemma~\ref{lem:single-rounding}, and subadditivity of the height on the same family of embeddings, the $m$ single-lift factors contribute at most
\begin{align*}
 &mD\bigl(3A_*+r\beta_*+10mx_1+6k\beta_*-kJ_0\bigr)\\
 &\qquad\le mDk(\beta_*L-J_0)
 =D(faL^4-\Main).
\end{align*}
Here $mk\beta_*=faL^3$ and $mkJ_0=\Main$. The sum of the bounds for the remaining factors is at most $Dm^2t_0x_1\le Db$. Adding the two bounds gives \eqref{eq:target-chain-height}.
\end{proof}

\section{Covolume comparison and the arithmetic conclusion}\label{sec:final-covolume-comparison}

\subsection{The lower estimate for the selected list}\label{sec:lower-estimate}
Put $n'=D-n$ and complete the selected list $y$ by the construction of
Proposition~\ref{prop:auxiliary-forms}. Lemma~\ref{lem:auxiliary-height}
gives $b_s\le 2x_1^2b^2$ and $b_d\le b$. At the chosen twist $\xi_\iota$,
take both completion matrices in Theorem~\ref{thm:twisted-determinant}
equal to $\gamma(\xi_\iota)I_{n'}$. Their paired determinant is
$(\overline{\gamma(\xi_\iota)}\gamma(\xi_\iota))^{n'}$, so its inverse
family height is at most $n'b_d$. Corollary~\ref{cor:common-carry}
supplies carrying matrices on this same list at both $\iota$ and
$\bar\iota$, for every allowed twist. The rational Gram metric and the
paired-module integrality in \eqref{eq:paired-module-integrality}
therefore give
\[
 0\le c+2\delta+n'(b_s+b_d)+b_v.
\]
When $n'=0$ the completion matrices are empty and their determinants equal one.

The rank estimate in \eqref{eq:target-selection} yields
\[
 n'(b_s+b_d)\le4Db^{-2}(2x_1^2b^2+b)
 =4D(2x_1^2+b^{-1})\le Db
\]
for sufficiently large $x$, by Lemma~\ref{lem:scale-bounds}.
Theorem~\ref{thm:chain-height} supplies the signed height of the same
regular family. Since $b\le faL^4$ eventually, we obtain
\[
 0\le c+2\delta+D(2b+faL^4-\Main)
 \le c+2\delta+D(3faL^4-\Main).
\]
Thus
\begin{equation}\label{eq:target-lower}
 D(\Main-3faL^4)\le c+2\delta.
\end{equation}

\subsection{Proof of the main theorem}\label{sec:synthesis}

Fix $d\in\Dset_0$ and $0<\varepsilon<1/100$, and take the parameters of Section~\ref{sec:parameters}. For a given sufficiently large integer $x$, consider the following application of the preceding results. Take one target space $V$ and the chain maps $\Theta_\vartheta$ on that space, with the Gram matrices and integral pairings of Section~\ref{sec:twisted-lattices}. Suppose the data satisfy the hypotheses of Theorems~\ref{thm:upper-selection} and~\ref{thm:chain-height} and Proposition~\ref{prop:auxiliary-forms}. The source space in Theorem~\ref{thm:upper-selection} has positive dimension by its class and weight construction; Lemma~\ref{lem:near-isometry} then gives $D>0$ for large $x$. In applying these results require the same rational Gram metrics, integral value lattices and injective chain maps, the normalization $\Theta_1$ at the trivial twist, and the paired-module integrality \eqref{eq:paired-module-integrality}. The regular twists in Theorem~\ref{thm:chain-height} belong to the allowed family in Theorem~\ref{thm:upper-selection} at the corresponding rational prime. The carrying matrices work on every twist of that family at both embeddings above the prime.

\paragraph{Applicability to the prescribed construction.}
The preceding results verify the hypotheses of this common construction,
with all cited results retained in their stated scope. Lemma~\ref{orb:lem:common-parameter} identifies the actual definite
and real parameters. Proposition~\ref{prop:actual-regular-family} supplies
one family of base twists for the signed heights, restricted clearing and
ramified ratios. On the upper side, the actual kernel construction,
including Proposition~\ref{fl:prop:assembled}, supplies the analytic inputs
of Lemma~\ref{lem:near-isometry} and Proposition~\ref{prop:total-moment};
Proposition~\ref{hyp:short-upper} and Corollary~\ref{cor:common-carry} then
give Theorem~\ref{thm:upper-selection} on one selected list. On the lower
side, Propositions~\ref{det-hyp:real-det} and~\ref{det-hyp:det-levels}
verify the initial data, while
Propositions~\ref{int:prop:first-path-restriction},
\ref{hyp:completion-path-data} and~\ref{hyp:completion-last-path} give
the scalar completion of Proposition~\ref{prop:auxiliary-forms}.
Lemma~\ref{lem:auxiliary-height} and the displayed codimension estimate
give $n'(b_s+b_d)\le Db$. Propositions~\ref{hyp:comparison-period},
\ref{hyp:comparison-integral-glue} and~\ref{prop:comparison-restricted},
together with Theorem~\ref{thm:signed-hecke}, give the single-lift heights
and hence Theorem~\ref{thm:chain-height}.

All these applications use the terminal class pairing
\eqref{eq:definite-petersson} and the transported Weyl value lattices
\eqref{eq:transported-value}. The final principal conditions at both
chosen residue characteristics give paired-module integrality by
Lemmas~\ref{lem:free-level} and~\ref{lem:paired-definite}.
The spectral and chain identifications are those of
Theorems~\ref{thm:equal-multiplicities} and
\ref{thm:chain-determinant-factorization}, including their normalized
harmonic, exchange and automorphic inputs. At $\iota$ the mixed Gram
argument uses the same twist $\xi_\iota$ on both sides: carrying and
completion hold at both $\iota$ and $\bar\iota$ for every permitted twist.
Thus the original scalar-completion route applies with the selected list
unchanged and the same Gram metric and regular family throughout.

\begin{theorem}[Arithmetic comparison]\label{thm:arithmetic-comparison}
Under these hypotheses on the common construction, for sufficiently large $x$,
\[
 m\R\le128faL^4.
\]
\end{theorem}
\begin{proof}
Choose the list $y$ of Theorem~\ref{thm:upper-selection} and complete
it by Proposition~\ref{prop:auxiliary-forms}. Put $E_x=faL^4$ and
$C=(D-n)(b_s+b_d)$. Section~\ref{sec:lower-estimate} gives
$C\le Db$ and the determinant inequality for this list.
Theorem~\ref{thm:chain-height} gives
$b_v\le D(b+E_x)-D\Main$ for the same regular twists.
Apply Proposition~\ref{prop:covolume-budget} with
\[
 U=E_x,\qquad H=D(b+E_x).
\]
For sufficiently large $x$, the upper theorem gives $n\ge D/2>0$ and
$\delta\le30DE_x$, while $b\le E_x$ and $\Main\ge0$ follow from
Lemma~\ref{lem:scale-bounds} and Lemma~\ref{lem:main-identity}.
Consequently
\[
 m\R\le E_x+\frac{2\delta+C+D(b+E_x)}n
 \le E_x+\frac{63DE_x}{n}\le127E_x\le128E_x.
\]
\end{proof}

\begin{corollary}\label{cor:conditional-rh}
If for each $d\in\Dset_0$ and each $0<\varepsilon<1/100$ the common construction satisfies the hypotheses of Theorem~\ref{thm:arithmetic-comparison} for every sufficiently large integer $x$, then the Riemann hypothesis holds.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:arithmetic-comparison}, then Theorem~\ref{thm:arithmetic-criterion}. In both theorems we fix $d$ and $\varepsilon$ before increasing $x$.
\end{proof}

\end{document}